\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{array,longtable}
\usepackage{graphicx}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={A Revenue-Optimal DSIC Auction for Two Bidders and Two Items with Independent Uniform Values: An Exact Limit Construction and Certified Revenue Bounds},pdfauthor={Tohid Atashbar}]{hyperref}
\makeatletter\g@addto@macro\UrlBreaks{\do\_}\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\prog}[1]{\expandafter\nolinkurl\expandafter{\detokenize{#1}}}  
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\E}{\mathbb E}

\newcommand{\norm}[1]{\left\|#1\right\|_2}
\newcommand{\UpperPrint}{0.87791803797181}

\makeatletter   
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\title{\vspace{-3em}A Revenue-Optimal DSIC Auction for Two Bidders and Two Items\\ with Independent Uniform Values\\[0.6ex] \large An Exact Limit Construction and Certified Revenue Bounds\thanks{A later text builds on this one and treats any finite numbers of bidders and goods: Atashbar, T. (2026). A General Theory of Optimal Multi-Item Auctions: Virtual Values, Dominant Strategies, and Revenue Maximization with Arbitrarily Many Bidders and Goods. \url{https://github.com/tatashbar/general-theory-optimal-multi-item-auctions}, \url{https://doi.org/10.5281/zenodo.25513089}.}}
\author{Tohid Atashbar\thanks{ORCID 0009-0006-9907-2777. The views expressed in this paper are those of the
author and do not necessarily represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version 1.4, 22 December 2026\\[1.2ex] {\normalsize This is ongoing work. For the most recent version, check \url{https://github.com/tatashbar/revenue-optimal-dsic-auction-two-bidders-two-items}.}}

\begin{document}
\maketitle

\begin{abstract}
\noindent A seller has two goods and two bidders. Each bidder's value for each good is an independent draw, uniform between zero and one, and the seller may keep a good unsold. The auction must make truth telling a dominant strategy: reporting the true values must be best for each bidder against every report of the other. What is the largest expected revenue such an auction can earn, and which auction earns it? We study dominant-strategy incentive compatible (DSIC) auctions, possibly randomized, in which no bidder pays more than the value of what it receives. We prove that an optimal auction exists and specify one by an exact limit construction. Its revenue, the optimal revenue, is the limit of a decreasing sequence of optimal values of finite linear programs, with an explicit error bound. The construction is exact but not explicit: we have no finite stopping rule for the allocation at an arbitrary pair of reports. A deterministic menu with three prices earns more than 0.87697648305164, a lower bound that we show can be strictly improved. A rational vector field shows that no such auction earns more than 0.87791803797181. We also prove that the supremum of revenue over deterministic auctions is attained, and that if lotteries earn strictly more, every nearly optimal auction uses them with probability bounded away from zero; whether that supremum equals the optimal revenue is open. There are positive constants, obtained by compactness and not explicit, such that every auction that treats the two bidders alike and earns within the first constant of the optimal revenue, and in particular every such optimal auction, gives some good with fractional probability on a set of report profiles whose probability is at least the second constant; deterministic auctions that treat the bidders differently and attain the optimal revenue are not excluded. No deterministic auction whose prices are at least the rival's values attains the optimal revenue. The proofs of the last two statements are computer-assisted: they rest on exact integer computations. If a deterministic auction attains the optimal revenue (whether one does is open), then against almost every rival report whose two values sum to at most the bundle price of the optimal one-bidder menu its own bundle price is at least that price, and if its menus have bundle discounts almost everywhere, this holds against almost every rival report. Whether lotteries are needed without symmetry, and the optimal prices in closed form, remain open. The paper has not yet been peer reviewed.
\end{abstract}


\section{Introduction}\label{sec:intro}
How much expected revenue can a seller earn from two goods and two bidders when truthful bidding must be a
dominant strategy? We call an auction dominant-strategy incentive compatible (DSIC) when truth telling is
optimal for each bidder against every report of the rival. This section states the answer, two numerical
bounds that make it usable, and what we know about the structure of optimal auctions.

Two additive bidders compete for two indivisible goods. All four values are
independent uniform draws on $[0,1]$. The seller may withhold goods. Truth
telling must be optimal against every rival report, with only the mechanism's
lottery averaged. This paper proves that an optimal auction exists in the class of measurable
rules. It specifies one such auction by an explicit limit construction and writes the optimal revenue as the
limit of a decreasing sequence of finite linear programs, with an explicit error bound. It does not give a
closed form for the optimal prices. Its numerical enclosure of the optimal revenue has width below
$0.000942$.

\begin{theorem}[Exact limit representation]\label{thm:main}
Let $G_n$ be the optimal value of the finite linear program of Section~\ref{sec:grid} (a rational number).
The Borel auction of Section~\ref{sec:rule} is dominant-strategy incentive compatible at every pair of
reports and individually rational in every realized outcome. It attains the supremum of expected revenue
over all Lebesgue-measurable, possibly randomized auctions that are dominant-strategy incentive compatible
and individually rational. Its total expected payment is the real number
\[
 V=2-\sum_{m=0}^\infty (G_{4^m}-G_{4^{m+1}}),\qquad
 0\le G_{4^m}-V\le 22\,2^{-m}+2\,4^{-m}\quad(m\ge1).
\]
Every summand is nonnegative. Every such auction earns at most $V$, even if individual rationality is required only in expectation over
the lottery.
The rule has nonnegative payments and nonnegative truthful utility in each
realized outcome.
\end{theorem}

The coefficients require just rational arithmetic, with an explicit stopping
rule for the \emph{revenue} that is effective only in principle (Section~\ref{sec:grid}). The allocation uses iterated limits, a convergence
test and a specified joint rule on exceptional profiles. It makes no choice
of an unknown continuum optimizer. We have no effective stopping rule for
these limits at an arbitrary report, or closed form for the optimal prices.
The smaller finite calculations below are useful because the worst-case
grid sizes in the theorem are enormous.

\paragraph{Separate, computationally useful enclosure.}
\[
 0.87697648305164 < V < \UpperPrint .
\]
A deterministic three-price menu (Section~\ref{sec:profile}) gives the lower bound. A rational vector
field, coordinatewise monotonicity and item capacity give the upper bound.
The width is below $0.000942$, about $18\%$ of the width $0.00524$ between Fang's lower bound
$0.8765143410$ (Fang, 2026) and Butler's upper bound $0.8817556131$ (Butler, 2026).

\paragraph{Structure of optimal auctions.} Sections~\ref{sec:detproof} to~\ref{sec:phaseaudit} study the
optimal auctions themselves. The results are partial: they restrict every optimal auction but do not identify
one in closed form. Theorem~\ref{thm:detcomp} (Section~\ref{sec:detproof}) shows that the best revenue over
deterministic auctions is attained by a Borel auction, that an auction deterministic almost everywhere has a
deterministic version, and that exactly one of two cases holds: a deterministic auction attains the
unrestricted optimum, or every auction earning close enough to the optimum randomizes on a set of profiles
whose measure has a common positive lower bound. For one buyer, existence of a deterministic optimum is known
(Hart and Nisan 2026). Section~\ref{sec:lowmenus} shows that in every optimal auction,
against almost every rival report, the set of own values with zero utility has area at least one third, and that
against almost every rival report in
$[0,1/3]^2$ every optimal auction offers each bidder the optimal one-bidder (monopoly) menu, the menu of
Daskalakis, Deckelbaum and Tzamos (2017, Example~1).
Proposition~\ref{prop:contact} says when a price cut must be blocked by the other bidder, and
Proposition~\ref{prop:slack} shows that, in an optimal auction that may use lotteries, each conditional menu is,
for almost every rival report, the upper envelope of its supporting planes that touch the boundary or the closed
set where capacity is used up in the essential sense.
Theorem~\ref{thm:help} (Section~\ref{sec:forced}) shows, with an exact integer computation, that in every
optimal auction each bidder must sometimes gain and sometimes lose when the rival's values rise.
Theorem~\ref{thm:nopot} (Section~\ref{sec:commonpotential}) shows that auctions with a common potential, among
them all affine maximizers, even over lotteries, earn strictly less than the optimum, also in the limit. This
contrasts with the compulsory-sale and shifted cases of Okada and Mikami (2026), where an affine maximizer is
optimal.
Theorem~\ref{thm:measuredual} and Corollary~\ref{cor:zeroprofitprices} (Section~\ref{sec:measuredual}) give
supporting item prices as measures, show that they are attained, and give exact conditions for optimality that
also price ties on sets of probability zero. Section~\ref{sec:lotgain} shows by two separate variations, one
with a lottery and one deterministic, that the menu of Section~\ref{sec:profile} behind our lower bound can be
strictly improved, and gives an example in which the unique best response to a deterministic opponent is a
lottery. Theorem~\ref{thm:class} (menus with a bundle discount) and Proposition~\ref{prop:premium} (menus with a bundle
premium) (Section~\ref{sec:class}) give exact tests for one deterministic conditional menu against all truthful,
individually rational, possibly randomized menus whose allocation of each good is almost everywhere no larger.
Section~\ref{sec:reciprocal} derives necessary conditions that a deterministic auction would have to satisfy if
it were optimal among all auctions (Propositions~\ref{prop:lotterytest} to~\ref{prop:mixjump}, Theorems~\ref{thm:barrier},
\ref{thm:globalstep} and~\ref{thm:triples} and Corollary~\ref{cor:noonset}; Proposition~\ref{prop:unique}, used in
their proofs, concerns one bidder's conditional problem). Most
of these conditions also assume a bundle discount and prices at least the rival's values, which are not proved. The results from Section~\ref{sec:onset} on also rest on the
computer-assisted bound of Section~\ref{sec:forced}. They do not decide whether such an auction exists. Section~\ref{sec:phaseaudit} records the separate checks of these proofs and the arguments that
failed.

\paragraph{Necessary conditions at the boundary.} Sections~\ref{sec:boundary} to~\ref{sec:third-audit}
continue Section~\ref{sec:reciprocal}. They concern a hypothetical deterministic auction that attains the
unrestricted optimum, that is, earns at least as much as every randomized auction; we do not claim that such an
auction exists. Section~\ref{sec:boundary} assumes in addition that its prices are at least the rival's values
for the corresponding goods and bundle, and Section~\ref{sec:relax} asks which of these price assumptions can be
dropped. For such an auction, Theorem~\ref{thm:boundary} (Section~\ref{sec:boundary}) shows that the first
alternative of Theorem~\ref{thm:triples} is impossible and that the lowest essential single-good price is exactly
$1/2$; a separate discount assumption is not needed. For at least one bidder and one labelling of the goods, on
the strip where the rival's second value is below $L=(2-\sqrt2)/3$, the menus must switch to separate prices at
a threshold strictly between $5/6$ and $1$, and the other bidder's first single-good price equals this threshold
on a set of reports of positive area. The lower end $5/6$ rests on an exact integer certificate
(Proposition~\ref{prop:puretail}) that excludes an earlier switch; it is not a bound on the optimal revenue. The
theorem as a whole also uses the computer-assisted bound of Section~\ref{sec:forced}.
Section~\ref{sec:relax} shows that singleton dominance implies a bundle discount, allowing equality, in a
deterministic optimum (Proposition~\ref{prop:premium-contact}); this needs only optimality among deterministic
auctions. Assuming only a bundle discount, it gives further restrictions on asymmetric prices. Without either
assumption it proves a price floor of $15/32$ for symmetric bidders (Proposition~\ref{prop:symfloor}), and, for
symmetric bidders and, for asymmetric bidders when the lowest singleton price lies between $(4-\sqrt2)/6$ and
$1/\sqrt3$, it shows where that price can occur: strictly above it on the monopoly demand set, with the nearby
menus converging to the monopoly prices; its value is not determined. Section~\ref{sec:third-audit} records the
checks of these proofs and the questions that remain. Apart from
Propositions~\ref{prop:premium-contact} and~\ref{prop:diagonal-projection}, which need only optimality among
deterministic auctions, these results are necessary conditions on a hypothetical optimum: they do not show that the switch occurs in any optimum, and they do not decide whether lotteries are needed.
Theorem~\ref{thm:gone29} (Annex~\ref{ann:step}) later shows that a deterministic auction whose prices
are at least the rival's values cannot be optimal among all auctions. So no auction satisfies the
hypotheses of Theorem~\ref{thm:boundary}, or those of the results of Section~\ref{sec:reciprocal} that
assume these price comparisons; several of these results are steps in the proof of
Theorem~\ref{thm:gone29}. By Theorem~\ref{thm:gap29} the results above for symmetric bidders that assume
optimality among all auctions (Proposition~\ref{prop:symfloor}) also concern an auction that does not
exist.

\paragraph{Lotteries under bidder symmetry.} Annexes~\ref{ann:joint} to~\ref{ann:step} return to a deterministic
auction that would be optimal among all auctions. Theorem~\ref{thm:symmetricdominance} (Annex~\ref{ann:joint}):
if such an auction gives the two bidders the same canonical conditional price triples almost everywhere, then,
almost everywhere, its prices are at least the rival's values for the corresponding goods and bundle and its
bundle price is at most the sum of its two single-good prices. Theorem~\ref{thm:asymnarrow}
(Annex~\ref{ann:next}) reaches the same conclusion without symmetry for an auction that maximizes revenue among
deterministic auctions, provided that, for both bidders and almost every rival report $(t,r)$, the bundle price
is at least $t+r$ and each single-good price is at least the rival's value for that good whenever that value
exceeds $2/3$. Theorem~\ref{thm:gone29} (Annex~\ref{ann:step}) shows that a deterministic auction whose prices
are at least the rival's values for the corresponding goods and bundle cannot be optimal among all randomized
auctions; its proof excludes the common switch of Theorem~\ref{thm:allfour} (Annex~\ref{ann:joint}) and, through Theorem~\ref{thm:boundary}, rests on the computer-assisted Proposition~\ref{prop:puretail} and bound of Section~\ref{sec:forced}. Hence the
hypotheses of Theorem~\ref{thm:boundary} cannot hold. Theorem~\ref{thm:gap29}
(Annex~\ref{ann:step}) makes the conclusion quantitative: there are $\delta,\eta>0$ such that every auction $M$
with revenue at least $\OPT-\delta$ satisfies $C(M)+\min\{D_{\rm sym}(M),D_{\rm price}(M)\}\ge\eta$. Here $C(M)$
is the integrated allocation variance (the lottery cost) of Theorem~\ref{thm:detcomp}, $D_{\rm sym}(M)$
integrates the difference between the two bidders' normalized conditional utilities, and $D_{\rm price}(M)$
integrates the failures of the three price comparisons of Theorem~\ref{thm:asymproj}. The constants
$\delta,\eta$ are obtained by compactness and are not explicit. Every bidder-symmetric auction earning at least
$\OPT-\delta$, and in particular every bidder-symmetric optimal auction, gives some good with fractional
probability on a set of profiles of probability at least $\eta$ (by the step after Theorem~\ref{thm:detcomp}).
Deterministic auctions that treat the two bidders differently and attain the optimal revenue are not excluded.

\paragraph{The first change from monopoly pricing.} Annexes~\ref{ann:step} and~\ref{ann:new} study a deterministic
auction that is optimal among all auctions, if one exists, with no symmetry and no price assumption. Against rival reports
$(t,r)$ with a small second value, its menu is the monopoly menu $(A,A,b_*)$ of Section~\ref{sec:modelshort} for
$t$ below a threshold $M_{iX}$ that may depend on the bidder $i$ and on the order $X$ of the goods.
Theorem~\ref{thm:unconditional33} (Annex~\ref{ann:new}) shows that the four thresholds coincide and that their
common value $M$ is below $23/36$; Theorem~\ref{thm:threshold29} (Annex~\ref{ann:step}) adds $M\ge15/32$ when the
menus are discounted almost everywhere. Theorem~\ref{thm:rate33} estimates the prices just above $M$.

\paragraph{Prices under partial comparisons.} Several results keep some of the price comparisons; like those above, they concern a deterministic auction that is optimal among all auctions, if one exists. With only the
two high single-good comparisons (each single-good price at least the rival's value for that good when that value
exceeds $2/3$), Theorems~\ref{thm:nosum29} and~\ref{thm:half29} (Annex~\ref{ann:step}) show that, almost
everywhere, the bundle price is at least $b_*$, each upgrade from one good to both costs at least $L$, and every
single-good price is at least $1/2$; Theorem~\ref{thm:central29} describes the prices to first order near the
lowest bundle price. With discounted menus and a bundle price at least the sum of the rival's values,
Theorem~\ref{thm:min29} gives the floor $1/2$ for single-good prices, and Corollary~\ref{cor:finwidth33}
(Annex~\ref{ann:new}) shows that every single-good price exceeds the rival's value for that good minus $2/15$,
without symmetry or single-good comparisons. Annex~\ref{ann:gap} tests asymmetric price gaps under these and
further contact hypotheses; its Theorem~\ref{thm:reply37} classifies the ties between two deterministic optimal
replies to a fixed allocation of the rival.

\paragraph{Common prices and identification.} Annexes~\ref{ann:pivot} to~\ref{ann:edge} compare the two bidders'
menus. Theorem~\ref{thm:lowhigh42} (Annex~\ref{ann:pivot}): in a deterministic auction optimal among all auctions,
without price or symmetry assumptions, every single-good price is at least $1/2$ against almost every rival
report whose value for that good exceeds $2/3$. Theorem~\ref{thm:common42}: if such an auction has discounted
menus and bundle prices at least the sum of the rival's values, the two bidders cannot have the same bundle price
function. Theorem~\ref{thm:cuts42} gives an exact test for bundle prices at fixed single-good prices, and
Proposition~\ref{prop:fixedfailure42} gives fixed single-good prices at which requiring bundle prices at least the
sum of the rival's values strictly lowers the best revenue. Theorem~\ref{thm:one48} (Annex~\ref{ann:orbit}) holds
for all optimal auctions, randomized or not: two optimal auctions with the same marginal allocations of one good
to both bidders almost everywhere have the same marginal allocations of the other good and the same expected
payments. Among deterministic auctions that attain the optimal revenue, if any, the single-good price fields of both bidders
(Theorem~\ref{thm:axisunique48}), the upgrade price fields of both bidders (Theorem~\ref{thm:upgradeunique52},
Annex~\ref{ann:edge}), or any two of the four marginal allocation functions (Corollary~\ref{cor:two48}) determine
the allocations and expected payments up to null sets; in particular no such auction has both
single-good prices, or both upgrade prices, common to the two bidders. Theorem~\ref{thm:orbit48} excludes a
further kind of symmetry of such an auction, with arbitrary discounts and premiums, and
Theorem~\ref{thm:crossedge52} gives necessary conditions at both upper edges of the value square for such an
auction with discounted menus and a common bundle price. For one buyer under one specified supply constraint,
Annex~\ref{ann:edge} gives the optimal menu, with revenue $91/216$, and proves that it is unique
(Theorems~\ref{thm:quantile52} and~\ref{thm:projection52}).

\paragraph{The bundle floor without symmetry or dominance.} Annex~\ref{ann:research} gives necessary conditions on a
deterministic auction that attains the optimal revenue (whether one does is open), with a discount assumed only
where stated. Theorem~\ref{thm:lowfull58}: with
no price assumption, against almost every rival report $(t,r)$ with $t+r\le b_*$ the bundle price is at least
$b_*$; asymmetric menus and bundle premiums are allowed. Theorem~\ref{thm:frontier58} shows how the rival's
demand must extend to higher value sums. With discounted menus almost everywhere, Theorem~\ref{thm:restore58}
rules out an upward jump of the competing price schedule at $2/3$, and Theorem~\ref{thm:global58} shows that
the bundle price is at least $b_*$ against almost every rival report and that, for some $\rho>0$, a bundle price
below $b_*+\rho$ occurs only against rival reports with both values at most $2/3$ and with both single-good prices
at most $2/3$; Corollary~\ref{cor:central58} gives the first-order behavior of the prices near this floor.
Neither needs single-good comparisons or bundle prices at least the sum of the rival's values.
Section~\ref{sec:triangle58} gives a local optimality certificate against lotteries for the bundle rule on an
upper triangle, conditional on zero boundary utility, which is not shown to hold, and shows that this rule cannot
reach width one half (Proposition~\ref{prop:cornerbound58r}).

\paragraph{What remains open.} The supremum of revenue over deterministic auctions is attained
(Theorem~\ref{thm:detcomp}); whether it equals the optimal revenue is open. Theorem~\ref{thm:gap29} shows that
deterministic auctions that treat the bidders symmetrically earn strictly less than the optimum, but a
deterministic auction that treats them differently and attains the optimal revenue is not excluded. No globally
maximizing pair of menus is known; the solution of Annex~\ref{ann:edge} concerns one buyer under one specified
supply constraint. The conditional bound $\Delta<2/15$ of
Corollary~\ref{cor:finwidth33} has not been reduced to zero in general. Section~\ref{sec:how} lists the open
questions in full.

For the randomization question, start with Theorem~\ref{thm:detcomp} (Annex~\ref{ann:structure}) and
Theorems~\ref{thm:gone29} and~\ref{thm:gap29} (Annex~\ref{ann:step}).

\paragraph{Plan of the paper.} Section~\ref{sec:modelshort} states the model, Section~\ref{sec:related} the
related work, and Section~\ref{sec:how} how this work was carried out, what remains open, the limits, the
programs and the changes between versions. The proofs and all further results are in the annexes, which follow
the references:

\begin{center}\small
\begin{tabular}{@{}llr@{}}
\toprule
Annex & Content & Page\\
\midrule
\ref{ann:model} & The model in full, the rational numbers and the two transfers, the exact auction & \pageref{ann:model}\\
\ref{ann:lower} & The deterministic lower bound and the gain from changing reciprocal prices & \pageref{ann:lower}\\
\ref{ann:upper} & The upper certificate & \pageref{ann:upper}\\
\ref{ann:sources} & Related work: the dated source table & \pageref{ann:sources}\\
\ref{ann:structure} & Structural results: attainment, restrictions, price measures, reciprocal constraints & \pageref{ann:structure}\\
\ref{ann:boundary} & The boundary cases and which price assumptions can be removed & \pageref{ann:boundary}\\
\ref{ann:joint} & Simultaneous menu changes and the remaining switch & \pageref{ann:joint}\\
\ref{ann:next} & Joint changes across a common switch; asymmetric prices & \pageref{ann:next}\\
\ref{ann:step} & Excluding the common switch; randomization under bidder symmetry & \pageref{ann:step}\\
\ref{ann:new} & Reciprocal thresholds and unequal first prices & \pageref{ann:new}\\
\ref{ann:gap} & Asymmetric price gaps & \pageref{ann:gap}\\
\ref{ann:pivot} & Common bundle prices and prices without symmetry & \pageref{ann:pivot}\\
\ref{ann:orbit} & What one good tells about the other & \pageref{ann:orbit}\\
\ref{ann:edge} & One known allocation, the upper edges and an exact conditional solution & \pageref{ann:edge}\\
\ref{ann:research} & Price restrictions without symmetry or dominance & \pageref{ann:research}\\
\ref{sec:fang-independent} & Fang's benchmark and an independent revenue enclosure & \pageref{sec:fang-independent}\\
\ref{sec:audit} & Proof audit and replication boundaries & \pageref{sec:audit}\\
\ref{ann:status} & Status of every result & \pageref{ann:status}\\
\bottomrule
\end{tabular}
\end{center}

\noindent Annexes~\ref{ann:model} to~\ref{ann:boundary} hold Sections~2 to~20 of version~1.2, and
Annexes~\ref{sec:fang-independent} and~\ref{sec:audit} its two appendices; Section~\ref{sec:how} gives the
correspondence. Annexes~\ref{ann:structure} to~\ref{ann:research} each end with an audit of their proofs.

\section{The model}\label{sec:modelshort}
Two bidders $i=1,2$ compete for two goods. Bidder $i$ has values $v_i\in D=[0,1]^2$ for the two goods and is
additive: both goods together are worth the sum of the two values. The four values are independent and uniform
on $[0,1]$. An auction asks each bidder for a report in $D$. Against a rival report $z$, a bidder with report $v$
receives good $j$ with probability $x_{ij}(v,z)$ and pays $p_i(v,z)$ in expectation. The seller may keep a good,
so the allocations satisfy only $x_{1j}(v,z)+x_{2j}(z,v)\le1$. The expected utility is
$u_i(v,z)=v\cdot x_i(v,z)-p_i(v,z)$. Dominant-strategy incentive compatibility (DSIC) requires
$u_i(v,z)\ge v\cdot x_i(r,z)-p_i(r,z)$ for all $v$, $r$ and $z$: truth telling is optimal against every rival
report, with only the auction's own lottery averaged. Individual rationality requires $u_i(v,z)\ge0$. The revenue
is the expected sum of the two payments, and $\OPT$ is its supremum over all Lebesgue-measurable, possibly
randomized auctions with these properties. Annex~\ref{ann:model} states the class precisely, normalizes the
payments and realizes the expected allocations by a lottery with nonnegative payments and nonnegative utility in
each outcome. An auction is deterministic if every allocation is $0$ or $1$.

Against a fixed rival report $z=(t,r)$, a deterministic auction offers bidder $i$ a menu: the first good at the
price $P_i(t,r)$, the second at $B_i(t,r)$ and both at $C_i(t,r)$; the annexes use canonical versions of these
prices, defined up to null sets. The menu has a bundle discount if $C_i\le P_i+B_i$ (equality allowed) and a
bundle premium otherwise. The prices dominate the rival's values (price dominance) if $P_i\ge t$, $B_i\ge r$ and
$C_i\ge t+r$. Three numbers recur:
\[
 A=2/3,\qquad L=(2-\sqrt2)/3,\qquad b_*=A+L=(4-\sqrt2)/3 .
\]
For one bidder alone, the optimal menu sells each good at $A$ and both goods at $b_*$ (Daskalakis, Deckelbaum
and Tzamos 2017, Example~1); we call $(A,A,b_*)$ the monopoly menu.

\section{Related work}\label{sec:related}
\paragraph{Comparison.} The construction of Fang (2026), whose revenue Fang encloses in
$[0.876514341,\allowbreak 0.876514356]$, earns $0.8765143484197\ldots$ by our independent integration
(Annex~\ref{sec:fang-independent}). The new menu changes the
prices and removes the lottery and reserve transformation. Butler's finer
Track 2 certificate (Butler, 2026) gives $0.8817556131$ from a lowest-order Raviart--Thomas flux on a
ten-by-ten grid of each bidder's own-value square. We use a different field on a finer grid and average its decreasing
segments before enforcing both bidders' monotonicity. The exact proof is independent of both numerical certificates.
Jiang, Parkes and Wang (2026) use the same grid linear programs. They prove that their optima do not increase
under refinement (their Theorem~7) and lift grid duals to a continuous upper bound (their Theorem~12; $0.8919$
on a $50\times50$ grid). They give no lower-side transfer and no matching auction.
The extra steps are a reverse transfer preserving \emph{exact}
incentives, simultaneous convergence of selected grid rules, and a repair
that works even on exceptional rival slices. No priority claim is made.

The lower bound changes the menu construction of Fang (2026), whose auction and revenue
enclosure are the starting point of Section~\ref{sec:lower}; the upper certificate combines the radial score
and stream idea of Fang (2026), the rectangular flux representation of Butler (2026) and monotonicity along
value lines. Jiang, Parkes and Wang (2026) use the same grid linear programs, prove that their optima do not
increase under refinement and lift grid duals to a continuous upper bound; the transfer to all reports and the
attaining auction are not in their work. The screening and field methods draw on Rochet (1987) and
Giannakopoulos and Koutsoupias (2018). The author's earlier text (Atashbar, 2026a) shows that Bayesian auctions
earn strictly more than DSIC auctions in this model, with a DSIC upper bound below $0.884476380$; with the
upper bound of Section~\ref{sec:boththreshold} the Bayesian advantage exceeds $0.0156825703028$
(Annex~\ref{sec:audit}). The monopoly calculation of Section~\ref{sec:lowmenus} uses a symmetric version
of the conditional field of Fang (2026), and Theorem~\ref{thm:help} reuses the rounded scores of
Section~\ref{sec:field}. The optimality of the menu of Section~\ref{sec:lowmenus} for one bidder is shown
in Daskalakis, Deckelbaum and Tzamos (2017, Example~1); existence of a deterministic optimum and measure-valued
duals with attainment were known for one buyer (Hart and Nisan 2026; Daskalakis, Deckelbaum and Tzamos 2017;
Kleiner and Manelli 2019), and strong duality for several bidders under Bayesian incentive compatibility
(Kolesnikov, Sandomirskiy, Tsyvinski and Zimin 2022).
On the pure strip of Section~\ref{sec:boundary} the menus $(t,1/2,t+1/2)$ are those of separate
second-price auctions with reserve $1/2$, the benchmark $R^S$ of Yin (2026, Section~2), which is not optimal
among dominant-strategy auctions by Theorem~2 of Yin (2026). For a single buyer a bundle discount is not
without loss of generality (Hart and Reny 2015, Example~1), while for two independent uniform goods the
single-buyer optimum is deterministic with a bundle discount (Daskalakis, Deckelbaum and Tzamos 2017,
Section~5.1, Example~1); the explicit two-bidder mechanisms of Fang (2026) and of Okada and Mikami (2026)
also have bundle discounts, and Proposition~\ref{prop:premium-contact} concerns the conditional menus of a
two-bidder deterministic optimum.
Section~\ref{sec:lit} records the other related work and its scope.
For the questions of Annexes~\ref{ann:joint} to~\ref{ann:research}, earlier work determines the Bayesian optimum
and a strict gap between Bayesian and dominant-strategy revenue (Yin 2026; Atashbar 2026a), and the optimal
auction for shifted uniform values, under compulsory sale and for two-point values (Okada and Mikami 2026; Liu,
Liu and Wang 2026). None of it decides the questions of these annexes for the present model.
Annex~\ref{ann:sources} gives the dated source table and shows where the hypotheses of these works matter.

\section{How this work was carried out}\label{sec:how}

{\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems,
\mbox{Astra~6.3} (OpenAI) and \mbox{Claude Fable~5.2} (Anthropic), along with his own AI modeling tool,
Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under
the author's direction and step-by-step guidance. The author chose the problem, directed the work at each
stage, decided which results to pursue and set the standards of verification. Under that direction
the results, their proofs, the programs and the first version of the text were obtained with Astra; separate
checks, made with \mbox{Claude Fable~5.2}, went through the proofs, reran the programs of the repository that need no compiler and no third-party
code, recomputed the two bounds and the exact integers of the structural sections with separately written programs
and compared the cited results with their sources, and led to corrections. In version~1.0: credit to Jiang, Parkes and Wang (2026) for the grid linear programs, their
monotonicity under refinement and their upper bound was added; the opening claim was restated as the existence
of an optimal auction with a limit construction; the class of auctions was named in Theorem~\ref{thm:main};
the stopping rule for the revenue is called effective in principle only; and statements on other work were
corrected against the sources. In version~1.1: the single-buyer and Bayesian results that the new sections
extend were credited; the rounding rule of the exclusion computation of Section~\ref{sec:forced} was stated as
the programs apply it; the step from the lottery cost to the measure of the profiles with lotteries was added
after Theorem~\ref{thm:detcomp}; one step in the proof of Theorem~\ref{thm:triples} was completed; the
hypotheses of the results of Section~\ref{sec:reciprocal} were stated in full; the sequences of regular
menus used in its limits were defined precisely; the converse in Corollary~\ref{cor:zeroprofitprices} was stated with the covering
inequalities it needs; and two wordings of version~1.0
were corrected (Sections~\ref{sec:patch} and~\ref{sec:obstruction}). In version~1.2:
the hypothesis that a deterministic auction attains the optimum among all auctions was written into the summaries and into the statements that need it; the conclusions of Theorem~\ref{thm:boundary} were stated for at least one bidder and one labelling of the goods; the separate-tail result was made a numbered proposition; one sentence was added to the proof of Theorem~\ref{thm:boundary}; the inequality certified in Proposition~\ref{prop:puretail} was stated in full; the propositions that hold for every best deterministic auction were separated from those that assume a deterministic optimum among all auctions; and the single-buyer results on bundle discounts and premiums and the benchmark of Yin (2026) were
credited. In version~1.3: the hypothesis that a deterministic auction attains the unrestricted optimum, and where it is used that its menus are discounted, was written into several statements and summary sentences of Annexes~\ref{ann:gap} to~\ref{ann:research}; one summary sentence of Annex~\ref{ann:joint} that named price dominance where discounted menus are assumed was corrected; one number in the proof of Lemma~\ref{lem:lowatom33} was corrected (the subtraction starts from the score bound $0.877964$; the conclusion is unchanged); one step of the proof of Theorem~\ref{thm:exactedge58} was rewritten (the inequality on the second set follows by exchanging the two menus); missing reasons, a definition and corrected references were added in other proofs; and the description of what each program checks was made exact.

 The author has read the statements of the results and
followed the overall structure of the proofs, but has not checked every argument line by line. The
line-by-line verification was delegated to a second AI system, \mbox{Claude Fable~5.2}, which checked the
arguments in separate readings and corrected them where needed. The author is responsible for the content
and for any errors. The results have not yet been peer reviewed.\par}

{\setlength{\emergencystretch}{8em}

\textbf{Status of the results:} Annex~\ref{ann:status} lists every numbered statement and the main results that
carry no number, with its status (proved, proved given stated hypotheses, computer-assisted, or a record of
checks) and how it was checked. The numbered statements keep the numbering of the earlier versions; the statements
of Annexes~\ref{ann:joint} to~\ref{ann:research}, new in version~1.3, continue the same counter, from
Theorem~\ref{thm:symmetricdominance} to Proposition~\ref{prop:cornerbound58r}, so no statement of versions~1.0 to~1.2 changed its number. Most
results of Annexes~\ref{ann:structure} to~\ref{ann:research} are necessary conditions or identification results
proved under the hypotheses named in each statement. For the statements new in version~1.3: each of
Annexes~\ref{ann:joint} to~\ref{ann:research} was read once, line by line, with AI assistance under the author's
direction, by a reader who had not written it, with exact recomputation of the algebra, integrals and constants
where a step was not immediate. At every perturbation the reading checked incentive compatibility and individual
rationality for both bidders, that lottery rows are probabilities and that each good is supplied at most once.
Every numbered statement was read line by line, except the few parts named in Annex~\ref{ann:status}, which were
read in outline. A result used from another annex was checked at the place of use by its statement and
hypotheses; its proof was read with its own annex (for Annexes~\ref{ann:model} to~\ref{ann:boundary}, in the readings of versions~1.0 to~1.2). The reading found no error that changes a statement; the
repairs are listed in the account of version~1.3 above. All 26 programs of these annexes were read and run again from a
copy (CPython~3.11.0, NumPy~2.4.2, SymPy~1.14.0); every output equals the stored output except the first line of
two outputs, which prints the interpreter version. The search code in \prog{code/new/search/} was not run. The
programs check arithmetic on frozen inputs; they do not check the proofs. There is no formal verification of
these annexes, and they have not been peer reviewed.

\textbf{What remains open:} The paper gives no effective stopping rule for the limits that define the
allocation at an arbitrary report, and no closed form for the optimal allocation and prices; the worst-case
grid sizes in Theorem~\ref{thm:main} are too large for direct computation. A finite formula for the optimal
conditional menus and a practical rate for recovering the optimal actions are open. We do not know whether the supremum of revenue over deterministic auctions, which is attained, equals the optimal revenue; by Theorem~\ref{thm:detcomp} this is the question
whether some optimal auction has zero lottery cost $C$, and the randomization alternative of that theorem holds
only if the two revenues differ. No explicit optimal auction, payment schedule or matching dual witness is
known; the selected optimizer of Corollary~\ref{cor:unique} need not be the only optimal auction, uniqueness is
not known, and every statement about all optimal auctions needs its own argument. All results of
Sections~\ref{sec:reciprocal}, \ref{sec:boundary} and~\ref{sec:relax} are necessary conditions on a
deterministic auction that is optimal among all auctions, whose existence is open, except
Propositions~\ref{prop:premium-contact} and~\ref{prop:diagonal-projection}, which need only optimality among
deterministic auctions; the supremum of revenue over deterministic auctions is attained (Theorem~\ref{thm:detcomp}), so
Proposition~\ref{prop:premium-contact} applies to it, while the bidder symmetry assumed in
Proposition~\ref{prop:diagonal-projection} is not known for it. The terminal switch at a threshold $T\in(5/6,1)$ in Theorem~\ref{thm:boundary} is a necessary
condition only; by Theorem~\ref{thm:gone29} its hypotheses cannot hold. Price dominance (zero diagonal utility) fails in every deterministic auction that attains the unrestricted optimum, if one exists: price dominance almost everywhere is the price hypothesis of Theorem~\ref{thm:boundary}, which Theorem~\ref{thm:gone29} excludes, so such an auction gives some bidder strictly positive utility when its report equals the rival's report, for rival reports in a set of positive area; by Theorem~\ref{thm:gap29} it treats the bidders differently. In an auction optimal among deterministic auctions the discount follows from singleton dominance (Proposition~\ref{prop:premium-contact}); Proposition~\ref{prop:diagonal-projection} gives only an inequality. The bound $15/32$ of Proposition~\ref{prop:symfloor} and the value $1/2$ of Theorem~\ref{thm:boundary} concern auctions that, by Theorems~\ref{thm:gap29} and~\ref{thm:gone29}, do not exist. Whether an auction optimal among deterministic auctions has bundle premiums is open; by Proposition~\ref{prop:premium-contact} this is the question whether both bidders
gain from their singleton options for the same good on a set of profiles of positive measure. Without a discount
and without symmetry, where the lowest singleton price can occur (Section~\ref{sec:swap-onset}) is shown only
for $(4-\sqrt2)/6\le m<1/\sqrt3$. The asymmetric restrictions of Sections~\ref{sec:asymcontact}
to~\ref{sec:asymendpoint} all assume a discount; the exchange excludes contacts only at continuity points with
both widths in $(0,m)$, and Proposition~\ref{prop:asymminimum} gives only an inequality. Symmetric averaging
does not preserve determinism. For an explicit optimum, the conditional maximizations and the joint capacity
equalities of Theorem~\ref{thm:measuredual} remain to be solved by one admissible pair of menus and prices. The optimal revenue is known only to lie between the two bounds of the
introduction, an interval of width below $0.000942$. The relaxations behind the upper bound drop the incentive
constraints that link the two goods, and Section~\ref{sec:diagnostic} shows that the pointwise maximizer of the scores is not incentive compatible. Annexes~\ref{ann:joint} to~\ref{ann:research} narrow these questions. Theorem~\ref{thm:gap29} shows that every
optimal auction that treats the bidders symmetrically randomizes, but a deterministic auction that treats them
differently and attains the optimal revenue is not excluded, and whether the supremum of revenue over
deterministic auctions, which is attained, equals the optimal revenue remains open. No globally maximizing pair
of menus is known; the solution of Annex~\ref{ann:edge} concerns one buyer under one specified supply
constraint. The
conditional bound $\Delta<2/15$ of Corollary~\ref{cor:finwidth33} has not been reduced to zero in general. The
audit sections of Annexes~\ref{ann:joint} to~\ref{ann:research} list the arguments that fail and the steps that
remain.

\textbf{Limits:} The results concern two additive bidders, two goods and four independent values uniform on
$[0,1]$, with withholding allowed, incentives that average only the mechanism's lottery, and nonnegative
payments with nonnegative truthful utility in each realized outcome. Universal truthfulness conditional on
the random seed is not asserted. The auction of Theorem~\ref{thm:main} is a mathematical rule defined by
limits; it is not a practical procedure. The lower bound is the revenue of one family of deterministic menus
and the upper bound rests on one stored integer array; both are exact computations by the programs of the
repository. The replays of Annex~\ref{sec:audit} rely in part on the analytic inequalities and programs of
the cited authors, and no Lean build was run. The structural results of Sections~\ref{sec:detproof}
to~\ref{sec:reciprocal} concern this model only. Theorem~\ref{thm:class} and Proposition~\ref{prop:premium}
compare one conditional menu with menus that only lower its allocations, and most results of
Section~\ref{sec:reciprocal} assume a deterministic auction that attains the unrestricted optimum, with discounted menus and prices at least the rival's values for the corresponding goods and bundle; by Theorem~\ref{thm:gone29} no such auction exists; every result of that section except Proposition~\ref{prop:unique}, which concerns one bidder's
conditional problem, assumes such an auction.
The results of Section~\ref{sec:reciprocal} from the bound $m<A$ onwards rest on the computer-assisted bound of
Section~\ref{sec:forced}. The deterministic variation of Section~\ref{sec:detvariation} excludes one proposed
price schedule even within deterministic auctions, and the lottery variation excludes it among all auctions;
they say nothing about the sign of the
difference between the optimal revenue and the supremum of revenue over deterministic auctions, and neither does the example of
Section~\ref{sec:conditional}, whose revenues are conditional on one opponent. Theorem~\ref{thm:help} and the
localized sale constraint rest on exact integer computations with the stored array \prog{code/upper/stream.z}.
The checks of Section~\ref{sec:phaseaudit} are internal; they are not an external referee report or a proof
checked by a theorem prover. The results of Sections~\ref{sec:boundary} and~\ref{sec:relax} are necessary
conditions under the stated hypotheses; except for Propositions~\ref{prop:premium-contact}
and~\ref{prop:diagonal-projection} they concern a deterministic auction optimal among all auctions, which is
not known to exist. The certificate of
Proposition~\ref{prop:puretail} is computer-assisted (two integer checkers on one witness); it excludes an
early switch to separate menus only and is not a bound on the optimal revenue. The checks of
Section~\ref{sec:third-audit} are internal as well. The results of Annexes~\ref{ann:joint} to~\ref{ann:research} concern this model only. Most of them are
necessary conditions on a deterministic auction that is optimal among all auctions, which is not known to exist;
Theorems~\ref{thm:one48} and~\ref{thm:independent52} concern all optimal auctions, and
Theorems~\ref{thm:quantile52} and~\ref{thm:projection52} one buyer under a given supply constraint. Their exact arithmetic
is computer-assisted; the programs check arithmetic, not the incentive, measure and limiting arguments, which are
in the text. The certificate of Annex~\ref{ann:new} is valid only against a hypothesized range of thresholds and
does not estimate the optimal revenue. The checks recorded in the audit sections of these annexes are internal.

{\sloppy\textbf{Programs and saved outputs:} The programs are in the folder \prog{code/} of
\url{https://github.com/tatashbar/revenue-optimal-dsic-auction-two-bidders-two-items}, in the subfolders
\prog{grid/}, \prog{lower/}, \prog{upper/}, \prog{audit/}, \prog{fang/} and \prog{butler/}. The command
\texttt{sh}~\prog{verify.sh}, run inside \prog{code/}, checks the small grid certificates, evaluates the finite
transfer, recomputes the deterministic revenues, tests nonlocal deviations, recomputes the three upper
certificates, compares the two path recursions, tests small arrays by enumeration and runs the separate
integration of Fang's auction; \texttt{sh}~\prog{verify.sh full} adds a second exact integration of the
interpolated menu, further field checks, the reconstruction of Butler's certificate and the checks of the
author's earlier Bayesian certificates. The default run needs Python~3 with its standard library and a C++17
compiler (\texttt{g++}), which builds the two recursions \prog{upper/path.cpp} and \prog{upper/path-audit.cpp}
as shared libraries; the full run also needs numpy, sympy and mpmath (\prog{requirements.txt}); scipy is used
only by the optional search scripts, which propose parameters and are not part of any proof. The captured
output of a complete run on CPython~3.12 is in \prog{code/replay.txt}, and \prog{code/SHA256SUMS} lists the
digests of the files. Two steps execute third-party code: the default run calls \prog{fang/audit.py}, which
imports a program of Fang's repository snapshot in \prog{fang/fangrepo/} to compare menus, and the full run
calls \prog{butler/reconstruct.py}, which imports Butler's checker \prog{butler/verify_all_certificates.py}.
The folder \prog{fang/fangrepo/} is an unchanged copy of Fang's repository at commit \texttt{fb8a122} (text and
data under CC BY 4.0, Python files under the MIT License), and \prog{butler/} holds Butler's certificate,
checker and Lean project under the MIT License; \prog{butler/atashbar/} holds files of the author's earlier
repository. \prog{THIRD_PARTY.md} and the two \prog{NOTICE.md} files name the sources. The programs of the
structural results are in \prog{code/phase/} (\prog{passive.py}, \prog{passive_independent.py} and
\prog{forced.py}) and \prog{code/lower/check_lottery.py}; the command \texttt{sh}~\prog{verify-structural.sh},
run inside \prog{code/}, recomputes $R_{\rm det}$, checks the lottery variation of Section~\ref{sec:lotgain},
computes the exclusion bound of Theorem~\ref{thm:help} in two ways and the localized sale test. The first four
Python steps need only the Python standard library; \prog{phase/passive_independent.py} needs NumPy. They
import nothing from \prog{fang/fangrepo/} or \prog{butler/}. \prog{lower/check_lottery.py} imports the
package's module \prog{profile}, a name the Python standard library also uses, so it must be run from inside
\prog{lower/} and without Python's isolated mode (\texttt{-I}, \texttt{-P} or \texttt{PYTHONSAFEPATH});
\prog{verify-structural.sh} does this. The reference output, with the exclusion bound
$2471232742860947496173/2817928042905600000000$ and the deleted score saving $851475717617948881703$, is in
\prog{code/structural-replay.txt}. The programs of Sections~\ref{sec:boundary} and~\ref{sec:relax} are in
\prog{code/boundary/}: \prog{constants.py} checks the rational constants and the two discriminants,
\prog{pure.py} and \prog{pure_audit.py} evaluate the certificate of Proposition~\ref{prop:puretail} in two
ways from the witness \prog{pure.z} (9,241,307 bytes: two streams of $35\cdot35\cdot36\cdot36$ signed
32-bit little-endian integers, compressed by zlib). The command \texttt{sh}~\prog{verify-boundary.sh}, run
inside \prog{code/}, runs the three programs; they need Python~3 with its standard library only and import
nothing from \prog{fang/fangrepo/} or \prog{butler/}. The reference output is in
\prog{code/boundary-replay.txt}. The programs of Annexes~\ref{ann:joint} to~\ref{ann:research} are in \prog{code/joint/}, \prog{code/next/},
\prog{code/step/}, \prog{code/new/}, \prog{code/gap/}, \prog{code/pivot/}, \prog{code/orbit/}, \prog{code/edge/}
and \prog{code/research/}. Run inside \prog{code/}: \texttt{sh}~\prog{verify-joint.sh} (Annex~\ref{ann:joint}),
\texttt{sh}~\prog{verify-next.sh} (Annex~\ref{ann:next}), \texttt{sh}~\prog{verify-step.sh}
(Annex~\ref{ann:step}), \texttt{sh}~\prog{verify-contacts.sh} (Annex~\ref{ann:new}),
\texttt{sh}~\prog{verify-variation.sh} (Annex~\ref{ann:gap}), \texttt{sh}~\prog{verify-prices.sh}
(Annex~\ref{ann:pivot}), \texttt{python3 -B}~\prog{orbit/check.py} (Annex~\ref{ann:orbit}),
\texttt{python3 -B}~\prog{edge/check.py} (Annex~\ref{ann:edge}) and \texttt{sh}~\prog{research/check.sh}
(Annex~\ref{ann:research}). The reference outputs are \prog{joint-replay.txt}, \prog{next-replay.txt},
\prog{step-replay.txt}, \prog{contacts-replay.txt}, \prog{variation-replay.txt}, \prog{prices-replay.txt},
\prog{orbit/replay.txt}, \prog{edge/replay.txt} and \prog{research/replay.txt} in \prog{code/}. Most of these
programs need only the Python standard library; \prog{new/audit.py}, \prog{gap/bans_audit.py} and
\prog{step/audit_threshold.py} need NumPy, and \prog{orbit/check.py}, \prog{edge/check.py} and
\prog{research/exact.py} need SymPy (the recorded runs used CPython~3.12.16, NumPy~2.3.5 and SymPy~1.14.0, with
assertions enabled). Several of them reuse the stored array \prog{upper/stream.z} and the integer routines of
\prog{upper/}; the streams \prog{new/newfield.z} and \prog{new/prices.z} are the inputs of the certificate of
Annex~\ref{ann:new}. The folder \prog{new/search/} holds the optional search code (C++ and SciPy) that proposed
these streams; no check uses it. None of these programs imports code from \prog{fang/fangrepo/} or
\prog{butler/}.\par}

\textbf{Earlier work:} Section~\ref{sec:related} describes the earlier work that this paper uses, extends or
restates, and the author's earlier text (Atashbar 2026a) on which it builds; Annex~\ref{ann:sources} gives the
dated source table.

\textbf{Changes from version 1.0:} Version~1.1 adds Sections~\ref{sec:detproof} to~\ref{sec:phaseaudit}:
deterministic attainment and the need for lotteries, restrictions on every optimal auction, attained price
measures, two strict improvements of the menu of Section~\ref{sec:profile}, tests for conditional menus,
constraints on deterministic prices under stated hypotheses, and an audit of these proofs; sentences that
called the lower-bound menu not claimed optimal or that listed now settled questions as open were updated, and
the paragraph of Annex~\ref{sec:audit} on what remained beyond the exact answer was removed. Two wordings
were corrected: the twenty-digit lower bounds for $\widehat R$ and $R_{\rm new}$ in Section~\ref{sec:patch} now
use only digits that follow from the printed bounds on $R_{\rm det}$, and the example of
Section~\ref{sec:obstruction} states the base prices exactly. The new sections credit the single-buyer and
Bayesian results they extend; seven references were added. No other result changed.

\textbf{Changes from version 1.1:} Version~1.2 adds Sections~\ref{sec:boundary} to~\ref{sec:third-audit}:
Theorem~\ref{thm:boundary}, Propositions~\ref{prop:lowerjump} to~\ref{prop:puretail} and~\ref{prop:cliff} and
Lemma~\ref{lem:wide} on the boundary cases of Theorem~\ref{thm:triples}, Propositions~\ref{prop:premium-contact}
to~\ref{prop:asymendpoint} on which price assumptions can be removed, equations~\eqref{eq:pressurepre}
to~\eqref{eq:exchange2}, and an audit of these proofs, with the integer certificate of
Proposition~\ref{prop:puretail} and its programs. In the abstract one sentence on these results was added, and
the clause that each bidder must sometimes gain and sometimes lose when the rival's values rise was moved out of
the abstract (it remains in the introduction). The statements continue the numbering of version~1.1; no
statement, equation, section or appendix of versions~1.0 and~1.1 was renumbered, and this section
became Section~21. In Section~\ref{sec:phaseaudit} two sentences were reworded to point to the new sections
(the heading of its first paragraph and the sentence on the continuous approach to the minimum), and a pointer to
Proposition~\ref{prop:premium-contact} was added. In the introduction and in this section the plan of the paper,
the reading guide, the list of open questions, the limits, the programs and the earlier work were extended. No
other sentence of version~1.1 changed, and no result of versions~1.0 and~1.1 changed.

\textbf{Changes from version 1.2:} Version~1.3 adds Annexes~\ref{ann:joint} to~\ref{ann:research}, from
Theorem~\ref{thm:symmetricdominance} to Proposition~\ref{prop:cornerbound58r}: necessary conditions on deterministic auctions that attain the
optimal revenue, with and without bidder symmetry and price dominance, the exclusion of such an auction with price
dominance (Theorem~\ref{thm:gone29}) and a strict revenue gap for deterministic auctions that treat the bidders
symmetrically (Theorem~\ref{thm:gap29}), results on prices without symmetry or price assumptions, on asymmetric
price gaps, on common prices and identification of optimal auctions, the optimal menu of one buyer under one
specified supply constraint, and the bundle floor of
Theorems~\ref{thm:lowfull58} and~\ref{thm:global58}, each with an audit of its proofs and with its programs. The
main text was shortened: it now holds the introduction, a short statement of the model, a short section on
related work, this section and the references. The sections and appendices of version~1.2 were moved into
annexes after the references, their sections one level lower, with no change of content except cross-references
(``Appendix'' became ``Annex''), one sentence added to the introduction (on Theorem~\ref{thm:gone29}), one
to Section~\ref{sec:lit} (on earlier work) and one paragraph at the start of Annex~\ref{ann:boundary} (on what
Theorem~\ref{thm:gone29} settles); the comparison with earlier certificates moved from the introduction
to Section~\ref{sec:related}, the paragraph on earlier work from this section to Section~\ref{sec:related}, and
the list of statuses to Annex~\ref{ann:status} (table below).
No statement or equation of versions~1.0 to~1.2 was renumbered; section numbers changed. In the abstract two
sentences on the new results were added, the sentence on the switch at a threshold between $5/6$ and $1$ was
removed because Theorem~\ref{thm:gone29} shows that its hypotheses cannot hold, the sentence on low rival reports
and affine maximizers was removed (both results remain in the introduction), one sentence was shortened, and
``a best deterministic auction exists'' became ``the supremum of revenue over deterministic auctions is
attained''. In
the list of open questions the sentence on the terminal switch was updated in the same way, and seven further sentences of version~1.2 in the list of open questions and the limits were reworded (``best deterministic'' became ``the supremum of revenue over deterministic auctions'' or ``optimal among deterministic auctions'', ``a deterministic optimum'' became ``a deterministic auction that attains the unrestricted optimum'', and the clause on symmetric bidders without a discount became a pointer to Theorem~\ref{thm:gap29}), and the sentence on singleton dominance was rewritten. No result of
versions~1.0 to~1.2 changed.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Version 1.2 & Version 1.3\\
\midrule
Section 1 (Introduction) & Section~\ref{sec:intro}, shortened; the comparison moved to Section~\ref{sec:related}\\
Sections 2 to 4 & Annex~\ref{ann:model}, Sections~\ref{sec:model} to~\ref{sec:rule}\\
Sections 5 and 6 & Annex~\ref{ann:lower}, Sections~\ref{sec:lower} and~\ref{sec:patch}\\
Section 7 & Annex~\ref{ann:upper}, Section~\ref{sec:field}\\
Section 8 (Related work) & Annex~\ref{ann:sources}, Section~\ref{sec:lit}; new short Section~\ref{sec:related}\\
Sections 9 to 17 & Annex~\ref{ann:structure}, Sections~\ref{sec:detproof} to~\ref{sec:phaseaudit}\\
Sections 18 to 20 & Annex~\ref{ann:boundary}, Sections~\ref{sec:boundary} to~\ref{sec:third-audit}\\
Appendix A & Annex~\ref{sec:fang-independent}\\
Appendix B & Annex~\ref{sec:audit}\\
Section 21 (How this work was carried out) & Section~\ref{sec:how}; the status list in Annex~\ref{ann:status}\\
not in version 1.2 & Section~\ref{sec:modelshort}; Annexes~\ref{ann:joint} to~\ref{ann:research}\\
\bottomrule
\end{tabular}
\end{center}

\textbf{Changes from version 1.3:} Version~1.4 adds a footnote to the title on the first page; it cites a later text that builds on this one and treats any finite numbers of bidders and goods. Nothing else changed.

}

{\sloppy}

\clearpage
\appendix
\makeatletter\renewcommand{\@seccntformat}[1]{\ifnum\pdfstrcmp{#1}{section}=0 Annex~\fi\csname the#1\endcsname\quad}\makeatother
\section{The model, the rational numbers and the exact auction}\label{ann:model}
\subsection{Incentives, transfers and lotteries}\label{sec:model}
Let $D=[0,1]^2$. Write $v$ for own type, $z$ for rival report and
$r$ for an alternative report. Each bidder's arguments are in this order,
even when evaluating both bidders at a common profile. The utility
$u_i(v,z)=v\cdot x_i(v,z)-p_i(v,z)$ satisfies precisely
\begin{equation}\label{eq:support}
 u_i(v,z)\ \ge\ u_i(r,z)+(v-r)\cdot x_i(r,z).
\end{equation}
Indeed the right side is the utility from reporting $r$. For fixed $z$,
$u_i$ is the supremum of the report planes, with equality at the truthful
plane. Thus it is convex, nondecreasing, and $1$-Lipschitz in each
coordinate, with $x_i$ a relative subgradient even on the edges.
Conversely these support inequalities with the payment identity give
every deviation comparison. Summing them around a cycle eliminates the
utilities. In particular
$(v-r)\cdot(x_i(v,z)-x_i(r,z))\ge0$. We will use the full comparisons,
including nonlocal ones. See also Rochet (1987).

\paragraph{Normalization without a transfer restriction.}
Start with finite expected payments of either sign. Individual rationality
(IR) gives $u_i(0,z)\ge0$. Increase every payment on the slice by
$u_i(0,z)$ and decrease every utility there by that constant. Monotonicity
preserves IR and all comparisons are unchanged. With the new utility
zero at the origin, \eqref{eq:support} at $v=0$ yields
\[
       0\le p_i(r,z)\le r\cdot x_i(r,z).
\]
The original positive part is bounded, so even a negative tail giving
revenue $-\infty$ cannot raise the supremum. For Borel mechanisms the
trace is Borel. For completed Lebesgue measurability, recover it almost
everywhere in $z$ by taking means of $\min(u_i,M)$ on shrinking corner
squares in own type, then letting the integer $M$ increase. Fubini and
own continuity justify the means and limits. The actual trace differs
from this measurable version on at most a null set and is measurable in
the completion. Use the actual trace everywhere. If extended payments are admitted, IR excludes
$+\infty$, and a payment of $-\infty$ forces that entire rival slice to
pay $-\infty$ by truthfulness. Set that bidder to zero allocation and
payment on those slices before normalizing. The same truncated trace test
identifies them, and capacity only improves. The final optimum is Borel.

\paragraph{Implementation.}
For each item independently draw a uniform number on $[0,1)$.
Give the item to bidder 1 on $[0,x_{1j})$, bidder 2 on
$[x_{1j},x_{1j}+x_{2j})$ and otherwise withhold it, reading both
allocations at the common profile. These disjoint intervals exist
exactly under pointwise capacity. At report $r$ put $W=r\cdot x_i(r,z)$.
If $W>0$, charge fraction $p_i(r,z)/W$ of the reported value of the
realized bundle. If $W=0$, charge zero since $p_i=0$. This preserves the
expected payment for \emph{every} report and hence every deviation payoff,
including when the true type differs from $r$. The fraction is between zero
and one, giving outcome-wise IR for truthful reports and no subsidies.
Universal truthfulness conditional on the random seed is not asserted.

\paragraph{Symmetry.}
Permuting the two bidders or simultaneously exchanging the items preserves
the constraints, prior and objective. Undoing the permutation on outputs
and mixing uniformly over this four-element group preserves each linear
constraint and revenue. This allows symmetric marginals with no loss.
Our finite selections are symmetric by uniqueness.

\subsection{The rational numbers and the two transfers}\label{sec:grid}
Put $h=1/n$, $T_n=\{h,2h,\ldots,1\}^2$. Let $Q_n$ round up by coordinate,
fixing grid points and sending zero to $h$. Write $Y=(x_1,u_1,x_2,u_2)$
in joint profile order, a vector of six scalar fields. On the grid these
are $6n^4$ real variables. Impose the following finite inequalities for
both bidders, both items, and all $t,r,w\in T_n$:
\begin{align}
 x_{ij}(t,w)&\ge0,\qquad x_{1j}(t,w)+x_{2j}(w,t)\le1,\nonumber\\
 0\le u_i(t,w)&\le t\cdot x_i(t,w),\qquad
 u_i(t,w)\ge u_i(r,w)+(t-r)\cdot x_i(r,w). \label{eq:grid}
\end{align}
Write $p_i(t,w)=t\cdot x_i(t,w)-u_i(t,w)$ and let $R_n(Y)$ be the
sum of the two payments averaged over all $n^4$ ordered profiles.
Define $G_n$ to be the largest $R_n$ at the vertices of this polytope.
Equivalently, enumerate sets of $6n^4$ independent tight rows, solve by
determinants, discard infeasible answers and take the largest value.
The zero array is feasible and the polytope is bounded. Elementary linear
programming gives the same maximum over the polytope. All coefficients
of the series are thus specified by finite rational operations.

\subsubsection{Coarsening preserves the comparisons}
Fix independent offsets $d_i$ uniform in $[0,h]^2$. Given a normalized
continuum mechanism, on the grid use its allocation and utility at
$(t-d_i,w-d_{-i})$. This increases the corresponding payment by
$d_i\cdot x_i$. A deviation from $t$ to $r$ now has exactly the original
payoff at true type $t-d_i$ from reporting $r-d_i$. The offset must be the
same across the alternatives. Capacity holds jointly for both bidders.
Averaging over offsets gives a feasible grid array whose revenue is at
least the original expected revenue, since the translated uniform grid
mixture is uniform on the cube. In the completed-measure case the
translations are full-dimensional and the finite averages are legitimate.
This proves $\OPT\le G_n$ where $\OPT$ initially denotes the supremum.

For a fine grid of size $bn$ use offsets uniform on
$\{0,1/(bn),\ldots,(b-1)/(bn)\}$ independently per coordinate. The very same argument gives $G_{bn}\le G_n$. Jiang, Parkes and Wang (2026, Theorem~7) prove the same monotonicity by lifting dual solutions. In terms of step functions on
the cube, the resulting coarse $Y$ is exactly the block average of the
fine $Y$. \emph{Payments} are recomputed from the coarse type.
Finally $G_1=2$ by the welfare bound and a sale of both goods for two
on the singleton grid.

\subsubsection{A feasible transfer to all reports}
Fix any feasible grid array with revenue $R=R_n(Y)$ and abbreviate $Q_n$ to $Q$.
For $w\in T_n$ define its menu utility on all of $\mathbb R^2$ by
\[
 H_i(y,w)=\max\big\{0,\ \max_{t\in T_n}
                 (y\cdot x_i(t,w)-p_i(t,w))\big\}.
\]
It agrees with $u_i$ on the grid, is convex, and is nondecreasing and
$1$-Lipschitz in each own coordinate. Choose $0<L<1$, $a=1-L$.
For the two bidders take independent $S_i$ uniform on $[0,L]^2$.
Write $Z_i=av+S_i$, $q_i=Q(Z_i)$ for the bidder reporting $v$,
and $Z_{-i}=az+S_{-i}$, $q_{-i}=Q(Z_{-i})$. Define
\[
 F_i(v,z)=\frac1a\mathbb E\big[H_i(Z_i,q_{-i})-
                         H_i(S_i,q_{-i})\big],
 \qquad b_i(v,z)=\nabla_v F_i(v,z).
\]
This convex, nondecreasing utility vanishes at own zero. For each fixed
rival grid point the menu is a finite maximum of affine functions. Its
nondifferentiability set lies in finitely many lines. Dominated
convergence gives both partial derivatives at every profile, including
the boundary by extending in the own variables. They are the expectations
of the corresponding menu slopes at $Z_i$.

\begin{lemma}[Capacity after the transfer]\label{lem:capacitytrans}
At every profile and for each coordinate $j$,
\[
 -2h/L \le b_{ij}(v,z)-\mathbb E x_{ij}(q_i,q_{-i})\le h/L .
\]
\end{lemma}
\begin{proof}
Fix the rival grid report and fix the other own coordinate $s$ of $Z_i$.
Write $t$ for coordinate $j$, uniform on some $[A,B]$ of length $L$,
and suppress the rival argument. Its averaged derivative equals
$[H_i(B,s)-H_i(A,s)]/L$ by absolute continuity on lines. Replacing $s$
by $Q(s)$ changes each endpoint value by a quantity in $[0,h]$,
so it changes this quotient by at most $h/L$. Write
$f(t)=H_i(t,Q(s))$, with the coordinates put in the proper order. At
$Q(t)$ the specified grid slope $x_{ij}(Q(t),Q(s))$ supports $f$.
For almost every $t$ it lies between $f'(t)$ and $f'(t+h)$ by
monotonicity of slopes. The integrals of the two derivatives over
$[A,B]$ differ by at most $h$, since $0\le f'\le1$ on the whole
line. Integrating the inequalities and averaging over the fixed
coordinates gives the claim. In particular no choice of slope on a
grid indifference line was presumed.
\end{proof}

With $c=1+2h/L$, take the continuous-domain allocation $b_i/c$ and
payment $(v\cdot b_i-F_i)/c$. The same rounded profile underlies both
expectations in Lemma~\ref{lem:capacitytrans}, so the sum for each
item is at most one after scaling. The supporting inequalities for
$F_i/c$ give truthfulness and nonnegative payment, and $F_i/c\ge0$.
These are expected allocations. The draws in these integrals do not enter the final lottery. All functions
are Borel by integration of bounded Borel functions on the relevant boxes.

Let $R'$ be its expected total payment. The lemma and
$aF_i\le\mathbb E u_i(q_i,q_{-i})$ imply
\begin{align*}
 a(v\cdot b_i-F_i)
 &\ge\mathbb E\big[p_i(q_i,q_{-i})
       -(q_i-av)\cdot x_i(q_i,q_{-i})\big]-4ah/L .
\end{align*}
Every coordinate of $q_i-av$ is at most $L+h$. Summing over bidders
loses at most $2(L+h)$ in that term by grid capacity. Conditional
on the offsets, the four coordinates of $Z$ are uniform on a box of
volume $a^4$ inside the unit cube. The total variation distance to the
uniform law on that cube is $1-a^4\le4L$. Grid total payment lies in
$[0,2]$, so evaluating it on $Q(Z)$ instead of a uniform grid costs at
most $8L$ in expectation. Hence
\[
 acR'\ge R-10L-2h-8ah/L,\qquad
 R\le \OPT+10L+2h+12h/L,
\]
using $R'\le\OPT\le 2$ and $ac\le 1+2h/L$. Now put $n_m=4^m$, $L=2^{-m}$ for $m\ge1$. This gives
\begin{equation}\label{eq:sand}
 G_{n_m}-D_m\le\OPT\le G_{n_m},\qquad D_m=22\,2^{-m}+2\,4^{-m}.
\end{equation}
In particular the series in Theorem~\ref{thm:main} converges to $\OPT$,
with the claimed tail bound. No mechanism on an uncountable domain is
needed to compute any term. As a concrete stopping rule, $m=b+5$ suffices
for absolute error below $2^{-b}$ for any nonnegative integer $b$. For example, three correct decimals need $m=15$, a grid with $4^{15}$ points per coordinate and about $8\times10^{36}$ variables, so this rule is not a practical computation.

\subsection{One exact auction at every profile}\label{sec:rule}
We now select the coefficients of an allocation rule. An arbitrary
sequence of grid maximizers could oscillate, and a rule recovered only
almost everywhere would leave some deviations untreated. The following
two limits address these issues separately.

\subsubsection{A canonical sequence}
For $m\ge0$ define
\[
 B_m=\max\big(\{5/6\}\cup
      \{G_{4^j}-D_j:1\le j\le m\}\big).
\]
For a single item a second-price auction with reserve $1/2$ earns
$1/4$ from exactly one bidder qualifying and $1/6$ from both qualifying
(probability $1/4$ times conditional expected minimum $2/3$).
Each bidder faces a threshold independent of their report, with any
fixed priority at equality. Selling separately proves $5/6\le\OPT$.
Thus $B_m\uparrow V$.

Let $Y_m$ be the unique minimizer of the squared norm of $Y$ over
\eqref{eq:grid} at $n=4^m$ subject to $R_n(Y)\ge B_m$.
Here
$\norm{Y}^2$ is the average over joint profiles of the sum of the six
coordinate squares. Use the grid cells of $Q_n$ to extend $Y_m$ as a
step function. This norm is then exactly the $L^2$ norm on $D^2$.
Existence follows from \eqref{eq:sand} and compactness, and uniqueness
from strict convexity. These arrays are rational too. Enumerate all
independent subsets of inequality rows, including the empty subset.
For rows $A$ and right side $b$, test $A^\top(AA^\top)^{-1}b$ (zero
for the empty set), and use the feasible candidate of least norm.
Indeed the minimizer is orthogonal to the directions of its minimal
face, by varying in both directions. Independent tight rows spanning
its row space therefore recover it. This is a finite prescription even
under degeneracy.

\begin{lemma}[Nested projections]\label{lem:projection}
For $\ell\ge m$,
\[
 \norm{Y_\ell-Y_m}^2\le \norm{Y_\ell}^2-\norm{Y_m}^2 .
\]
Consequently the full sequence converges strongly in $L^2$.
\end{lemma}
\begin{proof}
Let $P_m$ average on the coarse cells. By the coarsening calculation,
$P_mY_\ell$ satisfies the coarse constraints and has coarse revenue at
least $B_\ell\ge B_m$. Differentiate the squared norm along the feasible
segment from $Y_m$ to $P_mY_\ell$ at its starting point. This gives
\[
 0\le\langle Y_m,P_mY_\ell-Y_m\rangle
     =\langle Y_m,Y_\ell-Y_m\rangle.
\]
Expanding the square proves the inequality. The squared norms are
nondecreasing and bounded by $12$ since each allocation lies in $[0,1]$
and each utility in $[0,2]$. Completeness gives the conclusion.
\end{proof}

\subsubsection{The report rule}
These instructions use only the rational arrays just specified.
At level $k\ge0$ let $A_k$ average on the product of the four intervals
of length $2^{-k}$ containing the profile. Use intervals open at the left
and closed at the right, including zero in the first interval.
Compute the following limits of finite rational averages on each box:
\[
 (X^k,U^k)=\lim_{m\to\infty}A_k Y_m,
\]
grouping allocations and utilities by bidder. They exist on every box
by Lemma~\ref{lem:projection} and Cauchy--Schwarz.

\begin{enumerate}
\item For bidder $i$, call $z$ good when $U_i^k(\cdot,z)$ is uniformly
Cauchy on $D$. Set $U_i(v,z)=\lim_k U_i^k(v,z)$ when $z$ is good.
Otherwise set $U_i(\cdot,z)=0$ on that entire slice.
\item At the joint profile, start with the closed box $[0,1]^4$
in allocation space, in bidder then item order. Bisect each side
and choose the lexicographically first closed child containing
infinitely many terms of the joint sequence $X^k$. Order children by
their lower corners. Repeat inside the chosen box. The intersection
is a single vector $X^\circ$. Set $x_i^\circ$ to its bidder $i$ part if
the rival report is good for that bidder and zero otherwise.
\item Set $p_i^\circ(v,z)=v\cdot x_i^\circ(v,z)-U_i(v,z)$. For a symmetric
version, which we take as the final auction, average the four relabelled
rules of Section~\ref{sec:model} at the level of marginals and expected
payments. Use the intervals and fraction charges of that section.
\end{enumerate}

Every comparison in the uniform Cauchy test reduces to comparing two
finite step functions on their common refinement. The test uses countably
many tolerances and indices. Infinitely many visits is also a countable
Borel test. A child always exists because the union of finitely many
children covers the parent. Increasing visit indices in shrinking boxes
show that $X^\circ$ is a joint cluster point. These operations specify a
Borel rule, including at every boundary, without referring to a preferred
representative of an $L^2$ equivalence class.

\subsubsection{Why it works}
\begin{proof}[Completion of Theorem~\ref{thm:main}]
By taking $m$ with $2m\ge k$, each level-$k$ box is a union of fine
cells. Average \eqref{eq:grid} over the fine points in two own boxes,
independently, using the \emph{same} fine rival point in both comparisons.
Each own point differs from the corresponding report by at most $d=2^{-k}$
per coordinate. Passing to the limit in $m$ gives, at every triple,
\begin{align}
 U_i^k(t,z)&\ge U_i^k(v,z)+(t-v)\cdot X_i^k(v,z)-4d,\label{eq:dyadic}\\
 0&\le U_i^k(v,z)\le v_1+v_2+2d.\nonumber
\end{align}
The four allocations obey capacity jointly. Exchanging $t,v$ in
\eqref{eq:dyadic} also gives
$|U_i^k(t,z)-U_i^k(v,z)|\le\|t-v\|_1+4d$.

For the measure calculation let $Y_\infty$ be the $L^2$ limit. The box
averages above are those of $Y_\infty$. Dyadic differentiation gives
convergence to it almost everywhere. By Fubini, for almost every $z$,
utility convergence holds on a full-measure dense set of own types.
For any $\eta>0$ take a finite $\eta$-net from this set in $\ell^1$.
The uniform oscillation bound gives the uniform Cauchy property by
comparison at the finitely many net points and then letting $\eta$ go
to zero. Almost every rival is therefore good.

At \emph{every} profile take the joint subsequence approaching $X^\circ$.
For a bidder facing a good rival, pass to the limit in \eqref{eq:dyadic}.
This gives the support inequality for every $t$ with the same selected
slope at $v$. The limit utility is nonnegative and zero at own zero.
A bidder facing a bad rival has identically zero utility and allocation,
which satisfy all comparisons. Even if exactly one rival is bad, zeroing the allocation of
the bidder facing that rival only weakens capacity. No other bidder's support
inequality changes. This proves the pointwise claims before relabelling.
Section~\ref{sec:model} proves them after averaging and realization.

Finally the rule before relabelling agrees almost everywhere in allocations
and utilities with $Y_\infty$, since at convergence points the joint
cluster point is unique. The functional
$\mathcal R(Y)=\int\sum_i(v_i\cdot x_i-u_i)$ is continuous on $L^2$.
Here $v_i$ is the actual own vector of bidder $i$ in the joint integral.
Replacing it by the upper corner costs at most $2/4^m$ in total
by capacity. Hence
\[
 B_m-2/4^m\le\mathcal R(Y_m)\le G_{4^m},
 \qquad
 \mathcal R(Y_\infty)=V.
\]
Relabelling preserves this number. This is the revenue of the specified
auction, equal to the upper bound for every competitor.
\end{proof}

\begin{corollary}[Minimal norm]\label{cor:unique}
Among normalized optimizers, the marginal allocations and expected payments of this auction uniquely minimize
$\int\sum_i(x_{i1}^2+x_{i2}^2+u_i^2)$ up to changes on null sets. Several lotteries can realize those same marginals.
\end{corollary}
\begin{proof}
Coarsen any normalized maximizer. Its block averages are feasible for each
projection because their coarse revenue is at least $V$. Averaging can
only reduce squared norm. Pass to the limit and use strict convexity on
the convex set of optimal arrays. Each relabelling has this same norm
and therefore agrees almost everywhere.
\end{proof}
\subsubsection{What a finite stage produces}\label{sec:finite}
There is also a sequence of auctions defined on the whole cube, with an
effective price for truncation in expected revenue. At $m\ge1$, apply the
transfer in Section~\ref{sec:grid} directly to $Y_m$ using $L=2^{-m}$.
Write $\widetilde Y_m$ for its allocations and utilities. Then
\[
 V-2D_m \le B_m-D_m \le \mathcal R(\widetilde Y_m)\le V,\qquad
 \widetilde Y_m\longrightarrow Y_\infty\quad\text{in }L^2.
\]
Each finite rule is exactly feasible and truthful, with normalized
payments. At rational reports, the averages in this rule require only
rational linear comparisons, polygon areas and integrals of affine
functions. Indeed each rival box is cut by the grid and the own box
by finitely many menu indifference lines. Merge identical planes first.
The surviving tie lines have area zero. The file \prog{code/grid/transfer.py}
evaluates these integrals by polygon clipping. It includes a test of the
first smoothed projection and the realized payments.

To prove convergence, let $T_L f(v,z)=\E f(av+S_1,az+S_2)$ on the
full array in joint bidder order. Jensen and the box change of variables
give $\|T_L\|_{2\to2}\le a^{-2}$. On continuous functions $T_L$ tends
uniformly to the identity by uniform continuity. Density and the uniform
operator bound for $L\le1/2$ therefore give
$T_LY_m\to Y_\infty$ in $L^2$.
Lemma~\ref{lem:capacitytrans} bounds the allocation difference before
scaling by $2h/L$ per coordinate. For the utility,
\[
 |aF_i-(T_Lu_i^m)(v,z)|\le 2h+2L,
\]
where $u_i^m$ denotes the utility component of $Y_m$.
Indeed rounding up changes the menu utility by at most $2h$, and
$0\le H_i(S_i,q_{-i})\le2L$ by nonnegative prices. Since $a,c\to1$,
these errors vanish even after scaling. The revenue bound follows from the transfer estimate, since $X/(ac)\ge X-4h/L$ for $0\le X\le2$, and $B_m\ge G_{4^m}-D_m$.

\paragraph{A small exact check.}
The supplied finite certificates give
\[
 G_1=2,\qquad G_2=25/16,\qquad G_3=109/81,\qquad G_4=1257/1024 .
\]
In particular the first term subtracted from two is $791/1024$. The values $G_2$ and $G_4$ agree with the exact grid optima $1.5625$ and $1.2275$ reported in Table~2 of Jiang, Parkes and Wang (2026), which also reports $1.0574$ and $1.0212$ for $n=8,10$.
Only sizes one and four in this list belong to the chosen subsequence.
At size one the projection has all four allocations $5/24$ and utilities
zero, by symmetry and the $5/6$ floor. Each finite witness checks every
inequality and expresses the gradient of the maximized linear revenue
or negative half squared norm as a nonnegative combination of tight
constraint normals. Concavity then proves optimality. No finite
extrapolation from these checks enters the formula for $V$.
\clearpage
\section{The deterministic lower bound}\label{ann:lower}
\subsection{An improved deterministic lower bound}\label{sec:lower}

The following auction has revenue $R_{\rm det}$ satisfying
\[
  0.87697507707142297244 < R_{\rm det} < 0.87697507707142297245.
\]
It changes Fang's menu construction. It identifies the two singleton
thresholds $a=A$, increases the split cost, removes the fee and the lottery
region, and dispenses with the initial reserve transformation. Importantly, it
retains a separate bundle floor $t+c$ in the constrained menu. This floor
becomes active at the new prices.

\paragraph{Rule at all reports.}
Use the following rational constants and quadratic function.
\[
 \begin{gathered}
 A=2/3,\quad \kappa=0.442812,\quad q=0.189791,\quad b_0=0.861929,
 \qquad G(k)=5/6+3k^2/4,\\
 d=G(\kappa)-\kappa,\qquad c=d-q,\qquad b=A+c,\qquad s=A+d.
 \end{gathered}
\]
Against a report $w$ write $t=\max w$, $\rho=\min w$, $z=t+\rho$.
The high item of $w$ is called scarce, with item 2 high at equality.
The other item is called safe. Offer empty at zero and the scarce
singleton, safe singleton and bundle at prices $P,B,C$, respectively.
The formulas use the original reports.
\[
\begin{array}{c|ccc}
 &P&B&C\\ \hline
 t\le d &\max(A,z-c)&\max(A,z-c)&\max(b_0,z)\\[2pt]
 t>d &\max\{A,t+\min(q,(\rho-c)_+)\}&C-t+q&
           \max\{z,t+c,G(t-q)\}
\end{array}
\]
Each bidder retains only the empty choice if maximum utility is zero,
and all maximizers otherwise. Use the lexicographically first feasible
pair of retained choices, ordering bidders by index and choices by empty,
item 1, item 2, bundle. Charge the displayed price of each chosen option.

\paragraph{Why this pair exists.}
Set $T=\kappa+q$, $u=1-q$. By direct substitution,
\[
 0<c<\kappa<d<T<A<u<b_0<1<b<2d,\quad
 G(c)<2d,\quad G(A-q)<b,\quad G(1-q)<1+c.
\]
In particular $G(t-q)\le t+c$ on $[A,1]$ by convexity.
Classify a report as $Q$ if $t\le A$ and $z\le b$ and as base otherwise.
A $Q$ report with $t\le d$ gives prices $A,A,\max(b_0,z)$.
For a $Q$ report with $t>d$ the scarce price is $A$ since
$t+\rho-c\le A$. The safe price satisfies $B\ge\max(d,\rho+q)$
and $C-B=t-q$.

Against a base report the prices equal
\[
 H=\max(0,t-A,z-b),\qquad
 P_j=H+\min(A,s-w_{3-j}),\qquad C=H+b,
\]
where $P_j$ is the singleton price for physical item $j$.
Indeed, for $t\le d$ the base condition gives $z>b$, so both singletons
cost $z-c$. For $t>d$ we have $C=\max(z,t+c)$ because if $t\le A$ then
$G(t-q)\le G(A-q)<b<z$, and otherwise the bound on $[A,1]$ applies.
The singleton formulas now follow by separating $\rho\le d$ and $\rho>d$.

For two base reports, maximize total reported value minus cost over
feasible assignments, with costs $0,A,b,s$ for no sale, a single item,
one bundle and a split, respectively. For either bidder the maximum
conditional on that bidder receiving a specified set, less $H$, equals
their value for the set minus its menu price. Thus a common maximizer
gives a feasible pair of menu maximizers. Replacing every zero-utility
choice by empty preserves feasibility and satisfies the retention rule.

For a $Q$ report $w=(t,\rho)$ with item 1 high and a base report
$v=(x,y)$, the bidder of type $w$ can buy only item 1 positively.
In fact both base singleton prices are at least $d$, the low coordinate
is at most $b/2<d$, and the bundle costs at least $b$. A purchase therefore
requires $t>d$. For $y\le d$ its price is at least $\max(x,x+y-c)$.
If $v$ consumes item 1 as a singleton, $x>A\ge t$.
If it buys the bundle, $x+y>C\ge t+c$. Either precludes a positive
purchase of item 1 by $w$. For $y>d$ the base price of item 1 is at least
$x+q$. A bundle for $v$ requires $x\ge C-B=t-q$ by comparison with safe,
and its scarce singleton requires $x>A$. Again no conflict is possible.

For two $Q$ reports, among singleton choices only safe can give positive utility,
and then both reports must have high coordinate above $d$ and the high
items must differ. Thus two singletons are disjoint. Two positive bundle
purchases are impossible since $C\ge z$ in both menus.
If $v=(x,y)$ buys safe against $w=(t,\rho)$ as above, then
$y>B\ge \rho+q$ and item 2 is high for $v$. A bundle for $w$ would
require $\rho\ge y-q$ by comparison with its safe option, a contradiction.
This exhausts all cases, including positive ties. The finite comparisons
give a Borel selection. Any deviation selects from the same menu while
truth attains its maximum, proving every DSIC inequality. Empty guarantees
participation and prices are nonnegative. There is no randomization.

\paragraph{Conditional revenue and the price choice.}
In computing areas only, clip each singleton price to one.
The resulting $P,B$ satisfy $\max(P,B)\le C\le P+B$.
For $t\le d$ this follows from $C\le 2d<2A$ and the displayed menu.
For $t>d$, $C\ge t+c$ and $C\ge z$ imply $C\ge P$,
while $C-B=t-q>0$ before clipping. Also $P\ge t$ after clipping.
If $B$ is clipped, use $C\le t+1$, which follows from
$G(t-q)\le G(1-q)<1+c$ and $t>d>c$.
Clipping can change choices only on null own-type edges.
The conditional expected payment is
\[
 F(P,B,C)=P(1-P)(C-P)+B(1-B)(C-B)
   +C\left[(1-C+P)(1-C+B)-\tfrac12(P+B-C)^2\right].
\]
Indeed a scarce sale needs $x\ge P$ and $y\le C-P\le B$,
and similarly for safe. The bundle region is the rectangle
$x\ge C-B$, $y\ge C-P$ with the triangle $x+y<C$ removed.
The formula holds also for $C>1$. As a check on the construction,
$\partial_P F=(P-C)(3P-2)$ and
$\frac{d}{dC}F(A,C-k,C)=2(G(k)-C)$.
Thus $G$ gives the stationary bundle price when the upgrade threshold is
held fixed. These one-menu derivatives imply no global optimality.

\paragraph{Exact integral.}
For $0\le z\le 2d$ let $p=\max(A,z-c)$ and set
\[
 L(z)=\tfrac12\min(z,2d-z)F(p,p,\max(b_0,z)).
\]
The factor is the length of the feasible $t$ interval at fixed
$z=t+\rho$ on $0\le\rho\le t\le d$.
For $d<t\le A$ write $m=\max(c,G(t-q)-t)$, $r=b-t$.
We have $m\le r\le d$ since $G(t-q)\le G(A-q)<b<2d$.
For $A<t\le1$ write $e=\min(d,1+c-t)$, $\ell=\min(t,u)$.
Splitting at the price and clipping thresholds gives
\begin{align*}
 M(t)={}&mF(A,m+q,t+m)+\int_m^r F(A,y+q,t+y)\,dy\\
       &+\int_r^d F(t+y-c,y+q,t+y)\,dy
         +\int_d^t F(t+q,y+q,t+y)\,dy,\\
 N(t)={}&cF(t,d,t+c)+\int_c^e F(t+y-c,y+q,t+y)\,dy
           +\int_e^d F(1,y+q,t+y)\,dy\\
       &+\int_d^\ell F(\ell+q,y+q,t+y)\,dy
           +\int_\ell^t F(1,1,t+y)\,dy .
\end{align*}
Two bidders and the two orderings of the opposing coordinates give
\[
 R_{\rm det}=4\left(\int_0^{2d}L(z)\,dz+
               \int_d^A M(t)\,dt+\int_A^1 N(t)\,dt\right).
\]
All inner integrands have degree at most three. Split $L$ at
$d,b_0,b$, $M$ at $T$ and $N$ at $u$.
Indeed $G(t-q)-t$ decreases for $d\le t\le A$ and equals $c$ at $T$.
Every resulting outer integrand has degree at most eight, by substitution
of endpoints of degree at most two in primitives of total degree at most
four. The included \prog{code/lower/check_lower.py} integrates the interpolating
polynomials with rational weights, checking all monomial moments and
repeating the calculation with two extra degrees. It gives
$\lfloor 10^{20}R_{\rm det}\rfloor=87697507707142297244$
and a nonzero remainder. The rational integral above is an exact revenue
formula, independent of any search tolerances.
\subsection{A further gain from changing reciprocal prices}\label{sec:patch}

Keep the constants of Section~\ref{sec:lower}. The following additional
change yields the stronger deterministic lower bound
\[
 0.8769764824964147569<R_{\rm new}<0.87697648249641475693.
\]
The key observation is that an opponent with a sufficiently low second
coordinate cannot win a bundle. This lets us reduce a safe singleton price
below $d$ in selected menus. We adjust other singleton prices so that the
new bundle sales remain feasible.

\paragraph{The modified rule.}
Let $L=b_0-A$, $E=0.0106$, $W=0.0475$. For $a\ge A$ define
\[
 e(a)=E\big(1-(a-A)/W\big)_+,\qquad h(a)=a+c-e(a).
\]
Write $\pi(z)=A$ for $z\le h(A)$ and $\pi(z)=h^{-1}(z)$ otherwise.
The inverse is unambiguous since $h$ is continuous, strictly increasing
and unbounded. Against an opponent $w$ use the previous bundle price $C$,
except that $C=h(t)$ when $t>A$ and $\rho<L$.
For $t>d$ use the safe price $B=C-t+q$. For every other singleton
(both when $t\le d$, only scarce otherwise) charge
\[
 P_j(w)=\max\{A,w_j,\min(w_j+q,\pi(z))\}.
\]
Use the same empty option and selection rule as before.

\paragraph{All-profile feasibility.}
The constants satisfy $0<E<\min(q,c-L)$, $A-E>T$,
$G(c)>b_0$ and $A+c-E>b_0$. In particular $C\ge z$ even in
a modified menu. Each singleton price is at least its corresponding
opposing coordinate. Two positive singleton sales cannot conflict,
and two positive bundles are impossible.

Every bundle sale requires both own coordinates to be at least $L$.
Indeed $C-B=t-q>c$ when $t>d$. For the other prices, if the maximum
is attained by $A$, use $C\ge b_0$. If attained by $w_j>A$,
use $C\ge t+c-E$. Otherwise a price above $A$ is at most $\pi(z)$,
so $C-P_j\ge z-\pi(z)\ge c-E>L$. Comparing bundle with each
singleton gives the assertion, including ties.

Suppose $v$ receives the bundle against $w$. All prices for singletons
against $v$ are at least $d$, since $\min v\ge L$ precludes the bundle
price reduction there. Thus only a coordinate $w_j>d$ can conflict.
Now $t>d$ and $C(w)$ minus the price of the other item is at least
$w_j-q$. For the scarce item this is equality, and for the safe item use
$C(w)\ge z$ and the scarce price bound $t+q\ge A$.
Hence $v_j\ge w_j-q$. If $j$ takes the safe-price formula against $v$,
its price is at least $v_j+q\ge w_j$. Otherwise its price is at least $A$,
and if $w_j>A$ then
\[
 v_1+v_2>C(w)\ge h(t)\ge h(w_j)
 \quad\Longrightarrow\quad \pi(v_1+v_2)>w_j.
\]
The displayed maximum defining $P_j(v)$ then also gives at least $w_j$.
This rules out every conflict. Measurability, DSIC, realized participation
and nonnegative charges follow by the same menu argument.

\paragraph{Exact gain.}
Without the reduction $e$, these formulas recover the previous menu:
in the free region $z-c\le w_j+q$ for both items. The formula $F$
continues to apply. The singleton changes outside the reduced menus
only increase prices, and they leave $C$ above each price by the
upgrade bounds. In the reduced menus the scarce price remains $t$ since
$z<h(t)$, and $C=t+c-e(t)$, $B=d-e(t)$ satisfy $C-B=t-q<t$.
Write $D=3q^2/4-(d-1/2)$. In the ordered opponent triangle,
the gain on the reduced menus for each $A<t<A+W$ is
\[
 L\big[F(t,d-e(t),t+c-e(t))-F(t,d,t+c)\big]
 =L\big[(-2D+3q(t-A))e(t)-e(t)^2\big].
\]

For the other change integrate the marginal cost of raising a singleton
price through level $a$, namely $(3a-2)(C-a)$ by the derivative of $F$.
Fix its physical item and denote the corresponding opposing coordinate by
$x$, the other by $y$. Up to endpoints, crossing a level $A<a<A+W$
occurs exactly when
\[
 a-q<x<a,\qquad h(a)<x+y<a+c.
\]
Indeed these are precisely the floor, cap and inverse-price comparisons.
They imply $y<d$, so either $x$ is high or both coordinates are at most $d$
and the singleton formula applies. Conversely no other coordinates can
cross that level. There is no clipping since $a<1$.
Put $x=a-r$, $x+y=a+c-s$; then $0<r<q$, $0<s<e(a)$,
with unit absolute Jacobian and $c-E<y<d$. In particular no reduced
bundle price applies on this strip.

Here $C=a+c-\min(r,s)$. To see this, if $x\le d$ then
$C=x+y>b_0$ and $r>s$ since $a-E>T>d$. If $x>d$ then
$C=\max(x+y,x+c)$, since for $x\le T$ one has
$G(x-q)\le T+c<h(A)$ and for $x\ge T$ one has
$G(x-q)\le x+c$ by convexity and the endpoint bounds.
Thus, writing $e=e(a)$, the total cost density for one physical item
over the full opposing square is
\[
 (3a-2)\int_0^e\int_0^q (c-\min(r,s))\,dr\,ds
 =(3a-2)(qce-qe^2/2+e^3/6).
\]
Where both prices change, the derivatives are independent of the other
singleton price, so the costs add. There are two bidders and two items
in this cost, and two bidders and two opposing orientations in the gain.
Consequently
\begin{align*}
 R_{\rm new}-R_{\rm det}
 &=4\int_A^{A+W}\!\left[
 L\big((-2D+3q(a-A))e-e^2\big)
 -(3a-2)(qce-qe^2/2+e^3/6)\right]da\\
 &=\frac{421627497535341829207}{300000000000000000000000000}.
\end{align*}
The included \prog{code/lower/check_patch.py} evaluates this polynomial of degree
at most four and separately integrates the unsimplified price differences
and the two triangles cut by $r=s$ in the cost integral.
\subsubsection{Optimizing a continuous price adjustment}
\label{sec:profile}
The triangular reduction in Section~\ref{sec:patch} can be sharpened
slightly. This also tests a continuous family of menus without assuming
that stationary prices for the separate menus are jointly feasible.

Allow $e(A+x)=f(x)$ with $0\le f\le E$, continuous, nonincreasing on
$[0,\infty)$ and zero from $H=1/20$ onwards. Keep the inverse-price
adjustment. The proof above applies unchanged: $h$ is strictly increasing,
$h(A)\ge A+c-E>T+c$, $A+H+q<1$, and the same crossing strips follow
directly by comparing $h(a)$ and $a+c$ with $z$. In particular no
derivative of the inverse is required. By the preceding integration the
gain over $R_{\rm det}$ is $4\int_0^H g(x,f(x))\,dx$, where
\[
 g(x,y)=a(x)y-b(x)y^2-xy^3/2,\qquad
 a(x)=-2DL-3xq(c-L),\quad b(x)=L-3xq/2>0.
\]
Put $X=-2DL/[3q(c-L)]$. Direct substitution gives
$0<X<H$ and $0<-D<E<c-L$. The maximizing reduction in this family is
\[
 f_*(x)=
 \begin{cases}
 \displaystyle\frac{a(x)}{b(x)+\sqrt{b(x)^2+3xa(x)/2}}&0\le x<X,\\
 0&x\ge X.
 \end{cases}
\]
Indeed $g_{yy}\le-2b(H)<0$. The derivative at zero height changes sign
at $X$, and $g_y$ decreases in $x$ since
$-3q(c-L)+3qy-3y^2/2<0$ on $[0,E]$. Hence the positive root of
$g_y=0$ decreases from $-D$ to zero and is admissible. The original
triangular choice differs on a positive interval, so the gain is strict.

\paragraph{A rational, executable version.}
Take $x_j=jX/64$ for $j=0,\ldots,64$. At each knot take the largest
multiple of $10^{-12}$ below or equal to $f_*(x_j)$, tested by
$g_y(x_j,y)\ge0$. Interpolate linearly to obtain $\hat f$, zero beyond
$X$. This is still admissible. Denote its revenue by $\widehat R$.
The resulting bounds are
\[
 0.8769764830516424724<\widehat R
 \le R(f_*) < 0.87697648305164251420 .
\]
Indeed the gain integrand for $\hat f$ has degree at most four on each
interval. The additional gain at each $x$ before the factor four is at
most $g_y(x,\hat f(x))^2/(4b(H))$ by the quadratic tangent bound,
which integrates a polynomial of degree at most six. The rational program
\prog{code/lower/profile.py} integrates both, and checks the gain separately with
the unsubstituted menu formula. The upper endpoint here concerns only
this restricted family. The joint threshold certificate below applies to
all mechanisms.

\paragraph{Independent check.}
The alternative program \prog{code/lower/profile-direct.py} reconstructs all 65
heights with integer square roots and integrates the actual price changes
on the opposing square. On each linear section the change of variable
$z=t+c-e(t)$ has constant positive Jacobian. Split the resulting region
at $z=A+c$ where necessary. The price differences are cubic or lower
on strips with affine boundaries. After integration in one variable the
degree is at most four, so five equally spaced nodes with normalized
weights $(7,32,12,32,7)/90$ suffice. This gives the same rational
$\widehat R$ as the price-level calculation. The file
\prog{code/lower/auction.py} evaluates this rule at rational reports.
\clearpage
\section{The upper certificate}\label{ann:upper}
\subsection{A continuum upper certificate on 36 intervals per coordinate}\label{sec:field}
This is an independent numerical upper bound. The grid here parametrizes
a vector field against the \emph{original} mechanism. It does not
discretize the incentive constraints. Our construction combines the
radial score and stream idea in Fang (2026), the rectangular flux representation used by Butler (2026), and monotonicity along entire value lines. The argument uses only expected allocations, item capacity, monotonicity of each own allocation in its own value at a fixed rival report, and nonnegative utility. It therefore bounds all randomized DSIC mechanisms with individual rationality in expectation, a class larger than the one in Theorem~\ref{thm:main}.

\subsubsection{Accounting and slack}
Hold the rival fixed. Off an own null set the gradient of the convex
utility is the chosen allocation. For Lebesgue measurable rules the
calculations suffice for almost every rival, by Fubini. Integrating
$v\cdot\nabla u-u$ gives
\[
 R_i(z)=\int_0^1[u(1,t)+u(t,1)]\,dt-3\int_D u.
\]
For a piecewise affine vector field $F$ on a rectangular partition,
assume continuous normal components across own faces, first and second
component traces $F_j=0$ at $v_j=0$, $F_j=1$ at $v_j=1$, and
$\operatorname{div}_v F\le3$. Then
\begin{equation}\label{eq:field}
 \int_D F\cdot x-R_i(z)=\int_D(3-\operatorname{div}_v F)u\ge0.
\end{equation}
This follows from integration by parts along lines on each rectangle.
Internal contributions cancel. Upper traces at least one and lower traces
at most zero would add nonnegative boundary terms.
No continuity in the rival is used.

Raising a score after this step is valid by $x_j\ge0$. Also, on a cell
where a score decreases affinely in its own value, replace it by its
mean on that interval. The original covariance with $x_j$ is nonpositive
by the two-report inequality. Indeed twice the covariance is the mean
product of differences at two independent points. Thus this operation
can only increase the integral against the mechanism. Denote the new
scores by $f_{ij}$ and let $\pi_j=\max(0,f_{1j},f_{2j})$. Capacity gives
a final nonnegative slack at each profile and item of
\[
 \pi_j(1-x_{1j}-x_{2j})+\sum_i(\pi_j-f_{ij})x_{ij}.
\]
These terms separate exclusion where the divergence inequality is strict,
monotonicity where a decreasing score was flattened, unsold positive-price
capacity, and assignment to a lower score. For example, equality forces
constant allocation almost everywhere along strictly decreasing segments,
and any fractional sale requires a tie with the other recipient or seller
when the pointwise maximum is used.

\subsubsection{Field and data}
Set $N=36$, $D_0=10^8$. For own cell indices $i,j$ and rival cell indices
$k,l$ in $\{0,\ldots,N-1\}$, use the following first-component values on
vertical faces $i=0,\ldots,N$:
\[
 \begin{split}
 b_{0j}&=0,\qquad
 b_{ij}=\frac{3i}{2N}-\frac N2
 \begin{cases}1/i& j<i,\\ i/[j(j+1)]& j\ge i\end{cases}
 \quad(i>0),\\
 F^1_{ij;kl}&=b_{ij}+
 \frac{H_{i,j+1;k,l}-H_{i,j;k,l}}{D_0}.
 \end{split}
\]
Interpolate linearly from face $i$ to $i+1$ within the cell.
For the second component exchange both pairs of item indices and
interpolate in the second own coordinate. For the other bidder exchange
own and rival roles. The integer array $H$ vanishes when either own vertex
index is $0$ or $N$, and $H_{i,j;k,l}=-H_{j,i;l,k}$.
In \prog{code/upper/stream.z}, decompress with zlib and read the strict
upper triangle in row order as signed little-endian 32-bit integers.
The row index is $(i-1)N+k$ and column index $(j-1)N+l$ for
$1\le i,j<N$, both starting at zero. Supply the opposite triangle by
antisymmetry and put zeros on the diagonal.

The two mixed differences of $H$ cancel. The traces at zero and one
are zero and one. To check the divergence write $b_{ij}=3i/(2N)-N a_{ij}/2$.
Off the diagonal with $0<i<j$, the first forward difference of $a_{ij}$
is $1/[j(j+1)]$ and the swapped difference is its negative. This also
holds at $i=0<j$. For $i=j>0$ both differences vanish. At $i=j=0$
both equal one. Thus the divergence is exactly three except on the first
own square, where it is $3-N^2$. In particular the excluded corner enters
\eqref{eq:field} with a \emph{positive} slack coefficient.

\paragraph{Exact evaluation.}
Only after using \eqref{eq:field} replace $b_{ij}$ by
$\lceil D_0 b_{ij}\rceil/D_0$ and flatten decreasing score segments.
Treating the rounded field as the original flux would fail the
divergence test on 496 of the 1296 own cells.
For one item on a joint cell the resulting scores are independent
uniform intervals $[a,b],[c,d]$, with constants allowed. Endpoints are
in units of $1/(2D_0)$. For CDFs $F_1,F_2$ of those intervals,
\[
 \E\max(0,X,Y)=M-\int_0^M F_1(s)F_2(s)\,ds,\qquad
 M=\max(0,b,d).
\]
On each interval between breakpoints integrate the product of two linear
functions exactly using one-sided endpoints. The checker rounds up each
cell mean in endpoint units to a multiple of $10^{-10}$, weights by
$N^{-4}$, and doubles for the two goods. This gives
\[
 U_{\rm point}=
 \frac{1474642306458459716476385}{1679616000000000000000000}
 <0.87796395512931.
\]
\prog{code/upper/check_upper.py} uses integer arithmetic. A separate calculation
in \prog{code/upper/stream-audit.py} uses joint survival functions on all ordered
cells and agrees exactly. \prog{code/upper/second.py} checks divergence directly
and integrates without the preliminary ceiling, giving
$0.87796394790939$ as another upper bound.

\subsubsection{A tighter bound by optimizing over thresholds}
\label{sec:threshold}
The pointwise maximum forgets that a bidder's probability of getting
an item is nondecreasing in its value, even across distant cells.
Retain this condition for one bidder at a time. Use the same
rounded scores with decreasing segments replaced by their means.

For item 1 fix the second-value cells $j,l$, one for each bidder, and
the first-value cell $k$ of bidder 2. Write $s\in[0,1]$ for bidder 2's
fractional position in $k$. In cell $i$ of bidder 1's first value let
$a_i\le b_i$ be the two endpoint scores for bidder 1. Let $c_i,d_i$
be the corresponding scores for bidder 2 as its own value traverses
$k$, with bidder 1 in cell $i$. Thus bidder 1 has score
$A_i(t)=a_i+(b_i-a_i)t$ at fractional position $t$.
Write
\[
 m_i=(a_i+b_i)/2,\qquad v_i(s)=\max\{0,c_i+(d_i-c_i)s\},
 \qquad P_i(v)=\int_0^1\max\{A_i(t),v\}\,dt.
\]
Ignoring the common cell length $1/N$, an upper bound along this line is
\[
 B_{jlk}(s)=
 \max_{0\le i<N}\left\{
 \sum_{h<i}v_h(s)+P_i(v_i(s))+\sum_{h>i}m_h\right\}.
\]
Indeed, for bidder 1's allocation probability $q$, capacity bounds the
other bidder's contribution by $(1-q)v_i(s)$. For fixed remaining
coordinates, two-report IC makes $q$ nondecreasing in the first value.
By $q=\int_0^1\mathbf{1}_{\{q>r\}}\,dr$, the resulting integral is
an average over threshold rules, including always and never allocating.
A threshold in cell $i$ yields the two displayed sums. Within that cell,
$A_i(t)$ is nondecreasing, so a threshold attains the integral of the
maximum, with either choice on ties. This proves the bound. All endpoints
of $s$ here are one-sided evaluations of the formula on the fixed cell.

Each $B_{jlk}$ is convex in $s$, since maxima and integrals preserve
convexity. Use $K=32$ equal subdivisions and let
\[
 T_{jl}=\sum_k\sum_{r=0}^K \omega_r B_{jlk}(r/K),\qquad
 \omega_0=\omega_K=1,\quad \omega_r=2\ (0<r<K).
\]
Secants bound each integral from above. Interchanging bidder roles
bounds the same block by $T_{lj}$, since the scores respect their
exchange. The two inequalities apply separately to every mechanism.
After the two other values have been integrated over their cells,
and using the identical bound for item 2, we obtain
\[
 \OPT\le \frac{2}{2KN^4}\sum_{j,l}\min\{T_{jl},T_{lj}\}
 \le \frac{603986813144257826}{687970713600000000}
 <0.87792518083180 .
\]
\prog{code/upper/threshold.py} uses endpoints in units of $1/(2D_0)$, with
$D_0=10^8$. At each quadrature node it rescales the two own endpoints
and $v$ to integers $a,b,v$ in units of $1/(2D_0K)$. In the finer units
$1/(4D_0K)$, the cell contribution $P$ is $a+b$ if $v\le a$, $2v$ if
$v\ge b$, and otherwise $2v+(b-v)^2/(b-a)$, rounded upward. The script
starts with all cells assigned to bidder 1 and moves the threshold
one cell at a time, checking the possible interior gain. The denominator
is $4D_0K^2N^4$, including both items. The proof needs neither a numerical
optimizer nor a finite-grid approximation to an incentive constraint.
\subsubsection{A joint bound using both bidders' thresholds}
\label{sec:boththreshold}
A stronger relaxation keeps monotonicity for both bidders on the same
array. It still uses the rounded scores with decreasing segments
replaced by their means. For item 1, fix the remaining value cells
$j,l$ and take $M=NK$. Sample the two first-item values on a square
array at
\[
 \big((x+\alpha)/M,(y+\beta)/M\big),\qquad
 0\le x,y<M,\qquad 0<\alpha,\beta<1.
\]
The same offsets are used for every entry. Integrating the array average
over the two offsets recovers the continuous integral exactly by change
of variables. The other two values can be held fixed anywhere inside
their cells, since the scores depend only on their cell labels.

Write $A_{xy},B_{xy}$ for the two scores. The first bidder's allocation
$q_1$ is nondecreasing along each row in $x$, the second bidder's $q_2$
along each column in $y$. For $r$ uniform on $(0,1)$ give a point to
bidder 1 if $q_1>r$ and to bidder 2 if $q_2\ge 1-r$. These choices cannot
overlap, and their means are $q_1,q_2$. Thus a deterministic selection
of disjoint row and column suffixes gives at least the fractional
weighted sum for some $r$. Empty suffixes are allowed.

Consider paths from $(0,0)$ to $(M,M)$ using right and up steps.
An up step at $(x,y)$ allows bidder 1 any suffix of row $y$ beginning
at or beyond $x$. A right step there allows bidder 2 any suffix of
column $x$ beginning at or beyond $y$. The choices are disjoint,
since whichever of the two steps comes later cannot claim their
intersection. Conversely, let $L_y$ and $J_x$ be the row and column
suffix starts of any disjoint selection, using $M$ for empty. Take
the up step for row $y$ at horizontal position
$\min_{s\ge y}L_s$. These positions are nondecreasing. If $J_x<M$,
every $L_s$ with $s\ge J_x$ exceeds $x$ by disjointness. The right
step for column $x$ therefore occurs by height $J_x$. This path
admits all the given choices.

Define $D(x,y)$ as the maximum remaining sum from a vertex to the
end. It equals zero on $x=M$ or $y=M$. The recursion is
\[
 D(x,y)=\max\left\{
 D(x,y+1)+\max_{a\ge x}\sum_{t=a}^{M-1} A_{ty},\
 D(x+1,y)+\max_{b\ge y}\sum_{t=b}^{M-1} B_{xt}
 \right\},
\]
where suffix starts may equal $M$. Write $W_{jl}(\alpha,\beta)=D(0,0)$.
Each fixed selection has affine score in the two offsets, since each
point stays in its original cell. Thus $W_{jl}$ is convex on the
closed square, using the affine extensions from within each cell.
The four-corner mean bounds the integral above by two applications of
the secant inequality. These endpoint scores need no assumptions on
allocations at the cell boundaries. Symmetry doubles the item bound,
and
\[
 \begin{aligned}\OPT&\le \frac{2}{4N^2M^2}
 \sum_{j,l}\sum_{\alpha,\beta\in\{0,1\}}W_{jl}(\alpha,\beta)
 \\&=\frac{154619366160837650896}{176120502681600000000}
 \ <\ 0.87791803797181
 \qquad(K=64).\end{aligned}
\]
The checker \prog{code/upper/path.py} uses \prog{code/upper/path.cpp} for the recursion.
It reads the same field, rescales endpoint units to $1/(2D_0K)$ and
uses integer arithmetic. Hence the final denominator is $4D_0N^4K^3$.
Transposing the array exchanges the two bidders and their offsets,
so it suffices to sum over $j\le l$ with multiplicity two off the
diagonal. The checker bounds every intermediate sum by twice the number
of points times the largest absolute encoded score and verifies that it
fits in a signed 64-bit integer. The final sum uses arbitrary precision.
An alternative recursion in \prog{code/upper/path-audit.cpp} subtracts the
opportunity cost of reserving each point for a row from the best
column-suffix baseline. It obtains the same integers.

\subsubsection{Testing the proposed allocation from the scores}\label{sec:diagnostic}
The following diagnostic uses the simpler rule of Section~\ref{sec:lower}
before any further price modifications. At the $36^4=1{,}679{,}616$
joint cell centers, the comparisons with the rounded and flattened
field give the same counts for each item.
\begin{center}
\begin{tabular}{lr}
\toprule
Comparison at the center & Count per item\\\midrule
Unused despite a positive score&15,081\\
Awarded at negative score&5,948\\
Awarded below the rival's score, own score nonnegative&16,052\\
Pointwise maximizing, including ties&1,642,535\\\bottomrule
\end{tabular}
\end{center}
The first bidder's maximal utility is zero at 816,270 centers.
These counts in \prog{code/upper/diagnose.py} locate disagreements. They are
neither continuum masses nor an estimate used in the proof. Many center
profiles lie on total-value ties.

The pointwise virtual winner itself fails. In units of $1/72$ take
$z=(55,71)$ and change the own report from $(67,51)$ to $(71,51)$.
The first-good scores, in units of $1/(4D_0)$, change from
$(520585468,518991672)$ to $(486699054,487294900)$ in bidder order.
The first bidder loses the first good when its value rises with the
second unchanged. The strict signs persist in small neighborhoods
within the cells. Thus a two-report incentive cycle rules out this
candidate, even up to null modifications. Both threshold tests use this monotonicity. Even the joint test drops
incentives linking goods.
The exact series proof avoids assuming those relaxations are tight.
\clearpage
\section{Related work: the dated source table}\label{ann:sources}
\subsection{Related work}\label{sec:lit}
The table lists the related records as of 20 December 2026. Dates in the table are in
2026. References link to pinned sources. The middle column gives the
earliest record located and the latest version inspected. A commit
date alone does not establish when a repository became public. Mirror
postings count once. Replay refers to the numerical checks in Annexes~\ref{sec:fang-independent} and~\ref{sec:audit}.

\begingroup\small\renewcommand{\arraystretch}{1.19}
\begin{longtable}{>{\raggedright\arraybackslash}p{.175\linewidth}>{\raggedright\arraybackslash}p{.23\linewidth}p{.5\linewidth}}
\toprule
Record & Dates and version & Result, scope and audit status\\\midrule
\endhead
Jiang, Parkes and Wang (2026)
& 8 Jun, arXiv v1
& Theorem 12 gives a lifted uniform grid upper bound. Reported
$0.8919$ in this model. Original learned array not replayed.
See the repair below.\\
EconCS Bench (2026)
& 18 Jun, file last changed 9 Nov \texttt{5fe2cb4}, head 11 Dec
& Asks for some continuous product instance, allowing unit demand or
additivity, with nonnegative payments. Status partial, citing
Liu et al. The present instance is within its scope. Our limit description is not a closed form, and we do not claim that it meets either stated goal.\\
Fang (2026)
& 26 Aug commit, current bracket 7 Sep, revision 14 Sep \texttt{fb8a122},
release 5 Oct
& Same four uniforms, withholding, expected transfers. Reserve
$83/10000$. Lower $0.8765143410$, upper on all mechanisms
$0.882351585489$. Replayed mathematics and independently integrated
the auction. The fixed-rule upper is distinct.\\
Liu, Liu and Wang (2026)
& 8 Oct, v2 on 23 Nov
& Theorem A gives a deterministic optimum for two-point marginals,
competing against randomized rules. Its support restriction excludes
this benchmark. Statement checked.\\
Butler (2026)
& 26 Nov, v5.0.0 \texttt{5472caf}
& Track 2 finer DSIC upper $0.8817556131$ replayed. Separate Lean
separation uses a coarser bound. Track 1 is unit demand with
$L+U^2$ values.\\
Atashbar (2026a)
& 28 Nov, v1.5 on 3 Dec, \texttt{f83e24e} and Hexagon v1 on 19 Dec
& Bayesian bracket $[0.893600608274,0.893926593180]$ and an earlier
Fang field reevaluated at $0.884476380$ for DSIC. Numerical checks
replayed. The gap paper credits Butler for earlier separation.\\
Okada and Mikami (2026)
& 28 Nov, v2 on 3 Dec, Lean \texttt{5765570} on 28 Nov
& Theorem 1 requires complete sale. Theorem 2 allows withholding for
a sufficiently large shift. Linked formalization covers the older
threshold. Statements checked.\\
Yin (2026)
& 13 Dec, arXiv v1, repository \texttt{b36be83} on 14 Dec
& Theorems 1--2 characterize the Bayesian optimum and prove strict
loss under dominant strategies for all $n,d\ge2$. No DSIC optimizer
identified. Statements and proof structure checked.\\
Atashbar (2026b)
& 18 Dec, Hexagon v1
& Appendix A uses specialists plus one flexible buyer. With two goods
there are three buyers and an asymmetric law. Reported additive optimum
$107/32+\sqrt2/24$. Statement checked.\\
\bottomrule
\end{longtable}
\endgroup

\paragraph{Sources and versions.}
The Zenodo records \href{https://doi.org/10.5281/zenodo.24789767}{Atashbar v1.5} (all versions 10.5281/zenodo.24637319) and \href{https://doi.org/10.5281/zenodo.25143133}{Yin v1} (all versions 10.5281/zenodo.25143132) were read through the Zenodo interface.
We did not read Adachi (2027) in full. We test the specific ray rule discussed
by Yin and attribute no general conclusion to that paper.

The gap repository's
v1.1 corrected the domain of its positive slack statement and Fang
provenance. Its v1.4 credited Butler. We know of no exact solution
for the stated unshifted, optional-sale instance.
Nor do we know of a comparison of deterministic and randomized
dominant-strategy revenue that decides this instance: the gap of
Atashbar (2026a) concerns the incentive requirement, and the sale and
shift assumptions of Okada and Mikami (2026) remain material.
Revision identifiers and audit links are in the bibliography and
companion files.

\paragraph{Where the hypotheses matter.}
In Okada--Mikami v2 let values be uniform on $[c,c+1]$.
A split penalty of $1/3$ relative to bundles yields the stated
compulsory-sale optimum $2c+637/810$. The optional-sale theorem adds a
bundle reserve $2c+\eta$, $\eta=(\sqrt{4c^2+6}-2c)/3$,
and gives $2c+637/810+\eta^3/12+3\eta^5/40$ for $c\ge91/15$.
Substitution of $c=0$ in the latter theorem is invalid. In the former,
$637/810$ is already below separate selling with withholding.
Yin's Bayesian comparisons average over a rival before testing deviations.
Atashbar's and Butler's realized participation constructions preserve
interim transfers for their Bayesian menus. Realized participation alone
does not strengthen a Bayesian incentive inequality.

\paragraph{Earlier routes and a local repair.}
The screening and field methods draw on Rochet (1987) and Giannakopoulos and Koutsoupias (2018). GemNet (Wang, Jiang and Parkes, 2024) makes learned menus compatible by grid price adjustments with a safety margin. Its Table~2 reports $0.878$ for this setting, and Jiang, Parkes and Wang (2026) quote $0.876$ for it. Neither value is certified, and three decimals are insufficient for a fine ranking. A value of $0.878$ is compatible with our enclosure only if the unrounded revenue lies below $0.877918$. For several bidders and items, Gonczarowski and Weinberg (2021, Appendix~A, Open Problems~2 and~3) leave open whether approximately DSIC auctions can be made exactly DSIC with negligible revenue loss. Our transfer does not settle that question, since it starts from an exactly incentive-compatible array for the discretized prior.
For Jiang, Parkes and Wang (2026), distinguish the uniform upper bound (33) from the pointwise within-cell identity stated after their Theorem~12 (equation and theorem numbers as in the PDF of arXiv v1). In our reading that identity needs an extra term; the bound (33) itself still holds by the following argument. Independently spreading the
endpoints in (24) leaves an extra term. For a grid parent $w$ and mesh
$\Delta$, the incoming coordinate mean in a cell is its upper endpoint
minus $\Delta/2$. Substituting into the score gives, coordinatewise,
\[
 \Phi(v)=\Phi_{\rm grid}(w)-(w-v)+
 \alpha(w)\,[v-(w-\Delta/2)],
\]
where $\alpha$ is incoming mass divided by grid mass. For two equally
likely points $1/2,1$ with the top mass sent to the bottom and all
accumulated mass then sent to the sink, the extra term is $-1/8$ at
$v=1/8$. The stated upper inequality still follows. Apply the finite
dual to the shifted payments of Section~\ref{sec:grid} at a fixed
common offset, then subtract the allocation-dependent payment adjustment
\emph{before} maximizing virtual welfare. This leaves exactly
$\Phi_{\rm grid}-d$ on the right. Average the offsets. No limiting
exchange of optimizers is required. A small correction in a lifted upper
inequality does not by itself furnish a feasible reverse transfer or
an attaining rule. Our proof is independent of the interpretation of
the convergence claim in that paper.
\clearpage
\section{Structural results on optimal auctions}\label{ann:structure}
\subsection{Deterministic attainment and the need for lotteries}
\label{sec:detproof}

Call an allocation deterministic if each item goes to one bidder or
is withheld at every profile, with no randomization. For any normalized
mechanism $M$ put
\[
 C(M)=\int_{D^2}\sum_{i,j}x_{ij}(1-x_{ij}).
\]
This is the expected sum of the conditional variances of the item
indicators. It vanishes precisely for allocations deterministic almost
everywhere. The following result rules out a possible distinction
between almost-everywhere and everywhere determinism, and between
attainment and equality of suprema.

\begin{theorem}[Deterministic attainment and a uniform need for lotteries]\label{thm:detcomp}
The deterministic revenue supremum is attained by a Borel mechanism.
Every normalized mechanism with $C(M)=0$ has a deterministic Borel
version agreeing almost everywhere in allocations and payments.
Moreover, among all unrestricted optimizers there is one of least
cost $C$; write $C_*$ for this least cost. Exactly one of the following alternatives holds.
\begin{enumerate}
\item A deterministic mechanism attains the unrestricted optimum.
\item There exist $\delta,\eta>0$ such that every mechanism earning at
least $\OPT-\delta$ has $C(M)\ge\eta$.
\end{enumerate}
The first alternative is equivalent to $C_*=0$.
\end{theorem}

Since capacity gives $\sum_{i,j}x_{ij}(1-x_{ij})\le1$ at every profile,
the second alternative implies that every mechanism earning at least
$\OPT-\delta$ has a fractional marginal on a set of profiles of measure
at least $\eta$.

For a single buyer, existence of a deterministic optimum follows from
compactness of the allocation set (Hart and Nisan 2026, Theorem~1). With
two bidders, the allocations available to one bidder depend on the rival's
report through joint capacity, and pointwise limits of deterministic
mechanisms can be fractional. The graph argument below addresses this.
For finitely many alternatives and independent atomless types, Chen, He, Li
and Sun (2019) show that every Bayesian incentive-compatible mechanism has a
deterministic Bayesian incentive-compatible mechanism with the same interim
allocation probabilities and interim expected utilities. Their result is
stated for Bayesian incentive compatibility; Theorem~\ref{thm:detcomp}
concerns dominant-strategy incentive compatibility.

\begin{proof}[Proof of Theorem~\ref{thm:detcomp}]\mbox{}

\paragraph{Compact menus.}
Let $K$ be the compact metric space, in uniform norm, of convex
functions on $D$ vanishing at zero, nondecreasing and $1$-Lipschitz
in each coordinate. Compactness follows from uniform boundedness,
equicontinuity and closedness. In this space the deterministic menus
form the compact subset $K_0$ of functions
\[
 f(t)=\max_{S\subseteq\{1,2\}}\{t\cdot{\bf 1}_S-P_S\},
 \qquad 0\le P_S\le |S|.
\]
Indeed the price box is compact and the map to functions continuous.
Use the canonical prices $P_S(f)=\max_{t\in D}(t\cdot{\bf 1}_S-f(t))$,
continuous in $f$. They reproduce every $f\in K_0$. More generally,
if the gradient of $f\in K$ has zero-one coordinates almost everywhere,
the canonical planes support $f$ with equality at each interior point
of differentiability with such a gradient. Equality on a dense set
suffices. Conversely the four-plane representation gives zero-one
gradients away from finitely many tie lines.

Define on $K$
\[
 r(f)=\int_D(t\cdot\nabla f-f),\qquad
 c(f)=\int_D\sum_j\partial_j f(1-\partial_j f).
\]
Both are continuous. For a uniformly convergent sequence the gradients
converge at every interior point of simultaneous differentiability of
the sequence and limit. Indeed every cluster point is a supporting slope
of the limit by uniform convergence and therefore its unique gradient.
All gradients lie in the unit square. Almost-everywhere differentiability
and dominated convergence apply. In particular $K_0=\{c=0\}$.

\paragraph{Compatibility at ties.}
An element $(z,f)\in D\times K$ describes bidder 1's menu against
report $z$. An element $(v,g)$ describes bidder 2's menu against $v$.
They are compatible if there are supporting slopes of $f$ at $v$ and
$g$ at $z$, both in $D$, whose sum is at most $(1,1)$.
This relation is closed, since the slopes lie in a compact set and
all supporting inequalities pass to limits. For $K_0$ we can instead
demand a disjoint pair of active bundles, which is a closed condition
by the canonical prices and the finite number of pairs.

For this two-item problem the two conditions on $K_0$ agree even at
the edges. First, every supporting slope in $D$ of a four-plane menu
at a point $v$ is a convex combination of active bundle indicators.
For clarity, the full relative subdifferential is the convex hull of
the active slopes plus the outer normal cone to $D$ at $v$. Indeed,
if a supporting slope lay outside that closed convex sum, a separating
direction would have nonpositive dot product with every outer normal.
A short step along it stays in $D$ and the directional derivative of
the finite maximum is the largest active directional slope, contradicting
separation. Thus relative to a mixture of active bundles only decreases
at zero coordinates and increases at unit coordinates can occur.
Removing a zero-valued item or adding an item valued at one preserves
activity at canonical prices. The modified affine plane through the
same utility is lower everywhere on $D$, hence supports there and has
the canonical price by contact. Randomly remove or add those coordinates
in the original mixture with the probabilities needed to obtain the
specified marginals. This proves the assertion.

Suppose two families of active sets admit mixtures with combined
marginals at most one per item. If no disjoint pair exists, neither
family contains the empty set. If both contain only the bundle, capacity
fails. Otherwise, say the first contains the singleton $\{1\}$. Every
set in the second contains 1. Capacity then requires the first mixture
to be concentrated on $\{2\}$. Every set in the second must consequently
contain 2 as well, a contradiction. The other choices of singleton
and bidder follow by relabeling.

\paragraph{Closed graphs and measurable choices.}
For each bidder use a compact subset $\Gamma_i\subset D\times K$
projecting onto all of $D$. Require every pair in
$\Gamma_1\times\Gamma_2$ to be compatible. Every normalized mechanism
gives such graphs by closing the graphs of its rival-to-utility maps.
The independent arguments $z$ and $v$ range over the full product,
so pairwise compatibility holds before closure and persists afterwards.
For completed Lebesgue measurability the utility maps into $K$ are
measurable in the completion. To see this, recover their values at each
rational own type by averages over shrinking neighborhoods and Fubini,
and use a countable dense set to test the uniform norm.

For $C(M)=0$ restrict first to the conull sets of rival reports with
utilities in $K_0$, then take the closures. Their projections are still
all of $D$ by compactness. Retain Borel versions of the original menus
wherever their graphs belong to these closures, and on the remaining
(null, Borel) set of rival reports select menus from the fibers by the
Borel selection described below. Borel versions exist by replacing
countably many finite-valued approximants on null sets and taking their
pointwise limit wherever it exists. Select the first disjoint active pair
in fixed bundle order at every profile, charging the canonical prices.
Both bidders get a maximizing option from a fixed menu at every report.
This gives the Borel deterministic version since at differentiability
points the supporting slope and payment are unique. This argument does
not require the original rule to use deterministic tie breaking.

The pairs of compatible graphs form a compact family in Hausdorff
distance. For example, extract uniformly convergent subsequences of
their distance functions by equicontinuity. Compactness shows that the
limits are the distances to their zero sets, by taking convergent
subsequences of closest points. Full projections and pairwise
compatibility pass to these limits by closedness. The same proof works
inside $D\times K_0$.

For continuous $h$ on $K$, a maximum over a graph fiber $\Gamma_i(z)$
is upper semicontinuous in the graph and $z$, by extracting convergent
maximizers. We use Borel choices maximizing $h$, and when required
minimizing $c$ among these maximizers. Here is an explicit justification.
For every fixed closed subset $F$ of $K$, the maximum of $h$ restricted
to $\Gamma_i(z)\cap F$ is Borel, with value $-\infty$ on empty fibers.
Equality with the unrestricted maximum tests whether a maximizing point
is present. For any rational $s$, use $F\cap\{c\le s\}$ in this test
to recover the minimum cost among maximizing points in $F$, taking
$+\infty$ if absent. Comparing that value with the global minimum cost
among maximizers tests intersection with the desired compact set.
Take successive finite closed covers of $K$ of diameter tending to zero
and at each stage intersect the current set with the first member still
passing this test. The nested intersections determine a Borel choice.
The same construction with compact slope boxes and the closed support
constraints gives Borel joint slope choices for a chosen pair of menus.
Thus all such selections implement truthful, feasible mechanisms.
Conditional expected payments and variance costs equal $r,c$ by
uniqueness of the gradient almost everywhere.

\paragraph{Optimization.}
For $\lambda\ge0$ write
\[
 A_\lambda(\Gamma)=\sum_i\int_D
          \max_{f\in\Gamma_i(z)}[r(f)-\lambda c(f)]\,dz .
\]
This is upper semicontinuous in the graphs by the fiber result and
reverse Fatou. Maximizing $A_0$ over compatible graphs on $K_0$ and
selecting maximizing menus proves deterministic attainment. Over $K$,
$A_0\le\OPT$ by implementation.

Now take any sequence whose revenues tend to $\OPT$ and whose costs
tend to $a$. Close its graphs as above and extract a Hausdorff limit
$\Gamma$. Since each envelope dominates the original integral, for
every $\lambda\ge0$ we have $A_\lambda(\Gamma)\ge\OPT-\lambda a$,
so $A_0(\Gamma)=\OPT$. On each compact fiber the right derivative of
$\max(r-\lambda c)$ at zero equals minus the least $c$ among maximizers
of $r$. Indeed, compare with such a maximizer in one direction, and
in the other take a convergent subsequence of maximizing points as
$\lambda$ tends to zero. Its limit maximizes $r$. Difference quotients
are uniformly bounded by $\max c$, so the derivative passes through
the integral. Consequently choosing revenue-maximizing menus of least
cost on the limiting graphs gives an optimizer with cost at most $a$.

Apply this to an optimizing sequence for the infimum of costs among
optimizers. This proves attainment of $C_*$. If $C_*=0$, the
deterministic version already proved applies. Otherwise every sequence
approaching optimal revenue has lower limiting cost at least $C_*$, by
the same argument along subsequences. Taking $\eta=C_*/2$ gives the
claimed dichotomy. Normalizing transfers leaves allocations unchanged
and weakly increases revenue, so the conclusion also covers signed
transfers.
\end{proof}
\subsection{Restrictions on every optimizer}\label{sec:lowmenus}
The next results concern a normalized revenue maximizer. They apply
both to the unrestricted optimum and to an optimum within deterministic
mechanisms. In either case they hold on a conull set of rival reports for
each bidder. The set is independent of all own reports and all deviation
comparisons. Write $u$ for one such conditional utility and $R$ for its
expected payment over own types.

\subsubsection{Exclusion and price floors}
For a bounded function $g$ define
\[
 L(g)=\int_0^1\big[g(1,y)+g(y,1)\big]\,dy-3\int_D g.
\]
Integration by parts along coordinate lines gives $R=L(u)$. For any
$a>0$ one can charge an additional entry fee $a$ on the slice and
drop bidders whose old utility is at most $a$. The new utility is
$(u-a)_+$, supported by the old allocation above $a$ and zero elsewhere.
This weakly decreases both allocations pointwise and hence preserves
joint capacity without any changes to the opposite bidder.

For each rational $a>0$ this change can be made on precisely the rival
slices where it is profitable. Measurability follows by integration,
up to null rival slices which can be left unchanged. Optimality and
countability imply $L(\min(u,a))\ge0$ simultaneously for all positive
rational $a$ on almost every slice. Continuity extends this inequality
to all $a>0$. Divide by $a$ and let $a$ decrease to zero to obtain
\begin{equation}\label{eq:activebound}
 3\,|\{u>0\}|\le
 \int_0^1\big[{\bf 1}_{u(1,y)>0}+{\bf 1}_{u(y,1)>0}\big]\,dy
 \le2 .
\end{equation}
Here $|\cdot|$ denotes area. In particular the zero-utility set
$Z=\{u=0\}$ has area at least one third. Its gradient is zero almost
everywhere there, since differentiable interior minima have zero gradient.

Consider \emph{any} report plane on the slice. Order the coordinates so
that its marginal probabilities are $a\ge b\ge0$ and write $p$ for its
expected charge. The set $Z$ lies in the half-plane $ax+by\le p$. Thus
\begin{equation}\label{eq:pricequantile}
 p\ \ge\
 \begin{cases}
 a/3+b/2,&b\le2a/3,\\
 \sqrt{2ab/3},&b\ge2a/3 .
 \end{cases}
\end{equation}
Indeed for $a>0$ the area below level $s\in[b,a]$ is
$(s-b/2)/a$ and for $0\le s\le b$ with $b>0$ it is $s^2/(2ab)$.
The bound follows by setting the area to $1/3$. It is at least
$(a+b)/3$, as is also seen by checking the two intervals separately.
Consequently the \emph{whole square} $[0,1/3]^2$ lies in $Z$ and
a full bundle costs at least $\sqrt{2/3}$. The same conclusions apply
to any supporting plane with slope in $D$, including one not chosen
at a tie.

\paragraph{A strict improvement for singleton slopes.}
Suppose $a>0$, $b\le2a/3$ and $p\le a$. Put
$\delta=(p-b/2)/a-1/3\ge0$ and $s=(p-b)/a$. Then
\begin{equation}\label{eq:feeextra}
 6\delta\ \ge\ a(s-3\delta)_+^2 .
\end{equation}
Indeed $[0,s]\times[0,1]$ is contained in the half-plane, of which
at most area $\delta$ lies outside $Z$. For $0<\lambda\le1$ let
$g=\min(u,\lambda)$. For fixed $x\le s$, $g(x,1)$ is at most the
length on that vertical line outside $Z$, by the vertical Lipschitz
bound if there is a zero and by $g\le1$ otherwise. Thus the two edge
integrals of $g$ sum to at most $(2-s)\lambda+\delta$.
Since $u\ge(ax+by-p)_+$ and the area below a level of $ax+by$ grows
at rate at most $1/a$ by horizontal slicing,
\[
 \int_D g\ \ge\ \int_0^\lambda
          (2/3-\delta-t/a)\,dt .
\]
Insert this into $L(g)\ge0$ and maximize
$\lambda(s-3\delta)-3\lambda^2/(2a)$ on $[0,1]$. This proves
\eqref{eq:feeextra}. In particular a sure singleton has
\[
 p\ge(15-\sqrt{117})/12 > 1/3 ,
\]
by solving $6(p-1/3)\ge(1-2p)_+^2$. A deterministic optimum therefore
excludes the entire square of that side length, using the bundle floor
above as well. If $P,Q$ are its two canonical singleton prices,
then $PQ\ge1/3$ since $Z\subseteq[0,P]\times[0,Q]$.

\subsubsection{An exact menu against low reports}
Let $A=2/3$, $B=(4-\sqrt2)/3$ and $k=B-A$. For almost every rival
report in $[0,1/3]^2$, every normalized optimizer has utility
\begin{equation}\label{eq:lowmenu}
 f(x,y)=\max(0,x-A,y-A,x+y-B)
\end{equation}
for \emph{every} own type. The same conclusion holds for deterministic
optimizers with the larger low square of side $(15-\sqrt{117})/12$.
Allocations and payments on such a slice follow uniquely off its tie
lines. The menu \eqref{eq:lowmenu} is the optimal single-buyer menu for two
independent uniform goods that Daskalakis, Deckelbaum and Tzamos (2017,
Section~5.1, Example~1) attribute to Manelli and Vincent. Below we
show that every optimal auction must offer it against almost every low
rival report, and we prove that its utility is the unique optimum of the
one-buyer problem.
 The assertion about the utility requires uniqueness in the
two-good monopoly problem, which we prove next.

\paragraph{Monopoly calculation.}
Optimality of this menu is shown in Daskalakis, Deckelbaum and Tzamos
(2017, Section~5.1, Example~1). For uniqueness we use a symmetric version
of the conditional field of Fang (2026).
For $0\le x<A$ set $\ell(x)=\min(A,B-x)$,
$h(x)=3\ell(x)-2$, and for $x\ge A$ put $h(x)=1$.
Let $H(x)=\int_x^1 h(s)\,ds$.
Then $H$ vanishes on $[0,k]$ and is positive on $(k,1)$ because
$3(A-k)^2/2=1-A$. Take
\begin{align*}
 W_1(x,y)&=3(x-A)_++3H(x){\bf 1}_{y>A},\\
 W_2(x,y)&=3(y-\ell(x))_+{\bf 1}_{x<A}
                  +3h(x)(y-A)_+ ,
\end{align*}
where the first term in $W_2$ is defined as zero for $x\ge A$.
Both components are nonnegative. For $x<A$ and $A\le y\le1$,
the second component interpolates between $3(A-\ell(x))$ and $1$.
The normal traces are zero at the lower faces and one at the upper
faces. Differentiating in the respective own coordinates gives
$\operatorname{div}W=3{\bf 1}_{f>0}$ almost everywhere. The components
are absolutely continuous in their respective directions. Average
this field with the field obtained by exchanging coordinates and
components, writing $\bar W$ for the result. Integration by parts yields
\[
 R=\int_D \bar W\cdot\nabla u-3\int_{\{f=0\}}u
   \le\int_D(\bar W_1+\bar W_2).
\]
Up to boundary lines, $\bar W_j$ is strictly positive everywhere
where option \eqref{eq:lowmenu} awards item $j$, and zero where it
does not. For example, in the middle triangle $x,y<A$, $x+y>B$,
the second component and its exchanged counterpart give both
strict inequalities. For $x>A$ the first item always has positive
weight, and the second has positive weight precisely when $y>k$.
Thus $f$ realizes equality. Equality for any other $u$ requires
$u=0$ on the exclusion polygon by continuity and both slopes one
almost everywhere in the bundle region. On the singleton region
$x>A,\ y<k$ the first slope equals one almost everywhere, giving
$u=x-A$ from the edge $x=A$ by absolute continuity and continuity.
Exchange the roles for the other singleton. On the connected interior
of the bundle region, $u-x-y$ has gradient zero almost everywhere
and hence is constant. Continuity fixes that constant at $-B$.
This proves uniqueness.

\paragraph{Return to the auction.}
Zero the allocation and charge on every zero-utility report. This
preserves the support inequalities, affects revenue only on a null
set, and preserves capacity. For each bidder zero out its entire
mechanism on any exceptional rival slices where the exclusion
conclusion failed, using a measurable null superset. The bidder
now always gets nothing when its own report lies in the low square,
whatever the opponent reports. One may therefore replace either
bidder's menus against all rival reports in that square by
\eqref{eq:lowmenu}, taking empty at zero utility. This cannot clash with
the other bidder and never sacrifices conditional revenue.
Optimality forces equality almost everywhere on the replaced slices.
The preceding uniqueness argument gives \eqref{eq:lowmenu} there,
including the original utilities before the zeroing changes.
\subsubsection{When another bidder must block a price cut}
\label{sec:contact}

Fix a bidder and, as before, a rival report $z$ outside a null set
independent of the options considered below. Write $u(v)$ for the
conditional utility and $y(v)=x_{-i}(z,v)$ for the other bidder's
allocation. For any nonzero allocation $q\in[0,1]^2$ define its
canonical price and contact set by
\[
 P(q)=\max_{v\in D}\{v\cdot q-u(v)\},\qquad
 K(q)=\{v:v\cdot q-u(v)=P(q)\}.
\]
Write $W(q)=\{v:q+y(v)\not\le(1,1)\}$, with the comparison taken
coordinatewise. In the deterministic class restrict $q$ to zero-one
vectors.

\begin{proposition}[Contact sets of price cuts]\label{prop:contact}
For a normalized optimum the following implications hold.
\begin{enumerate}
\item If $W(q)$ has zero area in some relative neighborhood of
$K(q)$, then
\[
 3|K(q)|\ \ge\ \int_0^1
 \big[{\bf 1}_{K(q)}(1,t)+{\bf 1}_{K(q)}(t,1)\big]\,dt.
\]
\item Under that same hypothesis, $q=(1,1)$ requires
$(1/2,1/2)\in K(q)$, and $q=(1,0)$ requires
$(2/3,0)\in K(q)$. The analogous statement holds for item 2.
Thus, for example, a canonical singleton price above $2/3$ requires
the opponent to receive positive probability of that item on a set of
positive area in \emph{every} neighborhood of its contact set.
\end{enumerate}
\end{proposition}

\begin{proof}
For any $p>0$ let $d(v)=(v\cdot q-p-u(v))_+$. If $W(q)$ has zero
intersection area with $\{d>0\}$, optimality implies $L(d)\le0$.
Indeed offer $q$ for $p$, retaining the old choice at equality.
This increases utility by $d$ and changes revenue by $L(d)$.
For rational parameters one can apply this test on all profitable
rival slices passing the area test, a measurable selection by Fubini.
The resulting menus are truthful with capacity almost everywhere.
To restore it everywhere, take the support of the law of each
rival-report and menu pair in $D\times K$ as in
Section~\ref{sec:detproof}. Independence gives the product law.
The compatibility condition holds almost everywhere and is closed,
so it holds everywhere on the product of the two supports. Retain
the menus at almost every rival report and fill the remaining fibers
from the supports, selecting joint slopes or disjoint bundles as
appropriate. This preserves the revenue. Thus the inequality holds
on a common conull set for all rational parameters. Approximate
arbitrary $q$ from below and $p$ from above by rationals. The sets
of strict improvements only shrink and $L$ is continuous in uniform
norm. The same conclusion holds for all these tests.

For $p=P(q)-\epsilon$ with sufficiently small positive $\epsilon$,
the improvement set lies in the specified neighborhood by compactness.
The price is positive by \eqref{eq:pricequantile}. Now
$d/\epsilon\to{\bf 1}_{K(q)}$ pointwise, including on the edges.
Bounded convergence gives the first assertion.

For the full bundle, suppose $(1/2,1/2)\notin K(q)$ and choose the
price close enough to $P(q)$ that the closed improvement region
$\{v:v\cdot q-p-u(v)\ge0\}$ still misses the center.
For every $0<t<P(q)-p$ the set $E=\{d>t\}$ is convex, increasing
in both coordinates and of positive area. Its closure avoids the
center, so separation by a line through the center gives $|E|<1/2$.
Let $a,b$ denote its top and right lengths. It lies in the top-right
rectangle of widths $a,b$. We claim $3|E|<a+b$.
For $a+b\ge3/2$ this follows from $|E|<1/2$. For $a+b<3/2$
and $\min(a,b)\le1/2$ use $|E|\le ab$ and $1/a+1/b>3$.
In the remaining case the rectangle contains an excluded lower-left
piece of area $(a-1/2)(b-1/2)$, since $E$ is increasing and misses
the center. Thus
$|E|\le(a+b)/2-1/4<(a+b)/3$.
Integrating in $t$ gives $L(d)>0$, a contradiction.

For the first singleton, the gain is nondecreasing in the first
coordinate and nonincreasing in the second. If $(2/3,0)$ is outside
the contact set, a sufficiently small price cut has all its positive
levels confined to a strip of width strictly below $1/3$ against
the right edge. The area of each level is bounded by that width
times its right-edge length, again giving $L(d)>0$.
Finally a price above $2/3$ precludes contact at $(2/3,0)$ by
nonnegative utility.
\end{proof}
\subsubsection{A menu is the envelope of its planes touching the boundary or tight capacity}
\label{sec:affineslack}
Fix a bidder in an unrestricted normalized optimizer. On a rival
slice write
\[
 s(v)=1-\max_j\{x_{ij}(v,z)+x_{-i,j}(z,v)\},\qquad
 J=\partial D\ \cup\
 \{v:\operatorname*{ess\,inf}_{w\in B(v,\epsilon)\cap D}
 s(w)=0\ \text{for every }\epsilon>0\}.
\]
Thus $J$ is closed. In the interior it records where at least one
item's capacity comes arbitrarily close to being used up, in the
essential sense. Write $P(q)=\max_t\{t\cdot q-u(t)\}$ and
$K(q)=\{t:t\cdot q-u(t)=P(q)\}$ on the slice.
\begin{proposition}[Envelope of planes touching the boundary or tight capacity]\label{prop:slack}
For almost every rival report, simultaneously at all own types,
\[
 u(v)=\max_{\substack{q\in D\\ K(q)\cap J\ne\varnothing}}
       \big(v\cdot q-P(q)\big).
\]
Every point outside $J$ lies on a nontrivial segment to $J$ on which
$u$ is affine. At any interior point outside $J$ where a second-order
Taylor expansion exists, the Hessian has rank at most one.
\end{proposition}
\begin{proof}
Let $O$ range over the countable collection of finite unions of open
rational rectangles with closures inside $(0,1)^2$. Consider a fixed
such union and rational $0<\eta<1$. On slices with
$s\ge\eta$ almost everywhere in $O$ put
\[
 e_O(v)=\max_{\substack{q\in D\\ K(q)\cap(D\setminus O)\ne\varnothing}}
                   \big(v\cdot q-P(q)\big).
\]
The maximum exists by compactness and includes the zero plane. It is
convex, belongs to the normalized utility class and equals $u$ on
$D\setminus O$ by the original supporting inequalities. It is at most
$u$ elsewhere. Measurability follows since the price is continuous in
the uniform norm of the utility and in $q$, and contact with a fixed
compact set is a closed condition. Taking a maximum over the compact
slope set with this closed constraint is upper semicontinuous.
The test on $s$ is measurable up to null rival slices by Fubini.

Replace the utility by $(1-\eta)u+\eta e_O$ on the selected slices.
Keep the old allocations outside $O$, since their supporting planes
also occur in the maximum defining $e_O$. Inside $O$ mix the old slopes
with maximizing slopes of $e_O$ at weight $\eta$. Such slopes can be
chosen measurably by nested closed boxes as before. Each coordinate
increases by at most $\eta$, so capacity holds almost everywhere.
The simultaneous support or dyadic repair gives pointwise feasibility
without changing revenue. Since utilities on all four outer edges
are unchanged, integration by parts gives the exact conditional gain
$3\eta\int_D(u-e_O)$. It cannot be positive on a positive-measure set
of slices. By continuity and countability, outside a common null set
of rival reports we have $u=e_O$ for every eligible $O,\eta$.

On such a slice cover $D\setminus J$ by rational rectangles whose
closures lie in the interior and on each of which the slack has
strictly positive essential infimum. Take increasing finite unions
exhausting this open set, decreasing $\eta$ as necessary. At fixed
$v$, for each union choose a supporting slope realizing the maximum
and a contact point outside the union. Pass to a convergent subsequence
of these pairs. The limiting contact point belongs to $J$ and
the same limiting plane supports there and at $v$. Convexity gives
equality along the joining segment. At a point outside $J$ with a
second-order expansion, this gives a nonzero direction of zero
quadratic form. Convexity makes the Hessian positive semidefinite,
proving the rank bound.
\end{proof}
\subsection{Competition must sometimes help a buyer}
\label{sec:forced}
Write $A=2/3$, $b_*=(4-\sqrt2)/3$ and $f$ for the utility
in \eqref{eq:lowmenu}. Define the polygons
\[
 E=\{f=0\},\qquad
 E'=\{(x,y):0\le x,y\le A,\ x+y\le31/36\}\subset E.
\]

\begin{theorem}[Competition must sometimes help a buyer]\label{thm:help}
In every revenue maximizer, for \emph{each} bidder there is a positive
measure of profiles at which its own type belongs to $E'$ and it
receives an item with positive probability. This holds also for
maximizers within deterministic mechanisms. On a positive measure
of rival slices, the normalized utility of this bidder is strictly
above $f$ on a nonempty open set of own types and strictly below $f$
on another. Consequently it cannot be monotone in the rival report
in either direction, even up to almost-everywhere changes.
\end{theorem}

\begin{proof}
Suppose one particular bidder, called bidder 1, never receives an item
on $E'$ except possibly at a null set of profiles. Use the very same
rounded scores and the proof of Section~\ref{sec:threshold}. The
calculation will keep the threshold restriction for bidder 1 only.
This is important because the hypothesis need not apply to bidder 2.

Fix the cells $j,l,k$ of that proof, still with $N=36$.
Write $j+u$ for $N$ times bidder 1's second value. For $j<24$,
a sale of item 1 to this bidder requires its first value in cell units
to be at least $\min(24,31-j-u)$, up to endpoints. Replace $u$ by
$s/R$ on $((s-1)/R,s/R]$, $R=16$. This relaxes the restriction
and has no effect on the scores. If $j\le6$, bidder 1 can first
win in cell $24$. If $7\le j\le23$, the first available cell is
$i=30-j$ and only its final fraction $s/R$ is available. When
$j\ge24$, allow every cell. By Fubini and monotonicity the threshold
decomposition still applies along almost every line.
The supremum over these restricted thresholds remains convex in
bidder 2's within-cell offset, since each fixed threshold gives a
convex function. The same $K=32$ trapezoidal bound therefore applies.

Here are details of the integer calculation. At each trapezoidal node
let $a\le b$ be the own endpoints and $y$ the rival score truncated
below at zero, in units $1/(2D_0K)$ with $D_0=10^8$.
Start with $2y$ for each cell, in the finer units $1/(4D_0K)$.
Switching the full cell to bidder 1 adds $a+b-2y$.
A threshold within a cell adds at most the integral of the positive
score difference on its allowed part. Multiply these gains by $R^2$.
With $s=R$ for a fully available cell, write $d=Rb-(b-a)s$.
The upper-rounded gain for this threshold cell is
\[
 \begin{cases}
 0,& Ry\ge Rb,\\
 s(d+Rb-2Ry),&Ry\le d,\\
 \lceil R^2(b-y)^2/(b-a)\rceil,&d<Ry<Rb .
 \end{cases}
\]
These are the zero, trapezoid and triangle integrals. For the cells
after the first available one, and for the first available cell when
$j\le6$ or $j\ge24$, the programs round the triangle before scaling,
$R^2\lceil(b-y)^2/(b-a)\rceil$, which is larger and still an upper bound;
the integer below uses this rounding. Add the
signed gains of every full cell to its right, and maximize over
threshold positions, allowing also no switch. In the first program
the triangle is evaluated by adding back the negative triangle,
which gives the identical ceiling.

Sum over $j,l,k$, the $R$ equally weighted positions and the $K+1$
trapezoid nodes with weights $1,2,\ldots,2,1$. Relabeling items gives the identical upper bound on item 2, irrespective of any
symmetry in the mechanism. Thus the factor two cancels the two in
the denominator of the trapezoid rule. The result is
\[
 R_{\rm total}\le
 \frac{2471232742860947496173}{4D_0K^2N^4R^3}
 =\frac{2471232742860947496173}{2817928042905600000000}
 <R_{\rm det}
\]
by Section~\ref{sec:lower}. The programs \prog{code/phase/passive.py}
and \prog{code/phase/passive_independent.py} compute this sum in
different ways. This proves the first claim.

For the second, discard boundary and nondifferentiability points.
A positive allocation at an interior differentiability point forces
strictly positive utility, since an interior minimum has zero gradient.
Thus on a positive measure of rival slices a positive area of $E$ has
been lost from the exclusion set. But $|E|=1/3$, and
\eqref{eq:activebound} forces at least this much exclusion on every
regular slice. Some positive area outside $E$ must now have utility
zero. Both strict comparisons with $f$ extend to open sets by
continuity. Almost every such rival point has strictly positive
coordinates and hence dominates a positive area of low rival reports
where the utility is $f$ by \eqref{eq:lowmenu}. Fubini gives a
positive measure of violations in either direction.
\end{proof}

\paragraph{Which reports must generate a sale?}
There is also a more localized, existential constraint. For at least
one bidder and one physical item, there must be a positive measure
of sales with positive probability on the following set. Write $(x,y)$
for the bidder and $(t,r)$ for the rival in that item order. With
zero-based cell indices $i,j,k,l$ respectively, require
\[
 i<24,\qquad i+j+2\le29,\qquad k<12,\qquad l\ge24 .
\]
In particular $x<A$, $x+y\le29/36<\sqrt{2/3}$, $t<1/3$ and $r\ge A$
up to endpoints. In a deterministic optimizer this forces a singleton
price strictly below $A$ against some rivals whose other value
exceeds $A$. Indeed a bundle costs at least $\sqrt{2/3}$ and the
sale must give strictly positive utility almost everywhere.

To verify the constraint, assume all four orientations have zero
allocation there. In the pointwise bound of Section~\ref{sec:field},
use zero in place of that bidder's score on the indicated cells.
The two rival restrictions on the same item can overlap.
The saving from deleting both scores is at least the sum of the
two individual savings, since
$\max(0,a,b)\le\max(0,a)+\max(0,b)$ also after averaging and
rounding each term up to the same lattice. Let $S=10^{10}$. In units of $1/(2D_0S)$, summed over all $N^4$ cells, one
unrestricted item gives $U=1474642306458459716476385$ and deleting
one bidder's scores on that item saves $J=851475717617948881703$. With
both bidders deleted and the identical second item, the bound is
\[
  (U-2J)/(D_0 S N^4)<R_{\rm det}.
\]
The integer computations are in \prog{code/phase/forced.py}.
\subsection{No common potential can attain the optimum}
\label{sec:commonpotential}

Write $v,w$ for the reports of bidders 1 and 2 and use the joint
allocation vector $X(v,w)=(x_1(v,w),x_2(w,v))$ in this order.
Consider mechanisms admitting a Lipschitz function $F$ on $D^2$ and
a fixed nonzero real $4\times4$ matrix $M$ such that
\begin{equation}\label{eq:jointpot}
 \nabla F=M X\quad\text{almost everywhere}.
\end{equation}
The gradient may equivalently be read in the weak sense.
Neither invertibility of $M$ nor joint convexity of $F$ is required.

\begin{theorem}[No common potential]\label{thm:nopot}
The supremum of revenue over feasible mechanisms satisfying
\eqref{eq:jointpot} is strictly below $\OPT$. The same strict gap
holds for report-independent mixtures of these mechanisms.
In particular it holds for affine maximizers over arbitrary ranges
of feasible lotteries, with fixed nonnegative bidder weights not
both zero and arbitrary outcome-specific costs.
\end{theorem}

Indeed, suppose each report profile selects a maximizer over
outcomes $o$ of
\[
  \alpha_1 v\cdot q_o+\alpha_2 w\cdot r_o-c_o ,
\]
where $q_o,r_o$ are the marginal allocations of the outcome. The
finite maximum value (over a possibly infinite range) is Lipschitz
by boundedness of the slopes. Every chosen slope supports it, so
at differentiability points all maximizers give its gradient.
This gives \eqref{eq:jointpot} with scalar diagonal blocks,
also when tied maximizers are mixed. No payment formula is presumed
beyond the constraints of the problem.

\begin{proof}
First suppose an optimizer satisfies \eqref{eq:jointpot}.
Normalize its utilities as in Section~\ref{sec:model}, preserving
the allocation almost everywhere and the optimal revenue.
Center $F$ at the joint origin. Use $A=2/3$, $B=(4-\sqrt2)/3$,
$k=B-A$ and the monopoly utility $f$ from \eqref{eq:lowmenu}.
Write
\[
 E=\{f=0\}=\{v\in D:\max(v_1,v_2)\le A,\ v_1+v_2\le B\}.
\]
It has area $A^2-(A-k)^2/2=1/3$.

\paragraph{The matrix reduces to two scalar weights.}
Write $M$ in two-by-two blocks. On the open set where
$w\in(0,1/3)^2$, we have $X=(\nabla f(v),0)$ almost everywhere
by Section~\ref{sec:lowmenus}. Commutation of mixed derivatives in
the sense of distributions gives $M_{21}D^2 f=0$ and
$M_{11}D^2 f$ symmetric. Near $(A,k/2)$ and $(k/2,A)$ the
Hessian of $f$ is a nonzero line measure times the corresponding
diagonal matrix unit. Hence $M_{21}=0$ and $M_{11}$ is diagonal.
Near $(B/2,B/2)$ the function is $(v_1+v_2-B)_+$, so its Hessian
is a nonzero line measure times the all-ones matrix. This forces
$M_{11}$ to be scalar. Interchanging bidders gives
\[
 \nabla F=(\alpha_1 x_1,\alpha_2 x_2)
\]
for real weights not both zero.

For almost every $w$, the difference
$F(v,w)-\alpha_1 u_1(v,w)$ has zero gradient in $v$ almost
everywhere by \eqref{eq:support}. Being Lipschitz on the slice, it
is constant there by absolute continuity on coordinate lines,
Fubini and continuity. The same holds with the bidders exchanged.
In particular
\[
 F(v,w)-F(0,w)=\alpha_1 u_1(v,w),\qquad
 F(v,w)-F(v,0)=\alpha_2 u_2(w,v)
\]
each hold for every own report on a conull set of rival reports.
In the first equality take a sequence of low $w$ tending to zero
on which \eqref{eq:lowmenu} holds, and similarly for the second.
Continuity of $F$ gives, everywhere,
\begin{equation}\label{eq:potaxes}
 F(v,0)=\alpha_1 f(v),\qquad F(0,w)=\alpha_2 f(w).
\end{equation}

\paragraph{Opposite signs or a zero weight.}
Relabel and rescale to obtain weights $1,-\lambda$ with
$0\le\lambda\le1$. The two slice identities imply almost everywhere
\[
 u_1(v,w)+\lambda u_2(w,v)=f(v)+\lambda f(w).
\]
Put $b=\sqrt{2/3}$. For any allocation $q$ the quantile bound
\eqref{eq:pricequantile} implies
\[
 p\ge \tfrac13\max(q_1,q_2)+(b-\tfrac13)\min(q_1,q_2).
\]
Indeed the quantile divided by the larger slope is concave in
the ratio of smaller to larger slope, so lies above its endpoint
chord. The displayed price floor is concave in $q$, since it is
$(q_1+q_2)/3+(b-2/3)\min(q_1,q_2)$. Bound the left side of
the utility identity by setting all values to one and replacing
each price by its floor. The resulting function of the allocations
is convex, so its maximum over the capacity polytope occurs at
a pure assignment. Approach the joint upper corner through profiles
satisfying the identity and the floors. Continuity of the right
side gives
\[
 (1+\lambda)(2-B)\le\max\{2-b,(1+\lambda)2/3\},
 \qquad \lambda\le\frac{B-b}{2-B}<\frac1{25}.
\]

Let $S=\{v:v_1,v_2>k,\ v_1+v_2>B\}$ be the open monopoly
bundle region relative to $D$. Each nonempty coordinate section
ends at $1$, and its projection on the other coordinate has length
$1-k$. For fixed $w$ put
$g(w)=(w_1-1/3)_++(w_2-1/3)_+$. Then
$0\le u_2(w,v)\le g(w)$ almost everywhere by the price floor.
Thus for almost every $w$, the function $f(v)-u_1(v,w)$
takes values in the interval
$[-\lambda f(w),\lambda(g(w)-f(w))]$, first for almost every
$v$ and then for every $v$ by continuity. On $S$ its derivative
in $v_j$ is $1-x_{1j}$ almost everywhere. Integrating along
almost every such section bounds the integral of $x_{2j}$ there
by $\lambda g(w)$ by capacity. On $S$ the second bidder's revenue
contribution is therefore at most
$2(1-k)\lambda\int_D g=8(1-k)\lambda/9$ by participation.
Now $|S|=(1-k)^2-(A-k)^2/2=2(1-k)/3$ and the monopoly revenue is
\[
 R_*=2A(1-A)k+B|S|=4/9+2\sqrt2/27.
\]
This is the revenue of the single-buyer menu \eqref{eq:lowmenu}.
Bidder 1 contributes at most $R_*$, and bidder 2 contributes at
most $R_*$ per rival slice outside $S$. Hence total revenue is at most
\[
 [2-2(1-k)/3]R_*+8(1-k)/(9\cdot25)<5/6,
\]
contradicting the separate reserve auctions of Section~\ref{sec:rule}.

\paragraph{Positive weights force a common exclusion polygon.}
It remains to consider two weights of the same sign, made positive
by scaling $F$. By participation, the slice identities and continuity,
\[
 F(v,w)\ge\max\{\alpha_1 f(v),\alpha_2 f(w)\}
\]
everywhere. For almost every $w\in E$, this implies
$u_1(v,w)\ge f(v)$ for every $v$. Its zero set is a closed subset
of $E$ of area at least $1/3$ by \eqref{eq:activebound}.
It must be all of $E$, since every relative neighborhood of a
point of this polygon has positive area in it.

For any normalized utility vanishing on $E$, each supporting report
plane with slope $q\in D$ has price at least
\[
 h_E(q)=\max_{e\in E} q\cdot e
       =A\max(q_1,q_2)+k\min(q_1,q_2).
\]
The formula follows by putting the larger coefficient on the
coordinate of size $A$. It gives $v\cdot q-h_E(q)\le f(v)$:
on each of the two triangles of $D$ cut out by the diagonal,
the expression is affine in $q$ and its vertex values are
among the four planes defining $f$. Thus $u_1=f$ on the indicated
slices. Interchanging bidders and using continuity of $F$, we obtain
\[
 F(v,w)=\alpha_1 f(v)\ \ (w\in E),\qquad
 F(v,w)=\alpha_2 f(w)\ \ (v\in E).
\]
In particular $F=0$ on $E^2$.

\paragraph{Comparison by integration along segments.}
For $j=1,2$ let
\[
 S_j(v,w)=\alpha_1(v_j-A)+\alpha_2(w_{3-j}-A),\qquad
 F_0=\max\{\alpha_1 f(v),\alpha_2 f(w),S_1,S_2\}.
\]
These are the scores obtained by maximizing weighted value less
weighted monopoly costs over all pure assignments, with cost
$0,A,B$ for a bidder receiving nothing, a singleton or both goods.
We show $F\le F_0$, even though $F$ need not be jointly convex.

Write $\mathcal C=\{(q,r)\in D^2:q+r\le(1,1)\}$. For any
$e,g\in E$,
\[
 F(v,w)\le\max_{(q,r)\in\mathcal C}
   [\alpha_1(v-e)\cdot q+\alpha_2(w-g)\cdot r].
\]
Indeed the bound holds for the difference $F(v,w)-F(e,g)$
for arbitrary endpoints. For interior endpoints integrate the
directional derivative along almost every small parallel translate
of the segment, using Fubini, absolute continuity and capacity.
Take limits by continuity, then approximate boundary endpoints
by interior ones. Now minimize over $(e,g)\in E^2$ and apply
finite-dimensional minimax to the separately affine payoff on
two compact convex polytopes. Equivalently, take the finite matrix
game on their vertices and replace mixed strategies by their means.
This gives
\[
 F(v,w)\le\max_{(q,r)\in\mathcal C}
 \{\alpha_1(v\cdot q-h_E(q))+\alpha_2(w\cdot r-h_E(r))\}=F_0(v,w).
\]
For the last equality, with one uniform draw on $[0,1)$ assign
item $j$ to bidder 1 on $[0,q_j)$ and to bidder 2 on
$[1-r_j,1)$. These intervals are disjoint. For each bidder the
two item events are nested, so the expected monopoly costs are
$h_E(q),h_E(r)$. The maximand is therefore an average of pure
assignment scores. All pure assignments are also available.

\paragraph{The inequality has the correct direction for revenue.}
Choose the first joint maximizer of $F_0$ in a fixed order.
Its normalized utilities are the differences of $F_0$ from the
respective axes divided by the weights, as checked explicitly below.
The axes coincide with \eqref{eq:potaxes}. Write
$\Delta=F_0-F\ge0$. It is zero except on the two regions where a
split strictly beats both individual scores. On the region for
$S_j$ one has $v_j>A$ and $w_{3-j}>A$, by comparison with the two
corresponding singletons. The two regions are disjoint. Indeed
\[
 S_1+S_2\le\alpha_1 f(v)+\alpha_2 f(w)
\]
since $2A>B$. Let $\Delta_j$ be $\Delta$ restricted to the
region for $S_j$ and extended by zero elsewhere.

Holding all other coordinates fixed, this region persists as $v_j$
increases, since $S_j$ increases at rate $\alpha_1$ and neither
individual score increases faster. Also $F$ increases by at most
$\alpha_1$ times the increment, by the segment bound. Hence
$\Delta_j$ is nondecreasing in $v_j$ and vanishes for $v_j\le A$.
Its integral in $v_j$ is at most $(1-A)$ times its value at $1$.
The same argument applies to $w_{3-j}$.
Since $3(1-A)=1$, the upper-edge-minus-volume functional $L$ of
Section~\ref{sec:lowmenus} is nonnegative on each $\Delta_j$
in either bidder's variables. One upper edge alone covers three
times the area integral and the other edge contributes nonnegatively.
The change in each bidder's utility from $F$ to $F_0$ is
$\Delta/\alpha_i$ for every own type on almost every rival slice,
including the upper edges. Thus $F_0$ earns at least as much as
the purported optimum.

\paragraph{A strict gain over the comparison auction.}
Keep all scores of $F_0$ and add $\delta>0$ to the score of each
split. Equivalently the two split costs become
$(\alpha_1+\alpha_2)A-\delta$. For bidder $i$ use
$\lambda=\alpha_{-i}/\alpha_i$. Against $w$ the singleton
prices and the bundle price are
\[
 P_j(\delta)=A+\lambda f(w)
   -\big(\lambda(w_{3-j}-A)+\delta/\alpha_i\big)_+,
 \qquad C=B+\lambda f(w),
\]
with $A,B,f$ from \eqref{eq:lowmenu}. Indeed the best score
conditional on each own assignment, divided by $\alpha_i$ and
reduced by $\lambda f(w)$, is its value less this price, with
empty at zero. Choose the first joint score maximizer in a fixed
order and charge these prices. This gives compatible maximizing
choices and thus DSIC. At zero perturbation $P_j=P_j(0)\ge A$,
$C-P_j\ge B-A>0$ and
\[
 P_1+P_2-C\ge 2A-B>0
\]
because $f(w)\ge(w_1-A)_++(w_2-A)_+$. Nonnegative prices,
participation and strict bundle discount persist for all sufficiently
small $\delta$, uniformly over reports for the fixed weights.

For the right derivative of the conditional utility at $\delta=0$,
a singleton with $w_{3-j}\ge A$ contributes $1/\alpha_i$
exactly where it is a weak maximizer, including ties. Its region is
\[
 v_j\ge P_j,\qquad v_{3-j}\le C-P_j .
\]
The second comparison excludes any other maximizing singleton by
strict discount. Thus the utility derivative is the sum of these
contributions. The difference quotients are bounded by $1/\alpha_i$,
also on both upper edges. Apply dominated convergence to the
upper-edge-minus-volume revenue identity. When $P_j>1$ the
contribution is zero. For $P_j\le1$ put
$h=\min(1,C-P_j)$. The contribution to the revenue derivative is
\[
 \frac{h+(1-P_j){\bf 1}_{C-P_j\ge1}-3(1-P_j)h}{\alpha_i}
 =
 \frac{(3P_j-2)h+(1-P_j){\bf 1}_{C-P_j\ge1}}{\alpha_i}\ge0 .
\]
This calculation includes $P_j=1$ and $C-P_j=1$ without any
regularity assumption on the distribution of prices.
For $w_2>A$ sufficiently close to $A$ and $w_1>B-A$
sufficiently close to $B-A$,
$P_1=A+\lambda(w_1-(B-A))\in(A,1)$, so the derivative is
strictly positive on an open set. It remains strictly positive
after averaging and summing over bidders. Consequently a sufficiently
small split subsidy strictly improves the revenue of $F_0$.
This contradicts optimality in the remaining case.

\paragraph{A strict gap in suprema.}
Suppose a sequence satisfying \eqref{eq:jointpot} approached
$\OPT$. Normalize the utility origins, scale each matrix to unit
Frobenius norm with the same scaling of its potential, and center
each potential at zero. The normalized revenues still approach
$\OPT$. The allocations and utilities are bounded in $L^2$.
The gradients of the potentials are uniformly bounded, hence the
potentials are uniformly Lipschitz by the same translated-segment
argument. By weak compactness in $L^2$, compactness of the matrix
sphere and Arzel\`a--Ascoli, pass to a subsequence on which the
arrays converge weakly, the matrices converge, and the potentials
converge uniformly. Testing against smooth functions supported in
the interior passes \eqref{eq:jointpot} to the limit with a nonzero
matrix.

The limiting arrays admit a pointwise feasible representative.
Indeed their averages on every dyadic box are the limits of the
corresponding averages by weak convergence. For each array,
averaging \eqref{eq:support} over two own boxes and a common rival
box gives \eqref{eq:dyadic} and its accompanying bounds, and capacity
is preserved. Pass these inequalities to the limiting averages and
apply the reconstruction of Section~\ref{sec:rule} before relabeling.
The result agrees with the limiting arrays almost everywhere.
Revenue is a continuous linear functional for weak $L^2$ convergence,
so this produces an optimizer satisfying \eqref{eq:jointpot},
already excluded. Finally report-independent mixing averages
component revenues and cannot exceed their supremum.
\end{proof}

The characterization by Roberts of dominant-strategy rules as affine
maximizers does not apply to this additive domain (Curry, Sandholm and
Dickerson 2023, Section~3), and Curry, Sandholm and Dickerson leave open
whether lottery affine maximizers can represent the optimal auction
(their Section~7). Theorem~\ref{thm:nopot} answers this negatively for the
present instance. By contrast, Okada and Mikami (2026) show that a
deterministic affine maximizer with outcome-specific constants is optimal
when sale of both goods is compulsory, and for shifted values $U[c,c+1]$
with $c\ge 91/15$.
\subsection{An attained dual and equality conditions for all menus}
\label{sec:measuredual}

The dual variables below are ordinary finite nonnegative Borel measures.
Their sum may be singular in the four-dimensional profile space.
The key issue is how to price a tie on such a set. The correct charge
uses the cheapest supporting slope for the individual bidder. In
particular one cannot discard indifference lines just because they have
zero probability under the prior. Measure-valued duals with attainment are
known for a single buyer (Daskalakis, Deckelbaum and Tzamos 2017,
Theorem~2; Kleiner and Manelli 2019), and for several bidders under
Bayesian incentive compatibility (Kolesnikov, Sandomirskiy, Tsyvinski
and Zimin 2022, Theorems~1 and~2). For the dominant-strategy problem,
Jiang, Parkes and Wang (2026) use dual kernels on the incentive
constraints and prove continuous weak duality (their Lemma~11).
Theorem~\ref{thm:measuredual} prices capacity instead and proves that
there is no gap and that the minimum is attained.

Write $D=[0,1]^2$, $X=D^2$, let $\lambda$ be uniform measure on $D$
and $\mu=\lambda\otimes\lambda$. As usual $(v,z)$ denotes the own and
rival coordinates in the order appropriate to the bidder. Let $K$ be
the compact class of convex functions on $D$ vanishing at the origin,
nondecreasing and $1$-Lipschitz in each coordinate, in uniform norm.
Compactness follows from equicontinuity and closedness. For $f\in K$
put
\begin{align*}
 r(f)&=\int_0^1[f(1,t)+f(t,1)]\,dt-3\int_D f\,d\lambda,\\
 P_f(q)&=\max_{t\in D}\{t\cdot q-f(t)\},\\
 S_f(v)&=\{q\in D:v\cdot q-P_f(q)=f(v)\},\\
 m(f,v,w)&=\min_{q\in S_f(v)} w\cdot q .
\end{align*}
Here $q$ denotes an allocation and $w$ a price vector. The set $S_f(v)$
is the relative subdifferential restricted to $D$. It is nonempty in
the interior by convexity and the coordinate bounds, and on the
boundary by taking limits of interior slopes. Its graph is closed in
$(f,v,q)$ since $P_f(q)$ is jointly continuous. Consequently $m$ is
lower semicontinuous in $(f,v,w)$ by compactness of $D$. Integration by
parts shows that $r(f)$ is the conditional revenue, a continuous function
of $f$ independent of the choice of supporting slopes.

\paragraph{Prices.}
Take nonnegative measures $\pi_1,\pi_2$ on $X$, one per item.
Write $\sigma=\pi_1+\pi_2$ and $w_j=d\pi_j/d\sigma$. Use Borel
versions with $0\le w_j\le1$ and $w_1+w_2=1$. Require both
bidder-type marginals of $\sigma$ to be absolutely continuous with
respect to $\lambda$. In bidder $i$'s order disintegrate
\[
 \sigma(dv,dz)=\kappa_{i,z}(dv)\,\lambda(dz).
\]
These are finite kernels almost everywhere. Indeed disintegrate with
respect to the rival marginal by the regular conditional probability
theorem on compact metric spaces, then multiply the conditional laws
by the marginal density. Set the kernels to zero on any exceptional
set of rival reports. For $\sigma=0$ take both kernels zero. Define
\[
 h_i(z)=\sup_{f\in K}
 \left\{r(f)-\int_D m(f,v,w(v,z))\,d\kappa_{i,z}(v)\right\}.
\]
The supremum is a maximum by upper semicontinuity and compactness.
The proof below also establishes its measurability. Up to a
$\lambda$-null set of rival reports, $h_i$ does not depend on the Borel
versions of $w$ and of the kernels that are chosen.

\begin{theorem}[Capacity prices]\label{thm:measuredual}
The unrestricted optimum satisfies
\[
 \OPT=\min_{\pi_1,\pi_2}
 \left\{\sigma(X)+\int_D h_1\,d\lambda+\int_D h_2\,d\lambda\right\}
\]
over the prices just specified. For any minimizing pair, a feasible
normalized mechanism is optimal if and only if both conditions hold.
\begin{enumerate}
\item For each bidder and almost every rival $z$ its conditional
utility $f_{i,z}$ maximizes the defining expression for $h_i(z)$.
\item At $\sigma$-almost every joint report,
\[
 m(f_{1,z},v,w)+m(f_{2,v},z,w)=1 .
\]
\end{enumerate}
In the second condition the same physical price vector is used for
both bidders. In particular, every feasible joint choice of their
supporting slopes there pays each individual minimum and exhausts
every positively priced item.
\end{theorem}

\subsubsection{Separation with continuous allocations}

Let $\mathcal A_i$ be the convex set of continuous allocation and
utility pairs $(a_i,u_i)$ on $X$ satisfying the normalized support
inequalities for bidder $i$ alone, with $a_i\in D$. Denote expected
payment by $R_i=\int_X(v\cdot a_i-u_i)\,d\mu$. The supremum over
these pairs subject to capacity is $\OPT$. To see this, take a
normalized measurable mechanism and choose $0<\epsilon<1$,
$d=1-\epsilon$. For both bidders use the same transformation of the
joint profile. Draw independent $S_i$ uniform on $[0,\epsilon]^2$
and take the averaged allocation at $(dv+S_i,dz+S_{-i})$. Use utility
\[
 d^{-1}\mathbb E\left[u_i(dv+S_i,dz+S_{-i})
                         -u_i(S_i,dz+S_{-i})\right].
\]
The original support inequalities at common offsets give the new
ones exactly, and joint capacity survives averaging. The box integrals
are continuous by the vanishing volume of translated symmetric
differences, since the integrands are bounded. The second term in
brackets is at most $2\epsilon$. The other averages converge almost
everywhere to the original fields by Lebesgue differentiation, since
their boxes lie within distance $\epsilon$ in maximum norm of the
given point and have volume $\epsilon^4$. Bounded convergence proves
the revenue assertion.

For now allow arbitrary nonnegative measures, without a marginal
condition, and put
\[
 H_i(\pi)=\sup_{\mathcal A_i}
    \left\{R_i-\sum_j\int_X a_{ij}\,d\pi_j\right\}.
\]
The expression $\sigma(X)+H_1+H_2$ bounds the continuous supremum
by capacity. To obtain equality separate $(0,\OPT)$ from the open
convex subset of $C(X)^2\times\mathbb R$ given by
\[
 \big\{(a_1+a_2-{\bf1}+b,\ R_1+R_2-t):
      (a_i,u_i)\in\mathcal A_i,\ b_j>0\text{ on }X,\ t>0\big\}.
\]
Membership of the point would contradict the definition of $\OPT$.
By the separating hyperplane theorem and the Riesz representation
theorem the separating functional, oriented to be larger on the open
set, has the form $(\pi,-\gamma)$ for nonnegative finite Borel measures
and $\gamma\ge0$. The signs follow by increasing $b$ and $t$.
Taking both mechanisms empty and letting $b,t$ tend to zero shows
that $\gamma=0$ would force $\sigma(X)=0$, impossible for a nonzero
separator. Normalize $\gamma=1$ and again let $b,t$ tend to zero.
Taking the two independent suprema gives
$\sigma(X)+H_1+H_2\le\OPT$.

Choose among minimizing measures one of least total mass. This is
possible by weak-star compactness on bounded positive measures and
lower semicontinuity of each $H_i$ as a supremum of continuous
functionals. The empty choice gives $H_i\ge0$, so the masses of
minimizers are bounded. Suppose a Borel null set $N$ of rival reports
for bidder 1 carries mass $M>0$ on $D\times N$. Delete both prices on
that set to form $\pi'$. Then $H_1(\pi')=H_1(\pi)$. Indeed, fix a
continuous competitor for the cheaper prices. For arbitrary $\delta>0$
choose compact $F\subseteq N$ leaving at most $\delta$ of the removed
mass uncovered and open $O\supseteq F$ of $\lambda$-measure below
$\delta$. Multiply the allocation and utility by a continuous function
of the rival report between zero and one, vanishing on $F$ and one off
$O$. This preserves all own support inequalities. The lost revenue is
at most $2\delta$, and the added charge at the old prices is at most
$\delta$ compared with the original competitor at the cheaper prices.
Taking suprema and then $\delta\downarrow0$ proves the nontrivial
direction. Meanwhile $H_2(\pi')\le H_2(\pi)+M$ since allocations are
bounded by one. Thus $\pi'$ is still minimizing with smaller mass, a
contradiction. Reversing bidders proves both marginal conditions.

\subsubsection{A conditional approximation including singular prices}

Fix a finite Borel measure $\kappa$ on $D$ and a Borel direction
$w:D\to[0,1]^2$. A continuous menu pair on $D$ means $f\in K$ with
a continuous choice $a(v)\in S_f(v)$. We claim
\begin{equation}\label{eq:cheapest}
 \sup_{(f,a)\ {\rm continuous}}
     \left\{r(f)-\int_D w\cdot a\,d\kappa\right\}
 =
 \max_{f\in K}\left\{r(f)-\int_D m(f,v,w(v))\,d\kappa\right\}.
\end{equation}
One inequality follows from the minimum. For the other, fix $f\in K$
and first approximate $w$ in $L^1(\kappa)$ by a polynomial vector
$\phi$. This is possible by regularity and uniform polynomial
approximation on the square. Both the charge of any fixed allocation
and the minimum charge change by at most
$\int_D\|w-\phi\|_1\,d\kappa$.

For $y\in\mathbb R^2$ and $\epsilon>0$ let
\[
 g_\epsilon(y)=\max_{q\in D}
 \big\{y\cdot q-P_f(q)-\tfrac12\epsilon^2\|q\|_2^2\big\}.
\]
The maximizer is unique by strict concavity, since $P_f$ is convex.
It varies continuously in $y$ by compactness. Comparing the values at
two arguments using their respective maximizers shows that $g_\epsilon$
is differentiable with gradient equal to this maximizer. At
$y=v-\epsilon\phi(v)$ denote it by $q_\epsilon(v)$. Comparing with
each $q\in S_f(v)$ gives
\[
 \phi(v)\cdot q_\epsilon(v)
 \le \phi(v)\cdot q+
     \tfrac{\epsilon}{2}\big(\|q\|_2^2-\|q_\epsilon(v)\|_2^2\big)
 \le \phi(v)\cdot q+\epsilon .
\]
This uses $v\cdot q_\epsilon-P_f(q_\epsilon)\le f(v)$ even at an edge.

Composition with the shifted argument alone need not preserve
convexity. Choose $C\ge1$ bounding both
$\max_j\sum_l|\partial_j\phi_l|$ and
$\sum_l\|\nabla^2\phi_l\|_{\rm op}$ on $D$. Define
\[
 T(v)=g_\epsilon(v-\epsilon\phi(v))
           +\epsilon C\big(\|v\|_2^2/2+v_1+v_2\big),
 \qquad f_\epsilon(v)=\frac{T(v)-T(0)}{1+3\epsilon C}.
\]
For fixed $q$ the expression inside the maximum defining $T$
has Hessian $\epsilon(CI-\sum_l q_l\nabla^2\phi_l)$,
positive semidefinite. Hence $T$ is convex. Its $j$th derivative is
\[
 q_{\epsilon,j}-\epsilon\sum_l q_{\epsilon,l}\partial_j\phi_l
                  +\epsilon C(v_j+1),
\]
in $[0,1+3\epsilon C]$. Thus $f_\epsilon\in K$ and
$a_\epsilon=\nabla f_\epsilon$ is a continuous admissible slope on
the closed square. It differs uniformly from $q_\epsilon$ by
$O(\epsilon C)$ per coordinate. Also $f_\epsilon\to f$ uniformly,
since $\max_{q\in D}(v\cdot q-P_f(q))=f(v)$ and $\phi$ is bounded.
For fixed $\phi$, the displayed charge inequality and continuity of
$r$ imply
\[
 \liminf_{\epsilon\downarrow0}
 \left\{r(f_\epsilon)-\int_D\phi\cdot a_\epsilon\,d\kappa\right\}
 \ge r(f)-\int_D m(f,v,\phi(v))\,d\kappa .
\]
Letting the initial approximation error tend to zero proves
\eqref{eq:cheapest}. No assumption that the measure ignores ties or
outer edges was used.

\subsubsection{Putting the rival reports back together}
Choose a countable dense list of continuous menu pairs on $D$ in the
uniform norm on both functions, including the empty pair. Such a list
exists by separability of the ambient continuous-function space. By
\eqref{eq:cheapest}, $h_i(z)$ equals the supremum of the charges
subtracted from revenues over that list. Each such expression is
measurable in $z$ by the kernel property. Thus $h_i$ is measurable
and lies between zero and two.

It follows that $H_i(\pi)\le\int h_i\,d\lambda$. For the converse
take the first $n$ pairs including empty, and at each rival report use
the first one maximizing revenue less charge among those pairs. This
gives a finite measurable partition of the rival square. For each
piece take a compact subset so that the discarded total has arbitrarily
small measure for the sum of $\lambda$ and the rival marginal of
$\sigma$. Use continuous weights equal to one on those compact subsets,
supported on disjoint neighborhoods, and give the remaining weight to
empty. The resulting convex combination depends continuously on the
rival and the own report and remains feasible for the individual bidder.
Its revenue and charge errors tend to zero by boundedness.
Then let $n\to\infty$ and use monotone convergence of the finite
maxima. This proves $H_i(\pi)=\int h_i\,d\lambda$ and the asserted
attained dual formula.

Finally let the chosen normalized mechanism be arbitrary. Its utility
as a map from rival reports into $K$ has a Borel version on a conull
set, using the countable dense set of own types and continuity in
own type. The marginal condition permits these versions also at
$\sigma$-almost every profile. For both bidders, using the original
supporting allocations there,
\[
 m(f_{1,z},v,w)+m(f_{2,v},z,w)
 \le w\cdot(x_1+x_2)\le1 .
\]
Only the outer quantities need be integrated against $\sigma$.
The difference between the dual value and revenue is exactly the sum
of the two integrated nonnegative shortfalls in the definitions of
$h_i$ and the integral against $\sigma$ of one minus the left-hand
side above. Vanishing of all three shortfalls proves both directions
of Theorem~\ref{thm:measuredual}. This also proves the assertion
about all feasible joint slope choices, including on singular sets.
\subsubsection{Prices that cover each bidder's full revenue}
\label{sec:zeroprofitprices}
There is also a version of the dual with both individual surpluses
equal to zero. Here we allow singular rival marginals. For each
bidder let
\[
 \nu_i=\lambda+(\operatorname{pr}_{-i})_\#\sigma,\qquad
 \alpha_i=d\lambda/d\nu_i,\qquad
 \sigma(dv,dz)=\kappa_{i,z}(dv)\,\nu_i(dz).
\]
Thus $0\le\alpha_i\le1$ and the kernels have mass at most one
almost everywhere. The conditional charge now uses this new kernel.

\begin{corollary}[Prices that cover the full revenue]\label{cor:zeroprofitprices}
Among nonnegative finite Borel price measures satisfying
\begin{equation}\label{eq:fullcover}
 \int_D m(f,v,w(v,z))\,d\kappa_{i,z}(v)\ge\alpha_i(z)r(f)
 \qquad\text{for every }f\in K
\end{equation}
for each bidder and $\nu_i$-almost every $z$, the least total mass
$\sigma(X)$ is exactly $\OPT$, and it is attained. At any optimum,
\eqref{eq:fullcover} is an equality on that bidder's conditional utility,
and the two minimum charges sum to one $\sigma$-almost everywhere.
Conversely, for prices satisfying \eqref{eq:fullcover} and a feasible
normalized mechanism, these equalities certify optimality. For an almost-everywhere equality here we require
it to hold off a subset of a measurable null set.
\end{corollary}

\begin{proof}
In the separation argument replace $\mathcal A_i$ by the cone of
continuous normalized support pairs with nonnegative allocations,
dropping the individual upper bounds on allocations. The coupled
problem is unchanged since joint capacity restores all those bounds.
The separating functional still has a nonzero coefficient
on revenue, by testing the empty pair. The
normalized separation inequality reads
\[
 \sum_i\left(R_i-\sum_j\int_X a_{ij}\,d\pi_j\right)
 \le \OPT-\sigma(X).
\]
The empty pair gives $\sigma(X)\le\OPT$. Each individual bracket
is nonpositive on its whole cone, since any positive value could
be scaled arbitrarily with the other bidder empty. In particular
$H_i=0$ for the original bounded class. The conditional approximation
\eqref{eq:cheapest} and the countable-list proof apply with
$r(f)$ replaced by $\alpha_i(z)r(f)$ on each slice and $\nu_i$ as
the outer integration measure. They use only continuity of the
scaled revenue in $f$ and measurability of the scalar factor in $z$.
The conditional suprema of scaled revenue less charge are nonnegative
by the empty option and integrate to zero. This proves the simultaneous
inequalities \eqref{eq:fullcover}.

Conversely those inequalities imply $H_i=0$ and hence
$\OPT\le\sigma(X)$ by the continuous supremum. For a normalized
mechanism with Borel utility maps, the same nonnegative-slack
decomposition as in Theorem~\ref{thm:measuredual}, now integrated
against $\nu_i$, proves the equality conditions.

There is a subtlety for the completed Lebesgue class. Choose Borel
$\lambda$-null sets $N_i$ of rival reports outside which the original
utility maps into $K$ are Borel, and first zero each bidder's utility
and allocation on its own exceptional slices. This preserves every
incentive inequality, capacity, and revenue. For an optimal mechanism
and optimal prices the resulting Borel utility maps satisfy the
equalities. The profiles where both slices were zeroed therefore have
$\sigma$-measure zero, as both minimum charges would vanish. On a
profile where exactly one slice was zeroed the retained bidder's
minimum charge must be one, up to a $\sigma$-null set. The retained
bidder's original supporting allocation thus has charge one.
By capacity and nonnegativity the other original allocation has
charge zero, and its minimum charge also equals zero. Consequently the
original minimum charges and weighted allocations agree
$\sigma$-almost everywhere with the respective Borel minimum charges.
This suffices for measurability in the completion of $\sigma$, without
asserting that all components of the original arrays are measurable
there. The same agreement holds on $\kappa_{i,z}$-almost every own
report for $\nu_i$-almost every rival, by disintegrating a Borel
null superset of the exceptions. The term $\alpha_i r$ is unaffected
since $\alpha_i=0$ $\nu_i$-almost everywhere on $N_i$.

For the converse one can deduce the required scalar measurability
from the joint equality alone. Take the compact closures $\Gamma_i$
of the two original rival-to-utility graphs, retaining even exceptional
rival reports. Every pair in the product of these closures is compatible:
this holds on the two original graphs by feasibility, and passes to
limits by compactness of the two supporting slopes. Define
\[
 M_i(v,z,w)=\sup_{f\in\Gamma_i(z)}m(f,v,w).
\]
This is Borel. For any real $b$ its strict superlevel set is the
projection of the intersection of the compact graph constraint with
the relatively open set $m>b$. Such an intersection is a countable
union of compact sets, as is its projection. Compatibility gives
$M_1(v,z,w)+M_2(z,v,w)\le1$ for $w$ in the unit simplex, since each
pair admits feasible slopes. The original minimum charges are bounded
above by these respective Borel functions. Joint equality forces both
upper bounds to be attained $\sigma$-almost everywhere. Substituting
the Borel versions and disintegrating null supersets, the two
conditional equalities integrate to total revenue, which by the
joint equality is exactly $\sigma(X)$.
\end{proof}
\subsubsection{Faces of the conditional problem}
\label{sec:faces}
For a nonnegative direction $w$, the minimum charge has a useful
one-sided formula, including on the boundary:
\[
 m(f,v,w)=\lim_{t\downarrow0}
     \frac{f(v)-f((v-tw)_+)}t ,
\]
where the positive part is coordinatewise. Indeed the extension
$\widehat f(y)=\max_{q\in D}(y\cdot q-P_f(q))$ equals $f(y_+)$
when $y\le(1,1)$. One inequality follows by monotonicity. For the
other take a supporting slope at $y_+$ and set its components at
zero-valued coordinates to zero. This lowers its plane on $D$ while
preserving contact. For the difference quotient using $\widehat f$,
any cheapest slope at $v$ gives the upper bound $m$. Maximizing slopes
at $v-tw$ give lower bounds by their scalar products with $w$, and all
their cluster points belong to $S_f(v)$. This proves the identity.

In particular $m$ is affine as a function of $f$ on $K$. For each
bidder and almost every rival under $\nu_i$, the set of $f$ giving
equality in \eqref{eq:fullcover} is a closed face of $K$. The charge
less scaled revenue is affine, nonnegative, and lower semicontinuous
by Fatou. Thus any convex decomposition of an optimal slice has
individually tight components at the same prices. This does not assert
that those components can be reassigned independently across bidders.

For example let $f=f_{i,z}$ be an optimal slice and abbreviate
$m_f(v)=m(f,v,w(v,z))$. Applying \eqref{eq:fullcover} to
$(f-t)_+$ for $t>0$ and subtracting the equality for $f$ gives
\[
 \int_{\{0<f\le t\}} m_f\,d\kappa_{i,z}
    \le\alpha_i(z)\big[r(f)-r((f-t)_+)\big].
\]
Indeed the truncated utility has unchanged minimum charge above the
threshold and zero minimum charge at or below it. Likewise for a
new option $q$ at price $p\ge0$, let $g(v)=v\cdot q-p$ and
$d=(g-f)_+$. Comparing $\max(f,g)$ with $f$ gives
\begin{align*}
 \alpha_i(z)\big[r(\max(f,g))-r(f)\big]
 &\le \int_{\{g>f\}}(w\cdot q-m_f)\,d\kappa_{i,z}\\
 &\quad-\int_{\{g=f\}}(m_f-w\cdot q)_+\,d\kappa_{i,z}.
\end{align*}
On the strict improvement set $q$ is available as a supporting slope,
and on the tie set both the old supporting slopes and $q$ are available.
Where the old option wins strictly the minimum charge is unchanged,
by the one-sided formula. The last integral cannot be dropped from
an exact slack calculation merely because the prior gives zero mass
to a tie line.

\subsubsection{Prices on the passive region}
\label{sec:passiveprices}
For a normalized optimizer define the passive set of bidder $i$ by
\[
 Z_i=\left\{v:\int_D u_i(v,z)\,d\lambda(z)=0\right\}.
\]
This is a closed convex lower set by continuity and monotonicity of the
interim utility. For almost every rival $z$ the utility vanishes
simultaneously at all points of $Z_i$, by taking a countable dense
subset and using continuity. As in the low-report proof, the other
bidder can therefore use the monopoly menu whenever facing this set.
Optimality forces the unique monopoly utility on almost every such
slice. If $f_0$ denotes the monopoly utility and $R_0=r(f_0)$, then
\[
 [0,1/3]^2\subseteq Z_i\subseteq\{f_0=0\}.
\]
The second inclusion follows because every bidder faces a positive
measure of rival reports against which its utility is $f_0$.

For any prices in Corollary~\ref{cor:zeroprofitprices} attaining
equality, write $\sigma_i$ for the marginal of $\sigma$ on bidder
$i$'s report. For every Borel $A\subseteq D$,
\[
 \sigma_i(A)\ge R_0\lambda(A),\qquad
 \sigma_i(A)=R_0\lambda(A)\quad\text{if }A\subseteq Z_i .
\]
To see the inequality, test the other bidder's conditional cover
with $f_0$ and use $m\le1$. For equality, bidder $i$'s minimum
charge vanishes $\sigma$-almost everywhere over $Z_i$. This follows
from the zero supporting slope on ordinary rival slices. On the
$\lambda$-null exceptional slices the density $\alpha_i$ is zero
$\nu_i$-almost everywhere and equality in \eqref{eq:fullcover}
gives the same conclusion by nonnegativity. Hence the other bidder's
minimum charge equals one there. Its integrated charge over $A$ is
its integrated conditional revenue over $A$, namely $R_0\lambda(A)$.
In particular no singular marginal mass occurs on the passive region.
\subsubsection{Which menu planes suffice?}
\label{sec:anchor}
Take any minimizing prices from Corollary~\ref{cor:zeroprofitprices}
and any optimal normalized mechanism. On almost every rival slice for
the original prior, $\alpha_i(z)>0$, and the bidder's conditional utility
$f$ in that mechanism attains equality in \eqref{eq:fullcover}. The following data determine this $f$ completely.
\begin{itemize}
\item Take one supporting plane with slope in $D$ at each own type on
the top or right edge.
\item On any set of full $\kappa_{i,z}$-measure contained in its support take one cheapest
supporting plane at each point for the specified weight $w$.
\item Include the zero plane.
\end{itemize}
Indeed let $e$ be the supremum of these planes. It belongs to $K$,
satisfies $e\le f$, and agrees with $f$ on the two upper edges and
at the retained charged points. At each of the latter points
$S_e(v)\subseteq S_f(v)$, since a plane supporting from below still
supports a larger function at a point of contact. A cheapest slope
was retained, so the two minimum charges coincide there. As a result
\[
 \alpha_i(z)\big[r(e)-r(f)\big]
     =3\alpha_i(z)\int_D(f-e)\,d\lambda\le0
\]
by the covering inequality. Continuity forces $e=f$ everywhere.
The family of planes may be uncountable, since the supremum remains
Lipschitz irrespective of the selection.

In particular put $J$ equal to the union of the two upper edges and
the support of $\kappa_{i,z}$. For any $v\notin J$ with $f(v)>0$,
a sequence of retained planes approaching $f(v)$ has a subsequence
with convergent slopes and contact points in $J$. Its limit touches
both $v$ and such a contact point. Thus $f$ is affine on a nontrivial
segment to $J$. At any such interior point with a second-order Taylor
expansion, the Hessian has rank at most one by convexity.
\subsection{Why the prices of \texorpdfstring{Section~\ref{sec:profile}}{the lower-bound menu} fail, and a limit on deterministic best responses}
\label{sec:lotgain}

The mechanism in Section~\ref{sec:profile} admits two distinct improvements.
The first uses a lottery. The second is deterministic. Neither comparison
separates the two global optima. For comparison, the lottery affine
maximizer learned by Curry, Sandholm and Dickerson (2023, Section~6.2)
for this setting offers only deterministic allocations.

\subsubsection{A profitable lottery}
This variation uses $e=\hat f(x)$ and the 64-interval mechanism of
Section~\ref{sec:profile}. It also works with $e=f_*(x)$.
Where the following conditions hold, offer one additional row,
in scarce/safe order:
\[
 t=A+x,\qquad 0<x<X,\qquad L\le\rho\le c-e,\qquad e>0,
 \qquad \eta=3x/2,\qquad \theta=\frac{\eta}{e+\eta},
\]
\[
 (1,\theta)\quad\text{at payment}\quad t+\theta(c-e).
\]
Use the old auction unless the new row yields a strict utility gain.
In that case give that bidder the row and give the other bidder nothing.
This convention specifies all ties.

To verify feasibility, observe that the old prices in such a menu are
$P=t,B=d,C=t+c$, since $t+\rho\le h(t)$. Let $(a,y)$ be the buyer's
values in the same order. A strict gain over the scarce and bundle
rows and a positive payoff require
\[
 c-e<y<c+\eta<d,\qquad
 a>t-\theta(y-c+e)>t-\eta>d,\qquad a+y>t+c-e.
\]
Here $\eta<q$ and $A-X/2>d$ by substitution. In the reverse menu,
item 1 costs at least $t$ since $a+q>t$ and $\pi(a+y)>t$.
Item 2 costs at least $d-E>\rho$. The bundle costs at least $a+y>t+\rho$.
Thus the reverse buyer originally chose empty. Two strict gains are
impossible, as each requires the buyer's lower value $y$ to exceed the
opponent's lower value $\rho$. Hence each bidder receives a maximizing
row from the enlarged menu. This proves pointwise DSIC and participation
by the same argument as before. In particular the deviation that
changes the other bidder's menu does not alter one's own list of rows.

For conditional revenue, put $s=y-c$, $g_0(s)=s_+$ and
$g(s)=\max\{g_0(s),\theta(s+e)\}$. The change in utility is
$(a-t+g)_+-(a-t+g_0)_+$ on the strip $-e<s<\eta$ where $y<d$, and
zero elsewhere. In the revenue identity (upper-edge integrals of
utility minus three times its square-domain integral), the change
on the right edge is $g-g_0$, and the integral over $a$ at fixed
$s$ changes by $(1-t)(g-g_0)+(g^2-g_0^2)/2$. Therefore the conditional gain is
\[
 \int_{-e}^{\eta}\left[(3t-2)(g-g_0)-\frac32(g^2-g_0^2)\right]ds
 =\frac{e\eta}{2}(3x-\eta)=\frac98 ex^2.
\]
The total gain is strictly positive and equals
\[
  4\int_0^X(9/8)x^2 e(c-L-e)\,dx .
\]
The program \prog{code/lower/check_lottery.py} recomputes the total gain
of this variation for the interpolant in two ways, by degree-four
quadrature of the displayed formula and by direct integration of the
sold lengths times the actual payment on each strip, and checks the
inequalities between the constants used above; feasibility rests on the
argument above. Each strip uses its own one-sided
values at endpoints. The formula after integrating both strips has
degree at most four in $x$ on each interval by the displayed equality.
\subsubsection{An independent deterministic variation}
\label{sec:detvariation}
There is a direct stationarity test that the optimized profiles in
Section~\ref{sec:profile} fail. It involves a whole open set of
opponents, so tie choices and modifications on null sets do not fix it.
In particular no valid upper certificate can match the revenue of
one of these profiles.

Call an opponent eligible when
\[
 T<t<A,\qquad t+\rho<b_0.
\]
On this set $k=t-q$, $C=t+c$, $P=A$, $B=d$, since
$G(k)<t+c$ there, and $P=A$ because $t+\rho<b_0<h(A)$ gives
$\pi(t+\rho)=A$. The strict inequality follows from equality
at $T$ and $G'(t-q)<1$ up to $A$. For any $\lambda\in(0,1]$, use
\[
 C'=C-\lambda(C-G(k)),\qquad B'=C'-k,\qquad P'=A
\]
against eligible opponents only. The new prices satisfy
$C'\ge G(k)>b_0$ and $1/2<B'<d$. Indeed $G(k)-k$ decreases on
this interval and at $A-q$ exceeds $1/2$.

To check feasibility, write $(x,y)$ for values of the bidder facing
this change, in scarce and safe order. Only the safe and bundle
options become cheaper, by equal amounts. For $y>d$ at least one
of these already beats both the empty and scarce options:
safe beats empty and the bundle beats scarce since $C-A<d$.
Thus the maximizing choices there are unchanged.
For $y\le d$ the eligible opponent cannot obtain positive utility
against $(x,y)$ under the modified rule. Its total is below the
universal bundle floor $b_0$. Its lower value is below $b_0-T<1/2$,
which is below every singleton price. If $x\le d$, both singleton
prices against $(x,y)$ are at least $A$. If $x>d$, its high item
is the scarce one against $(x,y)$ and costs at least $A$, even if
the latter report is itself eligible. Hence the eligible opponent
chooses empty whenever a change can matter. This argument also
handles two simultaneous changes, including boundary reports.
The original selection and menu argument still apply.

At every eligible opponent the gain in conditional revenue is exactly
\[
 F(A,C'-k,C')-F(A,C-k,C)
 =\lambda(2-\lambda)(C-G(k))^2>0
\]
by the derivative computed in Section~\ref{sec:lower}.
The change preserves all incentives and strictly raises revenue
for arbitrarily small positive $\lambda$. It makes previously
withheld items available, which is outside the scope of the
coordinatewise restrictions studied below. It does not rule out
a different deterministic optimum.
\subsubsection{A strict failure of integrality for best responses}
\label{sec:conditional}
One might try to replace each bidder's rule, holding the other bidder's
allocations fixed, by a deterministic rule earning at least as much.
Even against a deterministic opponent this fails under the present
uniform prior. Put
\[
 T=\{(x,y)\in D:x/2+y>1\}.
\]
For bidder 1's report $(x,y)$ outside $T$, give bidder 2 both goods free.
Inside $T$, give bidder 2 nothing. This is truthful since bidder 2's own
report is ignored. Against this rule, bidder 1 can offer the lottery
$(1/2,1)$ for one on $T$ and nothing otherwise, at every rival report.
This is feasible and truthful, selecting empty on the indifference line.
It earns $1/4$ since $T$ has area $1/4$. Against a fixed opponent this is
a single-buyer problem, and for a single buyer lotteries can be necessary
even with independent, identically distributed goods (Hart and Reny 2015,
Section~3.2, Example~4 and Proposition~12). The example shows that this
happens even against a deterministic opponent under the present prior.

A deterministic response after normalization must have zero utility on
$D\setminus T$. The two axes force both singleton prices to be at
least one, and $(1,1/2)$ forces a bundle price at least $3/2$. The best
such response earns $3/16$, attained at bundle price $3/2$ since
$p(2-p)^2/2$ decreases on $[3/2,2]$. Strictly profitable purchases
at that price lie in $T$, and ties may go to empty.

In fact the lottery has the unique optimal normalized response utility up to null rival slices,
even against all randomized alternatives. Work on one rival slice.
Write $f$ for the utility and $g(x)=f(x,1)$. Then $0\le g(x)\le x/2$
by vertical Lipschitz continuity from the boundary of $T$. Also
$f(1,y)\le(y-1/2)_+$ and $f(x,y)\ge (g(x)+y-1)_+$. Integration by
parts in each coordinate gives
\[
 R_1=\int_0^1[f(1,y)+g(y)]\,dy-3\int_D f
 \le \frac18+\int_0^1\big(g-3g^2/2\big).
\]
For $g_0(x)=x/2$ the right side equals $1/4$. Its decrease from
this value is
\[
 \int_0^1 x(1-3x/2)d(x)\,dx+
 \frac32\int_0^1(g_0-g)^2,\qquad
 d(x)=\frac12-\frac{g(x)}x\quad(x>0).
\]
By convexity and $g(0)=0$, $d$ is nonincreasing. Replacing $d$ by
$d(2/3)$ can only decrease the first integral, giving zero.
Equality requires $g=g_0$ and $f=(g_0(x)+y-1)_+$ by continuity.

This also gives a fractional extreme point of the feasible normalized
allocation and utility arrays modulo null sets. In a nontrivial
convex decomposition, bidder 2's zero-one allocation must be unchanged
almost everywhere in each component. Bidder 1's normalized utility
then still vanishes off $T$ on almost every rival slice. Indeed it has
zero gradient almost everywhere on the interior of the complementary
polygon and hence is constant there by absolute continuity on lines
and continuity. The bound and equality case force bidder 1's utility
and allocation to agree almost everywhere in each component.
Bidder 2's normalized utility is determined by the allocation as well,
by the same zero-gradient argument on the difference. Thus the feasible
set has fractional extreme points. This example does not show that
the total-revenue objective exposes one of them.
\subsection{Which deterministic menus survive reductions in allocations?}
\label{sec:class}
Here is a conditional classification, including a matching perturbation
whenever a test fails. It separates changes of probabilities that use
only the original winners from changes that give a good to a new
recipient. It does not assume a finite menu for the competitor.

Fix one opponent report. A deterministic menu has the empty option at
zero and effective prices $a,b,C$ for the two singletons and the bundle.
Write $u(x,y)=\max(0,x-a,y-b,x+y-C)$ on the unit square. Assume
\[
 0\le a,b\le1,\qquad \max(a,b)\le C\le a+b.
\]
These restrictions include zero discount. They also include a missing
singleton at its effective price. For a normalized deterministic
auction one may always use the prices
$\sup_v(v\cdot{\bf1}_S-u(v))$ for each bundle $S$. These planes lie
below utility and any originally chosen plane still touches, so they
recover $u$. These prices satisfy every displayed requirement except
possibly $C\le a+b$, which is an actual hypothesis.
Use the following notation locally:
\[
 \begin{gathered}
 A=2/3,\qquad C_0=(4-\sqrt2)/3,\qquad G(k)=5/6+3k^2/4,\\
 k=C-b,\qquad h=C-a,\qquad \Delta=a+b-C=a-k=b-h,\qquad L=2-C .
 \end{gathered}
\]
Let $X$ be the chosen deterministic allocation. Consider the problem
of maximizing the payment from this uniform bidder over every truthful,
individually rational menu whose allocation $X'$ satisfies
$X'_j\le X_j$ almost everywhere for each good. Every such competitor
may use arbitrary lotteries, signed payments, and infinitely many options.

\begin{theorem}[Conditional classification]\label{thm:class}
The given menu solves this problem if and only if it passes the
applicable test below. Relabel the goods as needed.
\begin{enumerate}
\item If $a,b\le A$, require
\[
 1-3ab+\tfrac32\Delta^2\le0.
\]
\item If $a,b\ge A$, either $C\ge C_0$ or
\[
 \tfrac32 L^2-2L+\tfrac13\le
 \tfrac38\big[(a-A)^2+(b-A)^2\big].
\]
\item If $a>A>b$, put $\delta=a-A$ and define
\[
 \Phi(z)=\begin{cases}
 \tfrac32(z-\delta)^2,&0\le z\le\Delta,\\
 \tfrac32(\Delta-\delta)^2+2(z-\Delta),&z>\Delta,
 \end{cases}\qquad
 W=\begin{cases}
 3\delta/2,&\Delta\ge3\delta/2,\\
 \Delta\sqrt{1+3\delta/2-\Delta},&\Delta<3\delta/2 .
 \end{cases}
\]
Require
\[
  2(G(k)-C)\le \int_0^1\Phi(Ws)\,ds .
\]
This is elementary polynomial integration, splitting at
$\Delta/W$ if $W>\Delta$. In particular for $\Delta\ge3\delta/2$
the test is $C\ge G(k)-3\delta^2/16$.
\end{enumerate}
At $a=b=A$ the first two tests agree. When a test fails, there is a
strict improvement by a menu adding at most two lottery options.
Allocation domination can then be required at every report, with any
given original tie selection.
\end{theorem}

\subsubsection{The common bound}
Normalize the competitor at zero, as this only raises payments.
Let $D=u-u'$. It is nonnegative and coordinatewise nondecreasing:
the gradient comparison holds almost everywhere, hence monotonicity
holds on almost every line in either coordinate by absolute
continuity, and then on every parallel line by continuity.
It vanishes throughout the no-sale region since $u'\ge0$.
By integration by parts the revenue gain is
\[
 3\int_{[0,1]^2} D - \int_0^1 [D(1,y)+D(y,1)]\,dy .
\]
Thus integrate, over positive levels $r$, three times the area of
$\{D>r\}$ minus its lengths on the right and top edges.

For $k=1$ we necessarily have $a=1$, $C=1+b$. Item 1 is never
available up to null sets. On the remaining item the optimum under
the sales restriction is the original price if and only if $b\ge1/2$.
Indeed a monotone allocation is an average of threshold allocations
with thresholds at least $b$ by the layer formula, and normalized
payments follow by integration. Equivalently one maximizes $t(1-t)$
on $[b,1]$. The lost item has zero derivative almost everywhere, so
the utility depends only on the remaining item by continuity. This
agrees with the tests, since the third test at $\Delta=0$ reduces to
$1-2b\le0$. The case $h=1$ is symmetric. Ties when introducing a
higher threshold may always be resolved by withholding. Assume
henceforth $k,h<1$.

Up to boundaries the sale regions are
\[
 S_1=[a,1]\times[0,h],\quad S_2=[0,k]\times[b,1],\quad
 B=\{x\ge k,\ y\ge h,\ x+y\ge C\}
\]
inside the square. On $S_1$ the deficit depends only on $x$,
since the other derivative is zero. If the level occupies positive
area there, let $t_1$ be its width, and similarly let $t_2$ be its
height on $S_2$ when active. The singleton contributions are
$h(3t_1-1)$ and $k(3t_2-1)$ when active, and at most zero otherwise.
Ignore degenerate singleton regions, which have zero area.
The face segments counted for distinct positive-area regions are
disjoint up to endpoints.

Let $p,q$ be the lengths of this level in $B$ on the top and right
edges. Write $P=1-k$, $Q=1-h$. Then $p\le P$, $q\le Q$.
Monotonicity implies $t_1\le\min(1-a,p)$ and $t_2\le\min(1-b,q)$.
Activity of $S_1$ forces $q=Q$, and activity of $S_2$ forces $p=P$.
The part in $B$ fits inside the top-right rectangle of sides $p,q$,
cut by $x+y\ge C$. Since $p,q\le L$, its contribution is bounded by
\[
 J(p,q)=3pq-\tfrac32(p+q-L)_+^2-p-q.
\]
In particular $J\le0$ if either length is at most $1/3$.
If $C\ge C_0$, then $J\le0$ everywhere. Indeed
$J\le3s^2/4-3(s-L)_+^2/2-s$ where $s=p+q$.
For $s\le L$ use $L\le(2+\sqrt2)/3<4/3$.
On $s\ge L$ the quadratic is decreasing if $L\le2/3$,
and otherwise its maximum is $3L^2/2-2L+1/3\le0$.

Two observations enable sharp bounds. First, the omitted lengths
$z_1=Q-q$ and $z_2=P-p$ are nonnegative convex functions of $r$,
starting at zero, on intervals of levels where the corresponding
length remains positive. For example
\[
 z_1(r)=\inf\{y-h:h\le y\le1,\ D(1,y)>r\}.
\]
On this edge above $h$, original utility is affine, so $D$ is
nondecreasing and concave. The inverse formula is convex by taking
convex combinations of points strictly above their levels. Its right
limit at zero is zero by concavity if a positive level is reached.
The top-edge proof is identical.

Second, let $Z$ be any such bounded convex function on $[0,1)$
after linear rescaling of a level interval $0<r<R$.
For a convex piecewise smooth function $f$ and a positive $w$ with
$\int_0^1 s f'(ws)\,ds=0$,
\begin{equation}\label{eq:weighted}
 \int_0^1 f'(ws)(Z(s)-ws)\,ds\ge0 .
\end{equation}
The functions $f'(ws)$ and $Z(s)/s-w$ are both nondecreasing and
the first has zero mean for weight $s$. Average the product of
their paired differences at two independent points of density $2s$.
Thus the integral of the tangent lower bound for $f(Z)$ is at least
$\int_0^1 f(ws)\,ds$. In particular for $f(z)=(z-\delta)^2$ and
$\delta\ge0$, take $w=3\delta/2$, obtaining $\delta^2/4$.
For $\delta=0$ the zero tangent suffices.

\subsubsection{Both singleton prices at most \texorpdfstring{$A$}{A}}
If $p<1/3$, then $S_2$ cannot be active since $P\ge1/3$.
Any active $S_1$ has $t_1\le p$. Thus the total contribution is
nonpositive. The same holds for $q<1/3$.
Otherwise $J$ is nondecreasing in $p$ up to $P$:
its derivative is $3q-1$ before the cut and $3(L-p)-1$
afterwards, with $P\le L-1/3$. Similarly it is nondecreasing
in $q$ up to $Q$. The two maximal singleton contributions
$h(2-3a)$ and $k(2-3b)$ are nonnegative. The whole level contributes
at most
\[
 J(P,Q)+h(2-3a)+k(2-3b)=1-3ab+3\Delta^2/2 .
\]
Conversely raise all three nonempty prices by $\varepsilon$.
The deficit becomes $\min(u,\varepsilon)$. Its ratio to $\varepsilon$
converges to the indicator of positive utility, with bound one.
The no-sale area is $ab-\Delta^2/2$ and utility is positive along
both upper faces. Hence the revenue derivative is exactly the last
display. Retain the original chosen bundle if positive utility
remains and otherwise withhold.

\subsubsection{Both singleton prices at least \texorpdfstring{$A$}{A}}
The singleton contributions are nonpositive. If $C\ge C_0$ we are
done. Otherwise consider only levels with $p,q>1/3$.
These form an initial interval, possibly empty. For a nonempty
interval rescale to $0<s<1$. Put
$\delta_1=a-A$, $\delta_2=b-A$, $w_i=3\delta_i/2$,
and $H=3L^2/2-2L+1/3$. Direct expansion gives
\[
 J=H-\tfrac32\sum_{i=1}^2(z_i-\delta_i)^2
      +\tfrac32(z_1+z_2-\Delta)_+^2.
\]
The last term can be absorbed into the quadratic remainder above
the tangents at $w_i s$. Indeed $w_1+w_2\le\Delta$ and
\[
 \Delta-w_1-w_2\ge2-2C,\qquad
 z_1+z_2-\Delta\le 4/3-C
      \le(1+\sqrt2)(2-2C),
\]
using $a,b\le C<C_0<7/8$. For $e=z_1+z_2-\Delta>0$ this implies
$\sum_i(z_i-w_i s)\ge e+(\sqrt2-1)e=\sqrt2 e$.
Hence $\sum_i(z_i-w_i s)^2\ge e^2$. Applying
\eqref{eq:weighted} to each tangent bounds the mean contribution
by $H-3(\delta_1^2+\delta_2^2)/8$.

Conversely retain both singletons and raise $C$ by $\varepsilon$.
For $w_1>0$ also offer $(1,1-\varepsilon/w_1)$ at
$C-\varepsilon h/w_1$. For $w_2>0$ offer
$(1-\varepsilon/w_2,1)$ at $C-\varepsilon k/w_2$.
Use $\varepsilon$ smaller than each positive $w_i$.
The first lottery is dominated by singleton 1 below $h$ and by
the old bundle plane above $h$. The second is symmetric. Thus an
old empty or singleton maximizer remains available and maximizing.
An old bundle winner may select any new maximizer. This handles ties.
The utility deficit divided by $\varepsilon$ converges to zero outside
$B$ and, in the interior of $B$, to
\[
 \min\{1,(y-h)/w_1,(x-k)/w_2\},
\]
omitting terms with zero denominators. The same formula holds on
the upper faces up to sets of length zero, and the ratio is bounded
by one. For level $s\in(0,1)$ the cut rectangle is filled exactly,
with omitted widths $w_1s,w_2s$. These fit since
$w_1+w_2\le\Delta\le\min(P,Q)$. Thus dominated convergence gives
the claimed mean as the actual revenue derivative.

\subsubsection{One singleton on each side of \texorpdfstring{$A$}{A}}
Here $k>0$, $h\le b<A$. First suppose $k\le A$.
Levels with $q\le1/3$ have nonpositive total contribution because
$t_2\le q$ whenever active, and $S_1$ cannot contribute positively.
On the remaining initial interval $q>1/3$, $J$ is nondecreasing
in $p$ up to $P$ as in the low-price case because $b<A$.
Add the nonnegative bound $k(3\min(1-b,q)-1)$ even if $S_2$
is inactive. If instead $k>A$, then $p\le P<1/3$ and we need
consider only levels active in $S_2$, also an initial interval.
There $p=P$ and the same singleton bound applies, even when
negative. In either case the total on the interval under consideration
is bounded by
\[
 J(P,q)+k(3\min(1-b,q)-1)=2(G(k)-C)-\Phi(z_1).
\]
Indeed for $z_1\le\Delta$ the triangle is present. Beyond it,
$\min(1-b,q)=q$ and the left side reduces to $2q-1$.

The function $\Phi$ is convex because the left derivative at
$\Delta$ is $3(\Delta-\delta)=2-3k\le2$.
For $w>0$, the integral $\int_0^1 s\Phi'(ws)\,ds$ is
$w-3\delta/2$ if $w\le\Delta$ and
$1-\Delta^2(1+3\delta/2-\Delta)/w^2$ otherwise.
When $\Delta>0$ it vanishes at $W$. Thus \eqref{eq:weighted}
and convexity bound the average of $\Phi(z_1)$ below by the
integral in the test. If $\Delta=0$, $\Phi$ is increasing on
the nonnegative axis and the same bound is immediate at $W=0$.

For necessity, retain the first singleton, raise $b,C$ by
$\varepsilon$, and when $W>0$ also offer
\[
 (0,1-\varepsilon/W)\ \text{at}\ b-\varepsilon h/W,\qquad
 (1,1-\varepsilon/W)\ \text{at}\ C-\varepsilon h/W
\]
with $0<\varepsilon<W$. Below $h$ the first singleton and empty
suffice, as $h\le b$. Above $h$ the best utility among options
containing item 2 falls by the common amount
$\varepsilon\min(1,(y-h)/W)$, with the minimum taken as one for
$W=0$. The comparison between the two versions still uses $x$
versus $k$. A previously positive second-singleton winner has
$x\le k\le a$ and may keep only item 2 or lose it. Empty or first
singleton winners can keep their original choices. Bundle winners
can choose any maximizer. At zero utility use empty. This verifies
allocation domination including ties.

The deficit divided by $\varepsilon$ converges on $S_2\cup B$ to
$\min(1,(y-h)/W)$ and elsewhere to zero almost everywhere, also
on the upper faces, with bound one. We have $W<1-h$, since
$W\le\Delta$ in the first branch and otherwise
$W-\Delta\le\Delta(3\delta/2-\Delta)/2\le1/32<1-b$.
The limiting level at $s\in(0,1)$ therefore fills the cut rectangle
in $B$ with $p=P$ and $z_1=Ws$, and fills exactly height
$\min(1-b,q)$ in $S_2$. The displayed bound is attained in the
revenue derivative. This proves the classification.

\paragraph{Implication for a two-bidder optimum.}
Every deterministic optimizer of the unrestricted problem must pass
the test on almost every opposing slice with discounted prices.
The effective prices are measurable by continuity in own type and
a countable dense set for Borel rules. For completed measurability
use essential suprema over own types and Fubini. The computed
perturbations are measurable in the prices for a fixed positive
rational $\varepsilon$, with the first allowed maximizing option in
a fixed order. The exact conditional revenue is measurable, by
integration. A positive derivative gives strict gain for sufficiently
small positive rational $\varepsilon$. Thus failure on positive
measure yields one such parameter giving strict gain on a measurable
set of positive measure. Change just that bidder's menus there.
The domination property gives capacity even on ties, and the other
bidder's comparisons are untouched. This contradicts global
optimality. Conversely, passing the tests excludes every improvement that only
lowers the allocation of each good on the slice; it leaves open changes
that reassign goods, sell previously withheld goods, or involve a bundle
premium.
\subsubsection{A sharp test for a bundle premium}
\label{sec:premium}
The complementary case of a positive premium has a simple exact test.
This subsection assumes only a deterministic conditional menu, including
empty, and compares it with all truthful, individually rational randomized
menus whose marginals are bounded almost everywhere by those of the given
menu, item by item. Let the canonical prices satisfy
\[
 1\ge P\ge B\ge0,\qquad C=P+B+s,\qquad 0<s\le 1-P .
\]
The items have been ordered by price. Define
\[
 T=s(1-3PB)-\tfrac32(P+B)s^2-s^3+(1/2-B-s)_+^2.
\]
\begin{proposition}[A test for a bundle premium]\label{prop:premium}
The menu maximizes conditional expected revenue under these allocation
restrictions if and only if $PB\ge1/3$ and $T\le0$.
Every failure admits a deterministic improvement.
\end{proposition}

\begin{proof}
If $PB<1/3$, raise all nonempty prices together by a small amount.
The derivative is $1-3PB$ and the change only drops purchases.
To see the second necessary condition, put $L=\max(s,1/2-B)$.
Sell separately at prices $P+s,B+L$. For item 1 this threshold is the
highest threshold of the original menu across all possible values for
item 2. For item 2 it is at least the corresponding highest threshold.
Ties may be resolved by withholding. The gain is exactly $T$.
For example, writing $x=P+t$, $y=B+v$, the areas for item 1 alone,
item 2 alone and bundle in the original menu are
\[
 (1-P)(B+s)-s^2/2,\quad (1-B)(P+s)-s^2/2,\quad (1-P-s)(1-B-s).
\]
Substitute these in the payment sum and subtract it from the separate
revenue.

For sufficiency, let $D$ be the original utility minus the competing
utility after normalization at zero. It is nondecreasing in each coordinate
by the marginal inequalities and absolute continuity on almost every
coordinate line, extended to all parallel lines by continuity.
Thus $D\ge0$ and $D=0$ on the original exclusion rectangle. By integration
by parts and integration over levels, the gain is the integral over $r>0$
of three times the area of $\{D>r\}$ minus the lengths of this set on the
right and top edges.

On the first singleton region the deficit depends only on $t$ and equals
$f(t)=D(P+t,0)$, since the second allocation vanishes throughout that
region up to null sets. The zero partial derivative gives constancy on its
vertical segments by absolute continuity and continuity. Likewise on the
second singleton region it equals $g(v)=D(0,B+v)$. Both functions start
at zero, are nondecreasing, Lipschitz and concave for nonnegative arguments,
as the original utility on the respective edge is affine. Continuity at
the tie $t=v$ gives $f(z)=g(z)$ for $0\le z\le s$.

At levels $0<r<g(s)$ write $z$ for the common threshold $g(z)=r$.
Except at immaterial boundaries the level set is
$\{t>z\}\cup\{v>z\}$. Indeed in the singleton regions the larger
excess determines the choice, and the bundle region lies above
$(P+s,B+s)$. The contribution is exactly $1-3(P+z)(B+z)\le0$.

Take now $r>g(s)$. Call a singleton active if its deficit exceeds $r$
somewhere in its region. If neither is active the level set lies in
the bundle rectangle. With edge lengths $p$ on top and $q$ on the right,
its area is at most $pq$ by monotonicity. Since $p\le1-P$, $q\le1-B$
and $(1-P)(1-B)\le(1-1/\sqrt3)^2<4/9$, one has $3pq\le p+q$.
If both are active, both upper edges are full. The area is at most
$1-PB\le2/3$. If only the first is active, the right edge is full
and the top length $p$ is at most $1-P-s<1/2$, since
$P\ge1/\sqrt3$. The area is at most $p$, again giving no gain.

If only the second singleton is active, the top edge is full.
For $B+s\ge1/2$ the argument with the edges exchanged suffices.
Otherwise $P>2/3$ by $PB\ge1/3$. Write $g(z)=r$ for the second
singleton threshold, with $z>s$. The horizontal strip $v>z$ has
height $h=1-B-z$ and is present in full. Extra area can occur only
in the bundle rectangle and is at most $(1-P-s)(q-h)$ by monotonicity.
Hence the contribution is at most
\[
 2h-1+[3(1-P-s)-1](q-h)\le1-2(B+z).
\]
Thus all possible positive contributions arise for $s<z<1/2-B$.

If $B+s<1/2$, integrating these bounds using $r=g(z)$ gives
the following upper bound on the total gain:
\[
 \int_0^s[1-3(P+z)(B+z)]g'(z)\,dz
 +\int_s^{1/2-B}[1-2(B+z)]g'(z)\,dz .
\]
Flat portions contribute zero under this substitution. In bounding
the second integral we can also include levels where both singletons
are active since their contribution is nonpositive.
The first bracket is nonpositive, the second nonnegative, and $g'$ is
nonincreasing. Replacing $g'$ in both by a common slope between its
one-sided slopes at $s$ gives an upper bound equal to that nonnegative
slope times $T$. If $B+s\ge1/2$, every level already contributes
nonpositively. This proves sufficiency.
\end{proof}

As an application, any optimal deterministic mechanism, even if
optimality is required only among deterministic mechanisms, must have
both singleton prices greater than $0.354677$ on almost every premium
slice. In fact if $1/3\le B\le b=0.354677$ and $PB\ge1/3$ then
$s\le1-1/(3b)<0.062$ and $B+s<1/2$.
The expression $T$ decreases with $P$. Substitution of $P=1-s$ gives
\[
 T\ge (B-1/2)^2-Bs+(3B-1)s^2/2+s^3/2.
\]
The polynomial on the right decreases separately in $B$ and $s$
throughout this range, and its value at $b,1-1/(3b)$ is strictly
positive by rational substitution. Either failure of the test on
positive measure would allow a conditional improvement on those
slices with the opposite allocation fixed.
\subsection{Reciprocal constraints on deterministic prices}\label{sec:reciprocal}
Every result in this section except Proposition~\ref{prop:unique} assumes
that some deterministic mechanism maximizes revenue among all mechanisms. Whether such a mechanism exists
is open. Sections~\ref{sec:lotterytest}, \ref{sec:barrier}, \ref{sec:globalstep},
\ref{sec:floorstep}, \ref{sec:onset}, \ref{sec:transfer} and \ref{sec:triples}, and
Corollary~\ref{cor:noonset}, assume in addition, for both bidders and almost
every rival report, a bundle discount $C\le P+B$ and prices at least the
rival's values. These additional hypotheses are not proved for optimizers.
Section~\ref{sec:purestrip} and Proposition~\ref{prop:mixjump} need only the first
assumption. Proposition~\ref{prop:unique} concerns one bidder's conditional
problem and needs neither. Sections~\ref{sec:onset}, \ref{sec:transfer} and~\ref{sec:triples} also use
the computer-assisted sale bound of Section~\ref{sec:forced}, and
Section~\ref{sec:onset} uses Theorem~\ref{thm:class}; Proposition~\ref{prop:floorstep}
assumes $m<A$.
All prices below are conditional on the rival report. Each subsection
specifies the order of the items. In particular the scarce item need
not have the same label throughout the paper.
\subsubsection{A lottery test under price dominance and discount}
\label{sec:lotterytest}

The following necessary conditions allow the upgrade prices to vary with
both opposing coordinates. They do not assume the particular formulas
in Section~\ref{sec:lower}. Consider a deterministic candidate represented
by measurable menus, including empty at price zero. Write $w=(t,r)$
for the opposing report in \emph{physical} item order, and $P,B,C$ for
the prices of item 1, item 2 and the bundle. Assume the two bidders'
menus satisfy
\[
  t\le P\le1,\quad r\le B\le1,\quad
  \max(P,B,t+r)\le C\le P+B.
\]
These hypotheses describe a subclass. They have not been proved for
all possible deterministic optimizers. The two bidders need not have
the same menus. Put $k=C-B$, $l=C-P$, $s=P+B-C$.
Let $P'(x,y)$ be the other bidder's item 1 price against report $(x,y)$.
Define
\[
 H(t)=\lim_{n\to\infty}\operatorname*{ess\,sup}
 \{x+y:t-1/n<x<t,\ P'(x,y)<t\},
\]
taking zero for an empty or null set. These quantities are measurable,
by applying Fubini to superlevel tests, and the limit is decreasing.

\begin{proposition}[A lottery test]\label{prop:lotterytest}
If this candidate maximizes revenue among all randomized auctions,
then for almost every opposing report the following conditions hold.
They also hold on interchanging the two physical items.
\begin{align*}
 C^2&\ge k^2+l^2+2/3,\qquad
 l\ge 1/2-3(P^2-k^2)/4,\\
 (5-\sqrt{19})/3&\le P\le \max(A,t+r),\\
 l>r&\ \Longrightarrow\ P=\max(A,t).
\end{align*}
If $P=t>A$ and $l>r$, then $H(t)\ge C$, with equality whenever
$s>0$. In particular, on $A<t<0.72$, $0<r<0.04$, either the strict
discount case $P=t$, $C=H(t)$ holds or the zero-discount case
$P=t$, $H(t)\ge C\ge t+1/2$ holds.
\end{proposition}

\begin{proof}
It suffices to vary one bidder's menus only. Every strict gain below
on a positive-measure set yields a positive expected gain. One can
take the first admissible rational small increment or pair of rational
parameters in a fixed enumeration, leaving all other menus unchanged.
Capacity almost everywhere suffices for these tests. Indeed average
the resulting allocations and utilities over dyadic boxes. Averaging the
support inequalities at two own boxes with a common rival point gives
\eqref{eq:dyadic} directly. Dyadic differentiation and the joint cluster
selection of Section~\ref{sec:rule} then give a pointwise admissible
mechanism with the same revenue.

Raising all prices of nonempty options by a common small amount only
withdraws allocations. Raising $B,C$ together can only remove item 2
from a bundle or cause a sale to disappear. In fact a prior buyer of
item 2 alone has $x\le k\le P$, so cannot switch to item 1 alone.
The corresponding derivatives of $F$ from Section~\ref{sec:lower} are
\[
 F_P+F_B+F_C=1-3(C^2-k^2-l^2)/2,\qquad
 F_B+F_C=1-2l-3(P^2-k^2)/2.
\]
For strict discount the formulas hold before clipping. A singleton
at one need not be raised. Omitting its nonpositive upward derivative
only increases the resulting derivative. At zero discount take care
with one-sided derivatives. For a common fee the derivative is
$1-3PB$ when $P,B<1$, by the entry-fee formula. When exactly one
price is one, the other price $b$ gives derivative $1-2b$, and when
both are one the derivative is zero. For the joint rise of $B,C$,
separate selling gives derivative $1-2B$ for $B<1$ and zero for
$B=1$. Thus both displayed expressions are lower bounds on the
respective feasible derivatives and must be nonpositive.
Applying the second inequality with the items
reversed and assuming $P\le B$ gives
\[
 P\ge k\ge 1/2-3(B^2-l^2)/4
 \ge 1/2-3(2P-P^2)/4,
\]
since $l\ge B-P$. This proves the lower bound for the smaller price.

If $P>\max(A,t+r)$, lower $P$ slightly. Any new purchase of item 1
alone has $x>t+r$, precluding the rival's item 1 and bundle by the
price bounds. The derivative $F_P=(P-C)(3P-2)$ is strictly negative
unless $P=C$, in which case it is strictly negative immediately after
decreasing $P$. At zero discount, cutting $P$ with $B,C$ fixed introduces a
premium. The left derivative in $P$ at the starting price is
$B(2-3P)$ if $B<1$, from the premium areas in
Section~\ref{sec:premium}. For $B=1$ it is $1-2P$, as only
item 1 can be sold. Both are negative for $P>A$. This proves the upper bound on $P$. If $l>r$ and $P<A$,
raising $P$ slightly can only drop a sale or convert it to a bundle
at $y\ge l-\delta>r$. The reverse bidder cannot obtain item 2 there,
and $F_P>0$. Thus $P\ge A$ in this case.

Now suppose $l>r$ and $P>\max(A,t)$, or suppose $l>r$, $P=t>A$
and $H(t)<C$. Choose $r<a<l$, also requiring $P+a>H(t)$ in the
second case. Add the option
\[
      (1,\beta)\quad\hbox{at price }P+\beta a,
      \qquad \beta=\frac{u}{l-a+u}
\]
for small $u>0$. A winning report $(x,y)$ must satisfy
$ a\le y\le l+u$, $x\ge P-\beta(y-a)\ge P-u$ and
$x+y\ge P+a>t+r$. Thus the reverse bundle and item 2 are impossible.
In the first case use $u<P-t$ to preclude item 1 as well. In the second
case choose $1/n$ with the essential supremum below $P+a$ and
$u<1/n$. Then $x<t$ and $P'(x,y)<t$ are incompatible up to a null set.
If $x\ge t$, the bound $P'(x,y)\ge x$ suffices.

For $s>0$ take $u<\min(s,1-l)$. On $a<y<l$ the lottery replaces
the singleton and expands the sale region. On $l<y<l+u$ it replaces
the bundle and also expands sales. Integrating the new price against
its demand width and subtracting the previous payments gives, with
$D=l-a$,
\begin{align*}
 &(D+u)(P+\beta a)(1-P+u/2)
    -DP(1-P)-u(P+l)(1-P+u/2)\\
 &\hspace{20mm}=Du(3P-2-u)/2>0
\end{align*}
for sufficiently small $u$. At $s=0$, $l<1$, the second strip previously
assigned item 2 alone for $x<P$. The lottery takes a width
$(1-\beta)(l+u-y)$ from those sales, and a width $1-P$ from bundles.
The gain becomes
\[
 D\beta a(1-P)+(P+\beta a)\beta D^2/2
 +u(\beta a-l)(1-P)+(P+\beta a-l)(1-\beta)u^2/2
 =Du(3P-2-\beta D)/2.
\]
This too is positive. At $l=1$ only the first two positive-gain
terms are needed. These improvements prove $P=\max(A,t)$ when
$l>r$, and $H(t)\ge C$ in the stated case.

Conversely if $P=t$ and $s>0$, any $k<x<t$ with $x+y>C$ has $y>l$,
so it buys the bundle. A reverse singleton price below $t$ would give
strictly positive utility and contradict capacity. Thus $H(t)\le C$.
Finally on the specified rectangle $P\le0.76$ and
$l\ge1/2-3(0.76)^2/4>0.04$. This yields the dichotomy since $k=P$
at zero discount.
\end{proof}
\subsubsection{A one-dimensional reduction on rival slices}
\label{sec:purestrip}

Here the deterministic candidate may be asymmetric. We drop both the
price dominance and bundle discount assumptions. Suppose a deterministic
auction is optimal even against randomized mechanisms. Work with canonical
conditional prices $P,B,C$ for items 1, 2 and the bundle, with the empty
option at zero. These can be taken to be
$1-u(1,0),1-u(0,1),2-u(1,1)$ on each slice. For instance, the first
expression maximizes $x-u(x,y)$ since the utility is coordinatewise
nondecreasing with slopes at most one. The four canonical planes are
below utility and each original active plane is recovered at its contact
point. Hence the prices reproduce the utility, and off ties they
reproduce allocations and payments. In particular $P,B\in[0,1]$ and
$\max(P,B)\le C\le 1+\min(P,B)$.

For almost every rival, the no-sale region has area at least $1/3$.
Indeed a common entry fee $a$ changes $u$ to $(u-a)_+$ and can only
remove sales. Using integration by parts, the right derivative of
revenue at zero is
\[
 3|\{u>0\}|-\int_0^1
 \left({\bf1}_{u(1,y)>0}+{\bf1}_{u(y,1)>0}\right)dy.
\]
It must be nonpositive, by applying the fee on profitable slices only.
Thus $PB\ge1/3$ and $C\ge\sqrt{2/3}$, since no sale requires
$x\le P$, $y\le B$ and $x+y\le C$.

Fix the rival report $w=(t,r)$ in
\[
 t+r<\sqrt{2/3},\qquad 0<r<1/3.
\]
Against every own report $v=(x,y)$ apart from a null set, this rival
can purchase only item 1. It does so precisely on
\[
 E_t=\{(x,y):P'(x,y)<t\},
\]
where $P'$ is the other bidder's canonical price of item 1.
Here and below statements on rival slices hold almost everywhere.
Indeed the equalities $P'(x,y)=t$ constitute a null set in the full
profile space. Holding the other bidder fixed, the only remaining
capacity restriction on the selected menu is that it must not award
item 1 on $E_t$ up to a null set. As in Section~\ref{sec:lotterytest}, the
dyadic repair handles exceptional reports.

Put
\[
 Q=\operatorname*{ess\,sup}_{E_t} x,\qquad
 \Psi(k)=\operatorname*{ess\,sup}_{E_t\cap\{x>k\}}(x+y),
\]
using zero for null sets. The following restrictions depend only on
$t$, even though both rival coordinates enter the original pricing rules.

\paragraph{Discounted branch.}
Write $k=C-B$, $l=C-P$ and suppose $s=P+B-C\ge0$.
The bidder obtains item 1 precisely when
$x>P$ or both $x>k$ and $x+y>C$, away from ties.
Feasibility is therefore exactly
\[
 P\ge Q,\qquad C\ge\Psi(k).
\]
One must have $P=\max(A,Q)$ and $B\le A$. If $P<A$, raising $P$
shrinks item 1 demand, item 2 is uncontested, and $F_P>0$
since $C\ge\sqrt{2/3}>A$. If $P>\max(A,Q)$ and $k<P$,
lower $P$ slightly. This improves revenue even if $P=C$, using
$F_P<0$ just below the initial price. If $k=P$, lower $P,C$
together, preserving separate pricing. Similarly if $B>A$,
decreasing $B$ weakly shrinks item 1 demand and improves revenue.
At zero discount this last change can instead lower $B,C$ together.

If $Q\le A$, only the scalar $k$ remains to be selected:
\[
 P=A,\qquad (2-\sqrt2)/3\le k\le A,\qquad
 C=\max\{G(k),\Psi(k)\},\quad B=C-k\le A.
\]
Indeed, at fixed $k$ the conditional derivative in $C$ is
$2(G(k)-C)$. The only relevant lower bound is $\Psi(k)$, since
$G(k)>A$, and $G(k)<1+k$ on $[0,A]$. Moving towards the stated
price is feasible if the current price differs. Then $G(k)-k\le A$
implies the claimed range.

For $Q>A$ put $H=\lim_{n\to\infty}\Psi(Q-1/n)$. If $s>0$, the
only possible menu is
\[
 P=Q,\qquad C=H,\qquad
 k=\max\left(H-A,\operatorname*{ess\,sup}_{E_t\cap\{x+y>H\}}x\right),
 \qquad B=C-k.
\]
Indeed $H\le C$ since $k<Q$. If $H<C$, choose
$0<a<C-P$ with $P+a>H$. The lottery in the preceding proof with
sufficiently small $u>0$ is feasible since it can win only at
$x\ge Q-u$ and $x+y\ge Q+a$. Its gain is strictly positive.
With $C=H$, any larger $k$ than stated permits a small increase
of $B$ below $A$, which strictly improves revenue.
If $s=0$, the only possibility is $P=Q$, $B=1/2$, $C=Q+1/2$,
since separate pricing of item 2 is unconstrained. This additionally
requires $H\ge C$ by the same lottery test at zero discount.

\paragraph{Bundle premium branch.}
For completeness, even the possibility $s'=C-P-B>0$ reduces to
one scalar. Here $P+s',B+s'\le1$ and item 1 is awarded above the
threshold $P+\min(s',(y-B)_+)$. For fixed $P,B$ the derivative of
revenue with respect to $s'$ is
\[
 1-2(P+B+2s')+3(P+s')(B+s').
\]
Indeed the bundle region is the rectangle above $(P+s',B+s')$
and the singleton areas are $(1-P)(B+s')-(s')^2/2$ and
$(1-B)(P+s')-(s')^2/2$.
Writing $S=P+B+2s'$, the derivative is at most $1-2S+3S^2/4$,
negative for $2/\sqrt3\le S<2$. Since $PB\ge1/3$, this implies
$P+s'=Q$. Otherwise we can decrease the premium a little without
violating any threshold on $E_t$.

Let $v=s'$ in this branch only. Relative to separate prices
$Q,1/2$, its conditional revenue difference is
\[
 -(B-1/2)^2+v(3Q-2)(B+v/2)-3Bv^2/2-v^3/2 .
\]
This follows by substitution in the areas above. The difference is
negative for $Q\le A$, so a premium is possible only when $Q>A$.
For $Q>A$, set
\[
 M(v)=\operatorname*{ess\,inf}_{E_t\cap\{x>Q-v\}}
                  (y-x+Q-v).
\]
Use $+\infty$ for a null set. Feasibility is exactly $B\le M(v)$
in addition to the price bounds, by the threshold formula. Thus
\[
 0<v<Q,\quad P=Q-v,\quad C=Q+B,\quad
 B=\min\{1-v,M(v),1/2+(3Q-2)v/2-3v^2/4\}.
\]
The last expression maximizes the displayed strictly concave quadratic
in $B$. Discard impossible price tuples. In particular if the essential
supremum $Q$ is already reached as a supremum on
$E_t\cap\{y<1/3\}$, no premium is possible since $B\ge1/3$ would
make the item 1 threshold just $P<Q$ there.

These are necessary conditional choices. Their dependence on the other
bidder's full price function prevents this reduction alone from deciding
whether an unrestricted optimizer can be deterministic.
\subsubsection{A common monotone bundle floor under discount and price dominance (no continuity assumed)}
\label{sec:barrier}
Continue with the assumptions of Section~\ref{sec:lotterytest}.
Use $p=5/12$ as a lower bound for both singleton prices.
This sharper bound follows directly from the price derivatives
in that section. Indeed with $s=P+B-C$ the bound on $k$ gives
\[
 2P\ge1-(3B-2)s+3s^2/2\ge 1-s+3s^2/2\ge5/6.
\]
The argument works with any proved common lower bound $p\le A$.
Indices $i$ denote the bidder whose menu is being offered.
The two item labels are fixed in physical order.

\begin{theorem}[A common monotone bundle floor]\label{thm:barrier}
Suppose an unrestricted optimum is deterministic and, for both bidders,
has discounted menus $C_i\le P_i+B_i$ and prices
$P_i(t,r)\ge t$, $B_i(t,r)\ge r$, $C_i(t,r)\ge t+r$
almost everywhere. No continuity or equality between bidders is assumed.
There is a common nondecreasing function $h$ on $(A,1)$ with
$t\le h(t)\le t+p$. Put
\[
 \pi(z)=\sup\big(\{A\}\cup\{t\in(A,1):h(t)<z\}\big).
\]
For almost every $(x,y)$ and both bidders,
\begin{align}
 C_i(x,y)&\ge h(x) &&(x>A),\label{eq:commonfloor}\\
 P_i(x,y)&\le\max\{A,x,\pi(x+y)\},\label{eq:priceupper}\\
 P_i(x,y)&=\max\{A,x,\pi(x+y)\} &&(y<p),\label{eq:pricelower}\\
 C_i(x,y)&=\max\{x+y,h(x)\} &&(y<p,\ x>A,\ h(x)<x+p).
 \label{eq:bundlefloor}
\end{align}
The roles of the two items can also be exchanged, potentially with a
different common function.
\end{theorem}

\begin{proof}
First note a useful consequence of the lottery test. On $y<p$ one has
\begin{equation}\label{eq:lowbarrier}
 P_i(x,y)\ge A,\qquad
 C_i(x,y)>x+y\quad\Longrightarrow\quad P_i(x,y)=\max(A,x).
\end{equation}
For the first assertion, increasing a price below $A$ is profitable
since $C_i\ge\sqrt{2/3}$. A singleton buyer may switch to the bundle
but its rival cannot buy item 2 alone since $y<p$, and cannot buy the
bundle against an existing singleton. For the second assertion suppose
$P_i>\max(A,x)$. Write $l=C_i-P_i$. If $l>0$ choose
$0<a<l$ sufficiently close to $l$ that $P_i+a>x+y$.
Use the lottery of Section~\ref{sec:lotterytest} with $u<P_i-x$.
The rival cannot take item 1 or the bundle by dominance, and item 2
alone is impossible by $y<p$. This gives the same strictly positive
gain as before, even if $a\le y$. If $l=0$ then
$P_i=C_i>x+y$, contradicting the price upper bound in that section.

Let $H_i(t)$ be the barrier $H(t)$ in the lottery test, defined from
the \emph{other} bidder's prices. For every $A<t<1$ we have $H_i(t)\ge t$:
the upper bound $P_{-i}(x,y)\le\max(A,x+y)$ allows all points with
$x<t$ close to $t$ and $0<y<t-x$, apart from a null set.
Set
\[
 h_i(t)=\min(H_i(t),t+p),\qquad
 g_i(a)=\sup_{A<t\le a} h_i(t).
\]
In particular $g_i$ is nondecreasing and at most $a+p$.

We claim $C_i(a,r)\ge g_i(a)$ for almost every $(a,r)$ with $a>A$.
Fix a menu satisfying the price bounds and compatible with almost every
reverse report. For any $A<t\le a$, if $k_i=C_i-B_i\ge t$ then
$C_i\ge t+p$. Otherwise $C_i\ge H_i(t)$. Indeed a strict violation
would yield a positive-area set with $k_i<x<t$, $x+y>C_i$ and
$P_{-i}(x,y)<t$. The report $(x,y)$ strictly wants the bundle
since $x<t\le a\le P_i$, while $(a,r)$ has a positive reverse option.
This is impossible. The same full-measure compatibility of the fixed
menu works for every $t$, so the supremum causes no null-set problem.

On the other hand, for almost every $(x,y)$ with $x>A$,
\[
 P_i(x,y)=x\quad\Longrightarrow\quad x+y\le H_{-i}(x).
\]
Indeed almost every point of the equality set is a density point of it.
Arbitrarily small left half-balls then have positive intersection with
that set, and at these points the item 1 price is strictly below $x$.
By the claim and \eqref{eq:lowbarrier}, $P_i(x,y)=x$ almost everywhere
on $x>A$, $0<y<g_i(x)-x$. Fubini therefore gives
$h_{-i}(x)\ge g_i(x)$ for almost every $x>A$.
Since $g_i\ge h_i$, interchanging the bidders proves that all four
functions agree almost everywhere. Take $h=g_1$.
This proves \eqref{eq:commonfloor}.

If \eqref{eq:priceupper} fails, lower the singleton price slightly
while keeping it above the stated maximum. A new item 1 buyer with
first value $a$ has $a>\max(A,x,\pi(x+y))$. Its opponent of type
$(x,y)$ cannot acquire item 1 alone by dominance and cannot acquire
the bundle since $C_{-i}(a,r)\ge h(a)\ge x+y$. The price cut gives a
strict gain as in the lottery test, a contradiction.

We next show \eqref{eq:bundlefloor}. Suppose $x>A$, $y<p$ and
$h(x)<x+p$. Then $H_i(x)=h(x)$ almost everywhere in this range.
If $C_i>x+y$, equation \eqref{eq:lowbarrier} gives $P_i=x$.
Now $l=C_i-x>y$ and the lottery test gives $H_i(x)\ge C_i$.
Together with \eqref{eq:commonfloor} and $C_i\ge x+y$ this proves
the formula, including the case $C_i=x+y$.

Finally suppose $y<p$ and $P_i(x,y)<\pi(x+y)$. On the nonempty
open interval $P_i(x,y)<a<\pi(x+y)$, monotonicity gives
$h(a)<x+y<a+p$, since $a>P_i(x,y)\ge\max(A,x)$.
For all sufficiently small $r>0$ the reverse bundle price
$C_{-i}(a,r)=\max(a+r,h(a))$ is strictly below $x+y$
apart from a null set, by \eqref{eq:bundlefloor}.
The reverse upgrade threshold satisfies
$k_{-i}\le C_{-i}-p<x$, and $x<a\le P_{-i}(a,r)$.
Thus $(x,y)$ strictly desires the bundle, while $(a,r)$ has a
positive singleton option. These conflicts have positive area,
contradicting compatibility. This proves \eqref{eq:pricelower}.
\end{proof}

\paragraph{Why the hypotheses matter.}
Under bidder symmetry and a discount, dominance follows by considering
two identical reports. Positive utility would require all maximizing
choices to share an item, since two positive singleton utilities make
the bundle strictly better than either. For symmetry only almost
everywhere, take a density point of the rival menu graph in the sense
that every neighborhood of the point in report and price space has
positive probability. Almost every point has this property by a
countable base. The two graph laws coincide, and their product is
concentrated on compatible pairs since the rival reports are independent.
Compatibility is closed by the finite menu comparisons. Thus the
diagonal pair at this point is compatible as well.

Continuity alone is insufficient. With asymmetric bidders one can sell
each item by comparing twice bidder 1's value with bidder 2's value
and charging the winner its threshold. The canonical item prices
are $z_j/2$ and $\min(1,2z_j)$ and the bundle price is the sum.
These are continuous, yet bidder 1's prices violate dominance.
Even with symmetric menus, removing the discount assumption allows the
continuous prices
\[
 P=\min(1,3/5+(t-r)_+),\quad
 B=\min(1,3/5+(r-t)_+),\quad C=1+3/5 .
\]
The bundle never strictly improves over the best singleton or empty.
Whenever a bidder can buy positively, the preferred singleton is
determined by comparing $x-y$ with $t-r$, since clipping to one can
only affect a nonpositive singleton utility. The comparisons reverse
for the rival, and equality permits disjoint choices. Empty at zero
therefore gives a feasible truthful rule with both singleton prices
below the corresponding rival coordinates when $\min(t,r)>3/5$.
These examples concern feasibility, not optimality.
\subsubsection{A global upgrade floor and the cost of raising it}
\label{sec:globalstep}
Retain only the hypotheses of Section~\ref{sec:barrier}, using
$p=5/12$. Denote the two common floors by $h_j$, one for each
physical item. Let $A=2/3$, $L=(2-\sqrt2)/3$ and $b_*=A+L$.

\begin{theorem}[A global upgrade floor]\label{thm:globalstep}
Suppose an unrestricted optimum is deterministic and satisfies the
hypotheses of the theorem in Section~\ref{sec:barrier}. Then almost everywhere,
\[
 h_j(a)\ge a+L,\qquad C\ge b_*,\qquad C-P\ge L,\qquad C-B\ge L .
\]
For small $\delta>0$ there exist simultaneous menu changes satisfying
all four price inequalities on $C,C-P,C-B$ and $C-(x+y)$ with
\[
 C\ge b_*+\delta,\qquad C-P,C-B\ge L+\delta,\qquad C\ge x+y ,
\]
retaining singleton dominance and the lower bound $p$. Here $(x,y)$ is
the rival's report.
The loss in total revenue is $o(\delta)$. These new menus may have
a premium. All the assertions about the changed prices are before
the null-set repair.
\end{theorem}

\begin{proof}
First record a bound valid also if a singleton cut introduces a premium.
Hold $B,C$ fixed and cut $P$ through a price $a>A$. Suppose
$B\in[p,1]$ and $C-a\ge l$ where $0\le l<p$.
Then for almost every such $a$
\begin{equation}\label{eq:cutpremium}
 -F_P(a,B,C)\ge (3a-2)l .
\end{equation}
Indeed set $k=C-B$ and $u=C-a$, with $C\ge B$.
For $k,u\le1$, the derivative is
$(2-3a)u-\tfrac32(u-B)_+^2$, from the area
$(1-a)u-(u-B)_+^2/2$ of the first singleton and its upper
edge lengths summing to $u$. Here one can differentiate the utility
revenue identity in Section~\ref{sec:mixjump}. For $k>1$, $u\le1$,
the bundle is inactive and $a>B$. The first singleton area is
$(1-a)B+(1-a)^2/2$ and its edge length is $1-a+B$.
The derivative is $(2-3a)B+(1-a)(1-3a)/2$.
For $u>1$ the bundle is again inactive. If $a\ge B$ the preceding
inactive formula applies, and if $a<B$ the area is
$1-a-(1-B)^2/2$ and edge length $1+B-a$. This gives derivative
$1/2-2a+2B-3B^2/2\le7/6-2a\le-(3a-2)p$.
These formulas suffice for integration, as the revenue is Lipschitz
in the prices by the utility identity.

Let
\[
 D=\min_j\operatorname*{ess\,inf}_{A<a<1}(h_j(a)-a)
\]
and suppose $D\le L$. On null sets we may adjust each monotone
floor to satisfy $h_j(a)\ge a+D$. Write $d=D+\delta<p$ for
small positive $\delta$. In the original menus the inversion bound
\eqref{eq:priceupper} yields, against $(a,r)$,
\begin{equation}\label{eq:dinverse}
 P\le\max(A,a,a+r-D),\qquad B\le\max(A,r,a+r-D).
\end{equation}
Perform the following changes for both bidders and both physical
items together.
\begin{enumerate}
\item Against $(a,r)$ with $a>A$, raise $C$ to $\max(C,a+d)$.
Raise $B$ by the same increment up to the ceiling $A$, keeping
$B$ fixed if already at least $A$. Apply also the exchanged rule
for $r>A$. The two changes are disjoint, since a change requires
the other coordinate below $d$ by dominance.
\item Only in the case $D=L$, against $(a,r)$ with $a,r\le A$,
raise $C$ to $\max(C,b_*+\delta)$.
\item Against any $(x,y)$ cut $P,B$ down to their respective caps
\[
 \max(A,x,x+y-d),\qquad\max(A,y,x+y-d).
\]
No price is increased in this step.
\end{enumerate}
All menus in the first step remain discounted throughout that
step, since $P\ge a$ and $B\ge p>d$. The first step only removes
allocations. Indeed a rise of $B,C$ together preserves the
comparison between them and the residual rise of $C$ can only
displace a bundle. The second step too can only displace a bundle.
Every newly assigned item from the final cuts must be a singleton.
A newly awarded first item to type $(a,r)$ against $(x,y)$
requires $a>\max(A,x,x+y-d)$, since otherwise its price was
not cut or it has no strictly positive utility. The reverse bidder
cannot buy that item by dominance, or the bundle since its new
price is at least $a+d>x+y$. The same argument applies to the
other item. This proves feasibility almost everywhere, with the
usual repair available. In particular newly introduced premiums
do not require any new compatibility assertion about old buyers.

We compare the gain from the first and third steps, initially
omitting the cost of the second. Fix a bidder $i$ and physical
item 1, and write $h=h_1$. Integrate over
\[
 \mathcal D=\{(a,s):A<a<1,\ h(a)<s<a+d\},
 \qquad l=s-a .
\]
At the intermediate bundle level $s$, the changed menus against
$(a,r)$ are exactly $0<r<l$, up to null sets. Indeed the old
bundle price there is $\max(a+r,h(a))$ by \eqref{eq:bundlefloor}.
Write $B_s$ for the intermediate second price, $k_s=s-B_s$ and
$q_s=a-k_s=B_s-l>0$, depending also on $r$. We have
\[
 a\le P\le a+\delta,\qquad p\le B_s\le a+\delta
\]
by \eqref{eq:dinverse}. The first-step derivative at this level is
\begin{align*}
 F_C+{\bf1}_{B_s<A} F_B
 &=1-2B_s+\tfrac32 q_s^2-(3a-2)q_s
      + k_s(3B_s-2)_+\\
 &\hspace{8mm}-(3a-2)(P-a)-\tfrac32(P-a)^2 .
\end{align*}
The formula at $B_s=A$ agrees from either side.

For each such $r$, the reverse cut of the first price through
level $a$ covers at least the interval
\[
 s=x+y,\qquad k_s<x<a .
\]
Indeed $k_s$ is at least the original $k=C-B$.
The indicated $(x,y)$ strictly wanted the original bundle, since
$x<a\le P$, $x>k$ and $s>C$. Thus the original reverse first
price is at least $a$ by capacity. Equality can be ignored in the
integral over $a,s,x$ by Fubini. The first two steps only raise
prices, while the final cap is below $a$, since $s<a+d$.
The interval lies inside the square since $k_s\ge s-1$.
These claims hold almost everywhere in $(a,s,r,x)$ by the
unit-Jacobian substitution $y=s-x$.
Consequently the width of the reverse cut at $(a,s)$ is at least
\[
 \frac1l\int_0^l q_s\,dr .
\]
Here we used the average of the lower bounds on a single width,
so no reverse price cut has been counted more than once.
By \eqref{eq:cutpremium}, its gain per unit width is at least
$(3a-2)l$ since the reverse bundle price is at least $s$.
We may cut the two singletons in either order, using the same
bound for the second cut. All remaining cut gains are nonnegative.
Summing over bidders and orientations uses each cut exactly once.

The term $-(3a-2)q_s$ therefore cancels in the integrated lower
bound. The remaining main term is
\[
 J=1-2B_s+\tfrac32(B_s-l)^2+(a+l-B_s)(3B_s-2)_+ .
\]
For $B_s\le A$ it decreases with $B_s$. For $B_s=A+\beta\ge A$
it equals
\[
 1-2A+\tfrac32(A-l)^2+3(a-A)\beta-\tfrac32\beta^2 .
\]
Since $0\le\beta\le a-A+\delta$, the final two terms sum to
at least $-3\delta^2/2$. The other error terms from $P-a$ cost
at most $\delta+3\delta^2/2$. Thus the combined gain is bounded
below, summed over the four orientations, by
\[
 \int_{\mathcal D} l
       \big(1-2A+\tfrac32(A-d)^2-\delta-3\delta^2\big)\,da\,ds .
\]
If $D<L$, the bracket is strictly positive for small $\delta$
and at least one $\mathcal D$ has positive area by definition
of $D$. There is no second step in this case. This contradicts
optimality, proving $D\ge L$.

Now \eqref{eq:dinverse} holds with $L$ in place of $D$.
If either singleton exceeds $A$, the same bound together with
$C\ge h_j(a)$ for the relevant coordinate $a>A$ and $C\ge a+r$
gives $C$ at least that singleton plus $L$, hence $C>b_*$.
When both are at most $A$, the inequality
$C^2\ge(C-P)^2+(C-B)^2+2/3$ forces $C\ge b_*$
by $C\ge\sqrt{2/3}>A$ and solving the quadratic.
Equality requires $P=B=A$. These facts also give both upgrade
bounds.

Finally repeat the changes with $D=L$, even if the essential
infimum is larger. Now $|\mathcal D|\le\delta$ and the bracket is
$O(\delta)$, so the possible combined loss is $O(\delta^2)$.
The second step costs $o(\delta)$ by dominated convergence:
the price increment is bounded by $\delta$, and for fixed menus
it eventually vanishes unless $C=b_*$. There $P=B=A$ and $F_C=0$.
The new bounds follow from the two caps, $C\ge b_*+\delta$,
$C\ge x+y$ and $C\ge x+d$ when $x>A$, and likewise for $y$.
\end{proof}
\subsubsection{A simultaneous price change at a low safe price}
\label{sec:floorstep}
Assume the hypotheses of Section~\ref{sec:barrier}. Let $m$ be the minimum of the four essential infima of singleton
prices, and assume $m<A$ (Section~\ref{sec:forced} gives this, computer-assisted).
Use $p=m$ in that section. In particular $m\ge5/12$.
Here $L=(2-\sqrt2)/3$ is the exact monopoly upgrade price.
In physical item order put
\[
 K_i(a,c)=\operatorname*{ess\,sup}
   \{x:P_{-i}(x,y)<a,\ x+y>c\},
\]
with value zero on a null set. This is nondecreasing in $a$ and
nonincreasing in $c$.

\paragraph{The safe-price plateau.}
For almost every menu of bidder $i$ against $(a,r)$, with $a>A$
and $r<m$, write $C=C_i(a,r)$, $B=B_i(a,r)$ and $k=C-B$.
Then
\begin{equation}\label{eq:safeplateau}
 k\ge K_i(a,C),\qquad
 \min(B,A)=\min(A,C-K_i(a,C)).
\end{equation}
Indeed, any report in the supremum has $x<a\le P_i(a,r)$ by
dominance. If $x>k$, it strictly wants both goods, contradicting the
rival's positive utility. Conversely if $B<A$ and $k>K_i(a,C)$,
raise $B$ slightly at fixed $C,P_i$. An original safe buyer cannot
switch to item 1 alone since $x\le k\le P_i$. New bundles require
$x$ above the new upgrade threshold and $x+y>C\ge a+r$, so by
dominance the rival cannot buy the bundle. Nor can it buy item 1
by the definition of $K_i$, or item 2 since $r<m$. The derivative
$k(2-3B)$ is positive. The same measurable variation and repair
as in Section~\ref{sec:lotterytest} give a contradiction on any set
of positive measure. In particular when $h(a)<a+m$, the price
$\min(B,A)$ is independent of $r$ throughout $0<r<h(a)-a$,
up to null sets.

\begin{proposition}[Floor and safe price cannot both be low]\label{prop:floorstep}
Under the hypotheses of Section~\ref{sec:barrier}, and with $m<A$ as above,
there exists $\eta>0$ such that for either bidder and every right
continuity point $t\in(A,1)$ of $h$ one cannot have both
\[
 h(t)-t\le L+\eta,\qquad
 h(t)-K_i(t,h(t))\le m+\eta .
\]
The claim holds also when $h(t)=t$. No lower bound on an
increase rate of $h$ is needed.
\end{proposition}
\begin{proof}
Since $m<A$,
$1-2m+3(m-L)^2/2>0$: this expression is decreasing up to $A$
and zero at $A$. Choose $\eta>0$ so small that
\[
 L+2\eta<m,\qquad m+3\eta<A,\qquad
 \gamma=1-2(m+3\eta)+\tfrac32(m-L-2\eta)^2-3\eta>0 .
\]
Suppose the two inequalities in the proposition hold.
Write $K_0=K_i(t,h(t))$. It is positive since
$K_0\ge t-m-\eta>A-m-\eta$.
There exists $\epsilon>0$ with
$K_i(t,h(t)+\epsilon)\ge K_0-\eta$.
This follows by increasing the sets $\{x+y>h(t)+1/n\}$ to
$\{x+y>h(t)\}$.
Fix $0<\delta<\min(\eta,\epsilon,\gamma/3)$ and put
\[
 h_1(a)=
 \begin{cases}
 h(a)&a<t,\\
 \max(h(a),h(t)+\delta)&a\ge t .
 \end{cases}
\]
This function is nondecreasing. Let $\pi_1$ denote its inverse
in the sense used for $\pi$ in Section~\ref{sec:barrier}.
The changed region
\[
 \mathcal D=\{(a,s):A<a<1,\ h(a)<s<h_1(a)\}
\]
has positive area by right continuity at $t$.
Throughout this region put $l_s=s-a$. Then
$0<l_s<L+2\eta<m$ and $h_1(a)-h(a)\le\delta$.

Make the following two changes simultaneously.
Against $(a,r)$ with $a>A$, bidder $i$ has $C$ raised to
$\max(C,h_1(a))$ and $B$ raised by exactly the same amount,
keeping $P_i$ fixed. For the other bidder against $(x,y)$ with
$y<m$, lower $P_{-i}$ to $\max(A,x,\pi_1(x+y))$, by
\eqref{eq:pricelower}. Make no other changes.
All statements about these formulas may initially ignore null sets.

Here is a check on the price ranges. For changed bundle menus
$r<h_1(a)-a<m$ by dominance and
$C=\max(h(a),a+r)$ by \eqref{eq:bundlefloor}.
At any intermediate price $s$ where the menu is being raised,
$0<r<l_s$ up to endpoints. By \eqref{eq:safeplateau},
\[
 k\ge K_i(a,C)\ge K_i(t,h(t)+\epsilon)\ge K_0-\eta.
\]
The intermediate safe price $B_s=s-k$ consequently satisfies
$m\le B_s\le h(t)+\delta-K_0+\eta\le m+3\eta<A$.
The discount is preserved. For every lowered singleton the old
price exceeds $\max(A,x)$, so the reverse bundle price is $x+y$
by \eqref{eq:lowbarrier}. The corresponding upgrade threshold
is at most $x+y-m<x$. Thus the discount holds throughout the
price cut as well.

Raising $B,C$ together only removes items. A new item 1 sale from
the price cut is a singleton and requires $a>\max(A,x,\pi_1(x+y))$.
The other bidder of type $(x,y)$ cannot take item 1 alone since
$x<a$, or the bundle since its new price is at least
$h_1(a)\ge x+y$. Thus capacity is preserved almost everywhere.
The menus with the empty option give truthful, individually rational
behavior. The dyadic repair gives an admissible pointwise mechanism.

We compute the gain by integrating derivatives over price levels.
For bidder $-i$ the old singleton price crosses $a$ in the decrease
exactly when, up to null sets,
\[
 s=x+y,\qquad (a,s)\in\mathcal D,\qquad s-m<x<a.
\]
Indeed the bounds on $x$ say $y<m$ and $x<a$. For fixed $s$ the
strict sublevel sets of both nondecreasing functions are initial
intervals with endpoints $\pi(s),\pi_1(s)$. Their endpoints and
the graphs $s=h(a),h_1(a)$ can be ignored in this integration.
All points of the indicated strip are in the unit square since
$s-m>a-m>0$ and $l_s>0$. The gain per $da\,ds$ is therefore exactly
\[
 (m-l_s)(3a-2)l_s
\]
using $-F_P=(3a-2)(s-a)$ and the full width $m-l_s$.

For bidder $i$, fix $(a,s)\in\mathcal D$. Its changed menus at
this level are exactly $0<r<l_s$. With $P=P_i(a,r)$ and
$q_s=B_s-l_s=a-k$, their derivative is
\begin{align*}
 F_B+F_C
 &=1-2(s-P)+\tfrac32(k^2-P^2)\\
 &=1-2B_s+\tfrac32 q_s^2-(3a-2)q_s
       -(3a-2)(P-a)-\tfrac32(P-a)^2 .
\end{align*}
As $m\le B_s\le m+3\eta$ and $0<3a-2\le1$, adding
$(3a-2)(m-l_s)$ to this derivative gives at least
$\gamma-\tfrac52(P-a)$. Also $P=a$ for $r<h(a)-a$
by \eqref{eq:lowbarrier}, and $0\le P-a\le r$ otherwise by the
price upper bound in Section~\ref{sec:lotterytest}. Hence
\[
 \int_0^{l_s}(P-a)\,dr\le
 l_s\big(l_s-(h(a)-a)\big)\le l_s\delta .
\]
The total gain from both changes is at least
\[
 \int_{\mathcal D} l_s(\gamma-5\delta/2)\,da\,ds>0 .
\]
This contradicts optimality. The computation used only ordinary
polynomial price derivatives and Fubini, with no differentiation
of the barrier or its inverse.
\end{proof}
\subsubsection{A necessary condition where monopoly pricing stops}
\label{sec:mixjump}

Use physical items $X,Y$ and reports $(x,y)$ for bidder 1 and $(t,r)$
for bidder 2. Let $A=2/3$, $L=(2-\sqrt2)/3$ and write
\[
 f(x,y)=\max\{0,x-A,y-A,x+y-A-L\}.
\]
These are the monopoly prices. In particular $A+L$ here is exact.
We use the canonical price bounds of Section~\ref{sec:purestrip}.
All the arguments initially require feasibility only almost everywhere.
The simultaneous dyadic repair of Section~\ref{sec:rule} then gives a
pointwise auction.

\begin{proposition}[Where monopoly pricing stops]\label{prop:mixjump}
Suppose a deterministic mechanism maximizes revenue among all randomized
mechanisms. Fix $0<m<\sqrt{2/3}$ and an interval $I$ with
$0<\inf I<\sup I<\min(1/3,\sqrt{2/3}-m)$.
Suppose bidder 1 has conditional utility $f$ for almost every
$(t,r)\in(m-a,m)\times I$, for some $0<a<m$.
Writing $B(t,r)$ for this bidder's price of $Y$, one must have
\[
 \int_m^{m+h}\int_I (A-B(t,r))_+^2\,dr\,dt=O(h^2)\qquad(h\downarrow0).
\]
There is no bundle discount assumption on either bidder.
\end{proposition}

\begin{proof}
First smooth bidder 2's first coordinate, including the simultaneous
effect on bidder 1's menu. Write $0<\epsilon<1/3$,
$T_\pm=t\pm\epsilon(1-t)$. Bidder 1 initially receives the mean of
the two menus against $(|T_\pm|,r)$. Bidder 2's new utility is the
mean of the original utilities evaluated at $((T_\pm)_+,r)$ against
the unmodified $(x,y)$. Each utility is convex and nondecreasing in
the bidder's own coordinates, since the clamped first coordinate is
convex and nondecreasing. Use its gradient wherever defined.

For $T_->0$ bidder 2's new $Y$ marginal is the ordinary mean. The
$X$ marginal has weights $(1-\epsilon)/2,(1+\epsilon)/2$ on the upper
and lower evaluations respectively. It is bounded by the ordinary
mean by own-coordinate monotonicity. For $T_-<0$ the lower branch
has zero $X$ marginal. Its $Y$ marginal is no greater than at the
reflected value $|T_-|$, because $|T_-|<1/3$ precludes a purchase
of $X$ alone, and every positive purchase at zero first value stays
positive. This reasoning disregards only null sets, including the
one-dimensional tie in $r$ at zero first value. Thus capacity holds
almost everywhere.

This simultaneous change costs at most $O(\epsilon^2)$ in total
revenue. The equal mixture of $|T_\pm|$ under uniform $t$ has density
$1/(1+\epsilon)$ below $\epsilon$ and $1/(1-\epsilon^2)$ above it.
The integral absolute difference from one is $2\epsilon^2/(1+\epsilon)$.
This bounds the change for bidder 1 up to a constant, by bounded
payments. For bidder 2 use the identity
\[
 R(U)=\int_0^1[U(1,z)+U(z,1)]\,dz-3\int_{[0,1]^2} U .
\]
The first edge is unchanged. In the other integrals clamping instead
of reflecting changes the mean by $O(\epsilon^2)$, because utilities
are 1-Lipschitz in the first coordinate and the two arguments differ by
at most $\epsilon$ on a set of $t$ of length at most $\epsilon$.
The same density estimate applies to the reflected means.

Take now $\epsilon=h/(1-m)$ for small $h$. For $m<T_+<m+h$ and $r\in I$,
one has $m-a<T_-<m$, and both evaluations of bidder 2 lie in the strip
of Section~\ref{sec:purestrip}. This bidder can receive only $X$.
Bidder 1's smoothed menu has utility $W=(f+g)/2$, where $g$ is the
menu against $(T_+,r)$ with canonical prices $P,B,C$.
Set
\[
 \begin{gathered} f_0=\max(0,x-A,y-A),\qquad g_0=\max(0,x-P),\\
 H=\tfrac12\max\{f_0+g_0,\ x-A+g\},\quad
 W_\delta=\max(W-\delta,H).\end{gathered}
\]
For $0<2\delta<1/3-L$ this is an admissible replacement of $W$.
Indeed it preserves convexity, monotonicity, normalization and the
unit marginal bounds. Verify $X$ capacity off ties as follows.
\begin{enumerate}
\item If $f_0+g_0$ wins, $f_0$ cannot newly award $X$, since $x>A$
already suffices for an $X$ allocation under $f$. For $g_0$ to newly
award $X$ one needs $x>P$ and a prior $Y$ singleton, hence $y>B$.
But $PB\ge1/3$ implies $x,y>1/3$ and $x+y>2/\sqrt3$, so
$f-f_0>1/3-L$. This contradicts the winning condition.
\item If $x-A+g$ wins one must have $y\le L+2\delta<1/3$ by comparison
with $W-\delta$. If $g$ does not award $Y$ then the first case applies
as well. Otherwise $g$ awards the bundle since $B\ge1/3$.
Bidder 2 therefore does not receive $X$ at $T_+$ and so cannot receive
it at $T_-$ either, by monotonicity.
\end{enumerate}
Ties between identical affine functions give identical marginals.

For the strict gain put $D=(W-W_\delta)/\delta\in[0,1]$. On the
bundle region of $f$, namely $x,y>L$ and $x+y>A+L$, $D=1$ except
possibly within strips of total area at most $6\delta$. Indeed
increasing all three strict thresholds by $2\delta$ ensures
$f-f_0\ge2\delta$. Also $D=1$ on the disjoint rectangle
$x<L,\ y>B+2\delta$, since $g_0=0$ and $x-A<-2\delta$ there.
On the right edge $D=0$ for $y<L$ by the second term of $H$.
The bundle area of $f$ is $(1-L)^2-(A-L)^2/2=2(1-L)/3$.
Consequently integration by parts gives
\[
 R(W_\delta)-R(W)
 \ge\delta\big[L(2-3B)-(18+6L)\delta\big].
\]
Use $\delta=L(A-B)_+/14$, taking $W$ unchanged when this is zero.
Since $18+6L<21$ this gains at least
$3L^2(A-B)_+^2/28$. Integrating, with $dT_+=(1-\epsilon)dt$,
proves the claim by the $O(\epsilon^2)$ cost bound and optimality.
\end{proof}

\begin{corollary}[Strict separation above the lowest price]\label{cor:noonset}
Suppose a deterministic optimizer among all randomized mechanisms has
discounted menus with singleton prices at least the corresponding
rival values and $C\ge b_*:=A+L$ almost everywhere.
In the orientation of Proposition~\ref{prop:mixjump}, write $P'(x,y)$
for bidder 2's price of $X$. Call $x>L$, $x+y>b_*$ the active set
for this price. Let $M<A$ be the minimum of the four essential
infima of the singleton prices on their respective active sets.
Then for every $d>0$,
\[
 \mathop{\rm ess\,inf}_{x>L+d,\ x+y>b_*+d} P'(x,y)>M ,
\]
using $+\infty$ for the essential infimum over a null set.
This holds for all four orientations.
\end{corollary}

\begin{proof}
For $t<M$ on the low strip the monopoly menu $f$ is feasible.
Indeed the rival can receive only $X$, at points with $P'(x,y)<t$.
Then $x<t<A$ by dominance and the point is outside the active set,
so $f$ does not assign $X$. By Section~\ref{sec:purestrip}, a best
discounted menu on this strip has $P=A$ and $L\le k\le A$.
At fixed $k$ its revenue is bounded above by that at $C=G(k)$,
$B=G(k)-k$. Along the latter family the derivative in $k$ is
$-k(2-3B)$, negative for $k>L$. Thus only $f$ is optimal.

For $M<t<M+h<A$ all possible $X$ pressure lies at
\[
 x\le M+h,\qquad y\ge M.
\]
The first bound is dominance. For the second, on $y<M$ a price $P'<A$
could be raised slightly with strict profit since $C'\ge b_*$.
The only possible newly assigned item is $Y$ in a bundle replacing
$X$ alone. A buyer $(s,r)$ switching this way has $s+r>C'\ge b_*$
and $r>C'-P'-\delta>L$ for sufficiently small price increase $\delta$.
The opponent therefore cannot have held $Y$ alone at $y<M$ by
the active-set definition, nor a bundle against an existing $X$
sale. Thus $P'\ge A$ there almost everywhere.

Use the smoothing of Proposition~\ref{prop:mixjump} with $m=M$ on
any strip $I$ as there. Each post menu $g$ has $P=A$, $B\le A$ and
$C\ge b_*$ by Section~\ref{sec:purestrip} and hypothesis. We claim
there is a sequence of post menus for $h\downarrow0$ with $B\to A$
and $C\to b_*$. Indeed, if not, their parameters stay outside some
fixed neighborhood of $(A,b_*)$ almost everywhere for all sufficiently
small $h$. Menus with $B$ bounded away from $A$ admit the uniform
strict gain in Proposition~\ref{prop:mixjump}. For a possible limit
$(A,C_0)$ with $C_0>b_*$, consider the option
\[
 Z=(x+y-b_*)/2
\]
in the sixteen-plane representation of $W=(f+g)/2$. This pairs the
bundle of $f$ with empty in $g$. Choose $a$ strictly between the
mean of $y$ on
\[
 K=\{x,y<A,\ b_*<x+y<C_0\}
\]
and $C_0/2$. This is possible by symmetry and the strict upper bound
on $x+y$. For small $\delta>0$, subtract $\delta(A-a)$ from every
plane involving the bundle of $f$, then add $\delta(y-a)$ to $Z$
only. The net change to $Z$ is $\delta(y-A)$.

At the limiting parameters $K$ is precisely the strict choice region
of $Z$, up to ties. This plane has no contact with either upper edge
since a singleton is strictly profitable there under $g$.
The common subtraction contributes zero to the revenue derivative,
since three times the bundle area of $f$ equals its two upper edge
lengths combined. Differentiating by bounded convergence therefore
gives first-order gain $3\int_K(a-y)>0$.

This change is feasible uniformly for sufficiently small $\delta,h$
and sufficiently close post parameters. Marginals stay in $[0,1]$
and the utility remains normalized at zero. The new $Z$ never exceeds
the old $W$, since for $y>A$ the old plane pairing the bundle of $f$
with $Y$ of $g$ dominates it by $B\le A$ and $\delta<1/2$.
Off the active set, wherever there is $X$ pressure, $x<A$ and $f$
did not award $X$. The old winning plane there is unchanged and
still wins, up to ties.

On the active set the lower evaluation of bidder 2 awards nothing.
Thus its smoothed $X$ probability is at most $1/2$. Wherever the upper
evaluation awards $X$, the old choice in $g$ has no $X$, and $x<A$.
An option allocating more than half of $X$ must use $X$ in both
component menus. The singleton $X$ in either component loses to empty
with the other component fixed, except possibly when the comparison
is to the altered $Z$. In that case $x\le M+h<A-2\delta$ still
precludes it. Thus the only candidate pairs both bundles. If $g$ chose
$Y$ alone, that pairing loses by the common subtraction. If $g$ chose
empty, it loses to the altered $Z$ for $y\ge a$, again by comparison
after the common subtraction. For $y<a$ we have
$x+y\le 2y+h<2a+h<C-2\delta$, so that same comparison still works.
This proves capacity.

The gain for a fixed sufficiently small $\delta$ remains strictly
positive on a neighborhood of $(A,C_0)$ by uniform convergence of
the finitely many option planes and the revenue identity. A finite
cover of the compact set of parameters away from $(A,b_*)$ now gives
a uniform positive gain on the crossing strip. This contradicts the
$O(h^2)$ cost and proves the sequence claim. Choose the menus on
slices compatible with almost every reverse report. For any fixed
$d>0$, one of these menus awards $X$ whenever
$x>L+d$ and $x+y>b_*+d$, because $k=C-B\to L$. Thus almost
every such report has $P'(x,y)\ge t>M$, as claimed.
\end{proof}

\paragraph{Regular reports.}
Here and in the rest of this section a rival report is regular if it lies
outside a fixed null set, chosen for each bidder and orientation so that
all almost-everywhere conclusions of this section hold there and, for
almost every first coordinate $t$, almost every point of the line
$\{t\}\times(0,1)$ is regular. A sequence of regular menus (or slices)
with $B\to m$ means sets $S_n$ of regular reports of positive measure
and price triples $T_n$ such that on $S_n$ all three prices lie within
$1/n$ of $T_n$ and the second price of $T_n$ tends to $m$; limits of
prices are limits of $T_n$. The same applies to any other limit named
in place of $m$. Such sequences exist whenever $m$ is the essential
infimum, since the prices range over a compact set and any set of
positive measure contains a subset of positive measure on which the
prices vary by less than $1/n$. When a proof pairs $(t,r)$ with a second
slice $(t,r_0)$, the same argument applied in $(t,r,r_0)$ gives a set of
positive measure of pairs, and all comparisons are made on it.

\paragraph{Two further consequences.}
If $m<A$ is the minimum over the four unrestricted essential
infima, then the same strict conclusion holds with $m$ in place
of $M$, even when the active minimum is at least $A$: it follows
immediately for $M>m$ and by the corollary for $M=m$.

When $M<A$, for every $e>0$ there exists $d>0$ such that, writing
$B(t,r)$ for the price of $Y$ offered against $(t,r)$, one has
\[
 t<M+d,\qquad C(t,r)>b_*+e
 \quad\Longrightarrow\quad B(t,r)\ge A
\]
almost everywhere in every orientation. Indeed, choose $d$ so the
corollary bounds all four active prices above $M+d$ with margin $e$
in the report coordinates. Raising $B<A$ slightly to $B'<A$ would
strictly improve revenue. Any new allocation is a bundle replacing
$Y$ alone at $x>C-B'>L+e$ and $x+y>C>b_*+e$. The opponent could
not have held a bundle before, and cannot hold $X$ alone by the price
bound. In particular, on any sequence of regular slices with
$B\to M$ and $C\to c>b_*$, necessarily $\liminf t>M$.
\subsubsection{Where can the lowest price occur?}
\label{sec:onset}
Retain the discounted, dominant hypotheses and the notation of
Section~\ref{sec:floorstep}. The localized sales result of Section~\ref{sec:forced} gives $m<A$.
Here $m$ is the minimum of the four essential infima, without
any restriction on the rival reports. All statements on menus
here hold almost everywhere. We orient the items so that the
singleton being followed is $B_i(t,r)$, the price of item 2.
Write $b_*=A+L$, and use the barrier of item 1 with $p=m$.

\paragraph{A uniform bound.}
In fact $m\ge 15/32$, so $2m>b_*$. To see this, use
Theorem~\ref{thm:class}. When both singleton prices are at most $A$,
their product is at least $1/3$, so each is at least $1/2$.
For $a>A>b$ write $\delta=a-A$, $\Delta=a+b-C$, $k=a-\Delta$.
If $\Delta\ge3\delta/2$, then
\[
 b\ge G(k)-k-3\delta^2/16
 =1/2+3(k-A)^2/4-3\delta^2/16\ge 1/2 .
\]
Otherwise, integrating the two pieces of $\Phi$ gives
\[
 b\ge 1/2+\Delta-\Delta\sqrt{3a/2-\Delta}
 \ge 1/2-\Delta(1/2-\Delta)/2\ge 15/32 .
\]
Here $\sqrt z\le(1+z)/2$, and at $\Delta=0$ the same bound
follows by substitution.

\paragraph{The minimum bundle price.}
For each physical item,
\begin{equation}\label{eq:onsetfloor}
 h(A+)\ge b_*,\qquad C_i(t,r)\ge b_*.
\end{equation}
Suppose $c=h(A+)<b_*$. Take regular slices with $t\downarrow A$,
$r\downarrow0$ and $t+r<\sqrt{2/3}$. By \eqref{eq:bundlefloor}
and \eqref{eq:lowbarrier} one has $C\to c$, $P=t$, since
$C\ge\sqrt{2/3}$ and $h(t)<t+m$. On these slices $B\le A$
by Section~\ref{sec:purestrip}. Raising $B,C$ together gives
\[
 0\ge F_B+F_C=2(G(C-B)-C)-3(t-A)^2/2.
\]
Thus $c\ge G(c-A)$, impossible for
$\sqrt{2/3}\le c<b_*$. It follows that $\pi(z)=A$ for $z\le b_*$
for either item. If $t>A$ or $r>A$ the bundle bound follows by
\eqref{eq:commonfloor}. If both are at most $A$ and $t+r\le b_*$,
both singleton prices are at most $A$ by \eqref{eq:priceupper}.
At $C<b_*$ the no-sale area would then be at most
$A^2-(2A-C)^2/2<1/3$, a contradiction.
For $t+r>b_*$ use dominance directly.

\paragraph{Locating the opposing constraint.}
Define $m_+$ as the minimum over both bidders and both orientations
of the essential infimum of $B_i(t,r)$ on $r>L$, $t+r>b_*$.
Then
\begin{equation}\label{eq:pressuresource}
 B_i(t,r)<A\quad\Longrightarrow\quad t\ge m_+\ge m.
\end{equation}
Indeed, increase $B_i$ slightly to $B'<A$ holding $P_i,C_i$ fixed.
The positive derivative is $(C_i-B_i)(2-3B_i)$.
The only new item that can be awarded is item 1 to a former
item 2 buyer, as a bundle. Such a buyer $(x,y)$ has
$x>C_i-B'>L$ and $x+y>C_i\ge b_*$. The rival could not previously
have won a bundle against that sale, and cannot win item 1 alone
if $t<m_+$, by the definition in reversed item order.
This proves the implication. The same proof applies if $C_i=P_i$.

By the $m$ version following Corollary~\ref{cor:noonset} and $2m>b_*$ there exists $d>0$
such that
\begin{equation}\label{eq:onsetstrip}
 B_i(t,r)<m+d\quad\Longrightarrow\quad r<m-d .
\end{equation}
Indeed, choose $e>0$ so small that $m-e>L+e$ and $2m-e>b_*+e$.
On $r\ge m-e$, $t\ge m$, the corollary bounds the price strictly
above $m$. Decrease $d\le e$ so that $m+d<A$ and all four
orientations are covered. Thus the possibility $r\to m$ is excluded.

\paragraph{The strict-discount case above $A$.}
There exists $d'>0$ such that
\begin{equation}\label{eq:onsetstrict}
 t>A,\quad C_i<P_i+B_i\quad\Longrightarrow\quad
 B_i(t,r)\ge m+d' .
\end{equation}
To prove this, suppose regular menus satisfy $t>A$, $B_i\to m$.
Take $t$ at continuity points of $h$ with all almost-everywhere
slice conclusions valid. By \eqref{eq:onsetstrip} we have $r<m$.
The corollary gives $\limsup r\le L$. By
\eqref{eq:safeplateau} we have $K_i(t,C_i)=C_i-B_i$.
Writing $l_0=h(t)-t$, we also have
\[
 h(t)-K_i(t,h(t))\le C_i-K_i(t,C_i)=B_i .
\]
Proposition~\ref{prop:floorstep} therefore forces $l_0>L+\eta$
eventually for a fixed $\eta>0$. In particular $C_i>t+r$,
$P_i=t$ by \eqref{eq:lowbarrier}. If this menu has strict
discount, the lottery test gives $H_i(t)=C_i$, where $H_i$ is
as in Section~\ref{sec:barrier}. For almost every
$r'\in(L+\eta/3,L+2\eta/3)$ we have $r'<l_0\le m$.
Hence $C'=C_i(t,r')>t+r'$, $P'=P_i(t,r')=t$ and
$C'\le H_i(t)=C_i$, including zero discount at the new menu.
By \eqref{eq:safeplateau},
\[
 B_i(t,r')\le C'-K_i(t,C')\le C_i-K_i(t,C_i)=B_i .
\]
Such slices contradict Corollary~\ref{cor:noonset} with
any fixed margin below $\eta/3$. This proves \eqref{eq:onsetstrict}.
In particular any remaining sequence with $t>A$ has, eventually,
$P_i=t$, $C_i=t+B_i$, $B_i\ge1/2$ and $h(t)=t+m$.
The final equality follows because $h(t)<t+m$ would imply
$C_i=h(t)$ by \eqref{eq:bundlefloor}, contradicting $B_i\ge m$.

\paragraph{At or below $A$.}
Consider a sequence of regular menus of the same orientation with
$t\le A$, $B_i\to m$. Corollary~\ref{cor:noonset} gives
$\limsup(t+r)\le b_*$, since $t\le A$.
The proof of \eqref{eq:safeplateau} applies without change when
$t\le A$, using only $P_i\ge t$ and $r<m$. Hence for all
sufficiently late terms $K_i(t,C_i)=C_i-B_i$.
Pass to a subsequence with $C_i\to c\ge b_*$. Then
\begin{equation}\label{eq:onsetlimit}
 h(A+)\ge c>b_*,\qquad P_i=A\text{ eventually}.
\end{equation}
Indeed, if $h(A+)=b_*$, then for every $\epsilon>0$
there is a fixed index with $B_i<m+\epsilon$ and
$K_i(t,b_*)\ge b_*-m-\epsilon$. Right continuity in the
second argument gives $K_i(t,b_*+\rho)\ge b_*-m-2\epsilon$
for some $\rho>0$. At continuity points $a\downarrow A$,
$h(a)\to b_*$, so $K_i(a,h(a))\ge b_*-m-2\epsilon$ eventually.
This contradicts Proposition~\ref{prop:floorstep}.
Now $h(A+)>b_*$ implies $P_i=A$ eventually by
\eqref{eq:pricelower}. Thus $c\le A+m$ by the discount.
The no-sale area bound implies $c>b_*$, since at limiting prices
$A,m,b_*$ the no-sale area is strictly smaller than that for
$A,A,b_*$, namely $1/3$. If $h(A+)<c$, take a regular
$a>A$ with $h(a)<c$, $h(a)<a+m$. At small $r'>0$ the bundle
price is $h(a)$ by \eqref{eq:bundlefloor}, taking $a$ sufficiently
near $A$ that $h(a)>a$. But
$K_i(a,h(a))\ge\limsup (C_i-B_i)=c-m$, contradicting
$K_i(a,h(a))\le h(a)-m$. This proves \eqref{eq:onsetlimit}.

In either case $m\ge1/2$. For a sequence below $A$ this follows
from $P_i B_i\ge1/3$ and $P_i=A$. For the case above $A$ it was
proved following \eqref{eq:onsetstrict}. One of the two cases
must occur for at least one orientation by the definition of $m$.
\subsubsection{A uniqueness test with one item contested}
\label{sec:unique}
Suppose the conditional problem on the uniform square forbids
item 1 on a measurable set $E$ and places no other restrictions
on allocations. Here feasibility can be interpreted almost everywhere.
Fix $A\le P<1$. Consider two feasible discounted menus $u_1,u_2$
with that same first price, $B_j\le A$, $C_j\ge b_*$,
$k_j=C_j-B_j$. The following argument applies even if $E$ is
irregular and even if one menu has zero discount.

\begin{proposition}[Uniqueness with one item contested]\label{prop:unique}
If both menus maximize revenue among all feasible truthful
randomized alternatives, their prices coincide.
\end{proposition}
\begin{proof}
If $k_1=k_2$ but $C_1\ne C_2$, there is a strict improvement by
interpolation at fixed $k_1$. All intermediate menus are feasible
since item 1 sales decrease with $C$ at fixed $P,k$.
Revenue has second derivative $-2$ along this segment.
Otherwise relabel so $k_1>k_2$. If $B_1=A$, then
$C_1=k_1+A>C_2$. Decreasing $C_1,B_1$ slightly at fixed
$k_1$ is feasible by comparison with menu 2. Indeed the criterion
for awarding item 1 is $x>P$ or both $x>k$ and $x+y>C$.
The change strictly improves revenue since
\[
 F_B+F_C=2(G(k_1)-k_1-A)-3(P-A)^2/2<0
\]
by $L<k_1<1$.

Thus $B_1<A$. Mix the two menus equally, representing their
mean utility by the sixteen pairs of planes. Raise only the price
of the plane that pairs item 2 alone in menu 1 with the bundle in
menu 2. Its allocation is $(1/2,1)$.
This is feasible since wherever item 1 is forbidden this plane
could not have been strictly chosen in the mixture.
Its strict choice region, up to boundaries, is
\[
 k_2<x<k_1,\qquad \max(B_1,C_2-x)<y<1 .
\]
Indeed in the bundle test $x<k_1\le P$ makes $x+y>C_2$
imply $y>C_2-P$. The pair in the other order has strictly higher
price since $k_1>k_2$. The stated region reaches the top face,
has no right-face contact and has height strictly above $1/3$
for every interior $x$, since $C_2-x<B_2\le A$.
Consequently three times its area strictly exceeds its top length.
By the revenue identity this is precisely the strict sign needed
for a sufficiently small increase in the chosen plane's price.
Differentiation uses bounded convergence of the utility deficit
divided by the increment. This gives a contradiction.
\end{proof}

The argument gives more than uniqueness. If the two menus have
approximately equal revenues and converge to different limiting
price triples obeying the hypotheses, the strict improvement
persists near the limits. For the mixed-menu change, fix a
sufficiently small positive increment at the limit. Continuity
of the finite maximum on the square implies continuity of
revenue, including the edge integrals. For the $B_1=A$ change
the strict derivative and the comparison $C_1>C_2$ also persist.
If limiting $k$'s coincide but the bundle prices differ, one
may interpolate the bundle prices and use the larger of the two
actual upgrade thresholds. This preserves feasibility by comparison
with the lower-bundle-price menu, and the strict gain persists by
continuity. These comparisons apply on measurable sets of opposing
reports by the same rational choices and repair used above.
\subsubsection{Extending pure-strip prices across the exclusion boundary}
\label{sec:transfer}
Write $M=m_+$ as in \eqref{eq:pressuresource}.
We first treat the case when the unrestricted minimum is approached
on menus with $t\le A$. In this case $M=m$.

Indeed suppose $M>m$. There is a fixed bidder and orientation
and a positive-measure set of regular slices with $t<A$, $r<m$ and
$B_i(t,r)<\min(M,m+d)$, with $d$ as in \eqref{eq:onsetstrip}. Here we use \eqref{eq:onsetstrip}
and the definition of an essential infimum approached on these slices.
Then $t\ge M$ by \eqref{eq:pressuresource}, $t+r\le b_*$
by the definition of $M$, and $P_i=A$ by \eqref{eq:pricelower}.
Fix $r_0$ with these properties on a positive-measure set $T$ of $t$,
taking regular sections by Fubini. At almost every such $t$, only
item 1 can be taken by the reverse bidder, precisely on
$E_t=\{(x,y):P_{-i}(x,y)<t\}$. The menu $u_0(t)$ on this
section is therefore optimal against every feasible discounted
menu with first price $A$ obtained from the other regular menus
by the elementary comparisons in Proposition~\ref{prop:unique}.
We give the details needed about this assertion below.

For $0<s<\delta$ small, consider instead the same bidder's menu
against
\[
 (t,r_s),\qquad r_s=b_*-t+s .
\]
On this region $r_s>L$, $r_s<m$ uniformly for small $\delta$,
since $t\ge m$ and $2m>b_*$. On regular slices the old prices
obey
\[
 A\le P_i(t,r_s)\le A+s,\quad M\le B_i(t,r_s)\le A+s,
 \qquad C_i(t,r_s)\ge b_*.
\]
Use the inverse bounds from Theorem~\ref{thm:globalstep}.
These menus also respect the constraint forbidding item 1 on
$E_t$. Indeed a strictly positive reverse singleton option requires
the reverse bidder to take either the first item or the bundle,
as $r_s<m$ rules out item 2 alone.

For almost every fixed $t\in T$ the upper limit of conditional
revenues of these menus as $s\downarrow0$, ignoring null sets,
is strictly below the conditional revenue of $u_0(t)$.
To verify this choose limiting triples from regular sections.
They have $P=A$, $M\le B\le A$, $C\ge b_*$ and satisfy the
discount and the constraint on $E_t$. The latter follows by
pointwise convergence off the finitely many limiting indifference
lines. If one such triple had greater revenue, it could replace
$u_0$ on the pure strip. In case of equal revenue apply
Proposition~\ref{prop:unique}, since $B$ differs, to obtain a
strictly better feasible alternative there. For clarity, all
comparisons here can be made with a countable list of menus.
Approximate the limiting prices and those of $u_0$ by prices
rounded as follows. Keep $P=A$, round $k$ up and $C$ up with
$k\le A$ and $C\ge A$, using rational numbers, taking $B=C-k$.
This weakly shrinks item 1 sales. In the interpolation and
price-cut comparisons of Proposition~\ref{prop:unique}, the same
rounding applies to the final feasible discounted menu. For its
lottery comparison round the two component menus this way and
choose a rational positive price increment on their specified pair
of planes. The changed plane still cannot create item 1 sales on
$E_t$, and all strict revenue inequalities persist by continuity.
Thus one of countably many fixed alternatives would strictly improve
on the pure strip. For each alternative, feasibility against $E_t$
is measurable in $t$, and strict gains are impossible almost
everywhere by the usual one-bidder change and repair. This argument
applies before fixing $r_0$, so Fubini permits the stated choice.
Compactness now gives the strict bound on the upper limit.

Finally apply Theorem~\ref{thm:globalstep} with parameter $\delta$.
After the simultaneous changes, on every regular target slice
$(t,r_s)$ the reverse bidder can receive only item 1, since its
bundle price is at least $b_*+\delta$ and its second price is at
least $m$ (the new singleton cuts stop at $A$ or above).
The new first-item demand is contained in $E_t$, since $t<A$.
Thus $u_0(t)$ is feasible on the entire target strip with the
new reverse menus. Replace the changed menus by $u_0(t)$ there
whenever this improves revenue. Each price changed in the theorem
by at most $O(\delta)$, so each conditional revenue changed by at
most $O(\delta)$ by the utility formula. The positive gain divided
by $\delta$, integrated over $t\in T$, $0<s<\delta$, has strictly
positive lower limit by Fatou's lemma after setting $s=\delta z$,
$0<z<1$. Equivalently, apply Fatou to a sequence $\delta\downarrow0$;
the exceptional null sets are then countable in number.
The gain exceeds the original $o(\delta)$ cost. This contradicts
optimality and proves $M=m$ in the stated case.
\paragraph{The high-coordinate case.}
We now prove $M=m$ also when the minimum is approached with $t>A$.
Assume $M>m$. By \eqref{eq:onsetstrict} and the conclusions immediately
following it, there are an orientation, a number $\epsilon>0$ and a positive-measure
set with $t>A$, $B<\min(M,m+\epsilon)$, $P=t$, $C=t+B$ and $h(t)=t+m$, where the barrier
uses $p=m$. Since $t>A$ and $B<M$, the active-set definition gives
$r<L$ up to null sets. For $r<L$ the reverse bidder cannot obtain
item 2 alone, or the bundle since its upgrade over item 1 costs
at least $L$ by Theorem~\ref{thm:globalstep}. Thus item 2 is free
of competition and the only constraint is to avoid awarding item 1
on $E_t=\{(x,y):P_{-i}(x,y)<t\}$. Separate prices $t,1/2$ are
feasible by singleton dominance. They strictly improve on separate
prices $t,B$ unless $B=1/2$. Hence $m=1/2$ by $m\ge1/2$.
Fix a regular $r_0<L$ for which the stated separate menu occurs
on a positive-measure set $T$ of $t\in(A,1)$, taking the section
by Fubini as detailed below.

For $t\in T$ and $r=L+s$ with $0<s<1/2-L$, the original prices
satisfy almost everywhere
\[
 C\ge t+1/2,\qquad P=t,\qquad B\ge M>1/2 .
\]
Indeed $h(t)=t+1/2$ gives the first bound, $C>t+r$ and
\eqref{eq:lowbarrier} give the second, and the active-set bound
gives the last. These menus too avoid awarding item 1 on $E_t$,
since a reverse bidder with a positive singleton option there
cannot choose item 2 alone. If $B>A$, replace $B$ for this
comparison by $\widehat B=\max(A,C-t)$, leaving $P,C$ fixed.
Otherwise put $\widehat B=B$. This weakly increases revenue by
the sign of $F_B$, retains the discount, and only shrinks
item 1 demand since $k=C-\widehat B$ weakly increases.
In particular $\widehat B\ge\min(A,M)>1/2$.
If $\widehat B>A$ the comparison menu is separate and its
loss against the separate prices $t,1/2$ is at least $(A-1/2)^2$.

For almost every fixed $t\in T$, the essential upper limit of
the original conditional revenue as $s\downarrow0$ is strictly
below $t(1-t)+1/4$. To see this, consider the comparison menus
with $\widehat B\le A$. On the pure strip at $(t,r_0)$ we may
substitute any such menu, or its half mixture with the separate
menu and a positive rational increase of the price of the
$(1/2,1)$ plane specified in Proposition~\ref{prop:unique}.
All these changes respect $E_t$. The plane could not have
strictly won where item 1 was forbidden. For almost every
$(t,r_0,s)$ none of them improves revenue at the pure menu.
Indeed otherwise fix $s$ and one of these countably many
operations giving a strict improvement on a positive-measure
set of $(t,r_0)$ by Fubini, and change just those menus.
This justifies the regular-section choice above.
Pass to any limiting comparison prices along such regular $s$.
By continuity of finite-menu revenue the same weak inequalities
hold at the limit for every rational increment. If the limiting
$k=t$, the menu is separate at a second price at least $\min(A,M)$ and
is strictly worse. If $k<t$, equality in revenue is impossible
by the mixed-plane improvement in Proposition~\ref{prop:unique},
with the first menu separate at $1/2$ and the second price of
the other menu at most $A$. Compactness proves the strict bound
on the upper limit.

Finally apply Theorem~\ref{thm:globalstep} for small $\delta$.
Against $(t,L+s)$ for $t\in T$ and $0<s<\delta$, the separate
prices $t,1/2$ are now feasible, regardless of any reverse
singleton cuts. The reverse bidder cannot take item 2 alone
by the singleton floor $1/2$, nor in a bundle since its upgrade
cost is at least $L+\delta$. A reverse first singleton is
impossible when $x>t$ by retained dominance. The global changes
alter each price by at most $\delta$, by \eqref{eq:dinverse}
with $D=L$ and the original bundle bounds. Replace the changed
menus on this strip by the separate menu wherever profitable.
As in the preceding transfer proof, Fatou's lemma after $s=\delta z$
gives a strictly positive lower limit for the resulting gain
divided by $\delta$. This contradicts the $o(\delta)$ global cost.
Thus $M=m$ in both cases.
\subsubsection{The price triples at the infimum}
\label{sec:triples}
Here is a consequence of the preceding comparisons that makes the
residual possibilities explicit. The infimum is essential in the
probabilistic sense. There is no assertion of pointwise attainment.

\begin{theorem}[Price triples at the infimum]\label{thm:triples}
Suppose a deterministic maximizer of the unrestricted problem has the
discount and dominance properties of Section~\ref{sec:barrier}.
In the notation of Sections~\ref{sec:onset}--\ref{sec:transfer},
\[
 1/2\le m=M<A,\qquad
 \kappa=A-\sqrt{4(m-1/2)/3}.
\]
In every orientation, a sequence of regular menus with $B\to m$
must satisfy one of the following descriptions on passing to a
subsequence. Here $B$ is the second singleton price and $(t,r)$
is the rival report.
\begin{enumerate}
\item For $t\le A$, the prices converge to
$(A,m,G(\kappa))$. In fact $P=A$ eventually. Also $\liminf t>m$,
$\liminf t\ge\kappa$, $\limsup(t+r)\le b_*$,
and $h(A+)\ge G(\kappa)$. If the sequence is on the active set,
$t+r\to b_*$.
\item For $t>A$, necessarily $m=1/2$. The original prices
eventually satisfy $P=t$, $C=t+B$, and $h(t)=t+1/2$ for
the floor defined with $p=m$. At almost every $r_0\in(0,L)$
with that same $t$, the prices are exactly $(t,1/2,t+1/2)$.
If the original sequence is on the active set then $r\to L$.
\end{enumerate}
In particular, some sequence on the active set has one of these forms.
On that set, no positive-measure collection of menus can have $B=m$.
\end{theorem}
The bound $m<A$ rests on the computer-assisted localized sale constraint
of Section~\ref{sec:forced}.

Regular slices and menus are as defined in Section~\ref{sec:mixjump},
before the two further consequences of Corollary~\ref{cor:noonset}.

\begin{proof}
The bounds and $M=m$ were proved above. The active-set definition now
gives an approaching sequence for at least one orientation.
Corollary~\ref{cor:noonset} applied with positive rational margins
shows that the infimum is never realized on a positive measure of this
set, and gives the asserted boundary limits there.

In the first case, pass to a convergent subsequence of bundle prices.
By \eqref{eq:onsetlimit}, $P=A$ eventually and $C\to c>b_*$.
For each $t$ compare with a regular slice $(t,r_0)$,
$0<r_0<L$, whose prices we denote by $(A,B_0,C_0)$.
Here $P_0=A$ follows from \eqref{eq:pricelower} and
$h(A+)\ge b_*$. The competing bidder can take only item 1,
precisely on $E_t$. Thus $B_0\le A$ by the price-cut argument
of Section~\ref{sec:purestrip}. The original menu also respects
$E_t$, since $r<m$ and a reverse first singleton with positive
utility can lose only to the bundle. Hence its revenue cannot
exceed that on the $r_0$ slice.

In the reverse direction, first raise $B_0,C_0$ equally by
$(B-B_0)_+$, at most $B-m=o(1)$. Next raise the resulting
bundle price to at least $t+r$, which costs another $o(1)$ change
because $\limsup(t+r)\le b_*$ and $C_0\ge b_*$.
These increases only remove items and preserve the discount for
all late terms, since $t+r<A+m$. The resulting menu is feasible
at $(t,r)$. Indeed any singleton buyer already obtained that item
in the original discounted menu, because its value exceeds the
respective original singleton price. Any new bundle purchase
requires $x+y>t+r$, excluding a reverse bundle. Item 1 is still
avoided on $E_t$ and item 2 is unavailable to the reverse bidder
as a singleton. Thus the two original revenues differ by $o(1)$.

Extract a convergent subsequence of comparison prices. Its limit must
equal $(A,m,c)$. Otherwise the persistent strict gain of
Proposition~\ref{prop:unique} at the two limiting triples applies
on the $r_0$ slices, where both original menus respect $E_t$.
This is a comparison of the two actual menus along the sequence,
requiring no convergence of the sets $E_t$. As in
Section~\ref{sec:transfer}, one takes regular slices for the
countable comparisons and uses Fubini for the changes between
$(t,r)$ and $(t,r_0)$. In particular the $r_0$ slices can be
chosen with all these properties at each term.

Now fix $e>0$ with $c>b_*+3e$. The last consequence of
Corollary~\ref{cor:noonset}, with the roles of the goods and bidders
interchanged, shows that on $E_t$ with $x+y>b_*+e$, necessarily
$y\ge m+d$ for some fixed $d>0$. Indeed $P_{-i}(x,y)<t\le A$
and the reverse bundle price is at least $x+y$.
For all late terms $B_0<m+d$ and $C_0>b_*+2e$.
Write $k_0=C_0-B_0$. On the $r_0$ slice either direction of a
sufficiently small common change of $B_0,C_0$ is feasible.
For a decrease, any new item 1 award must have $x>k_0$
and $x+y$ arbitrarily close to $C_0$ from below, hence $y<B_0$
and $(x,y)\notin E_t$. Item 2 is uncontested.
An increase only removes allocations. A common change preserves
the discount, including zero discount. The derivative at fixed
$k_0$ thus vanishes, giving $C_0=G(k_0)$.
The identity $G(k_0)-k_0=1/2+3(A-k_0)^2/4$ and $k_0\le A$
give $k_0\to\kappa$ and $c=G(\kappa)$.
As in \eqref{eq:safeplateau}, $k_0=K_i(t,C_0)\le t$ by dominance.
The strict lower bound on $\liminf t$ follows from the last
consequence of Corollary~\ref{cor:noonset} since $c>b_*$.
This proves case 1.

In case 2, by Section~\ref{sec:onset} we may assume $r<m$,
$P=t$, $C=t+B$ and $h(t)=t+m$. Fix the same $t$ with a regular
$r_0<L$. There, $C_0\ge t+m$, $P_0=t$, and only item 1 can
be contested, on $E_t$. Moreover $B_0\le A$, since cutting
a price above $A$ at strict discount improves revenue and only
shrinks item 1 demand. At zero discount change the second
separate price instead. By \eqref{eq:onsetstrict}, for all
sufficiently late terms every such strictly discounted menu has
$B_0>B$ off a null set.

If a strictly discounted menu occurs there, it can be used at
the original $(t,r)$ as well. All first-item purchases require
a point outside $E_t$. Any second singleton sale has $y>B_0>B$,
so in the old separate menu this bidder already received item 2.
Any new bundle sale requires $x+y>C_0\ge t+m>t+r$,
precluding the reverse bundle by dominance. A first singleton
sale requires $x>t$, which already received item 1 in the old
separate menu. Thus the transfers in both directions are feasible,
since the separate menu too respects $E_t$. Optimality forces
equal revenue. This is impossible by the mixed-plane variation of
Proposition~\ref{prop:unique} applied at $r_0$, with the separate
menu first. All comparisons hold for almost every $(t,r,r_0)$,
since a strict gain on a set of positive measure would allow fixing
one source coordinate by Fubini and making the change wherever
profitable, using rational price increments for the mixed menu.
Consequently the pure menus must be separate at almost every
$r_0<L$ for these $t$. Their second price must be $1/2$ by
the feasible separate price comparison. Hence $C_0=t+1/2$, while
$C_0\ge h(t)=t+m$ by \eqref{eq:commonfloor}. Thus $m\le1/2$, and
$m=1/2$ by Section~\ref{sec:onset}.
\end{proof}
\subsection{Audit of the structural results}\label{sec:phaseaudit}

\paragraph{What was decided before Section~\ref{sec:boundary}.}
For the uniform model let $V_D$ denote the best deterministic revenue.
Theorem~\ref{thm:detcomp} shows that this maximum exists and that
equality $V_D=\OPT$ would be realized by an everywhere deterministic
auction. If $V_D<\OPT$, every optimizer uses lotteries on a set
of positive measure. Even a sequence of randomized mechanisms whose
revenues converge to $\OPT$ cannot make that measure tend to zero,
since $\sum_{i,j}x_{ij}(1-x_{ij})\le1$ pointwise. None of these
arguments assumes that the norm selection in Corollary~\ref{cor:unique} is the only maximizer.
Section~\ref{sec:reciprocal} gives only necessary conditions on a
hypothetical deterministic optimum of the unrestricted problem, mostly
under an unproved bundle discount and price dominance. Its sharpest
result, Theorem~\ref{thm:triples}, leaves two explicit residual cases and
does not decide whether $V_D=\OPT$.

\paragraph{Independent checks and their limits.}
Independent AI-assisted readings worked on the deterministic graph proof,
the measure dual, the price tests and the counterexamples, and
independently written programs recomputed the integer checks. The checks below record what these readings and programs examined. These
are internal mathematical checks. They do not constitute an external
referee report or a proof checked by a theorem prover.
\begin{itemize}
\item A weak limit of indicator functions can have fractional values.
Theorem~\ref{thm:detcomp} instead takes compact sets of pairs consisting
of a rival report and a menu. The two independent reports range over
their full product. This is why a pair of selections made separately
from the two limiting graphs is compatible. The active-bundle argument
also deals with relative supporting planes on edges and vertices.
\item The price measures in Section~\ref{sec:measuredual} may see
sets ignored by the prior. The proof with continuous allocations
charges the least costly supporting slope, including at ties. The
version allowing singular marginals separately addresses completed
Lebesgue measurability. An equality test for any minimizing prices
does not give those prices explicitly.
\item The numerical exclusion proof keeps bidder 1's threshold
restriction on every row. A second program of the package,
\prog{code/phase/passive_independent.py}, computes the same sum in a
different way: it rebuilds the stream field and computes prefix and
suffix sums instead of updating a running threshold. The integer numerators agree. The proof for the
second item uses relabeling of the inequality, without requiring a
symmetric auction. The localized test allows overlap of the
two deletion sets. The programs compare with Section~\ref{sec:lower}
alone and never use a rounded estimate of the unknown optimum.
\item The exact discounted test was checked independently by expanding
the level integrals on both sides of the triangle cutoff. Two
derivations of the premium test agree. In the reciprocal price proof
a clipping error was caught at zero discount. With
$P=3/4$, $B=1$, $C=7/4$, varying $C$ alone gives left derivative
$-1/4$ and right derivative zero. The proof uses feasible
one-sided derivatives.
\item The cost of the two simultaneous price changes was checked
by integrating over the crossed price levels. Counting the entire
reverse interval once for each rival low value would overstate
the saving. The proof of Theorem~\ref{thm:globalstep} uses the
average of the width bounds. The smoothing argument was checked
separately, including the reflected density, the clamped coordinate
and the change to the planes meeting the exclusion polygon.
The comparison leading to Theorem~\ref{thm:triples} uses a slice
with $r_0<L$ before lowering both prices. On the original slice,
a newly admitted singleton could otherwise meet a reverse bundle.
\end{itemize}

\paragraph{Failed arguments and the remaining obstruction.}
The example in Section~\ref{sec:conditional} shows why an attempt
to replace a randomized best response by a deterministic one while
holding the other bidder fixed fails. Its revenues $1/4$ and $3/16$
are conditional on that particular opponent. The opponent is giving
goods away. The example says nothing about the sign of $\OPT-V_D$.
Similarly, the deterministic variation of Section~\ref{sec:detvariation}
excludes the proposed price schedule even within deterministic auctions,
and the lottery variation of Section~\ref{sec:lotgain} excludes it among
all auctions. Neither variation decides the sign of $\OPT-V_D$.

For a concrete failure of a proposed extension of the smoothing
argument, consider two conditional menus with the first singleton
priced at $A$, second prices $m<B$, bundle prices $c<C$, and
$c-m<C-B$. In their half mixture the plane pairing the first bundle
with the second empty option has slope $(1/2,1/2)$.
An attempted tilt of this plane by
$\delta(x+y-a)$ raises its first marginal to $1/2+\delta$.
At a crossing where the rival consumes the first good only at the
higher evaluation, its smoothed probability is
$(1-\epsilon)/2$. This leaves slack of just $\epsilon/2$ for the
tilt. For example, take $m=11/20$, $B=13/20$, $c=19/20$,
$C=23/20$, and $(x,y)=(1/2,11/20)$. The indicated pair is the
unique maximizer, remaining so for $a=21/20$. A rival taking the
good only at the higher evaluation is compatible with the original
pair of choices at this point, but every fixed $\delta>0$
violates capacity here for sufficiently small $\epsilon$.
This is a failure of a local feasibility inference, with no claim
that these two menus occur in an optimum.

Sections~\ref{sec:boundary} to~\ref{sec:third-audit} revisit the following limits of the earlier
argument. Theorem~\ref{thm:triples} by itself leaves a continuous approach to the minimum
price possible as $t+r$ decreases to $b_*$ or $r$ decreases to $L$.
The strict separation in Corollary~\ref{cor:noonset} depends on the
distance to these boundaries. It cannot be evaluated at distance zero.
A next test would be to control the cost of changing the two bidders'
prices simultaneously in a thin neighborhood of these boundaries,
including the lost revenue on the reverse menu. Even a contradiction
under discount and dominance would still require a proof excluding
premiums and asymmetric violations of dominance, or a separate
argument for those cases (Proposition~\ref{prop:premium-contact} now shows
that singleton dominance excludes premiums). Symmetric averaging does not preserve
determinism. For an explicit optimum, the conditional maximizations
and joint capacity equalities of Theorem~\ref{thm:measuredual}
remain to be solved by the same admissible pair of menus and prices.

\paragraph{Literature and reproducibility.}
Earlier work determines the optimal auction for shifted uniform values and
under compulsory sale (Okada and Mikami 2026), and for two-point values
(Liu, Liu and Wang 2026). It determines the Bayesian optimum and a strict gap
between Bayesian and dominant-strategy revenue (Yin 2026; Atashbar 2026a).
For a single buyer it establishes the existence of optimal deterministic
mechanisms (Hart and Nisan 2026) and strong duality with measures
(Daskalakis, Deckelbaum and Tzamos 2017; Kleiner and Manelli 2019). For
several bidders under Bayesian incentive compatibility it establishes strong
duality (Kolesnikov, Sandomirskiy, Tsyvinski and Zimin 2022). None of these
results decides the questions of Sections~\ref{sec:detproof} to~\ref{sec:reciprocal}
for the present model. We claim no priority for these partial results.
The new integer checks are run by \texttt{sh}~\prog{verify-structural.sh} inside \prog{code/}.
The original checks and qualifications concerning Lean are recorded in Annexes~\ref{sec:fang-independent} and~\ref{sec:audit} and in \prog{code/README.md}.
\clearpage
\section{The boundary cases and which price assumptions can be removed}\label{ann:boundary}
This annex is the text of version~1.2. Theorem~\ref{thm:gone29} (Annex~\ref{ann:step}) later shows that a
deterministic auction satisfying the price hypotheses of Theorem~\ref{thm:boundary} cannot attain the
optimum among all auctions, so the first of the ``two missing steps for randomization'' named in
Section~\ref{sec:third-audit}, with its remaining test, is settled; and by Theorem~\ref{thm:gap29} no
deterministic auction that treats the bidders symmetrically attains that optimum, so the second step
remains open only for asymmetric bidders. The annex is kept because the proofs of
Annexes~\ref{ann:joint} to~\ref{ann:research} use its statements.

\subsection{What remains of the two boundary cases}\label{sec:boundary}
All references to
$m$, the active set and the floors $h$ here use the definitions in
Section~\ref{sec:reciprocal}. In particular $L=(2-\sqrt 2)/3$
and $A=2/3$. The pure strip is $0<r<L$. A price triple in physical
order lists the price of $X$, the price of $Y$, and the price
of both goods. Except for Lemma~\ref{lem:wide} and the rectangular
result, every result of this section assumes that a deterministic
mechanism maximizes revenue among all mechanisms.

\begin{theorem}[The lowest price under price dominance]\label{thm:boundary}
Suppose a deterministic maximizer of unrestricted
revenue has canonical prices satisfying
\[
 P_i(t,r)\ge t,\qquad B_i(t,r)\ge r,\qquad C_i(t,r)\ge t+r
\]
almost everywhere for both bidders. Then its global essential
minimum singleton price is exactly $1/2$. The first alternative
of Theorem~\ref{thm:triples} is impossible in every orientation.
All four second prices on $t\le A$ satisfy $B_i\ge1/2+\eta$
almost everywhere for some common $\eta>0$.

For at least one bidder and choice of the first physical item
there exists a number $5/6<T<1$ with the following properties.
\begin{enumerate}
\item On $A<t<T$, $0<r<L$, the conditional menus have a
strict bundle discount. On $T<t<1$, $0<r<L$, the prices are
$(t,1/2,t+1/2)$. These statements hold almost everywhere.
\item Conditional revenue on the pure strip jumps strictly
downward at $T$. The other bidder's first singleton price has an
atom at $T$: it equals $T$ on a set of reports of positive area. On
$x>T$, $y<63/100$ it equals $x$ almost everywhere.
The untruncated reverse barrier $H_i(t)-t$ is below $3/5$
before the switch and at least $63/100$ after it, almost everywhere
on $(A,1)$.
\item In this orientation there exist active regular menus with
$B_i\to1/2$, $r\to L$ from above, and $\liminf t\ge T$.
\end{enumerate}
\end{theorem}

\begin{proof}
Proposition~\ref{prop:premium-contact} below implies the discount
hypothesis from singleton dominance. Thus Theorem~\ref{thm:triples}
applies. If its first alternative occurs, Proposition~\ref{prop:lowerjump}
forces $m=1/2$ and separate menus immediately above $A$.
Proposition~\ref{prop:separatetail} then forces these menus on the whole
pure strip above $A$, contradicting Proposition~\ref{prop:puretail}.

The required active sequence of Theorem~\ref{thm:triples} must
therefore be in its second alternative, giving $m=1/2$. For each
of its regular first coordinates the corresponding pure menu
is separate. We use the conull set of first coordinates from
Section~\ref{sec:separatetail}, which can be imposed when taking
the active sequence. Hence $T<1$ in that section, and
Proposition~\ref{prop:puretail} forces $T>5/6$. The same active
sequence proves item~3: its rival reports satisfy $r\to L$ from above
by case~2 of Theorem~\ref{thm:triples}, and since separate pure menus
occur almost everywhere only for $t\ge T$, its first coordinates
satisfy $\liminf t\ge T$ after discarding a null set. The jump and
atom follow from Proposition~\ref{prop:separatetail}, and the price
identity follows from Section~\ref{sec:wider} and dominance. The same section proves
the two barrier inequalities.
The uniform assertion follows by taking a sequence approaching
the essential minimum if it failed.
\end{proof}

On the pure strip the menus $(t,1/2,t+1/2)$ are those of separate
second-price auctions with reserve $1/2$, the benchmark $R^S$ of Yin
(2026, Section~2). By Theorem~2 of Yin (2026) that benchmark is not optimal
among dominant-strategy auctions. The theorem concerns only where such
menus must appear.

The proof separates two issues. The first is a change on a strip
of reports where a discontinuity could otherwise sustain the lowest
price. The second is an exact integral inequality for all allocations
obeying the implied restrictions if the separate menus start too
early. The latter is used only to exclude a specified pattern.
\subsubsection{The lower-coordinate boundary forces separate pricing above the singleton reserve}
\label{sec:pressurejump}
Throughout this subsection assume the hypotheses of
Theorem~\ref{thm:triples}. We prove the following implication.
\begin{proposition}[Separate prices above the reserve in the first case]\label{prop:lowerjump}
If the first alternative of Theorem~\ref{thm:triples} occurs, then
$m=1/2$. In its orientation, almost every pure menu against
$(t,r)$ with $A<t<A+\eta$ and $0<r<L$ is separate at prices
$t,1/2$, for some $\eta>0$. In particular a sequence in the
second alternative exists, without requiring that sequence to be
active.
\end{proposition}

\paragraph{Pure prices and one-sided limits.}
Write $P'(x,y)$ for the reverse first price and
$E_t=\{P'<t\}$. By the global upgrade bound, for $0<r<L$ only
item 1 can be contested, precisely on $E_t$. By
Section~\ref{sec:purestrip} and dominance, $P=\max(A,t)$,
$B\le A$ there. Indeed for $t>A$ one has
$\operatorname{ess\,sup}_{E_t}x=t$ by the price bound
$P'(x,y)\le\max(A,x+y)$, and for $t\le A$ the supremum is at most
$t$. The conditional comparisons of Proposition~\ref{prop:unique}
give a common triple $p(t)$ for almost every $r$ at each regular
$t$. Write $V(t)$ for its revenue.

We detail how the one-sided limits used below may be taken.
For almost every $s<t$, both pure menus are feasible for $E_s$,
so $V(s)\ge V(t)$. At the earlier argument we may also test the
half mixture with a rational price increase of the plane pairing
one second singleton and the other bundle. This change is feasible
because neither component buys item 1 on $E_s$. We may lower the
larger bundle price at fixed upgrade $k=C-B$ when its upgrade
is also the larger one, stopping before the other bundle price.
Indeed a new item 1 sale requiring $x>k$ and $x+y>C_{\rm new}$
would already receive item 1 in the comparison menu. Finally we may
interpolate the two bundle prices at their larger upgrade and
larger first price, whenever the resulting menu is discounted and
has legal prices. Its item 1 sales are contained in those of the
lower bundle-price menu. These tests hold on a common conull set
of ordered pairs by Fubini and rational increments or rational
interpolation weights. A failure on positive measure allows fixing
a source menu and changing a positive measure of target menus.
The same arguments at common $t$ using two $r$ coordinates give
the asserted independence of $r$.

Choose the regular $t$ to be Lebesgue points of the price triple,
also satisfying the individual almost-everywhere conclusions.
The revenue ordering extends to every ordered pair of such points
by approximation from positive-measure neighborhoods.
At any $T\in(0,A]$ the triples have unique one-sided limits along
regular points. Indeed, revenues have such limits by monotonicity.
If two distinct limiting triples occurred on one side they would
have equal revenue and common first price $A$. Approximate them by
ordered pairs satisfying the preceding comparisons, using the
Lebesgue point property. The persistent strict improvements of
Proposition~\ref{prop:unique} give a contradiction. This argument
also works for $T=A$ approached from above. The actual first prices
need not be equal, since the feasibility checks just given apply
before taking limits, and the strict gains hold at common limiting
first price $A$. Only limits near $A$ from above are needed here.

\paragraph{The last occurrence of the low price.}
Write $c_*=G(\kappa)=m+\kappa$, $f=(A,m,c_*)$ and
$V_*=F(f)$, where $F$ is deterministic conditional revenue.
Theorem~\ref{thm:triples} and its pure-strip comparison give
regular $t\le A$ with pure prices arbitrarily close to $f$.
Here $c_*>b_*$ and $\kappa>L$, both because $m<A$. Shrink to a fixed neighborhood
of $f$. Within this neighborhood, for $t\le A$ one has
\[
 C=G(k),\qquad
 k=Q(t):=\operatorname{ess\,sup}_{E_t} x,\qquad
 k\le\kappa,\qquad V(t)\ge V_* .
\]
To see this, on $E_t$ one has $y\ge m$ by
\eqref{eq:pressuresource}, and on $E_t$ with $x+y>b_*+e$ one
has $y\ge m+d$ by Corollary~\ref{cor:noonset} and its last
consequence, for fixed small $e,d>0$. For $x>k$ the first bound
implies $x+y>b_*+e$ near $f$. The second then gives
$x+y>C$, impossible on $E_t$. Thus $Q(t)\le k$, with equality
by \eqref{eq:safeplateau}, whose proof also applies below $A$.
Both small common changes of $B,C$ are now feasible, so $C=G(k)$.
The minimum price gives $G(k)-k\ge m$, hence $k\le\kappa$.
Along this family the revenue derivative is
$-k(2-3(G(k)-k))<0$ for $L<k\le A$, proving the claim.

Let $T$ be the supremum of regular $t<A$ with $V(t)\ge V_*$.
The preceding approximation gives $T>m$, $T\ge\kappa$, and
$V(T-)=V_*$. Indeed the approaching regular points can be taken
strictly below $A$ and have revenues at least $V_*$ tending to
$V_*$. If an approximating point equals $T$ repeatedly, the
Lebesgue point property supplies the same approximation from below.
Their triples and those approaching $T$ from the left
must have the same limit $f$ by the ordered-pair comparisons above.
If the approximating points converge to a point below $T$, then $V$ is
constant on an interval, and Proposition~\ref{prop:unique} makes the triples
constant there and equal to $f$. In particular
\begin{equation}\label{eq:pressurepre}
  P'(x,y)\ge T\quad\text{for almost every }x>\kappa
\end{equation}
by $Q(t)\le\kappa$ along a fixed sequence increasing to $T$.

Let $g=(A,B,C)$ be the pure right limit at $T$, and $k=C-B$.
If $g=f$ and $T<A$, the neighborhood property contradicts
the definition of $T$. If $g=f$ and $T=A$, the strict-discount
separation \eqref{eq:onsetstrict} forces separate menus almost
everywhere on a right neighborhood, whence $B=m=1/2$ by optimal
separate pricing of the uncontested good. This is the conclusion
of the proposition. It remains to exclude $g\ne f$.

\paragraph{A decrease of the upgrade at the jump.}
Suppose $k<\kappa$. Apply the two-coordinate menu smoothing
of Proposition~\ref{prop:mixjump} in the first rival coordinate
with parameter $\epsilon$. On the crossing strip
$T_-<T<T_+$, $0<r<L$, raise the price of just the mixed option
pairing the pre-jump second singleton and the post-jump bundle.
Where this plane strictly won, the reverse bidder did not get
item 1 at $T_+$, hence did not get it at $T_-$ either. It gets
no item 2 on this strip. Where the plane did not win, no change
is necessary. This checks capacity apart from ties, which are
null since the plane with the two purchases interchanged has
strictly higher price for small $\epsilon$. At the limiting pair
the mixed-plane derivative of Proposition~\ref{prop:unique} is
strictly positive since $m<A$. One fixed small price increase
therefore gives a uniform positive conditional gain by continuity.
The strip has area of order $\epsilon$, contradicting the
$O(\epsilon^2)$ smoothing cost.

\paragraph{A uniform cost of suppressing the reverse singleton.}
We now have $k\ge\kappa$ and $B=m+b$ for some $b>0$.
In fact $B=m$ would force $g=f$ by Theorem~\ref{thm:triples}
if $T<A$, and by separate pricing and
\eqref{eq:onsetstrict} if $T=A$.
In particular $C\ge c_*+b>b_*$.
The following estimate handles even atoms of $P'$ at $T$.
For small $h>0$ consider reverse menus against $(x,y)$ with
\[
 T\le a:=P'(x,y)<T+h,\qquad y\le A,\qquad x+y>b_*+e,
\]
where $0<e<C-b_*$ is fixed. Write $a,D,S$ for the two
singleton prices and the bundle price, $u=S-a$, $j=S-D$,
$\Delta=a+D-S$. We can prevent any reverse award against
$t\in(T,T+h)$, $r<L$, at an integrated cost described below.
Indeed $u\ge x+y-a>L+e-h$ by dominance.
\begin{enumerate}
\item If $y<m$ or $u>A+h$, raise $a$ alone by $h$.
An upgrade from item 1 alone to the bundle can only occur at
$r>u-h$. In the second case $r>y$, and in the first $y<m$.
Either precludes a reverse conflict with an item 2 singleton.
A competing bundle was already impossible against an item 1
sale. On the target strip $r<L$ the bundle itself has negative
utility. The loss divided by $h$ in the limit on $a=T$ is $-u(2-3T)$, which is
nonpositive since $T\le A$; the change is a gain.
\item Otherwise raise $a,S$ together by $h$. When
$W=\min\{(D-A)_+,\Delta\}>h$, also offer the two rows
\[
 (1-h/W,0)\text{ at }a-hj/W,\qquad
 (1-h/W,1)\text{ at }S-hj/W .
\]
As in Section~\ref{sec:class} these changes only remove allocations.
In particular at $t\ge a$ the lottery surcharge over the old
utility comparison is $h(t-j)/W\ge h$ because $a-j=\Delta$.
At $t<a$ there was no old positive purchase for $r<L$.
Thus the required suppression holds in either case.
\end{enumerate}

All utility changes are uniformly $O(h)$, including for small $W$,
since the changed utility stays between the original and its
positive part after a common $h$ deduction. At a fixed reverse
menu with $a=T$, $y\ge m$ and $u\le A$, the limiting loss divided
by $h$ without the two extra rows is
\[
 2T-1+\tfrac32\big[(D-A)^2-(u-A)^2\big].
\]
This follows by differentiating the joint increase. If $D\le A$,
then $u\le D$ bounds it above by $2T-1$. If $D>A$, then
$W=D-A$ since $u\le A$. The level integration in
Section~\ref{sec:class} replaces $(D-A)^2$ in this expression
by $\int_0^1(D-A-Ws)^2\,ds=(D-A)^2/3$.
For clarity, the deficit on the item 1 region divided by $h$
tends to $\min(1,(t-j)/W)$, zero elsewhere. Each level $s$
therefore removes a strip of width $Ws$ from the left of the
bundle region, with no effect on the item 1 singleton region.
The strip has area $Ws(1-D)+(Ws)^2/2$ and upper edge length
$Ws$, yielding the stated correction. Thus in all cases the
limiting loss rate is bounded above by
\[
 D_*:=\tfrac13+\tfrac1{18}=\tfrac7{18}<2L .
\]
A fixed point with $u>A$ eventually uses the first change.
For $y<m$ the upper bound is zero. These pointwise upper bounds
suffice by bounded convergence, or the upper Fatou inequality
for uniformly bounded losses.

\paragraph{The simultaneous variation.}
Fix small $\delta>0$ with $C-2\delta>b_*+e$.
On the forward strip $T<t<T+h$, $0<r<L$, use the actual pure
prices $P_t,B_t,C_t$, replacing the upgrade $k_t$ by
$\widehat k_t=\max(k_t,\kappa)$ and the bundle price by
$C_t-\delta$. The second price is $C_t-\delta-\widehat k_t$.
These are valid discounted menus for small $h,\delta$ since
$\widehat k_t\le P_t$ and $C>A$. Only item 1 can be contested.
Every new item 1 award requires
\[
 x>\widehat k_t,\qquad C_t-\delta<x+y\le C_t,
 \qquad y\le B_t\le A.
\]
By \eqref{eq:pressurepre}, a conflict additionally requires
$T\le P'(x,y)<T+h$. Apply the preceding reverse changes on
this price interval with $x>\kappa$, $y\le\min(A,B+\rho_h)$ and
\[
 C-\delta-\rho_h<x+y<C+\rho_h ,
\]
where $\rho_h\downarrow0$ strictly exceeds the essential deviations
of $B_t,C_t$ from $B,C$ on the strip. This covers all possible
new conflicts. Off the forward strip the earlier capacity checks
for the reverse changes apply without modification.

Divide the total gain by $h$ and let $h\downarrow0$ with
$\delta$ fixed. The reverse loss has upper limit at most
$D_* b\delta$. Indeed only the atom $P'=T$ remains, and the
part with $m\le y\le B$ in a strip of sums of width $\delta$
has area at most $b\delta$. The forward gain tends to
\[
 L\,[F(A,B-\delta,C-\delta)-F(A,B,C)]
 =L\,[2(C-G(k))\delta-\delta^2].
\]
Since $\kappa\le k\le A$, one has $G(k)-k\le m$,
and $C-G(k)\ge b$. The net gain is strictly positive for small
fixed $\delta$, by $2L>D_*$. Every variation is measurable and
the simultaneous repair of Section~\ref{sec:rule} handles the
null sets. This contradiction proves Proposition~\ref{prop:lowerjump}.
\subsubsection{Separate pure menus must fill a terminal interval}
\label{sec:separatetail}
\begin{proposition}[A terminal interval of separate menus]\label{prop:separatetail}
Assume the hypotheses of Theorem~\ref{thm:triples}, with $m=1/2$.
Fix a bidder and physical item order. On the pure strip
$A<t<1$, $0<r<L$, a.e. menu has first price $t$, second
price $B\le A$, and bundle price $C\le t+B$.
Write $V(t)$ for the common conditional revenue on that strip,
and $S(t)=t(1-t)+1/4$.
Then for some $T\in[A,1]$ the menus are strictly discounted
a.e. for $t<T$ and separate at $t,1/2$ a.e. for $t>T$.
If $A<T<1$, then $V(T-)>V(T+)=S(T)$, and the reverse singleton price has an atom at $T$: it equals $T$ on a
set of reports of positive area. More precisely, with $\lambda$ the area
measure and $P'$ the first reverse price,
\[
  L[V(T-)-S(T)]\le (2T-5/6)\lambda\{(x,y):P'(x,y)=T\}.
\]

\end{proposition}
\begin{proof}
The only competition on the pure strip is for item 1
on $E_t=\{P'<t\}$. The canonical price conclusions and
Proposition~\ref{prop:unique} give the common menu for a.e. $t$.
The nesting of $E_t$ gives a nonincreasing version of $V$.
These statements follow by the ordered-pair comparisons and
Lebesgue point argument of Section~\ref{sec:pressurejump}.
Separate prices $t,1/2$ are always feasible by dominance,
so $V(t)\ge S(t)$, and every pure separate menu has those
prices by quadratic maximization.

On each compact interval $J\subset(A,1)$, every regular
strictly discounted pure menu satisfies
$V(t)\ge S(t)+\gamma_J$ for some common $\gamma_J>0$.
Otherwise take a sequence with revenue difference tending to zero
and pass to limiting prices $P=t_0\in J$, $B$, $C$.
By \eqref{eq:onsetstrict}, $B\ge1/2+d'$.
If $C=t_0+B$ the limiting revenue is strictly below $S(t_0)$.
If $k=C-B<t_0$, mix with separate prices $t,1/2$ at each
actual slice. Both menus avoid item 1 on $E_t$.
Raise the price of the plane pairing the separate second singleton
and the discounted bundle. By Proposition~\ref{prop:unique},
a fixed small rational price increase gives a strict revenue gain
over the mixture at the limit and hence a gain bounded away from zero
along the sequence. The mixture's revenue differs from $V(t)$
by a quantity tending to zero, a contradiction. These countably
many comparisons can be imposed simultaneously on regular slices.
Thus a separate menu at a regular point $t$ forces all regular
points sufficiently close to its right to be separate. In fact
$S$ is $1$-Lipschitz and $V$ is nonincreasing, so any regular
$t'>t$ in the same $J$ with $t'-t<\gamma_J$ works.
Using finitely many regular intermediate points in $J$ proves
the terminal interval assertion. The same gap estimate gives the
strict jump if $T$ is interior.

For the atom bound, choose regular $s<T$ approaching $T$, and
on $T<t<T+h$, $0<r<L$, replace the offered menu by the pure
one at $s$. Simultaneously for $s\le P'<T+h$ raise the reverse
first price and bundle price by the same amount $T+h-P'$.
This latter change merely removes allocations, and precludes
reverse item 1 purchases on the target strip. Indeed the bundle's
upgrade over item 1 still costs at least $L$. The new forward
menu avoids item 1 on $E_s$ and the reverse bidder never gets item 2
on the strip. All checks hold a.e., followed by simultaneous repair.
The reverse utility drops pointwise by at most $T+h-s$,
so the loss per changed slice is at most $2(T+h-s)$
by the edge formula. For a sharper bound, along the
price change let $a$ be the first price, $D$ the fixed second price,
and $b$ the fixed bundle upgrade over the first price. Discount
and canonical bounds hold throughout, and the loss rate is
\[
 2a-1+\tfrac32[(D-A)^2-(b-A)^2].
\]
It is bounded above by $2(T+h)-5/6$, since $b\le D\le1$.
Thus optimality gives
\[
 L\int_T^{T+h}[V(s)-S(t)]\,dt
 \le (2(T+h)-5/6)(T+h-s)\lambda\{s\le P'<T+h\}.
\]
First send $s\uparrow T$, then divide by $h$ and send $h\downarrow0$.
Continuity from above of the finite area measure proves the claim.
\end{proof}
\subsubsection{An exclusion for a terminal interval of separate menus}
\label{sec:puretail}
\begin{proposition}[No early switch to separate menus]\label{prop:puretail}
Under the hypotheses of Theorem~\ref{thm:triples}, neither bidder,
for either choice of the first physical good, can have prices
$(t,1/2,t+1/2)$ almost everywhere on $5/6<t<1$, $0<r<L$.
\end{proposition}
\begin{proof}
By the symmetry of the model under exchanging the bidders or the
goods, suppose the indicated menus occur for bidder~1 with $X$ first. Necessarily $m=1/2$.
Use $p=m$. We have $h(t)=t+1/2$ almost everywhere on $(5/6,1)$.
In fact, if $h(t)<t+1/2$, equation~\eqref{eq:bundlefloor} forces
$C=\max(t+r,h(t))<t+1/2$ on the indicated strip.

Write $(x,y)$ for a bidder's values and $(t,r)$ for the rival's,
in physical order $X,Y$. Two implications hold almost everywhere
for \emph{both} bidders:
\begin{align*}
 x>5/6,\quad x>t,\quad x+1/2>t+r
    &\implies \text{this bidder receives } X,\\
 t>5/6,\quad y<1/2,\quad x+y<t+1/2
    &\implies \text{this bidder cannot receive } Y .
\end{align*}
In the first case choose $a<x$ close enough to $x$ that
$a>\max(t,5/6)$ and $h(a)=a+1/2>t+r$.
Equation~\eqref{eq:priceupper} gives $P\le a<x$, so the discount
implies the award. In the second case the common floor precludes a
bundle and the singleton costs at least $1/2$. Additionally, for
bidder 1 alone, if $t>5/6$ and $r<7/36<L$, then this bidder
receives exactly the goods whose own values exceed $t$ and $1/2$,
respectively, away from ties.

We now show that every DSIC, individually rational mechanism,
randomized or not, whose allocations satisfy the restrictions below
almost everywhere earns revenue $R$ below the revenue of a feasible
auction. Use Section~\ref{sec:field} with $N=36$ and $D_0=10^6$ (here
$D_0=10^6$, not $10^8$ as for \prog{code/upper/stream.z}); each cell
value is rounded up to a multiple of $10^{-10}$ in endpoint units.
Allow a separate arbitrary integer stream $H$ for each bidder
with the same zero boundary. For $Y$ swap the two pairs of item
indices and use $\widetilde H_{i,j;k,l}=-H_{j,i;l,k}$ in that order.
The two stream contributions to divergence still cancel by commutation
of finite differences. The file \prog{code/boundary/pure.z} contains the interior
entries $H_{i,j;k,l}$, $1\le i,j<N$, $0\le k,l<N$, for bidder 1
followed by bidder 2, each in lexicographic order as zlib-compressed
signed little-endian 32-bit integers.

For $X$ use own cell indices $i,j$ and rival indices $k,l$ in order
$X,Y$ for each bidder. For $Y$ use indices in order $Y,X$. Impose
the following whole-cell restrictions.
\begin{itemize}
\item For $X$ require the award if $i\ge30$, $i>k$,
$k+l+2\le i+18$. Forbid it if $k\ge30$, $i<k$,
$i+j+2\le k+18$. Also forbid it for bidder 1 if $k\ge30$, $l<7$,
$i<k$.
\item For $Y$ forbid the award if $l\ge30$, $i<18$,
$i+j+2\le l+18$. For bidder 1 if $l\ge30$ and $k<7$, require the
award for $i\ge18$ and forbid it for $i<18$.
\end{itemize}
Each follows on open cells from the preceding implications. The
scores may first be rounded up and any decreasing segments flattened
as in Section~\ref{sec:field}. This increases the integral against
the actual allocations before the restrictions are used. Take the
required recipient's mean score alone if there is one, even when
negative, and otherwise maximize pointwise over zero and the allowed
recipients' scores. Exact summation by \prog{code/boundary/pure.py}, adding the bounds
for $X$ and $Y$, gives
\[
 R\le
 \frac{29456862890836513816621}{33592320000000000000000}
 < 0.87689278057713 < 0.87697648305164 .
\]
This is below the revenue $0.87697648305164\ldots$ of the deterministic
menu of Section~\ref{sec:profile}, a feasible auction.
\end{proof}
\subsubsection{A lottery forcing a wider interval of reverse prices}
\label{sec:cliff}
On a rival slice suppose item 2 is uncontested and item 1 is forbidden
on a measurable set $E$, up to area zero, with no other constraints.
\begin{lemma}[A wider interval of reverse prices]\label{lem:wide}
If separate prices $p,1/2$, $A<p\le1$, maximize revenue against
all truthful randomized menus under this constraint, then
\[
 \lim_{n\to\infty}
 \operatorname*{ess\,sup}_{(x,y)\in E,\ p-1/n<x<p}y
 \ge g(p):=\frac12+\frac1{6+6\sqrt{2/(3p)}} .
\]
Use zero for a null section.
\end{lemma}
\begin{proof}
Otherwise choose $0<a<g(p)-1/2$ such that $a+1/2$ exceeds the
limit. Put $d=1/6-a>0$. Keep both singletons
and the empty row, change the bundle price to $p+1/2-\epsilon d$,
and add
\[
 (0,1-\epsilon)\qquad\text{at price}\qquad 1/2-\epsilon A ,
 \qquad (1,1-\epsilon)\qquad\text{at price}\qquad p+1/2-\epsilon A .
\]
For small $\epsilon>0$ both payments are positive.
A new first-item award to $x<p$ must be a bundle since the second new row loses to the first.
It must beat the first new row,
so $x>p+\epsilon(A-d-y)$. In particular $y>A-d$ and $x$ is
within $O(\epsilon)$ of $p$. This cannot happen on $E$ up to null
sets by the choice of $d$. The old sale at $x>p$ already satisfied
the constraint.

For $p<1$, divide the utility increment by $\epsilon$. It is bounded
and tends almost everywhere in the square and along its upper edges to
$\max(d,A-y)$ on $x>p,y>1/2$, to $(A-y)_+$ on $x<p,y>1/2$, and to zero
elsewhere. Integration by parts gives the revenue derivative
\[
 \frac{pd}{2}-3p\int_{1/2}^{A}(A-y)\,dy
   +(3p-2)\int_{1/2}^{A-d}(A-d-y)\,dy
 =\frac{3p}{2}(1/6-a)^2-a^2>0 .
\]
For $p=1$ the same expression is a lower bound. On the right
edge above $1/2$ the limiting increment is at least $\max(d,A-y)$ because
of the bundle and the second new row, and all other terms still hold.
In applications on almost every rival slice the parameters can be
taken rational and feasibility checked by integrating the indicator of
conflict, so the comparisons hold simultaneously off one null set.
\end{proof}

\begin{proposition}[Reverse prices after the switch]\label{prop:cliff}
Under the hypotheses of Theorem~\ref{thm:triples}, suppose bidder $i$
has a terminal interval $(T,1)$ of positive length as in Proposition~\ref{prop:separatetail} (so $m=1/2$).
Write $P'$ for the reverse first price.
For almost every $(x,y)$,
\[
 y<g(\max(x,T))\quad\Longrightarrow\quad P'(x,y)\le\max(x,T).
\]
For almost every $(t,r)$ with $t>T$, the forward menu satisfies
\[
 k_i(t,r)\ge t \quad\text{or}\quad C_i(t,r)\ge t+g(t).
\]
When $T>A$, let the limiting pre-switch triple on the pure strip be
$(T,b,T+l)$ with upgrade $k_-=T+l-b$. Then
\[
 P'(x,y)=T\quad\text{a.e. on}\quad
 k_-<x<T,\quad T+l-x<y<g(T) .
\]
In particular if $l<g(T)$ the atom contains a prescribed region
of area $\int_l^{g(T)}\min\{T-k_-,y-l\}\,dy$.
\end{proposition}
\begin{proof}
For regular $t>T$ use Lemma~\ref{lem:wide} with $p=t$ and
$E=E_t$ from the pure strip. This gives $H_i(t)\ge t+g(t)\ge t+g(T)$.
If $k_i(t,r)<t$, the definition of $H_i(t)$ gives
$C_i(t,r)\ge H_i(t)$, since otherwise the forward menu would
award both goods at positive reverse utility. This proves the
dichotomy on all regular slices, including $r\ge m$.

Cut the reverse first price toward $\max(x,T)$ wherever it is
higher and $y<g(\max(x,T))$. A new first-item winner $(t,r)$ requires
$t>\max(x,T)$. By the dichotomy and monotonicity of $g$, $(x,y)$ cannot buy the forward
bundle, and it cannot buy the first singleton because $x<t$.
Only new first singleton awards need checking. The cut is strictly
profitable by the singleton derivative above $A$, including the
one-sided formula if a premium is introduced, since the initial
upgrade is at least $L$. Optimality proves the bound.

The left limit exists by the argument of
Section~\ref{sec:pressurejump}, which works also at $A<T<1$
with common limiting first price $T$ in
Proposition~\ref{prop:unique}. Its first upgrade $k_-$ is strictly
less than $T$, since the limiting revenue exceeds the best separate
revenue at first price $T$. At a strict point of the indicated
region the limiting earlier menu sells both items. Along a fixed
regular sequence increasing to $T$ this remains true for all
sufficiently late terms. Compatibility with those countably many
slices gives $P'\ge T$ almost everywhere there. The cap gives
equality. Integrating in $y$ gives the stated area.
\end{proof}
\paragraph{Sharpness for a rectangle.}
In fact, when $E=\{x<p,\ y<h\}$ with $0<h\le1$ and $A<p\le1$,
separate pricing at $p,1/2$ is optimal under the stated restrictions
if and only if $h\ge g(p)$. Necessity is Lemma~\ref{lem:wide}.
For sufficiency put
\[
 D(x,y)=u(x,y)-(x-p)_+-(y-1/2)_+,
 \qquad H=g(p)-1/2,\qquad \alpha=\frac{3p-2}{3p},
\]
where $u$ is any competing utility. On $x\ge p$, $D$ is
nonincreasing in $x$. On $0\le x\le p$, $y\le h$, it is constant
in $x$ by absolute continuity on almost every horizontal segment
and continuity on the closed rectangle. Consequently for $y<1/2$
\[
 D(1,y)-3\int_0^1D(x,y)\,dx
 \le(3p-2)D(1,y)-3pD(0,y)
 \le-2D(0,y)\le0 .
\]
For $0\le s\le 1/2$ put $F_x(s)=D(x,1/2+s)$ and $d(s)=F_1(s)$.
Each $F_x$ is convex and nonincreasing, so
\[
 J_x=3\int_0^{1/2}F_x(s)\,ds-F_x(1/2)
 \ge3\int_0^{1/6}F_x(s)\,ds .
\]
If $x\ge p$, this is at least $3\int_0^{1/6}d(s)\,ds$.
If $x<p$, $F_x\ge d$ on $[0,H]$. The measure with density
$3\mathbf 1_{[0,1/6]}-3\alpha\mathbf 1_{[0,H]}$ has barycenter
$H$, since $H-3\alpha H^2=1/12$. Jensen's inequality therefore gives
\[
 J_x\ge 3\alpha\int_0^H d(s)\,ds+(1/2-3\alpha H)d(H).
\]
Summing over $x$ yields
\[
 \int_0^1 J_x\,dx
 \ge \int_0^H d(s)\,ds
 +3(1-p)\int_H^{1/6}d(s)\,ds
 +p(1/2-3\alpha H)d(H)
 \ge \int_0^{1/2}d(s)\,ds .
\]
For the last inequality the coefficient of $d(H)$ equals
$\int_H^{1/2}(1-3(1-p)\mathbf 1_{[H,1/6]}(s))\,ds$,
with nonnegative integrand. Together the two half-square estimates
give nonpositive revenue change by integration by parts. This proves
sharpness against all truthful lotteries under the rectangular
restriction. It does not assume that the endogenous set $E_t$ has
that shape.

Moreover, the maximizing utility is unique. Equality in the lower half
forces $D(0,y)=0$ there and then $D(1,y)=0$ since $3p-2>0$.
Monotonicity and continuity give $D=0$ throughout that half.
In the upper half, equality forces $F_x$ constant on $[1/6,1/2]$
for almost every $x$ by the first bound on $J_x$. Equality in
Jensen's inequality makes $F_x$ affine on $[0,1/6]$ for almost
every $x<p$, since the density is strictly positive throughout
that interval. For these $x$ we also have $F_x=d$ on $[0,H]$
since $\alpha>0$. For almost every $x>p$, equality gives $F_x=d$
on $[0,1/6]$. Continuity across $p$ shows that $d$ too is affine
on $[0,1/6]$, including when $p=1$. But the last inequality in
the proof forces $d$ constant on $[H,1/2]$. As $0<H<1/6$ and
$d(0)=0$, all the functions vanish. This proves uniqueness.

The same sufficiency and uniqueness apply whenever separate pricing
is feasible and, for almost
every $y<g(p)$, $E$ contains up to null sets an interval immediately
left of $p$ in that horizontal section. A convex nondecreasing
function of $x$ with zero derivative almost everywhere on such
an interval is constant on $[0,p]$. In particular this applies on
the terminal pure strip once the reverse price identity
$P'(x,y)=x$ on $x>T$, $y<g(x)$ has been proved. In this case
$p=t>T$ and the interval follows by continuity of $g$.
Consequently any strict improvement there would need to change
the opposing allocations as well.
\subsubsection{A jump across a fixed interval of values}
\label{sec:wider}
The sharp rectangular result is useful on both sides of the switch.
Assume the hypotheses of Theorem~\ref{thm:triples} with $m=1/2$,
and take an orientation with a nonempty terminal interval $(T,1)$
as in Proposition~\ref{prop:separatetail}, $5/6<T<1$. Let $H_i$ be
the barrier before truncation as in Section~\ref{sec:lotterytest}.
Then for almost every $t$,
\begin{equation}\label{eq:missingrange}
\begin{array}{ll}
 H_i(t)-t<g(t)<3/5, & A<t<T,\\
 H_i(t)-t\ge 63/100, & T<t<1 .
\end{array}
\end{equation}
In particular the region of the atom in
Proposition~\ref{prop:cliff} has strictly positive area, and the
upper endpoint $g(T)$ in that region may be replaced by $63/100$.
The same replacement works for the reverse price bound there.

\begin{proof}
At a strictly discounted pure menu the barrier is $C=t+l$.
The menu respects the hypothetical prohibition of
item 1 at all $x<t,y<l$, since $x+y<t+l$ there. If $l\ge g(t)$,
the rectangular result would bound the revenue by $S(t)$, contrary to
the strict comparison in Section~\ref{sec:separatetail}.
The same proof gives $l<g(T)$ for the limiting menu from the left,
using $V(T-)>S(T)$. The bound $g(t)<3/5$ follows by substitution.

For the other direction we change both menus simultaneously.
Fix an interval $I$ compactly contained in $(T,1)$.
Use the two extra options and the bundle cut from
Lemma~\ref{lem:wide} on $t\in I$, $0<r<L$, with
\[
 a=1/20,\qquad d=1/6-a,\qquad
 f(y)=\min\{d,(y-1/2-a)_+\}.
\]
We allow this variation even where the reverse price would block
the change. Its gain divided by $\epsilon$ tends to
$L\int_I [(3t/2)d^2-a^2]dt$ by bounded convergence.
Every new first-item sale at $x<t$ requires $x>t-\epsilon f(y)$,
by comparison with both the second singleton and the new fractional
second option. The reverse bidder cannot buy the second good on
the pure strip.

For $x\in I+[-\epsilon d,0]$ and reverse first price
$p=P'(x,y)<x+\epsilon f(y)$, put $h=x+\epsilon f(y)-p$.
By dominance $0<h\le\epsilon d$. Write $D,S$ for the other
singleton and the bundle price, $u=S-p$, $j=S-D$,
$\Delta=p+D-S$. Raise $p,S$ jointly by $h$. Include the two
companion lottery rows of Section~\ref{sec:pressurejump} with
$W=\min((D-A)_+,\Delta)$ whenever $W>h$, now with $p$ as the
initial first price. These changes only remove allocations. For
$r<L$ and $t<p+h$, no purchase is possible, since $u\ge L$ and
the new lottery surcharge at $t\ge p$ is at least $h$.
Thus all conflicts are removed. Outside the changed forward set
we have only removed allocations. The simultaneous repair restores
all boundary comparisons.

The normalized reverse losses are uniformly bounded since the
utility deficit lies between zero and $h$. The only limiting
contributions come from $x\in I$, $f(y)>0$ and $p=x$. The limiting
loss per unit $h$ there equals
\[
 2x-1+\tfrac32\left[\int_0^1(D-A-Ws)^2\,ds-(u-A)^2\right],
\]
by the strip calculation in Section~\ref{sec:pressurejump}, including
$W=0$ by the plain joint increase. The bracket is at most $1/24$.
Indeed it is nonpositive when $D\le A$, and at most $1/27$ when
$D>A\ge u$. If $u>A$, set $q=u-A$.
Here $W=D-u\le1/3-q$, so the bracket is
\[
 qW+W^2/3\le 1/27+q/9-2q^2/3\le 1/24 .
\]
Optimality and differentiation of interval integrals now give,
for almost every $t\in(T,1)$,
\[
 L[(3t/2)d^2-a^2]\le
 (2t-15/16)\int_{\{y:P'(t,y)=t\}} f(y)\,dy .
\]
By the density argument in Section~\ref{sec:barrier}, the equality
set lies below $H_i(t)-t$ up to null sets. Thus the integral is at
most $(H_i(t)-t-1/2-a)_+^2/2$. Finally
\[
 2L[(3t/2)d^2-a^2]>(2t-15/16)(2/25)^2
 \qquad(5/6\le t\le1).
\]
Both sides are affine in $t$ and the two endpoint inequalities
hold even with $L$ replaced by $39/200$. This proves the lower
bound since $1/2+a+2/25=63/100$. Repeat the price cut argument
of Proposition~\ref{prop:cliff} with this bound to get the enlarged
atom and cap.
\end{proof}
\subsubsection{The upgrade identity with both goods contested}
\label{sec:allplateau}
The restriction $r<m$ in \eqref{eq:safeplateau} can be removed.
Under the hypotheses of Theorem~\ref{thm:barrier}, for almost every $(t,r)$
in the whole square, with $k=C-B$, one has
\[
 k\ge K_i(t,C),\qquad \min(B,A)=\min(A,C-K_i(t,C)).
\]
Indeed if a reverse report has $P_{-i}(x,y)<t$, then $x<t\le P$.
For $x>k$ and $x+y>C$ it buys the bundle, excluding the reverse
positive purchase. This proves the first assertion. Suppose now
$B<A$ and $k>K_i(t,C)$. Raise $B$ slightly, keeping $P,C$ fixed,
so that $k$ stays above $K_i(t,C)$. A changing purchase had to
be a second singleton, since only this option became more expensive.
Its former owner had $x\le k\le P$ for the old $k$, and so cannot
switch to the first singleton except on a tie. If the new purchase
is a bundle, this bidder already received the second good, which
rules out any competing award of that good. A reverse purchase of
the first good alone is excluded by $x>k_{\rm new}>K_i(t,C)$
and $x+y>C$. Thus there is no conflict. The strict revenue gain
from $F_B=k(2-3B)>0$ contradicts optimality by the usual rational
changes and simultaneous repair. Applying the result in both
physical orders shows also that for two regular reports with
$t'\le t$ and $C'=C_i(t',r')\ge C_i(t,r)$,
\[
 B_i(t',r')\ge\min\{A,B_i(t,r)+C'-C_i(t,r)\}
 \quad\text{if } B_i(t,r)\le A .
\]
This follows by monotonicity of $K_i$ in its two arguments.
\subsubsection{A stronger inequality on the increasing floor}
\label{sec:highfoc}
Under the hypotheses of Theorem~\ref{thm:triples}, take a right
continuity point $t>A$ of $h$ with $l=h(t)-t<m$. For either
orientation and bidder set
\[
 B=\min\{A,h(t)-K_i(t,h(t))\},\qquad \Delta=B-l .
\]
At regular $t$, these are precisely the second price and discount
on the pure strip. Then
\begin{equation}\label{eq:highfoc}
 B\ge \tfrac12+\tfrac34\Delta^2 .
\end{equation}
This inequality uses the full width of the reverse singleton
constraint in the floor variation of Proposition~\ref{prop:floorstep}.

\begin{proof}
First $K_i(t,h(t))\le h(t)-m$. Indeed, for $\epsilon>0$ small use
regular $a\downarrow t$ with $h(a)<h(t)+\epsilon$ in
\eqref{eq:safeplateau}, obtaining
$K_i(t,h(t)+\epsilon)\le h(a)-m$. Let $a\downarrow t$ and use
right continuity of $K_i(t,\cdot)$ at $h(t)$.
Thus $m\le B\le A$ and $L\le l<m$.
Write $J(B,l)=1-2B+3(B-l)^2/2$.
If $B=A$ the claim follows from $l\ge L$. Suppose instead
$J(B,l)>0$, so $B<A$.

For small $\delta>0$ raise $h$ to the step $h_1$ of
Proposition~\ref{prop:floorstep}, on $a\ge t$ at height
$h(t)+\delta$. Use its notation $\mathcal D$, $\pi_1$.
For almost every $a$ contributing to $\mathcal D$, let
$l_a=h(a)-a$, $B_a$ the pure second price, $k_a=h(a)-B_a$.
Here $l_a\le l+\delta<m$, and
\[
 B_a\le h(t)+\delta-K_i(t,h(t)+\delta)=B+o(1).
\]
Indeed $K_i(a,h(a))\ge K_i(t,h(t)+\delta)$, using the pure
bundle formula. Consequently $B_a<A$, and $J(B_a,l_a)$ is
bounded below by a fixed positive constant as $\delta\downarrow0$.
This uses that $J$ is nonincreasing in each argument on
$m\le B_a\le A$, $L\le l_a<m$.

Raise the forward bundle prices to at least $h_1(a)$ and raise
their second prices by the same amounts as in that proposition.
At an intermediate level $s$ with $(a,s)\in\mathcal D$,
the affected reports have exactly $0<r<s-a=:l_s$. All changed
second prices are bounded above by
$h(t)+\delta-K_i(t,h(t)+\delta)<A$ using
\eqref{eq:safeplateau}. For $r<l_a$ the old prices are exactly
$a,B_a,h(a)$ by the barrier formulas and saturation. Thus the
forward revenue change per $da\,ds$ equals
\[
 l_s\,[J(B_a,l_a)-(3a-2)(a-k_a)]+O(\delta)
\]
uniformly, by the joint derivative in
Proposition~\ref{prop:floorstep}. Indeed $l_s-l_a\le\delta$,
all derivatives are bounded, and the change in the derivative on
the original plateau is $O(\delta)$.

On the reverse side cut the first singleton to
$\max\{A,x,\pi_1(x+y)\}$ wherever above this cap, now for
\emph{all} $y$. These cuts preserve capacity. A new first
singleton purchase requires $a>x$ and $h_1(a)\ge x+y$, precluding
both competing item 1 purchases. All cuts are profitable or neutral
by \eqref{eq:cutpremium} with lower bound zero. For a sharper
estimate, fix $(a,s)\in\mathcal D$ and $k_a<x<a$, $y=s-x$.
These points lie in the square since $0<y<B_a+\delta<1$.
The forward pure menu at $a$ sells both goods to this pair,
because $x>k_a$ and $x+y>h(a)$ with $x<a$. Thus $P'(x,y)\ge a$.
The cap is at most $a$ as $h_1(a)>s$. Both endpoint equalities
may be ignored in the volume integral in $da\,ds\,dx$, as may
the null sets from forward compatibility, by Fubini. The cut
therefore crosses level $a$ and yields at least
$(3a-2)l_s$ per unit width by \eqref{eq:cutpremium}, since
$C'(x,y)\ge s$, $l_s<m$ and $B'(x,y)\ge m$.
Its contribution per $da\,ds$ is at least
$(3a-2)l_s(a-k_a)$.

The total gain per $da\,ds$ is at least
$l_s J(B_a,l_a)-O(\delta)>0$ since $l_s\ge L$.
Right continuity of $h$ makes $\mathcal D$ have positive area.
Repairing the null sets as before gives a contradiction.
\end{proof}
\subsection{Which price assumptions can be removed?}\label{sec:relax}
\subsubsection{What a bundle premium must protect}
\label{sec:premium-contact}
Suppose the auction maximizes revenue among deterministic auctions. We
use the canonical menus of Section~\ref{sec:purestrip}. Write
$z=(t,r)$ for an opponent's type, $v=(x,y)$ for the buyer's type,
and $u_i(v,z)$ for the normalized buyer utility. All assertions about
slices hold almost everywhere. For each $i,z$ let
\[
 R_i(z)=\{v:u_{-i}(z,v)>0\},\qquad
 D_i(z)=u_i(z,z).
\]
These functions and sections may be formed using measurable versions
of the canonical prices. Essential suprema in the following formulas
are with respect to $v$, with empty or null sets contributing zero.
\begin{proposition}[What a bundle premium must protect]\label{prop:premium-contact}
Suppose a deterministic auction maximizes revenue among deterministic
auctions. On each premium slice, $s=C-P-B>0$ satisfies
\[
 s=\operatorname*{ess\,sup}_{v\in R_i(z)}
       \min\{(x-P)_+,(y-B)_+\}.
\]
Consequently a positive measure of premium slices occurs if and only
if, for some physical item, a positive measure of profiles give both
bidders strictly positive utility from their respective singleton
options for that item. In particular singleton dominance alone implies
the discount property. This implication needs neither bidder symmetry
nor bundle dominance.
\end{proposition}
\begin{proof}
A premium menu strictly sells the bundle exactly when both excesses
$x-P,y-B$ exceed $s$. Feasibility therefore bounds the displayed
supremum above by $s$. Lowering $s$ to this supremum only replaces
some old singletons by bundles. Every such new bundle buyer faces a
reverse buyer with zero utility almost everywhere, so the change is
feasible. All tie sets for either bidder have zero measure in the full
profile space by Fubini. The derivative of conditional revenue in the
premium is strictly negative for every interior premium by
Section~\ref{sec:purestrip} and $PB\ge 1/3$. Thus equality is necessary.
The supremum is measurable by testing rational levels and integrating
section indicators. One bidder's menus can be changed simultaneously,
using the null-set repair for deterministic menus.

When $s>0$, a positive measure of $v$ have both excesses positive and
the reverse bidder has positive utility there. That bidder cannot take
the bundle, since the first bidder has positive utility. Hence the
reverse bidder has a profitable singleton option for one of the two
goods, giving the asserted overlap. Conversely, whenever two bidders
have profitable singleton options for the same item, at least one menu
must have a premium, up to ties. In a discounted menu every such item
is obtained. Finally, singleton dominance makes overlap impossible,
since it would require $x>t$ and $t>x$, or the corresponding two
inequalities for the second item.
\end{proof}

For a single buyer a bundle discount is not without loss of generality:
the optimal deterministic mechanism of Hart and Reny (2015, Example~1)
charges a bundle premium. For two independent uniform goods the
single-buyer optimum is deterministic with a bundle discount
(Daskalakis, Deckelbaum and Tzamos 2017, Section~5.1, Example~1). The
explicit two-bidder mechanisms of Fang (2026) and of Okada and Mikami
(2026) also have bundle discounts. Proposition~\ref{prop:premium-contact}
concerns the conditional menus of a two-bidder deterministic optimum:
there a premium requires a positive measure of profiles at which both
bidders gain from their singleton options for the same good.

\paragraph{The symmetric case.}
Suppose both bidders have the same canonical prices almost everywhere.
Write $d(z)=D_1(z)=D_2(z)$ and $\mathcal H=\{z:d(z)>0\}$. At $z\notin \mathcal H$
all three prices satisfy dominance by the definition of $d$. At $z\in \mathcal H$
they necessarily have the form
\[
 P=t-d(z),\qquad B=r-d(z),\qquad
 C=t+r-d(z)+a(z),\qquad 0\le a(z)\le 1-\max(t,r).
\]
Indeed the support argument of Section~\ref{sec:barrier} gives a
compatible pair at the diagonal. Positive utility for both bidders
requires both singletons to maximize there. The bounds on $a$ follow
from the bundle comparison and the canonical price limits. Put
$m(v,z)=\min(x-t,y-r)$. Then at almost every $z\in \mathcal H$,
\[
 a(z)=\operatorname*{ess\,sup}_{v\in \mathcal H:\ 0<m(v,z)<d(v)}m(v,z).
\]
For $m(v,z)>0$ the reverse bidder can be active only if $v\in \mathcal H$.
In that case the reverse bidder's best singleton utility is
$d(v)-m(v,z)$ and strictly beats the bundle. The formula now follows
from Proposition~\ref{prop:premium-contact}, since the smaller
forward excess equals $d(z)+m(v,z)$ and the premium is $d(z)+a(z)$.
The same reasoning for $z\notin \mathcal H$ shows that if a premium occurs then
\[
 s(z)=\operatorname*{ess\,sup}_{v\in \mathcal H:\ 0<m(v,z)<d(v)}
       \min\{(x-P(z))_+,(y-B(z))_+\}.
\]
Thus all premiums in a symmetric deterministic optimum can be traced
to strict diagonal utility. The formulas alone do not exclude such
utility.

\begin{proposition}[A simultaneous change under bidder symmetry]
\label{prop:diagonal-projection}
Suppose a deterministic auction maximizes revenue among deterministic
auctions and its two bidders have the same canonical menus almost
everywhere. For each $z=(t,r)$ outside $\mathcal H$, put
\[
 e_1(z)=\operatorname*{ess\,inf}_{(x,y)\in \mathcal H:\ x>t,\ y>r}(x-d(x,y)),
\quad
 e_2(z)=\operatorname*{ess\,inf}_{(x,y)\in \mathcal H:\ x>t,\ y>r}(y-d(x,y)),
\]
with empty infimum $+\infty$. Define
\[
 \widehat P=\min(P,\max(A,t,e_1)),\qquad
 \widehat B=\min(B,\max(A,r,e_2)),\qquad
 \widehat C=\min(C,\widehat P+\widehat B).
\]
Use these prices outside $\mathcal H$ and separate prices $t,r$ on $\mathcal H$.
This simultaneous change is feasible up to null sets, and it weakly
increases conditional revenue on every regular slice outside $\mathcal H$.
In particular, writing $F$ for deterministic conditional revenue and
$J(b,c)=2(b+c)-1-3bc$, optimality requires
\begin{align*}
 &\int_{D\setminus\mathcal H}\left[F(\widehat P,\widehat B,\widehat C)-F(P,B,C)\right]dz
 +\int_{\mathcal H}\int_0^{a(z)}J(t+q,r+q)\,dq\,dz\\
 &\hspace{30mm}\le
 \int_{\mathcal H}\int_0^{d(z)}[3(t-q)(r-q)-1]\,dq\,dz .
\end{align*}
\end{proposition}
\begin{proof}
All prices after the change are dominant. At a profile $(v,z)$ with
$v=(x,y)$ consider an item newly awarded to $v$. If $z\in \mathcal H$, then
$v$ was already active since $x>t$ or $y>r$. The reverse buyer thus
could not have held the bundle. If $z\notin \mathcal H$ and $x>\widehat P$
following a cut in $P$, then $x>e_1(z)$. A positive measure of
$w\in \mathcal H$ strictly above $z$ give $v$ positive utility, so the
reverse buyer at $z$ cannot have held the bundle. Indeed, for almost
every fixed $v$, almost every $w$ is compatible with $v$. If $z$
had chosen the reverse bundle strictly, every $w$ strictly above
$z$ would also have preferred that bundle against $v$. The second
item has the same argument.

Every newly awarded singleton outside $\mathcal H$ either follows such a cut
or replaces an old purchase. A new bundle outside $\mathcal H$ requires
$\widehat C<C$ and consequently $x>\widehat P$, $y>\widehat B$.
If neither applicable price was cut, the buyer already had positive
utility. Thus no new singleton can conflict with an old retained
bundle, and no newly awarded bundle can conflict with an old retained
bundle. Further, each new singleton has value greater than the rival
coordinate, as do both goods in every new bundle. This precludes
all remaining conflicts by singleton dominance or direct comparison.

For revenue outside $\mathcal H$, first remove any premium, then lower each
singleton to the stated cap in turn, keeping the current bundle price
until the discount becomes zero and then maintaining separate pricing.
In a discounted menu the relevant derivative is $(2-3P)(C-P)$,
or its counterpart for $B$, and in a separate menu it is $1-2P$.
The cuts take place above $A$, so none loses revenue.
On $\mathcal H$ start from separate prices $t,r$ and lower all three nonempty
prices by $d$. At an intermediate decrease $q$ the derivative in $q$
is $3(t-q)(r-q)-1$, by the exclusion rectangle and the utility
revenue identity. Then raise the bundle price by $a$, with derivative
$-J(t+q,r+q)$ at the intermediate increase $q$. Lowering $(t,r,t+r)$ by
$d$ already creates the premium $d$; this is why the bundle derivative is
$-J(t+q,r+q)$ and not $-J(t-d+q,r-d+q)$. Integrating gives the
claimed inequality. All new quantities are measurable by section
integration and the deterministic repair is available.
\end{proof}

A pressure exerted on prices below a diagonal violation comes directly
from feasibility. For almost every $v=(x,y)\in \mathcal H$ and almost every
$z=(t,r)$ with $t>x-d(v)$ and $t-x>r-y$, either
\[
 C(z)-B(z)\ge x\qquad\text{or}\qquad
  P(z)\ge x,\quad C(z)\ge x+y .
\]
In fact $z$ receives item 1 against $v$. If $x>C(z)-B(z)$, then
$v$ strictly prefers the bundle to singleton 2 and cannot have
a positive singleton 1 or bundle option. On the subregion $x>t$,
$y>r$, $z\notin\mathcal H$, the inequality $e_1(z)\le t$ holds for almost every such
pair by Fubini, so the cap is operative whenever $P>\max(A,t)$.

\begin{proposition}[A price floor under bidder symmetry]
\label{prop:symfloor}
Suppose a deterministic auction attains the unrestricted optimum and
the two bidders' canonical menus coincide almost everywhere. Without
assuming dominance or a discount, every singleton price is at least
$15/32$ almost everywhere.
\end{proposition}
\begin{proof}
Let $m$ be the lesser essential infimum of the two singleton prices.
Suppose $m<15/32$. By the conditional classification and the calculation
in Section~\ref{sec:onset}, discounted menus have singleton prices at
least $15/32$. Thus all prices sufficiently near $m$ occur in premium
menus. We have $m>1/3$ by the premium bound. Orient the physical items
so the first price has essential infimum $m$.

Consider a premium slice against $(x,y)$ with prices $p,b,p+b+s$,
where $p$ is sufficiently close to $m$. We have $b\ge 1/(3p)>A$.
Increasing $p$ and the bundle price together at unit speed has derivative
of revenue
\[
 1-2p+(3b-2)s+3s^2/2>0.
\]
This follows by differentiating the premium areas in
Section~\ref{sec:premium}. The formula also holds when $b+s=1$
since that upgrade stays fixed and $p+s<1$.
The only possible new item award is item 2 when a first singleton
switches to a second singleton. Indeed the relative ranking of the
first singleton and bundle is unchanged. Such a switch under an
increase $h>0$ requires the buyer's values $(t,r)$ to satisfy
$r>b$ and $r-t\ge b-p-h$. By the diagonal description the opposite
second price against $(t,r)$ is at least $\min(r,r-t+m)$, since
$d(t,r)\le t-m$ on $\mathcal H$. Thus a reverse second singleton
is impossible for all sufficiently small $h$ if $y<b-p+m$. The
reverse bidder could not have held a bundle against a first singleton.
Optimality using rational increases forces $y\ge b-p+m>A$ on
the indicated regular slices.

In fact, for every sufficiently small $e>0$, a positive measure of
slices in $\mathcal H$ have first price below $m+e$. Otherwise take
$p<m+e/2$ outside $\mathcal H$, so $y\le b$. In the preceding switch,
$r>b\ge y$ excludes a reverse second singleton outside $\mathcal H$.
Inside $\mathcal H$ a reverse second singleton would require
$r-d(t,r)<y$, so the corresponding first price would satisfy
\[
 t-d(t,r)<t-r+y\le p-b+h+y\le p+h<m+e
\]
for $0<h<e/2$. This too is impossible almost everywhere. The profitable
joint increase therefore applies on a positive measure of slices,
giving the desired contradiction.

Take the pure strip of Section~\ref{sec:purestrip} with rival first
value $t$ just above $m$ and second value in a fixed compact interval
inside $(0,\min(1/3,\sqrt{2/3}-m))$ of positive length.
All reverse pressure $E_t$ has $y>A$. Moreover, on a positive
measure subset of $E_t$ we have $x\ge m$ by the preceding paragraph
and $x=p+d(x,y)$ on $\mathcal H$. Below $m$ in this strip the
monopoly menu is optimal and forced by its uniqueness.
Proposition~\ref{prop:mixjump} supplies a sequence of regular post
menus with second price $B$ tending to $A$. Indeed $B\le A$ on
discounted pure menus and a premium pure menu has
$B\le 1/2+s/2-3s^2/4\le7/12$ by Section~\ref{sec:purestrip}.
Consequently the sequence is eventually discounted with $P\ge A$.

For these menus $k=C-B\ge m$, since on $E_t$ the second singleton
is strictly profitable and the first item is forbidden. Lowering
$B,C$ together a little at fixed $k$ preserves feasibility on
$E_t$, even at zero discount, since every point of $E_t$ has $x\le k$:
there $y>A\ge B$ and $C=B+k$. Its revenue derivative is
\[
 2(C-G(k))+3(P-A)^2/2>0
\]
for all sufficiently late terms. Indeed
$G(k)-k=1/2+3(A-k)^2/4\le7/12$ on $[1/3,1]$.
This contradicts conditional optimality.
\end{proof}
\subsubsection{A jump at a least active singleton price without price dominance}
\label{sec:swap-onset}
Let $m$ be the minimum of the four essential infima of the singleton
prices of a putative deterministic maximizer among all mechanisms.
By the localized sales result $m<A$. For $0<t<\sqrt{2/3}$ set
$R(t)=\min(1/3,\sqrt{2/3}-t)$.
The active set relevant to the first price of the reverse bidder is
now the entire first-item demand set of the monopoly menu,
\[
 D_X=\{x>A\}\cup\{x>L,\ x+y>b_*\}.
\]
Its definition includes $x>A$ even if $x+y<b_*$. Use the corresponding
set after exchanging goods. Write $M$ for the minimum of $A$ and
the four essential infima of the singleton prices on their respective
active sets $D_X$ in the appropriate orientation. Thus $M\ge m$.

\begin{proposition}[The least active price without dominance]\label{prop:swap-onset}
Suppose a deterministic auction maximizes revenue among all mechanisms
and its canonical menus are discounted almost everywhere.
No ordering of the prices relative to rival reports and no symmetry
is required. If $M<A$, then for each $d>0$ the first reverse singleton price has
essential infimum strictly greater than $M$ on
\[
 \{x>A+d\}\cup\{x>L+d,\ x+y>b_*+d\}.
\]
This holds for all four orientations. Moreover the prices on
$M<t<M+h$, $0<r<R(t)$ converge in relative measure as $h\downarrow0$
to $(A,A,b_*)$. That is, the measure outside each neighborhood of
this triple is $o(h)$.
\end{proposition}

\begin{proof}
The conditional classification gives $m\ge15/32$ by the computation
in Section~\ref{sec:onset}, which does not use dominance.
On $y<m$ the reverse first singleton price $P'(x,y)$ is at least $A$.
Otherwise increasing that price slightly at fixed bundle price is
profitable, since $C'\ge\sqrt{2/3}>A$. The reverse bidder may now
receive the second item in a bundle replacing its first singleton.
The forward bidder could not previously have held a bundle against
that singleton, and cannot buy the second item alone since $y<m$.
This proves the bound by the usual almost-everywhere repair.

Below $t=M$, $0<r<R(t)$, the reverse bidder can buy only
item one and only off $D_X$. Hence the forward monopoly menu $f$
is feasible, and its uniqueness forces its use.
Fix a compact interval $I\subset(0,R(M))$ with positive length.
Apply the simultaneous smoothing of Proposition~\ref{prop:mixjump}.
For $M<T_+<M+h$, $r\in I$, the mixed forward menu is
$W=(f+g)/2$ with $g$ the post menu and prices $P,B,C$.
On this strip $P\ge A$, $B\le A$. The proposition forces
$B\to A$ in relative measure.

We also have $P\to A$ in relative measure. If $P>A$, raise the price
of the single plane pairing the first singleton of $f$ with empty
in $g$. Its strict cell, up to boundaries, is
\[
 A<x<P,\qquad 0<y<\min(L,C-x).
\]
Indeed $y<L<B$, so the displayed inequalities characterize the two
choices. Only this cell changes, and there is no reverse pressure on
either good there, since $y<L<m$ and $T_\pm<A$. Its area is positive.
It has no contact with the upper edges that contributes to the
right derivative, since at $P=1$ the right edge has a tie with the
first singleton in $g$. The right derivative of revenue is therefore
three times that area. This strict improvement persists near every
limiting triple with $P>A$ by continuity at a fixed sufficiently
small price increment. Finite covering on $P\ge A+e$ for each $e>0$
and the $O(h^2)$ smoothing cost prove the assertion.

Consider a remaining limiting triple $(A,A,c)$. The no-sale area
forces $b_*\le c\le 2A$. For $c>b_*$ put
\[
 K(c)=\{x,y<A,\ b_*<x+y<c\},\qquad
 \mu(c)=|K(c)|^{-1}\int_{K(c)}y\,dx\,dy .
\]
If $m>\mu(c)$, choose $\mu(c)<a<m$. Use the variation of
Corollary~\ref{cor:noonset} that subtracts $\delta(A-a)$ from the
planes involving the bundle of $f$ and adds $\delta(y-a)$ back
to the pairing $Z$ of that bundle with empty in $g$. At the limit
its derivative of revenue is $3|K(c)|(a-\mu(c))>0$.
Here feasibility has a shorter check. Reverse pressure is only on
item one, occurs only at $y\ge m$, and is at most $1/2$ on $D_X$
since $T_-<M$. Off $D_X$ the old winner with a first component
not awarding the first item remains unchanged. The modified $Z$
does not exceed the old $W$, since for $y>A$ it is dominated by
the original plane pairing the bundle with the second singleton
of $g$ and $B\le A$. At pressure points in $D_X$ the menu $g$ does not assign item one.
A competing pair assigning more than half must assign item one
in both components. Hold its $f$-component fixed and replace its
$g$-component by the maximizing choice of $g$. This still weakly
improves its score after the change, since the common subtraction
depends only on the $f$-component and the possible extra term
$\delta(y-a)$ is positive there. Thus capacity holds off ties.
The same compact-neighborhood argument excludes each such limit
on all but $o(h)$ measure.

For completeness,
\[
 \mu(c)=A-\frac{(A-L)^3-(2A-c)^3}
                    {3((A-L)^2-(2A-c)^2)} .
\]
It increases with $c$ since adding higher sums raises their mean
and the two coordinates enter symmetrically. In particular
$\mu(1)<15/32$ and $\mu(2A)<51/100$ by substitution.
Only $m\le51/100$, $c\ge1$ still needs consideration.

We give a simultaneous variation for this last case. Denote by
$\mathcal S_h$ the post strip $M<t<M+h$, $0<r<R(t)$ and by
$E_t$ the fixed reverse pressure set of Section~\ref{sec:purestrip}.
All conditional revenues on the strip at the same $t$ agree for
almost all $r$, since the constraints coincide. Moreover these
revenues are nonincreasing in $t$ up to null sets. Indeed for almost
every ordered pair of strip points the menu at the higher first
coordinate is feasible at the lower, by nesting of $E_t$.
A strict improvement on a positive measure of pairs would permit
fixing a source point by Fubini and changing all profitable target
menus. The same reasoning for pairs with common $t$ uses a fixed
source second coordinate and measurable dependence on $t$.
The pairwise monotonicity gives a monotone representative, for
instance by taking the essential supremum of the revenues to
the right at Lebesgue points.

Thus the conditional revenue has a unique essential right limit
at $M$. Along the strips all limiting triples outside sets of
relative measure tending to zero have $P=B=A$. This conclusion
extends from $I$ to the full strip by exhausting $(0,R(M))$.
Since $F(A,A,c)$ decreases strictly for $b_*<c\le 2A$
by the common fee derivative $-3|K(c)|$, the price triples
converge in relative measure to one $(A,A,c)$. Equivalently this
follows by compactness and continuity of revenue.
If $c\ge1$ and $m\le51/100$ as above, fix a small $\tau>0$.
On the post strip change only the menus within $\tau^2$ in each
coordinate of this limit. Decrease $B,C$ together by $\tau$,
keeping $P$ and $k=C-B$ fixed. These discounted menus have valid
prices for sufficiently small $\tau$, also when $c=2A$.
Any new first-good sale requires $x>k$ and
$C-\tau<x+y\le C$. By the bound on $P'$ any reverse obstruction
lies in the fixed region
\[
 T_\tau=\{x>c-A-2\tau^2,\quad y\ge m,\quad
             c-\tau-\tau^2<x+y\le c+\tau^2\}.
\]
The area of this region is at most
$(\tau+2\tau^2)(A-m+3\tau^2)$ by integration in $x+y,y$.
For small $\tau$ this region lies in $D_X$, so $P'\ge M$.
There, whenever $P'<M+h$, raise $P',C'$ jointly by $h$.
This only removes allocations, since the menus are discounted,
and the reverse bidder is now excluded throughout the changed
forward strip on this region. No other conflict is possible.

For the reverse change, putting $s=P'+B'-C'$, the derivative
per unit increase is
\[
 1-2P'-(3B'-2)s+3s^2/2\ge 1-2P'-1/6.
\]
The same formula holds along the segment, since $P'\le M+2h$
and $s$ stays fixed. For $m\le y<M$ we have a sharper bound.
If $P'<A$, necessarily $C'\le b_*$. Otherwise raising $P'$
slightly is profitable, since any new award of item two requires
a bundle replacing the first singleton at $(t,r)$ with
$r>C'-A>L$ and $t+r>C'>b_*$. Thus the competing bidder cannot
take the second singleton since $y<M$, and it cannot have taken
the bundle against that former sale. For $C'\le b_*$ and $P'<A$
the exclusion area forces $B'>A$. The initial joint derivative is
\[
 1-2(C'-B')-\tfrac32(B'^2-(C'-P')^2)
 \ge 1-3C'P'+\tfrac32 P'^2
 \ge 1-3b_*A+\tfrac32 A^2>-29/500 .
\]
Here the first inequality minimizes in $B'\in[A,C']$.
This bound incurs only an $O(h)$ error along the segment.
The forward derivative per unit decrease at
the limiting prices is $3|K(c)|$, since both singleton derivatives
vanish there. These formulas apply also at zero discount, using
separate pricing along the relevant segment. First let $h$ tend to
zero at fixed $\tau$ and then $\tau$ tend to zero. The lower limit
of the total gain divided by $h\tau$ is at least
\[
 3R(M)|K(c)|-(2M-5/6)(A-M)-\tfrac{29}{500}(M-m)>0 .
\]
Indeed, in the area estimate one splits at $y=M$, and
$|K(c)|\ge |K(1)|=1/18$. Replacing $m$ by $15/32$ and $R(M)$
by $\min(1/3,81/100-M)$ gives the minimum of two lower bounds,
both quadratics in $M$ with positive leading coefficient and
negative discriminant. This contradicts optimality.
Consequently $c=b_*$.

Finally choose a regular post menu sufficiently close to the limiting
triple. It awards the first item everywhere on the two indicated
sets with margin $d$ off ties. The reverse price there must be
at least this menu's $t>M$ almost everywhere. The result follows.
\end{proof}

\paragraph{What remains without discount.}
Now take the crossing threshold to be $m$ itself, replacing
$M$ by $m$ throughout the smoothing argument. If $m<1/\sqrt3$, the conclusions $P,B\to A$
on the post strip persist even with premiums in the auction.
Indeed the post premiums themselves have
$B\le 1/2+(3Q-2)v/2-3v^2/4\le7/12$ by
Section~\ref{sec:purestrip}, so they occupy only $o(h)$ measure
by Proposition~\ref{prop:mixjump}. On $y<m$, raising a reverse
premium first price $p<1/\sqrt3$ at fixed $C',B'$ has strictly
positive derivative. Writing $v=C'-p-B'>0$, it is
\[
 (2-3p)(B'+v)-3v^2/2
 \ \ge\ (2-3p)/(3p)+(2-3p)v-3v^2/2>0.
\]
The final quadratic is concave on $0\le v\le1-p$ and positive
at both endpoints, as $p<1/\sqrt3$. The reverse first demand
weakly shrinks and any new second demand is safe as above.
Thus there is still no reverse pressure below $y=m$ near onset,
and the first-singleton paired-plane argument applies. Here the
hypothesis $m<1/\sqrt3$ gives $P'\ge1/\sqrt3>m$ on $y<m$; premium reverse prices
in $[1/\sqrt3,A)$ are not excluded and are not needed.
The mixed variation for $m>\mu(c)$ remains valid too.
In the remaining simultaneous variation, raising $P',C'$ together
can turn a premium first singleton into a second singleton. Hence
the cost estimate above cannot be used for arbitrary premiums.
\paragraph{A simultaneous change with arbitrary premiums.}
In fact, when
\[
 b_*/2\le m<1/\sqrt3,
\]
both conclusions of Proposition~\ref{prop:swap-onset} hold with $m$
in place of $M$, without any symmetry, dominance or discount assumption.
Use the preceding first-singleton test at threshold $m$.
The post prices converge in relative measure to $(A,A,c)$ for some
$b_*\le c\le2A$ by the revenue ordering and compactness argument above.
The ordering still holds since the forbidden sets $E_t$ are nested
and the bidder may copy any later menu. The exceptional post premium
menus occupy $o(h)$ measure. At pressure points $y\ge m$.

Suppose $c>b_*$. We already excluded $\mu(c)<m$.
Write $\mu=\mu(c)$, and choose $\mu<a<A$. Fix small
$\delta,\rho>0$. First raise all reverse nonempty prices by $h$
where $P'<m+h$ and
\[
 m\le y<a,\qquad
 -\rho\le \min(A,c-y)-x\le 2\delta(a-y)+\rho .
\]
This only removes allocations. The region's area is at most
$\delta(a-m)^2+2\rho(a-m)$.
The reverse loss divided by $h$ has upper limit at most
\[
 (3m-1)\,[\delta(a-m)^2+2\rho(a-m)].
\]
Indeed the difference quotients of revenue are uniformly bounded
by the utility formula. At fixed reports only the atom $P'=m$
can contribute in the limit. The entry fee loss rate is at most
two minus three times the positive-utility area, thus at most
$3P'B'-1\le 3m-1$, including when an upper edge contains ties.

Apply the smoothing of Proposition~\ref{prop:mixjump} to the resulting
auction with $\epsilon=h/(1-m)$. It costs $O(h^2)$ uniformly.
For $m<T_+<m+h$, $r\in I$ with $I$ a compact subinterval of
$(0,R(m))$, apply the same $Z$ modification as above when the
post menu is discounted and its prices are within $\rho$ in each
coordinate of $(A,A,c)$. It remains to check capacity at $y<a$.
The lower reverse evaluation buys nothing. If the upper evaluation
buys, $g$ does not award item one. The only possible new conflict
is a pair awarding the whole first good. Comparing with the pair
having the same first component and a maximizing choice of $g$
rules this out unless the first component is the bundle of $f$
and $g$ chose empty. In this case the comparison with $Z$ requires
\[
 0\le\min(P,C-y)-x\le 2\delta(a-y)
\]
for the actual post prices. But the preliminary fee already
suppressed the reverse purchase throughout this region, since
there $P'\ge m$ and the upper evaluation could originally buy
only item one. Thus the modified auction is feasible.

Divide the gain by $h$ and let $h\downarrow0$, then $\rho\downarrow0$,
then exhaust $(0,R(m))$ by $I$. By relative convergence of post
prices and continuity of the finite maximum and the revenue formula,
the forward contribution is $R(m)$ times the gain at the limiting
pair. Divide by $\delta$ and let $\delta\downarrow0$. The derivative
computed above gives the necessary inequality
\[
 3R(m)|K(c)|(a-\mu)\ \le\ (3m-1)(a-m)^2 .
\]
If $m=\mu$, this fails for $a$ sufficiently close to $\mu$.
Otherwise take $a=2\mu-m<A$, using $\mu<51/100$ and $m\ge b_*/2$.
Put $p=A-L$, $q=2A-c$. Then
\[
 \mu-b_*/2=\frac{(p-q)(p+2q)}{6(p+q)}
 \le \frac{|K(c)|}{3p},\qquad |K(c)|=(p^2-q^2)/2.
\]
The product $(3m-1)(\mu-m)$ decreases for $m\ge b_*/2$
since $(\mu+1/3)/2<b_*/2$. Therefore
\[
 4(3m-1)(\mu-m)
 \le \frac{4(3b_*/2-1)}{3p}|K(c)|
 < 3R(m)|K(c)| .
\]
The strict inequality follows from $m\le\mu<51/100$,
$3R(m)>9/10$ and $4(3b_*/2-1)/(3p)<9/10$.
This contradicts the necessary inequality. Thus $c=b_*$, and
the essential price separation follows as before.
\paragraph{Removing the discount under bidder symmetry at the global minimum.}
Suppose the two bidders have the same canonical menus almost everywhere.
Neither discount nor price dominance is assumed. The conclusions of
Proposition~\ref{prop:swap-onset} hold with $m$ in place of $M$,
where $m$ is the unrestricted minimum over the four singleton prices
in the essential sense, as above.

Indeed, if a report $(x,y)$ facing its own menu has positive utility
then both singleton options maximize with that same positive utility.
This follows from the diagonal compatibility argument in
Section~\ref{sec:barrier}, since the only way to give disjoint
positive-utility bundles to two identical buyers is to use the two
singletons. In particular, if $P'(x,y)<x$ then
$x-P'(x,y)=y-B'(x,y)$ and $B'(x,y)\ge m$.
On $y<m$ we therefore have $P'(x,y)\ge x$. If also $x\le m$,
the reverse menu cannot have a premium. Indeed the opposing report
$(x,y)$ cannot buy either singleton with positive utility, so lowering
a premium only converts singleton sales to bundles against opponents
who could not already have a bundle. The negative premium derivative
of Section~\ref{sec:purestrip} makes this profitable. For a discounted
menu $P'\ge A$ on $y<m$ by the variation used above.

For small $h>0$ first raise all nonempty prices in the reverse menus
by $h$ on $y<m$, $m<x<m+h$ where $P'<m+h$. This only removes sales
and costs $O(h^2)$ by the revenue identity and the area bound.
Apply the smoothing of Proposition~\ref{prop:mixjump} to these
modified menus and the original forward menus. The original proof
of the smoothing cost still applies uniformly. In particular
no first singleton can sell at values below $1/3$.
On the crossing strip $m<T_+<m+h$, $r\in I\subset(0,R(m))$
with $I$ compact, the first reverse evaluation at $T_-$
buys nothing, and reverse pressure at $T_+$ now requires
\[
 y\ge m,\qquad x\le y+h .
\]
The second bound follows from $P'<m+h$ and the diagonal identity
when $x>P'$, and is immediate otherwise.
By the mixed-plane tests above we still have $P,B\to A$ in
relative measure, ignoring the $o(h)$ forward premium slices as
before. For a possible limiting triple $(A,A,c)$ with $c>b_*$,
use the same modification of $Z$ with $\mu(c)<a<c/2$.
The gain derivative is strictly positive. At pressure points with
$y\ge a$ the same comparison as above proves capacity. For $y<a$,
$x+y<2a+h<C-2\delta$ and $x<a+h<P-2\delta$ for fixed sufficiently
small $\delta$, small $h$ and sufficiently close prices.
Thus every pair assigning the whole first good loses to the pair
with the same first component and empty in $g$, even allowing for
the change to $Z$. This excludes all such limiting triples and
proves both conclusions at $m$.
\subsubsection{An exchange at an asymmetric contact}
\label{sec:asymcontact}
Suppose that the original unrestricted optimum is achieved by a deterministic
mechanism with discounted menus for both bidders. We impose no dominance or
symmetry condition. Fix the first good, let $i,j$ be opposite bidder labels
and write $m>0$ with $m\le A$ for any common lower bound on singleton prices. Define
\[
 q_i(t)=\operatorname*{ess\,sup}_{P_j(x,y)<t}x,
 \qquad
 d_i(t)=\operatorname*{ess\,inf}_{a>t,r} C_i(a,r),
 \qquad
 D_i(s)=\operatorname*{ess\,sup}_{C_j(x,y)<s} x .
\]
Take zero for an empty essential supremum. Each function is nondecreasing.
These definitions are in physical item order, and the same results apply
with the items exchanged.

\begin{proposition}[An exchange at an asymmetric contact]\label{prop:asymcontact}
Suppose a deterministic auction attains the unrestricted optimum with
discounted menus for both bidders.
For almost every $(t,r)$,
\[
 q_i(t)\le P_i(t,r)\le\max\{A,q_i(t),D_i(t+r)\}.
\]
For $r<m$ one has
\begin{equation}\label{eq:asymfloor}
 P_i(t,r)=\max\{A,q_i(t),D_i(t+r)\}.
\end{equation}
For almost every $(x,t)\in(A,1)^2$,
$q_i(t)<x$ if and only if $q_j(x)>t$.
Suppose $A<a<b<1$ satisfy $q_i(b)=a$, $q_j(a)=b$, both $q_i,d_i$
are continuous at $b$ and both $q_j,d_j$ are continuous at $a$.
Assume $0<R=d_j(a)-b<m$ and put $k_i=C_i-B_i$. Define
\[
 L_\pm=\lim_{h\downarrow0}
 \min\left(1,\operatorname*{ess\,inf}_{u>b\pm h,\ k_i(u,z)<a\mp h}
 C_i(u,z)-a\right),
\]
where the infimum of the empty set is infinite. Then
\[
 (3b-2)L_-\le (3a-2)L_+ .
\]
In particular, if $d_i(b)>a$ then $L_-<L_+$, $d_i(b)-a\ge m$
and $a-A\ge m(b-A)$. Thus no asymmetric contact of this kind is
possible with both widths strictly between zero and $m$.
\end{proposition}

\begin{proof}
At a strict positive first singleton option the bidder gets the first
good, by discount. Capacity gives $P_i(t,r)\ge q_i(t)$.
If $r<m$, the opposing type $(t,r)$ gets the first good precisely where
$P_j(x,y)<t$ or $C_j(x,y)<t+r$, up to null sets. This gives the
$D_i$ bound. If $P_i<A$, increasing it a little is profitable since
$F_P=(C_i-P_i)(2-3P_i)$ and $C_i\ge\sqrt{2/3}$. Any new second good
purchases switch from a first singleton to the bundle, so the opponent
could not have won a bundle and cannot win the second singleton.
If $P_i$ exceeds the stated maximum, decrease it a little, holding the
other prices fixed. New awards are first singletons only, to buyers
outside both forbidden sets. This cut also works for $r\ge m$,
since any first-good award to the opponent still requires one of
those two strict price comparisons. The revenue strictly increases by the
singleton derivative, also at a zero initial discount, using
\eqref{eq:cutpremium} or the one-sided formulas in its proof.
These variations prove \eqref{eq:asymfloor}. All conditional changes
here use rational increments on measurable sets of profitable slices,
and the usual null-set repair.

Since $C_j\ge P_j$, one has $D_i(t+r)\le q_i(t+r)$.
Consequently for almost every $t>A$ the essential infimum of $P_i(t,r)$
over $0<r<m$ is $\max(A,q_i(t))$, by continuity of $q_i$ almost
everywhere. If $q_i(t)<x$ at a continuity point $t$ with $x>A$, then
for all $u$ just above $t$ the same strict inequality holds, so
$q_j(x)>t$. Conversely $q_j(x)>t$ implies that $P_i(u,r)<x$
for a set of positive measure with $u>t$, implying $q_i(t)<x$.
Also $C_i(t,r)\ge d_i(t)$ almost everywhere, by testing rational
arguments below $t$ and using monotonicity and almost everywhere
continuity.

The limits defining $L_\pm$ exist by nesting of the sets and
$L_+\ge L_-\ge\min(1,d_i(b)-a)\ge0$ by continuity.
If $L_-=0$ the exchange inequality is immediate. Otherwise
fix a sufficiently small $\eta>0$, with $L_-,R>4\eta$ and $R<m-4\eta$.
For arbitrarily small $h>0$ write
\[
 x_+=a+h,\qquad t_-=b-h,\qquad
 x_-=q_i(t_-),\qquad t_+=q_j(x_+).
\]
The endpoints tend to $a,b$ in the respective coordinates and satisfy
$x_-\le a$, $t_+\ge b$. Take $h$ so small that the two intervals
$I=(x_-,x_+)$ and $J=(t_-,t_+)$ have endpoints within $\eta/8$ of
$a,b$, respectively, and lie in $(A,1)$. Throughout them
$d_j(x)$ differs from $b+R$ by less than $\eta/8$, by continuity.

We need two uniform bounds whenever $t\in J$ and $P_i(t,r)<x_+$,
apart from null sets:
\begin{align}
 r&\le R+\eta,\label{eq:exchange1}\\
 r<R-\eta &\quad\Longrightarrow\quad C_i(t,r)\le a+L_++\eta.
 \label{eq:exchange2}
\end{align}
For the first, there is a positive-measure set of $(u,y)$ with
$u>x_+$ and $C_j(u,y)<b+R+\eta/4$, by definition of $d_j(x_+)$.
There $C_j-B_j<t$ and $C_j<t+r$ if $r>R+\eta$.
Hence the opponent gets the first item, contradicting $u>P_i(t,r)$.

For the second, if $L_+=1$ use $C_i\le P_i+1$. Otherwise almost every $(v,y)$ with
$v>a-\rho$ has $C_j(v,y)>b+R-\eta/4$ for some $\rho>0$,
by continuity of $d_j$ at $a$. Shrink $h$ further so $x_->a-\rho/2$.
By definition of $L_+$ there is $\sigma>0$ and a positive-measure
set of $(u,z)$ with $u>b+\sigma$, $k_i(u,z)<a-\sigma$ and
$C_i(u,z)<a+L_++\eta/4$. Shrink $h$ further so that
$t_+<b+\sigma$ and $x_->a-\sigma/2$.
For almost every $(v,y)$ with
\[
 v>a-\min(\rho,\sigma),\qquad v+y>a+L_++\eta/4
\]
one must have $P_j(v,y)\ge t_+$. Indeed on the indicated set of
$(u,z)$ we have $C_i-B_i<a-\sigma<v$ and $v+y>C_i$,
so $(v,y)$ receives the first good. If \eqref{eq:exchange2} failed,
put $P=P_i(t,r)$ and $l=C_i(t,r)-P$. Since $P\ge x_-$, choose
$0<c<l$ with $P+c>a+L_++\eta/4$. Add the lottery
$(1,\beta)$ at $P+\beta c$, $\beta=e/(l-c+e)$, for arbitrarily
small $e>0$. A strict gain requires $v\ge P-e$ and $v+y\ge P+c$.
After shrinking $e$ these reports satisfy the last two displayed
inequalities; the opposing bidder has neither a positive first singleton,
nor a positive bundle (since $r<R-\eta$), nor a positive second singleton.
The lottery earns a strict gain by Section~\ref{sec:lotterytest}, since
$P>A$, also at zero discount. This proves \eqref{eq:exchange2}.

Now make simultaneous changes holding all other prices fixed:
\begin{itemize}
\item For $t\in J$ raise $P_i(t,r)$ to at least $x_+$.
\item For $x\in I$ and $0<y<L_--\eta$, cut $P_j(x,y)$ to at most $t_-$.
\end{itemize}
The first change preserves discount and, by \eqref{eq:exchange1},
only affects $r<m$. A new second item award from this change can
only replace a previous first singleton by a bundle. The opposite
bidder could not win a bundle before the change and cannot buy a second
singleton. Nor does the second change introduce second good awards.
A newly awarded first good from the second change is a singleton and
requires $t>t_-$. When $k_i(t,r)<x<x_+$, the definition of
$L_-$ ensures $C_i(t,r)\ge a+L_--\eta/4>x+y$ almost everywhere
for all sufficiently small $h$. Otherwise $k_i(t,r)\ge x$ already
precludes the bundle off ties. The changed first price is at least
$x_+$ on $J$. Above $t_+$, it is at least
$x_+$ almost everywhere, since $q_j(x_+)=t_+$. Hence there is
no first good conflict either.

Integrate the changes by the intermediate first price. The common
region of integration in $(x,t)$ is
\[
 \mathcal E=\{(x,t)\in I\times J:q_i(t)<x\}
           =\{(x,t)\in I\times J:q_j(x)>t\}
\]
up to null sets. It has positive area because it contains
$(a,x_+)\times(t_-,b)$. The increase of $P_i$ crosses level $x$
only on $\mathcal E$, since $P_i\ge q_i(t)\ge x_-$.
The loss per $dx\,dt$, by the two uniform bounds and $C_i\le2$,
is at most
\[
 (3x-2)\left[(R-\eta)(L_++2\eta)+4\eta\right].
\]
For the cut, $P_j(x,y)\ge q_j(x)$ so on $\mathcal E$ every
$y\in(0,L_--\eta)$ crosses level $t$. Throughout this cut
$C_j(x,y)-t\ge R-\eta$, by the bound on $d_j$.
Equation~\eqref{eq:cutpremium} applies with $l=R-\eta<m$
and the lower bound $m$ in place of $p$ in its proof
(or any smaller common price bound strictly above $R-\eta$).
Thus the gain per $dx\,dt$ is at least
\[
 (3t-2)(L_--\eta)(R-\eta).
\]
Other cuts contribute nonnegative revenue. As $\eta$ tends to zero
these gain and loss bounds converge uniformly on the shrinking
rectangles to $(3b-2)L_-R$ and $(3a-2)L_+R$, respectively.
A strict excess of the first over the second would give a strict
improvement on a positive-area set, a contradiction.

Finally if $0<d_i(b)-a<m$, the two limits $L_\pm$ both equal
$d_i(b)-a$. Indeed for small $h$ the prices approaching the
infimum $d_i(b+h)$ already have $k_i<a-h$, by $B_i\ge m$.
The resulting equality contradicts $a<b$. Thus when $d_i(b)>a$
one necessarily has $L_-\ge m$, giving the remaining assertions.
\end{proof}

\subsubsection{A quantitative lower bound without regular contacts}
\label{sec:asymwidth}

\begin{proposition}[A lower bound without regular contacts]\label{prop:asymwidth}
Suppose a deterministic auction attains the unrestricted optimum with
discounted menus for both bidders.
With the same notation, take any $b\in(A,1)$
with $a=q_i(b)\ge A$. Then
\[
 d_i(b)^2\ge a^2+\frac23-(a-b+A)^2.
\]
In particular $d_i(b)>a$ when $a-b<\sqrt{2/3}-A$.
\end{proposition}

\begin{proof}
We may use the discount-only singleton bound $m=15/32$ from the
conditional classification. We have $d_i(b)\ge a$, since
$C_i(t,r)\ge P_i(t,r)\ge q_i(t)\ge a$ almost everywhere for $t>b$.
If the claimed inequality fails, choose $c$ with
\[
 a\le d_i(b)<c<\sqrt{a^2+2/3-(a-b+A)^2}.
\]
Then $c-a<1/3<m$. Indeed $a-b+A\ge1/3$ and $a\ge2/3$, with $b<1$, and
$\sqrt{2a/3+5/9}\le a+1/3$ if and only if $a\ge2/3$.

For bidder $i$ against $(t,r)$ with $t>b$, raise $C_i$ to $c$
whenever lower, raising $B_i$ by the same amount until it reaches
$A$ if initially below $A$, and keeping $P_i$ fixed. The menu remains
discounted since $P_i\ge a$ and $B_i\ge m$. This change can only
remove items. For bidder $j$ against $(x,y)$ with $x<a$ and $x+y<c$,
cut $P_j$ to $b$ if originally higher. A newly assigned first item
must be a singleton with $t>b$. The reverse bidder cannot buy the
first item since its price is at least $a$, nor the bundle since
its price is at least $c$. Hence the two changes are feasible
almost everywhere.

Fix an intermediate first change level $s\in(a,c)$ and $t>b$.
Let $U=\{r:C_i(t,r)<s\}$. Denote the intermediate second price
by $B_s$, put $k_s=s-B_s<a$ and let $P=P_i(t,r)$. A reverse
cut through $t$ covers, for almost every $r\in U$, almost every
\[
 k_s<x<a,\qquad y=s-x .
\]
Indeed $x<P$, $x>C_i-B_i$ and $x+y>C_i$ force the original
buyer to take the bundle. Thus for almost all these points
$P_j(x,y)\ge t$, $B_j(x,y)\ge r$ and $C_j(x,y)\ge t+r$.
The equality $P_j(x,y)=t$ is immaterial after integration over
$t,s,x$. These are ordinary Fubini statements after the
unit-Jacobian substitution $y=s-x$. The interval lies within the
unit square since $s-k_s=B_s\le1$.

At this reverse cut the gain rate is at least $(3t-2)r$.
To check this even if a premium is introduced, use the derivative
formulas in the proof of \eqref{eq:cutpremium}. When the two
upgrades are at most one the result follows from $C_j-t\ge r$.
For an inactive bundle and $t\ge B_j$, use $B_j\ge r$.
For an inactive bundle with $t<B_j$, the gain rate minus
$(3t-2)B_j$ is
\[
 2t-1/2-3tB_j+3B_j^2/2
 \ge 2t-1/2-3t^2/2\ge0 .
\]
At fixed $x$ the rate therefore dominates $(3t-2)$ times the
length of the subset of $r\in U$ with $k_s<x<a$, because a
measurable subset of $[0,1]$ has length no larger than its
essential supremum. Integrating in $x$ gives a reverse gain at
least $(3t-2)\int_U(a-k_s)\,dr$ per $dt\,ds$. All unused cuts
give nonnegative gains.

For each $r\in U$ the first change has derivative at least
$F_C+F_B=1-2(s-P)+3(k_s^2-P^2)/2$, since omitting $F_B$
above $A$ only improves this bound. Adding the allocated reverse gain
gives
\begin{align*}
 &1-2s+2P-3P^2/2 + (3t-2)a +3k_s^2/2-(3t-2)k_s\\
 &\qquad\ge 1-3s^2/2+(3t-2)a-3(t-A)^2/2\\
 &\qquad=1-3(a-t+A)^2/2-3(s^2-a^2)/2>0 .
\end{align*}
The first inequality uses $A\le P\le s$ and completion of a square.
The last sign uses $0<a-t+A\le a-b+A$ and $s<c$.
The changed first menus have positive measure by $d_i(b)<c$.
Integrating the derivatives now yields a strict gain, a contradiction.
\end{proof}

\subsubsection{An extreme sequence at the lowest singleton price}
\label{sec:asymminimum}
Use the common essential minimum $m<A$ of the four singleton prices.
For this result suppose that every sufficiently near-minimal singleton
price $B_i(t,r)$ occurs at $r<m$ up to null sets. This follows, for
example, from the no-jump conclusion on the full monopoly demand set
at $m$: a sequence with $r\ge m$ and $B_i(t,r)\to m$ would have
$t\ge m$ by \eqref{eq:asymfloor} with goods exchanged, so both
$r>L$ and $t+r>b_*$ would hold with a fixed positive margin, by
$m\ge15/32$. Here $L=(2-\sqrt2)/3$ and $b_*=A+L$.

Define
\[
 a=\lim_{e\downarrow0}\max_{i,\,\text{item orders}}
 \operatorname*{ess\,sup}_{B_i(t,r)<m+e} P_i(t,r) .
\]
By \eqref{eq:asymfloor}, $a\ge A$. Take a sequence of regular
menus in a single orientation with $B_i\to m$, $P_i\to a$.
On passing to a subsequence write $t\to b$, $C_i\to c$,
$q_i(t)\to Q$. Set $k=c-m$ and $l=c-a$.

\begin{proposition}[An extreme sequence at the lowest price]\label{prop:asymminimum}
Suppose a deterministic auction attains the unrestricted optimum with
discounted menus for both bidders,
and near-minimal singleton prices occur only at $r<m$, as assumed above.
Along this sequence $d_i(t)\to c$, $k\le Q\le a$, and
\[
 1-2l+\tfrac32(k^2-a^2)+(3b-2)_+(Q-k)\le0.
\]
When $Q=a$ this simplifies to
\[
 1-2m+\tfrac32(m-l)^2-3(a-\max(A,b))(m-l)\le0 .
\]
\end{proposition}
\begin{proof}
Put
\[
 K_i(t,S)=\operatorname*{ess\,sup}\{x:P_j(x,y)<t,\ x+y>S\}.
\]
Every regular discounted menu against $(t,r)$ has
$C_i-B_i\ge K_i(t,C_i)$: a strict violation would award the first
item to both bidders. At $r<m$, $B_i<A$, equality is necessary.
Otherwise raise $B_i$ slightly, keeping $P_i,C_i$ fixed.
The only newly awarded item can be the first item in a bundle
replacing a second singleton. The opponent could not have had a
bundle previously. It cannot take the first singleton by the
bound on $K_i$, or the second singleton by $r<m$. The derivative
$(C_i-B_i)(2-3B_i)$ is strictly positive. This proves the claim.
It also proves $k\le Q$, and $Q\le a$ follows from the price bound.

Use subscript $n$ for the chosen sequence and write $k_n=C_n-B_n$.
By right continuity in the second argument pick $0<\delta_n<1/n$
such that $K_i(t_n,C_n+\delta_n)\ge k_n-1/n$. For any $u>t_n$,
every regular menu with $C_i(u,z)<C_n+\delta_n$ must have
\[
 C_i(u,z)-B_i(u,z)\ge k_n-1/n.
\]
Consequently $d_i(t_n)\ge k_n-1/n+m$, while
$d_i(t_n)\le C_n$ by regularity. The affected set of menus has
positive measure. Uniformly on it $B_i=m+o(1)$ and hence
$A\le P_i\le a+o(1)$, by the near-minimum property,
\eqref{eq:asymfloor}, and the definition of $a$.

Raise $C_i$ to $C_n+\delta_n$ on this affected set, raising
$B_i$ by the same increment. The discount persists and the change
only removes goods. All increments are $o(1)$ uniformly. At each
intermediate level $s$ the derivative of this change is
\[
 1-2s+2P_i-3P_i^2/2+3(C_i-B_i)^2/2
 \ge 1-2l+3(k^2-a^2)/2-o(1),
\]
using $P_i\ge A$. In reverse menus with $x<q_i(t_n)$ and
$x+y<C_n+\delta_n$, cut $P_j$ down to $\max(A,t_n)$ if higher.
Every new first item sale in a reverse menu requires $u>t_n$,
where neither a first singleton nor a bundle can be bought in
the modified forward menu, by $P_i\ge q_i(t_n)$ and the new
bundle floor.

When $b>A$ the reverse gain per intermediate $du\,ds$ for the
forward change is at least
\[
 (3u-2)\int_{\{z:C_i(u,z)<s\}}
 \big(q_i(t_n)-(C_i(u,z)-B_i(u,z))\big)_+\,dz .
\]
Indeed each such $z$ gives an interval
$C_i(u,z)-B_i(u,z)<x<q_i(t_n)$ with $y=s-x$ where the
original buyer strictly bought a bundle. The same integration
over $x$ as in Section~\ref{sec:asymwidth} gives this bound
without counting any reverse cut twice. Here $y$ lies in the
unit interval since $q_i(t_n)\le P_i(u,z)<s$ and the intermediate
second price is less than one. Thus, per unit forward change,
the reverse gain is at least $(3b-2)(Q-k)-o(1)$. For $b\le A$
use just nonnegativity of the reverse gain. If the asserted
inequality failed, for fixed sufficiently large $n$ the combined
gain would be strictly positive on average, contradicting
optimality. Regularity throughout requires only the almost everywhere
conditions proved above, including the essential price bounds
with rational positive margins.
\end{proof}

\subsubsection{The endpoint of the singleton comparison}
\label{sec:asymendpoint}
The reserve endpoint permits a stronger argument because its cost
per unit of first-price change tends to zero.

\begin{proposition}[The endpoint of the singleton comparison]\label{prop:asymendpoint}
Suppose a deterministic auction attains the unrestricted optimum with
discounted menus for both bidders, and let
$m$ be a common lower bound on singleton prices as in
Section~\ref{sec:asymcontact}. Without any continuity assumptions, if
$b=q_j(A+)>A$, then $d_j(A)\ge b+m$. This includes $b=1$.
\end{proposition}
\begin{proof}
We have $d_j(A)\ge b$ by the price bound. Suppose instead
$d_j(A)<b+m$. Choose $0<w<\sqrt{2/3}-A$. For $h>0$ small put
$t_-=b-h$ and choose $0<e<h^2$ so small that
\[
 x_+=A+e,\qquad t_+=q_j(x_+)\le b+h,
 \qquad d_j(x_+)<b+m-3h.
\]
This is possible because $d_j$ is right continuous by its definition
using $u>A$. Put $I=(A,x_+)$ and $J=(t_-,t_+)$.

For $t\in J$ raise $P_i(t,r)$ to at least $x_+$. Such changes
affect only $r<m$. Indeed for a positive-measure set of $(u,y)$
with $u>x_+$ one has $C_j(u,y)<b+m-2h$ and hence
$C_j(u,y)-B_j(u,y)<t$. If $r\ge m$ this forces the opponent to
receive the first item, precluding $P_i(t,r)<x_+$. It follows from
\eqref{eq:asymfloor} that every changed price was at least $A$.
As in the first exchange proof, new second-item purchases cause
no conflict. Since $C_i\ge\sqrt{2/3}$, the loss rate per
unit price increase is at most $6e$, and the total loss is
at most $12he^2$.

Simultaneously cut $P_j(x,y)$ to $t_-$ wherever higher for
$x\in I$, $0<y<w$. New first singleton awards require $t>t_-$,
where the first reverse price is at least $x_+$ after the change,
by $q_j(x_+)=t_+$ and the definition of the increase. Also
$x+y<\sqrt{2/3}$ for small $h$, so the reverse bundle is excluded.
All these cuts cross the interval of prices $(b-h,b-h/2)$
because $P_j(x,y)\ge q_j(x)\ge b$. There $C_j(x,y)\ge b$,
so \eqref{eq:cutpremium} gives a gain rate at least
$(3(b-h)-2)h/2$. The gain is at least
$ew(3(b-h)-2)h^2/4$, which exceeds the loss for small $h$
because $e<h^2$ and $b>A$. This contradiction proves the claim.
\end{proof}
\subsection{Audit of the boundary results and remaining questions}
\label{sec:third-audit}
\paragraph{The unconditional alternatives.}
One of the following holds. No optimum is deterministic up to a null
set. Or some optimum is; then each deterministic optimum
(Theorem~\ref{thm:detcomp}) either gives some bidder strictly positive
truthful utility against its own type on a set of types of positive
area or satisfies the hypotheses of Theorem~\ref{thm:boundary}, and not
both.
Indeed for each bidder the diagonal utility is
\[
 \max(0,t-P_i(t,r),r-B_i(t,r),t+r-C_i(t,r)).
\]
Use the canonical versions on regular slices to evaluate this
quantity. This is a statement about conditional menus on a
positive measure of rival reports. It does not assign positive
probability to a tie of the two independent reports.
The formula is also invariant under replacing the original optimal
arrays by almost everywhere equal deterministic arrays, since on
almost every rival slice continuous utilities that agree almost
everywhere agree everywhere.

By the jump in Theorem~\ref{thm:boundary}, a deterministic auction that
is optimal among all auctions and has zero diagonal utilities almost
everywhere cannot have all its conditional price functions
continuous, even after null changes. On almost every fixed
$r\in(0,L)$ in the orientation of Theorem~\ref{thm:boundary}, a
continuous version would make the conditional revenue continuous in
$t$ by the utility identity. This contradicts the jump. Under bidder
symmetry and a discount, zero diagonal utilities follow as in
Section~\ref{sec:barrier}. Symmetrizing an arbitrary deterministic
optimum by a lottery does not give a deterministic mechanism.

\paragraph{Independent reconstructions.}
Independent AI-assisted readings checked the strip argument, the
conditional lotteries, the propagation of separate pricing, and the
continuum certificate, and independently written programs recomputed
the integer certificate and the constants. These are internal checks.
The most sensitive points from those checks and our own review follow.
\begin{itemize}
\item In Section~\ref{sec:pressurejump} one compares actual
menus before passing to limiting prices. The forbidden sets need
only be nested. Comparing two limiting revenues without the
persistent gain test would not prove agreement of the prices.
In the decreasing-upgrade case it is the later purchase of the first
good that excludes both reverse evaluations. The conclusion reverses
neither the monotonicity of the reverse demand nor the order of the
two mixed planes.
\item For the upward comparison the reverse cost constant is very
close to the available gain. With the companion rows it is
$7/18<2L$ on the relevant shell. The inequality follows already
from $\sqrt2<283/200$. A crude bound of $1/2$ on that cost would
fail. The strip computation remains valid at $D=1$ because a
horizontal strip of zero initial height still has the quadratic
area term. At $u=A$ the choice $W=D-A$ when $D>A$ is admissible
including equality $W=\Delta$. An atom is charged once, by its area
in the strip, before taking the second limit.
\item The two independent integer evaluations in
Section~\ref{sec:puretail} gave identical component numerators
$14722832959041787726772$ and $14734029931794726089849$.
One program integrates a product of distribution functions directly.
The other keeps physical coordinates and uses exact Simpson integration
between all distinct breakpoints, including constant scores.
The bound applies only if separate menus fill the specified interval.
It would be false as an upper bound on all auctions because the earlier
deterministic construction exceeds it.
\item In Section~\ref{sec:cliff} the second fractional row cannot
win below $p$ because its price difference from the first is exactly
$p$. At $p=1$ a right-edge tie can contribute to first order. The
proof uses a lower bound there. In Section~\ref{sec:wider} the
additional cost is integrated over rival types with the weight
$f(y)$, including the effect of new first-item awards arbitrarily
near the original boundary. The endpoint differences after
replacing $L$ by $39/200$ are $159/160000$ and $3/16000$.
\item All deterministic and randomized changes specify conditional
menus built from supporting planes. Capacity checks ignore ties only
in the full product measure. Section~\ref{sec:rule} supplies the
pointwise repair for the comparisons. For a deterministic-only
change one may use the compatible graph repair in
Section~\ref{sec:detproof}. No comparison assumes a common null
set of own types at every rival report.
\end{itemize}

\paragraph{Two missing steps for randomization.}
First, one would have to exclude the switch for $5/6<T<1$ or
exhibit a global optimum realizing it. The rectangular result proves
that a unilateral menu replacement on the terminal pure strip, even
by an infinite lottery menu, has no prospect of a strict gain with
the other bidder fixed. A simultaneous change must account for the
reverse atom. For instance, with $k_-$ and $l$ from
Proposition~\ref{prop:cliff}, the area
\[
 \int_l^{63/100}\min\{T-k_-,y-l\}\,dy
\]
is a strictly positive lower bound for its mass. A test that neglects
the cost on this set because the switching coordinate itself has
probability zero misses a first-order term. A remaining test is to
vary both endpoints of this region while charging the reverse losses
on the same set of reports. The price estimate in
Section~\ref{sec:wider} alone permits sufficiently large reverse
barriers.

Second, no argument here rules out positive diagonal utility, that is a
failure of singleton dominance, in a deterministic optimum. This is open
for asymmetric bidders with or without a discount, and for symmetric
bidders without a discount. The results of
Sections~\ref{sec:asymcontact} to~\ref{sec:asymendpoint} assume a discount for both
bidders. The exchange also needs continuity points and contested widths
below $m$. The payment comparison in
Proposition~\ref{prop:diagonal-projection} does not give a strict
sign for all possible symmetric premium regions. The minimum-price
test with arbitrary premiums in Section~\ref{sec:swap-onset} has a
specified range. The inequalities there cannot be extrapolated by
continuity beyond that range.

\paragraph{The optimal auction.}
The new results describe conditional behavior of a hypothetical
deterministic optimizer and rule out several ways it could behave.
They supply neither a globally optimal payment schedule nor a
matching analytical witness in the attained dual. The explicit
lotteries in the proof are variations. Even the selection of Corollary~\ref{cor:unique} cannot identify all maximizers from a single limit.
The conclusion of Theorem~\ref{thm:detcomp} about positive-measure
randomization is conditional on strict revenue separation.

\paragraph{Earlier work and replication.}
Earlier work determines the Bayesian optimum and a strict gap between
Bayesian and dominant-strategy revenue (Yin 2026; Atashbar 2026a), and
the optimal auction for shifted uniform values, under compulsory sale
and for two-point values (Okada and Mikami 2026; Liu, Liu and Wang
2026). None of it decides the questions of
Sections~\ref{sec:boundary} to~\ref{sec:third-audit} for the present model.
The new proofs use no Lean result; the Lean limitations recorded in Annexes~\ref{sec:fang-independent} and~\ref{sec:audit} still apply. The new integral and constant checks are run by
\texttt{sh}~\prog{verify-boundary.sh} inside \prog{code/}. The witness
\prog{code/boundary/pure.z} is the full input of the certificate; how it
was found is not needed for verification.
\clearpage
\section{Simultaneous menu changes and the remaining switch}\label{ann:joint}
\subsection{Simultaneous menu changes beyond \texorpdfstring{Section~\ref{sec:third-audit}}{the boundary audit}}\label{sec:joint}
The first result uses equality of the bidders' canonical menus.
The second assumes discounted menus but no price dominance, and allows them to differ
between bidders. Neither result presupposes item symmetry.
\begin{theorem}[Price dominance at a symmetric deterministic optimum]\label{thm:symmetricdominance}
Suppose a deterministic auction maximizes expected revenue among
all truthful randomized auctions. If the two bidders' canonical
conditional price triples agree almost everywhere, then almost
everywhere
\[
 P_i(t,r)\ge t,\qquad B_i(t,r)\ge r,\qquad
 t+r\le C_i(t,r)\le P_i(t,r)+B_i(t,r).
\]
In particular any such optimizer must satisfy the switch
conclusions of Theorem~\ref{thm:boundary}.
\end{theorem}
\subsubsection{A simultaneous comparison at positive diagonal utility}
\label{sec:newdiagonal}
Assume bidder symmetry and optimality against arbitrary lotteries, with
no discount or dominance hypothesis. Retain $\mathcal H,d,a,J$
from Proposition~\ref{prop:diagonal-projection}. Let
$p_0=15/32$, $b=\sqrt{2/3}$ and
\[
 V(x)=F(A,G(x)-x,G(x)),\qquad
 W(x)=-V'(x)=x\big(1/2-9(A-x)^2/4\big).
\]
Here $G(x)=5/6+3x^2/4$, and $V(A)=A(1-A)+1/4$.
Write a type in physical item order as $v=(x,y)$.
For $q>0$ define
\[
 S_q=\{(x,y)\in\mathcal H:d(x,y)>q\}.
\]
Throughout, both orientations of the physical items are allowed.
On $S_q$ we have $x-q,y-q>p_0$ and
$(x-q)(y-q)>1/3$ by Proposition~\ref{prop:symfloor} and the no-sale
area bound. The cost on the right of
Proposition~\ref{prop:diagonal-projection} is the integral over $q$
and $S_q$ of
\[
 D_q(x,y)=3(x-q)(y-q)-1.
\]
The following comparison uses only the conditions stated so far.
All section restrictions and inequalities are up to null sets.
We use ordinary Fubini after the substitution $x=t+q$, whose Jacobian
has absolute value one for $(t,q)\mapsto (x,q)$.

Start with the simultaneous change of
Proposition~\ref{prop:diagonal-projection}. On a rival report $z=(t,r)$
with $t>r$, $p_0\le t<A$, $r<1/3$, $t+r<b$, allow the further
replacement of the new menu by the menu attaining $V(t)$ whenever it
increases revenue. These slices are outside $\mathcal H$.
The replacement gives the first item only to first values exceeding
$t$. The opposite bidder cannot take the first singleton by the new
dominance, cannot take the second singleton by $r<1/3$, and cannot
take a bundle by $t+r<b$. Indeed all changed bundle prices are still
at least $b$, since on $\mathcal H$ the new separate prices exceed
$p_0$ each, elsewhere the singleton caps are at least $p_0$,
and $G(t)>b$. All new menus retain dominance. Hence the combined
change in both orientations is feasible.

\paragraph{Prices above $A$.}
Fix a slice $t>r$ and write $X=t+q>A$. Let
\[
 Y=\{y:(X,y)\in S_q,\quad y>r+q\}.
\]
If $Y$ has positive measure set $y_*=\operatorname*{ess\,inf}Y$.
The gain on this slice, with its diagonal cost accounted for separately,
can pay the integral in $dq$ of the following amounts, taken to be
zero when $Y$ has zero measure:
\begin{equation}\label{eq:pricerate}
 \begin{cases}
 J(X,y_*), & |Y\cap(A,1)|>0,\\
 \min\{J(X,y_*),(3X-2)y_*\}, & \text{otherwise}.
 \end{cases}
\end{equation}
For a slice in $\mathcal H$ the term $a(z)$ is at least $q$.
For precision, for almost every fixed $z$, the defining essential
supremum for $a(z)$ dominates $x-t$ for almost every $v$ in the
region $0<x-t<\min(d(v),y-r)$. Thus the assertion follows by
Fubini in $q=x-t,y$. Since $J(X,u)$ decreases in $u$, the
contribution $J(X,r+q)$ suffices.

Outside $\mathcal H$ the pressure from almost every $y\in Y$ gives
\[
 k=C-B\ge X\quad\hbox{or}\quad P\ge X,\ C\ge X+y,
 \qquad \widehat P\le\max(A,t).
\]
Also $\widehat B\le\max(A,r,y-d(X,y))$. These assertions follow
by the same Fubini argument, since $v$ belongs to the set defining
both essential infima in Proposition~\ref{prop:diagonal-projection}.
If $P\ge X$, remove any premium and lower $B$ first (the final menu of Proposition~\ref{prop:diagonal-projection} does not depend on the order of the cuts), clipping the
bundle price to keep a discount as before. When the subsequent cut
in $P$ crosses level $X$, its gain per unit decrease is $2X-1$
if $C\ge X+\widehat B$, and $(3X-2)(C-X)$ otherwise, using
the original $C$ in the test. The former condition always holds
if $Y$ has positive measure above $A$. In the other case, whenever
it fails, $k<X$ and $C-X\ge y_*$. Since $2X-1\ge J(X,y_*)$,
this proves the claimed rate.

If $P<X$, the menu has a premium. Indeed $v$ cannot receive the
first good while $X>P$, so it takes the second singleton. Thus
$X\le k$ and $y_*\ge B+X-P$. Removing the premium contributes
the integral of $J(u,B+u-P)$ for $P<u<k$ by the premium derivative,
which pays the rate at $u=X$. Each part of the comparison uses
a different part of an actual price change. In particular the part
of premium removal with $u<A$ has not yet been used.

\paragraph{Charging the high-coordinate comparisons.}
Fix $X>A$ and $q>0$. Now integrate \eqref{eq:pricerate} over
$0<r<X-q$. Write $S=\{y:(X,y)\in S_q\}$ and $c=3X-2$.
The resulting gain can pay each $y\in S$ the amount
\begin{equation}\label{eq:basepay}
 c\min(X-q,y-q)
\end{equation}
per unit $dy$. For $y\le A$ it can also pay
\begin{equation}\label{eq:bonuspay}
 {\bf1}_{X\le 19/20}
 \min\{c(y-q),(2(y-q)-1)_+\}.
\end{equation}
For $y\ge X$ it can additionally pay $(1-X)(3X-1)$, with
strict surplus when the set of such $y$ has positive measure.

Indeed, when $S$ has no positive measure above $A$,
\eqref{eq:pricerate} is at least $2c(A-y_*)$ whenever $Y$ has
positive measure. This follows from $y_*>4/9$,
$J(X,y_*)\ge c(1-y_*)$ and $1-y_*\ge 2(A-y_*)$. Hence the rate dominates
$2c|Y|$, which gives twice \eqref{eq:basepay} upon integration.

Otherwise write $M=\operatorname*{ess\,sup}S>A$. For
$0<r<\min(X,M)-q$ the rate is
\[
 J(X,y_*)=1-X+c(1-y_*)\ \ge\ 1-X+c|Y|.
\]
The last term pays \eqref{eq:basepay} by Fubini. If $M\le X$,
the remaining amount is at least $(1-X)(A-q)$. This suffices for
\eqref{eq:bonuspay}, since that bonus totals at most
$(A-q-1/2)_+^2$, and $(z-1/2)^2<z/20$ on $[1/2,A]$.

If $M>X$, after paying the extra amount on $y\ge X$ the remaining
amount is bounded below by
\[
 (1-X)[X-q-(3X-1)(1-X)] .
\]
It is strictly positive for $X<1$, since $X-q>p_0$ and
$(3X-1)(1-X)\le1/3$. If a bonus in \eqref{eq:bonuspay} is needed,
$q<1/6$ and $X\le19/20$. With $q$ replaced by $1/6$, the displayed
expression is concave on $[A,19/20]$ and both endpoint values exceed
$1/36$, the maximum possible total bonus. This proves the assertions.

In particular all costs at $X,y>A$ are covered, strictly in aggregate
when this set has positive measure. Indeed \eqref{eq:basepay} is
available in both orientations. For $s=\min(X,y)$ the residual cost
after the two payments equals
\[
 (1-s)(3s-1)-4q+3q^2\le (1-s)(3s-1),
\]
which the smaller coordinate comparison pays in full. Physical
orientations use disjoint slices $t>r$ and $r>t$, and do not require
symmetry under interchanging goods.

When $x\le A$ is the smaller coordinate, integrate costs for fixed
$x,q$ over all $y\ge x$, using \eqref{eq:basepay} and
\eqref{eq:bonuspay} from the $y$ direction when $y>A$.
The total positive residual is zero for $x\le1/2$.
Otherwise it is at most
\begin{equation}\label{eq:lowcost}
 (2x-1)(A-x)+\frac{(2x-1)^2}{6x}+\frac{2x-1}{20}
 \ \le\ \frac2{45}.
\end{equation}
The first term bounds all $y\le A$. For $y>A$ the residual after
\eqref{eq:basepay} is $(2-3q)(x-q)-1$. With the bonus, its positive
part for $y\le19/20$ is at most $(2x-1-(3y-2)x)_+$, whose integral
over $y>A$ is the second term. The last term covers $y>19/20$.
The sum increases on $[1/2,A]$, as its second derivative is negative
and its first derivative at $A$ is positive.

\paragraph{The lower coordinate.}
Consider $1/2<x\le A$ with $x$ the smaller coordinate in $S_q$.
If the section of such $y\ge x$ contains
a positive measure of $y$ satisfying
\begin{equation}\label{eq:adequate}
 x+y\ge 2A\quad\hbox{or}\quad F(A,A,x+y)\le V(x),
\end{equation}
we can pay strictly more than \eqref{eq:lowcost} from the comparisons
at $t=x-q$, $0<r<b-x$. These reports have $r<t$, $t>p_0$, and
$r<b-1/2<1/3$. They satisfy $r<y-q$, so the same pressure relation
$k\ge x$ or $C\ge x+y$ applies.

To prove the claim fix $(t,r)$ and consider all relevant $q$
simultaneously. The original menu on this pure strip has $B\le A$,
and $P\ge A$ unless it has a premium.
When the original menu is discounted, the capped menu has
$\widehat P\ge A$ and $\widehat B\le A$. Its revenue is at most
$V(x)$ for each of the indicated $q$. In fact it still has
$\widehat k\ge x$ or $\widehat C\ge x+y$, because any bundle
price clipping makes it separate. To bound revenue from above,
we can further lower the first price to $A$, clipping the bundle
price as necessary. Each cut increases revenue and preserves that
disjunction. For first price $A$ and $k\ge x$ the revenue is at
most $V(k)\le V(x)$ by the conditional quadratic in $C$ at fixed
$k$ and monotonicity of $V$ on $[1/2,A]$. If $C\ge x+y$,
raising the second price to $A$ and then lowering $C$ to $x+y$
gives the upper bound $F(A,A,x+y)$, using $x+y\ge2/\sqrt3$
and the bundle derivative $-1/3+3(2A-C)^2/2<0$ in this range.
In the case $x+y\ge2A$ only the separate endpoint can occur.

If the original menu has a premium, the capped menu is separate.
Its revenue is at most $V(A)$ when $P\ge A$. When $P<A$ it is
at most $P(1-P)+1/4$. On this pure strip a premium requires
$k>A$ by Section~\ref{sec:purestrip}. The still unused part
of premium removal at $P<u<A$ therefore contributes at least
\[
 \int_P^A J(u,B+u-P)\,du\ \ge\ \int_P^A(2u-1)\,du
 =P(1-P)-A(1-A).
\]
In all cases the additional replacement by the menu at $V(t)$
when profitable, together with that unused contribution, pays
at least $V(t)-V(x)$ for every relevant $q$. Consequently it pays
the integral of $W(t+q)$ over all such $q$, by monotonicity and
the fundamental theorem of calculus, taking an essential supremum
of $q$ for each fixed slice. After integration in $r$, the rate
at $x,q$ is
\[
 (b-x)W(x)>2/45\qquad(1/2\le x\le A).
\]
Indeed the product is log-concave on the interval, since each
positive factor is concave. Both endpoint values strictly exceed
$2/45$.

The only possible obstruction in \eqref{eq:adequate} is very
localized. Since $y\ge\max(x,1/(3x))$, a failure requires
\[
 0.57<x<0.59,\qquad y\ge x,\qquad
 F(A,A,x+y)> V(x).
\]
To check this, use
\[
 V(x)=\frac{243x^4-432x^3+108x^2+236}{432},\qquad
 F(A,A,c)=\frac49+\frac{2A-c}3-\frac{(2A-c)^3}2 .
\]
The difference $V(x)-F(A,A,x+\max(x,1/(3x)))$ decreases up to
$x=1/\sqrt3$ and increases thereafter to $A$. On the decreasing side $y=1/(3x)$ and both $-W$ and the chain-rule term are negative. For the increasing
side use $W(x)\le1/3$ and
$2/3-3(2A-2x)^2>1/3$. Both rational endpoints $0.57$ and
$0.59$ give positive differences. At $x=1/\sqrt3$ the difference
is $1579/432-19\sqrt3/9<0$, so this test alone does leave a gap.

\paragraph{Two common cutoffs close the interval.}
Call a type in $\mathcal H$ exceptional if the smaller coordinate
is above $1/2$ and \eqref{eq:adequate} fails, with $x$ denoting
the smaller coordinate there. More precisely than the last bound,
every exceptional type has
\[
 .572<x\le y<.583,\qquad 0<d(x,y)<.006 .
\]
The first bound follows by the same rational test at $.572$ and
$.583$. For the upper bound on $y$, the function
$V(x)-F(A,A,x+.583)$ is positive at $.572$ and increasing from
there to $.583$. Indeed $W(x)\le W(.583)<.283$ while
$1/3-3(2A-x-.583)^2/2>.285$ on this interval.
The last bound follows from $x+y-2d\ge2/\sqrt3$.
The total loss at any exceptional type from deleting its positive
diagonal utility, before any compensating gains or the $J$ term,
is bounded by $.02d$, since $3(.583)^2-1<.02$.

Return to physical item order. Define $T_1$ as the essential
supremum of $t$ over all pure reports $(t,r)$ with $0<r<1/3$,
$t+r<b$, where the original menu is discounted and
\[
 k\le .555,\qquad C\le1.166 .
\]
Use zero for a null set and let $T_2$ be the analogous cutoff
in the other physical order. Then the original first price satisfies
\begin{equation}\label{eq:fixedwedge}
 P(u,v)\ge T_1\quad\text{for almost every }
 (u,v)\text{ with }u>.555,\quad u+v>1.166 .
\end{equation}
Indeed all such buyers receive the first good in each indicated
pure menu. A reverse positive first singleton option would give
the reverse buyer positive utility. This reverse type $(t,r)$
can take only the first item, since $r<1/3$, $t+r<b$. Hence
$P(u,v)\ge t$, giving \eqref{eq:fixedwedge} by Fubini.
This bound survives the simultaneous change of
Proposition~\ref{prop:diagonal-projection} after replacing $T_1$
by $\min(A,T_1)$, since a singleton cut stops at or above $A$,
and replacing a menu in $\mathcal H$ by separate prices increases
both singletons. Any further change to $V(t)$ cannot affect the
indicated buyers' reverse prices since it applies only to reports
with sum below $b$.

On each exceptional type with first coordinate $x\le T_1$ make
the following additional change, relative to the separate prices
$x,y$:
\[
 \delta=1.166-x-y,\qquad
 P=x+\delta,\qquad B=y+.027,\qquad C=1.166.
\]
If the second coordinate is at most $T_2$ use the exchanged change
when the first has not already been used. The new prices are dominant.
The two singleton prices increase. A new bundle buyer $(u,v)$
satisfies
\[
 u>1.166-y-.027>.555,\qquad v>y,\qquad u+v>1.166 .
\]
The reverse buyer cannot take the first singleton by
\eqref{eq:fixedwedge} since $x<A$, the second singleton by $v>y$,
or the bundle by total dominance. Any retained singleton can only
require checking other new bundles, for which the same argument
already applies. Thus all these changes together preserve feasibility.

The gain relative to separate prices is larger than $.0004$.
Indeed first raise the separate first price by $\delta<.0114$,
losing at most $.0114(.166+.0114)$. Then raise $B$ at fixed $C$,
gaining at least $.027\cdot .17\cdot .555$ since
$F_B=(2-3B)(C-B)$. This pays the full loss $.02d<.00012$ at
the type with strict surplus.

It remains to pay for the exceptional types having $x>T_1$ and
$y>T_2$. The following stronger form of the lower-coordinate
comparison works for either coordinate of such types. For each
$.572<x<.583$ and $q>0$ with $t=x-q>T_1$, it is sufficient that a
positive measure of exceptional $y$ have $(x,y)\in S_q$. Indeed,
at $0<r<b-x$ the pressure argument still applies, since $y-q>p_0>r$.
Only the discounted case at $C\ge x+y$ requires a new check in the
upper bound by $V(x)$. If $C\ge1.166$, then
$F(A,A,1.166)<V(.583)$ by rational substitution. Otherwise
$k>.555$, since $t>T_1$. This inequality persists under the
price cuts, and clipping to separate prices was already covered.
Thus $B<C-.555$, and the following estimate after lowering the
first price to $A$ applies:
\begin{align*}
 F(A,B,C)
 &\le F(A,A,C)-\tfrac32(C-A)(A+.555-C)^2\\
 &<V(.583)\qquad (2/\sqrt3\le C\le1.166).
\end{align*}
The first inequality integrates $F_B$ up to $A$.
For the second, the first line on the right decreases on
$[1.1547,1.166]$. Its derivative is bounded above by
$-.28+3(1.166-A)(A+.555-1.1547)<0$ and its value at $1.1547$
is strictly below $V(.583)$. This gives the desired lower-coordinate
gain in both orders. At each fixed $(t,r)$ we integrate $W(t+q)$
over the union of the eligible $q$ in the two lower-coordinate
tests, counting any overlap just once, as justified above.

For clarity, the accounting is as follows. Charge all nonexceptional
types as in \eqref{eq:lowcost}, leaving a surplus of at least
$.005$ per eligible $dx\,dq$ for either physical order, since
$(b-x)W(x)>2/45+.005$ on $[1/2,A]$ by the same endpoint check.
Exceptional types never use any of the payments
\eqref{eq:basepay}--\eqref{eq:bonuspay}, since both coordinates
are below $A$. For the exceptional types still to be paid, put
$s_x=x-T_1>0$ and $s_y=y-T_2>0$. Assign them to the first
coordinate when $s_x\ge s_y$ and to the second otherwise.
For almost every fixed $x$, let $D_x$ be the essential supremum of
$d(x,y)$ over the first group, zero for null sections.
For $0<q<\min(s_x,D_x)$ the stronger comparison applies, as the
section with $d(x,y)>q$ has positive measure. Its available surplus
therefore totals at least $.005\min(s_x,D_x)$ per $dx$.
The section in $y$ has length at most $\min(.011,s_x)$.
Hence its entire cost per $dx$ is at most
\[
 .02 D_x\min(.011,s_x)\le .00022\min(s_x,D_x),
\]
using $D_x<.011$. The second group has the identical estimate.
This is strict whenever a positive amount is required.

If $\mathcal H$ has positive measure, at least one of the comparisons
has strictly positive net gain. In fact the region with both coordinates
above $A$ was covered strictly, as was every contribution of an
exceptional type. A positive measure of residual nonexceptional types
with smaller coordinate above $1/2$ contributes a positive measure of
eligible $(x,q)$ by Fubini. When the smaller coordinate is at most
$1/2$, the other must exceed $A$ since $(x-q)(y-q)>1/3$, and
\eqref{eq:basepay} alone pays strictly more than the cost for $q>0$.
All the changes are measurable by section integration and the price
formulas. They apply symmetrically to the two bidders, so the gain
computed for one is doubled. The deterministic null-set repair
restores all pointwise requirements. This contradicts optimality
and proves $|\mathcal H|=0$. The diagonal description gives
all three price dominance conditions, and Proposition~\ref{prop:premium-contact}
then excludes premiums as well.
\subsubsection{An exchange with vanishing widths and jumps}
\label{sec:asymbands}
Assume discounted menus for an unrestricted deterministic optimizer,
without price dominance. Use $q_i,d_i,A,m$ of Section~\ref{sec:asymcontact}.
The earlier exchange used a uniform positive width to control the
errors on shrinking rectangles. Integrating a width depending on
both price levels treats zero widths and jumps simultaneously.

On the entire rival square, put
\[
 W_i(t,r)=\operatorname*{ess\,sup}
 \{x:C_j(x,y)<t+r,\ C_j(x,y)-B_j(x,y)<t\}.
\]
Then, almost everywhere,
\begin{equation}\label{eq:asymallprice}
 \max(A,P_i(t,r))=\max(A,q_i(t),W_i(t,r)).
\end{equation}
Indeed the reverse bidder receives the first item exactly on the
union of the set defining $W_i$ with $\{P_j<t\}$, off ties.
Thus $P_i\ge\max(q_i,W_i)$. A price strictly above the right side
of \eqref{eq:asymallprice} could be cut to that bound since every
newly awarded item would be a first singleton outside this union.
Section~\ref{sec:asymwidth} gives the sign of the gain also in
the premium region crossed by the cut. Consequently the first price,
truncated below at $A$, is nondecreasing in both rival coordinates.

\begin{proposition}[Bounds at an exchange of thresholds]\label{stmt:joint2}
Suppose $A<a<b\le1$, $q_i(b)=a$ and $q_j(a+)=b$, where
$q_i(1)$ uses the same strict sublevel set as at interior arguments.
If $d_j(a)<b+m$, then
\[
 \frac{a-A}{b-A}\ \ge\ L_-\ \ge\ \min\{1,d_i(b-)-a\}
 \ \ge\ \sqrt{a^2+2/3-(a-b+A)^2}-a>0
\]
with $L_-$ as in Section~\ref{sec:asymcontact}. When additionally
$d_j(a-)=d_j(a)$ or $d_j(a)=b$, the first inequality strengthens to
\[
 (b-A)L_-\le (a-A)L_+ ,
\]
where at $b=1$ we take $L_+=1$. No separate regularity
assumption on $d_i$ or either $q$ is made.
\end{proposition}
\begin{proof}
The second and third bounds follow from the defining infima and
Section~\ref{sec:asymwidth} applied at arguments tending to $b$
from below, since $q_i$ is left continuous by increasing sublevel
sets. The final strict inequality follows from $a<b$.

Fix $0<w<L_-$ and put $x_+=a+h$, $t_-=b-h$,
$x_-=q_i(t_-)$, $t_+=q_j(x_+)$. As $h\downarrow0$ both first
endpoints tend to $a$ and both second endpoints to $b$.
Take $h$ sufficiently small so that both lower endpoints exceed $A$
and $d_j(x_+)-t_-<m$, by right continuity of $d_j$.
Use $I=(x_-,x_+)$ and $J=(t_-,t_+)$.
For $t\in J$ raise $P_i(t,r)$ to at least $x_+$.
For $x\in I$, $0<y<w$ cut $P_j(x,y)$ to at most $t_-$.
The first changes require $r<m$ because a positive-measure set
of reverse reports has $u>x_+$ and $C_j(u,y)<t_-+m$,
hence also $C_j-B_j<t_-$. Thus there is no conflict when an
old first singleton is replaced by a bundle. For $u>t_-$ and
$k_i=C_i-B_i<x_+$ one has $C_i(u,z)>x_++w$ a.e. by definition
of $L_-$. This ensures both that every raised price stays below
its bundle price and that the reverse buyer cannot receive a
bundle against a new first singleton. The reverse first singleton
is excluded by the new first price on $J$, and by $q_j(x_+)=t_+$
above $J$.

Set $\mathcal E=\{(x,t)\in I\times J:q_i(t)<x\}$. This
positive-area set agrees almost everywhere with $q_j(x)>t$
on the rectangle. For each such intermediate price pair use
the variable width
\[
    z(x,t)=d_j(x)-t\ \in (0,m)
\]
almost everywhere, since $d_j(x)\ge q_j(x)>t$ and
$d_j(x)\le d_j(x_+)$. The first price rise through level $x$
requires $(x,t)\in\mathcal E$ and $r\le z(x,t)$. Indeed if
$r>z(x,t)$ there are reverse reports $(v,y)$ of positive area
with $v>x$, $C_j(v,y)<t+\min(m,r)$, forcing the reverse
first item. The loss rate is $(3x-2)(C_i(t,r)-x)$ where
$0\le C_i(t,r)-x\le1$ since $P_i(t,r)<x$.
For each $(x,t)\in\mathcal E$ every $0<y<w$ crosses level $t$
in the reverse cut. The gain rate there is at least
$(3t-2)z(x,t)$ by \eqref{eq:cutpremium} since $C_j(x,y)\ge d_j(x)$
and $B_j\ge m$. Other cuts give nonnegative gain. The net gain
is therefore at least
\[
 \int_{\mathcal E} z(x,t)\big[(3t-2)w-(3x-2)\big]\,dx\,dt.
\]
If $(b-A)w>a-A$, the bracket is uniformly positive for small $h$,
a contradiction even if the widths tend to zero. Let $w\uparrow L_-$.

For the stronger bound suppose $L_+<1$ and fix a small
$\eta>0$. By its definition there are $\sigma>0$ and a set of
positive measure of $(u,z)$ satisfying
\[
 u>b+\sigma,\qquad k_i(u,z)<a-\sigma,\qquad
 C_i(u,z)<a+L_++\eta/4.
\]
Consequently $P_j(v,y)\ge b+\sigma$ almost everywhere on
$v>a-\sigma$, $v+y>a+L_++\eta/4$, by the first-item award
against those menus. At a changed forward menu the first price is
between $x_-$ and $x_+$. If $C_i(t,r)>a+L_++\eta$, the lottery of
Section~\ref{sec:asymcontact} can improve strictly and can win only
in the indicated region, by choosing its parameters sufficiently
small as there. Hence such an inequality is impossible whenever
the reverse bundle can be excluded there, since $r<m$.

If $d_j(a)=b$, then $r\le d_j(x_+)-t_-\to0$ for all changed
menus. For sufficiently small $h$ we have
$t+r<b+\sigma\le P_j(v,y)\le C_j(v,y)$ on that region.
This excludes the bundle uniformly. The constant one in the
loss estimate can therefore be replaced by $L_++2\eta$. This
gives the strengthened inequality on letting $\eta$ tend to zero.

If $d_j(a-)=d_j(a)>b$, put $R=d_j(a)-b$ and choose $\eta<R/4$.
Take $\sigma$ smaller if necessary to ensure
$d_j(a-\sigma)>b+R-\eta/4$. On $r<R-\eta$ this again excludes
the bundle for small $h$. For the remaining $r$ use the original
loss estimate. Since $z(x,t)\to R$ uniformly, the length of this
remaining interval is at most $2\eta$. Dividing the integrated
inequality by $|\mathcal E|$ and letting $h$ tend to zero gives
\[
 (3b-2)wR\le(3a-2)\big[R(L_++2\eta)+2\eta\big].
\]
Letting $\eta\downarrow0$ and $w\uparrow L_-$ finishes the proof.
\end{proof}
\subsection{Joint restrictions on the remaining switch}\label{sec:jointT}
Retain the orientation of Theorem~\ref{thm:boundary}, writing
$(x,y)$ for the first bidder's type, $(t,r)$ for the second's.
The labels here refer to the selected orientation. Write
$P,B,C$ for the forward prices and $p,D,S$ for the reverse ones.
Use $l(t)=H_i(t)-t$ for the untruncated barrier excess.
\begin{theorem}[The switch under price dominance]\label{thm:jointT}
If an unrestricted optimum is deterministic and satisfies
price dominance, the switch $5/6<T<1$ in Theorem~\ref{thm:boundary}
has the following properties almost everywhere.
On $T<t<1$ one has $l(t)>27/40$. On $x>T$, $y<27/40$
one has $p=x$. On $T<t<1$, $0<r<1/2$ the entire conditional
price triple is
\[
 (P,B,C)=(t,q(r),t+\min(q(r),l(t))),\qquad
 q(r)=\max\{1/2,\operatorname*{ess\,sup}_{S-p<r} y\}.
\]
In particular prices are separate if $q(r)\le 27/40$.
If the left pure prices tend to $(T,b,T+l_-)$, then
\[
 p=T\quad\text{on}\quad T+l_--b<x<T,\qquad
 T+l_-<x+y<T+27/40 .
\]
\end{theorem}
The proof first controls the transition from separate to discounted
prices as $r$ increases. We then cut a bundle price on one side
and compensate on the other side with a lottery. A comparison of
revenues at different second coordinates rules out the very high
upgrade prices that would otherwise defeat this variation.
\subsubsection{The second price above the pure strip}
\label{sec:terminalsecond}
Retain the orientation and terminal interval of
Section~\ref{sec:wider}. Use $p,D,S$ for the reverse prices
at $(x,y)$ and write $u=S-p$. For $0<r<1/2$ let
\[
 q(r)=\max\left\{1/2,\operatorname*{ess\,sup}_{u(x,y)<r}y\right\}.
\]
This nondecreasing function is common to the entire terminal interval
of the orientation. It is left continuous by continuity of measure
from below, and equals $1/2$ on $(0,L)$.

\begin{proposition}[The second price above the pure strip]\label{prop:terminalsecond}
For almost every $T<t<1$, $0<r<1/2$, write
$l=H_i(t)-t$ and $q=q(r)$. On every such slice $P=t$, $B\ge q$,
and separate prices $t,q$ are feasible. If $q\le31/50$ the original
prices must be separate at $t,q$.
If $l<A$, put
\[
 e=A-l,\qquad
 J(t,q,l)=(q-1/2)^2-(l-1/2)^2+3te^2/2.
\]
For a separate menu one must have $J(t,q,l)\le0$.
For a strictly discounted menu with $q\le A$ one must have
$B\le A$ and
\[
 J(t,q,l)\ge e^3+\tfrac32(t-2e)(A-B)^2+2(A-B)^3 .
\]
Thus for almost every such $t$ with $l<A$, the essential range
of $q$ omits the open interval $0<J(t,q,l)<e^3$ in $[1/2,A]$.
\end{proposition}
\begin{proof}
First, almost everywhere
\[
 p\le \max\{x,T,x+y-63/100\}.
\]
Indeed cut the first price to this cap if higher. A new first
singleton sale requires $t>\max(x,T)$ and $t+63/100>x+y$.
The dichotomy of Section~\ref{sec:wider} precludes both a
forward bundle and a first singleton. The cut is strictly profitable
above $A$ as in Proposition~\ref{prop:cliff}. Hence on $y>1/2$,
$u<1/2$ one has $p\le T$. Otherwise either $p=x$, giving
$u\ge y$, or $p\le x+y-63/100$, giving $u\ge63/100$.

For $t>T$, $r<1/2$, the common floor is $h(t)=t+1/2$.
Thus $P=t$ by \eqref{eq:lowbarrier}. At reverse reports with
$y>1/2$ the reverse type $(t,r)$ gets good 2 precisely when
$u<r$, off ties. Indeed in that case $t>p$, and otherwise the
reverse second singleton alone is impossible. This proves $B\ge q$
by discount. Separate prices $t,q$ are feasible because $x>t$
precludes a reverse first singleton, and a reverse bundle at
$x>t$ would require $t+r>S\ge x+y$ and $r>u$.
For this last check when $y\le1/2$, use also that a reverse
bundle would give $t+r>S\ge h(x)=x+1/2$ for almost every
$x>t>T$, impossible. In fact the common floor alone precludes
a reverse bundle at $x>t$. Quadratic maximization shows that
any original separate menu uses $B=q$.

Now suppose the original menu is strictly discounted. Since
$C-t\ge1/2>r$, the lottery test gives $C=t+l$.
If $q\le A$, then $B\le A$. Otherwise lowering $B$ slightly
at fixed $C$ preserves the discount, adds no first item and
adds the second item only above $q$. It is strictly profitable.
Consequently $l<B\le A$ in this case.

Here is an interpolation useful for both comparisons.
Fix $b\ge q$, $b\ge c\ge1/2$, $b\le1$, $0\le z\le1$.
Write $f_{b,c}(y)=(y-c)_+-(y-b)_+$.
Use the utility
\begin{equation}\label{eq:terminalray}
 U_z=(1-z)(y-q)_++z(y-b)_+
           +[x-t+z f_{b,c}(y)]_+ .
\end{equation}
It is the maximum of its no-first-item branch and the branch
$x-t+(1-z)(y-q)_++z(y-c)_+$. This gives a normalized truthful
lottery with marginals in the unit square. It connects the separate
menu at $t,q$ with the menu at $t,b,t+c$.
The utility integral in the horizontal direction has quadratic
coefficient $f_{b,c}(y)^2/2$, since $0<t-zf_{b,c}(y)<1$.
The right edge is affine in $z$. Consequently its revenue satisfies
\begin{align}
 R(U_z)&=(1-z)R(U_0)+z R(U_1)
              +\tfrac12 z(1-z)(2-2b-c)(b-c)^2,\label{eq:terminalquad}
\end{align}
by $3\int_0^1 f_{b,c}(y)^2\,dy-f_{b,c}(1)^2
=(2-2b-c)(b-c)^2$.

Take $b=B,c=l$ at an original strict menu with $q\le A$.
Every interpolation is feasible. Any first award occurs where the
original strict menu gave that item. Any second award below $q$
requires the first-item branch with $y>l$, so the original strict
menu already assigned that item as well. Above $q$ the reverse bidder
cannot get it. The endpoint $z=1$ must maximize the quadratic, hence
\[
 F(t,B,t+l)-F(t,q,t+q)\ge (2-2B-l)(B-l)^2/2 .
\]
At $B=A$ the left side is $J(t,q,l)-e^3/2$ by integration of
$F_C$ from $t+A$ to $t+l$. For smaller $B$ subtract also
$\int_B^A(t+l-v)(2-3v)\,dv=
3(t-e)(A-B)^2/2+(A-B)^3$.
Substitution proves the claimed lower bound on $J$.
For $q\le31/50$, $l\ge63/100$, $t\le1$, $l<A$,
one has $J<0$, excluding every such strict menu.

For the separate case with $l<A$, first suppose $q>l$.
If $q>A$, the following argument still applies.
Raise $B=q$ slightly at fixed $C=t+q$ when $q<A$.
All new first sales require $x$ close to $t$ from below
and $y>q>l$, impossible at reverse pressure by the definition
of $H_i(t)$. This gives a strict gain. For $q\ge A$ instead
lower $C=t+q$ slightly at fixed $B=q$, again expanding first
sales below $t$ only with $y>l$ bounded away from $l$.
Any new second sale at $y<q$ lies at $x$ close to or above $t$,
with $y>1/2$ bounded away from $1/2$. A reverse second award
is impossible there since $t+r<x+y\le S$ and $r<1/2$.
The derivative $F_C$ at separate prices equals
$1-2q-t(2-3q)$, strictly negative for $q<1$, $t<1$,
and also for $q=1$, $t<1$, by its endpoint limit.
Thus $q>l$ is impossible.
For $q\le l$ take $b=A$ and $l<c<A$ in
\eqref{eq:terminalray}. For small positive $z$ a new first
award below $t$ requires $x>t-z(A-c)$ and $y>c$.
Reverse first pressure there is impossible by $H_i(t)<t+c$.
A reverse bundle there is impossible by $t+r<x+y$ for small $z$.
There are no new second sales below $q$.
Thus the derivative at zero, equal by \eqref{eq:terminalquad}
to $J(t,q,c)$, must be nonpositive. Let $c\downarrow l$.
All these comparisons hold simultaneously almost everywhere by
rational choices of the small parameters and Fubini, followed by
the usual repair. This proves the proposition.
\end{proof}

\paragraph{The simultaneous comparison beyond $L$.}
The following strengthens the integral inequality of
Section~\ref{sec:wider}. For any fixed $1/2\le c<A$,
write $d_r=\max(c,q(r))$. For almost every terminal $t$,
\begin{equation}\label{eq:terminalintegral}
 \int_{\{0<r<1/2:\ q(r)\le31/50\}}
      [J(t,q(r),d_r)]_+\,dr
 \ \le\ (2t-15/16)\int_{\{y:P'(t,y)=t\}} f_{A,c}(y)\,dy.
\end{equation}
Here $J(t,q,d)$ denotes the same polynomial with $d$ as its last
argument, independently of the barrier value.
Indeed for $t$ in a compact interior interval, use
\eqref{eq:terminalray} with $b=A$, cutoff $d_r$ and $z=\epsilon$
on just those indicated slices with positive derivative.
Their original menus are separate. On the reverse side use precisely
the suppression from Section~\ref{sec:wider} with $f_{A,c}$,
since $f_{A,d_r}\le f_{A,c}$.
There is no new second sale below $q$, and no reverse second purchase
above $q$. Any new first sale at $x<t$ requires
$x>t-\epsilon f_{A,d_r}(y)$ with $y>d_r\ge1/2$.
For a uniform capacity check restrict initially to
$r<1/2-\eta$, $\epsilon<\eta$, so that a reverse bundle is impossible
by dominance. In the suppression argument the new reverse lottery
rows cannot restore a purchase. Indeed at $t\ge p$ their surcharge
over the corresponding original utilities is at least the suppression
increment, and at $t<p$ no old purchase was possible.
The same dominated convergence and interval differentiation as
before give \eqref{eq:terminalintegral} by letting $\eta\downarrow0$.
This includes positive gains beyond $L$ whenever $q$ stays at
most $31/50$ on a larger interval and the derivative is positive.

\paragraph{A change of menu requires a jump beyond $A$.}
For almost every $t$ with $T<t<1$ and $l=H_i(t)-t<A$,
\begin{equation}\label{eq:separateorjump}
 \text{for almost every }r<1/2,\qquad
 q(r)\le l\quad\text{or}\quad q(r)\ge 2-2l>A.
\end{equation}
The first alternative must use separate prices. In fact its
values of $q$ satisfy $J(t,q,l)\le0$.

To prove this, fix such a regular $t$. When $q\le A$ there can be
only one strict menu, since its bundle price is $t+l$, its first
price is $t$, and $B\le A$ is determined by the upgrade identity
of Section~\ref{sec:allplateau}. If a strict menu occurs on
positive measure with $q\le A$, the preceding proposition and
monotonicity of $q$ force a transition from separate to this fixed
strict menu at some $r_0\in[L,1/2)$. Indeed on $q\le A$ the sign
of $J(t,q,l)$ distinguishes the two, up to null sets.
When $q>A$, separate prices are impossible since $q>l$.
There a strict menu has $B=q$, since otherwise a small price cut
of $B>A$ above $q$ is feasible and profitable. If no strict menu
occurs on $q\le A$ but $A<q<2-2l$ occurs on positive measure,
there is again a transition at $r_0\in[L,1/2)$ from separate to
strict. In either case, the limiting post price $b$ and pre price
$q_-$ satisfy
\[
 q_-\le l,\qquad 0<\Delta=b-l<2-3l.
\]

Apply the simultaneous smoothing of Proposition~\ref{prop:mixjump}
to the \emph{second} rival coordinate, using
$r_\pm=r\pm\epsilon(1-r)$. At a crossing with pre menu separate
and post menu strict, in the mixed forward menu consider the plane
pairing the pre second singleton with the post bundle.
Let $k=t+l-B$ be the actual post upgrade. Subtract
$\delta(x-k)$ from this single plane with $0<\delta<1/2$.
For $x<k$ the changed plane is still dominated by the pairing
with the post second singleton, by $(1/2-\delta)(k-x)$.
For $x>k$ it has only decreased. Where it had strictly won, the
reverse bidder had received nothing at $r_+$, and therefore
nothing at $r_-$ either by monotonicity of the original utility.
Thus every actual change is feasible up to null sets.

At the limiting pair the plane's strict cell is
$k<x<t$, $t+l-x<y<1$, now with $k=t-\Delta$.
There is no right-edge contact. The derivative of revenue in
$\delta$ is therefore
\[
 \int_k^t(x-k)[2-3(t+l-x)]\,dx
   =\tfrac12\Delta^2(2-3l-\Delta)>0 .
\]
One small fixed positive rational increment yields persistent
strict gain for this $t$ throughout a sufficiently small crossing
strip. To handle all $t$, take the first such change with rational
increment achieving at least half the supremum when positive.
This is measurable by finite-plane integration, using
only the actual pre and post prices and the separate-to-strict
test. At each $t$ with such a transition the crossing width
divided by $\epsilon$ tends to $2(1-r_0)>0$, and the conditional
gain has a positive lower bound there up to null sets.
Fatou's lemma thus contradicts the $O(\epsilon^2)$ smoothing cost
if a positive measure of $t$ have either transition. This proves
\eqref{eq:separateorjump}.

\paragraph{The upper alternative is necessary.}
Write $l(t)=H_i(t)-t$ on the terminal interval. If the set
of $t$ with $l(t)<A$ has positive measure then $q>A$ on a set of
positive measure. In fact, for a.e. terminal $t$ with $l(t)<A$,
$q$ must jump from at most $l(t)$ to at least $2-2l(t)$.
Writing
\[
 v=|\{0<r<1/2:q(r)\le A\}|,
\]
one has $L\le v<1/2$ and on these $t$,
\begin{equation}\label{eq:jumpmass}
 v[2t-1-(3t-2)l(t)]+L(3t-2)(l(t)-1/2)
    \le (2t-15/16)(l(t)-1/2).
\end{equation}

To see this, initially allow $v=1/2$. By
\eqref{eq:separateorjump}, on $0<r<v$ the conditional menu
is separate with prices $t,q(r)$, where $q(r)\le l(t)$.
For any compact interval inside $(T,1)$ let $D$ be its measurable
subset of such first coordinates $t$ with $l(t)<A$.
There and on $0<r<v-\eta$, for fixed $0<\eta<L$,
reduce the bundle price only, by $0<\delta<\eta$.
A new first award at $x<t$ requires $x>t-\delta$ and
$y>q(r)-\delta\ge1/2-\delta$. Any new second award
requires $y>q(r)-\delta>r$ and a positive bundle purchase
$x+y>t+q(r)-\delta>t+r$. Thus reverse second demand and
reverse bundle demand are excluded.

Choose any open $O$ containing $D$ with closure in $(T,1)$
and first restrict the forward change to $t$ at distance greater
than $\delta$ from its complement. For the reverse menu at
$(x,y)$ with $x\in O$, $y>1/2-\delta$, increase
$p=P'(x,y)$ to $x+\delta$ when $p<x+\delta$.
Use the joint bundle rise and companion lottery rows of
Section~\ref{sec:wider}.  At adjusted points the old
reverse bundle is impossible on the new award region, and the
companion rows cannot restore a first purchase: for $t\ge p$ they
deduct at least the price rise and for $t<p$ an original first
purchase was impossible. Only removals are possible elsewhere.

The forward restriction disappears pointwise
as $\delta\downarrow0$. The same dominated convergence as in
Section~\ref{sec:wider} bounds the reverse loss divided by
$\delta$ in the limit by
\[
 \int_O(2x-15/16)|\{y>1/2:P'(x,y)=x\}|\,dx .
\]
Outer regularity permits replacing $O$ by $D$ in this bound.
By the density argument used there the section length is at
most $l(x)-1/2$ almost everywhere on $D$.

The forward gain rate is $2t-1-(3t-2)q(r)$ by the
one-sided derivative from the discount side. Letting $\eta$
decrease to zero and differentiating interval integrals gives
\eqref{eq:jumpmass}, since $q=1/2$ below $L$ and $q\le l(t)$
on the rest of the interval. If $v=1/2$, the left side minus
the right side decreases with $l(t)$ and at $l(t)=A$ is
\[
 \frac{1+L(3t-2)-(2t-15/16)}{6}>0 .
\]
Indeed the numerator is decreasing in $t$ and at one is
$L-1/16>0$. This proves the assertion by
\eqref{eq:separateorjump}.

\paragraph{Suppressing first awards at a jump of $q$.}
Suppose the set of terminal $t$ with $l=H_i(t)-t<A$ has positive
measure, and $q>A$ occurs on positive measure in $0<r<1/2$.
Put
\[
 r_0=\inf\{r\in(0,1/2):q(r)>A\},\qquad b_+=q(r_0+).
\]
Then $L\le r_0<1/2$ and $b_+>A$ by \eqref{eq:separateorjump}.
The following bound uses the whole interval below $r_0$:
\begin{equation}\label{eq:tiltjump}
 \frac{Lt}{2}+(r_0-L)[2t-1-(3t-2)l]
 \le \frac{3t-2}{2}
       \int_{1/2}^{l}(S(t,y)-P'(t,y)+r_0)\,dy
 \le \frac{3t-2}{2}(l-1/2)(1+r_0)
\end{equation}
for almost every terminal $t$ with $l<A$, where $P'$ denotes the
reverse first price $p$.
In particular
\[
 r_0\le 1/3-2L/3<0.204.
\]

Indeed, for almost every $t>T$ and $r>r_0$, including $r\ge1/2$,
one has $B_i(t,r)\ge b_+$. To see this, choose reports with
$y$ approaching $b_+$, $p\le T$ and $u<r$ by using the definition
of $q$ along a countable sequence decreasing to $r_0$.
The reverse bidder obtains item 2, whether as a singleton or in
the bundle, since $t>p$ and $r>u$. This proves the bound.

In a compact interval $I\subset(T,1)$ let $D$ be the subset where $l<A$.
As for \eqref{eq:jumpmass}, take an open cover $O$ of $D$ with closure in $(T,1)$, first restricting the forward change to points of $D$ at distance greater than $\delta$ from the complement of $O$. Lower the bundle price by
$\delta$ in the separate forward menus with $l<A$, $0<r<r_0$,
$P=t$, $B=q(r)$. This gains at rate
$2t-1-(3t-2)q(r)$ per slice. A newly assigned second good requires
$x>t-\delta$, $y>1/2-\delta$ and $x+y>t+1/2-\delta$,
so no reverse second award is possible for small $\delta$.
A new first sale below $t$ has $t-\delta<x<t$ and $y>1/2$.
Suppress the corresponding reverse first awards for
$x\in O$, $y>1/2$, $p<x+\delta$.
Write $h=x+\delta-p>0$. On $y\ge b_+$ use the joint increase with
companion rows in Section~\ref{sec:wider}, with $u\ge y-\delta>r_0$.
On $y<b_+$, raise $p$ alone by $h$, retain the old bundle and
second singleton, and also offer
\[
 (1,\alpha)\quad\text{at }p+\alpha u,
 \qquad \alpha=h/(u-r_0).
\]
Here $u\ge y-\delta$ by dominance, so $0<\alpha<1$ uniformly
for small $\delta$. For $r<r_0$ the lottery is dominated by
the raised first singleton. For $r\ge u$ it is dominated by
the old bundle. In between, the old first utility changes by
$-\alpha(u-r)$ when this lottery wins.

In particular for $r<r_0$ the reverse bidder cannot buy if
$t<p+h$. Elsewhere a new fractional second award requires
$r_0<r<u$ and $t>p\ge x>T$. The original reverse choice was the
first singleton. Hence the forward type could not have had a
bundle, and it could not have a second singleton either since
$y<b_+\le B_i(t,r)$. No new first award is made in the reverse
menu, and an old first singleton cannot switch to a full second
award since it required $r<u\le D'$. This proves feasibility.

The reverse utility deficit lies in $[0,h]$. Only $p=x$ at
$x\in O$ contributes to the limiting loss divided by $\delta$.
On $y<b_+$ the pointwise normalized deficit on the first singleton
region is one for $r<r_0$, and $(u-r)/(u-r_0)$ for $r_0<r<u$,
and zero outside that region, up to ties on the square and upper
edges. When $u=1$ the deficit at $r=1$ is zero as well.
The loss rate is therefore $(3x-2)(u+r_0)/2$ by integration.
Bounded convergence, outer regularity to shrink the cover as above, and differentiation of interval integrals
give \eqref{eq:tiltjump} since at a point with $l<A$ the set
$p=x$ has $y\le l$ up to null sets by Section~\ref{sec:barrier}.
Thus the $y\ge b_+$ fallback has no limiting cost there.
Use $q(r)=1/2$ up to $L$ and $q(r)\le l$ up to $r_0$
for the forward lower bound.
Replacing $l$ by $A$ weakens the bound, and then replacing $t$
by 1 weakens it further since $t/(3t-2)$ decreases.
Rearrangement gives the asserted bound on $r_0$.

In fact, let $H_j(t)$ be the untruncated barrier for the opposite
bidder in the same physical item order. Almost everywhere on the
indicated set $l<A$,
\begin{equation}\label{eq:oppositetilt}
 H_j(t)-t\ \ge\ \frac{6Lt}{3t-2}-L\ >\ 5L>0.976,
 \qquad t\ge \frac{2(1+L)}{3(1-L)} > 0.99.
\end{equation}
Indeed, in the first integral of \eqref{eq:tiltjump} the upper
bound on $u$ need only hold on $P'(t,y)=t$, since this is where
the actual limiting losses occur. There, whenever $u>y$,
the lottery test gives $H_j(t)\ge t+u$. Thus the rightmost bound
in \eqref{eq:tiltjump} holds with $1$ replaced by
$M=\min(1,\max(A,H_j(t)-t))$. Using $l\le A$ gives
\[
  Lt/2+(r_0-L)/3 \le (3t-2)(M+r_0)/12 .
\]
As $r_0\ge L$ this gives $M\ge 6Lt/(3t-2)-L$.
The stated inequalities follow since $M\le1$.
In particular the opposite pure menu cannot be strictly discounted,
by the rectangular comparison of Section~\ref{sec:wider}.
\paragraph{A contradiction from reverse conditional revenue.}
Conditional revenue at the optimum is nonincreasing in either
coordinate of the rival, up to null sets. Indeed for either item
the rival's winning set expands as that coordinate increases,
by discount. A menu at a later report could therefore be copied
at an earlier one. If the comparison failed on positive measure
one could fix the later coordinate by Fubini and make profitable
copies on positive measure, using the simultaneous repair.

Suppose $l(t)<A$ on a positive measure set in the terminal interval.
We have proved that $q$ has the jump used in \eqref{eq:tiltjump}
and $t>99/100$ there. Fix almost any such $t$.
In the reverse menu against $(t,y')$, for almost every $y'>A$
one has $p>t$ by the density implication $p=t\Rightarrow
y'\le l(t)$. Thus $S-p\le y'$ by the lottery test, giving
$S\le1+y'$. Both singletons cost at least $A$.
At fixed $S$ increasing the two singleton prices to one
weakly decreases revenue by the price derivatives, staying
within discounted prices since $S\ge t+y'>1$.
Hence conditional revenue is at least
\[
 F(1,1,S)=S(2-S)^2/2\ \ge\ (1+y')(1-y')^2/2.
\]
Let $y'\downarrow A$ through regular values in the ordered-pair
comparison. At almost every $1/2<y<A$ the reverse revenue must
therefore be at least $5/54$.

At such a $y$ with $p=t$, if $u=S-p\ge91/100$, decreasing
the second price to $u$ at fixed bundle price can only increase
revenue. But even the resulting separate revenue satisfies
\[
 t(1-t)+u(1-u)\le .0099+.0819<5/54.
\]
Thus $u<91/100$ almost everywhere on the relevant equality set.
Using this bound instead of $M$ in the proof of
\eqref{eq:oppositetilt} contradicts the required lower bound
$6Lt/(3t-2)-L>5L$. This proves the exclusion.
\paragraph{Continuing past $A$.}
Once $l(t)=H_i(t)-t\ge A$ is known almost everywhere on the
terminal interval, in fact
\begin{equation}\label{eq:pressureboost}
                         l(t)>27/40
\end{equation}
almost everywhere there.
Fix $t$ with $A\le l(t)\le27/40$. Whenever $q(r)\le l(t)$
the original menu must be separate. Indeed a strict menu would
have $C=t+l(t)$ by the lottery test, and $B>l(t)\ge A$
could be cut slightly at fixed $C$ without crossing $q(r)$.
On this set of $t$ the reverse loss rate has the following
useful upper bound at almost every $y$ with $p=P'(t,y)=t$:
\[
                         u\le 114/125+1-t .
\]
To see this, for almost every $y'>l(t)$ one has $P'(t,y')>t$
by the density argument, so the lottery test gives
$S(t,y')\le1+y'$. The revenue there is at least
$(1+y')(1-y')^2/2$, by raising both singleton prices to one
at fixed bundle price and using the signs above $A$.
Reverse conditional revenue is nonincreasing in the second
opponent coordinate, since both competing awards are nondecreasing
in that coordinate by discount. Hence at the points in question
revenue is at least $(1+l(t))(1-l(t))^2/2>11/125$.
For $u\ge A$ it is at most $t(1-t)+u(1-u)$, by lowering
the second price to $u$ at fixed bundle price.
Bounding this above by $1-t+1-u$ gives the assertion.
For $u<A$ it is immediate.

For each rational $a\in[A,27/40]$ write
$v_a=|\{0<r<1/2:q(r)\le a\}|$. At almost every $t$ in
the indicated set with $l(t)\ge a$, lower the bundle price in
the separate menus for $r<v_a$. If $v_a<1/2$, use the reverse
lottery of \eqref{eq:tiltjump} with onset $v_a$ on $1/2<y<a$,
and the joint increase with companion rows for $y\ge a$.
This is feasible since $q(r)>a$ on $v_a<r<1/2$ forces
$B_i(t',r')\ge a$ at almost every $t'>T$, $r'>v_a$, by exactly
the same reverse pressure comparison as at $r_0$.
If $v_a=1/2$, use just the joint increase on all $y>1/2$,
trimming the forward interval as in \eqref{eq:jumpmass}.
The same interval differentiation as before gives, writing
$z=27/40$ and $v=v_a$,
\[
 \begin{aligned} &Lt/2+(v-L)[2t-1-(3t-2)z]\\&\qquad\le
 \begin{cases}
 (3t-2)(z-1/2)(114/125+1-t+v)/2
     +(2t-15/16)(l(t)-a),&v<1/2,\\
 (2t-15/16)(z-1/2),&v=1/2 .
 \end{cases}\end{aligned}
\]
All these comparisons hold off a common null set by countability.
The second line is impossible by checking the two affine endpoint
inequalities at $5/6,1$. In the first line the coefficient of
$v$ on the left strictly exceeds that on the right, so one may
replace $v$ by $L$. Now take $a\uparrow l(t)$, or $a=A$ if
$l(t)=A$. This would give
\[
 L[1+2(1-t)]\le\frac{Lt}{3t-2}
     \le \frac7{40}(114/125+1-t+L),
\]
impossible since $L>39/200$. This proves \eqref{eq:pressureboost}.
\paragraph{Consequences for the switch.}
Put $z_0=27/40$. The bound $63/100$ can now be replaced by $z_0$
in the price cap and atom argument of Section~\ref{sec:wider}. Indeed,
\[
 p(x,y)\le\max\{x,T,x+y-z_0\}
 \qquad\text{almost everywhere}.
\]
If not, cutting $p$ towards this maximum only adds first singletons
at $t>\max(x,T)$ with $t+z_0>x+y$. A forward bundle at such a
report would require $k_i<x<t$, hence $C_i\ge H_i(t)$,
which is impossible. Forward first singletons are excluded by
dominance. The cut is profitable as in Section~\ref{sec:cliff}.
In particular $p=x$ above $T$ for $y<z_0$. At the limiting pure
prices $(T,b,T+l_-)$ from the left put $k_-=T+l_--b$.
For $x<T$, $x>k_-$ and $T+l_-<x+y<T+z_0$, the same cap is $T$.
On approaching $T$ from below along a regular sequence of pure
menus, all sufficiently late menus sell the bundle at these types.
Compatibility implies $p\ge T$ almost everywhere there, proving
equality. Writing $a_0=\min(z_0,1-b+l_-)$, integration over
$x+y=T+s$, $l_-<s<a_0$, gives in particular
\[
 \int_{\{p=T\}}(S-p)\,dx\,dy
 \ \ge\ (b-l_-)(a_0^2-l_-^2)/2.
\]
Here the length in $x$ is $b-l_-$ throughout this smaller band,
and $S-p\ge s$ by dominance.

For $r<1/2$ each strict terminal menu has $C=t+l(t)$
and $B>l(t)\ge A$. It must have $B=q(r)$, since a small cut
above $q(r)$ adds only uncontested second singletons and is
profitable. If $q(r)>l(t)$ separate pricing is impossible
by the lottery test $H_i(t)\ge C$ at a separate menu.
Thus throughout this strip the full triple is
\[
     (P,B,C)=(t,q(r),t+\min(q(r),l(t))) .
\]
This conclusion includes equality of the last two thresholds.
\subsubsection{A pair of reciprocal price bounds}
\label{sec:recipcaps}
Assume the hypotheses of Theorem~\ref{thm:triples} and $m=1/2$.
No switch assumption is needed here. Use $P,B,C$ for the forward
prices against $(t,r)$ and $p,D,S$ for the reverse prices against
$(x,y)$.
\begin{proposition}[Reciprocal price bounds]\label{prop:recipcaps}
For either bidder and either item order, almost everywhere,
\[
  B\le A+(r-L)_+,
  \qquad
  y>A\quad\Longrightarrow\quad
  S-p\ge L+y-A.
\]
Consequently the inverse price $q(r)$ of
Section~\ref{sec:terminalsecond} satisfies $q(r)\le A+(r-L)_+$
for $0<r<1/2$.
\end{proposition}
\begin{proof}
Impose both inequalities simultaneously. Cut $B$ to the first
cap when higher. On $y>A$ cut $p$ to
$S-(L+y-A)$ when higher. Both caps are at least $A$,
since $S\ge y+L$ by Theorem~\ref{thm:globalstep}.
The forward second cap is above $r$ and the reverse first cap
is at least $x+A-L$ by $S\ge x+y$. In particular singleton
dominance is preserved. These cuts can introduce premiums but
cannot create any new bundle sales.

A new forward second singleton requires
$y>A+(r-L)_+$, so the reverse bundle's new upgrade price over
the first singleton exceeds $r$. A reverse second singleton is
impossible by dominance. A new reverse first singleton requires
\[
 t>S-(L+y-A)\ge x+A-L .
\]
The forward buyer cannot get a first singleton. Its new
upgrade over item two is at least
\[
 C-\min\{B,A+(r-L)_+\}
 \ \ge\ t+\max(r,L)-A-(r-L)_+
 \ =\ t+L-A>x,
\]
using $C\ge t+r$ and $C\ge P+L\ge t+L$ by Theorem~\ref{thm:globalstep} and dominance, also when $t\le A$.
This rules out the last conflict. All purchases here can be
examined away from ties and the simultaneous repair then applies.

Every nontrivial cut is strictly profitable by the singleton
derivative above $A$, also when crossing into a premium by
\eqref{eq:cutpremium} with any fixed positive lower bound below $L$.
The original upgrades are at least $L$, and these grow along
their respective cuts. Optimality gives both assertions.
The bound for $q$ follows directly from the second one by taking
the essential supremum over $S-p<r$.
\end{proof}
\subsubsection{A quantitative restriction on the inverse terminal price}
\label{sec:inverse-terminal}
Assume the hypotheses and orientation of
Proposition~\ref{prop:terminalsecond}, taking a nonempty terminal
interval $(T,1)$. For $1/2<y<1$ define
\[
 k(y)=|\{0<r<1/2:q(r)<y\}|.
\]
Then, for all $y$ in some right neighborhood of $1/2$,
\begin{equation}\label{eq:inverse-tail}
 (b_*-y)\,k(y)\,[2-3G(k(y))+3k(y)]
 \ \le\ 2(1-T)(y-1/2).
\end{equation}
In particular
\[
 \limsup_{y\downarrow1/2}\frac{k(y)-L}{y-1/2}
 \le \frac{2(1-T)}{3(b_*-1/2)L(1-3L/2)}.
\]

Indeed, in the forward menus the second singleton prices are
bounded uniformly away from $1/2$ outside the terminal separate
slices at $r<1/2$. This follows on $t\le A$ from
Theorem~\ref{thm:boundary}. On $t>A$ use
\eqref{eq:onsetstrict}, \eqref{eq:onsetstrip} and the eventual
pure-slice conclusion of Theorem~\ref{thm:triples} for any
contradictory sequence. Hence on taking $y>1/2$ close enough to
$1/2$, the set $\{(t,r):B(t,r)<y\}$ agrees up to null sets with
\[
           T<t<1,\qquad 0<r<k(y).
\]
Here monotonicity of $q$ and Proposition~\ref{prop:terminalsecond}
give the interval description. Moreover $k(y)\downarrow L$ as
$y\downarrow1/2$: $q=1/2$ below $L$ and equality on a set of
positive length above $L$ would realize $B=1/2$ on a set of
positive measure of active menus, contrary to
Theorem~\ref{thm:triples}.

Consider the reverse menu facing $(x,y)$ with $0<x<b_*-y$.
The forward bidder can take only the second good, precisely on
the rectangle above, since $x<1/2$ and $x+y<b_*$. Thus the
reverse problem is the one-contested-good problem of
Section~\ref{sec:purestrip}, with the second good contested.
Its prices in order $Y,X,XY$ are exactly
\[
             A,\quad G(k(y))-k(y),\quad G(k(y)).
\]
To verify this directly, the price of $Y$ must be $A$ by the
same first price variation as on the pure strip, and the price
of $X$ is at most $A$ by the safe price cut. If $j$ denotes the
upgrade cost of $Y$ over $X$, then $j\ge k(y)$ is necessary:
on $t>T>A$, $r>j$ the reverse menu would give the bundle.
It also suffices. At fixed $j\in[k(y),A]$ the maximizer over
bundle prices is $G(j)$, since $G(j)-j\le A$ there and the
derivative is $2(G(j)-C)$. Along this curve the derivative in
$j$ is $-j[2-3G(j)+3j]$, strictly negative for $L<j\le A$.
This proves the assertion.

Fix $y_0$ in the stated neighborhood. If $k(y_0)=L$ there is
nothing to prove. Otherwise choose $L<v<k(y_0)$.
For $T<t<1$ and $v<r<k(y_0)$ increase the second separate
price to $y_0$. This only removes awards. In the reverse region
$1/2<y<y_0$, $0<x<b_*-y$, use the same price formula with
$k_1(y)=\min(k(y),v)$ replacing $k(y)$. This is feasible since
the forward pressure rectangle is now shortened exactly to
$k_1(y)$. All comparisons are measurable and the simultaneous
repair handles null sets. Integrating the gain on reverse menus
and the cost on forward menus gives
\[
 \int_{1/2}^{y_0}(b_*-y)
    \int_{k_1(y)}^{k(y)} s[2-3G(s)+3s] \,ds\,dy
 \ \le\
 \int_{1/2}^{y_0}2(1-T)(y-1/2)[k(y)-k_1(y)]\,dy .
\]
The right side follows by integrating the separate revenue
derivative between $q(r)$ and $y_0$ and reversing the order.
The integral of $k-k_1$ is positive by left continuity of
$k$ (continuity of measure from below). Divide by it, bound
$b_*-y$ below and $y-1/2$ above by their endpoint values,
and let $v\uparrow k(y_0)$. This yields \eqref{eq:inverse-tail}.
Expansion at $L$ gives the claimed upper limit.
\subsubsection{Full barriers and prices when the second value is high}
\label{sec:entirebarrier}
Write $l_i(t)=H_i(t)-t$, using the untruncated barriers for
both bidders in the same physical order. Use $j$ for the other
bidder and $p,D,S$ for its prices against $(x,y)$, $u=S-p$.
Under the discounted, dominant hypotheses, almost everywhere on
$t>A$,
\begin{equation}\label{eq:fullswitch}
 P_i(t,r)=t\quad\Longleftrightarrow\quad r<l_j(t).
\end{equation}
Moreover for $l_i(t)\ge A$ and $r<l_j(t)$, put
\[
 b(t,r)=\max\big\{1/2,r,
     \operatorname*{ess\,sup}_{u(x,y)<r,\ S(x,y)<t+r}y\big\}.
\]
Then the remaining prices are determined by
\begin{equation}\label{eq:entirebarrier}
 B_i(t,r)=b(t,r),\qquad
 C_i(t,r)=t+\min\big\{b(t,r),\max\{r,l_i(t)\}\big\}.
\end{equation}
The essential supremum means area in $(x,y)$, with zero
for a null set.

For \eqref{eq:fullswitch} the forward implication follows by
the density argument in Section~\ref{sec:barrier}; the graph
$r=l_j(t)$ is null. In the other direction, if $r<l_j(t)$
choose a sequence $a_n<t$ tending to $t$ and $s_n>r$ with
$P_i(a_n,s_n)<t$, using regular sections in the definition of
$H_j(t)$. Every $x>t$ then receives the first item in each of
these menus by discount. For almost every $(x,y)$ with $x>t$,
the reverse menu cannot give the first item to $(t,r)$.
Indeed $p\ge x>t$, and a strict bundle award would require
$t>S-D$ and $t+r>S$, which would still force a first award
at $(a_n,s_n)$ for all large $n$. Ties may be discarded by
Fubini. Consequently if $P_i(t,r)>t$, a small cut can only
introduce first singleton awards at $x>t$, and is strictly
profitable by the price derivative above $A$, also from the
premium side if necessary. The usual rational choices and repair
prove \eqref{eq:fullswitch}.

Now the reverse bidder gets good $Y$ whenever $u<r$ and
$S<t+r$. By discount and dominance this gives $B_i\ge b$,
using the established $1/2$ minimum. Conversely separate prices
$t,b$ are feasible: $x>t$ precludes any competing first award
by the preceding argument, and $y>b$ excludes both a reverse
second singleton by dominance and a reverse bundle by definition.
Hence a separate optimal menu has $B_i=b$ by quadratic
maximization. In a strict menu $C_i-B_i<t$, so $C_i\ge H_i(t)$
by the definition of $H_i$. In fact
$C_i=t+\max\{r,l_i(t)\}$, since $C_i>t+r$ forces
$C_i\le H_i(t)$ by the lottery test.
Thus $B_i>\max\{r,l_i(t)\}\ge A$.
If $B_i>b$, cutting it a little at fixed bundle price is
profitable and safe: first demand shrinks, and new second
awards require $y>b$. Finally a separate menu cannot have
$b>\max\{r,l_i(t)\}$, again by the lottery test.
This proves \eqref{eq:entirebarrier}.

On a terminal interval $(T,1)$ with
$g=\operatorname*{ess\,inf}_{a>T}l_i(a)\ge A$, the formula for
$b$ on $r<g$ simplifies to
\[
 b(t,r)=\max\{1/2,r,
                \operatorname*{ess\,sup}_{u(x,y)<r}y\}.
\]
Indeed $p\le\max\{x,T,x+y-g\}$ by the same first-price cut
as in Proposition~\ref{prop:terminalsecond}: a new reverse first
award would have $t>\max(x,T)$ and $t+g>x+y$, excluding both
a forward first singleton and any bundle with $C_i-B_i<t$.
If $u<r<g$ and $y>r$, then $p>T$ is impossible, since
$p=x$ gives $u\ge y$ and $p\le x+y-g$ gives $u\ge g$.
Thus $S=p+u<t+r$, as claimed.
\subsubsection{An exact price curve at the first increase of the second price}
\label{sec:exactcurve}
We use the orientation carrying the active sequence of
Theorem~\ref{thm:boundary}. Put $b_*=A+L$ as before, and use
$k(y)$ from Section~\ref{sec:inverse-terminal}. In particular
$k(y)>L$ for all $y>1/2$ sufficiently close to $1/2$.
Indeed the regular active sequence with second prices tending
to $1/2$ is eventually terminal by the last assertion of
Theorem~\ref{thm:triples} and Section~\ref{sec:separatetail}.
It has $r>L$, so $q(L+)=1/2$.
Write $d(v)=A+v-G(v)$, where $G(v)=5/6+3v^2/4$.
\begin{theorem}[The terminal second price near $L$]\label{thm:exactcurve}
Under the hypotheses of Theorem~\ref{thm:jointT},
for some $\epsilon>0$ the terminal second price on $L<r<L+\epsilon$
in the selected orientation must be
\[
 q(r)=\frac{(1-T)+3r\,d(r)[G(r)+d(r)/2]}
               {2(1-T)+3r\,d(r)} .
\]
The menu there is separate. The inverse $k$ has right derivative
\[
 k'(1/2+)=\frac{2(1-T)}{3(b_*-1/2)L(1-3L/2)}
\]
where $k(1/2)$ is defined by right continuity.
\end{theorem}
The proof needs the reverse prices also over a strip just above
the line $x+y=b_*$. The estimate using only the strip below that
line does not give the formula.

\paragraph{A strictly higher floor away from the initial endpoint.}
Assume a terminal interval $(T,1)$ as in
Section~\ref{sec:wider} in the orientation carrying the active sequence of
Theorem~\ref{thm:boundary}. For the corresponding
common floor, for every $\eta>0$,
\[
 \operatorname*{ess\,inf}_{A+\eta<t<1}\big(h(t)-t\big)>L.
\]
It suffices to consider $A+\eta<T$, as on the terminal interval
the difference is $1/2$.

Indeed fix $1/2<y_0<3/5$. The active sequence can be
taken at $t>T$ and $r>L$ by the eventual pure-menu conclusion
of Theorem~\ref{thm:triples} and Section~\ref{sec:separatetail}.
Since $B\ge q(r)$ on these regular slices, there is $v>L$
with $q(v)<y_0$. Thus for almost every $t>T$, $0<r<v$,
the forward second price is less than $y_0$ by
Proposition~\ref{prop:terminalsecond}.
Thus $u=S-p\ge v$ a.e. wherever $p<1$ and $y>y_0$,
since otherwise the reverse bidder would get the bundle at
$t>\max(T,p)$, $u<r<v$, contradicting a positive forward
second singleton.

Suppose a sequence of regular $t\in(A+\eta,T)$ has
$h(t)-t\to L$. Write $l_t=h(t)-t$, and choose right continuity
points. Use the upward step variation of Section~\ref{sec:highfoc}
with height $h(t)+\delta$, with $\delta>0$ tending to zero
along the sequence. On the region of intermediate levels
$(a,s)$, $l_s=s-a\in[L,l_t+\delta]$ and
$a\in[t,t+l_t-L+\delta]$. In particular $a$ stays below one
by a fixed margin. For $l_a=h(a)-a<1/2$ let $B_a$ be the pure
second price at $a$. Uniformly up to null sets $B_a\to A$ by
\eqref{eq:highfoc} and $B_a\le A$, since
$1-2B+3(B-L)^2/2$ is strictly positive on $[1/2,A)$.
Write $k_a=h(a)-B_a$.

Raise the bundle price and the second price jointly as before
and use the same reverse cuts on all second coordinates.
For $r<l_a$ the first price is $a$, the bundle price is $h(a)$
and the second price equals $B_a+o(1)$ uniformly. Indeed the
upgrade identity gives this for the second price truncated at $A$,
and Proposition~\ref{prop:recipcaps} bounds the excess by
$(l_a-L)_+$. These second prices stay below one. The additional
reports $l_a<r<l_s$ have width at most $\delta$, and the
changes there obey the same cap. Thus the forward revenue rate
per $da\,ds$ is
\[
 l_s[1-2B_a+3(B_a-l_a)^2/2-(3a-2)(a-k_a)]+o(1)
 =-l_s(3a-2)(a-k_a)+o(1).
\]
As before the reverse cut contributes at least
$l_s(3a-2)(a-k_a)$ on $k_a<x<a$, $y=s-x$.
For $y_0<y<3/5$ this interval contains the entire indicated
range of $y$, since $B_a\to A$. Here $p\le\max(A,x,s-L)<1$
for late terms and so $S-a\ge S-p\ge v$ whenever the cut
crosses $a$. Taking $v<1/2$, equation~\eqref{eq:cutpremium}
gives a further contribution of at least
\[
 (3/5-y_0)(3a-2)(v-l_s)
\]
per $da\,ds$. This stays uniformly positive, contradicting
optimality because the changed region has positive area by
right continuity.

For the other physical item the initial endpoint instead satisfies
$h_Y(A+)>A+L$. Otherwise take regular $y\downarrow A$ with
$h_Y(y)-y\to L$. The reverse pure menus against $(x,y)$,
$0<x<L$, in order $Y,X$, have first price $y$ and bundle
price $S=h_Y(y)$ by the barrier formula, for late terms.
Their second price $p\le A$ tends to $A$ by
\eqref{eq:highfoc} as before. But then $S-p\to L$, contradicting
$S-p\ge v$ on these same slices by the initial observation.
\paragraph{A gap on both sides of the first reserve.}
There is a $\gamma>0$ such that almost everywhere
\begin{equation}\label{eq:reservecollar}
 t>A-\gamma\quad\Longrightarrow\quad C_i(t,r)>b_*+\gamma .
\end{equation}
If this failed we could take a sequence of regular forward
menus with $\liminf t_n\ge A$ and $C_n\to b_*$.
Then $P_n,B_n\to A$. In fact both upgrades are at least $L$,
giving limiting upper bounds $A$ for both prices. The no-sale
area inequality
$C_n^2\ge(C_n-B_n)^2+(C_n-P_n)^2+2/3$ forces both limits to be
$A$. Thus $t_n\to A$, $C_n-B_n\to L$. On $x>L$, $x+y>b_*$
the forward bidder receives the first item in every sufficiently
late menu. Compatibility on this countable sequence forces
$p(x,y)\ge A$ almost everywhere there.

Choose a nondegenerate closed interval of $y$ just above $1/2$
on which $B_i(t,r)<y$ precisely when $t>T$, $0<r<k(y)$, and
$L<v\le k(y)\le w<1/2$ for fixed $v,w$.
Section~\ref{sec:inverse-terminal} and monotonicity give such
an interval. On the strip $b_*<x+y<b_*+\delta$ with these $y$,
we have $L<x<1/2$ for small $\delta$. The upper bound for $p$
gives $p\le A+\delta<T$. Thus $u=S-p\ge k(y)$, since
$u<r<k(y)$, $t>T$ would otherwise force a reverse second award.

Raise the forward bundle price everywhere to at least $b_*+\delta$,
keeping singletons fixed. This only removes allocations, since
only a winning bundle could be displaced. The cost is $o(\delta)$
by bounded convergence in the utility formula. Indeed the only
fixed menus with a nonzero change for arbitrarily small $\delta$
have $C=b_*$ and thus $P=B=A$, where $F_C=0$.
On the indicated strip change the reverse menu in physical order to
$(G(k)-k,A,G(k))$, where $k=k(y)$. Only second-item competition
remains, since $x<1/2$ and the forward bundle price now exceeds
$x+y$. A positive second singleton option for the forward buyer
requires $t>T$, $r<k$. The new reverse menu never awards the
second item there.

This gives a uniform strictly positive conditional gain.
Write $V_0(j)=F(G(j)-j,A,G(j))$. For $k\le u\le A$ maximize
the old revenue first over $D$ at fixed $p,S$ by using $D=A$.
Then the conditional quadratic gives
\[
 F(p,D,S)\le V_0(u)-(p+u-G(u))^2
       \le V_0(k)-d(v)^2.
\]
Indeed $V_0$ decreases and $d$ increases on $[L,A]$.
For $u>A$ lowering $D$ to $u$ gives separate revenue at most
$4/9<V_0(A)$ since $p\ge A$. Hence the gain on a strip of
area proportional to $\delta$ contradicts optimality.
This proves \eqref{eq:reservecollar}.

In particular $h_X(A+)>b_*$. Otherwise along regular $t\downarrow A$
with $h_X(t)\to b_*$ the pure forward menu would have $C=h_X(t)$,
contradicting \eqref{eq:reservecollar}. Together with the result away
from the endpoint we have a uniform $\rho>0$ such that
$h_X(a)\ge a+L+\rho$ almost everywhere on $a>A$. By monotonicity
the same bound holds at all interior $a$ by approaching from below.
Consequently
\begin{equation}\label{eq:bettercap}
 p(x,y)\le\max\{A,x,x+y-L-\rho\}
\end{equation}
by \eqref{eq:priceupper}.

\paragraph{The reverse conditional maximization.}
Fix $0<\delta<\min(\rho,\gamma,1-b_*)$ small, and take $y$ in
a sufficiently short interval $(1/2,y_1)$.
For $s=x+y\ge b_*+\delta$, \eqref{eq:bettercap} and $S\ge s$
give $S-p\ge\min\{L+\delta,y,L+\rho\}$, strictly above
$k(y_1)$ after shrinking the interval. For $s<b_*+\delta$ we
have $x<1/2$, $p\le A$. We may and do also take
$\delta<h_Y(A+)-b_*$, so $D\le A$ by the cap for the other
physical item. The forward buyer cannot have a positive first
singleton option. The reverse upgrade $u$ must be at least $k(y)$
by the pressure argument above. In particular $k(y)\le u\le A$.

For any $L\le v\le k(y_1)$ and $s<b_*+\delta$ put
\[
 S_v=\max(s,G(v)),\qquad p_v=\min(A,S_v-v),\qquad D_v=A .
\]
These menus have $S_v\ge s$, and are legal discounted menus.
Choose $y_1$ close enough to $1/2$ that $A+k(y_1)<b_*+\delta$
and $p_v>A-\gamma$ uniformly. A reverse first singleton cannot
conflict with a forward bundle, since it requires
$t>p_v>A-\gamma$ and \eqref{eq:reservecollar} applies.
A reverse second singleton requires $r>A$, with $t$ potentially
small. To exclude a forward bundle in that case, note that
$h_Y(r)\ge h_Y(A+)>b_*+\delta$ for almost every $r>A$.
A reverse bundle requires $t+r>S_v\ge s$, precluding a forward
bundle by dominance. The only remaining restriction is competition
with a forward second singleton, respected whenever that singleton
requires $r<v$.

The original triple agrees almost everywhere with these prices
at $v=k(y)$. First maximize revenue in $D$ at $A$, keeping $S,p$
fixed. This upper bound uses only $u\le A$.
At fixed $u\in[\max(k(y),s-A),A]$ the optimum over $S\ge s$ is
at $S=\max(s,G(u))$ by the conditional quadratic. The maximizing
value is
\[
 V_0(u)-(s-G(u))_+^2 .
\]
This is strictly decreasing in the interior of the interval.
On $s\le G(u)$ use $V_0'(u)=-3u\,d(u)$, and on $s>G(u)$
the derivative is $-3u(A+u-s)$ by the first-price derivative
at fixed $S=s$. Taking the lower endpoint gives the stated menu,
which is feasible by the preceding paragraph. Measurable replacement
on any positive-measure failure set would improve revenue.

\paragraph{Varying the two inverse schedules.}
Let $v(y)$ be any nondecreasing measurable replacement for $k(y)$
on $(1/2,y_1)$ with values in $[L,k(y_1)]$. Use the inverse price
in the forward separate menus for $t>T$, $L<r<k(y_1)$:
\[
 \widetilde q(r)=1/2+
 \big|\{y\in(1/2,y_1):v(y)\le r\}\big| .
\]
Thus $\widetilde q(r)<y$ exactly when $r<v(y)$ up to a null set
of pairs. Indeed at every continuity point of $v$ the two
strict inequalities $r<v(y)$ and $r>v(y)$ give the required
comparisons, and the equality graph is null. The old inverse
recovers $q$ almost everywhere by the same sublevel relation.
Use the reverse menus above at $v=v(y)$ on $s<b_*+\delta$.
All other menus are retained. The new forward first sales are
unchanged and any expansion of forward second sales has
$1/2<y<y_1$, $r<v(y)$. Outside the changed reverse region the
upgrade is too high for any conflict and the second singleton
is impossible there since $r<1/2$. Inside that region the previous
capacity check applies, including against unchanged forward slices.
As usual, the repair gives all pointwise conditions.

For each $y$ the reverse loss rate with respect to the scalar $v$,
integrated in $x$, is
\begin{align*}
 W(y,v)&=3v\left[(G(v)-y)d(v)
       +\int_{G(v)}^{A+v}(A+v-s)\,ds\right]\\
       &=3v\,d(v)\left[G(v)-y+d(v)/2\right].
\end{align*}
Indeed the conditional revenue has the first derivative formula on
$s<G(v)$ and the second on $G(v)<s<A+v$. It is constant in $v$
when $s>A+v$. The pieces join
continuously, so no moving boundary term is omitted.
The forward gain rate is $2(1-T)(y-1/2)$, by writing the
separate revenue as a constant minus $(q(r)-1/2)^2$ and using
Fubini on its sublevels. The exact total gain is therefore
\[
 \int_{1/2}^{y_1}\int_{k(y)}^{v(y)}
       [2(1-T)(y-1/2)-W(y,w)]\,dw\,dy .
\]

The function $W$ vanishes at $v=L$ and
$W_v(1/2,L)=3L(1-3L/2)(b_*-1/2)>0$.
The equation $W(y,w)=2(1-T)(y-1/2)$ has a unique local
continuously differentiable root $w=w(y)$ with $w(1/2)=L$.
It increases strictly because $W_y=-3w\,d(w)\le0$ there.
Shrink $y_1$ so $W_v>0$ throughout the rectangle needed for the
test, using $k(y_1)\downarrow L$. The choice
$v(y)=\min(w(y),k(y_1))$ is admissible. The gain integrand after
the inner integration is nonnegative and strictly positive
wherever $k(y)\ne v(y)$. Optimality forces equality almost
everywhere. Since $k(y_1)>L$, on a right neighborhood of $1/2$
we get $k=w$, first almost everywhere and then everywhere by
monotonicity. Solving the equation instead for $y$ at $w=r$
gives the displayed price formula. Monotonicity and continuity
of this inverse give the stated version of $q$, and implicit
differentiation gives the derivative. This proves
Theorem~\ref{thm:exactcurve}.
\subsubsection{The same terminal threshold in all four orientations}
\label{sec:commonterminal}
\begin{theorem}[A common switch in all four orientations]\label{thm:allfour}
For a deterministic unrestricted maximizer satisfying the stated
price dominance, let $T_i$ denote the switch in each of the four
orientations, using $T_i=1$ for no separate terminal interval.
The index $i$ in this subsection includes the physical order of the
goods. Then all four thresholds are equal, and all are less than one. The price in Theorem~\ref{thm:exactcurve} is common
to the four orientations on a single right neighborhood of $L$.
\end{theorem}

Indeed, work just above $y=1/2$ with $0<x<L/2$ so $x+y<b_*$.
The preceding onset characterization gives the reverse prices in
physical order
\[
 p_i=G(k_i(y))-k_i(y),\qquad D_i=A,\qquad S_i=G(k_i(y)).
\]
For an orientation with no separate terminal interval these formulas
hold with $k_i(y)=L$. In fact its forward second prices are bounded
uniformly away from $1/2$ by Theorem~\ref{thm:triples} and the
terminal-interval result, so no forward award is possible here
and the reverse menu is the monopoly menu. In all orientations
the only possible forward award on these reports $(x,y)$ is the
second good, and only at $t>A$ on the reverse own-type square
$(t,r)$. Take a common right neighborhood of $1/2$ where these
claims hold almost everywhere.

Any two orientations $i,j$ can be put in the same physical order
by permuting bidders and, if necessary, goods. Both relabelled
auctions are optimal by independence and identical distributions.
Take their equally weighted mixture and fix a reverse slice $(x,y)$
as above. Set
\[
 g(r)=(r-A)_+,\quad
 a_i(r)=p_i+g(r)-(r-k_i(y))_+,
 \qquad a_j(r)=p_j+g(r)-(r-k_j(y))_+.
\]
The mixed utility on that slice is
$g(r)+[(t-a_i(r))_++(t-a_j(r))_+]/2$.
Replace it by
\[
 g(r)+\left(t-\frac{a_i(r)+a_j(r)}2\right)_+ .
\]
This is the maximum of $g(r)$ and
$t-(p_i+p_j)/2+[(r-k_i(y))_++(r-k_j(y))_+]/2$,
so it is convex and normalized with admissible marginal
probabilities. Since $0\le a_i,a_j\le A$, the two utilities and
their gradients coincide almost everywhere for $t>A$.
At $t\le A$ neither forward mechanism takes any good, so capacity
holds throughout apart from null sets. Thus the modification
is feasible after simultaneous repair.

Writing $w=a_i-a_j$, the exact revenue gain on this slice is
\[
               \tfrac18\left[3\int_0^1 w(r)^2\,dr-w(1)^2\right].
\]
Indeed the old minus the new utility integrates horizontally
to $w(r)^2/8$ and vanishes on $t=1$.
On $A\le r\le1$ the difference $w$ is constant and equals
$w(1)=S_i-S_j$. This entire part of the integral cancels the
subtracted term. The remainder is strictly positive whenever
$k_i(y)\ne k_j(y)$, since on $0<r<L$ the difference is
$p_i-p_j$ and $G(k)-k$ is strictly decreasing near $L$.
Integration over the indicated slices forces equality of all four
$k_i$ almost everywhere in the common neighborhood.

At least one interval carries an active sequence by Theorem~\ref{thm:boundary}.
Its $k_i(y)$ exceeds $L$ for $y>1/2$ near onset, so none of the
four thresholds can be one. Furthermore each orientation now has
an active sequence. Indeed for every sufficiently small $e>0$
a positive length of $r>L$ has $q_i(r)<1/2+e$. Taking regular
$t>T_i$ and these $r$ gives active menus because
$t+r>A+L$, and $r$ tends to $L$ as $e$ tends to zero. Thus
Theorem~\ref{thm:exactcurve} is applicable separately to each. Indeed Sections~\ref{sec:separatetail}, \ref{sec:puretail} and \ref{sec:wider} hold for every bidder and item order, so each $T_i<1$ lies in $(5/6,1)$, and the proofs of Proposition~\ref{prop:terminalsecond}, Theorem~\ref{thm:jointT} and Theorem~\ref{thm:exactcurve} use the active sequence of Theorem~\ref{thm:boundary} only to obtain $k_i(y)>L$ for $y>1/2$ near $1/2$, which the comparison above supplies in every orientation.
Substituting the same $k_i(y)$ in
the four onset identities gives the same $T_i$ in every case.
This argument uses randomization only to test the assumed optimality.
It does not presume symmetry of a deterministic optimizer.
\paragraph{A consequence of a common transition.}
Suppose the same $T$ works in all four orientations, and put
$z=27/40$. In any orientation the above second price
$b(t,r)$ is independent of $t>T$ on $r<z$, and satisfies
$b(t,r)\le T$ there. Indeed all the opposite barriers have
excess at least $z$ on the terminal interval, so
\eqref{eq:entirebarrier} applies, with the simplified essential
supremum. The cap of Section~\ref{sec:wider} as strengthened to
$z$ in the opposite physical item order gives
$B(t,r)\le\max\{T,r,t+r-z\}$. Let $t\downarrow T$ through
regular slices to obtain the assertion.

In the opposite bidder and opposite physical item order let
$k_-$ be the limiting pure upgrade at the switch from the left.
Then on $k_-<r<z$ necessarily $b(t,r)=T$.
Indeed, consider the reverse prices against $(x,y)$ with
$0<x<L$ and $y<T$ approaching $T$. Their upgrade $S-p$
converges essentially to $k_-$ by the pure-menu limit.
For every $r>k_-$ and every $\epsilon>0$ a positive area of
these points therefore has $S-p<r$ and $y>T-\epsilon$.
The simplified supremum defining $b$ proves the lower bound.

There is also a threshold shared across \emph{different}
price-dominant deterministic optimizers if they exist.
The same mixture comparison applies to any two of them
after relabelling. It forces the same local $k$, and the
equation in Theorem~\ref{thm:exactcurve} identifies the
same $T$ for any $y>1/2$ sufficiently close to $1/2$.
This does not establish equality of the rest of the menus.

\paragraph{A uniform price increase before the common switch.}
After Theorem~\ref{thm:allfour} one can choose $d>0$ common to the
four orientations such that, almost everywhere,
\[
 t>A,\qquad A-d<r<T
 \quad\Longrightarrow\quad B_i(t,r)\ge\min\{T,r+d\}.
\]
In fact the reverse pure menu with the second item contested, at
$(x,y)$ where $x<L$ and $A<y<T$, has prices in physical order
$p,y,S$ with $p\le A$. Its discount $\Delta=y+p-S$ has a
strictly positive essential infimum. To see this, on the pure
strip $p$ is uniformly bounded above $1/2$ throughout the strict
part. Otherwise a sequence approaching the minimum would have
separate pure menus eventually by Theorem~\ref{thm:triples},
a contradiction. A sequence with $\Delta\to0$ would therefore
have revenue strictly below $y(1-y)+1/4$ eventually, by continuity
and the uniform gap in $p$. Separate prices $y$ and $1/2$ are
feasible on this pure strip, ruling this out. Take $d$ below
all four essential infima. For $t>A$, $r>y-d$ the reverse bidder
receives the bundle, as $t>p$ and $r>S-p$. By compatibility the
forward buyer cannot acquire the second good and in particular
$B_i(t,r)\ge y$. Applying Fubini over $A<y<\min(T,r+d)$ gives
the claim. In particular both singletons are at least $T$ in a
common square $(T-d,T)^2$ after decreasing $d<T-A$.

\paragraph{A strict inequality at a separate menu.}
For almost every terminal slice with separate prices $t,b$ and
$b>r$, one has $b<l_i(t)$. The weak inequality follows from the
lottery test. Suppose equality holds on positive area. For some
$\eta>0$ the subset with $b>r+\eta$ has positive area.
By Lusin's theorem restrict $t$ to a compact set $K\subset(T,1)$
on which $l_i$ is continuous while retaining positive area.
Lower $C$ alone by $h\in(0,\eta)$ on this restricted set.
A new second award needs $y>b-h>r$ and $x+y>t+b-h>t+r$,
ruling out any reverse second award. A new first award at $x<t$
has $t-h<x<t$ and $y>b-h=l_i(t)-h$, by comparison with empty and the old
second singleton. In this region the original reverse bundle
is impossible by dominance.

On reverse menus at distance at most $h$ in the first coordinate
$x$ from $K$, raise $p,S$ together by $h$ if $p<x+h$ and
\[
 y\ge -h+\min\{l_i(a):a\in K,\ |a-x|\le h\}.
\]
The threshold is measurable by compactness. This only removes
awards and rules out the remaining reverse first singleton
at a new forward award, since $p+h\ge x+h>t$.
The reverse cost is $o(h)$. After division by $h$ it is
uniformly bounded and eventually zero unless
$x\in K$, $p=x$ and $y\ge l_i(x)$. These exceptions form
a null set by \eqref{eq:fullswitch}. But the forward gain rate
$2t-1-(3t-2)b$ is strictly positive throughout, a contradiction
by bounded convergence and simultaneous repair.
\subsubsection{A two-sided test at the switch}
\label{sec:twomoves}
Retain discount and dominance at the deterministic maximizer.
Take any $A<T<1$ in a fixed orientation. Write $p,D,S$ for the
reverse prices at $(x,y)$ and put $j=S-D$, $u=S-p$.
In the forward direction write $B(t,r)$ for the second price,
$V(t,r)$ for conditional revenue and $Y(x,y;t,r)$ for the indicator
of awarding the second good to $(x,y)$, ignoring ties.
Define
\begin{align*}
 W(t)&=\int_0^1 V(t,r)\,dr,&
 U(y)&=\operatorname*{ess\,sup}\{r:t>T,\ B(t,r)<y\},\\
 Z(x,y)&=\operatorname*{ess\,sup}\{r:Y(x,y;t,r)=1\}.
\end{align*}
Use zero for an empty essential supremum. These definitions use
area in $(t,r)$, and measurability follows by integrating indicators.
Put
\[
 E=\{p=T\},\qquad J=\{j=T,\ x>T\},\qquad
 E_0=E\cap\{u=U(y)\},\qquad J_0=J\cap\{D=Z(x,y)\}.
\]
The conditional revenue $W$ has a nonincreasing version, since
each reverse award is nondecreasing in both coordinates of its own
report by discount. Thus the forward bidder can copy the menu at
a higher first coordinate, keeping $r$ fixed. Comparing almost all
ordered pairs by Fubini and taking Lebesgue points gives the claim.

Write
\begin{align*}
 G&=(3T-2)\int_E u\,dx\,dy+
             T\int_J(2-3D)_+\,dx\,dy,\\
 Q&=2j-1-(3j-2)u+\tfrac32(p-j)^2 .
\end{align*}
Then
\begin{equation}\label{eq:twomoves}
 G\ \le\ W(T-)-W(T+)\ \le\
 G+\int_{E_0} Q\,dx\,dy+
         \int_{J_0}[Q-T(2-3D)_+]\,dx\,dy .
\end{equation}
Moreover $u\ge U(y)$ almost everywhere on $E$, and
$S>x+y$ almost everywhere on $E_0$.

Indeed if $p=T$ and $u<U(y)$ then a positive area of reports
$t>T,r>u$ strictly want the reverse bundle and also make the forward
type strictly demand the second good. On $E_0$, $S=x+y$ would give
$x=T+U(y)-y$, an area-null graph. Also $D\ge Z(x,y)$ almost
everywhere, since the reverse bidder takes the second good at
$r>D$. On $J\setminus J_0$ one has $D\le A$ almost everywhere.
Otherwise lower $D$ slightly at fixed $p,S$, using the strict
discount $p\ge x>T=j$. Only new second singleton sales can arise,
at $r>Z(x,y)$, and the gain follows from $F_D=j(2-3D)<0$.

For the lower bound, on $T-h<t<T$ copy the forward menu at
$(t+h,r)$. On $E$ reduce $p$ by $h$ at fixed $D,S$, even if
this creates a premium. All new first-item awards require
$t>T-h$ and were already present above $T$. On $J\cap\{D<A\}$
increase $D$ by $h$ at fixed $p,S$. This can newly award only the
first good in a bundle. The new award requires $t>T-h$ and
$t+r>S$ and was already present above $T$. In both cases
the reverse award at $(t+h,r)$ in the old menu includes all goods
now given to the reverse bidder at $(t,r)$ on the changed strip.
Outside it only removals are possible. Thus the changes are feasible.
The cost of the forward change divided by $h$ tends to
$W(T-)-W(T+)$. The reverse gain has limiting rate $G$ by
the price derivatives, using the one-sided derivative at zero
discount. Indeed $-F_p=(3p-2)u$ for $p=T$ also from the
premium side except when $D=1$ and $u=1$. That exception is
null on $E$: there $p=T>x$ and $u>y$ almost everywhere, contrary
to the lottery test. All price changes $O(h)$ yield uniformly
bounded difference quotients by the utility formula, so bounded
convergence applies.

For the upper bound, on $T<t<T+h$, $r<1-h$, copy the forward
menu at
\[
 (t-h,r+h).
\]
Leave the forward menu empty on the remaining part of this strip,
of area $h^2$. The sum is unchanged by the copy. Hence the old
reverse bidder at $(t-h,r+h)$ receives the second good whenever
it did at $(t,r)$, since the test is
$r>D$ or both $r>u$ and $t+r>S$. The corresponding first-good
test is $t>p$ or both $t>j$ and $t+r>S$. Thus it suffices to
handle the two price bands
\[
 |p-T|\le h,\qquad |j-T|\le h,\ x\ge T-h.
\]
Indeed if $x<T-h$, the copied menu cannot award the first
singleton by dominance, and cannot award a bundle when
$t+r>S\ge x+y$. The following reverse changes are made in order,
with each report changed at most once.
\begin{enumerate}
\item On $E\setminus E_0$ with $u>U(y)+h$ and $x<T-h$,
raise $p$ alone by $h$. On the strip a new second award is
covered by the old test at $(t-h,r+h)$, and the bundle cannot
conflict with a first award since $x<T-h$. Outside the strip,
a new second award requires $t>T+h$ and $r>u-h>U(y)$.
The reverse bidder already received the first good there, so
the only potential conflict would be a forward second singleton.
This is excluded by the definition of $U$.
\item On $J$ with $x>T+2h$, if $D>Z(x,y)+h$ lower $D$ by
$h$. Otherwise raise $S$ by $h$. Both changes preserve the
discount, shifting $j$ up by $h$ while leaving $p$ fixed above
$T+h$. In the first case any new second award on the strip is
covered by $r+h>D$ and outside it by $r>Z(x,y)$. In the second
case only removals occur. Thus these changes are feasible.
\item On the rest of the union of the two price bands, raise
$p,S$ jointly by $h$. Both first thresholds rise by $h$, and
only removals occur outside the strip. On the strip the resulting
awards are contained in the old awards at $(t-h,r+h)$.
\end{enumerate}
The forward gain divided by $h$ tends to $W(T-)-W(T+)$, since the
shift in $r$ costs at most $O(h^2)$ after integration.
The reverse loss divided by $h$ is uniformly bounded and vanishes
pointwise in the limit off $E\cup J$, except on the null line
$x=T$. On $E$ the limiting loss rate is $(3T-2)u$, plus the
additional loss $-F_S=Q$ on $E_0$. On $J\setminus J_0$ it is
$T(2-3D)$, and on $J_0$ it is $Q$. These formulas follow directly
from differentiating the discounted revenue, using the separate
price formula for the joint increase at zero discount. Bounded
convergence proves \eqref{eq:twomoves}. All changes here and in
the lower bound admit simultaneous repair of null sets.

\paragraph{The bundle price on the interior of the switch atom.}
For any $A<T<1$ write
\[
 E_* = E\cap\{y<A\}.
\]
Then
\begin{equation}\label{eq:atomidentity}
 S=\max\{x+y,T+U(y)\}\quad\text{a.e. on }E_* .
\end{equation}
In addition the lower bound in \eqref{eq:twomoves} improves to
\[
 W(T-)-W(T+)\ \ge\ G+
 \int_{E_*\cap E_0}
 \frac{w(3T-2-w)}2\,dx\,dy,\qquad
 w=\min\{T-x,T-A,1-u\}.
\]
In particular the extra integral is strictly positive whenever
$E_*\cap E_0$ has positive area, since $u\le y<A$ there by the
lottery test.

Fix almost any $(x,y)\in E_*$, so $x<T$ by dominance.
In every sufficiently small strip $T-\delta<t<T$ the forward
bidder must receive both goods on a positive area of $(t,r)$
against this $(x,y)$. Otherwise reduce the reverse first price to
$T-\delta$ at fixed $D,S$, choosing a sufficiently small rational
$\delta<T-\max(A,x)$. The only new awards are of the first good
in this strip. The forward first singleton is impossible by dominance
and the bundle was assumed absent. Thus the price cut is feasible
and strictly profitable by the singleton derivative as above.
The countable variations exclude this on a set of positive area.

Consequently there is a sequence of regular points
$(t_n,r_n)$, $t_n\uparrow T$, where
$C_i(t_n,r_n)<x+y$ and $k_i(t_n,r_n)<x$. For any regular
$t<T$ and $C_i(t,r)>x+y$, the function $K_i$ from
Section~\ref{sec:allplateau} satisfies
\[
 K_i(t,C_i(t,r))\le K_i(t_n,C_i(t_n,r_n))
   \le k_i(t_n,r_n)<x
\]
for all large $n$. It follows that
$B(t,r)\ge\min(A,C_i(t,r)-x)>y$.
Thus for $(x,y)\in E_*$ with $S>x+y$ any forward report with
$t<T$, $t>x$ and $t+r>S-h$ excludes both singletons and
the bundle for all sufficiently small $h>0$. Indeed $C_i(t,r)$
is at least $t+r>x+y$.

Consider the additional reverse lottery
\[
 (1,1-h/a)\quad\text{at price}\quad S-h(u+a)/a,
 \qquad 0<a<w,\qquad 0<h<a.
\]
With $p=T$ unchanged, the row can win strictly only when
$u-h/(1-h/a)<r<u+a$ by comparison with the old first good
and the bundle. It also requires $t>T-(1-h/a)(r-u)-h>x$
for small $h$, and $t+r>S-h-O(h^2/a)$. If $S>x+y$ and
$u>U(y)$, these comparisons exclude all conflicts. At $t<T$
use the previous paragraph with a slightly larger $h$.
At $t>T$ the reverse bidder already held the first good, and
a forward second singleton is impossible since $r>U(y)$.

For the revenue derivative the utility increment divided by $h$
is uniformly bounded as $h\downarrow0$ and tends a.e. to
$1-(r-u)/a$ on
\[
 u<r<u+a,\qquad t>\max(j,S-r)
\]
and zero elsewhere. This also holds on the right edge, and the
increment vanishes on the top edge. Indeed $p=T<1$, $u+a<1$,
and the singleton and bundle regions of a discounted menu have
the displayed boundaries. Hence the gain rate is
\[
 \int_0^a (3\max(j,T-z)-2)(1-z/a)\,dz
 \ \ge\ a(3T-2-a)/2>0 .
\]
The countable tests for rational $a,h$ now prove
\eqref{eq:atomidentity}, since $S\ge x+y$ and $u\ge U(y)$.

For the strengthened lower bound, add the same row during
the left shift on $E_*\cap E_0$, where $S>x+y$ a.e.
This time $p$ was lowered to $T-h$, so a new strict win requires
$r>u$. At $t<T-h$ use the preceding no-conflict argument.
At $T-h<t<T$ the copied menu faces an old reverse type
$(t+h,r)$ receiving both goods whenever $r>u$.
At $t>T$ the old reverse buyer already received both goods there.
The incremental derivative over the price cut alone is the same
integral as above, since the limiting bundle region strictly
beats the first singleton off its boundary. This argument allows
$j=T$ as well. For fixed $0<c<1$ use $a=cw$ at each such point,
omitting the extra row when $h\ge a$ or $h$ is too large for the
strict margins just used. A sufficient further condition is
$h<\min(S-x-y,T-x-a)$, since now $r>u$.
The extra utility is between zero and $h$.
Bounded convergence as $h\downarrow0$ followed by $c\uparrow1$
gives the stated improvement.

\paragraph{Where the two first-price costs coincide.}
One may add the full integral of $Q$ over
\[
 E_1=E_0\cap\{j>x\}\cap(E_*\cup\{u=y\})
\]
to $G$ on the lower side of \eqref{eq:twomoves}, retaining the
preceding lottery improvement on $(E_*\cap E_0)\setminus E_1$.
Thus $E_1$ contributes no gap between the two estimates.
Indeed on $E_1$ lower $p,S$ together by $h$ in the left shift,
using this change only when $h<\min(j-x,S-x-y)$.
The reverse bidder's second-good test is $r>D$ or both
$r>u$ and $t+r>S-h$.
Any new first assignment at $t<T-h$ must be a bundle with
$t>j-h>x$ and $t+r>S-h>x+y$.
It cannot conflict with a forward first singleton or bundle,
and $r>u$ excludes a forward second singleton if $u=y$.
On $E_*$ the same exclusion follows from the preceding bound
on $B(t,r)$. At $t>T$ no new assignment occurs, since $t>p$
already held and the second upgrade $u$ has not changed.
On the copied strip the new awards are exactly the old reverse
awards at $(t+h,r)$. The extra limiting gain relative to lowering
$p$ alone is $Q$ by the joint derivative, as asserted.

\paragraph{A second contact necessary for the upgrade costs to differ.}
Write $X(x,y;t,r)$ for the analogous first-good indicator and put
\[
 M(x,y)=\operatorname*{ess\,sup}
 \{t+r:t>T,\quad X(x,y;t,r)+Y(x,y;t,r)>0\}.
\]
Then $S\ge M(x,y)$ almost everywhere on $J$.
Indeed $j=T$ and $t>T$, $t+r>S$ force both goods to the
reverse bidder. Thus $S>x+y$, $S>R(x)$, $S>N(y)$
are sufficient for $S>M(x,y)$, where
\[
 R(x)=\operatorname*{ess\,sup}\{t+r:t>T,\ P_i(t,r)<x\},\qquad
 N(y)=\operatorname*{ess\,sup}\{t+r:t>T,\ B_i(t,r)<y\}.
\]
These conditions use only the singleton and bundle tests.
On the lower side of \eqref{eq:twomoves}, in addition to the previous
improvements, replace the contribution $T(2-3D)_+$ by $Q$ on
$J_1=J_0\cap\{S>M(x,y)\}$. This exactly matches the corresponding
upper estimate.

In fact on $J_1$ lower $S$ alone by $h$ instead of raising $D$,
doing so only for $h<\min(S-M(x,y),p-T,T)$.
Any new bundle requires $t>T-h$, $t+r>S-h$.
If $t>T$ the forward type receives neither good by definition of
$M$. On the copied strip $T-h<t<T$, the old reverse menu at
$(t+h,r)$ already gives both goods, since $t+h>T$ and
$t+h+r>S$. This proves capacity, and the limiting gain per
unit change is $Q$ as claimed. In particular the potential
difference in the two bounds arising from $J$ is supported on
the simultaneous equalities
\[
 D=Z(x,y),\qquad T+D=M(x,y).
\]
\paragraph{A tilted pair at the first switch.}
For this subsection only write $l=l_-$ for the left pure upgrade at $T$, with $b$ the corresponding second singleton price.
One further restriction on the left limit is
\[
 l\ \ge\ \tfrac32(1-T).
\]
For $l\ge1/2$ the claim is automatic. Otherwise mix the pre-switch
menu $f$ at $t_-$ and the post-switch separate menu $g$ at $t_+$
by the smoothing of Proposition~\ref{prop:mixjump}, on
$t_-<T<t_+$ and $r<L$. Here $t_\pm=t\pm\epsilon(1-t)$.
Put $l_f=C_f-P_f$. In the mixed utility subtract
$\delta(y-l_f)$ from both affine planes pairing the bundle of
$f$ with either empty or the first singleton in $g$, for
$0<\delta<1/2$. This only reduces utility, since below $l_f$
each modified plane is still dominated by the plane with the
same second component and the first singleton of $f$.

A changed winner therefore had the bundle in $f$, precluding
any reverse allocation at $t_-$. At $t_+$ only the first item
is contested. If it goes to the reverse buyer then
$x<t_+$, by the original separate menu. No pair awarding the
whole first item can now win. Indeed replacing a first singleton
of $g$ by empty, or its bundle by the second singleton, preserves
the modification for fixed first component and improves the score.
Thus capacity holds off ties. In particular both slopes altered
in the second coordinate remain admissible.

At the limiting pair the changed planes were selected on precisely
$l<y<1/2$, $T+l-y<x<1$, up to boundaries, including the
corresponding right edge. This follows from $b\ge1/2$.
There is no top-edge contribution. The derivative of revenue in
$\delta$ equals
\[
 \int_l^{1/2}(y-l)[3(1-T+y-l)-1]\,dy
 = (1/2-l)^2\big[3(1-T)/2-l\big].
\]
If positive, one fixed sufficiently small change has a strictly
positive gain uniformly near the limiting pair by continuity.
The crossing strip then gives a gain of order $\epsilon$ against
the $O(\epsilon^2)$ smoothing cost, a contradiction.

For the opposite case $l>1/2$ a different pair gives
\[
 (l-1/2)^2\ \le\ (b-l)^2\big[3T/2-(b-l)\big].
\]
Use the same crossing mixture. Add $\delta(y-l_f)$ to the
four planes whose $f$ component is empty or the first singleton
and whose $g$ component is the second singleton or the bundle.
Their second slopes are $1/2+\delta$. The maximizing first-item
indicator of the $g$ component is unchanged since its first
singleton and empty, and also its bundle and second singleton,
always have identical corrections at fixed first component.
For $x>t_-$ the $f$ component already assigned item one and so
cannot increase it. If $x<t_-$ and $y>l_f$, the only possible
strictly improved planes have empty in $f$ or lose to the one
with empty there. If $x<t_-$ and $y\le l_f$, a bundle in $f$
loses to its first singleton, even after the correction since
$\delta<1/2$. The latter loses to empty. These checks prove
first-item capacity, and the other item is uncontested.

For $1/2<y<l$ the changed planes originally win at every $x$.
For $l<y<b$ they win precisely at $x<T+l-y$, and elsewhere
they make no contribution. The limiting derivative is therefore
\[
 -2\int_{1/2}^l(y-l)\,dy
 -3\int_l^b(y-l)(T+l-y)\,dy
 =(l-1/2)^2-\tfrac32 T(b-l)^2+(b-l)^3.
\]
The same smoothing argument rules out a positive derivative.
\subsubsection{Matching two lottery changes on part of a terminal interval}
\label{sec:matching}
Suppose $T<s<1$. Let $E$ be a measurable set of second coordinates
such that for $t>s$ and $r\in E$ the forward prices are separate
at $t,b(r)$ almost everywhere. Write $u_x(y)=S(x,y)-p(x,y)$,
the reverse cost of the second item on the first-item branch.
The following test allows strict discounts in the reverse menu.

Let $f(r,y)$ and $g_x(r,y)$ be bounded nonnegative measurable
functions, uniformly Lipschitz in $y$ for $f$ and in $r$ for
$g_x$, and satisfying the following conditions almost everywhere
on the indicated slices.
\begin{enumerate}
\item $f=0$ off $E$ in its first argument. On $E$, $f$ is
convex nondecreasing in $y$ up to $b(r)$ and constant thereafter.
\item For $x>s$ the function $g_x$ is concave nonincreasing
in $r$ up to $u_x(y)$ and vanishes thereafter, including at
$u_x(y)$. Also $f\le g_x$ for $x>s$.
\item On $x>s$, $t>s$, where $f_y>0$ the original reverse bidder
does not take the second good. Where $\partial_r g_x<0$ and
$t>p(x,y)$, the original forward bidder does not take the
second good.
\end{enumerate}
Sufficient for the last two conditions about second awards are
$r<u_x(y)$ where $f_y>0$, and $y<B(t,r)$ where $\partial_r g_x<0$
and $t>p(x,y)$: in the latter case the reverse bidder already
has the first good, excluding a forward bundle.

At an unrestricted optimum,
\begin{equation}\label{eq:matching}
 \int_s^1 (1-t)\int_0^1 f(r,1)\,dr\,dt
 \le \int_s^1 (3t-2)
 \iint_{[0,1]^2}\left[
     {\bf1}_{p(t,y)=t}g_t(r,y)-f(r,y)\right]dr\,dy\,dt .
\end{equation}
In particular exact matching is impossible if $f(r,1)$ has positive
integral.
\begin{proof}
Choose $M$ exceeding both uniform bounds. For small $\delta>0$
on $t>s+M\delta$, $r\in E$ use the forward utility
\[
 (y-b(r))_++(x-t+\delta f(r,y))_+ .
\]
On $x>s$ and $p<x+M\delta$ use the reverse utility
\[
 \max\{0,r-D,t-p+(r-u_x(y))_+-\delta g_x(r,y)\}.
\]
Each own utility is the maximum of convex functions: the slope
of the forward branch offering the first item passes from
$\delta f_y$ to $1$, and the corresponding reverse slope from
$-\delta\partial_r g_x$ to $1$. All slopes are in the unit
square for small $\delta$ by the uniform Lipschitz bounds.
Normalization holds.

The reverse first demand only shrinks. A new forward first
award needs $x>t-\delta f>s$. If $r<u_x(y)$, a reverse
first award requires $t>p+\delta g_x\ge x+\delta f$ on changed
slices and $t>p\ge x+M\delta$ on unchanged ones, impossible.
If $r\ge u_x(y)$ then $f=0$, so no new forward first award occurs.
A new fractional second award is always made jointly with the
first item. Indeed in the reverse menu the deduction is zero
at and above $u_x(y)$, while below that threshold a reverse
second singleton is dominated by empty. The last condition of
the test now excludes all remaining conflicts. The simultaneous
repair handles null sets.

Divide the changes in utility by $\delta$. On the forward side
the limit is $f(r,y){\bf1}_{x>t}$ on the indicated strip. On
the reverse side it is $-g_x(r,y){\bf1}_{t>x}{\bf1}_{p=x}$,
since for $p>x$ the slice is eventually unchanged, while at $p=x$
the deduction applies in the first singleton region.
The same limits hold on the upper faces up to null sets;
in particular the reverse upper face $r=1$ has zero change.
Uniform boundedness permits integration by dominated convergence.
The forward revenue derivative at $t$ is
$(1-t)\int f(r,1)\,dr+(3t-2)\iint f$.
The reverse derivative at $x$ is
$-(3x-2)\iint{\bf1}_{p(x,y)=x}g_x(r,y)\,dr\,dy$.
Nonpositivity of their integrated sum proves the test.
\end{proof}

If $u_x(y)=1$, the condition $g_x(1,y)=0$ may be dropped.
In that case $D=1$ by discount, so the same proof works with
an extra term
$\int_s^1(1-t)\int{\bf1}_{p(t,y)=t} g_t(1,y)\,dy\,dt$
on the right of \eqref{eq:matching} from the upper edge.
\paragraph{General obstruction for convex prices before clipping.}

Assume identical second prices
$b(r)=\min(1,r+d(r))$ on two high separate strips,
where $d>0$ on $[0,1]$ is convex and nonincreasing and
$r+d(r)$ is nondecreasing. This includes
$d(r)=\max(1/2-r,c)$ for any $0<c<1/2$.
For $y\ge r$ define
\[
 f(r,y)=\min\{1,1/2+(y-r)/(2d(r))\}.
\]
Set $f(r,y)=1-f(y,r)$ for $y<r$ and put $g_x=f$.
The assumptions make $d$ 1-Lipschitz and bounded away from zero.
Thus $f$ is uniformly Lipschitz as well.

For fixed $r$ and $y<r$ the formula is
$\tfrac12(1-(r-y)/d(y))_+$.
On the interval where it is positive the ratio
$(r-y)/d(y)$ is nonincreasing, since its numerator decreases
at unit rate and $d$ decreases at no greater rate while
$d(y)\ge r-y$. It is also concave on that interval.
Indeed at a convex combination of two points, convexity of
$d$ bounds the ratio below by the average of the two ratios
with weights proportional to the original weights times the
respective denominators. This average is at least the average
with the original weights, since the ratios and denominators
are both nonincreasing. Thus $f$ is convex nondecreasing on
$y<r$, including the initial zero segment. Its left derivative
at $r$ is $1/(2d(r))$, equal to the right derivative. It stays
convex up to $b(r)$ and is constant thereafter. Transposition
gives the reverse requirement, and the two zero-derivative
tests follow from $f=1$ for $y>b(r)$ and $f=0$ for $r>b(y)$.
Finally $f(r,1)>1/2$ for $r<1$, so the edge integrals differ
strictly, contradicting \eqref{eq:matching} with its stated
upper-edge correction.
\subsection{Revenue and the probability of sale}\label{sec:jointall}
\subsubsection{Rigidity at fixed boundaries and revenue changes along sums}
\label{sec:sumvariations}
Here prices need not be deterministic or satisfy any dominance
property. Write $z=(x,y,t,r)$ for the four values, bidder 1 first.
For two normalized mechanisms write $U(z)$ for the difference in
bidder 1's utilities, $V(z)$ for the difference in bidder 2's
utilities, and $d_X,d_Y$ for the differences in total probabilities
of sale. All differences take the second mechanism minus the first.
By the own-type envelope property,
\[
 d_X=\partial_x U+\partial_t V,\qquad
 d_Y=\partial_y U+\partial_r V
\]
in distributions in the interior. No regularity in the opponent's
report is needed.

\begin{proposition}[Revenue changes with fixed boundary utilities]\label{stmt:joint8}
If both mechanisms agree on each bidder's utility at all four edges
of the bidder's own square for almost every rival, then
\[
 \Delta R=3\int_{[0,1]^4}(x+t)d_X(z)\,dz
          =3\int_{[0,1]^4}(y+r)d_Y(z)\,dz,
 \qquad \int d_X=\int d_Y=0 .
\]
Consequently no such change confined to a region where even one
particular good is already always sold can improve revenue.
If the two total sale probabilities agree almost everywhere, the
two mechanisms have identical utilities, marginal allocations
and expected payments almost everywhere.
\end{proposition}
\begin{proof}
Extend all four differences by zero to $\mathbb R^4$. Absolute
continuity of each own slice and equality of the boundary traces
give the displayed differential identities globally. The zero
integrals follow by integration along lines, and the first moments
both equal $-\int(U+V)$ by integration by parts. The revenue
identity gives the claim because all upper-edge terms cancel.
If good $X$ is always sold in the region of change then
$d_X\le0$, hence $d_X=0$ almost everywhere and $\Delta R=0$.
The argument for $Y$ is the same.

If $d_X=d_Y=0$, then commutation of distributional derivatives
gives
\[
 (\partial_x\partial_r-\partial_y\partial_t)U
 =(\partial_x\partial_r-\partial_y\partial_t)V=0 .
\]
The Fourier transforms of the two compactly supported integrable
functions are continuous and vanish off the zero set of the
nonzero polynomial $\xi_x\xi_r-\xi_y\xi_t$. By density they vanish
everywhere. Fourier uniqueness gives $U=V=0$ almost everywhere,
and the own gradients and payment identity prove the rest.
\end{proof}

In particular this applies to any change of both marginal allocation
rules supported in a compact subset of $(0,1)^4$. The own gradients
of the differences vanish almost everywhere in a connected collar
of each own square. Each difference is constant there by absolute
continuity on lines and continuity, and the constant is zero by
normalization.

\paragraph{A variation that changes the traces.}
Let $a=x+y$, $b=t+r$, let $J$ be $(0,1)$ or $(1,2)$, and let
$F$ be smooth with compact support in $J^2$. Put
\[
 U=F_b(a,b),\qquad V=-F_a(a,b).
\]
Adding these differences preserves normalization. It adds
$F_{ab}$ to each of the first bidder's allocations and subtracts
the same amount from each of the second bidder's allocations.
Thus it preserves both total probabilities pointwise. Whenever
the new own utilities are convex and the new allocations are in
$[0,1]$ the resulting rule is feasible. Indeed, at each own report
the old supporting slope plus the smooth increment is a supporting
slope of the new convex function by taking directional derivatives
toward every other report. The payments follow from the utility
identity and participation follows by monotonicity.

The exact revenue change is
\[
 \Delta R=3\int_{J^2}(a-b)F(a,b)\,da\,db .
\]
To check the formula let $w(a)=a$ on $(0,1)$ and $w(a)=2-a$
on $(1,2)$, the density of the sum. Let $e=0$ on the lower
interval and $e=2$ on the upper interval. The two upper-edge
integrals and the interior integral give
\[
 \int_{J^2}\big[(e-3w(a))w(b)F_b-(e-3w(b))w(a)F_a\big]\,da\,db .
\]
Integrating by parts gives $3w'(a)(w(a)-w(b))=3(a-b)$ as
the coefficient of $F$ on either square.

Consequently an optimizer cannot have the following two properties
on the inverse image of a nonempty open rectangle in $J^2$:
all four allocations are uniformly bounded away from zero and
one, and the two own utility Hessians each dominate
$\eta\mathbf{1}\mathbf{1}^{\mathsf T}$ for some $\eta>0$,
where $\mathbf{1}=(1,1)^{\mathsf T}$. The latter condition can
mean convexity on that region of each own slice after subtracting
$\eta/2$ times the square of its own sum. Indeed choose a smooth
bump of the appropriate sign supported away from $a=b$ in
the rectangle. Multiplying the bump by a sufficiently small
positive constant preserves feasibility by the stated bounds
on the allocations and the third derivatives of the bump.
The new utilities are locally convex on every own segment,
hence convex, and the gain is strictly positive. If the conditions
hold only almost everywhere in the rival and for the allocations,
the usual simultaneous repair suffices.

\paragraph{Why lower-edge traces matter.}
Take $0<\gamma<1/2$ and original utilities
\[
 \tfrac12(x+y)+\gamma[(x^2+y^2)/2-xt-yr],
 \qquad
 \tfrac12(t+r)+\gamma[(t^2+r^2)/2-xt-yr].
\]
They are normalized and convex in own values, the gradients lie
strictly between zero and one, and both goods are always sold.
A small positive bump as above with $0<b<a<1$ improves revenue
without changing either upper own edge or any probability of
sale. Thus the rigidity assertion cannot be deduced from equality
of the upper edges and total sale probabilities alone.
\subsection{Audit of the joint variations and remaining problem}
\label{sec:jointaudit}
\paragraph{Status.}
Theorems~\ref{thm:symmetricdominance}, \ref{thm:jointT},
\ref{thm:exactcurve} and \ref{thm:allfour} are partial results.
Section~\ref{sec:third-audit} records the earlier state of the argument. The new
results supersede its open question about symmetric premiums and
its $63/100$ barrier bound. They do not exclude the common switch.
The original deterministic-attainment and randomized-attainment
arguments remain separate. Uniqueness in the minimum-norm problem
was not used.

\paragraph{What the new price formula implements.}
On the common interval from Theorem~\ref{thm:allfour}, against
$(t,r)$ with $t>T$, the hypothetical deterministic optimizer has
the four options empty, $X$, $Y$, and both at $0,t,q(r),t+q(r)$.
A type $(x,y)$ receives $X$ for $x>t$ and $Y$ for $y>q(r)$,
paying the sum of the selected prices. It is excluded when both
strict inequalities are reversed. Equality permits either choice
for that item in this conditional menu. These are statements about
an almost-everywhere representative. One cannot choose arbitrary
ties independently for the two bidders and infer pointwise feasibility.
The deterministic support repair in Section~\ref{sec:detproof}
uses compatible choices. For variations involving lotteries we
use the simultaneous repair in Section~\ref{sec:rule}, then the
conditional transfer realization. The local formula supplies
no choices for the other regions.

\paragraph{Checks and corrections.}
Section~\ref{sec:how} states how the results of this annex were checked.
\begin{itemize}
\item A second calculation checked the saving on each exceptional
type and the width used to pay for the other exceptional types.
The sign reverses near $x=y=1/\sqrt3$ if one uses only
\eqref{eq:adequate}. A comparison at $t=x-q$ does not by itself
supply reverse protection up to $x$. The common cutoffs and
the two residual widths in Section~\ref{sec:newdiagonal} handle
this point. The high-coordinate and low-coordinate comparisons
may use the same original slice. The former charges the change
above $A$, while in the latter the additional replacement is
evaluated relative to the already changed menu. The premium
integration below $A$ is counted only once.
\item In Section~\ref{sec:terminalsecond} one needs a common set
of changed reports in both directions of the variation.
For an irregular set of first coordinates an interval enlarged
by the perturbation need not have measure approaching the measure
of that set. The open cover, inner distance restriction and outer
regularity in \eqref{eq:jumpmass} and \eqref{eq:tiltjump} avoid
this inference. The exclusion of small barrier excess uses both
the lottery loss estimate and monotonicity of the other
bidder's conditional revenue. A bound of one on the reverse
upgrade alone is insufficient.
\item For the price curve it is necessary to exclude bundles
at $t$ just \emph{below} $A$. The bound on $h_X(A+)$ alone
controls only reports above $A$. The two-sided implication
\eqref{eq:reservecollar} was checked separately.
In the exact loss rate the moving endpoint $A+v$ contributes
no jump in the integrand. The term $3v d(v)^2/2$ comes from
the band $G(v)<s<A+v$. Dropping that band would change the
price away from its initial slope. The clipped replacement
requires $k(y_1)>L$, obtained from the active sequence before
the comparison of the four orientations.
\item The common-threshold proof compares two relabelled optimal
auctions only on the small reverse region. Replacing a mean of
two maxima by a maximum of the two mean branches can increase
first-item allocations. Capacity is protected because these changes
occur at $t\le A$ where neither forward rule has a sale. The
upper-edge term $w(1)^2/8$ cancels exactly, since $3(1-A)=1$.
The same reasoning on a general slice would lack the required
capacity protection.
\end{itemize}

\paragraph{Two remaining obstructions.}
First, symmetrization is a feasible random lottery over mechanisms.
It does not produce the equal deterministic triples needed for
Theorem~\ref{thm:symmetricdominance}. With unequal triples the
buyer at the diagonal need not be indifferent between singletons.
The pressure inequalities using that indifference would then be
unjustified. The asymmetric exchange in
Section~\ref{sec:asymbands} also does not handle all premiums.

Second, even with dominance, $T$ is unknown. Cutting a bundle
price just above $T$ without compensating the other bidder can
violate capacity on positive measure. The simultaneous estimates
\eqref{eq:twomoves} leave terms on coincident constraints. In the
different lottery test \eqref{eq:matching}, exact matching in
the interior cancels the two volume terms, but extending it to
a general terminal menu requires proving the slope conditions up
to the actual two upgrade prices. Already for a reverse first
singleton with second upgrade $u<1$, a nonnegative concave loss
on $[0,u]$ that is positive at zero cannot vanish at any interior
point. Indeed it dominates the chord to $(u,0)$. Hence simply
switching off the loss above the last second coordinate with
a separate forward menu can be invalid. Moreover the identity
of the four local price curves gives no identity of all the
high-value menus. A next test is to allow the two lottery changes
to alter both singleton and bundle regions where the forward
discount is strict, accounting for the second-good conflicts and
both upper edges. This step remains open. Theorem~\ref{thm:gone29} later settles the case with dominance: a deterministic auction with price dominance does not attain the unrestricted optimum.

No matching price measure from Section~\ref{sec:measuredual} has
been constructed. The unrestricted argument in
Section~\ref{sec:jointall} controls changes preserving boundary
utilities, but it does not establish these boundary utilities.
The comparison of unrestricted and deterministic revenue and
the explicit unrestricted optimizer both remain open in this work.

\paragraph{Earlier work and replication.}
Earlier work determines the Bayesian optimum and a strict gap between
Bayesian and dominant-strategy revenue (Yin 2026; Atashbar 2026a), and
the optimal auction for shifted uniform values, under compulsory sale
and for two-point values (Okada and Mikami 2026; Liu, Liu and Wang
2026). None of it decides the questions of
Sections~\ref{sec:joint} to~\ref{sec:jointaudit} for the present model.
The source table and the Lean qualifications of Section~\ref{sec:lit}
still apply.

The command \texttt{sh}~\prog{verify-joint.sh}, run inside \prog{code/},
runs the two independent rational checks on the diagonal proof and
additional switch calculations. The latter check the strict scalar
inequalities and evaluate the polynomial identities at exact rational
test inputs. The identities and all continuum steps are proved in the
text. The data files and programs of the earlier certificates are in
\prog{code/}. No numerical search is used to infer a continuum optimum.
\clearpage
\section{Joint changes across a common switch and asymmetric prices}\label{ann:next}
\subsection{Joint changes across a common switch}\label{sec:next24}
In Sections~\ref{sec:next24}--\ref{sec:separate24} we test
a deterministic maximizer against all lotteries, assuming price
dominance as in Theorem~\ref{thm:allfour}. Prices and demands
in these tests are almost-everywhere statements. As in Section~\ref{sec:rule}
the simultaneous repair gives the pointwise constraints,
including at ties. The letter $i$ can indicate a bidder and an
ordering of the two goods. When $j$ is called the opposite
bidder without changing the order, both menus are in the same
physical order.
\subsubsection{Matching across a strict discount}
\label{sec:strictmatch}
Work under the common-switch conclusion of Theorem~\ref{thm:allfour}
in a fixed physical item order. Use $t,r$ for the rival coordinates
of bidder $i$, $x,y$ for those of $j$, and $p,D,S$ for the prices
charged to $j$. Put $u_x(y)=S(x,y)-p(x,y)$ and
$c(t)=3t-2$. We give a local test in which strict forward menus can
be included without a cost at the kink. It also quantifies the
amount of mismatch necessary on a compact family of slices.

Let $K\subset (T,1)$ be compact with $l_i,l_j$ continuous on $K$.
Fix $\eta>0$. Take a measurable set $E$ of pairs $(t,r)$ with
$t\in K$ and
\[
 r+\eta<\min\{l_i(t),l_j(t),B_i(t,r)\}.
\]
By \eqref{eq:fullswitch} and \eqref{eq:entirebarrier} the first
price is $t$ and the upgrade for the second good is
$a=\min\{B_i(t,r),l_i(t)\}$. Write $E_0,E_1$ for the separate and
strict portions of $E$ respectively. Use the following nonnegative
bounded measurable functions $f_t(r,y)$ and $g_x(r,y)$.
All conditions on slices need hold only almost everywhere.
\begin{enumerate}
\item On $E$, $f_t$ is convex nondecreasing in $y$ up to $a$ and
constant thereafter. The map $t\mapsto f_t$ is continuous on $K$
in the essential supremum norm on the $(r,y)$ square. Values off
$E$ can be arbitrary extensions for this continuity condition.
\item On $x\in K$, $p(x,y)=x$, the function $g_x$ is concave
nonincreasing in $r$ up to $u_x(y)$ and zero at and above $u_x(y)$.
On those slices $g_x(r,y)\ge f_x(r,y)$, including any extensions.
Both shape conditions use uniform Lipschitz bounds in the
indicated variables.
\item Whenever $(t,r)\in E$, $f_t(r,y)>0$ and $x>t-\eta$,
require $D(x,y)>r$. Whenever $x\in K$, $p(x,y)=x$,
$\partial_r g_x(r,y)<0$ and $t>x$, require $B_i(t,r)>y$.
\end{enumerate}
Put
\[
 F_t(r,y)=f_t(r,y)\big[
   {\bf1}_{E_0}(t,r)+{\bf1}_{E_1}(t,r){\bf1}_{y<l_i(t)}\big].
\]
Then every such test at an unrestricted optimum satisfies
\begin{align}
 &\int_K(1-t)\int_{(t,r)\in E_0} f_t(r,1)\,dr\,dt
 +\int_K c(t)\int_{y>l_i(t)}\int_0^1 F_t(r,y)\,dr\,dy\,dt
 \nonumber\\
 &\hspace{7mm}\le
 \int_K c(t)\int_{y<l_i(t)}\int_0^1
   [g_t(r,y)-F_t(r,y)]\,dr\,dy\,dt .\label{eq:strictmatch}
\end{align}
In particular if the right side has integrand bounded by $M$ and
supported on a subset of $(r,y)$ area $\rho(t)$ on each slice,
it is at most $M\int_K c(t)\rho(t)\,dt$.
The left side retains the entire separate gain on the upper face
even when strict menus occupy most of $E$.
\begin{proof}
Choose $M>1$ larger than twice the uniform bounds on the functions
and their indicated Lipschitz constants. Let $\delta>0$ be small.
Use only forward slices in $E$ for which
\[
 |K\cap(t-3M\delta,t-2M\delta)|>0.
\]
This restriction disappears at almost every $t\in K$ by the
density theorem. On separate slices use
\[
 (y-B_i)_++(x-t+\delta f_t(r,y))_+ .
\]
On strict slices, set $a=l_i(t)$ and use
\[
 \max\{0,y-B_i,x-t+\delta f_t^*(r,y),x+y-t-a\},
\]
where $f_t^*$ extends $f_t$ from $[0,a]$ to the right by the
left slope at $a$. This slope is measurable by difference
quotients. The altered first-singleton branch can win only at
$y\le a+M\delta$ by comparison with the bundle. Thus where it
wins, $f_t^*\le f_t+M^2\delta$.
All branches have admissible convexity and slopes, using the
upward jump to slope one at $B_i$ in the separate case.

Let $e_\delta=M^2\delta+\sup_{t,x\in K,\ |x-t|\le M\delta}
\|f_t-f_x\|_\infty$, tending to zero. On reverse slices with
$x\in K$, $p=x$ use
\[
 \max\{0,r-D,t-p+(r-u_x(y))_+-\delta(g_x(r,y)+e_\delta)\}.
\]
The last branch is convex in $r$ since its slope jumps up to
one. On $x\in K$, $x<p<x+M\delta$ raise $p,S$ together by
$4M\delta$. On $x\notin K$ within $M\delta$ of $K$ raise $p,S$
together by $4M\delta$ regardless of $p$. All other reverse
slices are unchanged. The new utilities are normalized.

Reverse first demand only shrinks. A new forward first award
requires $t-M\delta<x<t$, and $f_t(r,y)>0$ by the convexity and
nonnegativity of the pre-kink branch. Thus $D(x,y)>r$.
If $x\in K$ then $l_i(x),l_j(x)>r+\eta/2$ by uniform continuity.
At $p=x$ we have $y<l_i(x)$, hence
$u_x(y)=\min(D(x,y),\max(y,l_j(x)))>r$.
The reverse first charge increment is at least the forward utility
increment on its winning branch by the definition of $e_\delta$,
ruling out a conflict. At $p>x$ we have $y>l_i(x)>r+\eta/2$,
so dominance excludes the reverse bundle for small $\delta$,
and the raised or unchanged first price exceeds $t$.

If $x\notin K$, for a positive measure of
$w\in K\cap(t-3M\delta,t-2M\delta)$ the original forward menu
at $(w,r)$ sold the first good to $(x,y)$, since $x>w$ and
$r<l_j(w)$. By Fubini and original feasibility the reverse
bidder therefore did not take the first good at $(w,r)$.
Raising $p,S$ together by $4M\delta$ precludes this demand
at $(t,r)$ as well, since $t-4M\delta<w$.

A new fractional forward second award requires $f_t>0$ and
$x>t-M\delta$. The reverse second singleton is excluded by
$D>r$, and the reverse bundle by the first-item check. Other
forward second awards are old ones. A new reverse second award
can only be fractional, with $\partial_r g_x<0$ and $t>x$.
The old reverse bidder then had the first item, excluding a
forward bundle, and $B_i>y$ excludes a forward second singleton.
As the reverse bidder still has the first item, a new fractional
forward second award is impossible there. Simultaneous repair
handles the null profiles.

Divide the utility changes by $\delta$. The two joint price rises
outside the main reverse test cost $o(\delta)$ after integration,
since the affected sets shrink pointwise to the empty set by
closedness of $K$ and the strict inequality $p>x$ inside $K$.
On the main reverse test the limit is
$-g_x(r,y){\bf1}_{t>x}$ including the right face, and zero on
the upper face. The forward limit is $F_t(r,y){\bf1}_{x>t}$
including the right face. On the upper face a strict slice gives
zero as $a<B_i\le1$, while a separate slice gives
$f_t(r,1){\bf1}_{x>t}$. All quotients are uniformly bounded.
The revenue identity and dominated convergence give
\eqref{eq:strictmatch} after moving the part with $y>l_i(t)$ to
the left and applying \eqref{eq:fullswitch}.
\end{proof}
\subsubsection{The two smallest terminal barriers in a fixed physical order}
\label{sec:minterminal}
Under Theorem~\ref{thm:allfour} put
\[
  g=\min\left(T,\min_i\operatorname*{ess\,inf}_{t>T}l_i(t)\right)
\]
with all four orientations in the minimum.
For $r<g$ write $q_i(r)$ for the second price of bidder $i$
on the terminal interval. This notation is local to this section.
It is independent of $t$ almost everywhere and nondecreasing
by Section~\ref{sec:entirebarrier}. Put
\[
 v_i=|\{r<g:q_i(r)\le g\}|,\qquad
 k_i(y)=|\{r<g:q_i(r)<y\}|\quad(1/2<y<g).
\]
We have $L\le k_i(y)\le y$ by the pure strip and dominance.

Suppose $g<T$ and choose an orientation $i$ attaining this
essential infimum, with $j$ the other bidder in the same item order.
Then $l_i(t)$ and $l_j(t)$ approach $g$ together.
More precisely on $l_i(t)<g+h$ we have $l_j(t)\le g+2h$
almost everywhere for all sufficiently small $h>0$.
Indeed the cap in Section~\ref{sec:entirebarrier} gives
$p(t,y)\le t+y-g$ for $g<y<g+h$.
When $y>l_i(t)$ one has $p>t$, hence $S-p\le y$.
If $S-D\ge t$, the uniform increase at the end of
Section~\ref{sec:commonterminal} gives
$p-t\ge D-y\ge\min(d,T-y)>h$, impossible.
Thus $S-D<t$, giving $S\ge t+l_j(t)$ by the full barrier.
Using $S\le t+2y-g$ proves the assertion by Fubini.

We now derive two tests on this same pair of orientations.
Either one may be designated as the forward bidder $i$, since
for arbitrarily small $h$ we have a positive measure of
$t$ with both barriers in $[g,g+2h]$.
Write $v=v_i$ and $k=k_i$. For $g\le 1-L$ they give
\begin{align}
 v\ge1/2&\quad\Longrightarrow\quad
 \frac{1-g}{2}
  \le \frac{(g-L)(g-1/2)}2+\frac{1-g+L}{12},
 \label{eq:large-v}\\
 v_i,v_j<1/2&\quad\Longrightarrow\quad
 (1-g)v\le(g-1/2)
 \left[\frac{g-L}2-\frac{(g-v)^2}{4(g-L)}\right].
 \label{eq:small-v}
\end{align}
Consequently $g>77/100$.
Indeed at $g=77/100$ the left side of
\eqref{eq:large-v} strictly exceeds the right side by direct
substitution, and their difference decreases on the relevant
interval. In \eqref{eq:small-v} the left side minus the right
side increases with $v$ since $1-g>(g-1/2)/2$. At $v=L$
it is positive even at $g=77/100$, and decreases with $g$.

\paragraph{The separate slices and the common reverse change.}
Fix $h>0$ small and take a positive-measure compact
$K\subset(T,1)$ on which $g\le l_i,l_j\le g+2h$.
Put $m=\min(1/2,v)$. On $t\in K$, $r<m-\eta$ with $\eta>0$
small the original menu is separate at $t,q_i(r)$.
Lower its bundle price by $\delta\in(0,\eta)$.
A new first sale below $t$ requires $t-\delta<x<t$ and
$y>q_i(r)-\delta$. Any new second sale has
$y>q_i(r)-\delta>r$, $x+y>t+q_i(r)-\delta>t+r$,
excluding both reverse second demand and a reverse bundle.

Use $u=u_x(y)=S(x,y)-p(x,y)$.
At $x\in K$, $1/2<y<g$, one has
\[
 p=x,\qquad y\le u=\min(q_j(y),l_j(x))\le g+2h .
\]
Choose $0<\lambda<1$ so that $u-k(y)=\lambda$ is a null
event on these slices. Put $k_\delta(y)=k(y+\delta)$ on
$1/2<y<g-\delta$. For such $y$ with
$u-k_\delta(y)\ge\lambda$ use the reverse
utility
\[
 \max\{0,r-D,t-x+(r-u)_+-\delta G_x(r,y)\},\qquad
 G_x(r,y)=\min\{1,(u-r)_+/(u-k_\delta(y))\}.
\]
For $\delta<\lambda$ its slopes and convexity are admissible.
On the remaining slices with $x\in K$, $y>1/2-\delta$,
$p<x+\delta$, instead increase $p,S$ jointly by $\delta$.
Also do this on $x\notin K$ within $\delta$ of $K$ when
$y>1/2-\delta$. For the new first sales above,
$y+\delta>q_i(r)$ implies $r\le k_\delta(y)$ on the taper,
so these changes prevent reverse first singleton demand.
Where $p\ge x+\delta$ there was no such demand.

Any new reverse second award requires $t>x$, $k(y)<r<u$.
There the original reverse bidder held the first good,
so the original forward bidder could not have had a bundle.
Also $B_i(t,r)>y$ almost everywhere, since $q_i(r)\ge y$
for $k(y)<r<g$, with equality null by Fubini,
and $B_i(t,r)\ge r$ above $g$. Thus there is no second singleton
conflict. The reverse first award excludes a new forward bundle
by the preceding check. This proves feasibility up to the usual
simultaneous repair.

Write $c(t)=3t-2$ and $a(t)=(1-t)/c(t)$, so that
$(2t-1)/c(t)=1+a(t)$. The forward gain rate on $K$ as
$\delta\downarrow0$, divided pointwise by $c(t)$, tends as
$\eta\downarrow0$ to
\[
    m[1-g+a(t)]+\int_{1/2}^g\min(k(y),m)\,dy.
\]
Indeed the rate per changed menu before dividing is
$2t-1-c(t)q_i(r)$, and the rest follows by Fubini.
By the utility identity the reverse loss rate on the taper,
after division by $c(x)$, is $(k(y)+u)/2$. Indeed
$k_\delta(y)\to k(y)$ almost everywhere by monotonicity,
and the taper applies eventually whenever $u-k(y)>\lambda$.
The moving strips at $1/2$ and $g$ make no limiting contribution. For joint rises the
rate is uniformly bounded by the utility identity.
For the exceptional joint rises with
$u-k(y)<\lambda$, $1/2<y<g$, we may first use a uniform
constant and then let $\lambda\downarrow0$.
Only $u=k(y)=y$ survives there. Since $y<g\le l_j(x)$,
this forces $D=u=y$, so the rate is $1+a(x)$ exactly by the
separate price formula.
On $y\ge g$ the joint rise has a uniformly bounded rate and
only $p=x$ contributes, a set of section length at most $2h$.
The cost off $K$ vanishes after division by $\delta$ in the
limit by closedness. These limits use bounded convergence with
the utility identity, on the square and its upper edges.

For \eqref{eq:large-v} take $m=1/2$. After cancellation the
normalized residual loss for $1/2<y<g$ on the taper is at most
\[
  \frac{k(y)+g+2h}{2}-\min(k(y),1/2)
   \le \frac{g-L}{2}+h
\]
using $k(y)\ge L$ when $k(y)\le1/2$ and $k(y)\le g\le1-L$
otherwise. On the exception $u=k(y)=y$ this loss is
$1/2+a(x)$, and that event requires $y\le A$
by the uniform increase of Section~\ref{sec:commonterminal}.
Its length is thus at most $1/6$. Integrate with weight
$c(x)$ over $K$, dividing by $\int_K c(x)\,dx$. The term
$a(x)/2$ in the gain covers the exceptional $a(x)/6$.
The remaining upper bound on the residual is the right side
of \eqref{eq:large-v} plus $O(h)$ uniformly in $K$.
Let $h\downarrow0$ to obtain the inequality.

\paragraph{Using the strict portion when both lengths are small.}
Suppose $v_i,v_j<1/2$. Then $D(x,y)\ge g$ for almost all
$x>T$, $y>1/2$, by $q_j(y)>g$ below $g$ and dominance above.
For $t\in K$, $v+\eta<r<g-\eta$, one has
$q_i(r)>g+2h$ for small enough $h$ depending on $\eta$.
Indeed choose any regular point strictly between $v$ and
$v+\eta$. Thus each such forward slice is strict, with
$B_i=q_i(r)$ and $C_i=t+l_i(t)$.
Add to the preceding variation the replacement of the first
singleton by the same singleton and the extra row whose utility is
\[
 x-t+\delta\,\frac{g-r}{g-L}\,\frac{y-1/2}{l_i(t)-1/2}.
\]
This lottery has admissible slopes. It can win strictly only at
$y>1/2$ and $x>t-O(\delta)$. At $y<g$ its utility increment
over the first singleton is at most $\delta(g-r)/(g-L)$.
For any $x>T$, $1/2<y<g$, the reverse upgrade is at least $g$.
On the taper we have $G_x(r,y)\ge(g-r)/(g-L)$ by $k(y)\ge L$.
These observations exclude reverse first demand against the new
award for $y<g$, including when the joint rise is used.

For $y\ge g$, comparison with the bundle shows that an extra
row winning above $l_i(t)$ requires $y\le l_i(t)+O(\delta)$.
The gain over the first singleton is therefore at most
$\delta(1+O(\delta))(g-r)/(g-L)<\delta$ at fixed $\eta>0$
for small $\delta$, since $r>v+\eta\ge L+\eta$.
Thus the simultaneous changes cover the reverse first singleton
also at $y\ge g$, and dominance excludes the reverse bundle
there since $x+y>t+r$. Below $g$ the same strict bound
$x>t-\delta$ follows directly. Everywhere $D\ge g>r$
excludes the reverse second singleton. This completes the
additional capacity checks.

As in Section~\ref{sec:strictmatch}, the extra utility
increment divided by $\delta$ tends to the positive part
of the displayed coefficient of $\delta$ on
$x>t$, $y<l_i(t)$, and zero elsewhere, almost everywhere
on the square and right edge. The top edge gives zero.
The additional gain divided by $c(t)$ thus tends, after
$h\downarrow0$ and $\eta\downarrow0$, to
\[
  \frac{g-1/2}{2}\int_v^g\frac{g-r}{g-L}\,dr
  =\frac{(g-1/2)(g-v)^2}{4(g-L)} .
\]
Here the same uniform bounds justify averaging over the
varying positive-measure sets $K$. In the separate part take
$m=v$. We have $k(y)\le v$, so the residual per $y$ is at
most $(g-L)/2+h$ and there are no exceptions since
$u\ge g>v$ for $1/2<y<g$. Combining the rates and discarding
the nonnegative $a(t)v$ gives \eqref{eq:small-v}.

\paragraph{Accounting for the second price above $A$.}
In fact $g>39/50$. It suffices to exclude $g\le39/50$.
For small $v_i,v_j$ the preceding calculation already works
with $39/50$ in place of $77/100$, by substitution in
\eqref{eq:small-v} at $v=L$. For $v_i\ge1/2$ put
\[
 Z=\{1/2<y<g:q_j(y)=k(y)=y\},\qquad b=|Z|.
\]
This set agrees with the exceptional set $u=k(y)=y$ on each
regular reverse slice in $K$ since $l_j(x)\ge g$.
If $b=0$, the last term on the right of \eqref{eq:large-v}
can be dropped, which immediately excludes $g\le39/50$.
Otherwise $0<b\le1/6$. Set $w=1/2+b$. For $A<y<g$ we
have $k(y)\ge w$ since $k$ is nondecreasing and equals the
identity on $Z\subset(1/2,A]$ up to null sets. Thus the
residual on this interval is at most $(g+y-1)/2+h$,
using $k(y)\le y$.

Keep the reverse changes as before. On $t\in K$,
$A+\eta<r<g-\eta$ add a forward lottery giving utility
\[
 x-t+\delta\frac{y-r}{l_i(t)-w}.
\]
On the part of these slices with $q_i(r)\le g$, also lower
the bundle price by $\delta$. On $q_i(r)>g$ restrict the
lottery to the strict slices. This last restriction omits a
set of $r$ of length at most
$|\{r<g:g<q_i(r)\le g+2h\}|$, which tends to zero.
The separate slices have $q_i(r)-r\ge\min(d,T-g)>0$ by
the uniform increase at the common switch. Thus the same
checks as before apply to the lower bundle price.

The additional row can win strictly only at $y>r$ and
$x>t-\delta(y-r)/(l_i(t)-w)$, whence $x+y>t+r$ for
small $\delta$. This excludes a reverse bundle and second
singleton. By comparison with the bundle, $y\le l_i(t)+O(\delta)$,
so its increment over the first singleton is less than $\delta$
for small $\delta$ since $r-w>\eta$. If $y<g$, then $u\ge y$
on $x\in K$ and, wherever the taper is used,
\[
 G_x(r,y)\ \ge\ \frac{y-r}{y-w}
             \ \ge\ \frac{y-r}{l_i(t)-w}.
\]
Indeed for $r>k_\delta(y)$ the ratio $(u-r)/(u-k_\delta(y))$
increases with both $u$ and $k_\delta(y)\ge k(y)$,
and otherwise $G_x=1$.
These inequalities and the previous joint rises cover every
possible reverse first singleton. All other feasibility checks
are unchanged.

At a strict slice the normalized gain rate is
$(l_i(t)-r)^2/[2(l_i(t)-w)]$ by integrating the coefficient
on $r<y<l_i(t)$ as above. On a separate slice with
$q=q_i(r)\le g$, the normalized gain rate from the two
changes is
\[
 1-q+a(t)+\frac{(q-r)^2}{2(l_i(t)-w)} .
\]
Indeed for $y<q$ only the new row contributes to the first
variation, and for $y>q$ the bundle reduction alone contributes,
since the new row is strictly below the old bundle at each
fixed $y>q$ for all sufficiently small $\delta$.
This includes the upper face because $q\le g<1$.
The expression is nonincreasing in $q\le g$ since $r>w$.
Consequently in both cases the rate is at least
$(g-r)^2/[2(g+2h-w)]$. The uniform bounds and successive
limits used above give an additional gain at least
$(g-A)^3/[6(g-w)]$. Hence
\[
 \frac{1-g}{2}\le
 \frac{g-L}{12}+b\frac{1-g+L}{2}
 +\frac{g-A}{2}\left(g+\frac{g+A}{2}-1\right)
 -\frac{(g-A)^3}{6(g-1/2-b)} .
\]
The right side increases in $b\le1/6$, since its derivative
is at least $(1-g+L)/2-(g-A)/6>0$. At $b=1/6$ the
inequality reduces to
\[
 \frac{1-g}{2}\le\frac1{12}
 +\frac{g-A}{2}\left(g+\frac{g+A}{2}-1\right)
 -\frac{(g-A)^2}{6}.
\]
The right side is increasing on $[A,39/50]$ and remains
strictly below the left side at $39/50$, as claimed.
\subsubsection{Extending the lottery to the separate menus}
\label{sec:extension24}
Retain $g<T$ and the pair of orientations of
Section~\ref{sec:minterminal}.
\begin{theorem}[A lottery extended to separate menus]\label{thm:extend24}
If $v_j\le1/2$, the other orientation satisfies
\begin{align}
 4v_i(1-g)
 &\le (g-1/2)(g-L)
       -\frac1{g-L}\int_{1/2}^g(k_i(y)-L)^2\,dy
       \label{eq:improved24}\\
 &\le (g-1/2)(g-L)-\frac{(g-A)^3}{3(g-L)} .\nonumber
\end{align}
In particular $g>17/20$ in this case, with no restriction on $v_i$.
\end{theorem}
\begin{proof}
Write $v=v_i$, $q=q_i$, $k=k_i$. For almost every $x>T$,
$y>1/2$ the reverse second price $D(x,y)$ is at least $g$,
by $v_j\le1/2$ and dominance. On $1/2<y<g$ the first price
is $p=x$ and $u\ge g$. Use compact $K$ of positive measure
with both excesses in $[g,g+2h]$ as above.
Fix small $\eta>0$, then $h$ small enough that on
$v+\eta<r<g-\eta$ the terminal menu on $K$ is strict,
and take $0<\epsilon<\eta/2$.
On $t\in K$, $0<r<\min(v,g-\eta)$ use
\[
  (y-q(r))_+ + (x-t+\delta f(r,y))_+ .
\]
For $y\le q(r)$ set
\[
 f(r,y)=\max\left\{0,\,
   \frac{g-r}{g-L}\frac{y-1/2}{q(r)-1/2},\,
   1-\frac{q(r)-y}{\epsilon}\right\},
\]
omitting the middle term on $q(r)<1/2+\epsilon$.
Put $f=1$ above $q(r)$. For $r<L$ this convention omits the
middle term automatically. Thus $0\le f\le1$ and the branch
with the first good is convex with permissible slopes for small
$\delta$. On $v+\eta<r<g-\eta$, $t\in K$, add exactly the
strict-menu row of Section~\ref{sec:minterminal}.
All other forward menus are unchanged.

For $1/2<y<g$ let
\[
 \kappa_\epsilon(y)=
 \min\{g-\eta,\,|\{r<g:q(r)<y+\epsilon\}|\}.
\]
In the reverse taper of Section~\ref{sec:minterminal} use as its
starting point $w(y)=\max\{k(y),\kappa_\epsilon(y)\}$ in place
of the previous starting point $k_\delta(y)$. If $k(y)>g-\eta$ use the joint price rise instead.
On $x\in K$ use these changes for $1/2<y<g$.
At $y\ge g$ use the earlier joint rise when $p<x+\delta$.
On $x\notin K$ within $\delta$ of $K$ use the joint rise
for $y>1/2$. On $1/2-\epsilon<y\le1/2$ use
the joint rise within distance $\delta$ of $K$.

Here the joint rise adds $\delta$ to $p,S$.
In the last thin strip the ramp requires $q(r)<1/2+\epsilon$,
hence $r<L+(1/2-L)/2$ for sufficiently small $\epsilon$ by
Theorem~\ref{thm:exactcurve} and monotonicity. Thus $y>r$
and $x>t-\delta$ rule out a reverse bundle by dominance
for small $\epsilon,\delta$. A reverse second singleton is
also impossible. On $1/2<y<g$ we have $D,u\ge g>r$ even
when $x\notin K$ and $x>t-\delta>T$. Wherever the final
ramp is positive or the constant part applies, the taper equals one
at a changed separate report, since $r\le\kappa_\epsilon(y)$,
unless the joint rise is used. The middle term
is bounded above by $(g-r)/(g-L)$ on $y\le q(r)$,
and is thus covered by the taper because $w(y)\ge L$,
$u\ge g$. For $y\ge g$ we have $y>r+\eta$ up to endpoints,
and the earlier joint-rise check applies. For the strict
row the same bounds hold as in Section~\ref{sec:minterminal}.
This excludes reverse first demand against new first awards.
Any new fractional second award on the forward side also has
the first good, and the reverse second singleton is excluded
in each case. New reverse second awards on the taper are safe
since $w\ge k$. The usual repair now applies.

First let $\delta\downarrow0$ at fixed $K,\eta,\epsilon,h$,
then $\epsilon\downarrow0$, then $h\downarrow0$ and finally
$\eta\downarrow0$. The price distribution has at most countably
many atoms, so $w(y)\to k(y)$ almost everywhere.
The joint-rise exceptions $k(y)>g-\eta$ have length at most
$\eta$ because $k(y)\le y$. The thin strip costs $O(\epsilon)$
in the rate, and the part $y\ge g$ costs $O(h)$ as before.
After normalizing by $\int_K c(t)\,dt$, the reverse cost is
therefore bounded above in the limit by
$\int_{1/2}^g(k(y)+g)/2\,dy$. These estimates are uniform in
the choice of $K$ at each $h$ after taking the first two limits.
All utility differences divided by $\delta$ are uniformly bounded.

For the forward gain omit the nonnegative top edge.
The constant part on separate menus gives
$v(1-g)+\int_{1/2}^g k(y)\,dy$ in the limit.
In addition, integrating the middle term on $1/2<y<q(r)$
and the strict row up to $g$ gives at least
\[
 \int_L^g\frac{(g-r)(\min(q(r),g)-1/2)}{2(g-L)}\,dr
   =\int_{1/2}^g\frac{(g-k(y))^2}{4(g-L)}\,dy.
\]
This uses Fubini on the strict sublevels and bounded convergence
at the omitted endpoints. The normalized gain cannot exceed the
cost. Completing the square gives the first inequality.
Proposition~\ref{prop:recipcaps} implies
$k(y)\ge L+(y-A)_+$ and $v\ge g-A+L$, proving the second.
For $77/100\le g\le17/20$ the difference
\[
 4(g-A+L)(1-g)-(g-1/2)(g-L)+\frac{(g-A)^3}{3(g-L)}
\]
is strictly positive. Indeed it increases with $L$, and substituting
$L=195/1000$ gives a decreasing function of $g$ with positive
value at $17/20$. For the derivative, the first term decreases
and the derivative of the fraction is at most $(g-A)^2/(g-L)$,
less than $2g-1/2-L$. This proves the claim.
\end{proof}

\paragraph{A further increase to $7/8$.}
In fact under the same hypotheses $g>7/8$.
Suppose $17/20<g\le7/8$ and put
\[
 D_1(y)=g-L-(y-A)_+,\qquad
 H(y)=\frac{y-1/2}{2D_1(y)}\quad(1/2\le y\le g).
\]
In the middle ramp replace $g-L$ by $D_1(q(r))$, and in the
strict row by $D_1(g)$. These changes still fit under the reverse
taper. Indeed on $1/2<y<g$, either the taper is one or it is
at least $(g-r)/D_1(y)$ since $k(y)\ge L+(y-A)_+$.
For $1/2\le y\le q\le g$,
$(y-1/2)D_1(y)\le(q-1/2)D_1(q)$, by differentiation on
each piece and $g<A+1/2-L$.
This gives the required comparisons with $q=q(r)$ or $q=g$.
The middle ramp never exceeds one since $q(r)\le A+(r-L)_+$
and $r\ge L$ when used. For the strict row one has
$r>v+\eta\ge g-A+L+\eta$, giving a uniform margin below one
at $y=l_i(t)$ and hence at all winning points above that kink
for sufficiently small $\delta$. The other capacity checks are
unchanged.

Now the additional normalized forward gain is at least
\[
 \int_L^g(g-r)H(\min(q(r),g))\,dr
 =\frac12\int_{1/2}^g (g-k(y))^2 H'(y)\,dy .
\]
The residual at $y$ is bounded by $1/(8H'(y))$ by completing
the square in $g-k(y)$. Integration of the two pieces yields
\[
 4(g-A+L)(1-g)\le 4v(1-g)
 \le (A-1/2)(g-L)+
 \frac{(g-L)^3-(A-L)^3}{3(g-L+A-1/2)} .
\]
The first expression decreases and the last increases on this
interval. For the fraction this follows from the derivative
in $g-L$ and the nonnegative numerator. At $g=7/8$ even
replacing $L$ by the smaller $39/200$ leaves the first expression
larger by more than $5/1000$. The replacement increases the last
expression since its integral is the sum of a term proportional to
$g-L$ and the integral of $D_1(y)^2/(g-L+A-1/2)$ above $A$,
both increasing as $L$ decreases. This contradiction proves
the claim.
\subsection{Singleton prices and the smallest terminal barrier}\label{sec:cap24}
\subsubsection{An upper bound from two opposite singleton prices}
\label{sec:cornercap}
Retain the hypotheses of Theorem~\ref{thm:allfour}.
A superscript on $l$ denotes the first physical good in the
orientation. Keep $i$ forward and $j$ reverse, in physical order
$X,Y$. The following bound couples $i$'s price for $Y$ and
$j$'s price for $X$. The other two prices need no changes.

\begin{proposition}[An upper bound from opposite singleton prices]\label{prop:cornercap}
Put
\[
 g=\min\left(T,\operatorname*{ess\,inf}_{a>T}l_i^X(a),
                  \operatorname*{ess\,inf}_{a>T}l_j^Y(a)\right),
 \qquad d=T-g.
\]
Almost everywhere,
\[
 p(x,y)\le \max\{T,x+d\},\qquad
 B(t,r)\le \max\{T,r+d\}.
\]
If all four terminal barrier excesses are at least $T$ almost
everywhere, then they are all one almost everywhere. For each
orientation and almost every $t>T$ the prices are separate at
$t,q_i(r)$, where $q_i$ is the inverse price in
Section~\ref{sec:entirebarrier}. Here $q_i(r)\le T$ for $r<T$,
and $q_i(r)=r$ for $r>T$. In particular the auction on the
square of rival values above $T$ has separate prices equal to
the rival's values.
\end{proposition}

\begin{proof}
Cut both singleton prices down to the indicated bounds wherever
necessary, leaving all other prices fixed. The changes can
introduce premiums. Any new purchase must be a singleton.
Suppose the reverse buyer newly takes $X$ at
$t>\max(T,x+d)$. Dominance precludes a forward first singleton.
If the old $k=C-B$ is at least $t$, the new upgrade is at least
$t$ too. Otherwise the full barrier gives
$C\ge H_i^X(t)\ge t+g$. Indeed, if $C<H_i^X(t)$ then a positive
area of reports with $k<x'<t$, $x'+y'>C$ and $p(x',y')<t$
would require the first good for both buyers in the old auction.
By dominance $C\ge t+r$ as well. Hence
\[
 C-B_{\rm new}\ \ge\ t+\max(g,r)-\max(T,r+d)=t-d>x,
\]
excluding a forward bundle. Interchanging bidders and goods
gives the same check for the cut of $B$. All comparisons here
are off null sets, so the simultaneous repair applies.
Every nontrivial cut improves revenue strictly by
\eqref{eq:cutpremium}, taking a positive lower bound smaller
than $L$ for the upgrade over the singleton whose price falls; this upgrade is at least $t-d>g>L$ by the display above.
This proves the bounds.

In the stated special case $d=0$ in each pairing. Thus all first
prices equal the first rival value whenever it exceeds $T$,
so the definition of the full barrier gives $H_i^X(t)=t+1$
almost everywhere on that interval, for every orientation.
Equations~\eqref{eq:fullswitch} and~\eqref{eq:entirebarrier}
and the simplified supremum following them now give separate
prices throughout. The bounds on $q_i$ follow from the cap
and dominance.
\end{proof}

\paragraph{Where a positive terminal markup can originate.}
Keep the pairing of Proposition~\ref{prop:cornercap}. Write $o$
for each of the two orientations $(i,X)$ and $(j,Y)$, always in
the physical order starting with its indicated good. For the
current orientation use $P,B,C$ for its prices and $p,D,S$
for those of the other bidder in this same physical order.
Define
\[
 M_o(t,r)=\big(t+\min(B(t,r),T)-C(t,r)\big)_+,
 \qquad
 m_o(t)=\operatorname*{ess\,sup}_{0<r<1}M_o(t,r).
\]
Then
\begin{equation}\label{eq:sourcecap}
 \max_o\operatorname*{ess\,sup}_{t>T}m_o(t)
 =
 \max_o\operatorname*{ess\,sup}_{p(x,y)>T}(p(x,y)-x)
 =:d_*\le d ,
\end{equation}
with an empty supremum read as zero.
In particular one must distinguish the actual markup $d_*$
from the upper bound $T-g$.

To see the lower bound on the right-hand supremum, for $t>T$
and $0<a<M_o(t,r)$ the type $(t-a,y)$ for every $y>T$
strictly prefers the bundle, since
$t-a>C-B$, $t-a+y>C$ and $t-a<P$. Thus
$p(t-a,y)\ge t$ almost everywhere in these variables by
compatibility and Fubini. For the other bound, repeat the
simultaneous cuts with the left-hand supremum $d_0$ in place
of $d$. When $r\ge T-d_0$ use $C\ge t+r$. When $r<T-d_0$
the new $B$ equals $\min(B,T)$ and the definition of $d_0$
gives $C-B_{\rm new}\ge t-d_0$. These bounds exclude conflicts
and any nontrivial cuts are profitable, proving
\eqref{eq:sourcecap}.

\paragraph{A test of the width of the source.}
For any $0\le b<d_*$ put $C_a=t+\min(B,T)-a$.
In the following inequality $Q(P,B,C)=-F_C(P,B,C)$ is evaluated
at the original singleton prices and the indicated intermediate
bundle price. One has
\begin{align}
 &\sum_o\int_T^1\int_b^{m_o(t)}
 (3t-2)(1-T)\left(\frac{1+T}{2}-a\right)\,da\,dt
 \nonumber\\[-1mm]
 &\qquad\le
 \sum_o\int_T^1\int_0^1\int_b^{M_o(t,r)}
 Q(P,B,C_a)\,da\,dr\,dt ,\label{eq:sourcewidth}
\end{align}
where every inner integral is zero if its upper limit is below
$b$.

Indeed first raise $C$ to at least $t+\min(B,T)-b$ on $t>T$
in both indicated orientations. This merely removes assignments
and keeps a discount since $P\ge t$. The cost is the right
side of \eqref{eq:sourcewidth}. Next perform the simultaneous
singleton cuts with bound $b$ instead of $d$.
The proof of \eqref{eq:sourcecap} now gives feasibility.
For almost every $(t,a,y)$ with $t>T$, $b<a<m_o(t)$ and $y>T$,
one has $p(t-a,y)\ge t$ as above. Equality has zero
three-dimensional measure by the change of variables
$(t,a,y)\mapsto(t,t-a,y)$. Thus a reverse first-price cut
passes through level $t$ at $(x,y)=(t-a,y)$, contributing
at least $(3t-2)(y-a)$ per unit price change.
For this estimate the reverse bundle price is at least $x+y$
and the reverse second price is at least $y$. In the derivative
calculation of \eqref{eq:cutpremium} one can use $y-a$ as the
lower bound for both $S-t$ and $D$. In the case $S-t>1$,
$t<D$, the estimate follows directly from
$1/2-2t+2D-3D^2/2\le -(3t-2)D$, since the difference after
adding $(3t-2)D$ is
$1/2-2t+3tD-3D^2/2\le (1-t)(1-3t)/2$.
The other cuts give nonnegative gains. Integrate in $y$ to get
\eqref{eq:sourcewidth}. All changes here are bounded measurable
and the null profiles can be repaired simultaneously.

\begin{corollary}[A plateau of the inverse price]\label{cor:sourceplateau}
Take $g$ to be the minimum of $T$ and the four essential
infima of the terminal excesses, and put $d=T-g$.
If $d_*=d>0$ for a pairing, then in at least one of its two
orientations with terminal excess of essential infimum $g$,
\[
 \big|\{0<r<g:q_o(r)=T\}\big|
 \ \ge\
 \frac{(3T-2)(1-T)((1+T)/2-d)}
 {(3T-1)(1-T)+2(3T-2)d-3d^2/2}>0 .
\]
Here $q_o$ denotes the second price on $r<g$, independent of
$t>T$ in this orientation.
\end{corollary}
\begin{proof}
Set $b=d-h$ for small $h>0$. On $M_o>b$ one has $C-B<t$,
hence
\[
 t+g\le t+l_o(t)\le C<t+g+h,\qquad
 r<g+h,\qquad B>T-h .
\]
Thus orientations with strictly larger essential infimum
disappear. On $r<g$, $P=t$ and $B=q_o(r)\le T$. The length
of the set $\{0<r<g:q_o(r)>T-h\}$ converges to the width on
the left of the asserted bound by continuity of measure from above.
For $M_o>a>b$, $r<g$, the cost integrand is uniformly
\[
 Q(P,B,C_a)=
 2t-1-(3t-2)g+(3g-2)d+3d^2/2+O(h).
\]
This affine function of $t$ before the error term is decreasing
because $g>2/3$, so its maximum occurs at $T$ and equals
the denominator shown above. The additional $r\in[g,g+h)$
contribute $O(h)$ per $(t,a)$ by bounded derivatives.
The gain integrand is bounded below by the numerator.
Integrate over the same sets $b<a<m_o(t)$ on both sides of
\eqref{eq:sourcewidth}. Their total measure is positive for
every $h>0$ by the definition of $d_*$. Divide by that measure
and let $h\downarrow0$ to obtain the bound.
\end{proof}

\paragraph{Adding the sum boundary to the width test.}
Under the assumptions of Corollary~\ref{cor:sourceplateau},
a further necessary inequality is
\begin{align}
 &(3T-2)\left[g(1-g)+\frac{(1-T)^2}{2}\right]
 \nonumber\\
 &\quad\le (A-L)\left[(3T-1)(1-T)+2(3T-2)d-3d^2/2\right]
       -(3g-2)d^2/2-d^3 .\label{eq:sumcorner}
\end{align}
In particular the case $d_*=T-g>0$ is impossible for
$T\ge49/50$.

For the proof select the orientations in this pairing for
which $\lim_{r\uparrow g}q_o(r)=T$ and whose terminal
excess has essential infimum $g$. There is at least one by
Corollary~\ref{cor:sourceplateau}. Fix $0<h<d$.
On an unselected orientation use the changes proving
\eqref{eq:sourcewidth} with $b=d-h$. Its cost is $O(h)$ per
$(t,a)$ with $b<a<m_o(t)$, because $M_o>b$ then requires
$g\le r<g+h$ for all sufficiently small $h$, just as in the
preceding proof. Its gain on those levels is bounded uniformly
below by a positive constant. Here we count the cost of raising
$C$ in the orientation and the gain of cutting the corresponding
reverse singleton $p$.

On a selected orientation first raise $C$, where necessary
on $t>T$, to
\[
 t+\min(B,g+h).
\]
This keeps a discount. After all bundle changes cut $p$ in
the selected orientation to at most
\[
 \max\{T,x+\min(d-h,(y-g-h)_+)\}.
\]
A new first singleton requires $t>T$, $t>x$ and either
$t>x+d-h$ or $t+g+h>x+y$.
The first alternative excludes a forward bundle since the
other singleton cut ensures
$B_{\rm new}\le\max(T,r+d-h)$, and when $r<T-d+h=g+h$
the new bundle price is at least
$t+\min(B,T)-d+h$.
The second alternative excludes a bundle by the raised
bundle price or by the new upgrade being at least $t$.
For unselected orientations the stronger cut of the opposite
singleton can only help the earlier check. Thus the two changes
together are feasible after repair.

Write $l=l_o(t)$ in a selected orientation. Any cost requires
$C-B<t$ and therefore $C\ge t+l$. Integrate the cost in levels
$t+\sigma$ with $l<\sigma<g+h$. Each such level has
$r<\sigma$, $B>\sigma$. The portion $r\ge g$ contributes
$O(h)$ per level. On $r<g$ we have $P=t$ and
$B=q_o(r)\le\min(T,A+(r-L)_+)$ by
Proposition~\ref{prop:recipcaps}. The cost per level on this part
is bounded above, uniformly up to $O(h)$, by
\[
 \int_{g-A+L}^g
 \left[2T-1-(3T-2)g+(3g-2)v(r)+\tfrac32v(r)^2\right]dr,
 \quad v(r)=\min(d,A+r-L-g).
\]
Indeed the derivative $Q$ at $P=t$, $C=t+\sigma$ decreases
in $t$, increases in $B\ge\sigma$ and is positive there.
The integral evaluates to the right side of \eqref{eq:sumcorner}.

For every such $(t,\sigma)$ the cut of the reverse singleton
crosses level $t$ at both families
\[
 \sigma<y<T,\quad x=t+\sigma-y,
 \qquad\text{and}\qquad
 T<y<1,\quad x=t+\sigma-T ,
\]
almost everywhere in the three variables.
Indeed a positive length of $r<g$ has
$q_o(r)>T-(\sigma-l)$. On these reports $P=t$,
$C=t+l$ by \eqref{eq:entirebarrier}, and the indicated type
$(x,y)$ strictly wants the bundle since
$x>t+l-q_o(r)$ and $x+y>t+l$. Thus $p(x,y)\ge t$,
with equality null by the same change of variables as before.
The new cap is strictly below $t$ in both families.
Both changes of variables to $(t,x,y)$ have absolute Jacobian
one and their images are disjoint. The derivative estimate in
\eqref{eq:sourcewidth} gives a total gain per $(t,\sigma)$
of at least
\[
 (3t-2)\left[\sigma(T-\sigma)+
             \int_T^1(y+\sigma-T)\,dy\right]
 =(3t-2)\left[\sigma(1-\sigma)+(1-T)^2/2\right].
\]
If \eqref{eq:sumcorner} failed, the selected orientations would
give a strictly positive net gain for sufficiently small $h$,
as their sets of levels have positive area. The unselected
orientations have nonnegative net gain. This proves the inequality.

For the numerical cutoff put $w=1-T$. Replace
$A-L=\sqrt2/3$ by $59/125$, increasing the right side.
The left side minus the resulting right side is
\[
 d^2\left(\tfrac32w+\tfrac{26}{125}-\tfrac12 d\right)
 +d\left(6w^2-\tfrac{271}{125}w+\tfrac7{125}\right)
 +w\left(\tfrac32w^2-\tfrac{521}{250}w+\tfrac7{125}\right).
\]
Every parenthesis is positive for $0<w\le1/50$, $0<d\le13/40$, proving the asserted exclusion. Here $d=T-g<1-39/50$ by Section~\ref{sec:minterminal}.

\paragraph{Which prices move in the preceding comparisons.}
In the orientation $(i,X)$ the notation is $(P,B,C)$ and
$(p,D,S)$ in order $X,Y$. In the paired orientation $(j,Y)$
these become $(D,p,S)$ and $(B,P,C)$ in order $Y,X$, with
the corresponding coordinate swap. The bundle increases thus
change only $C,S$. The singleton cuts then change only $p,B$.
In particular $D$ in the derivative bound for the cut of $p$
stays fixed and at least $y$, and $S$ is no smaller than its
original value. The cost of raising $S$ is counted in the other
orientation. The same checks apply after swapping the labels.
In a mixed pair the cut with the extra sum restriction always
imposes at least as low a price as the ordinary markup cap.
A smaller opposing singleton price only increases the upgrade
over that singleton, so it preserves the capacity check.

\subsubsection{Equality of the full excesses near their minimum}
\label{sec:corneragree}
Now keep a fixed physical item order for both bidders. Take $g$
to be the minimum of $T$ and all four essential infima as in
Corollary~\ref{cor:sourceplateau}. Suppose $g<T$, and write
$b_i=\lim_{r\uparrow g}q_i(r)$ and $b_j=\lim_{r\uparrow g}q_j(r)$.
Both belong to $(g,T]$ by the uniform price increase and common
terminal cap. Then almost everywhere on $t>T$,
\[
 l_i(t)<b_i\quad\Longrightarrow\quad l_j(t)\le l_i(t).
\]
In particular the two excesses are identical wherever the smaller
is below $\min(b_i,b_j)$. This assertion applies to the full
excesses, without truncation at $1/2$.

Indeed for $t>T$ and $g<r<b_j$,
\begin{equation}\label{eq:cornerpin}
 P_i(t,r)>t\quad\Longrightarrow\quad C_i(t,r)=t+r
 \qquad\text{almost everywhere}.
\end{equation}
Suppose instead $C>t+r$. By the sum cap
$P\le\max(T,t,t+r-g)$ from Section~\ref{sec:entirebarrier}
applied with the bidders reversed, the upgrade $l=C-P$
is strictly above $g$. For $x>T$ and $y>g$ the reverse
second price $D(x,y)$ is at least $b_j$: on $y<g$ it equals
$q_j(y)$, and the price truncated below at $A$ is nondecreasing
in $y$ by \eqref{eq:asymallprice}.
Use the lottery in Section~\ref{sec:lotterytest} with
$g<a<l$ so close to $l$ that $P+a>t+r$ and with the
parameter $u$ there smaller than $P-t$.
A new award requires $x\ge P-u>t$, $y\ge a>g$ and
$x+y\ge P+a>t+r$. These inequalities exclude a reverse first
singleton and a bundle by dominance. The reverse second
singleton is excluded by $D\ge b_j>r$. The strict gain in
that lottery test now gives a contradiction. Its parameter
choices can be made rational, as in the original proof.

If $l_i(t)<\min(l_j(t),b_i)$ on a positive measure set, take
$l_i(t)<r<\min(l_j(t),b_i)$. In bidder $j$'s menu
$P_j>t$ by \eqref{eq:fullswitch}, so
$C_j=t+r$ by \eqref{eq:cornerpin} with bidders exchanged.
Yet $B_j>r$ by the uniform increase below $T$, so $C_j-B_j<t$,
which forces $C_j\ge t+l_j(t)>t+r$. This proves the assertion.
In particular where the two excesses agree at $l<\min(b_i,b_j)$,
both bundle prices equal $t+r$ for almost every
$l<r<\min(b_i,b_j)$.

\subsubsection{A bound depending on the other reported value}
\label{sec:cornershape}
The following comparison changes just one forward bundle price
schedule and one reverse first price schedule. For $t>T$, put
\[
 m_t(y)=\operatorname*{ess\,sup}_{0<r<1}
       \big[t-C(t,r)+\min(B(t,r),y)\big]_+,
 \qquad D_*(y)=\operatorname*{ess\,sup}_{T<t<1}m_t(y).
\]
These are measurable by integration of superlevel indicators.
Both are nondecreasing and $1$-Lipschitz in $y$, by taking the
same bounds through the essential suprema. For almost every
$t$ we have $m_t\le D_*$ simultaneously at every $y$, first
at rational arguments and then by continuity. A positive
contribution requires $C-B<t$, whence $C\ge t+g$.
Thus $D_*(y)\le(y-g)_+$.
In fact for almost every $y$,
\[
 D_*(y)=\operatorname*{ess\,sup}_{x:\,p(x,y)>T}(p(x,y)-x).
\]
For the lower bound on the right side take $0<a<m_t(y)$.
A positive length of $r$ has $t-a>C-B$ and $t-a+y>C$,
so $p(t-a,y)\ge t$ almost everywhere in these variables.
Applying Fubini after the substitution $x=t-a$ proves the bound.

To prove the converse and obtain a family of tests, take any
nonnegative, nondecreasing $1$-Lipschitz function $f$ on $[0,1]$.
On $t>T$ raise $C$ where necessary to $t+B-f(B)$.
Then cut $p$ where necessary to $\max(T,x+f(y))$.
The first change only removes allocations and preserves
the discount. Every added award is a reverse first singleton
and requires $t>T$, $x<t-f(y)$. Since
\[
 B-f(B)\ge\min(B,y)-f(y)
\]
by the slope bounds, the new forward bundle is excluded
either by its upgrade if $B\le y$ or by its total price if
$B>y$. A forward first singleton is impossible by dominance.
Taking $f=D_*$ requires no bundle increase, since
$t-C+\min(B,y)\le D_*(y)$ simultaneously for every $y$
at almost every $(t,r)$ by continuity. Thus strict profitability
of nontrivial cuts proves the converse.

For arbitrary $f$ this gives the necessary inequality
\begin{align}
 &\int_T^1 (3t-2)\int_0^1\int_{f(y)}^{m_t(y)}
      (y-a)\,da\,dy\,dt
 \nonumber\\
 &\qquad\le
 \int_T^1\int_0^1\int_{C(t,r)}^{t+B(t,r)-f(B(t,r))}
      Q(P(t,r),B(t,r),z)\,dz\,dr\,dt .\label{eq:shapeupper}
\end{align}
As above a reversed interval contributes zero.
Indeed the right side counts the bundle cost. In the left
integral $x=t-a$ belongs to $(0,1)$ because $m_t(y)\le(y-g)_+$
and $t>T$. The reverse price cut crosses level $t$ by the
strict demands just used, ignoring the null set of equality.
Its gain rate is at least $(3t-2)(y-a)$ by the derivative
bound in \eqref{eq:sourcewidth}. This proves
\eqref{eq:shapeupper} using the same repair.
In particular $f=(D_*-h)_+$ is admissible for every $h>0$.
This test retains the dependence on $y$ which a constant
markup bound discards.

\subsubsection{Separating the pressure that persists after both price cuts}
\label{sec:cornerdirect}
Continue in the same item order, with $g<T$. Define
\[
 b(r)=\max\left(A,r,
  \operatorname*{ess\,sup}_{S(x,y)<\min(T,p(x,y))+r} y\right),
 \qquad b^+=\lim_{r\downarrow g}b(r).
\]
If $b(r)>A$, then $B(t,r)\ge b(r)$ for almost all $t>T$.
Indeed the reverse type has $r>S-p$ and $t+r>S$ on
the set in the supremum, so it gets the second good by discount.
The term $r$ is covered by dominance. The cap of
Proposition~\ref{prop:cornercap} gives $b^+\le T$.
For $r<g$, $b(r)=\max(A,q_i(r))$ since $S-p<r$ and
$y>r$ then imply $p\le T$ by the terminal sum cap.
In particular $b^+\ge b_i>g$.

Write
\[
 D_0(y)=\operatorname*{ess\,sup}_{0<r<1}
      [\min(b(r),y)-\max(g,r)]_+,
 \qquad F_0(y)=y-D_0(y).
\]
Both are nondecreasing and $1$-Lipschitz.
For $g\le y\le b^+$ we have $D_0(y)=y-g$, by taking
$r$ just above $g$. Also $F_0(b(r))\le\max(g,r)$ almost
everywhere, by applying the defining inequality simultaneously
for every $y$ by continuity.

\begin{proposition}[Pressure after both cuts]\label{prop:cornerflat}
One has $D_*\le D_0$.
Write
\[
 G_*=(3T-2)g,\qquad Q_*=2(2-T-g)-\tfrac32(2-T-g)^2.
\]
If $G_*>Q_*$, then
\[
 m_t(y)\le b^+-g
 \quad\text{for a.e. }(t,y)\text{ with }t>T,\ F_0(y)<b_j,
\]
provided $l_i$ has essential infimum $g$ on $(T,1)$.
In fact on this range $D_0(y)=\min((y-g)_+,b^+-g)$.
The size inequality holds, for instance, when $g\ge17/20$
or when $g\ge39/50$ and $T\ge89/100$, by monotonicity in
both arguments and substitution at the endpoints.
\end{proposition}
\begin{proof}
For any nonnegative nondecreasing $1$-Lipschitz $f$, put
$F(y)=y-f(y)$, $w(t,r)=\min(B(t,r),b(r))$. On $t>T$ raise
$C$ where necessary to $t+F(w)$, preserving the discount.
Then cut the two singleton prices to at most
\[
 p_{\rm cap}(x,y)=\max(T,x+f(y)),\qquad
 B_{\rm cap}(t,r)=\max\big(b(r),\sup\{z:F(z)\le r\}\big)
 \quad(t>T).
\]
Use zero for an empty supremum. By continuity and monotonicity,
$F(B_{\rm new})\le\max(F(w),r)$ on $t>T$.
Thus the changed bundle price is at least
$t+B_{\rm new}-f(B_{\rm new})$ there, excluding any conflict
with a newly awarded reverse first singleton as in
Section~\ref{sec:cornershape}.
A new forward second singleton has $y>B_{\rm cap}\ge r$ and
$F(y)>r$. A reverse second singleton is impossible.
If $p_{\rm new}>T$, then $S-p_{\rm new}\ge F(y)>r$,
excluding a reverse bundle. If $p_{\rm new}\le T$, such a
bundle would require $S<p_{\rm new}+r\le\min(p,T)+r$,
excluded by $y>b(r)$. This verifies both cuts simultaneously.

For $f=D_0$ the bundle increase is unnecessary. Indeed if
$C-B\ge t$ this is immediate. Otherwise $C\ge t+\max(g,r)$
and $F_0(w)\le F_0(b(r))\le\max(g,r)$.
As both cuts have nonnegative gains, strictly positive when
nontrivial, the cap for $p$ proves $D_*\le D_0$ by the
essential supremum identity above and continuity.

Set $d_0=b^+-g$ and
\[
 \phi(y)=(D_0(y)-d_0)_+(b_j-F_0(y))_+,
 \qquad f_h=D_0-h\phi,\qquad 0<h<1 .
\]
Then $f_h$ and $y-f_h(y)$ are nondecreasing, because the
increase in $\phi$ between any two points is at most the
increase in $D_0$, and its decrease is at most the increase in
$F_0$. Also $f_h\ge0$. Use the preceding changes, divide by $h$
and let $h\downarrow0$. The bundle cost on each $(t,r)$ tends
to zero unless
\[
 \phi(w)>0,\qquad C=t+F_0(w).
\]
On this set $w>b^+$, hence $r>g$ by monotonicity of $b$.
Consequently $w=b(r)$, $F_0(b(r))=r$ and $C=t+r$, by
dominance and the bound just proved on $F_0(b(r))$.
The cost rate there is
$Q(P,B,C)\phi(b(r))$. It is bounded above by
$Q_*\phi(b(r))$: at fixed $C$, the derivatives of $Q$
in $P$ and $B$ are $3P-2$ and $3B-2$, both nonnegative.
At $P=B=1$ we obtain $2(2-C)-3(2-C)^2/2\le Q_*$ since
$4/3<T+g\le C\le2$. The limiting integral follows by bounded
convergence, using the utility formula for a uniform bound.

The reverse gain has lower limiting rate
\[
 \int_T^1(3t-2)\int_{\{y:m_t(y)=D_0(y)\}}
 F_0(y)\phi(y)\,dy\,dt ,
\]
by the cut estimate of \eqref{eq:shapeupper}. It holds also
with the simultaneous cut of $B$ since $p$ and $B$ concern
different buyers. At every cost point outside a null set we
have $m_t(b(r))=D_0(b(r))$. Indeed the defining inequalities
for $m_t$ hold simultaneously for every $y$ for almost every
$(t,r)$, and $b(r)-r=D_0(b(r))$ there.
For each regular $t$, the map $r\mapsto b(r)$ on this cost set
has inverse $F_0$, which is $1$-Lipschitz. Hence it does not
decrease length. More explicitly, for every Borel set $J$ the
measure of cost points with $b(r)\in J$ is at most the outer
measure of $F_0(J)$, at most $|J|$ by the interval covering
definition. Approximation by nonnegative simple functions
therefore shows that the gain covers the cost with a strictly
larger coefficient wherever $\phi(b(r))>0$, since
\[
 (3t-2)r\ge G_*>Q_* .
\]
Optimality forces the cost integral to vanish and hence the
displayed lower bound on the gain rate to vanish too.

Suppose $D_0(y)>d_0$ and $F_0(y)<b_j$ on a nonempty open
interval. For each such $y$ choose regular $r_n$ with
$\min(b(r_n),y)-\max(g,r_n)\to D_0(y)$.
Necessarily $r_n$ stays bounded away from $g$ on the right,
by the definition of $b^+$, and is eventually below $b_j$
by $F_0(y)<b_j$. Choose the sequence from the full-measure
set on which the preceding demand and price conclusions hold
for almost every $t$. For a positive measure of $t>T$,
$l_i(t)=l_j(t)$ is smaller than every sufficiently late $r_n$,
by the minimum hypothesis and Section~\ref{sec:corneragree}.
For those $t$, $P_i(t,r_n)>t$ and
$C_i(t,r_n)=t+r_n$ by \eqref{eq:cornerpin}. Also
$B_i(t,r_n)\ge b(r_n)$ since $b(r_n)>g$.
Thus $m_t(y)=D_0(y)$ for a positive measure of $t$.
Fubini now contradicts the zero gain integral, since
$F_0(y)\ge g$ on the interval. By continuity this excludes
every strict violation, and the formula follows by monotonicity
and the value at $b^+$.
\end{proof}

\begin{corollary}[An interval at the upper limit]\label{cor:corneratom}
Under the minimum and size hypotheses of Proposition~\ref{prop:cornerflat}
the left limit $b_i$ is equal to $b^+$, and $q_i(r)=b^+$
on a nonempty interval immediately below $g$, up to null sets.
The same holds for the opposite bidder in this item order.
\end{corollary}
\begin{proof}
Set $d_0=b^+-g$ and $R_*=\min(b_j,1-d_0)>g$.
By the formula in Proposition~\ref{prop:cornerflat},
$D_0(y)=d_0$ throughout $b^+\le y<R_*+d_0$.
Indeed $F_0$ is continuous and can first reach $b_j$ above
$b^+$ only at $b_j+d_0$. Thus $b(r)\le r+d_0$ for almost all
$g<r<R_*$ by $F_0(b(r))\le r$.

If $b(r)<r+d_0$ on positive measure in this range, choose
$g<R_1<R_2<R_*$ and $\eta>0$ with
$b(r)\le r+d_0-\eta$ on $(R_1,R_2)$ up to null sets.
This follows by monotonicity, taking an interval just left of
a point of strict inequality. Otherwise take any such $R_1,R_2$.
In this latter case $b(r)=r+d_0$ almost everywhere in the range.
Let $s$ equal one up to $R_1+d_0$, fall linearly to zero
at $R_2+d_0$ and stay zero thereafter. Put
\[
 f_h(y)=
 \begin{cases}
 \min(D_0(y),d_0-hs(y)),&y\le R_2+d_0,\\
 D_0(y),&y>R_2+d_0 .
 \end{cases}
\]
For sufficiently small $h>0$ this is nonnegative,
nondecreasing and $1$-Lipschitz. Use the simultaneous
changes of Proposition~\ref{prop:cornerflat}.

For clarity count only the reverse singleton gain on
$y=r+d_0$ for $g<r<R_2$. The gain per $dt\,dr$ is at least
\[
 (3t-2)r\,[m_t(r+d_0)-f_h(r+d_0)]_+
 \ \ge\ G_*\,[m_t(r+d_0)-f_h(r+d_0)]_+.
\]
Indeed the crossed levels $a$ of \eqref{eq:shapeupper}
satisfy $a\le D_0(r+d_0)=d_0$.
The bundle increase costs nothing for $r\ge R_2$ because
$y-f_h(y)$ agrees with $F_0(y)$ above $R_2+d_0$ and is
at most $R_2$ below it.
For $g<r<R_2$ let
$e=[w-f_h(w)-(C-t)]_+$ be the size of the bundle increase.
Then
\[
 e\le [m_t(r+d_0)-f_h(r+d_0)]_+
 \quad\text{almost everywhere}.
\]
In fact $w=b(r)$ since $b(r)\ge r>A$, and $b(r)\le r+d_0$.
Up to $R_1$ one has $f_h(w)=d_0-h$ whenever $e>0$, since
otherwise $f_h(w)=D_0(w)$. On $(R_1,R_2)$ either
$e=0$ by the strict gap and $h<\eta$, or $w=r+d_0$ in
the affine case. The claim follows from the definition of $m_t$
at the argument $r+d_0$, using the simultaneous inequalities
for all arguments as above. The bundle cost is at most
$Q_*e$, since the same bound on $Q$ holds along the whole
increase on $r>g$. Thus a coefficient at least $G_*-Q_*$ of the
displayed positive part remains after all these costs.

For $r<g$ an increase can occur only if $C-B<t$ and
$b(r)>b^+-h$. Indeed $w\le b^+$ there, and when $f_h(w)$
differs from $D_0(w)$ it equals $d_0-h$.
Also $C\ge t+l_i(t)$ whenever $C-B<t$. Hence the total
cost on $r<g$ per $dt$ is at most
\[
 M\,|\{0<r<g:b(r)>b^+-h\}|\,[h-(l_i(t)-g)]_+
\]
for a fixed bound $M$ on the absolute price derivative.

For almost every $t$ with $l_i(t)<g+h$, both excesses equal
$l_i(t)$ for small $h$. For such $t$ and every
$g<r<R_1$ one has $m_t(r+d_0)\ge b^+-l_i(t)$.
To check this take regular $r'$ just above $g$, with
$B(t,r')\ge b(r')\ge b^+$. For $r'<l_i(t)$ the full
price formula gives $C=t+l_i(t)$, since $g+h<b^+$.
For $r'>l_i(t)$ one has $C=t+r'$ by
\eqref{eq:cornerpin}. Let $r'\downarrow g$ through these
regular values. This proves the claim, including the case
$l_i(t)=g$. Thus the remaining gain per $dt$ is at least
\[
 (G_*-Q_*)(R_1-g)[h-(l_i(t)-g)]_+ .
\]
The common positive-part factor integrates to a positive
number by the definition of essential infimum. Optimality
therefore forces
$M\,|\{0<r<g:b(r)>b^+-h\}|\ge(G_*-Q_*)(R_1-g)$.
Let $h$ decrease to zero and use monotonicity of $b$ and
$b(r)=\max(A,q_i(r))$ below $g$. This gives the assertion.
Equality of the full excesses near $g$ makes the other bidder
eligible for the same proof.
\end{proof}

In particular, if $T\ge49/50$ and $39/50\le g<T$, both
plateaus in Corollary~\ref{cor:corneratom} have prices strictly
between $g$ and $T$. Indeed $b_i=T$ would give $d_*=T-g$
in the pairing containing $(i,X)$. For almost every $t>T$
with $l_i(t)$ sufficiently close to $g$, choose $r<g$ on the
plateau. Then $B=T$ and $C=t+l_i(t)$ by the full price formula,
so $M_o=T-l_i(t)$ approaches $T-g$ in the essential supremum.
This contradicts \eqref{eq:sumcorner}. The proof for $b_j$ is
the same in its own pairing. The argument does not rule out an
interior plateau.
\subsubsection{What must happen across a constant price}
\label{sec:jump24}
There is a further restriction on every plateau obtained above.
A small set of reverse reports with very low upgrades cannot by
itself support such a price.

Suppose $q_i=b>g$ on a nonempty interval immediately below $g$
and let $a=|\{0<r<g:q_i(r)<b\}|$. Thus $q_i=b$ almost
everywhere on $(a,g)$ and $b\le T$. Use $u(x,y)=S(x,y)-p(x,y)$
for the reverse second upgrade. For almost every $y>b$ one has
$u(x,y)\ge g$ for almost every $x$. In contrast, for each $\eta>0$,
\begin{align}
 &\liminf_{h\downarrow0}\frac1h
 \int_{b-h}^{b}\left|\left\{x:\ |u(x,y)-a|<\eta,\quad
             x<T+a-b+\eta\right\}\right|\,dy
 \nonumber\\
 &\hspace{24mm}\ge
 \frac{3b-2}{2}\int_T^1(t+g-b)\,dt>0.
 \label{eq:jump24}
\end{align}
In particular the reverse upgrade has no common two-sided
mean trace across this line. Here a common trace would be a function
of $x$ approached in mean absolute error over the shrinking strips
on both sides.

Indeed the simplified supremum for $q_i$ gives $u\ge g$ above
$b$, by taking countably many levels increasing to $g$.
For any $\epsilon>0$ sufficiently small it also gives $u\ge
a-\epsilon$ on $y>b-h$ for all sufficiently small $h$,
by using a regular level just below $a$ with price strictly
below $b$. All such statements hold up to null sets.

Choose $a<c<\min(g,a+\eta/2)$. Cut $B$ by $h$ at fixed
$P,C$ on $t>T$, $a<r<c$, with $0<h<b-g$.
Only second singleton purchases can be new, with $b-h<y<b$.
For those $y$ at all $x$, increase the reverse bundle price to
$\max(S,p+c)$, keeping both singleton prices unchanged.
This only removes awards and preserves the discount since
$D\ge y>g$. The new reverse menu cannot give the second good
when $r<c$, so the changes are jointly feasible after repair.

The forward gain divided by $h$ has lower limit at least
\[
 (c-a)(3b-2)\int_T^1(t+g-b)\,dt.
\]
Indeed $C=t+\min(b,l_i(t))\ge t+g$, and the singleton cut
has derivative $(3b-2)(C-b)$ in the direction of the cut,
including the separate endpoint for $t<1$. The utility formula
bounds the difference quotient uniformly. The cost of any reverse
rise is at most $2(c-u)_+$ since utility falls by at most this
price change before the factor two, and only the two upper edges
can contribute a loss. Wherever $u<c$, one has $p\le T$ on this
strip by the terminal sum cap and $y>g$. Thus
$x\le p+u-y<T+c-b+h$. For sufficiently small $h$ this is
below $T+a-b+\eta$. Also $a-\epsilon\le u<c$ there.
Bound the cost per such report by $2(c-a+\epsilon)$, apply
optimality, then let $\epsilon\downarrow0$. This gives
\eqref{eq:jump24}. Taking $\eta<(g-a)/2$ proves the trace claim.
The comparison does not assume that any individual $x$ has a
one-sided limit.
\subsection{Continuation of the price curve and tests of separate pricing}\label{sec:separate24}
\subsubsection{A one-sided continuation of the common onset curve}
\label{sec:continuation-local}
Assume the hypotheses of Theorem~\ref{thm:allfour}.
Use the terminal price $q$ on $0<r<z=27/40$ in one
orientation, and use physical order for the reverse prices
$p,D,S$ with $u=S-p$. Define
\[
 e=\min_{i=1,2}\operatorname*{ess\,inf}_{t,r}
     (C_i(t,r)-\max(t,r)),\qquad
 d(w)=A+w-G(w),\qquad
\]
\[
 Q_T(w)=\frac{1-T+3w\,d(w)(G(w)+d(w)/2)}
                   {2(1-T)+3w\,d(w)} .
\]
The labels here use the same goods order in both menus.
We have $L<e\le 1/2$. The lower bound follows from
\eqref{eq:reservecollar} and the uniform gap in $h(a)-a$
above $A$, applied in both item orders. For coordinates
bounded below $A$ by a fixed positive distance use $C_i\ge b_*$.
The terminal pure menus give the upper bound.

\begin{proposition}[A one-sided continuation of the onset curve]\label{prop:extendlocal}
In every orientation,
\[
    q(r)\le Q_T(r)\qquad
       (L<r<e,\ Q_T(r)<A).
\]
For $t>A$ one also has
$B_i(t,r)\ge q(\min(r,e))$ almost everywhere,
taking $q(e)$ by left continuity. In particular the
pre-switch pure second price $b_i(t)$ on $A<t<T$
satisfies $b_i(t)\ge \min(A,q(e))$ almost everywhere.
\end{proposition}
\begin{proof}
By the price cap \eqref{eq:priceupper} and the definition of the
common clipped floor, $p\le\max(A,x,x+y-e)$.
Indeed each clipped floor is at least $a+e$ almost everywhere
by the pure menu and $e\le1/2$, hence at every interior point
by monotonicity. Thus for $y>1/2$ and $u<e$,
\[
 p\le A,\qquad s=x+y\le S=p+u<A+e,\qquad D\le A,\qquad y\le A.
\]
The first assertion follows from $S\ge s$ and $y>e$.
The last follows from $S\ge y+e$, and the cap for the other item
then gives $D\le A$.
For $t>A$ and $0<w<\min(r,e)$, any such reverse report with
$u<w$ forces a reverse bundle, since $t>p$ and $r>u$.
Consequently $B_i(t,r)\ge q(w)$, by the simplified terminal
supremum and $w<1/2$. Take a countable set of $w$ and pass to the
left limit. This proves the asserted second price bound.

To see the pure-price consequence take $A<t<T$, $b_i(t)<A$.
For $r<e$, $C_i(t,r)\ge t+e>t+r$, $P_i(t,r)=t$
by \eqref{eq:fullswitch} and the clipped floor bound.
A strict menu therefore has $C_i(t,r)=H_i(t)$ by the lottery
test and the barrier lower bound. Its second price is $b_i(t)$
by the upgrade identity of Section~\ref{sec:allplateau},
applied also on the pure strip. A separate menu has second price
at most $H_i(t)-t<b_i(t)$ by the lottery test and strict
discount on the pre-switch pure strip. Applying the preceding
bound as $r\uparrow e$ proves the claim.

Here is the joint change for the curve inequality. The function
$Q_T$ increases strictly on $[L,1/2]$, since it is a weighted
average of $1/2$ and the increasing function $G(w)+d(w)/2$,
with strictly increasing relative weight on the latter.
It exceeds $A$ at $4/9$. Indeed
$G(4/9)=53/54$, $d(4/9)=7/54$ and
\[
 3w\,d(w)[G(w)-A+d(w)/2]-1/18=22/2187
 \quad(w=4/9),
\]
while $2(1-T)(A-1/2)<1/18$.

Lower the terminal price to
$\widetilde q(r)=\min(q(r),Q_T(r))$ on
$L<r<e$, $Q_T(r)<A$, keeping it unchanged elsewhere.
The result is nondecreasing, taking harmless endpoint versions.
Use separate prices $t,\widetilde q(r)$ on the changed menus.
The first award can only shrink. Indeed the old menu charged
$t,q(r),t+\min(q(r),l_i(t))$. Its revenue is at most the
separate revenue at $t,\min(q(r),A)$. When $q(r)>l_i(t)$,
first cut the second price to $l_i(t)>A$ at fixed bundle price
using $F_B\le0$, then use the separate-price comparison.

For $1/2<y<A$ let $k(y),v(y)$ be the lengths of the strict
sublevels at $y$ of $q,\widetilde q$ on $(0,z)$.
Then $k\le v$, and
\[
 v(y)>k(y)\quad\Longrightarrow\quad L\le k(y)<v(y)\le
 \min(e,4/9).
\]
Almost everywhere $u(x,y)\ge k(y)$, because $q(r)<y$ requires
$u\ge r$ by the defining essential supremum, using rational $r$
in the sublevel. Where $u<v(y)$, replace the reverse prices by
\[
 S'=\max(S,G(v(y))),\qquad p'=S'-v(y),\qquad D'=D .
\]
This is a legal discounted menu. In fact $v(y)\le4/9<D$,
$S'\ge S\ge D$, $p'\ge s-v(y)>x$, and
$p'\le A$ by $p\le A$ and $d(v)\ge0$.
Its second awards only shrink, since $D$ is fixed while $S,u$
weakly increase. A new reverse first singleton requires
$t>p'\ge s-v(y)\ge s-e$, excluding the forward bundle
by $C_i\ge t+e$ and the forward first singleton by $t>x$.
For a new reverse first award through a bundle the sum alone
precludes a forward bundle, but here $t$ could be smaller than $x$.
In fact such a new bundle award is impossible.
The reverse first-upgrade threshold $S'-D$ weakly increases,
as does $S'$, so a new first award requires the first singleton
test $t>p'$ in all cases.
On the forward side a new second award has $y>\widetilde q(r)$
and $r<e$. For $y<A$ the new reverse upgrade is at least
$v(y)\ge r$, and for $y>A$ the old upgrade was at least $e$.
Reverse second singletons are excluded by dominance.
This verifies capacity almost everywhere with the usual repair.

The reverse cost is at most
\[
 \int_{1/2}^A\int_{k(y)}^{v(y)}
       W(y,w)\,dw\,dy,\qquad
 W(y,w)=3w\,d(w)[G(w)-y+d(w)/2].
\]
For the verification, when $x<1/2$ we have $D=A$ on the
affected slices. Otherwise a small increase of $D<A$ at fixed
$p,S$ is strictly profitable and can add only a first good in
a reverse bundle. The forward bidder with $x<1/2$ cannot
purchase a first singleton and cannot buy a bundle by sum
dominance. When $x\ge1/2$ we have $S\ge s>1>G(4/9)$,
so $S$ will stay fixed. On each affected slice first increase
$S,p$ together up to $S=G(u)$ if necessary. This weakly improves
revenue by the conditional quadratic with $D=A$.
Now follow $S_w=\max(S,G(w))$, $p_w=S_w-w$ for $u<w<v(y)$.
The derivative of the revenue loss is $3w(A+w-S_w)$ by
the first-price derivative, since whenever $S_w$ rises
the joint derivative vanishes at $G(w)$.
The path stays discounted and $p_w\le A$ throughout.
The derivative is bounded by
$3w(A+w-\max(s,G(w)))_+$.
Integration over all $x$ gives the displayed $W$, since
$y<G(w)\le A+w$ and $A+w-y<1$.

By the separate-price comparison and integration of sublevels,
the forward gain is at least
\[
  \int_{1/2}^A\int_{k(y)}^{v(y)}
          2(1-T)(y-1/2)\,dw\,dy .
\]
On the region $k(y)<w<v(y)$ one has $Q_T(w)<y$ up to
null sets. This is exactly the strict inequality
$2(1-T)(y-1/2)>W(y,w)$. Optimality therefore forces this
region to be null. Any strict violation of the claimed price
bound would yield a region of positive area by monotonicity
of $q$, continuity of $Q_T$ and $Q_T(r)<A$.
\end{proof}

\paragraph{An interval on which the upper bound is exact.}
Put
\[
 a=\min(e,1/3),\qquad b_0=\operatorname*{ess\,inf}_{t\le A,r}B_i(t,r),
 \qquad Y=\min(A,b_0,q(a)).
\]
Then $Y>1/2$ by Section~\ref{sec:inverse-terminal} and the
strictly increasing onset. The price satisfies
\[
 q(r)=Q_T(r)\quad\text{whenever } L<r<a,\quad Q_T(r)<Y .
\]
More precisely $q(r)=Q_T(r)$ almost everywhere on the
potentially larger set $L<r<a$, $q(r)<Y$.

To check this, for $1/2<y<Y$ we have $k(y)\le a$.
The only forward second singleton options with $B_i(t,r)<y$
are the terminal ones with $r<k(y)$, up to null sets.
Indeed $t\le A$ is excluded by definition and $r\ge a$ with
$t>A$ is excluded by Proposition~\ref{prop:extendlocal}.
For $A<t<T$, $r<a$ the pure second price $b_i(t)$
is at least $Y$. A strict menu has this price after truncating
both second prices at $A$, by the proof of the proposition.
A separate menu with $B_i(t,r)<y$ would be strictly worse than
separate pricing at $t,1/2$ on the pure strip, since the
pre-switch second price is bounded away from $1/2$.
The pure menu can be copied here. In fact its first awards
avoid the reverse first singleton by pure compatibility and discount.
For a reverse bundle with $x>t$ use $S\ge x+e>t+r$,
and for a forward bundle use $x+y'>C_{\rm pure}\ge t+e>t+r$
where $y'$ is now the forward buyer's second value.
A copied second singleton requires $y'>b_i(t)\ge Y>q(r)$,
since $q(r)\le B_i(t,r)<y$, excluding a reverse bundle.
Finally $r<1/2$ excludes every reverse second singleton.
The pure menu earns at least the separate revenue at $t,1/2$,
so this copy excludes the proposed separate menu.

For $s=x+y<A+a$, $1/2<y<Y$ we have $x<1/2$, $p,D\le A$
by the caps. For $s\ge A+a$ in this range of $y$,
$u\ge a$ by $p\le\max(A,x,s-e)$.
Consequently the conditional optimization and simultaneous
inverse variations of Section~\ref{sec:exactcurve} apply on
this entire interval, allowing $L\le w\le a$. In detail,
the prices $S_w=\max(s,G(w))$, $p_w=\min(A,S_w-w)$,
$D_w=A$ exclude a forward bundle against a reverse first
singleton because $t>p_w$ implies $t+e>s$.
For a reverse second singleton use $r>A$, hence $r+e>s$.
A reverse bundle has $t+r>S_w\ge s$. A forward first
singleton is impossible and a forward second singleton
requires $r<w$ under the chosen inverse. These checks replace
the two small collars in that section. The conditional
quadratic and its strict decrease in the upgrade variable
above $\max(k(y),s-A)$ give the same old prices there at
$w=k(y)$. The integration giving $W$ is unchanged because
$G(w)>y$ and $A+w\le A+a$.

For any $y_1<Y$ above $1/2$, the admissible inverse replacements
on $(1/2,y_1)$ include the lengths
\[
 v(y)=|\{0<r<k(y_1):\ r\le L
             \text{ or }(r>L\text{ and }Q_T(r)<y)\}| .
\]
The original terminal prices on the affected interval are
separate since $q<y_1<A$ there. The sign of
$2(1-T)(y-1/2)-W(y,w)$ is the sign of $y-Q_T(w)$.
Thus replacing $k$ by $v$ has strictly positive integrated
gain unless the two inverse functions agree almost everywhere.
By their sublevel descriptions this gives the formula for
almost every $r\in(L,k(y_1))$. Take a countable sequence
$y_1\uparrow Y$. The first assertion follows from the
one-sided bound, monotonicity and continuity of $Q_T$.
\subsubsection{Testing the left upgrade with the post-switch price}
\label{sec:extendedtilt}
In one orientation write $l=l_-$ and $b=b_-$ for the limiting
pure upgrade and second singleton price at the common switch from
the left. Suppose $l<1/2$. Then
\[
 b<A\quad\Longrightarrow\quad q(l)\le b,\qquad
 q(r)\le l+(3T-2)/2
 \quad(0<r<l,\ q(r)\le27/40).
\]
In particular $l>3(1-T)/2$, and when $b<A$ we have
$q(l)-l\le(3T-2)/2$.
The first comparison concerns forward prices before the switch.
The second follows by extending the crossing mixture of
Section~\ref{sec:twomoves} beyond the pure reports.

Fix a regular $r<l$. For almost all $t<T$ sufficiently near $T$
the pre-switch prices obey $P=t$, $C=t+l_t$ with $l_t\to l$
essentially. Indeed the clipped floor is common and $r<l_t<1/2$
there. The second price truncated at $A$ agrees with the similarly
truncated pure price by Section~\ref{sec:allplateau}. Also
\[
   \operatorname*{ess\,liminf}_{t\uparrow T}B_i(t,r)\ge q(r).
\]
To verify the latter assertion, consider $y>1/2$ and $u=S-p<r$.
Since $r<1/2<27/40$, the terminal cap
$p\le\max(T,x,x+y-27/40)$ gives $p\le T$ by $S\ge x+y$.
Equality $p=T$ is impossible almost everywhere on this set.
Indeed $x<T$ off a null line and
$x+y\le S<T+r<T+l$. The left limit of the common clipped floor
is $T+l$, so $\pi_X(x+y)<T$ and \eqref{eq:priceupper} gives
$p<T$. Here $\pi_X$ denotes the inverse of that floor.
Thus for each $c\in(1/2,q(r))$ there is a positive area with
$y>c$, $u<r$ and $p<T-\eta$ for some $\eta>0$.
At $t>T-\eta$ the reverse bidder takes the bundle on these
reports, forcing $B_i(t,r)\ge c$ almost everywhere.
Use countably many $c$ to obtain the assertion. If $b<A$ this
proves $q(r)\le b$, hence $q(l)\le b$ by left continuity.

For $q=q(r)\le27/40$ take the crossing mixture with $f$ the
pre-switch menu at $t_-$ and $g$ the separate menu at $t_+,q$.
As in the earlier tilt, subtract $\delta(y-l_{t_-})$ from the
two mixed planes pairing the bundle of $f$ with either empty
or the first singleton of $g$, with $0<\delta<1/2$.
A changed winner had the bundle in $f$. The only additional
capacity check as compared to the pure reports concerns the
reverse second allocation at $t_+$. It is impossible on that set
for sufficiently small crossing width, since $r<1/2$ and
\[
 S\ge x+y>t_-+l_{t_-}>t_++r.
\]
The reverse first allocation at $t_+$, if present, still forces
$x<t_+$, so that a maximizing pair cannot give the whole first
good. The comparisons involving the first singleton and empty
in $g$, and the bundle and the second singleton in $g$, keep
their original signs. The second slopes stay admissible and
the modified planes remain dominated below $l_{t_-}$.

For every limiting pre-switch second price $B_0\ge q$ the
modified planes originally won exactly on
$l<y<q$, $T+l-y<x<1$, including the corresponding right edge
up to endpoints. The top edge does not contribute. The conditional
gain derivative is
\[
 \int_l^q(y-l)[3(1-T+y-l)-1]\,dy
     =(q-l)^2[q-l-(3T-2)/2].
\]
If this is positive, continuity for each fixed increment and
compactness of $B_0\in[q,1]$ give finitely many positive
rational increments with a uniformly positive best gain near
the limiting pairs for this $r$. In the crossing mixture one
may select the first rational increment giving at least half
the supremum of positive gains, retaining the old menu when
no gain is available or the strict margin
$t_-+l_{t_-}>t_++r$ fails. The tests are measurable by integration
of finite maxima. On a positive measure set of violating $r$,
Fatou's lemma applied to the gains divided by the crossing width
would yield a strictly positive first-order gain, contradicting
the quadratic smoothing cost. This proves the second inequality
almost everywhere and then at all indicated interior $r$ by
left continuity and monotonicity. The onset formula gives
$q(r)>1/2$ on a right neighborhood of $L$, and $l>L$ by the
uniform gap in the clipped floor. This gives the strict bound
on $l$.
\subsubsection{A comparison across the switch using its first-price atom}
\label{sec:atomramp}
Here is a different way to exploit the atom $p=T$. In a thin strip
just above $T$ we cut a first threshold by a much larger amount
than the width of the strip. This puts almost all of the reverse
cost on the left of $T$, where the upgrade price converges to the
second value itself. This is useful even if the upgrade jumps up
at the switch.

Assume the hypotheses of Theorem~\ref{thm:allfour}. For the next
proposition assume also that the terminal menus in all four
orientations are separate at $t,q(r)$ with $q(r)\le T$ below $T$
and $q(r)=r$ above $T$, allowing a different $q$ in each orientation.
Fix one orientation, with $l_-$ and $b$ the pre-switch limits of
the pure second upgrade and second singleton price. Suppose
$l_-<1/2$. Put $c=3T-2$ and
\[
 E=\{r\in(1/2,T):q(r)=r\},\qquad
 J(y)=2T-1-cy+\max\{0,(3y-2)(T-y)+3(T-y)^2/2\}.
\]
Then $E$ is contained in $(1/2,A)$ up to a null set.

\begin{proposition}[A comparison across the switch]\label{prop:atomramp}
Under these assumptions one must have
\begin{equation}\label{eq:atomramp}
 (1-T)(3T^2-3T+1)
 \le \frac{c}{4}\int_0^T(q(r)-\max(r,1/2))\,dr
 +\int_E [1-T+c(1-r)+J(r)]\,dr.
\end{equation}
In particular, if $q(r)>r$ almost everywhere below $T$, then
$T>47/50$.
\end{proposition}
\begin{proof}
Use a monotone version of $q$. The restriction on $E$ is the
uniform price increase before the common switch. Put
$U(y)=|\{r:q(r)<y\}|$. At every continuity point $y$ of $q$
where $q(y)>y$, one has $U(y)<y$. Thus the only points below
$T$ with $U(y)=y$ lie in $E$ up to a null set.

Fix $0<\eta<(1/2-l_-)/4$ and take
\[
 I_\eta=\{0<r<T:q(r)>r+2\eta\},\quad
 a_r=\max(r+\eta,1/2-\eta),\quad
 f_r(y)=\min\{1,(y-a_r)_+/(q(r)-a_r)\}
\]
on $I_\eta$. Put $f_r=0$ elsewhere. For $0<\delta<\eta/4$ and
$h=\delta^2$, replace the forward utility on $T<t<T+h$ by
\[
        (y-q(r))_+ + (x-t+\delta f_r(y))_+ .
\]
The branch with the first good has second slope rising from zero
to at most $\delta/\eta$, then to one. Thus this is a normalized
convex menu with admissible slopes.

Write $p,D,S$ for reverse prices and $u=S-p$. For
$T-\delta<x<T$, $y>1/2-\eta$ one has
\[
   p=T,\qquad y-\delta\le u\le y,\qquad D\le T\quad(y<T).
\]
In fact $p\ge T$ follows by taking pure menus approaching $T$
from below. For sufficiently small $\delta$ the inequalities
$x>T+l_--b$ and $x+y>T+l_-$ hold uniformly here since $b>l_-$.
Thus the forward bidder buys the bundle along that sequence.
The opposing terminal menus in the other item order give $p\le T$
when $y>T$. For $y<T$ the same cap on both singletons follows
by cutting them individually down to $T$ wherever larger. Indeed
a new singleton with own value above $T$ cannot conflict with
the rival's separate terminal menu in that item order, and the
price cut is profitable by \eqref{eq:cutpremium} and the
discounted price derivative. Dominance gives the lower bound
on $u$, and the lottery test gives its upper bound as $p>x$.
For $y>T$ the reverse menu here is separate with $D=y$.

On this left strip write $x=T-\delta z$ with $0<z<1$.
The reverse buyer only needs to relinquish the first item at
$r$ where $f_r(y)>z$. Use an auxiliary extension $\widehat f_r$
on all $0<r<T$ by the same ramp formula with
$\widehat a_r=\min(q(r),\max(r+\eta,1/2-\eta))$ in place of
$a_r$. When both endpoints coincide take the step function
$\mathbf{1}_{y>q(r)}$. This extension is used only for the reverse
calculation. Put
\[
 \rho(y,z)=|\{0<r<T:\widehat f_r(y)>z\}| .
\]
This set is an initial interval up to endpoints since the condition
means $y>(1-z)\widehat a_r+zq(r)$, with a nondecreasing
right side. Thus $U(y)\le\rho(y,z)\le y$ for $y<T$.
At every continuity point with $q(y)>y$ one has $\rho(y,z)<y$,
since $z>0$ and $\widehat a_y\ge y$. For almost every $y\in E$
one has $\rho(y,z)=y$ by taking $y$ to be a left density point
of $E$.

If $y<T$ and $y-\rho(y,z)>2\delta$, take the reverse utility
\[
 \max\{0,r-D,t-T+(r-u)_+-h g(r)\},\qquad
 g(r)=\min\{1,(u-r)_+/(u-\rho(y,z))\}.
\]
Indeed $u-\rho>\delta$, so the altered branch has second slope
increasing from zero to $h/(u-\rho)<1$ and then to one. If the
condition fails, raise $p,S$ by $h$ together instead. On the
much smaller strip $T<x<T+h$ raise the reverse prices $p,S$
together by $h$ for all $y$. These changes retain the discount
where prices are used. All statements use sufficiently small
$\delta$, so in particular $T+2h<1$.

Any new forward first award, and any new fractional second award,
requires $x>T-\delta$ and $y>a_r\ge r+\eta$. If $x>T+h$
only a fractional second award can be new, and the unchanged
reverse menu is separate at $x$ and $q_j(y)$, with
$q_j(y)\ge y$. It awards nothing.
For smaller $x$, a reverse second singleton is impossible by
dominance. On the left strip one has
$t+r<T+h+y-\eta<S$, excluding a reverse bundle. The reverse
first singleton is excluded by $t<T+h$ in the joint rise case.
With the taper one has $u\ge y-\delta>r$. If the forward
first award is new, $f_r(y)>z$ gives $r\le\rho$ so $g(r)=1$,
again excluding the first award in reverse. The same argument
applies to the fractional second award, since it is always
accompanied by the first and $x<T<t$ on this strip. On the
right strip the reverse prices before the rise are separate
at $x,q_j(y)$ with $q_j(y)\ge y$, giving the same exclusions.
The joint reverse rises only remove awards. With the taper the
only new reverse award can be a fraction of the second good at
$t>T$ and $r>\rho\ge U(y)$, where the reverse buyer originally
obtained the first. This cannot conflict with an old forward
second award by separate pricing. The new fractional awards
were already checked. Simultaneous repair applies.

The forward gain divided by $h\delta$ tends, as $\delta\downarrow0$,
to
\[
   \int_{I_\eta}\big[1-T+c(1-(q(r)+a_r)/2)\big]dr.
\]
Indeed the right edge contributes $\int f_r$, the top edge
$1-t$, and the interior term contributes $-3(1-t)\int f_r$
up to $O(\delta)$ after division by $\delta$ on each changed slice.
The right reverse strip costs $O(h^2)$. For each tapered reverse
menu the exact loss divided by $h$ is
\[
 c\int_0^u g(r)\,dr+\tfrac32 h\int_0^u g(r)^2\,dr
 =c(u+\rho)/2+O(h),
\]
since for $r<u$ the first threshold rises from $T$ to
$T+h g(r)$, and at and above $u$ the utility is unchanged.
For almost every $y<T$ outside $E$ the taper applies eventually.
For $y>T$ the joint rise costs $2T-1$ per unit in the limit.
On $E$ the cost of a joint rise per unit is at most $cy+J(y)+o(1)$.
Indeed, writing $d=D-u$, the derivative of the loss from raising
$p,S$ together is
\[
 2T-1+(3u-2)d+3d^2/2 .
\]
Use convexity in $d$ on $[0,T-u]$ and $u\to y$. All the
difference quotients per unit price rise are uniformly bounded
by the utility formula, so reverse Fatou applies after rescaling
$x=T-\delta z$ on the left strip. Since $\int_0^1\rho(y,z)dz
=\int_0^T\widehat f_r(y)dr$, the limiting upper bound for the
total reverse cost divided by $h\delta$ is
\[
 \frac c2\int_{1/2-\eta}^T\Big(y+\int_0^T\widehat f_r(y)dr\Big)dy
 +(1-T)(2T-1)+\int_E J(y)\,dy.
\]
Compare with the forward gain and let $\eta\downarrow0$ by
bounded convergence. In this limit
\[
 \int_{1/2-\eta}^T\int_0^T \widehat f_r(y)\,dr\,dy
 \longrightarrow
 \int_0^T y\,dy-1/8
 -\frac12\int_0^T(q(r)-\max(r,1/2))\,dr,
\]
by integrating each ramp in $y$. The missing forward terms on
$E$ have the values $1-T+c(1-r)$. Rearranging proves
\eqref{eq:atomramp}.

For $|E|=0$ the right side is at most
\[
 \frac{3T-2}{4}(T-1/2)\left[T-L-(T-1/2)/2\right]
\]
by $q=1/2$ on $(0,L)$ and $q\le T$ below $T$. This bound
increases on $[5/6,47/50]$ and is strictly below $48/1000$
at $47/50$ using $L>39/200$. The left side has derivative
$-(3T-2)^2$ and equals $6231/125000$ at $47/50$. This proves the
exclusion.
\end{proof}
\subsubsection{An upper cutoff for a fully separate terminal region}
\label{sec:atomresidual}
Assume Theorem~\ref{thm:allfour}'s hypotheses and that in all four
orientations the terminal menus are separate at $t,q(r)$ with
$q(r)\le T$ below $T$ and $q(r)=r$ above $T$, allowing different
functions in the different orientations. No additional assumption
on the diagonal of $q$ or on the left upgrade is made here.

\begin{proposition}[A residual bound on the switch]\label{prop:atomresidual}
Under these hypotheses $T<1-10^{-16}$. More precisely,
the switch loss admits the residual bound
\eqref{eq:residualbound} below. It uses the full first-price atom.
\end{proposition}

\paragraph{The left limit as a distribution of menus.}
Fix an orientation. Write $l=l_-$ and $b$ for the left pure
limits, $d=b-l$, $w=1-T$, $c=3T-2$, and $D_*=A-L=\sqrt{2}/3$.
Use $p,D,S$ and $u=S-p$ for the reverse prices as in
Section~\ref{sec:twomoves}. We have $p\le\max(T,x)$ and
$D\le\max(T,y)$ almost everywhere, and likewise for the forward
prices. To see this, cut any higher singleton to the indicated
cap. New singleton sales at own values above $T$ do not conflict
with the rival's separate terminal menu, and the cut is profitable
by the price derivatives including \eqref{eq:cutpremium}.

Take a sequence of regular $t$ tending to $T$ from below, with
$W(t)\to W(T-)$, and take a weak limit $\mu$ of the laws of
$(r,P,B,C)$ under uniform $r$ along a subsequence. The price box
is compact. The marginal of $r$ remains uniform, $P=T$ almost
surely, and the continuous conditional revenue integrates to
$W(T-)$. Write $\beta=B$, $a=C-T$ and $v=\beta-a$ in the limit.
The following hold almost surely.
\begin{align}
 &\beta\ge q(r),\quad r\le a\le\beta,\quad 0\le v\le D_*,
 \qquad (a,\beta)=(l,b)\quad(0<r<L),\label{eq:residbase}\\
 &v>0\ \Longrightarrow\ a=\max(r,l),
 \qquad
 r<l,\ v>d\ \Longrightarrow\ b=A .
 \label{eq:residgeom}
\end{align}
For the price bound, the reverse buyer takes the second item
whenever $u<r$ and $S<t+r$. Thus for almost every $r$ along
our sequence $B(t,r)$ is at least the essential supremum of
$y$ under these two tests, as well as $r$ and $1/2$.
As $t\uparrow T$ this lower bound tends to at least $q(r)$.
Indeed whenever $u<r<y$, one has $x\le T$ since for $x>T$
the reverse menu is separate with $u\ge y$. Therefore
$p\le T$ and $S<T+r$. The claim follows by the terminal
formula for $q$ in Section~\ref{sec:entirebarrier}, with
$r>T$ handled by dominance. The inequality passes to the weak
limit by integrating $(q(r)-B)_+$, whose discontinuity set has
null $r$-marginal. The other basic bounds follow from discount,
dominance, the pure limits and Proposition~\ref{prop:recipcaps}
on $r\ge L$.

For the remaining claims, almost every limiting point is a limit
of regular menus along the subsequence, by testing a countable
base of open balls with the weak convergence inequality. If
$v>0$ those menus eventually have $C-B<t$, so $C\ge H_i(t)$
and $a\ge l$. If also $a>r$, eventually $C-P>r$, hence
$P=t$ and $C=H_i(t)$ by the lottery test. Thus $a=l$.
For $r<l$ in this case the actual bundle price is the same as
on the corresponding pure strip. If $b<A$, the upgrade identity
in Section~\ref{sec:allplateau} applied to both menus forces
their second prices to be equal eventually. This proves
\eqref{eq:residgeom}.

\paragraph{Charging the missing first sales.}
For any discounted menu the conditional revenue has the formula
\[
 B(1-B)+\iint(3x-2)X(x,y)\,dx\,dy+
                    \int_0^1(1-x)X(x,1)\,dx ,
\]
where $X$ indicates a first award, using the horizontal derivative
on the top edge. Indeed utility on each horizontal line is
$(y-B)_++\int_0^x X(h,y)\,dh$. Substitution in the utility
formula gives the identity. In the limiting forward menus the
part with $x>T$ is identical to that under separate prices at
$T,q(r)$. The first term loses at least $L(b-1/2)^2$ on average
by \eqref{eq:residbase}.

For $x=T-z<T$ and $s=x+y-T=y-z$, the first award occurs
precisely at $v>z$, $a<s$ away from ties. For
$0<z<D_*$ put
\[
 n_z(s)=\mu\{v>z,\ a<s\},\qquad
 K(z,a)=z+(1-3z)(1-z-a).
\]
Then $n_z(s)>0$ implies $p(x,y)=T$ almost everywhere in
$(z,s)$. Indeed the two strict inequalities on the menu give
an open set of positive limiting mass, so a positive length
of regular menus on arbitrarily late slices gives the forward
bundle. By Fubini over the countable sequence the reverse first
price must be at least $T$, hence equal to $T$ by the cap.
Dominance gives $u\ge s$ there. The lower bound
\eqref{eq:twomoves} now implies
\begin{align}
 0\le {}&4w-L(b-1/2)^2+\int_0^{D_*} R(z)\,dz,
 \label{eq:residualbound}\\
 R(z)={}&\int_{\{v>z\}}K(z,a)\,d\mu
       -\int_0^{1-z}s\,{\bf1}_{n_z(s)>0}\,ds .
 \nonumber
\end{align}
In detail, the first-sale coefficient $c-3z$ can be increased
to $1-3z$, the top coefficient $w+z$ replaced by $z$ at
cost at most $w$, and the coefficient $c$ of the atom charge
replaced by one at cost at most $3w$. The range $a<1-z$ on
$v>z$ follows from $\beta\le1$. This also explains the top
term in $K$. These are bounds at the fixed switch, with no
continuity assumption on the reverse report dependence.

\paragraph{A scalar upper bound on the residual.}
Put
\[
 P_0(z,h)=z\big[1-z-\tfrac32((1-z)^2-h^2)\big],
 \qquad
 I(d,l)=d^2[-1/4+3l^2/4+2d/3-3d^2/8].
\]
The function $K(z,a)$ is positive for $0<z<D_*$,
$0\le a\le1-z$. For $z\le1/3$ this is immediate, and
above $1/3$ it follows from $1-3z+3z^2>0$.
For $z<d$, the pure strip shows that the essential infimum of
$a$ on $v>z$ is $l$. Hence the atom integral covers
$l<s<1-z$. In the first integral we may include all
$r<1-z$ with $a=\max(l,r)$, by positivity and
\eqref{eq:residgeom}. Integration gives $R(z)\le P_0(z,l)$.
The integral of this bound from zero to $d$ is $I(d,l)$.

For $z>d$ with $\mu\{v>z\}>0$, write $h$ for the essential
infimum of $a$ there. If the participating reports have
$r\ge l$ almost surely, their $a$ equals $r$ and we may include
all $h<r<1-z$. The resulting bound is
\[
 R(z)\le P_0(z,h)-h K(z,h)
       =(1-z-h)[z-h-\tfrac32z(1-z-h)] .
\]
Its positive part is bounded by the positive part at $h=l$,
since both factors decrease with $h$ and the first is
nonnegative. If instead a positive mass has $r<l$, we have
$h=l$, $b=A$, and $r>l+z-D_*$ on this mass. Indeed $r<L$
cannot contribute for $z>d$ and $\beta\le r+D_*$ for $r\ge L$.
We can therefore add at most $(D_*-z)K(z,l)$ to the expression
at $h=l$. Taking $R=0$ when the participating mass is zero gives
the common bound
\begin{equation}\label{eq:residtail}
 R(z)\le
 \Big[(1-z-l)(z-l-\tfrac32z(1-z-l))
        +{\bf1}_{b=A}(D_*-z)K(z,l)\Big]_+
 \quad (d<z<D_*,\ z<1-l).
\end{equation}
For $z\ge1-l$ there is no participating mass.

\paragraph{Signs and the terminal price constraint.}
Suppose $0<w\le10^{-16}$. First consider $b<A$ and write
$\xi=b-1/2\ge0$. Completing the square gives
\begin{align*}
 I(d,l)-L\xi^2
 &\le -d^2/80-
       H\left(\xi-\frac{d^2(3/4-3d/2)}{2H}\right)^2,
 &H&=39/200-3d^2/4>27/1000 .
\end{align*}
Indeed $L>39/200$, $D_*<59/125$ and the required polynomial
\[
 9d^4/8-2d^3+201d^2/200-13d/200-39/1000
\]
is negative on $[0,59/125]$ by its degree-four Bernstein
coefficients, checked in \prog{code/next/atom_check.py}.
If $l\ge1/3$ then \eqref{eq:residtail} vanishes, by substituting
$1/3$ for $l$ in the second factor and using $z^2\le2/9$.
If $l<1/3$ then $d>1/6$, while the integrated tail is at most
$(3/8)(42/1000)^2/2<1/(36\cdot80)-10^{-5}$.
Indeed the second factor is at most
$z-39/200-3z(1-z-39/200)/2$, a convex quadratic negative up
to $43/100$ and below $42/1000$ at $59/125$. Use its chord on
the last interval and bound the first factor by $3/8$ there.
The latter case is impossible by \eqref{eq:residualbound}.

For $b=A$ we have $d\ge1/15$. Otherwise $l>3/5$ and the
tilted-pair bound $(l-1/2)^2\le d^2(3T/2-d)$ fails. Put
$U=59/125$. After enlarging $D_*$ to $U$ in the positive
part, the required bound is
\[
 I(d,A-d)-\frac{39}{7200}
 +\int_d^{U}
    [P_0(z,A-d)-(A-d+z-U)K(z,A-d)]_+\,dz
 < -3/10000.
\]
The included rational checker partitions $[1/15,U]$ into
24 equal intervals $[\alpha,\beta]$. It bounds the first
polynomial by its largest Bernstein coefficient. For the
integral it extends the range to $[\alpha,U]$ and uses
convexity in $d$ of the polynomial inside the positive part,
whose quadratic coefficient is $1-3z/2>0$. On each of 32 equal
subintervals of this enlarged range, take the coefficientwise
maximum of zero and the two cubic Bernstein expansions at
$d=\alpha,\beta$. This polynomial bounds the positive part
since the basis functions are nonnegative. Its integral equals
the interval length times the mean of its coefficients.
The largest combined upper bound is
$-14122458931/45562500000000$. Thus $b=A$ is impossible too.

Consequently $d^2\le320w$ and the completed square gives
$0\le\xi<10^{-6}$. In every orientation we obtain
\[
              l>4999/10000,\qquad b<500001/10^6.
\]
In the left limiting law take $r<4999/10000$. Along converging
regular menus the common clipped floor exceeds $t+r$ eventually,
since the limiting excess of that floor is $\min(l,1/2)$.
Also $P=t$ eventually by \eqref{eq:fullswitch}, using the same
bound on the opposite bidder's left limit. A separate menu has
$B\le H_i(t)-t$ by the lottery test. A strict menu has
$C=H_i(t)$ and its second price is the pure second price
by Section~\ref{sec:allplateau} as the latter stays below $A$.
By \eqref{eq:residbase} this forces
\[
           q(r)\le 500001/10^6
       \quad\text{almost everywhere on }0<r<4999/10000.
\]

\paragraph{Excluding that flat price range.}
Write $Y_0=500001/10^6$, $Y_1=5001/10000$, $v_0=46/100$,
$v_1=4999/10000$. Raise the forward $B$ to $Y_1$ wherever
$r>v_0$ and $B<Y_1$, raising $C$ by the same amount. Only
removals occur. In the reverse direction for
$0<x<36/100$, $Y_0<y<Y_1$ use the prices
$(G(v_0)-v_0,A,G(v_0))$ in physical order. Here
$x+y<b_*$ and $x<1/2$, so the forward bidder can only take
the second singleton, and now only for $r\le v_0$, where
the new reverse rule excludes a second award.
The simultaneous repair handles null profiles.

Originally $u\ge v_1$ on this rectangle by the terminal second
price bound just proved. Both reverse singletons are at most
$A$ by \eqref{eq:priceupper} and the clipped floor lower
bound $a+L$ above $A$. As in Section~\ref{sec:exactcurve},
at fixed $u$ the old revenue is at most
$V_0(u)=F(G(u)-u,A,G(u))$, with
$V_0'(u)=-3u(A+u-G(u))$. Thus the reverse gain is at least
\[
 \frac{36}{100}(Y_1-Y_0)\int_{v_0}^{v_1}
        3u(A+u-G(u))\,du> 28/10^8 .
\]
The forward cost per unit rise at second price $B'$ is
$2B'-1+(3P-2)e-3e^2/2$, with $e$ the unchanged discount.
It is at most $2Y_1-1+(3P-2)_+^2/6$.
By \eqref{eq:priceupper}, $P\le\max(A,t+r-L)$ on the
affected strip, and $P\le1$. Integrating in $t$, the last
square term including the factor $1/6$ costs at most
$1/54+(r-L)/6$. Since $r<Y_1$ on changed slices, the total
forward cost is bounded by
\[
 (Y_1-1/2)\int_{v_0}^{Y_1}
       (2Y_1-1+1/54+(r-39/200)/6)\,dr <27/10^8 .
\]
This contradiction proves Proposition~\ref{prop:atomresidual}.
\subsubsection{A simultaneous replacement above any fixed threshold}
\label{sec:extendatom}
We now dispense with the assumption that all terminal menus
are separate. The key change is to compare both bidders over
an entire interval, paying for the altered sales differently
according to whether one or both first coordinates lie in
that interval. We keep the notation of
Section~\ref{sec:atomresidual}, except that the pure prices
$b,l$ will be evaluated at the actual first coordinate $t$.

\begin{theorem}[A simultaneous replacement above the switch]\label{thm:extendatom}
Under the hypotheses of Theorem~\ref{thm:allfour},
$T<1-10^{-38}$. In particular this bound does not require
any assumptions on the shape of the menus above the switch.
\end{theorem}
\begin{proof}
Fix the physical order of the goods and make the following
changes to both bidders. Use any $A<\tau<1$. For reverse menus
facing $x<\tau$ cut $p$ to $p'=\min(p,\tau)$, retaining $D,S$.
For forward menus facing $t>\tau$ replace the menu by separate
prices $t,q^\tau(r)$ where
\[
 q^\tau(r)=\max\{1/2,r,\operatorname*{ess\,sup}
       \{y:x<\tau,\ S(x,y)-p'(x,y)<r\}\}.
\]
Each direction uses the original prices for the opposite cut.
For $r<L$ one has $q^\tau(r)=1/2$ since $S-p'\ge L$.
Almost everywhere on $t>\tau$ one has $B(t,r)\ge q^\tau(r)$.
Indeed $S-p'<r$ gives $S<t+r$ and $S-p<r$, so the reverse
buyer obtained the second item in the original auction.

When both first coordinates are below $\tau$, a cut cannot
introduce a new sale on these profiles. When both are above,
the separate rules are compatible by comparison of values good
by good. For $x<\tau<t$ the forward bidder does not receive
the first item. If $y>q^\tau(r)$, the reverse buyer cannot
receive the second item, either alone by $D\ge y>r$ or in
a bundle by $S-p'\ge r$. These comparisons hold up to null
sets by Fubini and the usual simultaneous repair applies.

\paragraph{Accounting for the cut.}
We bound the old revenue minus the new revenue. Consider a
forward slice $t>\tau$, with $w=1-t$, $c=3t-2$.
As in the preceding subsection use the identity with coefficients
$3x-2$ and $1-x$ for first sales. The second-price term only
decreases in this comparison, meaning that old minus new is
nonpositive. When $t<T$ it contributes at most $-L(b-1/2)^2$
because the original pure strip is strict.
For $x<t$ put $z=t-x$, $s=y-z$ and write
\[
 a=C(t,r)-t,\quad \beta=B(t,r),\quad v=\beta-a,\qquad
 n_z(s)=|\{r:v>z,\ a<s\}|.
\]
The old first sale is precisely the indicated test, while the
new one is absent. The old minus new top term from $x<t$ is
therefore $(w+z)|\{r:v>z\}|$ per $dz$. Top terms from $x>t$
are nonpositive and may be discarded.

For almost every $(t,x,y)$ with $x<t$ and $n_z(s)>0$, the old
reverse menu has $p(x,y)\ge t$, since otherwise a positive
length of $r$ would give incompatible demands. We can subtract
at least $cs$ per $dt\,dx\,dy$ in this region.
There are two cases.
\begin{itemize}
\item When $x<\tau$ the reverse cut crosses level $t$.
Equality $p=t$ has zero measure here by Fubini. By dominance,
$S-t\ge x+y-t=s$ and $D\ge y\ge s$. We use the formulas
in the proof of \eqref{eq:cutpremium} since its stated bound
alone need not apply for this $s$. In fact $S-D\le1$ by
canonical pricing, so for $S-t\le1$ the gain per level is
$c(S-t)+3(S-t-D)_+^2/2\ge cs$. For $S-t>1$ and $t\ge D$
it is $cD+(1-t)(3t-1)/2\ge cs$. If $S-t>1$ and $t<D$, use
$1/2-2t+2D-3D^2/2\le-(3t-2)D$, since the difference after
adding $(3t-2)D$ is at most $(1-t)(1-3t)/2$.
All other parts of the cut have nonnegative gain.
\item When $\tau<x<t$, the reverse buyer now gets the first
item for every $r$. Originally it lacked it for $0<r<s$,
since $p\ge t$ and $S\ge x+y=t+s$. In the first-sale
integral for the reverse buyer this is a gain of at least
$(3t-2)s$. Other interior contributions for the higher
first value are nonnegative gains as well.
\end{itemize}
There is no double counting. The first case uses only menus
facing first coordinates below $\tau$, whose revenue changes
are accounted for entirely by cut derivatives. In the other
menus, at profiles with both coordinates above $\tau$ we count
the lower first value's lost sales and the higher first value's
new sales exactly in that order. This explains why we must make
the changes for both bidders.

\paragraph{Using the residual on the pre-switch interval.}
For $\tau<t<T$ define $R_t$ by the formula for $R$ in
\eqref{eq:residualbound}, with the actual law over $r$ of
$(a,\beta,v)$ just defined. Only $v>0$ is relevant. On this set
$C-B<t$ forces $C\ge H_i(t)$, so $a\ge\max(l,r)$.
The reciprocal cap and pure menus give $v\le D_*$.
The preceding accounting shows that the old minus new revenue
assigned to this orientation per $dt$ is bounded above by
\[
 4w-L(b-1/2)^2+\int_0^{D_*}R_t(z)\,dz .
\]
Indeed the very same coefficient bounds as in
\eqref{eq:residualbound} apply, with $x=t-z>0$ for $z<D_*$.
There is no contribution from $x<t$ when $z\ge D_*$.

We detail the small error incurred by using the scalar bound
at the actual $t$. On $v>0$, whenever $a>r+w$ we have
$C-P>r$ since $P\le1$. Hence $P=t$ and $a=l$ by the lottery
test. In this case $b<A$ forces $\beta=b$ by the upgrade
identity at the common pure bundle price. Consequently
\[
  \max(l,r)\le a\le\max(l,r)+w\quad(v>0).
\]
For fixed $z$ with participating reports $v>z$, let $h$ be
the essential infimum of $a$ there. For $z<d$ we have $h=l$
as before. On the participating set
$0\le a-\max(h,r)\le w$, so replacing $K(z,a)$ by
$K(z,\max(h,r))$ in the upper estimate costs at most $w$
after integration in $r$. The atom integral is unchanged,
with lower endpoint $h$. For $z>d$ any participating
$r<h-w$ would have $a=l$, so $h=l$, $b=A$ and
$r>l+z-D_*$ by the same cap as before. Thus the only
additional reports beyond the upper estimate
\eqref{eq:residtail} are in $[h-w,h)$, at cost at most $w$
since $K\le 1$. The same convention of a zero tail above
$1-l$ applies. It follows that the assigned revenue difference
per $dt$ is at most
\[
 6w+\mathcal B(b,l),
\]
where $\mathcal B$ is $I(d,l)-L(b-1/2)^2$ plus the
integral of the bound in \eqref{eq:residtail}.
For $b=A$ the earlier estimate of this integral used
$d\ge1/15$ from the tilted-pair inequality at the switch.
At the actual pre-switch $t$ we also have $l<3/5$ from
the pure-strip rectangular comparison above $A$, so this
lower bound on $d$ still holds.

The polynomial estimates in Section~\ref{sec:atomresidual}
imply $\mathcal B\le0$ and
\[
 \mathcal B\ge-10^{-16}
 \quad\Longrightarrow\quad
 l>4999/10000,\qquad b<500001/10^6 .
\]
Indeed the $b=A$ and $l<1/3$ cases have larger strict gaps.
In the remaining completed square $d^2\le80\cdot10^{-16}$
and $H>27/1000$, giving the two displayed bounds.

For almost every pre-switch $t$ the two orientations for this
same first physical item cannot both satisfy
$\mathcal B\ge-10^{-16}$. Otherwise there is a positive
measure of such $t$. For each such regular $t$ and almost
every $r<4999/10000$, the opposite bidder's barrier ensures
$P=t$, and the clipped floor exceeds $t+r$. A separate menu
has $B\le l$ by the lottery test, and a strict menu has
$B=b$ by the common pure bundle price and the upgrade identity.
Thus $B<500001/10^6$ on this entire strip up to null sets.
For $0<x<36/100$ and $Y_0<y<Y_1$ as in the preceding
subsection, $p\le A<t$. Hence $u\ge4999/10000$ almost
everywhere on this rectangle, since otherwise the reverse
buyer gets the bundle for a positive measure of these $t$
and $u<r<4999/10000$, in conflict with the forward second
sale. The joint change of the last paragraph of
Section~\ref{sec:atomresidual} now applies verbatim to
the original mechanisms. Its proof needs only this bound on
$u$ and the general price caps. The resulting strict gain
rules out the proposed positive measure set.

Finally choose $\tau=1-10^{-19}$ and suppose
$T\ge1-10^{-38}$. On $\tau<t<T$ the sum of both
assigned differences is at most $12(1-t)-10^{-16}$.
On $T<t<1$ a bound of four suffices for the sum, since
the second-price terms are nonpositive, interior first-sale
losses are at most one per bidder, the top loss at most one,
and all unassigned reverse cut gains may be discarded.
Thus the total old minus new revenue is at most
\[
 (T-\tau)(12\cdot10^{-19}-10^{-16})+4(1-T)<0,
\]
contradicting optimality.
\end{proof}
\subsection{Asymmetric prices}\label{sec:asym24}
The assumptions now change. We work with the original deterministic
menus and state explicitly which price bounds are needed.
\subsubsection{A joint projection for asymmetric bidders}
\label{sec:asymproj}
Write $A=2/3$. Use canonical prices facing the rival's report
$(t,r)$, with buyer report $(x,y)$ in physical item order.
Consider the simultaneous replacement for both bidders
\begin{equation}\label{eq:asymproj}
 P'=\max(P,t),\qquad B'=\max(B,r),\qquad
 C'=\min\{P'+B',\max(C,t+r)\}.
\end{equation}
These are canonical prices, since the inner maximum is at least
$P',B'$ and at most $1+\min(P',B')$. They have all three dominance
properties. The following statement isolates precisely the kind of
conflict that can prevent this replacement.

\begin{lemma}[A joint projection for asymmetric bidders]\label{lem:crossproj}
Any capacity failure of \eqref{eq:asymproj} off ties has, after
relabelling, the following form. The buyer $(x,y)$ receives the
first singleton and the buyer $(t,r)$ receives the bundle, with
$x>t$ and $y<r$. Their old purchases were respectively the second
singleton and the first singleton. In particular the old menu facing
$(t,r)$ has a positive premium and $P<x$, $B<y<r$.
If all menus are discounted almost everywhere, the replacement
is feasible after null-set repair, without any initial dominance.
\end{lemma}
\begin{proof}
Two bundles or two first singletons cannot conflict, by the new
price inequalities. For a first singleton against a bundle the new
prices imply $t<x$ and $t+r>x+y$, hence $r>y$. Write $p,D,S$ for
the original prices offered to $(t,r)$ and use primes after the
change. Its new bundle cannot have separate prices, since $t<x$.
Thus $S'\ge S$ and $t>S'-D'$. If $D'=y$ this contradicts
$S'\ge x+y$. Hence $D'=D$, so the old bundle option also beat
the second singleton and empty strictly. This buyer originally
held the first item. The other buyer was already active since
$x>P'\ge P$, hence must have held the second singleton, forcing
the first buyer to have held only the first singleton. In particular
$y>B$ and $x>P$ while $(x,y)$ did not receive both goods, proving
the positive premium. Ties for original and new menus form a null
set by Fubini.
\end{proof}

\begin{theorem}[A projection onto dominant prices]\label{thm:asymproj}
Suppose a deterministic mechanism maximizes revenue among deterministic
mechanisms. Suppose for both bidders, almost everywhere,
\[
 C\ge t+r,\qquad
 t>A\ \Longrightarrow\ P\ge t,\qquad
 r>A\ \Longrightarrow\ B\ge r.
\]
If full dominance or the discount property fails on positive
measure, the replacement \eqref{eq:asymproj} strictly improves
integrated revenue before checking capacity. Consequently the
crossed purchases in Lemma~\ref{lem:crossproj} must occur on
positive measure, with $t<x\le A$, $y<r\le A$, and with a
premium having both singleton prices strictly below $A$.
In particular, in the absence of such premiums all low singleton
inequalities and the discount property follow. Bidder symmetry
is unnecessary.
\end{theorem}
\begin{proof}
Here $C'=\min(C,P'+B')$. For a discounted menu raising a violated
singleton price to the rival coordinate at fixed $C$ gives a strict
gain. Indeed the increase ends at or below $A$ and
$F_P=(2-3P)(C-P)$, with the corresponding formula for $B$.

For a premium menu let $s=C-P-B>0$. By the no-sale test
$PB\ge1/3$. Increase $P,B$ successively by
$\alpha=P'-P$, $\beta=B'-B$ at fixed $C$. Then remove any remaining
premium $\delta=(s-\alpha-\beta)_+$. In the first two steps the exact
derivative at current prices $a,b$ is
\[
 F_a=(2-3a)(C-a)-\tfrac32(C-a-b)_+^2
\]
and likewise for the other item, by the area formulas of
Section~\ref{sec:premium}. Each moving price stays below or at $A$.
Thus the gain before removing the residual premium is at least
\[
 \tfrac32(C-A)(\alpha^2+\beta^2)-\tfrac12(s^3-\delta^3).
\]
We have $s\le1-1/\sqrt3$ and
$C-A\ge2/\sqrt3+s-2/3>2s$.

If $\alpha+\beta=0$, pure premium removal gives a strict gain, since at premium $u$ the derivative $-F_C$ equals $J(P+u,B+u)\ge0$, with equality only at $P+u=B+u=1$. Otherwise at least one final singleton
price is at most $A$. For $\delta>0$ put $a=\min(P',B')$ and
$b=\max(P',B')$, so $a\le A$, $ab\ge1/3$ and $\delta\le1-b$.
The average gain per unit of premium removed is
\[
 J(a,b)+\big[2-\tfrac32(a+b)\big]\delta-\delta^2,
 \quad J(a,b)=2(a+b)-1-3ab.
\]
This concave quadratic is at least $2/9$. At zero use
$J(a,b)=1/3-3(a-A)(b-A)$, noting that if $b\le A$ then
$a\ge1/2$. At $1-b$ the expression decreases in $a$ since its
slope is $(1-3b)/2$. Substituting $a=b$ for $b\le A$ gives
$b(1-b)\ge2/9$. Substituting $a=A$ for $b\ge A$ gives
$1/3-b(1-b)/2\ge2/9$.

The total gain is therefore at least
\[
 \tfrac32s(s-\delta)^2-\tfrac12s^3+\tfrac29\delta>0.
\]
Indeed $s^2<2/9$, so after division by $s^3$ and writing
$w=\delta/s$ the lower bound is at least
$1-2w+3w^2/2>0$. This proves the integrated claim.
A feasible replacement after null-set repair would contradict
optimality. At every conflict of Lemma~\ref{lem:crossproj} the
old first singleton for $(t,r)$ had $p<t<x$ and the old second
singleton for $(x,y)$ had $B<y<r$. The two high-coordinate
inequalities therefore imply $x\le A$ and $r\le A$.
\end{proof}

\paragraph{The feasibility issue can occur on rectangles.}
Consider a buyer facing a rival within $1/1000$ in both coordinates
of $(0.56,0.65)$. Give this buyer prices $(0.57,0.59,1.23)$.
Give the opposite buyer prices $(0.55,0.68,1.205)$ when facing a
rival within $1/1000$ of $(0.58,0.61)$ in both coordinates. On
all other slices offer only empty. Before the replacement, on the
product of the rectangles the first buyer strictly chooses the
second singleton and the opposite buyer the first singleton.
The smallest central comparison margin is $0.005$, and each
comparison varies by at most $0.002$. Outside that product at
most one buyer can be active. This truthful deterministic example
satisfies sum dominance and both high singleton inequalities.
After \eqref{eq:asymproj} the first buyer has a separate menu with
first price $0.57$ and second price $r$, and strictly buys the first
good. The opposite buyer now has first price $x$, second price
$0.68$ and bundle price $1.205$, and strictly takes both goods.
Thus the replacement alone does not establish general feasibility.
The example makes no claim of optimality.

One repair of this example also illustrates the revenue issue.
Offer the first buyer separate prices $C-B=0.64,r$, forcing any
new first-item award to have been made originally, and use the
projected menu for the opposite buyer. At the central reports
the first revenue changes from $0.464292$ to $0.4579$ by the
premium area formula. The opposite gain is
\[
 \int_{0.55}^{0.58}(2-3p)(1.205-p)\,dp=0.00586275.
\]
Thus the total change is $-2117/4000000$. The two rectangles
have equal areas. Averaging over them only lowers this change,
since $r(1-r)$ is concave and the last integral with varying
upper limit is concave near $0.58$. Hence even accounting for
both changes, this repair need not pay for itself.

\paragraph{A smaller correction and a narrower location for the obstruction.}
Assume the sum and high-coordinate inequalities of
Theorem~\ref{thm:asymproj}. On a premium slice write
\[
 a=t-P,\qquad d=r-B,\qquad h=(a+d)/2.
\]
If a conflict of Lemma~\ref{lem:crossproj} occurs there with
the new first singleton on this side, the old
second singleton strictly beat the first, and the opposite bundle
now requires $x+y<t+r$. Consequently
\[
             a_+<x-P<y-B,\qquad x-P<h\le s/2.
\]
In particular $d>|a|$. This gives the following feasible version
of the projection. Use \eqref{eq:asymproj} except on premium slices
with both singletons below $A$ and $d>|a|$, or with the same
properties after exchanging goods. These cases are disjoint.
On the former let $E$ be the essential supremum of $x-P$ over the
conflicts of the original projection with this slice on the
first-singleton side. Take zero for a null section. Put
\[
 e=\max\{a_+,E\},\quad
 \widetilde P=P+e,\qquad \widetilde B=r,\qquad
 \widetilde C=\min\{P+e+r,C+e\}.
\]
On the latter exchange goods. Here $a_+\le e\le\min(A-P,h)$ by the preceding conflict bounds
and the high-coordinate inequalities. The prices are dominant
and canonical.
In particular $C+e\le1+r+e-d\le1+r$, using $e\le d$.

To check feasibility, a new bundle containing an item valued below
the rival's corresponding coordinate still required the original
award of that item. For instance for the first item, if the second
price has become the rival's second coordinate this follows vacuously
by sum dominance. Otherwise the bundle price minus the second
singleton price has not decreased unless the menu is separate, in
which case the claimed purchase is impossible. Thus the proof of
Lemma~\ref{lem:crossproj} again forces a crossed pair if there is
a conflict. For the first-singleton buyer this again gives
$a_+<x-P<h$, $P<x\le A$, $B<y<r\le A$ and $d>|a|$, so
the correction applies and $x-P>e$. Moreover the same profile would
be a conflict in the original projection. Indeed the new bundle
sells on a strict discount and hence the original projection had
a weakly lower bundle price. Its first singleton was excluded
by dominance. If its second price was raised by the correction,
the bundle price rose by at least that increment, since the
corrected bundle sells on a strict discount. Thus the original
projection still gave this bidder the bundle. On the opposite
side the first singleton was available at a weakly lower price,
the second was excluded by dominance, and the bundle was
excluded by the sum. This proves the asserted conflict,
contradicting the defining essential supremum off a null set. Feasibility follows after null-set repair.

For clarity the corrected conditional revenue minus the original
conditional revenue is exactly
\[
 \begin{aligned}
 &\int_0^s J(P+u,B+u)\,du
   -(2P-1)e-e^2-(2B-1)d-d^2\\
 &\quad +\int_0^{(d-s)_+}
       \left[J(P+e-u,r-u)+\tfrac32u^2\right]du.
 \end{aligned}
\]
The last term follows from $-F_C$ for a discount of $u$ relative
to separate prices $P+e,r$. It is only integrated through the
actual discount. Thus in any asymmetric optimum in
Theorem~\ref{thm:asymproj} violating the desired conclusion, the
sum of these terms over the corrected slices must cover, through
negative contributions, all strictly positive gains on the other
slices. A universal sign for the corrected terms would be false.
For instance take $P=B=0.65$, $s=0.01$, $t=0.65$, $r=0.66$.
At the upper limit $e=h=0.005$ the expression is strictly negative
since $J(0.65+u,0.65+u)\le1/3$ and
$0.3(e+d)>s/3$. This example only checks a conditional sign. The other bidder's prices determine the actual value of $e$.
\begin{theorem}[Price dominance from three comparisons]\label{thm:asymnarrow}
Under the assumptions of Theorem~\ref{thm:asymproj} both low
singleton inequalities and the discount property always hold
almost everywhere.
\end{theorem}
\begin{proof}
Write $H$ for the original conditional revenue minus the corrected
one on a corrected premium slice, and put $z=e/d$, $w=A-r$.
Then $P,B>1/2$, since $PB\ge1/3$ and $P,B<A$.
We have $a\ge(2z-1)d$ and $s\ge2e$. We claim
\begin{align}
 H/d&<(2t-1)z-3P w,\label{eq:asymrate}\\
 H\ge0&\quad\Longrightarrow\quad B+e>.583.
 \label{eq:asymhigh}
\end{align}

For $0\le z\le1/2$, the exact formula above gives
\begin{equation}\label{eq:asymcompact}
 H/d\le (2P-1)z-3Pw+
       [1-3P+z^2+(1-2z)^2/4]d .
\end{equation}
Indeed $J(P+u,B+u)\ge J(P,B)$ up to $m=\min(s,d)$, since $u\mapsto J(P+u,B+u)$ is concave and $J(P+m,B+m)-J(P,B)=m[4-3(P+B)-3m]\ge m(4-3P-3r)\ge0$ by $P<A$ and $r\le A$. Any remaining premium removal is profitable since $J\ge0$ on the unit square.
In the discount integral $J(P+e-u,r-u)\ge J(P,B)-3(A-B)u$
since $P+e\le A$ and $r-u\ge B$. This gives an error at most
$3(A-B)(d-s)_+^2/2\le (1-2z)^2d^2/4$. Expanding proves
\eqref{eq:asymcompact}. The bracket is strictly below $-1/4$,
and $P\le t+(1-2z)d$ with $2z(1-2z)\le1/4$.
This gives \eqref{eq:asymrate}.

Suppose $B+e\le.583$, so $w+(1-z)d>1/12$.
The right side of \eqref{eq:asymcompact} is affine in $P$
and negative at $P=1/2$. At $P=A-zd$ it is
\[
 z/3-2w-[1+z^2-(1-2z)^2/4-3z(A-B)]d .
\]
Here $B\ge1/[3(A-zd)]\ge1/2+3zd/4$, so the bracket is at
least $3/4+z/2+9z^2d/4$. If $d\ge.04$ this exceeds $4z(1-z)$
since $4.09z^2-3.5z+3/4>0$. Using $2\ge4z$ gives negativity.
For $d<.04$ the expression is strictly below
$(1/2-z)(-1/3+5d/2)\le0$ by the bound on $w$.
This proves \eqref{eq:asymhigh} in this case.

For $z\ge1/2$, $s\ge2e\ge d$ and the correction is separate.
Compare with raising all three nonempty prices by $d$ and
removing any residual premium. This loses at most
$\int_0^d[3(P+u)(B+u)-1]du$ by the common fee formula.
The prices remain legal since $d\le1/6$ and $P,B<A$.
Cutting the resulting separate first price to $P+e$ gains
$(2P-1+d+e)(d-e)$. Thus
\[
 \begin{aligned}
 H/d&\le 3Pr-1+\tfrac32(r-P)d-d^2/2
       -(2P-1)(1-z)-(1-z^2)d\\
 &\le (2t-1)z-3Pw+(-3z^2+2z-3/4)d-d^2/2,
 \end{aligned}
\]
using $r-P\le1/6$ and $a\ge(2z-1)d$. This is strictly below the
claimed bound. If $B+e\le.583$, then $e\le.083$ and $B+2e\le A$.
The premium integral therefore pays at least $2eJ(P,B)$.
Consequently
\[
 H/d\le 2B-1+d+z[2P-1+e-2J(P,B)]
       \le .166-z/3+(1-2z)d<0.
\]
Indeed the bracket increases with $P$ since $B\ge1/2$, and at
$P=A-e$ it is at most $-1/3$. This proves both claims.

\paragraph{Revenue available on pure slices.}
Here we only use deterministic tests from Section~\ref{sec:purestrip}.
In particular the restrictions used below follow by changing prices
or adding an entry fee, so optimality among deterministic rules suffices.
Use either physical order, naming the contested good first.
Recall $V(x)=F(A,G(x)-x,G(x))$ from
Section~\ref{sec:newdiagonal}. A
pure menu facing $(v,u)$, $1/2<v<A$, $0<u<\sqrt{2/3}-v$,
has revenue at most $V(x)$ if an opposing purchase forces
the disjunction
\[
 k\ge x\quad\hbox{or}\quad c\ge x+y,
 \qquad \tfrac12<x\le A,\quad y\ge.583,\quad
 [x\ge.57\text{ or }xy\ge1/3],
\]
where $c$ is the pure bundle price and $k$ the upgrade of the
contested item. This disjunction follows whenever the opposing
buyer $(v,u)$ takes the first good against $(x,y)$, by the
bundle comparison with the other singleton.

Indeed in the discounted case the deterministic price tests in
Section~\ref{sec:purestrip} give first price at least $A$
and other price at most $A$. Lower the first price to $A$,
clipping the bundle price at separate pricing. Revenue weakly
increases and the disjunction persists because clipping gives
upgrade $A\ge x$. For $k\ge x$ the conditional quadratic gives
the upper bound $V(k)\le V(x)$. Otherwise raise the other
price to $A$ at fixed bundle price, then lower $c$ to $x+y$.
Both weakly increase revenue since $x+y>1$ and
$F_C(A,A,c)=-1/3+3(2A-c)^2/2<0$ on $[1,2A]$.
For $.57\le x\le A$ the difference
$V(x)-F(A,A,x+.583)$ is positive. Its endpoint values are
$17814899/216000000000$ and $9813251/54000000000$,
and its second derivative is $-1/2+3(A-.583)+27(A-x)^2/4<0$.
If $x<.57$, use $x+y\ge x+1/(3x)>.57+.583$ and
$V(x)\ge V(.57)$. This proves the bound.
For an old premium menu with prices $p,b,c$ in this order,
Section~\ref{sec:purestrip} gives $k>A$. Its revenue is at most
$V(A)$. If $p\ge A$, remove the premium for this bound. If $p<A$,
premium removal gains at least
\[
 \int_p^A J(l,b+l-p)\,dl\ge\int_p^A(2l-1)\,dl
  =p(1-p)-A(1-A).
\]
Hence the premium menu earns at most
$p(1-p)+b(1-b)-p(1-p)+A(1-A)\le A(1-A)+1/4=V(A)$.

After the feasible correction, additionally allow replacement
by the menu attaining $V(v)$ on every such pure strip where it
improves revenue. Its contested upgrade is $v$, the other good
is uncontested, and the opposing buyer cannot receive a bundle
since $v+u<\sqrt{2/3}$. All new bundle prices remain at least
$\sqrt{2/3}$, since on old discounts they did not fall, and clipping
on old premiums gives a sum at least $2/\sqrt3$.
The replacement menus are also dominant with these lower
bounds. The two physical orders have disjoint pure strips and
neither strip contains corrected premium slices with $H\ge0$.
In fact no corrected slice has a coordinate below $1/3$,
since $t>P-d>1/3$ and $r>B>1/2$ in its corrected order.

Use $W=-V'$ from Section~\ref{sec:newdiagonal}. For fixed
$(v,u)$ the gain over the original menu covers the integral of
$W(\xi)$ over the union of the levels $v<\xi<A$ at which the
original revenue is bounded by $V(\xi)$. Indeed these levels
form an initial interval by monotonicity. Integrating in $u$
over $0<u<\sqrt{2/3}-\xi$ yields a rate per $dv\,d\xi$ of
\[
       (\sqrt{2/3}-\xi)W(\xi)>.049
\]
whenever the bound holds throughout that interval up to null
sets. This follows from log concavity and the endpoint values,
as in Section~\ref{sec:newdiagonal}. We use this rate at most
once for each ordered pair of buyer and contested good.

\paragraph{Paying for the correction.}
Only slices with $H\ge0$ need consideration. They satisfy
$t>1/2$, $r\ge B+e>.583$ by the strict bounds above.
Divide them into two sets.
\begin{enumerate}
\item Suppose $t\ge.583$. Charge the other buyer's pure strip
for the second item at $\xi=r$, $v=r-q$, $0<q<d$.
The opposing buyer with second value $v>B$ and first value
$u<\sqrt{2/3}-r<1/3$ originally buys the second singleton.
Thus the bound by $V(r)$ applies with $x=r$, $y=t$,
since $r>.583$. With Jacobian one, the total required rate over
$t$ for a fixed pair $v,\xi$ is at most
$\int_{1/2}^A(2t-1)dt=1/36$, using $H/d$.
\item Suppose $t<.583$. By \eqref{eq:asymrate}, $e>0$ and
\[
       H/e\le (2t-1)-\tfrac32(A-r).
\]
Charge the portion of length $a_+$ to the other buyer's
first-item pure strip, at $\xi=t$, $v=t-q$, $0<q<a_+$.
The first value $v>P$ and other value $u<1/3$ force the
first singleton. The bound by $V(t)$ applies with $x=t$ and
$y=r$, since $a>0$ implies $tr>PB\ge1/3$. With Jacobian one
the required rate, integrated over $r$, is at most
\[
       \int_0^A [(2t-1)-\tfrac32(A-r)]_+\,dr
           =(2t-1)^2/3<.166^2/3 .
\]
These two direct charges have disjoint levels $\xi$.
\end{enumerate}

\paragraph{Using the opposing violation as well.}
In the second case there remains a length $e-a_+$ at rate $H/e$.
If this is positive then $e=E$. For each $0<q<e-a_+$ take
\[
                 v=t+q/2,\qquad \xi=t+q.
\]
Here $1/2<v<\xi<P+e\le A$. This time use the \emph{same}
buyer's pure strip for the first item. Indeed a positive measure
of reports $(x,y)$ in the conflicts defining $E$ have $x>\xi$
and $y>.583$. To see this, take $x-P$ sufficiently close to $E$
from below and use $y>B+x-P$ and \eqref{eq:asymhigh}.
These buyers have $xy>PB\ge1/3$, and the opposite menu
at each such report has first price $p<t$ by the crossed
purchases. Hence against each such menu the type $(v,u)$
with $u<\sqrt{2/3}-\xi$ originally buys the first singleton.
The pure menu facing $(v,u)$ consequently has original revenue
at most $V(x)\le V(\xi)$, by the disjunction just proved.
The absolute Jacobian from $(t,q)$ to $(v,\xi)$ is $1/2$.
Thus the required rate here is at most $2\cdot.166^2/3$.

All three comparisons hold almost everywhere. For the direct
ones apply Fubini to the original capacity inequalities and the
displayed changes of variables. For the last, at almost every
$(v,u)$ those inequalities hold against almost every $(x,y)$,
so a positive-measure set of conflicts is enough. The essential
suprema and the sections with positive measure are measurable
by integration of indicators. Endpoints, including $\xi=A$,
do not contribute to the integrals.

For each fixed pure buyer and contested physical good, the two
direct charges are from the other buyer, respectively with that
good second and first. They are disjoint in $\xi$. The last
charge is from the pure buyer itself with that good first.
There are no other charges. Their total rate is bounded by
\[
                  1/36+2\cdot.166^2/3<.049 .
\]
This leaves strict surplus wherever a positive measure of
charges is required. More precisely one can integrate over
the union of $(v,\xi)$ having positive section measure in the
respective remaining coordinate $t$ or $r$, counting each pair
only once for a fixed pure buyer and contested good. A positive
measure of corrected slices with $H\ge0$ gives positive area
of such pairs by the displayed Jacobians, since the total length
per slice is either $d>0$ or $e>0$. Off these corrected slices
all changes weakly improve revenue, strictly on every other
corrected slice and every other slice with a premium or violated
price. The deterministic support repair in Section~\ref{sec:detproof} gives pointwise feasibility.
Optimality therefore forces full dominance and the discount property.
\end{proof}
\subsubsection{One-sided contacts and a lottery across a price plateau}
\label{sec:one-sided-contact}
Assume discounted menus for a deterministic optimizer of the unrestricted
problem, with no symmetry or price dominance. Use $m=15/32$ and
$q_i,d_i$ of Section~\ref{sec:asymcontact}.
At an asymmetric first-item contact a jump in either bundle floor need
no longer be treated as an exception. The relevant sides depend on
whether the first-price comparison has a plateau.

\begin{proposition}[One-sided contacts]\label{prop:one-sided}
Let $A<a=q_i(b)<b\le1$. Put
\[
 M_- =\lim_{\rho\downarrow0}\operatorname*{ess\,inf}_{x>a-\rho,\ y} B_j(x,y),
 \qquad M_+=\operatorname*{ess\,inf}_{x>a,\ y}B_j(x,y).
\]
For $0\le s\le1$ write
\[
 W(s)=\lim_{\rho\downarrow0}\operatorname*{ess\,inf}_{t>b-\rho,\ r>s-\rho}
      B_i(t,r)\ge m .
\]
\begin{enumerate}
\item If $q_i(t)<a$ for every $t<b$, then
\[
 d_i(b-)\ge a+W(0)\quad\text{or}\quad d_j(a-)\ge b+M_- .
\]
\item Suppose $q_i(t)=a$ on some left neighborhood of $b$ and
$b=q_j(a+)$. Put $R=d_j(a)-b\ge0$. Suppose $R<M_+$, or $R=M_+$
and either $R=1$ or
\begin{equation}\label{eq:strict-witness}
 \operatorname*{ess\,inf}_{x>a,\ C_j(x,y)-B_j(x,y)<b} C_j(x,y)=b+R .
\end{equation}
Then
\[
 Z:=\lim_{\rho\downarrow0}\operatorname*{ess\,inf}_{t>b-\rho,\ r>R-\rho}
       (C_i(t,r)-a)\ \ge W(R) .
\]
In particular $d_i(b)\ge a+m$ if $b<1$.
\end{enumerate}
\end{proposition}
\begin{proof}
The limit exists by nesting. In both cases
$D=d_i(b-)-a>0$ by Section~\ref{sec:asymwidth} and left continuity
of $q_i$. In particular $Z\ge D$. We first record the lottery
comparison used for the loss estimates. Suppose a positive measure
of menus against $(u,z)$ has
\[
 u>t,\qquad C_i(u,z)<H,\qquad C_i(u,z)-B_i(u,z)<p_0 .
\]
Then on $v>p_0$, $v+y>H$ the reverse price $P_j(v,y)$ is at
least $t$ almost everywhere. This follows by Fubini since those
menus give item one to $(v,y)$. For an additional bound, on the part of this
region where $y>C_i(u,z)-P_i(u,z)$ for almost all the
comparison menus, those menus give the bundle. Thus if also
$u+z>t+r$ on that set of menus, then $C_j(v,y)\ge t+r$
almost everywhere on this part. The same argument bounds
$B_j(v,y)\ge z$ on comparison profiles with a forward bundle.
At an actual forward menu $P=P_i(t,r)>\max(A,p_0)$,
if we can exclude the reverse bundle and both reverse singletons
throughout $v>P-e$, $v+y>P+c$, $y>c$, then
$0<c<C_i(t,r)-P$ is impossible for sufficiently small $e>0$.
Indeed add $(1,\beta)$ at $P+\beta c$,
$\beta=e/(C_i(t,r)-P-c+e)$. Strict gains require also $y>c$.
The strict revenue gain follows from Section~\ref{sec:lotterytest}.
In applying this comparison the strict margins allow rational
parameters on measurable slices as usual.

There is a boundary case when using this comparison to bound
the bundle price by $H$. If $C_i=P_i>H$ and
$P_i>\max(A,p_0)$, cut $P_i$ slightly while keeping it above
$\max(A,p_0,H)$. Each new first singleton lies in $v>p_0$,
$v+y>H$. In the applications below the reverse first singleton
and bundle are both excluded there for such a small cut.
Revenue increases strictly since $(2-3P_i)(C_i-P_i)$ is
negative immediately below the initial price. The positive
second price preserves a discount during this small cut.

\paragraph{Approach from below without a plateau.}
Suppose $D<W(0)$ and $R_0=d_j(a-)-b<M_-$ in part 1.
Choose $R_0<M<M_-$. Then $B_j(v,y)\ge M$ almost everywhere
for $v>a-\sigma_0$ for some $\sigma_0>0$.
Then $q_j(a-)=b$: $q_i(t)<a$ for $t<b$ gives the lower bound
by the inverse relation of Section~\ref{sec:asymcontact}, while
$q_i(b)=a$ gives the upper bound directly. Thus $R_0\ge0$.
For $t_-=b-h$ put $x_-=q_i(t_-)$. Use the exchange of
Section~\ref{sec:asymbands} with
\[
 I=(x_-,a),\quad J=(t_-,b),\qquad 0<w<D .
\]
Raise $P_i$ to at least $a$ on $J$, and cut $P_j$ to at most $t_-$
on $I\times(0,w)$. The upper endpoints are now exactly $a,b$.
Since $C_i>a+w$ almost everywhere on $t>t_-$ for small $h$,
there is no reverse bundle conflict from a new singleton.
For $t>b$ the forward price is already at least $a$.
At intermediate levels $(x,t)$ on
$\mathcal E=\{(x,t)\in I\times J:q_i(t)<x\}$, the width
$z(x,t)=d_j(x)-t$ lies in $(0,M)$ almost everywhere and tends
uniformly to $R_0$. As in Section~\ref{sec:asymbands}, a forward
increase through $x$ requires $r\le z(x,t)$, so new second awards
are safe since their first values exceed $x_->a-\sigma_0$.
All width and gain estimates there only need the second price
bound $M$ on this restricted range of first values.
For clarity, in the inactive premium case at an intermediate
price $t<B_j$ the difference between the cut rate and
$(3t-2)B_j$ is
$2t-1/2-3tB_j+3B_j^2/2\ge 2t-1/2-3t^2/2\ge0$, as in
Section~\ref{sec:asymwidth}.
The reverse gain per $dx\,dt$ on $\mathcal E$ is at least
$(3t-2)w z(x,t)$. This region has positive area for each $h$.

For any small $\eta>0$ there are menus of positive measure with
$u>t$, $C_i(u,z)<a+D+\eta/4$, $C_i(u,z)-B_i(u,z)<a-\sigma$
for every $t<b$, with fixed $\sigma>0$ since $D<W(0)$ and $u$ can be taken
arbitrarily close to or above $b$.
Here the set of menus can depend on $t$. Thus
$P_j(v,y)\ge b$ almost everywhere on $v>a-\sigma$,
$v+y>a+D+\eta/4$, by taking $t\uparrow b$.
If $R_0>0$, shrink $\sigma$ so that
$d_j(a-\sigma)>b+R_0-\eta/2$.
For $r<R_0-\eta$ the reverse bundle is then excluded too.
If $R_0=0$, $t+r\le d_j(x)\le b$ and the reverse bundle is
excluded by $C_j\ge P_j$ off ties.
Because $r<M$, reverse second singletons are excluded for
$v>a-\sigma_0$. As $x_-\to a$, the lottery comparison now gives
$C_i(t,r)\le a+D+\eta$ on the changed menus in the indicated
ranges. In the positive-width case the remaining $r$ have length
at most $2\eta$ for small $h$. Divide the gain comparison by
$\int_{\mathcal E} z(x,t)\,dx\,dt>0$. The omitted range contributes
at most $O(\eta/R_0)$ when $R_0>0$ and is absent otherwise.
Let $h\downarrow0$, $\eta\downarrow0$, then $w\uparrow D$.
The result $(3b-2)D\le(3a-2)D$ is impossible.

\paragraph{A plateau with zero reverse width.}
For part 2 suppose first $R=0$ and $Z=D<W(0)$. Take $t_-=b-h$,
$x_+=a+e$ with $0<e<h^2$ so small that
$d_j(x_+)\le b+h^2$, and $t_+=q_j(x_+)\le b+h^2$.
Use the same exchange on $(a,x_+)\times(t_-,t_+)$ with $0<w<D$.
Here $0<z(x,t)\le h+h^2$ on $\mathcal E$ almost everywhere,
and its integral is at least $eh^2/2$ by integrating over
$(a,x_+)\times(t_-,b)$. The preceding lottery bound applies
when $t+r<b$, using $r<h+h^2<m$ to exclude reverse second
singletons. The part with $t+r\ge b$ has length at most $h^2$
in $r$ for each $(x,t)$, hence total volume $O(eh^3)$.
The same division yields the same contradiction.

\paragraph{Post-plateau menus.}
Suppose $0<R\le M_+$. We first show that if $b<1$ and $d_i(b)<a+m$,
then $Z\le d_i(b)-a$. Fix arbitrarily small $\eta>0$ with
$d_i(b)+2\eta<a+m$. For $t>b$ sufficiently close to $b$,
$q_i(t)>a$ by $q_j(a+)=b$ and the inverse relation.
For almost every such $t$ a positive measure of menus has
$u>t$, $C_i(u,z)<d_i(b)+\eta$, hence $C_i(u,z)-B_i(u,z)<a$.
On $r<R-(t-b)$ the reverse bundle is excluded at all $v>a$
up to a null set, since $C_j(v,y)\ge d_j(a)=b+R$.
The second singleton is also excluded there since $B_j\ge M_+$.
Using $P_i(t,r)\ge q_i(t)>a$, the lottery comparison gives
$C_i(t,r)\le d_i(b)+2\eta$ almost everywhere there.
Such points approach $(b,R)$ on sets of positive measure in
every neighborhood. This proves the claim upon sending $\eta$
to zero.

\paragraph{An exchange tilted towards high second values.}
Now suppose $Z<W(R)$. Choose $0<w<Z$.
Choose a small $0<\delta<R$ so that, almost everywhere,
\[
 t>b-\delta,\quad r>c:=R-\delta
 \quad\Longrightarrow\quad C_i(t,r)>a+w+\lambda,\quad B_i(t,r)>w+\lambda
\]
for some $\lambda>0$. For $h\downarrow0$ take $e\in(0,h^2)$
so small that
\[
 x_+=a+e,\qquad t_+=q_j(x_+)\le b+h^2,\qquad
 d_j(x_+)\le b+R+h^2.
\]
After further shrinking $e$, on $a<x<x_+$, $0<y<w$ the
reverse first price $p=P_j(x,y)$ lies between $b$ and $b+h^2$
almost everywhere. The lower bound follows from $q_j(a+)=b$.
For the upper bound use \eqref{eq:asymallprice}. If $b+h^2<1$,
a violation would require a positive measure of forward menus with
\[
 u>b+h^2,\qquad C_i(u,z)-B_i(u,z)<a+e,\qquad
 C_i(u,z)<a+w+e.
\]
For all small $e$ this is impossible. Indeed choose
$t_0\in(b,b+h^2)$ with $q_i(t_0)>a$, possible by the inverse
relation. Take $e<\min(q_i(t_0)-a,\lambda/2)$. For almost every
$t\in(t_0,b+h^2)$ and $r<R-(t-b)$ the reverse bundle is excluded
at first values above $a$ since $C_j\ge b+R$ there, and the second
singleton is excluded since $B_j\ge M_+$. Also
$P_i(t,r)\ge q_i(t_0)>a+e$. The lottery comparison with these
forward menus would imply $C_i(t,r)\le a+w+e$. This contradicts
the displayed bound with $\lambda$ on the positive area where also
$r>c$, since $h^2<\delta$.

On these reverse menus offer the lottery $(1,h)$ at $p+hc$.
A new winner requires $r>c$ and $t>b-h(r-c)$.
In the forward menus raise the first price to at least $x_+$
wherever
\[
 r>c,\qquad b-h(r-c)<t<t_+ .
\]
A forward change has $P_i(t,r)\ge a$ by the plateau. It requires
$r\le R+o(1)$, uniformly up to null sets. This is immediate for
$R=1$. Otherwise \eqref{eq:strict-witness} holds, automatically
if $R<M_+$ by $B_j\ge M_+$ above $a$. Thus for each $\epsilon>0$
there is a positive measure of reverse reports with first value
above $a+\gamma$, bundle price below $b+R+\epsilon/2$ and first
upgrade below $b-\gamma$ for some $\gamma>0$. For small $h$
these preclude $P_i<x_+$ at $r>R+\epsilon$.
At $r<R$ a new second award from the price rise can only replace
an old first singleton at first value above $a$, so the bound
$B_j\ge M_+$ excludes a conflicting second singleton. The price
rise stays below the bundle price. At $r\ge R$ raise the forward
bundle price by the same increment, which only removes awards.
At $t>t_+$ the first price is already at least $x_+$ almost
everywhere. Against any new lottery sale, the forward bidder
cannot buy the bundle by the displayed bound with $\lambda$,
and cannot buy the second singleton since $B_i(t,r)>w$.
This proves joint feasibility up to null sets.

For the reverse gain write $U$ for the increment in utility.
At fixed $r$ it is nondecreasing in $t$ and vanishes below $b-h$.
Thus
\[
 U(1,r)-3\int_0^1 U(t,r)\,dt\ge (3b-2-3h)U(1,r).
\]
The other upper edge contributes nonnegatively.
For $c<r<R-h^2$, the original upper-edge utility is $1-p$
since $C_j(x,y)-p\ge R-h^2$ and $B_j\ge M_+$.
Thus $U(1,r)=h(r-c)$ there, also when $p=1$.
The lower limit of the gain divided by $eh$ is at least
$(3b-2)w\delta^2/2$.

For the forward loss fix a small $\eta>0$ with $Z+2\eta<W(R)$.
For $t<b$ and $r<R$ in the changed set there are menus of
positive measure with
\[
 u>t,\qquad u+z>t+r,\qquad
 C_i(u,z)<a+Z+\eta/4,\qquad C_i(u,z)-B_i(u,z)<a-\sigma ,
\]
for some fixed $\sigma>0$, by the definitions of $Z,W(R)$.
Moreover $P_i(u,z)\ge a$ by taking the defining neighborhoods
inside the plateau or to its right.
If $C_i(t,r)>a+Z+\eta$, choose the lottery comparison with
$c'$ in $(Z+\eta/2,Z+3\eta/4)$ in place of $c$ and with
arbitrarily small first-value expansion. Every strict winner has
$v>a-\sigma$, $v+y>a+Z+\eta/4$, and $y>c'$.
Consequently those comparison menus give the bundle, since
$y>C_i(u,z)-P_i(u,z)$ and $v>C_i(u,z)-B_i(u,z)$.
They exclude the reverse bundle and both singletons, taking
$z>r$ as well in the defining neighborhoods.
This contradicts the lottery comparison, proving
$C_i(t,r)\le a+Z+\eta$.
The exceptional part $t\ge b$ or $r\ge R$ of the changed set
has area $o(h)$ by the bounds on $t_+$ and $r$.
Its revenue cost is $o(eh)$ since each changed utility differs
by at most $e$ and the revenue identity has norm at most five.
Integrating the loss rate $(3x-2)(C_i-x)$ for $a<x<x_+$
therefore gives, after division by $eh$, an upper limit
$(3a-2)(Z+\eta)\int_c^R(r-c)\,dr$.
Letting $\eta\downarrow0$ and then $w\uparrow Z$ gives
$(3b-2)Z\le(3a-2)Z$, impossible. As usual the simultaneous
repair of Section~\ref{sec:rule} enforces all pointwise conditions.
\end{proof}

\begin{corollary}[A tilt at a one-sided contact]\label{cor:one-sided-tilt}
In part 1 of Proposition~\ref{prop:one-sided}, if
$R=d_j(a-)-b<M_-$, the stronger conclusion $Z\ge W(R)$
of part 2 also holds, using this left value of $R$.
\end{corollary}
\begin{proof}
Only $0<R<M_-$ needs proof. Suppose $Z<W(R)$ and take
$w,\delta,c,\lambda$ as in the tilted exchange above.
Fix $R<M<M_-$. Let $\eta>0$ be arbitrarily small with
$\eta<\delta/8$, $Z+2\eta<W(R)$. Choose $t_0<b$ so close to
$b$ that $b-t_0<\eta/2$, $x_0=q_i(t_0)>a-\eta$ and
$d_j(x_0)>b+R-\eta$. We may take $t_0$ closer still as needed
below. On $I=(x_0,a)$ one has $t_0\le q_j(x)<b$ almost
everywhere by the inverse relation, since $q_i(t)<a$ for
every $t<b$. In particular $I$ is nonempty.

We claim $P_j(x,y)=q_j(x)$ almost everywhere on
$I\times(0,w)$. By \eqref{eq:asymallprice} a failure requires
a positive measure of forward menus with
\[
 u>q_j(x),\qquad C_i(u,z)-B_i(u,z)<x,\qquad C_i(u,z)<x+y .
\]
Take a positive-measure subset with common strict margins.
For almost every $t$ just above $q_j(x)$ but below both $b$ and
these $u$, one has $P_i(t,r)\ge q_i(t)\ge x$. For
$R-\delta/2<r<R-\delta/4$ the reverse bundle is excluded for
$v>x_0$ since $C_j(v,y')\ge d_j(x_0)>t+r$ there. So is the
second singleton since $B_j\ge M$ on this range if $t_0$ is
close enough to $b$. The lottery comparison with the indicated
menus forces $C_i(t,r)\le x+y$, contradicting
$C_i(t,r)>a+w+\lambda$. This proves the claim.

For fixed $t_0$ let $h\downarrow0$. On $I\times(0,w)$ add the
reverse lottery $(1,h)$ at $q_j(x)+hc$. For $r>c$ and $t<b$
raise $P_i(t,r)$ to at least
\[
 H(t,r)=\operatorname*{ess\,sup}
          \{x\in I:q_j(x)<t+h(r-c)\},
\]
with zero for an empty set. This is measurable and covers all
new first-item conflicts off null sets. At $t>b$ no change is
needed. All changes are at $t>t_0-h$, so the bounds
$B_i>w+\lambda$, $C_i>a+w+\lambda$ exclude the other conflicts
from a new lottery sale. For the forward increase through any
level $x<a$, the width bound gives $r\le d_j(x)-t\le R+\eta<M$
for small $h$. Indeed every such level is at least $q_i(t_0-h)$,
arbitrarily close to $a$ by first taking $t_0$ close to $b$.
Thus $B_j\ge M$ for the relevant reverse reports and the
first-price increase is safe.

For $x\in I$ a forward change through $x$ requires, almost everywhere,
\[
 q_j(x)-h(r-c)<t<q_j(x)
\]
by monotonicity of $q_j$ and the inverse relation. The extra
changes through levels below $x_0$ have total integrated length
at most $h[x_0-q_i(t_0-h)]=o(h)$ by left continuity, since they
require $t_0-h<t<t_0$. As in the plateau proof, for $r<R$ the
changed forward menus satisfy $C_i\le a+Z+\eta$. Indeed the
comparison menus have $u>t$, $z>r$,
$C_i(u,z)<a+Z+\eta/4$ and $C_i(u,z)-B_i(u,z)<a-\sigma$
for a fixed $\sigma>0$. By taking sufficiently small defining
neighborhoods we have $P_i(u,z)>a-\eta/8$ instead of the plateau
bound $P_i(u,z)\ge a$. This still gives a bundle at every strict
winner of the comparison lottery with $c'>Z+\eta/2$ once
$t_0$ is chosen so that $q_i(t_0-h)>a-\sigma/2$ for small $h$.

Divide by $h|I|$ and let $h\downarrow0$. The reverse gain has
lower limit at least $(3t_0-2)w\int_c^{R-\eta}(r-c)\,dr$ by
$C_j(x,y)-q_j(x)\ge R-\eta$ and the same upper-edge calculation.
The forward loss has upper limit at most
\[
 (3a-2)(Z+2\eta)\int_c^R(r-c)\,dr+\eta ,
\]
using the unit bound on the rate over $R\le r\le R+\eta$.
Here the interval $I$ was kept fixed until the $o(h)$ error
disappeared. Now let $\eta\downarrow0$, hence $t_0\uparrow b$,
and then $w\uparrow Z$. This gives the same strict contradiction.
\end{proof}

\begin{theorem}[A lottery across a price plateau]\label{thm:one-sided-drop}
In either of the preceding positive-width cases, take $R$ as in
Proposition~\ref{prop:one-sided}, part 2, or as in
Corollary~\ref{cor:one-sided-tilt}, respectively. Put
\[
 U=\lim_{\rho\downarrow0}\operatorname*{ess\,sup}_{
       b-\rho<t<b,\ R-\rho<r<R}
       (C_i(t,r)-P_i(t,r)).
\]
Then
\[
 \left(2\frac{b-A}{a-A}-1\right)W(R)\le U\le A,\qquad W(R)<A .
\]
In particular $(a-A)/(b-A)\ge90/109$. There is necessarily a
drop in the second price on some ordered pairs of reports of
positive measure, even though the first price truncated below
at $A$ is nondecreasing.
\end{theorem}
\begin{proof}
Put $W=W(R)$. By the preceding results $Z\ge W$. In both tilted
exchanges above take $0<w<W$. All arguments up to the forward
cost estimate still work: the two bounds with $\lambda>0$
require only $w<\min(W,Z)$. The small number $\delta$ may
be arbitrarily small. We replace the forward first-price increase
on $t<b$, $r<R$ by the following change. Write $P,B,C$ for the
old forward prices, $d>0$ for the prescribed increase, $u=C-P$.
There $C>a+w+\lambda$, $P+d\le a+e$ in the plateau case and
$P+d\le a$ otherwise. Thus $d<u-w$. Put
\[
 G(y)=\min\left(1,\frac{(u-y)_+}{u-w}\right),\qquad
 \widetilde u(x,y)=\max\{0,y-B,x-P+(y-u)_+-dG(y)\}.
\]
The last branch has successive second slopes $0,d/(u-w),1$,
so these are valid menus. Up to $y=w$ the first price is raised
in full, which suffices against every new reverse lottery sale.
Elsewhere first demand only shrinks. A new fractional second
award replaces an old first singleton with $x>P$. At such $x$
the reverse second price is at least $R$ in both arguments,
and an old reverse bundle was impossible. This verifies capacity.

There is no loss on the top edge. For $y<u$ we have $y<B$ up
to endpoints and the positive first threshold moves from $P$
to $P+dG(y)$. The exact revenue loss by horizontal integration is
\[
 \int_0^u\big[(3P-2)dG(y)+3d^2G(y)^2/2\big]\,dy
 \le (3(P+d)-2)d\,(u+w)/2.
\]
Given $\epsilon>0$, take $\delta$ so small that $u\le U+\epsilon$
almost everywhere in the changed corner, taking $t_0$ close
enough to $b$ in the nonplateau case. The previous estimates
on the exceptional parts of the price changes are unaffected.
In the plateau case divide by $eh$ and let $h\downarrow0$.
In the nonplateau case divide by $h|I|$, let $h\downarrow0$
and then $\eta\downarrow0$ as above. In either case the gain
and loss comparison, cancelling $\int_c^R(r-c)\,dr>0$, now reads
\[
 (3b-2)w\le(3a-2)(U+\epsilon+w)/2.
\]
Let $\epsilon\downarrow0$, $w\uparrow W$ to obtain the lower bound.

On the pre-corner rectangle, $C_i-P_i\le B_i$ by discount.
By \eqref{eq:asymallprice} with the goods exchanged,
$\max(A,B_i)$ is coordinatewise nondecreasing up to null sets.
Thus at almost every $t<b,r<R$ it is at most $\max(A,W)$:
compare with reports $t'>b-\rho,r'>R-\rho$ for arbitrarily
small $\rho$. Since $U>W$, necessarily $W<A$ and $U\le A$.
Substituting $W\ge15/32$ gives
$2W/(A+W)\ge90/109$. Finally, on a positive measure of
pre-corner reports $B_i$ exceeds $(U+W)/2$.
Restrict these to a positive-measure subset bounded away
from $b,R$ on the left. The definition of $W$ gives a
positive-measure set strictly above this subset in both
coordinates with prices below $(U+W)/2$.
\end{proof}

\begin{corollary}[A positive reverse width]\label{cor:no-zero-reverse}
The reverse width cannot vanish in either case of
Proposition~\ref{prop:one-sided}. More precisely, put
$R=d_j(a-)-b$ in part 1 and $R=d_j(a)-b$ in part 2.
Then $R>0$.
\end{corollary}
\begin{proof}
Suppose $R=0$. In both cases
$D=d_i(b-)-a\ge W(0)\ge m$ by the proposition.
Use the corresponding zero-width exchange with $0<w<m$.
Retain the deterministic reverse cut but replace the forward
increase by the tapered menu of Theorem~\ref{thm:one-sided-drop}
on every changed slice. Indeed $C_i>a+w+\lambda$ for some fixed
$\lambda>0$ on $t>t_-$ for small $h$, and $P+d\le a+o(1)$.
All changed forward menus have $r=o(1)<m$ uniformly, so every
new second award is safe. The reverse cuts add only first
singletons on $y<w$, where the taper makes the full required change.

Using just $u\le1$ in the loss estimate, the forward cost
is at most
\[
 (3a-2+o(1))\frac{1+w}2
       \int_{\mathcal E} z(x,t)\,dx\,dt.
\]
Indeed the price increments integrate to at most the width
integral exactly as in the proposition. The reverse gain is
at least $(3b-2-o(1))w$ times that same positive integral.
Divide, send $h\downarrow0$, then $w\uparrow m$, to obtain
\[
 \frac{a-A}{b-A}\ge\frac{2m}{1+m}=\frac{30}{47},
 \qquad b-a\le \frac{17}{141}.
\]
On the other hand apply Section~\ref{sec:asymwidth} with
the bidder labels interchanged. Approach $a$ from below in
part 1 and from above in part 2. The respective one-sided
limits of $q_j$ and $d_j$ both equal $b$, so
$b^2\ge b^2+2/3-(b-a+A)^2$. This requires
$b-a\ge\sqrt{2/3}-A>17/141$, a contradiction.
\end{proof}
\subsection{Audit of \texorpdfstring{Sections~\ref{sec:next24} to~\ref{sec:asym24}}{the joint changes across a common switch}}\label{sec:audit24}
\paragraph{Status.}
The main conclusions of Sections~\ref{sec:next24} to~\ref{sec:asym24} are conditional theorems.
There is no proof here of an explicit globally optimal auction or
of a strict benefit from lotteries. No new grid or revenue estimate
is used in these sections. The hypotheses in the table apply to
both bidders at almost all rival reports. The prices are canonical.

\begingroup\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}p{.29\linewidth}p{.65\linewidth}@{}}
\toprule
Assumption & Implication proved here\\
\midrule
Deterministic optimum within the deterministic class, sum dominance
and singleton dominance above $2/3$ &
Theorem~\ref{thm:asymnarrow} gives full price dominance and discounts.
The two bidders may have different menus.\\
A deterministic optimum among lotteries with these same price bounds &
Theorem~\ref{thm:allfour} now applies. The common switch must satisfy
$5/6<T<1-10^{-38}$. The smallest of $T$ and the four essential
infima of terminal barrier excesses satisfies $g>39/50$.\\
In addition $g<T$, and $v_j\le1/2$ for one member of a pair
attaining the minimum &
Section~\ref{sec:extension24} gives $g>7/8$. The lengths $v_i$
refer to separate prices of at most $g$ below the barrier.\\
Instead impose $g<T$ and $(3T-2)g>2(2-T-g)-3(2-T-g)^2/2$ &
Corollary~\ref{cor:corneratom} forces both second prices to be
constant on intervals ending at $g$ in a minimizing item order.
When $T\ge49/50$ the levels are strictly below $T$.
Equation~\eqref{eq:jump24} quantifies the required discontinuity
of the opposing upgrades.\\
Instead impose $g=T$ &
Proposition~\ref{prop:cornercap} forces separate pricing throughout
the terminal region. Proposition~\ref{prop:atomresidual} gives
$T<1-10^{-16}$. The lower cutoff $47/50$ in
Proposition~\ref{prop:atomramp} needs the two extra assumptions
there on the left upgrade and the set $E$.\\
\bottomrule
\end{tabular}
\endgroup

\paragraph{Why the asymmetric result needs both bidders.}
The rectangle in Section~\ref{sec:asymproj} defeats a simultaneous
increase of all underpriced singletons followed by clipping. The
first buyer switches goods while the second adds a good. A repair
with a fixed increase can also lose revenue. The final construction
uses the essential supremum of the actual conflict set. This matters
for two reasons. It limits the cost on the corrected menu, and a
positive remaining cost can be linked to a positive measure of
reverse first-price violations. The third comparison in
Theorem~\ref{thm:asymnarrow} uses exactly that link. With the
coarser upper bound on $e$ in place of the essential supremum,
the necessary reverse witnesses could be absent.

The argument uses only deterministic menu changes, including the
comparisons on the strips with one uncontested good. At each pair
$(v,\xi)$ the first two revenue charges are disjoint. The last
has inverse Jacobian two. The combined coefficient is at most
$51917/1125000<49/1000$. This check prevents counting the same
possible gain on the pure strip twice. The later exchange in
Theorem~\ref{thm:one-sided-drop} uses lotteries and assumes
discounts, so it cannot be inserted into the earlier argument
to infer its hypotheses.

\paragraph{Checks on the common switch.}
Section~\ref{sec:how} states how the results of this annex were checked. The reading paid particular attention to the kink and ramp
variations, the paired price caps, the two-sided comparisons on
asymmetric menus, and the switch calculations. The following points
are important for reproducing the arguments.
\begin{itemize}
\item A forward discount permits adding a lottery near the first
singleton. A strict slice has no limiting contribution on the
second upper edge. On a separate slice the same edge can contribute
$1-t$. The reverse change on $u=k(y)=y$ cannot be obtained by
dividing by $u-k(y)$. Section~\ref{sec:minterminal} includes the
cost of raising two prices on that event. No assumption of a
zero-measure diagonal is needed for $g>39/50$.
\item Compact restrictions on the first coordinates precede
the price increments. The shrinking neighborhoods outside the
compact set have vanishing excess measure. Bounds used after
division by $\int_K(3t-2)\,dt$ are uniform in $K$ after the
inner limits. In the interval estimate for the constant price
the inverse map is Lipschitz only on the part charged, where the
required equality holds. No change of variables through a possibly
singular monotone price curve is used elsewhere without a measure
bound.
\item The two-sided mean trace excluded by \eqref{eq:jump24}
would imply a contradiction if known independently. Truthfulness
controls the dependence on the buyer's report. It supplies no such
trace in the opposing report. The estimate concerns averages over
strips and does not prove pointwise convergence to a discontinuous
function.
\item In Section~\ref{sec:extendatom} a lost first sale at $x<t$
is compared with a price cut when $x<\tau$ and with a new first
sale when $\tau<x<t$. These are disjoint regions. The gain
comes from different terms in the two regions. Using the
price-cut derivative on both would be unjustified.
\item The comparisons first give capacity almost everywhere.
Deterministic repairs use the compatible choices of
Section~\ref{sec:detproof}. For lotteries Section~\ref{sec:rule}
gives simultaneous pointwise feasibility and truthfulness,
including zero-probability reports. At positive expected
reported value charge the ratio of expected payment to that
value times realized reported value. The ratio is in $[0,1]$
after normalization. At zero expected value charge zero.
Thus every proposed strict improvement can be realized with
nonnegative transfers and truthful utility after every outcome.
\end{itemize}

\paragraph{What the exact calculations verify.}
The command \texttt{sh}~\prog{verify-next.sh}, run inside \prog{code/},
runs these checks.
The asymmetric check uses polynomial identities and rational
endpoint evaluations. The two checks of the scalar bound in
Section~\ref{sec:atomresidual} obtain the same rational upper
endpoint for the positive-part calculation. The first converts
power coefficients to Bernstein coefficients. The independent
implementation reconstructs the coefficients by solving the
rational interpolation systems for degrees three and four from
the displayed functions. The bounds are used for the shape of
the auction. The scripts do not check the infinite-dimensional
arguments. No new Lean verification is claimed.

\paragraph{What remains to prove.}
For asymmetric bidders, either a violation of the sum inequality
or a singleton violation at a rival value above $2/3$ must still
be ruled out. The positive gain calculation for raising a low
singleton at fixed bundle price reverses sign above $2/3$.
For a discount that violates the sum bound, the projection can
raise the bundle price, so the proof of
Theorem~\ref{thm:asymnarrow} no longer bounds the cost.

Even assuming price dominance, the menu changes leave open whether all four schedules can satisfy the necessary inequalities. Theorem~\ref{thm:gone29} later settles this: with price dominance no deterministic auction attains the unrestricted optimum.
The residual test is particularly weak away from one because
it charges the top-edge term by a multiple of $1-t$. A further
test would have to retain the actual lengths of first sales near
that edge and the second prices on the same reports.
In the interior plateau case a concrete alternative is to vary
the two upgrade schedules across the positive mass in
\eqref{eq:jump24}, while preserving the other item's capacity.
The separate case does not have to contain such an interior
plateau. A solution excluding all deterministic candidates
would settle the comparison by Theorem~\ref{thm:detcomp},
but it would still require a separate construction and a matching
universal inequality to identify the optimal randomized auction.
\clearpage
\section{Excluding the common switch and randomization under bidder symmetry}\label{ann:step}
\subsection{Excluding the common switch}\label{sec:new29}
The strongest result of this annex is
Theorem~\ref{thm:gone29}. The common switch required by
Theorem~\ref{thm:allfour} is impossible, including when the
post-switch menus have strict discounts. The proof uses an incentive
constraint on lotteries to transfer sales from one bidder to the
other in a neighborhood of the switch. The gain required by this
transfer is inconsistent with the prices to the right of the switch.
Theorem~\ref{thm:gap29} gives a strict revenue consequence under
bidder symmetry.

Use $A=2/3$, $L=(2-\sqrt2)/3$ and $b_*=A+L$.
Discount means $C\le P+B$, including equality. Price dominance
means $P\ge t$, $B\ge r$, $C\ge t+r$. On every regular menu we
compare ordinary expected revenues, always with the two physical
items in the same order for both bidders. When bidders or items are
permuted, the entire auction is permuted. Unless explicitly stated
otherwise, optimality in these new sections means against \emph{all}
randomized mechanisms. Statements about conditional prices hold
almost everywhere. As in Sections~\ref{sec:rule} and
\ref{sec:lotterytest}, a simultaneous change feasible away from
null sets suffices for a contradiction. This uses the joint
repair with all supporting inequalities, so that no claim of
almost-everywhere feasibility is being substituted for pointwise
incentive and capacity requirements.

\subsubsection{Smoothing the other rival coordinate}
\label{sec:nocross29}
Assume a deterministic optimizer among all lotteries, with discounted
menus and no price dominance. Keep physical item order $X,Y$. Write
$P,B,C$ for its conditional prices at $(t,r)$, put $k=C-B$ and use
$q=q_i(t)$ from Section~\ref{sec:asymcontact}. Write $p,D,S$ for
the reverse menu at $(x,y)$. Let
\[
 K(t,c)=\operatorname*{ess\,sup}\{x:p(x,y)<t,\ x+y>c\},
 \quad H(t)=\lim_{n\to\infty}\operatorname*{ess\,sup}
 \{x+y:p(x,y)<t,\ x>q-1/n\}.
\]
Use zero for empty essential suprema. Here the boundary for $H(t)$
is $q$, which may differ from $t$. For almost every slice,
\begin{equation}\label{eq:K29}
 k\ge K(t,C),\qquad B<A\ \Longrightarrow\ k=K(t,C).
\end{equation}
Indeed $x>P$ or both $x>k$ and $x+y>C$ suffice for the first
award, and the reverse first award follows from $p<t$. If $B<A$
and $k>K(t,C)$, raise $B$ slightly, preserving $k_{\rm new}>K(t,C)$.
A new first award can only go to an old second singleton buyer
switching to the bundle, so the only possible conflicting purchase
is a reverse first singleton, excluded by $k_{\rm new}>K(t,C)$.
The gain rate $k(2-3B)$ is positive. These arguments require neither
price symmetry nor any order between $P$ and $t$.

\begin{proposition}[Smoothing the other rival coordinate]\label{prop:nocross29}
For almost every $t$, if a positive length of $r$ satisfies
\[
   P=q>A,\quad C=H(t),\qquad k<q,\qquad B\le A ,
\]
then $C(t,r)\ge H(t)$ for almost every $r$.
\end{proposition}

\begin{proof}
We give the reason that the smoothing of
Proposition~\ref{prop:mixjump} works in both directions here.
Apply it to the rival's \emph{second} coordinate $r$, holding $t$
fixed. The two evaluations $r_\pm=r\pm\epsilon(1-r)$ have the
same first value $t$. On interior slices suppose one menu has a
larger upgrade $k_1>k_2$ than the other, in either order.
Assume $B_1<A$ and $B_2\le A$. In the mean of these menus raise
the price of the plane pairing the second singleton of menu 1 with
the bundle of menu 2. Its strict cell, up to boundaries, is
\[
 k_2<x<k_1,\qquad \max(B_1,C_2-x,C_2-P_2)<y<1 .
\]
Indeed $x<k_1\le P_1$, and when $x\ge P_2$ the bundle comparison
also needs $y>C_2-P_2$.
On this cell the rival has zero demand in \emph{both} evaluations.
The bundle in menu 2 excludes a positive reverse first singleton,
a condition independent of $r$. In menu 1 the second singleton
excludes any reverse purchase containing the second item.
No other profile can change apart from null ties. Thus the change
is feasible after simultaneous repair.

The derivative of the gain equals three times the cell area minus
the length of its contact with the top edge. The plane has no
strict right-edge contact. For the pairs we use, $k_2<P_2$. Thus each vertical section on
$(k_2,k_1)$ has length strictly greater than $1/3$, giving a
strictly positive derivative. More precisely
if $k_1-k_2$, $A-B_1$ and $P_2-k_2$ are bounded below by a
positive constant and $B_2\le A$, the gain is uniformly positive
using one of finitely many fixed price rises. This follows from
compactness and continuity of the revenues of the two finite
maxima at fixed increments. At a limit with $k_1=1$ the top
term still gives a lower bound on the derivative since any
right-edge tie is retained by another plane.

For the given $t$, write $H=H(t)$. A strictly discounted
witness as in the statement has $K(t,H)\le k<q$ and
$H-q<A$. On $C<H$ one has $K(t,C)=q$, so
$k\ge q$ and $B\le C-q<H-q<A$. Suppose both $C<H$ and the witness set have positive measure.
Take one regular point of each set and consider the interval
between them. On its interior $B\le A$ almost everywhere,
by monotonicity of $\max(A,B)$ and the prices at the right
endpoint. The inequality $H-q>1/3$ follows from $H-q>C-q\ge B$ at $C<H$ and the singleton floor $15/32$ under discount (Section~\ref{sec:onset}, as used in Proposition~\ref{prop:swap-onset}). Choose the endpoints to be density points of their
sets and to allow the following conditional comparisons at almost
every interior point. This is possible by Fubini, since each
comparison giving strict profit on a positive measure of pairs
would permit a fixed choice of source coordinate on a positive
measure of targets with the same $t$, and all variations admit
the usual measurable rational tests.

Within this interval, on $C\ge H$, one has
$k\le q-\gamma$ for a fixed $\gamma>0$ depending on the
endpoints and $t$. For $B<A$ this follows from
\eqref{eq:K29} and $K(t,H)<q$.
Consider $B=A$. If the right endpoint is a witness, $P=q$
everywhere in the interval up to null sets, by monotonicity
of $\max(A,P)$. The witness can be copied at any earlier
coordinate by monotonicity of both reverse demands in $r$.
Its revenue is at least
$q(1-q)+(H-q)(1-H+q)$, by lowering $B$ to $H-q$ at fixed
$P,C$ for this estimate. This strictly exceeds
$q(1-q)+A(1-A)$ since $1/3<H-q<A$. A sequence of earlier
menus at $B=A$ with $k\to q$ would approach this latter
revenue, a contradiction.

If the right endpoint is instead a menu with $C'<H$, then
$k'=q$, $B'=C'-q<A$ and $P'\ge P$. In a menu with $B=A$
and $k\ge q-\gamma$, first replace $k$ by $k^*=\max(q,k)$,
holding $C$ constant, at a loss of at most $5\gamma$ by
the revenue identity. This reduces the second price by
$k^*-k$. Then reduce $B,C$ jointly by a fixed small $s>0$.
Choose $s$ so small that $A-\gamma-s>B'$,
$H-s>C'$, and $s+\gamma<1/24$. All prices are legal, since
$k^*\le P$, $P\le P'\le C'$ and $C\ge H$. The gain rate on
the joint reduction is
\[
 2B-1+(3k^*-2)(P-k^*)+\tfrac32(P-k^*)^2
 \ge 2(A-\gamma-s)-1>1/4
\]
with $B$ the moving second price. Thus the net gain is strict
for small enough $\gamma$. Feasibility of the final menu follows
directly. Every new first award has $x>k^*\ge q=k'$ and
$x+y>C'$, so the menu at the right endpoint gave that good.
Every second award is also covered by that menu since the
new second price, bundle price and upgrade $C-s-P$ are at least
$B',C'$ and $C'-P'$ respectively. The rival's awards at the
earlier coordinate are contained in its awards at the right
endpoint, as needed.

We have obtained a strict gap between the upgrades of the two
classes throughout the interval. To justify the integrated
smoothing argument, suppose the exceptional $t$ have positive
measure. On a positive-measure subset there are two intervals
with fixed rational endpoints, one strictly to the left of
the other inside $(0,1)$, in which the relative frequencies of
$C<H$ differ by at least $1/2$. On their convex hull the
bounds just proved hold almost everywhere, with $\gamma$
and the margin $A-(H-q)$ bounded below by a common positive
number. This follows by countable selection and the density
theorem at the original endpoints, using one-sided intervals
inside their span. All the stated bounds on the hull are
measurable conditions by integration in $r$. We may use fixed
intervals in $z=-\log(1-r)$ instead by the same argument
and frequencies in that variable.

For $r_\pm=r\pm\epsilon(1-r)$ the two $z$ values differ
by $h=\log((1+\epsilon)/(1-\epsilon))$. If $f$ is the
indicator of $C<H$ in $z$, then the integral of
$|f(z+h)-f(z)|$ over pairs in the hull is at least $c h$
for small $h$, uniformly in the selected $t$. Indeed use a
piecewise linear function vanishing outside the hull whose
derivative is the difference of the two normalized interval
indicators. Test the translation difference against this
function, extending $f$ by zero. Dividing by $h$ gives the
difference in frequencies up to $O(h)$, by the $L^1$ error
of translating a step function. The pairs crossing either
outer endpoint contribute only $O(h^2)$ before division
since the test function vanishes there. The density of $r$
relative to the lower $z$ coordinate is bounded below on the
compact hull. Thus on a set of area at least a positive
multiple of $\epsilon$, the paired plane has a uniform strict
gain as proved above, contradicting the $O(\epsilon^2)$
smoothing cost. This proves the proposition.
\end{proof}
\subsubsection{Strict separation of the terminal price from the diagonal}
\label{sec:diagonal29}
In the switch tests assume a deterministic maximizer among
lotteries with price dominance as in Theorem~\ref{thm:allfour}.
After the smoothing argument the letter $q_i$ again denotes the
terminal second price on $(0,g)$ in its left-continuous version.
Here $g$ is the minimum of $T$ and all four essential infima as in
Section~\ref{sec:minterminal}.

\begin{lemma}[Separation of the terminal price]\label{lem:presplit29}
In each orientation, for almost all $A<t<T$ and $0<r<1$,
\[
 C_i(t,r)\ge H_i(t),\qquad B_i(t,r)\ge\min(A,r+d_0)
\]
for a common constant $d_0>0$.
\end{lemma}
\begin{proof}
The first boundary $q$ in Section~\ref{sec:nocross29} equals $t$
for $t>A$ by dominance and the first prices on the pure strip.
Thus its $H$ is the full barrier $H_i$. On the pure strip the
menu has $P=t$, $C=H_i(t)$ and $B\le A$. Its discount has a
uniform positive lower bound $d_0$ by Section~\ref{sec:commonterminal}.
Proposition~\ref{prop:nocross29} gives the first assertion.
When $B<A$ the upgrade identity gives
$C-B=K(t,C)\le K(t,H_i(t))\le t-d_0$. Use $C\ge t+r$.
\end{proof}

\begin{theorem}[Thresholds above the diagonal]\label{thm:diagonal29}
In all four orientations $q_i(z)>z$ on $[1/2,74/125]$.
\end{theorem}
\begin{proof}
The onset formula gives the result at $1/2$. Suppose
$q_i(z)=z$ at a larger argument in this interval.
Use $p,D,S$ for the reverse prices at $(x,y)$.
The terminal inverse formula gives $S-p\ge z$ almost everywhere
on $y>z$, by using a countable sequence of regular levels
$r\uparrow z$ with $q_i(r)\le z$.

For small $h>0$ put $v=z-h$, $Y=z+h<A$.
On forward slices with $r>v$, $B<Y$ raise $B$ to $Y$ and
$C$ by the same amount. This only removes assignments.
Only $v<r<Y$ can be affected. The loss per unit rise at
intermediate price $B'$ is
\[
 2B'-1+(3P-2)\Delta-3\Delta^2/2,\qquad\Delta=P+B-C.
\]
For $t\le A$ affected reports have $t\ge1/2$ by
\eqref{eq:pressuresource}. There $P\le T$ by the cap
$P\le\max(T,t,t+r-g)$ since $g>39/50$.
Thus the last two terms cost at most $3(T-A)^2/2$ by
completing the square. On $A<t<T$ Lemma~\ref{lem:presplit29}
prevents any change for $2h<d_0$. On $t>T$ changed menus
are separate by \eqref{eq:entirebarrier} since $Y<g$.
Using $Y-B\le Y-r$ and integrating bounds the total cost by
\[
 2h^2[(2Y-1)(1/6+1-T)+(T-A)^2/4].
\]

On reverse slices with $0<x<1/2-3h$, $z<y<Y$ first reduce
$S$ to $p+z$, holding $p,D$ fixed. Put $p_0=G(z)-z$.
If $p\le p_0$ raise $p$ by $h$ at fixed new bundle price.
If $p>p_0$ instead lower that bundle price by $h$.
The final upgrade is $v$. All steps are legal for small $h$
since $D\ge y>z$, $p\ge1/2$, $z>1/2$ and $p_0<A$.
Any new award is part of a reverse bundle, requiring $r>v$.
The bundle price is at least $1/2+v>x+y$, so sum dominance
excludes a forward bundle. Both forward singletons are impossible
since $x<1/2$ and the new second price is at least $Y>y$.
Thus the joint repair applies.

For a moving upgrade $w=S-p$ and $j'=S-D$, the gain rate on
a bundle cut is
\[
 Q=2w-1+(2-3w)j'+3(D-w)^2/2.
\]
This is nonnegative for $z\le w\le1$ by $0\le j'\le1$,
separating at $w=A$. At $w=z$, $Q$ increases in $p$
and is minimized in $D$ at $A$ since its derivative in $D$
is $3D-2$. Its value at $p=p_0,D=A$ is
\[
 W(z)=z(2-3p_0)=z[1/2-9(A-z)^2/4].
\]
For $p\le p_0$ the first-price rise starts at rate
$z(2-3p)\ge W(z)$. The reverse gain is therefore at least
$(1/2-3h)h^2[W(z)-O(h)]$, with uniform error by the polynomial
derivatives. The initial bundle cut is counted only as a weak gain.

Optimality and passage to $h\downarrow0$ require
\[
 W(z)/2\le 2(2z-1)(1/6+1-T)+(T-A)^2/2.
\]
The left side minus the right side is concave in each variable
separately on $[5/6,1]\times[1/2,74/125]$ in $(T,z)$, and is
greater than $7/1000$ at the four corners. This is impossible.
\end{proof}
\subsubsection{A stronger barrier when one schedule rises early}
\label{sec:ramps29}
Take $R=74/125$. Suppose $g<T$ and choose a physical order in
which one of the two terminal excesses has essential infimum $g$.
Use $i,j$ for the two bidders in that order and put
$v_i=|\{0<r<g:q_i(r)\le g\}|$, and likewise for $j$.

\begin{proposition}[A stronger barrier after an early rise]\label{prop:ramp29}
If $v_i\le R$ for either bidder in this pair, then $g>21/25$.
\end{proposition}
\begin{proof}
Suppose $g\le21/25$. By Theorem~\ref{thm:extend24} both lengths
exceed $1/2$. Use $j$ forward and $i$ in reverse, and write
$q=q_j$, $v=v_j$ and $k(y)=|\{0<r<g:q(r)<y\}|$.
For $x>T$, $y>R$ the reverse second price $D$ is at least $g$,
by $v_i\le R$ below $g$ and by dominance above it.
On $1/2\le y\le R$ there is a uniform $\rho>0$
such that $\min(q_i(y),g)\ge y+\rho$.
Indeed $q_i$ is nondecreasing and left continuous, so the
difference is lower semicontinuous and has a strictly positive
minimum by Theorem~\ref{thm:diagonal29}. The bound extends with
a smaller $\rho$ to a short interval below $1/2$ by left continuity.
Thus on $x>T$, $1/2-\rho<y\le R$ we have $p=x$ and
$D\ge u=S-p\ge y+\rho$ almost everywhere by
\eqref{eq:entirebarrier}, after decreasing $\rho$ if necessary.

Use a compact set $K\subset(T,1)$ of positive measure where both
terminal excesses belong to $[g,g+2h]$, as in
Section~\ref{sec:minterminal}. We adapt Section~\ref{sec:extension24}
as follows. On $t\in K$, $0<r<\min(v,g-\eta)$ use
\[
 (y-q(r))_+ + (x-t+\delta f(r,y))_+,\quad
 f(r,y)=\max\left\{0,\frac{g-r}{g-L}\frac{y-R}{q(r)-R},
            1-\frac{q(r)-y}{\epsilon}\right\}\quad(y\le q(r)),
\]
omitting the middle term when $q(r)<R+\epsilon$ and setting
$f=1$ for $y>q(r)$. On $v+\eta<r<g-\eta$, where the menus
are strict for small $h$, use the extra option with utility
\[
  x-t+\delta\frac{g-r}{g-L}\frac{y-R}{l_j(t)-R}.
\]
The weights and slopes obey the same bounds as in that section
since $R<g$ and an active middle term requires $r\ge L$.

For the reverse menus use the same changes as in
Section~\ref{sec:extension24}, with the taper still beginning
in the region $1/2<y<g$. More explicitly, on $x\in K$ there
use $w(y)=\max\{k(y),\min(g-\eta,k(y+\epsilon))\}$, extending
$k$ by the same sublevel definition. For $k(y)\le g-\eta$
take the reverse utility
\[
 \max\{0,r-D,t-x+(r-u)_+-\delta G(r,y)\},\qquad
 G(r,y)=\min(1,(u-r)_+/(u-w(y))).
\]
Take $\epsilon<\min(\rho,\eta)/4$. On $y\le R$ one has
$w(y)\le y+\epsilon$ by dominance. On $y>R$ one has $u\ge g$.
Thus the denominator is bounded away from zero for fixed $\eta$,
and the slopes are admissible for small $\delta$.
Use the joint increase of $p,S$ by $\delta$ on $x\in K$,
$1/2<y<g$, $k(y)>g-\eta$, and on $y\ge g$, $x\in K$ with
$p<x+\delta$. Also use it at distance at most $\delta$ from
$K$ outside $K$ for $y>1/2$, and throughout this neighborhood
including $K$ for $1/2-\epsilon<y\le1/2$.

For $y\le R$ any extra forward demand requires $y>q(r)-\epsilon$
and hence $r<y+\epsilon<u$ when $x>T$ on the relevant strip.
There is no new strict-menu row there. On the taper $r\le w(y)$,
so $G=1$. For $R<y<g$ use $u\ge g$ and $w\ge L$, so the
middle term and strict row up to $g$ are covered by
$G\ge(g-r)/(g-L)$, and the final ramp is again covered by one
when active. The constant part above $q(r)$ has the same coverage.
New first demand requires $x>t-\delta>T$.
Indeed for the strict row, comparison with the old bundle gives
$y\le l_j(t)+O(\delta)$ and the coefficient on $\delta$ is then
strictly below one for small $\delta$ since $r>v+\eta>L$.
For $y\ge g$, use $r<g-\eta$ and sum dominance to rule out
a reverse bundle on any new first sale. The joint increase or
$p\ge x+\delta$ excludes a reverse first singleton. In each case
a new fractional second award is accompanied by the first,
and $D>r$ rules out reverse second singletons. A new reverse
second award on the taper requires $t>x$ and $r>k(y)$, so the
original forward bidder had neither a bundle nor a second
singleton. Indeed for $r<g$ the price $q(r)$ is at
least $y$ at $r>k(y)$, and for $r\ge g$ the price is at
least $r>y$. The first-sale check excludes a new forward second
award there as well. This proves feasibility up to the usual repair.

Divide the revenue difference by $\delta\int_K(3t-2)\,dt$
and take the successive limits $\delta,\epsilon,h,\eta\downarrow0$
as in Theorem~\ref{thm:extend24}. The reverse loss is bounded by
$\int_{1/2}^g(k(y)+g)/2\,dy$. Indeed the taper has rate
$(u+w)/2$ after normalization, $u\le g+2h$ and $w\to k$
almost everywhere. The other contributions vanish as there,
using $|\{y<g:k(y)>g-\eta\}|\le\eta$ and the uniform bound on
utility increments divided by $\delta$. In particular on
$x\in K$ the limiting cost above $g$ is supported on $p=x$,
which requires $y\le g+2h$ by \eqref{eq:fullswitch}.
The forward contribution
from the constant part is at least
$v(1-g)+\int_{1/2}^g k(y)\,dy$.
The middle term on separate menus and the strict row add at least
\[
 \int_L^g\frac{(g-r)(\min(q(r),g)-R)_+}{2(g-L)}\,dr
 =\int_R^g\frac{(g-k(y))^2}{4(g-L)}\,dy .
\]
This follows by integrating the linear pieces first in $y$ and
then reversing order. The omitted endpoints in $r$ have vanishing
length. All estimates after taking the inner limits are uniform
in the chosen compact set.
Since $k(y)\ge L$ for $y>1/2$, completing the square on $(R,g)$
now yields
\[
 \tfrac12(1-g)\le v(1-g)\le
    (R-1/2)(g-L)/2+(g-R)(g-L)/4.
\]
At $g=21/25$ the right side is below $7/100$, even using
$L>39/200$, while the left is $8/100$. The contradiction only
strengthens as $g$ decreases.
\end{proof}
\subsubsection{Transferring first sales at the left bundle boundary}
\label{sec:wedgetransfer}
Assume the hypotheses of Theorem~\ref{thm:allfour} throughout.
In a fixed physical order let $i$ have the smaller of the two left
pure upgrade limits at $T$ (the left pure excesses, since $P=t$ on the pure strip), including either bidder in a tie.
Write $l$ for this limit. Thus $L<l<3/5$, and the full barrier
excesses on the left have essential limits at least $l$ for both
bidders. For bidder $i$ this limit is $l$ because its pure menus
have a strict discount on the left. Write $q=q_i$ for the terminal
second price on $r<g$, where $g>39/50$ is the minimum in
Section~\ref{sec:minterminal}. Use its left-continuous version,
and put
\[
 Q=q(l),\qquad c=3T-2,\qquad
 v=\operatorname*{ess\,liminf}_{t\downarrow T}l_i(t)\ge g.
\]
In particular $l\le Q\le T$. Define, for $m\ge g$, $q'\le T$,
\[
 \mathcal D(T,q',m)=
  (2T-1-cq')d+\tfrac32(T+q'-4/3)d^2-\tfrac12 d^3,
 \qquad d=(q'-m)_+ .
\]
This is the revenue loss on passing from prices
$T,q',T+\min(m,q')$ to separate prices $T,q'$.
Indeed it is the integral of $-F_C$ over the change in the
bundle price. For $m<q'$ the integrand at $C=T+u$ is
\[
 2T-1-cu+(3u-2)(q'-u)+\tfrac32(q'-u)^2>0
 \qquad(m\le u\le q'),
\]
so $\mathcal D$ decreases weakly in $m$.

\begin{theorem}[Transferring first sales at the bundle boundary]\label{thm:wedgetransfer}
Every such orientation satisfies
\[
       \frac{(Q-l)^3}{2}\le \mathcal D(T,Q,v).
\]
Thus, if $Q>l$, the post-switch menu must be strictly
discounted arbitrarily close to the switch at second prices
near $Q$, with $Q>v\ge g$.
\end{theorem}

\begin{proof}
Suppose $Q>l$. The first price of the reverse bidder will be denoted
by $p(x,y)$ and its other prices by $D'(x,y),S(x,y)$.
Put $u=S-p$. We first verify the report restrictions used below.

\paragraph{Two uniform restrictions near the switch.}
For each $Y<Q$ with $Y>l$ there are $r_0<l$ arbitrarily close
to $l$ such that
\begin{equation}\label{eq:wedgeB}
      B_i(t,r)>Y\qquad(t>T-\zeta,\ r>r_0)
\end{equation}
almost everywhere for some $\zeta>0$ depending on $r_0,Y$.
If $Y<1/2$, use the universal price floor. Otherwise use the
simplified terminal supremum to choose a positive area of
$(x,y)$ with $y>Y$ and $u<r_0$. On this set $p\le T$ almost
everywhere by the cap $p\le\max(x,T,x+y-g)$ and sum dominance.
In fact $p<T$ almost everywhere there. If $p=T$, then $x<T$
up to a null line, and $x+y\le S<T+l$.
Lowering $p$ alone a sufficiently small amount is profitable
and feasible. Any new first award must be a singleton to a
type with first value immediately below $T$. It cannot conflict
with a forward first singleton since $x<t$. A competing
forward bundle would require $C_i-B_i<x<t$, hence
$C_i\ge t+l_i(t)$ by the full barrier, which tends essentially
to $T+l>x+y$. The usual countable price cuts rule this out on
positive measure. Choosing a positive area of these witnesses
with $p<T-\zeta$, every $t>T-\zeta$, $r>r_0$ gives the reverse
buyer both items there. This proves \eqref{eq:wedgeB} by
discount and Fubini. Enlarging $r_0$ towards $l$ preserves it.

For $r_0$ as above, with $Y>l$ fixed, and $r_0<r\le l-b$
for each fixed $0<b<l-r_0$, the pre-switch prices for all
sufficiently close regular $t<T$ are
\begin{equation}\label{eq:wedgepre}
 P_i=t,\qquad B_i>Y,\qquad C_i=t+l_i(t).
\end{equation}
Indeed \eqref{eq:fullswitch} gives $P_i=t$, and separate
pricing would contradict the lottery bound $B_i\le l_i(t)$.
The strict case gives the stated bundle price by the barrier
and the lottery test since $l_i(t)>r$. The uniformity here
uses only the essential limits from the left.

Take any nondegenerate compact interval $J\subset(l,Q)$,
choosing $Y$ strictly above its upper endpoint and then
$r_0$ as in \eqref{eq:wedgeB}. On the following strip of
reverse reports, for sufficiently small $s_0>0$, we have
\begin{equation}\label{eq:wedgeatom}
 y\in J,\quad 0<s=x+y-T-l<s_0
 \quad\Longrightarrow\quad p=T,\quad u\ge l+s
 \quad\text{a.e.}
\end{equation}
Indeed the cap gives $p\le T$, since $x<T$ and $l+s<g$.
The forward buyer receives the bundle in \eqref{eq:wedgepre}
for a positive area of reports arbitrarily close to $T$ from
below. Hence $p\ge T$. The bound on $u$ follows by sum
dominance. This argument also keeps $0<x<T$ uniformly away
from its endpoints.

\paragraph{Smoothing and the forward change.}
Let $0<a'<a<1$. Apply the smoothing of
Proposition~\ref{prop:mixjump} with a uniform rather than a
two-point displacement. More explicitly, let $\xi$ be uniform
on $[-1,1]$ and put
\[
 t_\xi=t+\epsilon(1-t)\xi,\qquad h=\epsilon(1-T).
\]
Average the forward menus at $(|t_\xi|,r)$ and the reverse
utilities at $((t_\xi)_+,r)$. Feasibility and the $O(\epsilon^2)$
total revenue cost follow by conditioning on $|\xi|$ in that
proposition. In particular the reverse first slope carries
factor $1-\epsilon\xi$ where $t_\xi>0$. Write
$z=(t-T)/(\epsilon(1-t))$. On $|z|<a$ the pre-switch and
post-switch weights are $\alpha=(1-z)/2$ and $1-\alpha$.
Here $dt/dz=h/(1+\epsilon z)^2$.

Fix $K>0$ and put
\[
 H(y)=\max\{0,\min(K(y-l),Q-y)\}.
\]
Let $b>0$ be small, set $m=b^{3/2}$, and draw a nonnegative
amplitude $d$ with density $m/d^2$ on $[m,b]$ and the remaining
probability $m/b$ at zero. Its mean is
$M=m\log(b/m)$. This draw is internal to the menu, with its
utility and slopes averaged. We will take $\epsilon\downarrow0$
first and $b\downarrow0$ second. Use $b<(l-r_0)/4$.

On $|z|<a$, $r_0<r<l-b$, pair an independently sampled
pre-switch menu $f$ and post-switch menu $g_+$, each
with its conditional law given the corresponding side of
the smoothing. Use
\[
 \alpha f+\lambda g_{\rm sep}+(1-\alpha-\lambda)g_+,
 \qquad \lambda=d(r-r_0),
\]
where $g_{\rm sep}$ uses the post-switch separate prices
$t_+,q(r)$ and $t_+$ is the sampled post-switch first value.
Passing from $g_+$ to $g_{\rm sep}$ only removes awards, by
\eqref{eq:entirebarrier}. For small $b$ we have
$0\le\lambda\le1-\alpha$ and $\lambda K<\alpha$.
Write $t_-$ for the sampled pre-switch first value,
$l_f=l_i(t_-)$ and $B_f=B_i(t_-,r)$.
In the first two terms replace their sum by
\begin{align*}
 &\lambda(x-t_+)_+ +\max\big\{
      \alpha f_0+\lambda(y-q(r))_+,\\
 &\hspace{40mm}\alpha(x+y-t_--l_f)
         +\max(\lambda(y-q(r)),-\lambda K(y-l_f))\big\},
 \\ &
 f_0=\max(0,x-t_-,y-B_f).
\end{align*}
This is a convex normalized menu with slopes between zero and
$\alpha+\lambda$ coordinatewise. Relative to the original
two-term sum it reduces the weighted bundle branch by
\[
  \lambda H_f(y),\qquad
  H_f(y)=\max\{0,\min(K(y-l_f),q(r)-y)\},
\]
on $l_f<y<q(r)$ and leaves the utility unchanged elsewhere.
Below $l_f$ the altered branch loses to the first singleton
since $\lambda K<\alpha$. The first allocation can only shrink,
as the $g_{\rm sep}$ first allocation is unchanged and any
switch in $f$ is away from its bundle. A new second allocation
requires an old $f$ bundle, with $x+y>t_-+l_f$, $y>l_f$.
Thus the old reverse menu cannot give the second item at any
smoothed evaluation since $r<l-b$ and $\epsilon$ is sufficiently
small relative to $b$. This uses second and sum dominance.

On $|z|<a$, $l-b\le r\le l+2b$, instead raise the bundle
price in every sampled forward menu to at least $T+l+2b$,
keeping both singletons. This only removes awards. The cost
is $O(hb^2)$ by sum dominance, since the changes in utility
are $O(b)$, and the strip has area $O(hb)$. All other
forward menus are unchanged.

\paragraph{How much first capacity is released.}
Fix $0<\theta<1/4$.
Take $r_0$ so close to $l$ that $q(r_0)>Y$ and
\[
 H_f(y)\ \ge\ (1-\theta/4)H(y)\qquad (y\in J,\ r>r_0)
\]
for the changed menus and sufficiently small $\epsilon$. This is
possible since $H$ has positive minimum on $J$.
Now choose $r_1\in(r_0,l)$ and fix a large
constant $N$, depending on these choices and $a,a'$, and use
only the reports
\[
       y\in J,\qquad Nm<s=x+y-T-l<b/N
\]
for the reverse change. For $|z|<a$, $r_1<r<l-b$ and such
a report, the original pre-switch buyer takes the bundle and
$f_0=0$, for sufficiently small $\epsilon$ at fixed $b$.
Indeed $x<t_-$, $y<B_f$, and $x+y-t_--l_f=s+o(1)$
uniformly up to null sets. The post-switch buyer gets nothing,
since $x<t_+$, $y<q(r)$ and $x+y<t_++\min(g,q(r))$ for small $b$.
The pre-switch first award is lost when
\[
           d>\frac{\alpha(x+y-t_--l_f)}
                        {(r-r_0)H_f(y)}.
\]
This cutoff lies in $[m,b]$ uniformly. For the lower bound
use $\alpha\ge (1-a)/2$, $s\ge Nm$ and then small $\epsilon$.
For the upper bound use $r-r_0\ge r_1-r_0$, the uniform lower
bound on $H_f$ over $J$, and $s\le b/N$.
The released first probability, after averaging, is at least
\begin{equation}\label{eq:releasedwedge}
             (1-\theta)\,\frac{m}{s} H(y)(r-r_0).
\end{equation}
In fact $\alpha$ times the tail probability of $d$ is
\[
 \frac{m(r-r_0)H_f(y)}{x+y-t_--l_f}-\alpha m/b.
\]
The last term is at most $\theta m H(y)(r-r_0)/(4s)$ by
increasing $N$, and the denominator of the first is arbitrarily
close to $s$ in relative error before $b$ is sent to zero.
This is the reason for using the indicated distribution of
amplitudes.

\paragraph{Reverse change and capacity.}
On the restricted reverse reports define
\[
 \gamma=(1-2\theta)\frac m s H(y).
\]
In the smoothed reverse utility for $|\xi|<a'$ add the lottery
branch
\[
             t_\xi-T+2h\gamma(r-r_1)_+
\]
to the maximum defining the old menu at $( (t_\xi)_+,r)$.
The old first price is $T$ by \eqref{eq:wedgeatom}.
This is convex, nondecreasing and normalized, with second
slope at most $2h\gamma$. The first slope of this branch
is $1-\epsilon\xi$. After averaging, the new total first
slope is at most one because every component slope is bounded
by this same factor and its average is one.

Any additional first sale requires $r>r_1$ and
\[
         T-2h\gamma(r-r_1)<t_\xi<T,
\]
since above $T$ discount already gave the first item.
This implies $|z|<a$ for $N$ sufficiently large and small
$\epsilon$. Indeed $t_\xi-T=\epsilon(1-t)(z+\xi)$ and
$(1-T)/(1-t)=1+\epsilon z$, while $\gamma\le1/N$.
The weighted increment in first probability is at most
\[
       (1+\epsilon)(1+\epsilon z)\gamma(r-r_1)
\]
by integrating over the possible interval of $\xi$ with
density $1/2$. For $r<l-b$ it fits under
\eqref{eq:releasedwedge}. For $l-b\le r\le l+2b$ the buyer
facing $(t,r)$ gets nothing after the forward bundle increase,
by $x<t_\xi$, $y<Y$, \eqref{eq:wedgeB} and $s<b/N$.
For $r>l+2b$ sum dominance already gives the same conclusion.

For clarity check the second item separately. A new reverse
second award needs $r>r_1$. On $|z|<a$, $r<l-b$, the old
reverse second probability was zero on these reports, by
$r<y$ and $t_\xi+r<x+y$. The changed forward second
probability is at most $\alpha+\lambda$ before averaging
over amplitudes, since the residual post-switch menu gives
nothing. This leaves a uniform positive margin for the
new reverse second slope $2h\gamma$. Above this range of $r$
the forward award vanishes as just proved. Outside $|z|<a$
there was no change in the forward rules, and any additional
second probability in a component with $|\xi|<a'$ requires
an old reverse first sale there, since no new first sale is
possible there. A forward bundle was then impossible at that
evaluation, and a forward second singleton is excluded by
\eqref{eq:wedgeB}, since $t_\xi\ge T$ at any such activation.
Thus the second item also respects capacity.

All tests may ignore null sets by Fubini, including with respect
to the menu draws. The averaged menus have the averaged
supporting slopes, by integrating their linear support
inequalities. The usual simultaneous repair therefore gives
pointwise feasibility and truthfulness without changing the
revenue.

\paragraph{Comparing the two changes.}
Normalize the total revenue gain by $2hM$. For the reverse
part, at fixed $b$ divide the component utility increment by
$2h\gamma$. The quotient is bounded by one. It tends almost
everywhere in the square and on the right edge to
\[
   (r-r_1)_+{\bf1}_{\{t>T,\ r<u\}},
\]
using $u\le D'$ by discount and the old first singleton
region. On the top edge the change is nonnegative. The
revenue identity therefore gives a limiting gain per unit
$2h\gamma$ of at least $c(u-r_1)^2/2$, with $u\ge l$.
The fraction of altered $\xi$ is $a'$. Integrating $dx\,dy=ds\,dy$,
\[
 \int_{Nm}^{b/N}\frac{m}{s}\,ds
          =M-2m\log N .
\]
Thus in the successive lower limits as $\epsilon\downarrow0$,
$b\downarrow0$, the normalized reverse gain is at least
\[
       a'(1-2\theta)c\,\frac{(l-r_1)^2}{2}\int_J H(y)\,dy .
\]

For the forward part, passing from the post-switch menu to
separate pricing costs at most
\[
 \lambda\left(\mathcal D(T,Q,v)+
        \omega(Q-q(r_0))+o(1)\right)
\]
per sampled pair. Here $\omega$ is a modulus tending to zero
at zero, by uniform continuity of the price formula, and the
$o(1)$ vanishes as $\epsilon\downarrow0$ by the essential lower
limit defining $v$ and monotonicity of $\mathcal D$ in its
last argument. The tilt itself decreases the right-edge
utility by at most $\lambda H_f(y)\le\lambda(H(y)+o(1))$
and leaves the top edge unchanged. For $y\in J$, $f_0$ has no
second singleton sale and the decrease equals $\lambda H_f(y)$
throughout
\[
    1\ge x>T+l-y+C_a b+o(1)
\]
with a fixed $C_a>0$ large enough. Indeed the old bundle
beats empty there with enough margin to cover
$\lambda H_f/\alpha$, and its margin over the first singleton
is $y-l_f$ bounded away from zero. Hence it gives a positive
interior term in the revenue change. Outside $J$ that term
is nonnegative. Averaging $\lambda$ gives $M(r-r_0)$,
and $b^2/M\to0$ makes the extra strip cost negligible.
The original smoothing cost also vanishes after normalization
since $\epsilon$ is sent to zero first.
Thus the normalized forward gain has successive lower limits
at least
\[
 a\frac{(l-r_0)^2}{2}
 \left[
 -\mathcal D(T,Q,v)-\omega(Q-q(r_0))-\int_l^Q H(y)\,dy
   +3(1-\theta/4)\int_J(1-T+y-l)H(y)\,dy
 \right].
\]
All bounded convergence arguments here are on fixed domains
at fixed $b$ or use the displayed uniform bounds after the
first limit.

The sum of the lower bounds is nonpositive by optimality.
Divide by $a(l-r_0)^2/2$, let $r_1\downarrow r_0$ and then
$r_0\uparrow l$, using left continuity of $q$. The constant $N$
need not stay bounded in these outer limits. Then take
$a'\uparrow a$, $\theta\downarrow0$, and let $J$ exhaust
$(l,Q)$. The result is
\[
 0\ge-\mathcal D(T,Q,v)
       +\int_l^Q\big[c-1+3(1-T+y-l)\big]H(y)\,dy.
\]
Finally $K\uparrow\infty$ gives $H(y)\to Q-y$ on $(l,Q)$.
Since the bracket equals $3(y-l)$, the integral tends to
$(Q-l)^3/2$. This proves the theorem.
\end{proof}

\paragraph{A consequence for high barriers.}
If $Q>l$ then $v<21/25$. Otherwise $Q>v\ge21/25$ and
writing $d=Q-21/25$ gives
\[
 \mathcal D(T,Q,v)\le\mathcal D(T,Q,21/25)
                   \le\mathcal D(Q,Q,21/25).
\]
The second inequality follows since
$2-3Q+3d/2<0$ and $T\ge Q$. Now
\[
 \tfrac12(Q-3/5)^3-\mathcal D(Q,Q,21/25)
   =.006912-.1568d+.88d^2+d^3>0.
\]
Indeed replace the cube by its tangent at $.08$ to get the
positive quadratic $.005888-.1376d+.88d^2$ with negative
discriminant. This contradicts Theorem~\ref{thm:wedgetransfer}.
\subsubsection{Exclusion of every common switch}
\label{sec:allgone29}
\begin{theorem}[No price-dominant deterministic auction attains the optimum]\label{thm:gone29}
A deterministic, price-dominant auction cannot be optimal among
all randomized auctions in the model of Theorem~\ref{thm:main}.
\end{theorem}
\begin{proof}
Suppose otherwise. Theorem~\ref{thm:allfour} supplies a common
switch $5/6<T<1$. Take a physical order attaining the minimum
terminal barrier if $g<T$, and either physical order if $g=T$.
Choose the bidder with smaller left pure excess $l$ in that order.
Section~\ref{sec:wider} and the uniform gap above $L$ give
\[
 L<l<\tfrac12+\frac{1}{6+6\sqrt{2/(3T)}}<74/125 .
\]
Thus $Q=q_i(l)>l$, by the price floor if $l<1/2$ and by
Theorem~\ref{thm:diagonal29} otherwise.
Theorem~\ref{thm:wedgetransfer} and the polynomial comparison give
\[
              g\le v<21/25,\qquad g\le v<Q\le T.
\]
Here $v$ is the right lower limit of the terminal excess,
whereas $v_i$ in Proposition~\ref{prop:ramp29} is a length.
In particular $g<T$. The monotone schedule satisfies
$v_i=|\{0<r<g:q_i(r)\le g\}|\le l<74/125$.
Proposition~\ref{prop:ramp29} now gives $g>21/25$, a contradiction.
\end{proof}

\begin{corollary}[Asymmetry of a deterministic unrestricted optimizer]\label{cor:gone29}
Every deterministic unrestricted optimizer, if any, must have
different canonical price schedules for the bidders on a set of
positive area. It must violate either the bundle comparison or
one of the two high singleton comparisons of
Theorem~\ref{thm:asymproj} on a set of positive area for at least
one bidder.
\end{corollary}
\begin{proof}
Apply Theorems~\ref{thm:symmetricdominance} and
\ref{thm:asymnarrow} separately, followed by Theorem~\ref{thm:gone29}.
\end{proof}
\subsubsection{Randomization under bidder symmetry and its stability}
\label{sec:strict29}
For general lotteries, normalize the conditional utilities $f_i(z)\in K$
as in Section~\ref{sec:detproof}. Here $z=(t,r)$ is the other
bidder's report. For $f\in K$ use the three numbers
\[
 P(f)=1-f(1,0),\qquad B(f)=1-f(0,1),\qquad C(f)=2-f(1,1).
\]
These are the canonical prices at the three nonempty vertices,
by monotonicity and the coordinate Lipschitz bounds. For a general
lottery we make no assertion that these three bundles are offered.
Define
\begin{align*}
 d(z,f)&=(t+r-C(f))_+
  +\min\{(t-A)_+,(t-P(f))_+\}
  +\min\{(r-A)_+,(r-B(f))_+\},\\
 D_{\rm price}(M)&=\int_D\sum_i d(z,f_i(z))\,dz,\qquad
 D_{\rm sym}(M)=\int_D\|f_1(z)-f_2(z)\|_\infty\,dz .
\end{align*}
Both integrands are continuous in their displayed arguments.
The factors at $A$ make the zero set express exactly the strict
antecedents of Theorem~\ref{thm:asymproj}, on which Theorem~\ref{thm:asymnarrow} rests.

\begin{theorem}[A revenue gap for symmetric or price-dominant deterministic auctions]\label{thm:gap29}
There exist $\delta,\eta>0$ such that every auction with revenue
at least $\OPT-\delta$ satisfies
\[
 C(M)+\min\{D_{\rm sym}(M),D_{\rm price}(M)\}\ge\eta ,
\]
where $C(M)$ is the integrated allocation variance of
Section~\ref{sec:detproof}. In particular, every bidder-symmetric
optimizer randomizes allocations on a set of positive probability.
This also holds when just the normalized conditional utilities agree
almost everywhere. Deterministic auctions in either of the two zero
sets have a strict revenue gap from the unrestricted optimum.
\end{theorem}
\begin{proof}
If false, there is a sequence approaching the optimum with $C(M)\to0$
and, on a subsequence, one fixed discrepancy tending to zero. Normalize
payments, which leaves all three quantities unchanged. Use a
\emph{single} compact graph in $D\times K\times K$ for the pair
$(f_1(z),f_2(z))$, obtained by closing the graph of the actual
functions at the same report. For every two points of this graph
the first menu at the first point must be compatible with the
second menu at the second point in the sense of
Section~\ref{sec:detproof}. The reports in the two points vary
independently. This closed requirement persists in a subsequential
Hausdorff limit $\Gamma$, which still projects onto all of $D$.

Put $R=r(f_1)+r(f_2)$ using the conditional revenue functional of
Section~\ref{sec:detproof}, and $E=c(f_1)+c(f_2)$ plus the integrand
of the fixed discrepancy. For each $\lambda\ge0$,
\[
 \int_D\max_{(f_1,f_2)\in\Gamma(z)}(R-\lambda E)\,dz\ge\OPT
\]
by upper semicontinuity of the fiber maxima and reverse Fatou.
At zero this is equality, since a joint Borel choice of the
maximizing pairs implements a feasible mechanism. The right derivative
at zero is minus the integral of the minimum of $E$ over the maximizing
pairs. This follows by the compact-fiber difference quotient argument
in Section~\ref{sec:detproof}, with the bound $\sup E$ independent
of $z$. Measurability and selection there work unchanged for the
compact product $K\times K$ with $E$ continuous also in $z$,
since the restricted tests $E\le s$ are closed in the full graph.
The minimum cost must thus be zero almost everywhere.
Selecting the corresponding pairs gives an optimizer with
both menus in $K_0$ and the fixed discrepancy zero almost everywhere.
The deterministic repair of Theorem~\ref{thm:detcomp} preserves
these properties. This contradicts Corollary~\ref{cor:gone29}. The constants $\delta,\eta$ come from compactness and are not explicit.

A symmetric optimizer exists by mixing an optimizer with its
bidder interchange with equal weights. For any such optimizer
the probability of profiles with a fractional marginal is at
least $\eta$, since the four variances sum to at most one
pointwise. This concerns the allocation itself, independently
of how the payments are realized.
\end{proof}

\paragraph{Why this leaves a genuine question.}
A mixture of two different deterministic optimizers interchanged
by bidder relabeling could have positive variance. The joint graph
argument forces equality of the two selected menus only when the
discrepancy tends to zero. Symmetrizing first gives no such statement
about the original deterministic components. In particular the
theorem does not establish $C_*>0$ in Theorem~\ref{thm:detcomp}.
\subsection{Dropping the bundle comparison}\label{sec:sum29}
We now return to the original asymmetric question. The next
results retain only the high singleton price comparisons.
They establish the bundle inequality on part of the type space
and determine its first-order behavior at the lowest bundle price.
The comparison that defines $H_i$ below is specific to this
section. It uses both bidders' critical sums.
\subsubsection{Upgrade floors without a bundle comparison}\label{sec:nosum29}
Here assume a deterministic maximizer against all lotteries.
Keep just the two high singleton assumptions of
Theorem~\ref{thm:asymproj}, for both bidders.
Thus almost everywhere $t>A$ implies $P_i(t,r)\ge t$,
and $r>A$ implies $B_i(t,r)\ge r$.
There is no discount, bundle dominance or symmetry hypothesis.
Write $A=2/3$, $L=(2-\sqrt2)/3$, $b_*=A+L$.

\begin{theorem}[Bundle and upgrade floors under high comparisons]\label{thm:nosum29}
For both bidders almost everywhere,
\[
 C\ge b_*,\qquad C-P\ge L,\qquad C-B\ge L .
\]
In particular bundle dominance holds when the smaller rival
coordinate is at most $L$ or the rival sum is at most $b_*$.
Moreover
\[
 P\le\max(A,t,t+r-L),\qquad B\le\max(A,r,t+r-L).
\]
\end{theorem}

\begin{proof}
Take
\[
 D=\min\left(L,\min_{i,\,\text{orders}}\operatorname*{ess\,inf}_{
              a>A,\ r\in(0,1)}(C_i(a,r)-a)\right)\ge0
\]
in the indicated physical orders. First, a singleton cut gives
\begin{equation}\label{eq:caplow29}
 P_i(t,r)\le\max(A,t,t+r-D).
\end{equation}
Indeed any newly purchased first singleton requires first value
$x$ above this maximum. The reverse bidder cannot buy the first
singleton since its price is at least $x>t$, or the bundle since
its price is at least $x+D>t+r$. No other new award is possible.
The cut is profitable by \eqref{eq:cutpremium} and its proof,
using the general floor $1/3$ for singleton prices rather
than $5/12$. For strict gain integrate only over intermediate
prices strictly below the old price, where the gap to $C$
is positive.

\paragraph{A second bound based on the actual bundle price.}
We claim
\begin{equation}\label{eq:capactual29}
                     P_i(t,r)\le\max(A,t,C_i(t,r)-D).
\end{equation}
We establish this bound without presuming any relation between
$C_i(t,r)$ and $t+r$.
On a reverse menu against $(x,y)$ with $x>A$, $0<y<D$,
the prices $p,B_j,S$ satisfy $p=x$ by
\eqref{eq:caplow29} and the high singleton assumption.
This menu has no premium. In fact whenever the buyer's
first value $u$ exceeds $p$, the opposing buyer cannot take
the first singleton since $P_i(u,z)\ge u>x$, the second
singleton since $y<1/3$, or the bundle against a positive
purchase. Hence Proposition~\ref{prop:premium-contact}
rules out a premium.

For clarity fix a rational $d>A$. Whenever $P_i(t,r)>d>t$,
there must almost everywhere be a positive measure of reports
$(u,z)$ with
\[
 u>d,\qquad S(u,z)<t+r,\qquad S(u,z)-B_j(u,z)<t .
\]
Otherwise cutting $P_i$ to $d$ would be profitable. A conflicting
reverse first singleton is impossible by $u>d>t$, so any
conflict would require the indicated bundle.

Suppose $P_i(t,r)>\max(A,t,C_i(t,r)-D)$.
Select $d$ strictly between these sides, put $C=C_i(t,r)$
and use the witnesses just found. For a positive area of
$(x,y)$ satisfying
\[
 \max(A,t,C-D)<x<d,\qquad C-x<y<D
\]
the forward bidder buys the bundle. Indeed $x<P_i$, $y<B_i$
and $x+y>C$. Thus $S(x,y)\ge t+r$ almost everywhere there.
We show this is impossible.

At such a regular reverse menu $p=x$.
Take a positive-measure subset of the witness reports with
$S(u,z)<H<t+r$ for some fixed $H$.
We have $d> x > t$. Any buyer $(v,w)$ with
$t<v<d$ and $v+w>H$ buys the bundle from those witness menus,
since $p(u,z)\ge u>d$ and $S(u,z)-B_j(u,z)<t$.
Consequently $P_i(v,w)\ge d$ almost everywhere on this set,
by Fubini. Add to the reverse menu against $(x,y)$ the option
$(1,\beta)$ at $x+\beta c$, with
\[
 \max(0,H-x)<c<S(x,y)-x,\qquad
 \beta=\frac{e}{S(x,y)-x-c+e}.
\]
Such a $c$ exists because $S(x,y)\ge t+r>H$ and
$S(x,y)\ge x+D$, with $D>0$ in a violation of
\eqref{eq:capactual29}. A strict winner has $v>x-e$,
$v+w>x+c>H$. For small enough $e$ this implies $v>t$ and
$v>A$. The opposing buyer's first singleton is excluded by
$P_i(v,w)\ge d>x$ when $v<d$, and by the high singleton
assumption when $v\ge d$. The second singleton is excluded by
$y<1/3$ and the bundle by $C_i(v,w)\ge v+D>x+y$ on taking
$e<D-y$. Thus the lottery is feasible and strictly profitable
by Section~\ref{sec:lotterytest}, a contradiction.
The conditional comparison holds simultaneously for all added
options on regular slices by Section~\ref{sec:contact}.
The witnesses require strict margins only, so the preceding
Fubini arguments can also use countably many rational cuts
and intermediate bounds. This proves \eqref{eq:capactual29}.
Both bounds hold with the items exchanged.

\paragraph{Raising the floor.}
Suppose $D<L$ and take $d=D+\delta<L$ for small $\delta>0$.
On $a>A,\ 0<r<a$ in either physical order, raise $C$ to
$\max(C,a+d)$ and raise $B$ by the same increment up to $A$
if originally below $A$. Do this for both bidders. Only the
larger rival coordinate is used, so there is no overlap.
The changes only remove awards and stay discounted on changed
slices since $P\ge a$ and $B\ge1/3>d$.
Next cut both singletons for both bidders to at most their
bounds in \eqref{eq:caplow29} with $d$ in place of $D$.
Feasibility follows by the same argument as for that bound
since high singleton dominance persists and $C_i(a,r)\ge a+d$
at all $a>A$ up to null sets, even if $r>a$.

Fix a bidder and a physical orientation. At intermediate bundle
level $s\in(a+D,a+d)$ put
\[
 U=\{r\in(0,a):C_i(a,r)<s\},\quad l=s-a,\quad
 k_s=s-B_s,\quad q_s=a-k_s=B_s-l>0 ,
\]
where $B_s$ denotes the intermediate second price on $U$.
By \eqref{eq:capactual29} in both orders,
$a\le P\le a+\delta$ and $1/3\le B_s\le a+\delta$.
As in Section~\ref{sec:globalstep}, the derivative is
\[
 \begin{split}
 F_C+{\bf1}_{B_s<A}F_B
 &=1-2B_s+\tfrac32 q_s^2-(3a-2)q_s
      + k_s(3B_s-2)_+\\
 &\hspace{8mm}-(3a-2)(P-a)-\tfrac32(P-a)^2 .
 \end{split}
\]

\paragraph{Using the actual length of the set of rival reports.}
For $r\in U$ and $k_s<x<a$, $y=s-x$, the original forward
buyer strictly purchases the bundle. Indeed the original first
upgrade was at most $k_s$, the sum exceeds the old bundle price
and $x<P$. The indicated points are in the unit square since
$B_s\le1$. Hence the original reverse menu against $(x,y)$
has first price at least $a$, second price at least $r$ and
bundle price at least $a+r$. Its final first-price cap
$\max(A,x,s-d)$ is below $a$.
The first-price cut therefore crosses level $a$ up to null sets.
These statements use the substitution $y=s-x$ with unit
Jacobian and Fubini in $a,s,x,r$. In particular the equality
of an original price to $a$ can be disregarded here.

At fixed $a,s,x$ let $V=\{r\in U:k_s(r)<x<a\}$, and suppose
$|V|>0$. At the time of this reverse cut the reverse bundle price
exceeds or equals $a+\operatorname*{ess\,sup}V$.
The reverse second price is at least
$\operatorname*{ess\,sup}V-\delta$, even if already cut, since
its cap is at least $s-d>a-\delta$ and $V\subset(0,a)$.
Thus the gain rate through $a$ is at least
\[
             (3a-2)(|V|-\delta).
\]
Indeed the formulas of Section~\ref{sec:globalstep} give at
least $(3a-2)$ times the smaller of the gap to the bundle
price and the other singleton price. In the inactive case
$a<B_j$ this uses
$2a-1/2-3aB_j+3B_j^2/2\ge2a-1/2-3a^2/2\ge0$.

To avoid any relative error for a short $V$, observe that if the second
singleton was cut at all before this first cut, then it is at
least $a-\delta$ and therefore at least
$(1-\delta/A)\operatorname*{ess\,sup}V$.
If it was not cut, there is no loss. Thus in every case the
gain rate is at least $(3a-2)(1-\delta/A)|V|$.
Integrating in $x$ pays
\[
 (3a-2)(1-\delta/A)\int_U q_s\,dr
\]
per $da\,ds$. All other cut gains are nonnegative. Each cut
is used in just one orientation of the opposing buyer and
the variables $a,s,x$ uniquely specify its level and report.

Consequently the combined gain per $da\,ds$ is at least
the integral over $U$ of
\[
 1-2B_s+\tfrac32(B_s-l)^2
       +(a+l-B_s)(3B_s-2)_+ -O(\delta),
\]
with a uniform constant. Up to $B_s=A$ the expression before
the error decreases in $B_s$. Above $A$, putting $\alpha=B_s-A$
adds $3(a-A)\alpha-3\alpha^2/2\ge-3\delta^2/2$ to its value
at $A$. It is therefore at least
$1-2A+3(A-d)^2/2-O(\delta)$, strictly positive for small
$\delta$ because $D<L$. By the definition of $D$ the changes
affect a positive area of rival reports for some bidder and
orientation, giving a contradiction after the usual simultaneous
repair. Thus $D=L$.

If either singleton exceeds $A$, \eqref{eq:capactual29}
and the definition of $D$ give $C$ at least that singleton plus
$L$. For both singletons at most $A$, the no-sale area bound gives
$1/3\le A^2-(2A-C)_+^2/2$, so $C\ge b_*$. This proves all claims.
\end{proof}
\subsubsection{A common one-half lower bound}\label{sec:half29}

\begin{theorem}[A singleton floor under high comparisons]\label{thm:half29}
Under the same high singleton hypotheses as
Theorem~\ref{thm:nosum29}, all four singleton prices are at
least $1/2$ almost everywhere.
\end{theorem}

\begin{proof}
Write $m$ for the minimum of the four essential infima.
On any premium slice with $P<1/2$, the bound $PB\ge1/3$
forces $B>A$. Against the rival $(t,r)$ this implies $r\le B$
by the high singleton hypothesis. Raise $P,C$ by the same small
increment, keeping $B$ fixed. The only new awards can occur
when an old first singleton is replaced by a second singleton.
Here $y>B>A$, so the reverse bidder cannot buy item 2 alone,
since the price is at least $y>r$. A reverse bundle was already
impossible. With $s=C-P-B>0$ the gain derivative equals
$1-2P+(3B-2)s+3s^2/2>0$, a contradiction. This also works at
$B+s=1$ since that upgrade stays fixed and $P+s<1$.
Exchanging the goods shows that all premium prices are at
least $1/2$. On discounted slices $m\ge15/32$ in the sense
of the price bound proved at the start of Section~\ref{sec:onset}
using only Theorem~\ref{thm:class}. Thus $m\ge15/32>b_*/2$.

Suppose $m<1/2$. Orient the goods so that a second price $B_i$
approaches $m$. Uniformly up to null sets, along such a sequence
of regular menus one must have
\begin{equation}\label{eq:halflocal29}
 a>A+\eta,\qquad r\le L+o(1),\qquad P_i(a,r)=a+o(1)
\end{equation}
for some $\eta>0$, where $(a,r)$ is the rival report. Indeed
the menus are discounted, and $a\ge m$ since otherwise raising $B_i$
slightly at fixed $C_i,P_i$ would strictly improve revenue.
The only new awards of item 1 would replace old second singletons,
against which a reverse bundle was impossible and $a<m$ excludes
a reverse first singleton. By the arbitrary-premium extension in
Section~\ref{sec:swap-onset}, the approaching menus must have
$r\le L+o(1)$ or $a+r\le b_*+o(1)$.
In the latter case \eqref{eq:caplow29} with $D=L$ and $a\le A$
gives $P_i\le A+o(1)$, inconsistent with $P_iB_i\ge 1/3$
and $m<1/2$. The same inconsistency holds when $a>A$ and
$a+r\le b_*+o(1)$ but $a\to A$. In all other cases with
$a>A$ and $a+r\le b_*+o(1)$ one has $r\le L+o(1)$ directly.
Now $P_i\le\max(A,a)+o(1)$ again by \eqref{eq:caplow29},
which gives \eqref{eq:halflocal29} by high singleton dominance
and the product bound. The argument applies in every orientation.

Choose regular slices with $B_n=B_i(a_n,r_n)\to m$ and
write $C_n=C_i(a_n,r_n)$, $k_n=C_n-B_n$.
For $K_i(a,s)=\operatorname*{ess\,sup}
\{x:P_j(x,y)<a,\ x+y>s\}$ with null supremum zero, we have
\[
                      K_i(a_n,C_n)=k_n .
\]
Indeed $P_j<a_n$ implies $x\le a_n$ almost everywhere by
the high singleton condition. If $x>k_n$ and $x+y>C_n$ then
the forward bidder buys the bundle, impossible against a strictly
positive reverse option. If the inequality were slack one could
raise $B_n<A$ a little at fixed $P_i,C_i$. A new first award
requires $x$ above the reduced upgrade and $x+y>C_n$.
The reverse bidder cannot buy the first singleton there, the
second singleton is impossible by $r_n<m$, and the bundle
was impossible against an existing sale. This gives a strict
gain. These are countable conditional tests as before.

By right continuity of $K_i(a_n,\cdot)$ choose
$0<\delta_n<1/n$ with
$K_i(a_n,C_n+\delta_n)\ge k_n-1/n$.
Then almost everywhere on
\[
       E_n=\{(a,r):a>a_n,\ C_i(a,r)<c_n:=C_n+\delta_n\}
\]
we have $C_i(a,r)-B_i(a,r)\ge k_n-1/n$.
The bundle argument just given applies also to a premium
menu here. Indeed $x\le a_n<a\le P_i(a,r)$, so under the
two strict comparisons the bundle beats all other choices.
The bound follows by using the positive-measure reverse
witnesses with $P_j<a_n$. We take the chosen slices to be
regular also for the inequality
$\operatorname*{ess\,inf}_{a>a_n,r} C_i(a,r)\le C_n$,
which holds almost everywhere by the monotonicity and
almost everywhere continuity of the infimum in $a_n$.
In particular $|E_n|>0$.

Consequently on $E_n$, uniformly up to null sets as $n\to\infty$,
\[
 m\le B_i\le B_n+\delta_n+1/n=m+o(1),\qquad
 C_i\ge c_n-o(1),\qquad P_i=a+o(1).
\]
The last assertion uses \eqref{eq:halflocal29}.
For large $n$ these menus are all discounted. Raise $C_i$ to $c_n$
and $B_i$ by the same amount there, without changing $P_i$.
This only removes awards. In reverse menus with $x<a$ one
would like to cut the first price through level $a$ when
$x+y<c_n$. More precisely, on $x+y<c_n$ cut $P_j(x,y)$
to $\max(a_n,x)$ if higher. Any new first singleton requires
$a>\max(a_n,x)$, so the opposite bidder cannot take it
by high singleton dominance or in a bundle by the new floor.
Other awards only shrink. This is jointly feasible after repair.

At fixed $a>a_n$ and intermediate bundle level $s<c_n$, put
$U=\{r:C_i(a,r)<s\}$. For $r\in U$ set
$k=C_i(a,r)-B_i(a,r)$ and $q=a-k$.
For $k<x<a$, $y=s-x$ the original buyer bought the bundle
since $x<P_i$ and $x+y>C_i$. The interval lies in the square
since $s-k=B_i+o(1)<1$. The reverse first-price cut thus crosses
$a$ up to null sets, and the old reverse second price and
old reverse bundle price minus $a$ are at least $r$.
At fixed $a,s,x$ this applies over the entire section
$\{r\in U:k<x<a\}$ up to null sets. Its length therefore
gives a lower bound for both quantities. As in
Theorem~\ref{thm:nosum29}, Fubini and the cut derivative give
a reverse gain at least
$(3a-2)\int_U q_+\,dr$ per $da\,ds$.
There is only one type of reverse cut in this argument.

With $B_s=s-k=m+o(1)$ the forward derivative at each such $r$ is
\[
 1-2B_s+\tfrac32q^2-(3a-2)q
       -(3a-2)(P_i-a)-\tfrac32(P_i-a)^2 .
\]
The combined gain per $da\,ds$ is thus at least
$|U|(1-2m-o(1))$ with uniform error. This is strictly positive
after integration for large $n$, contradicting optimality.
\end{proof}
\subsubsection{A common threshold for monopoly pricing}\label{sec:commonlow29}
Continue with the hypotheses of Theorem~\ref{thm:nosum29}.
Let $f$ denote the monopoly utility with prices $A,A,b_*$.
Fix a bidder and an item order, with $P_j$ the opposite first
price in that order. Define
\[
 D_X=\{x>A\}\ \cup\ \{x>L,\ x+y>b_*\},
 \qquad M_{iX}=\min\{A,\operatorname*{ess\,inf}_{D_X}P_j(x,y)\}.
\]

\begin{theorem}[A common monopoly threshold]\label{thm:commonlow29}
All four numbers $M_{iX}$ coincide with one $M\in[1/2,A]$.
In every orientation the menu against $(t,r)$ with
$t<A$ and $r<L$ is the monopoly menu if and only if $t<M$,
up to null sets.
\end{theorem}

\begin{proof}
For $r<L$ the reverse buyer can purchase only the first singleton,
since the upgrade costs at least $L$ by Theorem~\ref{thm:nosum29}.
The first award is forbidden exactly on $E_t=\{P_j<t\}$.
Its essential supremum of $x$ is at most $A$ for $t<A$ by the
high singleton assumption. The pure-strip proof in
Section~\ref{sec:purestrip} therefore applies, as its only
use of the strip restriction was to identify this constraint.
It rules out premiums and gives $P=A$, $B\le A$.
The definition of $M_{iX}$ now gives the claimed monopoly
criterion separately for each orientation, using monopoly uniqueness.

We will also use that on every slice with rival values
$(x,y)$, $y<1/2$, the first price is at least $A$ almost
everywhere. The high singleton condition takes care of $x>A$.
Otherwise a discounted menu with $P<A$ admits a profitable
first-price rise at fixed bundle price. The only new awards
can be second goods against old first singletons, and
$y<1/2$ excludes a competing second singleton by
Theorem~\ref{thm:half29}. In a premium menu with premium $s>0$
we must have $P+s\le A$ by
Proposition~\ref{prop:premium-contact}. Indeed reverse
activity at values with both singleton excesses positive would
require a reverse first singleton, as the reverse second
coordinate is below $1/2$. A first value above $A$ excludes
even that singleton by high singleton dominance and $x\le A$.
Thus a small first-price rise is feasible by the same reasoning,
and its derivative $(2-3P)(B+s)-3s^2/2$ is strictly positive
since $A-P\ge s$. This too is impossible.

Suppose two thresholds differ. Permute bidders and goods to
obtain two optimal auctions whose menus on a common positive
area of the pure strip have respectively utility $f$ and
\[
 g(x,y)=\max(0,x-A,y-B,x+y-c)\ne f,\qquad B\le A .
\]
Mix the two auctions equally, a feasible optimum by linearity.
We consider changes to just this bidder's menu on this strip.
All comparisons may be imposed for almost every slice by
countable parameter choices, followed by the simultaneous repair.

If $B<A$, use the operation $W_\delta$ of
Proposition~\ref{prop:mixjump} on $W=(f+g)/2$.
The revenue estimate there gives strict gain.
For feasibility the branch $(f_0+g_0)/2$ can never newly award
item 1 in either component, since its first price is $A$
and both original menus are discounted. The other branch
$(x-A+g)/2$ can win only at $y\le L+2\delta<1/2$.
Here neither reverse buyer can buy item 1, by the preceding
price bound and $t<A$. There is no competing item 2 award.
This rules out $B<A$.

Now $B=A$ and $b_*<c\le 2A$. Write $W$ as the maximum of
the sixteen pairs of half-weighted planes. Subtract
$\delta(A-a)$ from each plane using the bundle in $f$.
Then add $\delta(y-a)$ to \emph{both} planes pairing that
bundle with either empty or the first singleton in $g$.
Take
\[
 a=\begin{cases}1/2& c<6/5,\\13/25&c\ge6/5.\end{cases}
\]
For $0<\delta<1/2$ the new slopes are admissible and utility
remains normalized. The modified planes never exceed the
old $W$. Indeed the two exceptional changes are $\delta(y-A)$
and for $y>A$ the corresponding old pairs using the second
singleton or the bundle in $g$ dominate them.

Check capacity. When $f$ did not sell its bundle, an unmodified
old maximizing pair is available. Otherwise the $f$-component
of the opposite buyer receives nothing. If the $g$-component
also does not receive the first good there is no constraint.
If it does, then $x<A$ off ties and the old winner in $g$
is either empty or the second singleton. A new conflict would
require both components to give the first good. A first singleton
in $f$ loses to empty in $f$ when paired with the same
$g$-component. A first singleton in $g$ loses to empty in $g$
even in a modified pair because both receive the same change.
The pair of bundles loses if the second singleton won in $g$,
or if empty won in $g$ and $y\ge a$, by the comparison after
the common subtraction. In the remaining case $y<a$ the first
choice of $a$ is impossible by the price bound for $y<1/2$.
With the second choice, $c-x-y>6/5-A-13/25>0$.
This fixed margin excludes the pair of bundles for sufficiently
small $\delta$.

For the revenue derivative the common subtraction contributes
zero by the monopoly bundle area identity. The extra tilt in
the pair of the bundle with empty contributes
\[
 3|K|(a-\mu(c)),\quad K=\{x,y<A,\ b_*<x+y<c\},
 \qquad \mu(c)=A-\frac{(A-L)^3-(2A-c)^3}
                         {3((A-L)^2-(2A-c)^2)} .
\]
Indeed $K$ is its strict winning region and it does not
reach the upper edges. The extra tilt in the pair of the
bundle with the first singleton contributes
\[
                  [1-3(1-A)]\int_L^{c-A}(y-a)\,dy=0 ,
\]
since its strict region is $x>A$, $L<y<c-A$ up to null
sets. This additional plane avoids a first-singleton conflict
without changing the derivative. Bounded convergence applies
on the square and both upper edges. The mean $\mu$ is increasing
as in Section~\ref{sec:swap-onset}, with
$\mu(6/5)<1/2$ and $\mu(2A)<51/100$ by substitution.
Thus the gain derivative is strictly positive. This final
contradiction proves the theorem.
\end{proof}
\subsubsection{Interior buyers and the upper endpoint of the threshold}
\label{sec:edge29}
Keep the hypotheses of Theorem~\ref{thm:commonlow29}.

\begin{proposition}[Interior buyers below the threshold]\label{prop:edge29}
For both bidders, almost everywhere on $0<t,r<M$,
one has $P,B\ge A$ and $C\le P+B$.
Furthermore $M<A$.
\end{proposition}

\begin{proof}
If a premium existed then by
Proposition~\ref{prop:premium-contact} there would be reports
with both singleton excesses positive at which the opposite
bidder has positive utility. Both coordinates exceed $1/2$ by
Theorem~\ref{thm:half29}, hence these reports belong to both
monopoly demand sets. Opposing singletons are excluded by
$t,r<M$, and an opposing bundle by the positive purchase.
This rules out a premium. Now increase any first price below
$A$ slightly at fixed bundle price. A newly assigned second
good can only be part of a bundle replacing a first singleton.
Such a customer satisfies $y>C-A\ge L$, $x+y>C\ge b_*$.
The reverse buyer cannot purchase a second singleton by the
definition of $M$ and cannot purchase a bundle against the old sale.
The first-price derivative is strictly positive, a contradiction.
The second price has the same proof.

Suppose $M=A$. We show that this endpoint would preclude sales
required by optimality. Use the frozen field and the notation of
Section~\ref{sec:forced}, with $N=36$, $D_0=10^8$, $S=10^{10}$.
For the item being scored and the physical type coordinates
$(x,y,t,r)$ in the same order as in that section,
write $i,j,k,l$ for the four cell indices.
The preceding proof and the high singleton assumption imply
that the first price is at least $A$ whenever $r<A$.
If $r>A$ and $t>L$ then $(t,r)\in D_X$, so again the price
is at least $A$. Always it is at least $1/2$ and at least
$t$ when $t>A$. Finally $C\ge\max(A,t,r)+L$ everywhere
up to null sets, and $7<NL<7+1/4$.

Delete the buyer's score when the following tests certify that
neither the first singleton nor the bundle can sell.
Require $i<\max(24,k)$.
If $l\ge24$ and $i\ge18$, skip $k<7$ and restrict $k=7$
to its upper three quarters. Let $W=1$ for this restriction,
$W=0$ otherwise. These tests suffice for the singleton
exclusion. For the bundle put
\[
 e=i+j+2-\max(24,k,l)-7 .
\]
Skip $e>1$. Split the $j$-cell into quarters $Y=1,2,3,4$.
In quarter $Y$ take the initial $U$ quarters of the $i$-cell,
where $U=4$ for $e\le0$, $U=4-Y$ for $e=1$.
Then the sum is at most $\max(24,k,l)+7$ in cell units,
which excludes the bundle.

For full cells use the original integer upper calculation.
If $a,b$ and $c,d$ are the two pairs of rounded score endpoints,
the retained rectangle in a given quarter for the deletion test
has measure fraction $U(4-W)/4^3$, with endpoints
\[
        4a,\quad4a+U(b-a),\qquad 4c+W(d-c),\quad4d
\]
in units four times finer. With these endpoints compute the
upper-rounded score maximum as before and subtract the upper-rounded
rival score alone and one further lattice unit. The positive part
is a lower bound on the saving from deletion, since rounding the
first maximum up costs at most one unit. Cases $b\le\max(c,0)$
have no saving. Multiply by $U(4-W)$ and sum, obtaining
\[
           J=227399388307041859389571 .
\]
This arithmetic is reproduced by \prog{code/step/edge_check.py}.
As in Section~\ref{sec:forced} two such lower bounds may be
added even when the two exclusion tests overlap, by the pointwise
inequality for a maximum. With
$V=1474642306458459716476385$ the old full sum, the resulting
total upper bound would be
\[
 \frac{256V-2J}{256D_0 S N^4}
 =\frac{377053631676751603699175418}
 {429981696000000000000000000}
 <0.876907<R_{\rm det}.
\]
This contradicts the deterministic example. The calculation is
used solely to exclude $M=A$.
\end{proof}
\subsubsection{A joint comparison at the lowest bundle price}
\label{sec:central29}
Assume again only high singleton dominance at a deterministic
maximizer against lotteries. Use $q=b_*$, write $|z|_1=t+r$
for the sum, and let $D_M=(0,M)^2$.

\begin{theorem}[Prices near the lowest bundle price]\label{thm:central29}
There is $h_0>0$ such that on $z\in D_M$, $|z|_1=q+s$,
$0<s<h_0$, both bidders' prices have the form
\[
 P_i=B_i=A,\quad C_i=q+H_i(s),\qquad
 H_i(s)=\operatorname*{ess\,sup}_{C_j(v)<q+s}
              (|v|_1-q)_+,\quad j\ne i ,
\]
almost everywhere, with null supremum zero. The two nondecreasing
functions satisfy
\[
                        \lim_{s\downarrow0} H_i(s)/s=1 .
\]
On the entire square, with no restriction to $D_M$, one has
\[
 \lim_{h\downarrow0}\operatorname*{ess\,sup}_{
          q< |z|_1<q+h}
 \frac{(|z|_1-C_i(z))_+}{|z|_1-q}=0 .
\]
\end{theorem}

\begin{proof}
First there is a nonnegative function $\omega(h)\to0$ such
that $C_i(z)<q+h$ implies $t,r<M+\omega(h)$ up to null sets.
Indeed whenever $C_i\to q$, both singletons tend to $A$.
They are at most $A+o(1)$ by Theorem~\ref{thm:nosum29},
a premium is impossible since $P+B\ge1>q$, and the
no-sale area at prices at most $A$ and bundle price $q$
can reach $1/3$ only at $P=B=A$.
If $t>M+\epsilon$ for fixed $\epsilon>0$, the definition of
$M<A$ supplies a positive area of reports $v=(x,y)\in D_X$
with $P_j(v)<\min(A,M+\epsilon)$. Here $x\le A$ by high
singleton dominance, and $y\ge1/2$ by the first-price bound
for low second values in the proof of
Theorem~\ref{thm:commonlow29}. Consequently the monopoly
menu gives the bundle strictly to almost all these reports.
So do all sufficiently close menus on a positive-measure
subset with uniform strict comparisons. This contradicts
the reverse first option. Apply the same argument to $r$.

Choose $h_0$ initially small enough that $M+\omega(h)<A$
for $0<h\le h_0$. On the indicated part of $D_M$ the
singleton prices are at least $A$ by Proposition~\ref{prop:edge29}.
A price strictly above $A$ can be cut to $A$. A new first
singleton sale requires $x>A$, which excludes a reverse first
singleton by the definition of $M$ and a reverse bundle by
$C_j(v)<q+s\Rightarrow x<A$. The cut increases revenue strictly,
including in the premium region by \eqref{eq:cutpremium}
and its proof. This proves $P_i=B_i=A$.

At every report with $C_j(v)<q+s$ the reverse buyer is active,
and $x,y<A$, so the forward menu cannot offer a profitable
bundle. This gives $C_i\ge q+H_i(s)$ almost everywhere.
Conversely a cut down to that bound would introduce only
bundles in $D_X\cap D_Y$, where both reverse singletons are
excluded. The reverse bundle is excluded by the definition
of $H_i$. The conditional revenue $F(A,A,c)$ decreases
strictly on $q<c\le 2A$, so equality follows.
All variations on parameterized rival slices use the same
measurability and repair arguments as before.

Put $R(h)=\max_i H_i(h)$. We claim $R(h)\to0$.
For small $h$, make the following changes to both bidders:
\begin{enumerate}
\item On $z\in D_M$ with $q<|z|_1<q+h$, use singleton prices
$A,A$ and bundle price $|z|_1$.
\item Everywhere else raise the bundle price if necessary to
$\min(|z|_1,q+h)$, retaining the singleton prices.
\end{enumerate}
The second step only removes awards. In the first step a new
bundle has $|v|_1>|z|_1$ and lies in $D_X\cap D_Y$.
The reverse bundle is excluded by the new floor and the reverse
singletons by $M$, since no singleton prices change. Thus the
combined comparison is feasible after repair.

For $0\le s$ sufficiently small the rate of revenue loss
from raising the bundle price at $A,A,q+s$ equals
\[
 Q(s)=-F_C(A,A,q+s)=3(A-L)s-\tfrac32s^2 .
\]
Every increase in step 2 costs at most $O(h^2)$ per slice,
uniformly. In fact its original singleton prices are at most
$A+h$ and at least $A-O(h)$ by the no-sale area bound
$1/3\le[C^2-(C-P)^2-(C-B)^2]/2$.
Here both $C-P,C-B\ge L$, and at $C=q$ the upper bound
with both gaps $L$ equals $1/3$. Hence $F_C=O(h)$ throughout
by smoothness on these strictly discounted menus.
The first step also loses at most $O(h^2)$ per slice.
If some $H_i(0+)>0$, however, it gains a fixed positive
amount per slice for that bidder by strict decrease of
$F(A,A,c)$ above $q$. The area element on the central strip is
$w(s)\,ds$ with $w(s)=2M-q-s$ bounded away from zero for
small $s$, since $M\ge1/2$. The resulting gain of order $h$
is impossible, proving the claim.

\paragraph{Counting the two central changes together.}
A step 2 increase requires $q<|z|_1\le q+R(h)$ almost
everywhere by definition of the opposing supremum. Outside $D_M$
it also requires at least one of $t,r$ to be in
$[M,M+\omega(h)]$. Thus the total loss outside $D_M$ is at
most $O(h^2\omega(h)R(h))$ by integration in the sum and one
coordinate. Inside $D_M$ all modified menus now lie in the
range of the proved price formula, for sufficiently small $h$.

Fix a small $b<h_0$ on which $Q'(s)$ and $w(s)$ are bounded
below by positive constants. Take $h$ so small that both
$h$ and $R(h)$ are below $b$. Use $u,v\in(0,b)$ for the
two bidders' excesses over $q$, so
that their sums are $q+u,q+v$. Define
\[
 I_1={\bf1}_{u>H_1(v)},\qquad I_2={\bf1}_{v>H_2(u)} .
\]
These indicators cannot both be one on a positive area,
by feasibility on the two central strips. Under the changes
the new indicators $\widehat I_i$ give the bundle to the
larger sum whenever $\min(u,v)<h$, and are unchanged otherwise.
This follows by replacing $H_i(s)$ by $s$ for $s<h$ and
by $\max(H_i(s),h)$ for $s>h$. Boundary equalities have
zero area by Fubini.

Integrating the bundle derivative, the central revenue change
is exactly the integral over $(0,b)^2$ of
\[
 Q(u)w(v)(\widehat I_1-I_1)+Q(v)w(u)(\widehat I_2-I_2).
\]
There are no missing terms outside the square because all
changed thresholds and the affected rival sums lie inside the
indicated range. For $u>v$ one has
$Q(u)w(v)-Q(v)w(u)\ge c(u-v)$ for a fixed $c>0$, and
symmetrically for $v>u$. Thus the integrand is nonnegative,
and is at least $c|u-v|$ whenever an indicator changes.
Counting each pair at most twice and integrating first in
the own sum at fixed rival excess $s<h$ gives
\[
 \frac c4\sum_i\int_0^h (H_i(s)-s)^2\,ds
                 \le O(h^2\omega(h)R(h)).
\]
The right side follows from optimality and the estimated
loss outside $D_M$.

\paragraph{From the integral to a pointwise limit.}
By monotonicity the left side at $2h$ is at least
$c h(R(h)-2h)_+^2/4$. Hence for a fixed finite constant $K$
and all sufficiently small $h$,
\[
             R(h)/h\le 2+\sqrt{K R(2h)/(2h)} .
\]
This bounds $R(h)/h$ uniformly. Indeed start on an interval
$[h_1,2h_1]$ with $h_1$ small and choose a bound $B$ there
large enough that $2+\sqrt{KB}\le B$. Iterate downwards on
dyadic intervals. The integral estimate now gives
$\int_0^{2h}(H_i(s)-s)^2ds=o(h^3)$.
For any fixed $0<\epsilon<1$, a deviation of $H_i(h)$ from
$h$ by at least $\epsilon h$ persists with at least half
its size on an interval of length $\epsilon h/2$, to the right
for an excess and to the left for a deficit. This proves the
first limit.

Finally, for almost every report $z$ and every positive rational
$s$ we have $C_i(z)<q+s\Rightarrow |z|_1\le q+H_j(s)$.
For $q<|z|_1<q+h$ with $C_i(z)<|z|_1$, approach $C_i(z)-q$
from above by those rationals. Since $H_j(s)\le(1+\epsilon)s$
for all sufficiently small $s$, this gives
$|z|_1-q\le(1+\epsilon)(C_i(z)-q)$ uniformly up to null sets.
The last limit follows.
\end{proof}
\subsubsection{The second price below the high threshold}
\label{sec:purelow29}
Keep only the high singleton assumptions used in
Theorem~\ref{thm:nosum29}. For the pure strip $0<r<L$, write
$(P(t),b(t),c(t))$ for the prices in each orientation.
They are independent of $r$ almost everywhere by the pure-strip
comparisons in Section~\ref{sec:pressurejump}. Indeed the same
first-item constraint $E_t=\{P_j<t\}$ applies throughout this
strip. Here $P=\max(A,t)$ by the high singleton hypothesis,
\eqref{eq:caplow29} and the argument in
Theorem~\ref{thm:commonlow29}. At $t>A$ a premium is impossible
by Proposition~\ref{prop:premium-contact}, since a first value
above $t$ excludes reverse first purchases by high singleton dominance.
The pure-strip bound $b(t)\le A$ holds as before.

\begin{proposition}[Second prices at low first values]\label{prop:purelow29}
Almost everywhere for $0<t<A$ one has $b(t)\ge M$.
\end{proposition}
\begin{proof}
By the monopoly test only $M<t<A$ needs attention.
Suppose $b(t)\le M-e$ on a positive-length subset $T$ there,
for some $e>0$. Let $q=b_*$.
Fix sufficiently small $h>0$, and examine the menu against
\[
        t\in T,\qquad q-t<r<q-t+h .
\]
Here $L<r<1/2$ since $M\ge1/2$.
This menu cannot give the first item on $E_t$ because the
reverse buyer has positive utility there and cannot take
just the other item. Its first price $P$ lies between $A$
and $A+h$ by Theorem~\ref{thm:commonlow29} and
\eqref{eq:caplow29}. It has no premium, since a first
value above $P$ prevents a reverse first singleton, and $r<1/2$
prevents a reverse second singleton. Its second price $B$
is at most $A+h$ by the same cap and at least $M$ because
$r>L$, $t+r>q$ put this rival report in the corresponding
monopoly demand set.

The conditional revenue of this menu is uniformly below the pure
revenue by some $d>0$ for all sufficiently small $h$, up to null
sets. Here are details on uniformity. For almost every pair of
such reports and pure reports with common $t$, the pure revenue
is at least the other by copying the menu to the pure strip.
All two-menu tests of Section~\ref{sec:unique} also have revenue
at most the pure revenue, since both menus obey the same
$E_t$ constraint. These comparisons use fixed rational changes or
interpolation weights and Fubini to fix the source second coordinate
in a violation of positive measure. If a uniform gap failed, take
regular pairs with $h\downarrow0$ and revenue difference tending
to zero. Pass to a convergent subsequence of price triples. The
limiting triples are discounted, with first price $A$ and second
prices at most $A$ differing by at least $e$. Both bundle prices
are at least $q$. The strict improvements in the last paragraph of
Section~\ref{sec:unique} persist on the approximating menus,
a contradiction. In the interpolation test one takes the larger
first price as well as the larger first upgrade, as in
Section~\ref{sec:pressurejump}.

Now raise all reverse bundle prices below $q+h$ to $q+h$,
leaving reverse singletons unchanged. The total cost is $O(h^2)$
by the uniform estimate on near-minimum prices in
Theorem~\ref{thm:central29}. Simultaneously replace the forward
menus on the displayed strip by their pure menus. On the strip
a reverse bundle is now impossible and the only competing
purchase is precisely the first singleton on $E_t$ off ties.
Elsewhere the reverse change only removes awards. After repair,
the net gain is at least $dh|T|-O(h^2)>0$, a contradiction.
\end{proof}

\begin{proposition}[Second prices at high first values]\label{prop:purehigh29}
Almost everywhere on $A<t<1$, a strictly discounted pure menu
has $b(t)\ge M$. In particular, if the global minimum $m$ of the
four singleton essential infima is smaller than $M$, then
$m=1/2$. All second prices below $M$ occur on $t>A$, $r<L$
and have separate pure prices $t,1/2$ up to null sets.
\end{proposition}
\begin{proof}
At a regular Lebesgue point $t>A$ write $b=b(t)$, $c=c(t)$,
$k=c-b<t$ and $l=c-t$. For $L<r<L+h<1/2$, denote the
actual prices by $P,B,C$. Then $t\le P\le t+h$ by
\eqref{eq:caplow29}, and $B\ge M$ by the active-set
definition. These menus are discounted by the premium
contact test as for the pure menus.

We first show
\[
                 \operatorname*{ess\,limsup}_{r\downarrow L}C\le c .
\]
Otherwise let $C>c+\eta$ for arbitrarily small $h$ on sets
of positive length, with $\eta>0$ fixed. Choose a regular pure
competitor $t'>t$ sufficiently close that
\[
 c(t')<c+\eta/4,\qquad
 c(t')-t'<l+\eta/4,\qquad c(t')-b(t')<(k+t)/2 .
\]
For $h<\min(t'-t,\eta/4)$ and such a menu add the option
$(1,\beta)$ at $P+\beta(l+\eta/2)$, with $\beta>0$
sufficiently small. Its strict winners satisfy $x>(k+t)/2$,
$y>l+\eta/2$ and $x+y>P+l+\eta/2$. Thus all of them buy
the bundle at the pure competitor. Almost everywhere there
the reverse first price is at least $t'$, so its bundle price
is at least $t'+L>t+r$. A reverse second singleton is impossible
since $r<1/2$. The lottery gives a strict gain by
Section~\ref{sec:lotterytest}, a contradiction. These tests hold
for almost all slices and all sufficiently small rational choices
of the lottery parameters. The regular pure competitor need
only have the almost-everywhere compatibility property with
the reverse bidder.

If $b<M$ fix $0<d<M-b$.
At a pure target against $t$, use prices
\[
                    t,\quad b+d,\quad c'=\max(c,C).
\]
For $r$ sufficiently close to $L$ these are discounted,
valid prices, and the new first upgrade
$c'-b-d$ exceeds $C-B$. The first singleton is still safe.
Every new bundle buyer has $x>c'-b-d$, $x+y>c'$ and
$y>c'-t\ge C-P$, so buys the bundle also under $P,B,C$.
Consequently the sale avoids $E_t$. The limiting revenue gain
is $F(t,b+d,c)-F(t,b,c)>0$ by the second-price derivative
since $b+d<A$. This violates pure optimality, using Fubini
to fix a source second coordinate in any positive-measure
violation as above.

Finally, when $B_i(t,r)<M$ we have $t\ge1/2$ by the
low-coordinate argument in Theorem~\ref{thm:commonlow29}.
Also $r\le L$ or $t+r\le q=b_*$ by the definition of $M$,
so $r<1/2$. In the latter case no reverse bundle can sell
and the only constraint is precisely $E_t$. If $r>L$
this case requires $t<A$, and by \eqref{eq:caplow29}
and the low-coordinate bound we have $P=A$, $B\le A$.
There is no premium by the same contact argument.
Pure uniqueness now gives the pure prices also there, which
have $b(t)\ge M$ by Proposition~\ref{prop:purelow29}.
The only remaining possibility is a separate pure menu with
$t>A$ and $r<L$. Separate pricing at $t,1/2$ is feasible there
by high singleton dominance and strictly better than any other
second price. This proves the assertion.
\end{proof}
\subsubsection{Bundle prices at the minimum upgrade}
\begin{proposition}[Bundle prices at the minimum upgrade]\label{prop:residual29}
If $m<M$, then for each orientation having a positive-length
set of pure second prices below $M$, the reverse prices
$p,D,S$ on a positive area of reports $(x,y)$ satisfy
\[
   y>1/2,\qquad p>\max(A,x),\qquad S=p+L<x+y .
\]
\end{proposition}
\begin{proof}
Fix such an orientation and let $T$ be a positive-length set
of first coordinates where the pure prices are $t,1/2,t+1/2$,
as given by Proposition~\ref{prop:purehigh29}.
Restrict $T$ to a compact subinterval of $(A,1)$ retaining
positive length. Take $h>0$ small and $d=L+h$.
Against $t\in T$, $L<r<d$ the original prices satisfy
\[
       t\le P\le t+h,\qquad M\le B\le t+h .
\]
These menus are discounted by the premium contact test and
satisfy the pure first-item constraint $E_t$. Their conditional
revenues are less than the pure revenue by a uniform positive
amount for all sufficiently small $h$ up to null sets.
For detail, if $B>A$, decrease $B$ to $\max(A,C-P)$.
This preserves discount, raises revenue weakly, and shrinks
first demand so is permissible in the comparison on the pure
strip. If the resulting second price is still above $A$,
the comparison menu is separate and loses at least
$(A-1/2)^2$ since $P\ge t>A$. Otherwise use the compactness
and strict two-menu improvements of
Proposition~\ref{prop:purelow29}. Here the limiting common first
price lies in the fixed compact subinterval of $(A,1)$,
and the limiting second prices differ by at least $M-1/2$.

Apply the simultaneous changes of Theorem~\ref{thm:nosum29}
at $D=L$, $\delta=h$, covering both physical orders and both
bidders, using the larger coordinate for a bundle change.
The estimate there is still valid for $d$ slightly above $L$,
since $d<1/3$. Its main term now has lower bound $-O(h)$,
and each range of integration in $s$ has length $h$.
Thus the total loss is at most $O(h^2)$. All prices move by at
most $O(h)$, by \eqref{eq:caplow29} and the explicit changes.
Also raise every bundle price to at least $b_*+h$.
This only removes awards and costs $O(h^2)$ by the same
near-minimum estimate as in Theorem~\ref{thm:central29}.
Indeed on affected slices the original bundle price was below
$b_*+h$ and all prices have moved by $O(h)$.

Write $p',S'$ for the resulting first and bundle prices of the
reverse bidder. They satisfy
\[
 p'\le\max(A,x,x+y-d),\qquad
 S'\ge\max(A,x)+d,\qquad S'\ge S.
\]
On $y>1/2$ raise $S'$ further to at least $p'+d$.
This costs $o(h)$ if the set in the statement has area zero.
Indeed the increment is $O(h)$ by the initial upgrade bound
and the preceding estimates. At a fixed report, for an increase
along any sequence tending to zero we must have
$S=p+L$, $S<x+y$, since $p'+d>S'$ requires $x+y>S'\ge S$.
We must also have $p>\max(A,x)$ unless $p'$ has increased.
The only first price increases in the simultaneous changes
were capped at $A$. Thus the normalized increments tend to
zero almost everywhere under the supposition, and the utility
identity gives the claimed cost by dominated convergence.

On the indicated forward strip $t\in T$, $L<r<d$, now use
separate prices $t,1/2$. Any new first sale has $x>t$,
so $p'\ge x$ by retained high singleton dominance and
$S'\ge x+d>t+r$. Any second sale has $y>1/2$.
The reverse second singleton price remains at least $1/2$
since all cuts have caps at least $A$. The final reverse bundle
cannot beat the first singleton since its upgrade costs at
least $d>r$. This proves joint feasibility after repair.
The prices on the strip before the replacement differed from
the original ones by $O(h)$, so the uniform conditional revenue
gap gives a gain bounded below by a positive constant times
$h|T|$. This contradicts the $o(h)$ cost and proves the claim.
\end{proof}

\subsection{Dropping the singleton comparisons}\label{sec:high29}
We first allow arbitrary premiums, then impose discounts alone. Use
the notation for asymmetric contacts in Section~\ref{sec:one-sided-contact}.
When a bundle comparison is added, it will be stated. The functions
$q_i,d_i$ here are those of Section~\ref{sec:asymcontact}. The
terminal prices of Section~\ref{sec:minterminal} are no longer used.
\subsubsection{An interior threshold and when all four thresholds agree}
\label{sec:threshold29}
Consider a deterministic maximizer against all lotteries.
For the first conclusion impose neither discount nor price dominance.
As in Section~\ref{sec:swap-onset}, write
\[
 D_X=\{x>A\}\cup\{x>L,\ x+y>b_*\},\qquad
 M_{iX}=\min\left(A,\operatorname*{ess\,inf}_{(x,y)\in D_X}
                           P_j(x,y)\right),\qquad j\ne i .
\]
Here $i$ and the order of the physical items both vary.
\begin{theorem}[The first monopoly threshold]\label{thm:threshold29}
The smallest $M=\min_{i,X} M_{iX}$ is strictly below $A$.
Almost everywhere on $t<A$, $0<r<\sqrt{2/3}-A$, the
menu against $(t,r)$ is the monopoly menu exactly when $t<M_{iX}$.
If menus are discounted almost everywhere, then all four
$M_{iX}$ coincide with $M$ and $M\ge15/32$.
\end{theorem}
\begin{proof}
Write $f$ for the monopoly menu with prices $(A,A,b_*)$.
On the indicated strip a reverse second singleton costs at least $1/3>\sqrt{2/3}-A>r$ and a reverse bundle at least $\sqrt{2/3}>t+r$, by Section~\ref{sec:lowmenus}. Hence the reverse buyer can only purchase the
first singleton. Thus $f$ is feasible for $t<M_{iX}$ and
infeasible for $M_{iX}<t<A$. In the former case uniqueness forces
$f$.

\paragraph{Equality under discount.}
For this part only, impose discount. This gives the singleton floor
$m_0=15/32$. Recall also that reverse first prices satisfy $P_j(x,y)\ge A$
when $y<m_0$, by the uncontested second item test in
Section~\ref{sec:asymcontact}.

Suppose a threshold exceeds the smallest $M$. Relabel bidders and
items to obtain two optimal auctions on a common strip just above
$M$, one with menu $f$ and the other with a menu $g\ne f$ of
prices $(P,B,c)$. By Proposition~\ref{prop:swap-onset}, restricting
to a fixed compact interval of second coordinates of positive length
inside the strip, there are positive areas with $g$ arbitrarily close
to $f$. On these slices $P\ge A$, $B\le A$ by
Section~\ref{sec:purestrip}. Mix the two auctions with equal weights.
This is a feasible optimum. We detail why the tests of
Section~\ref{sec:swap-onset} apply directly to the mixture.

If $P>A$, raising the price of the plane pairing the first singleton
in $f$ with empty in $g$ gives a strict gain. Its strict region is
$A<x<P$, $0<y<\min(L,c-x)$, where neither reverse buyer has a
positive option by $y<m_0$ and $t<A$. The derivative is three times
this positive area, with no upper-edge cost, including the tie at
$P=1$. Hence $P=A$. For $B<A$ use $W_\delta$ from
Proposition~\ref{prop:mixjump}. The branch pairing $f_0,g_0$
cannot increase first demand since $x>A$ already suffices in
both discounted menus. The branch pairing $x-A,g$ can win only at
$y\le L+2\delta<m_0$, again without reverse pressure.
The revenue bound of that proposition gives a strict gain.

We are left with $P=B=A$, $c>b_*$ by the no-sale area bound
and $g\ne f$. For $c$ sufficiently close to $b_*$,
the mean $\mu(c)$ of Section~\ref{sec:swap-onset} satisfies
$\mu(c)<m_0$ since $\mu(b_*+)=b_*/2<m_0$.
Apply the variation of that section with $\mu(c)<a<m_0$.
It subtracts $\delta(A-a)$ from the pairs involving the bundle
of $f$ and adds $\delta(y-a)$ to its pairing with empty in $g$.
The same capacity check applies because on $D_X$ the reverse
buyer paired with $f$ never takes the first item, and the one
paired with $g$ can take it only for $y\ge m_0$.
The gain derivative is $3|K(c)|(a-\mu(c))>0$ with $K(c)$ as there.
All tests can use countably many rational parameters on measurable
sets of regular slices, with the usual simultaneous repair. The
contradiction proves equality of the four thresholds.

\paragraph{Excluding $M=A$ by counting both items together.}
Drop the discount assumption. Suppose $M=A$. At every regular slice with $t,r<A$ and
$t+r<\sqrt{2/3}$ the monopoly menu is forced. Indeed a reverse
bundle is excluded and each reverse singleton is excluded wherever
$f$ gives the corresponding item.

Use the fixed score field of Section~\ref{sec:forced} with
$N=36$, $D=10^8$ and $S=10^{10}$. Within a cell indexed by
$i,j,k,l$ in the order $x,y,t,r$, item one cannot sell alone to
the first buyer unless
\[
 e(i,j,k,l)=
 {\bf1}\left\{ i\ge24\ \text{or}\ 
 \begin{array}{l}
 (k<8\ \text{or}\ k+l<32),\\
 (l\ge24\ \text{or}\ k+l+2>29)
 \end{array}
 \right\}=1.
\]
Indeed for $i<24$ one would need a price below $A$,
so the report $(t,r)$ must lie outside the
first demand set of $f$, by $M=A$. Also the forced monopoly
test rules out $l<24$ and $k+l+2\le29$, since $k\ge24$ would
already place $(t,r)$ in that demand set. We used
$NL<8$, $Nb_*<32$ and $29<N\sqrt{2/3}$.
The bundle requires $i+j+2>29$. All tests apply in both orders.

In endpoint units $1/(2D)$ let $a,b,c,d$ be the four affine
scores for the first and second goods of the first buyer, then
those of the second buyer. Their endpoint pairs are obtained
from the old score routine on indices
$(i,j,k,l),(j,i,l,k),(k,l,i,j),(l,k,j,i)$ respectively.
Let $e_1,e_2,e_3,e_4$ be the four tests in the same order.
The original score bound is
$J=\max(0,a,c)+\max(0,b,d)$.
By determinism and the two item capacities a valid pointwise
upper bound after the same score adjustment is also
\[
 H=\max\left\{
 \begin{array}{l}
 (e_1a)_++(e_4d)_+,\quad (e_2b)_++(e_3c)_+,\\
 {\bf1}_{i+j+2>29}(a+b),\quad {\bf1}_{k+l+2>29}(c+d)
 \end{array}\right\}.
\]
The first row includes all possibilities with no buyer receiving
both goods, and the second includes all remaining possibilities.
Only the conditional mean of $H$ on each cell is needed. Its
convexity and the four independent uniform coordinates bound this
mean above by the average of its sixteen endpoint evaluations,
including repetitions for constant scores.

Let $Z$ be the sum of the old two rounded costs on this cell.
Then $Z-2\le S\mathbb E J\le Z$ conditionally.
On cells with $J>H$ at the center, subtract
$[16(Z-2)-S\sum_{\rm vertices} H]_+$ from the old upper bound
$16 Z$. Keeping $16Z$ everywhere else is valid as well.
The integer check in \prog{code/step/test_threshold.py} gives
\[
 \sum Z=2949284612916919432952770,\qquad
 \sum\mathrm{deductions}=56805107993406673463552.
\]
The resulting upper bound is
\[
 \frac{47131748698677304253780768}{53747712000000000000000000}
 <0.876908<R_{\rm det},
\]
contradicting the deterministic example. This proves $M<A$.
\end{proof}
\subsubsection{Eliminating a range of asymmetric contacts}
\label{sec:noplateau29}
\begin{theorem}[Excluding a range of asymmetric contacts under discount]\label{thm:noplateau29}
Assume discounted menus for a deterministic maximizer among all
lotteries. Suppose $A<a=q_i(b)<b\le1$, with $q_i(t)<a$ for all
$t<b$, and
\[
 R=d_j(a-)-b<M_-
\]
as in Proposition~\ref{prop:one-sided}.
Then $R>0$, $W(R)<1/2$ and
\[
 \frac{a-A}{b-A}\ge \frac{30}{31}.
\]
In fact for any $0<d<s<R$ the conditional prices converge
essentially uniformly in $d<r<s$ as $t\uparrow b$ to the
separate prices $a,1/2$.
These conclusions do not assume that the bundle price covers the
rival's value.
\end{theorem}
\begin{proof}
The positive lower bound on $R$ is Corollary~\ref{cor:no-zero-reverse}.
Write $W=W(R)<A$ by Theorem~\ref{thm:one-sided-drop}, and
$w=\max(1/2,W)$. At almost every $t<b,r<R$ no reverse bidder
can obtain the second item when $y>W$. Indeed take a countable
sequence of regular later menus with both rival coordinates
above $b-1/n,R-1/n$, respectively, and $B_i$ tending to $W$.
These award the second good whenever $y>B_i$. Both reverse
demands are nondecreasing in the reverse bidder's own coordinates
by discount. This proves the claim by Fubini, and also
$B_i(t,r)\le A$ there by \eqref{eq:asymallprice} for the
second item.

Fix $0<s<R$. As $t$ tends up to $b$, $q=q_i(t)$ tends to $a$
from below. For all $t$ sufficiently close to $b$,
$d_j(q)>t+s$ and $q>A$. Consequently at $r<s$ the reverse
bidder cannot receive item one when $x>q$, by $d_j(q)>t+r$
and the definition of $q$. Thus $P=q$ almost everywhere
there by \eqref{eq:asymallprice}. Separate prices $q,w$ are
feasible. Any strictly larger second price in a separate menu
would lose to this choice. When $W<1/2$ the separate optimum
necessarily has second price $1/2$ by the unique maximum of
the separate quadratic.

Suppose on one such strip there are positive areas arbitrarily
close to $b$ with
\[
                C-q>W+\eta,\qquad k<q-\eta
\]
for some fixed $\eta>0$. On these menus $C\ge H(t)$.
In fact $C=H(t)$. If $C>H(t)$, a lottery $(1,\beta)$
at price $q+\beta c$ with
$\max(W,H(t)-q)<c<C-q$ and sufficiently small $\beta>0$
can expand the first sales only at $x$ arbitrarily close to $q$
from below, $x+y>q+c$. These reports exclude a reverse first
singleton by $H(t)$, and all new lottery winners have $y>W$,
excluding any reverse purchase involving the second item.
The strict gain follows from Section~\ref{sec:lotterytest}.
Hence Proposition~\ref{prop:nocross29} applies and almost every
$r$ on the \emph{whole} line at this $t$ has $C\ge H(t)$.

For almost every such $t$, all menus with $0<r<s$ now have
$C=H(t)$ and $k<q-\eta$. Indeed $C-q>W+\eta$ for all
of them, so the same lottery comparison gives the upper bound on
$C$ even at zero discount. Also $k=\max(K(t,H(t)),H(t)-A)$
by \eqref{eq:K29} and $B\le A$, giving the same upgrade. We claim that for almost all
$t$ sufficiently close to $b$ from below, whether or not
in the originally selected set of first coordinates, there
are strictly discounted menus with $P=q$, $C=H(t)$ and
$k$ bounded strictly below $a$ by a fixed margin.

To see this fix a regular $r_0\in(0,s)$ and compare menus
at that $r_0$ across $t$. Conditional revenue is nonincreasing,
since any later menu can be copied at an earlier coordinate.
Also any two such menus, in order of increasing $t$, can be
mixed equally at the earlier coordinate. The paired-plane
variation used above is feasible on their mixture since both
components are feasible against the same rival there, and
where the pair wins one component gives both goods.
These comparisons hold for almost every fixed $r_0$ and almost
all ordered pairs by Fubini and rational tests. Conditional
revenue has an essential left limit as $t\uparrow b$.
Select menus at $r_0$ on the indicated sets approaching $b$,
and take a subsequential limit. Its upgrade $k$ is strictly
below $a$ by the fixed margin $\eta$.

If the claim about a uniform margin failed, there would be
another sequence of regular $t$ approaching $b$ with $k\to a$
at $r_0$. Choose such sequences from positive-measure sets,
passing to a subsequence for convergence and choosing the two
types in ordered pairs where all the preceding comparisons hold.
The second limit is separate since $P\to a$, and must have
$B<A$, since $B=A$ gives less than separate prices $a,w$.
Both limits give the same revenue. The larger-$k$ menu thus has
$B<A$ in the limit and the other has a strict discount and
$B\le A$. The paired-plane increase gives a uniform gain on
the mixture near these limits, contradicting convergence of
the two revenues to the same number and optimality of the earlier
menu. This proves a uniform margin in $k$ at $r_0$.

On each of these near-$b$ menus $C\ge H(t)$ since $k<q$.
In fact $H(t)\to a+u$ for some $u\ge W+\eta$.
For two regular points $t_1<t_2$ close enough to $b$, one has
$k(t_2,r_0)<q_i(t_1)$. By the definition of $H(t_1)$ and
\eqref{eq:K29} this implies $C(t_2,r_0)\ge H(t_1)$.
Taking $t_1$ in the first sequence tending to $b$ shows
$C(t_2,r_0)-q_i(t_2)>W+\eta/2$ throughout a final interval,
up to null sets. The preceding lottery comparison then yields
$C(t_2,r_0)=H(t_2)$. The same ordered inequality now proves
monotonicity and the asserted limit. The argument works on a
full measure subset of $r_0\in(0,s)$, so almost every such
$t$ has a positive-measure set of strict witnesses with $C=H(t)$.
For precision the lengths of the concluding intervals can depend
on $r_0$. Restrict to a positive-measure set of $r_0$ with a common
positive lower bound on the lengths and use Fubini.
Proposition~\ref{prop:nocross29} now gives $C_i(t,r)\ge H(t)$
for almost every $r$ at almost every such $t$.

Apply the nonplateau rectangular exchange in the first part of
Proposition~\ref{prop:one-sided}. Raise the forward first price
to at least $a$ on $b-h<t<b$, and cut the reverse first price
to at most $b-h$ on $q_i(b-h)<x<a$, $0<y<v$, for any $0<v<u$.
The forward bundle is excluded in the changed rectangle by
$C_i\ge H(t)>a+v$. At $t\ge b$ a conflicting bundle would
require $k_i(t,r)<x<a$, hence $C_i(t,r)\ge a+u$ by applying
\eqref{eq:K29} along regular $t'$ increasing to $b$ with
$q_i(t')>k_i(t,r)$. The other capacity tests are unchanged:
any forward price rise through $x$ requires
$r\le d_j(x)-t=R+o(1)<M_-$, which excludes the competing
second singleton where a switch occurs. Thus the reverse gain
per unit area of the exchange region is at least
$(3b-2-o(1))v(R-o(1))$.

For fixed $\epsilon>0$ small, on $r<R-\epsilon$ all
changed forward slices have $P=q_i(t)$ for small $h$.
Since $C_i\ge H(t)$, they have $C_i-P>W+\eta/2$, and hence
$C_i=H(t)$ by the same lottery test. The other $r$ have length
at most $\epsilon+o(1)$. Thus the forward cost per unit area
of the same exchange region is at most
$(3a-2)[R(u+o(1))+\epsilon+o(1)]$.
First send $h\downarrow0$, then $\epsilon\downarrow0$, and
finally $v\uparrow u$. Optimality implies
$(3b-2)uR\le(3a-2)uR$, impossible.

Thus no such positive areas exist. For every $0<s<R$, menus
with $C-q$ uniformly above $W$ must therefore have $k-q$
tending uniformly to zero as $t\uparrow b$, in the essential
sense. Any limiting menu of this kind is separate. Its second
price cannot exceed $w$ by comparison to separate prices $q,w$.
This proves
\[
 \lim_{\rho\downarrow0}\operatorname*{ess\,sup}_{b-\rho<t<b,\ 0<r<s}
                  (C_i-P_i)\le w.
\]
Repeat the nonplateau comparison of
Theorem~\ref{thm:one-sided-drop} with $0<v<W$ in place of
its taper onset and a fixed small $\delta>0$ in that proof.
One may bound $C_i-P_i$ by $w+\epsilon$ up to
$r=R-\lambda$ for any $0<\lambda<\delta$, taking $t_0$
sufficiently close to $b$. The omitted part costs at most
$O(\lambda\delta)$ after division by $h|I|$, since each
level $x\in I$ is crossed only on a $t$ interval of length
at most $h(r-c)$ with $c=R-\delta$. The term below the left
endpoint of $I$ is still $o(h)$ for each fixed $I$. After
the limits in that theorem let $\lambda,\epsilon\downarrow0$
and $v\uparrow W$. This yields
\[
 (3b-2)W\le(3a-2)(w+W)/2.
\]
Consequently $W<1/2$, and the ratio bound follows from
$W\ge15/32$.

In that tilted comparison $w$ can equally well be replaced
by the supremum over $s<R$ of the displayed essential limits.
Since $b>a$, that supremum is strictly above $W$.
Choose $s<R$ with the limit strictly above $W$ and take
regular points approaching $b$ with $r<s$ and $C-q>W+\eta$
for some fixed $\eta>0$. We may take $s$ arbitrarily near $R$.
By what was proved above, $k\to a$ and $C-q\to1/2$ by
comparison with separate prices $q,1/2$.

On these same first coordinates almost every menu on $0<r<s$
has the same triple. For strict points this follows from
Proposition~\ref{prop:nocross29} and the lottery comparison.
If the chosen menu is separate, then its second price is $1/2$
and $H(t)\ge q+1/2$ by that comparison. A positive measure of
strict menus would give $C\ge H(t)$ there, hence equality by the
lottery comparison. This would have $K(t,H(t))<q$ and would force
$C\ge H(t)$ everywhere by the proposition. But at the separate
point $C\le H(t)$ and $B<A$, which contradicts
\eqref{eq:K29}. This proves the assertion, taking the chosen
points from positive-measure sets throughout.

For a fixed regular $r_0\in(0,d)$ the limiting conditional revenue
at $b-$ is therefore $a(1-a)+1/4$, by monotonicity in $t$.
On $d<r<s$ the conditional revenue is bounded above by that
at $r_0$ and below by separate revenue at $q,1/2$, proving
essentially uniform convergence of the revenue.
If the prices did not converge to the indicated triple, any
different limiting triple would need $k<a$, since separate
pricing has unique second-price maximizer $1/2$. Mix the
menu with the feasible separate one at $q,1/2$ at the same
report. The paired-plane price increase again gives a uniform
strict gain near that limit, impossible. This proves the claim.
\end{proof}
\subsubsection{The opposing bundle floor must be flat}
\label{sec:flat29}
\begin{proposition}[A flat opposing bundle floor]\label{prop:flat29}
Under the hypotheses of Theorem~\ref{thm:noplateau29}, $d_j$
is constant on a relative neighborhood of $a$.
This requires no bundle comparison.
\end{proposition}

\begin{proof}
We first strengthen the smoothing test. Write $q=q_i(t)>A$,
$P=P_i(t,r)$, $B=B_i(t,r)$, $C=C_i(t,r)$ and $k=C-B$.
For almost every $t$, if $C_2=C_i(t,r_2)<\min(H(t),q+1/2)$
at a regular later point, then almost everywhere on $r<r_2$
\[
                  P>q\quad\Longrightarrow\quad C\le C_2 .
\]
In this assertion and its proof statements with two points hold
for almost all ordered pairs. At the later point $k_2=q$ by
\eqref{eq:K29}, since $K(t,C_2)=q$ and $B_2<1/2$.
Throughout the earlier interval $B\le A$ by monotonicity
of $\max(A,B)$.

Here is a useful strict derivative. At $k=q$, $P>q$,
the gain rate for reducing $B,C$ together is strictly positive,
\[
  2B-1+(3q-2)(P-q)+3(P-q)^2/2>0 .
\]
For $B=A$ this is immediate. For $B<A$ use
Theorem~\ref{thm:class} with $\Delta=P-q$, $\delta=P-A>\Delta$.
Its integral is strictly below $3\delta^2/2$, since on
$[0,\Delta]$ its integrand as a function of the argument is
strictly below that bound except at zero, and
$2(W-\Delta)\le\Delta(3\delta/2-\Delta)$ in the notation of that
theorem. Consequently $2(G(q)-C)<3\delta^2/2$, as claimed.

Fix an earlier point with $P>q$ and $C>C_2$, and restrict to an
interval between such a point and the later point, with
$P\ge q+\lambda$ almost everywhere for some $\lambda>0$.
Use density points, with strict margins at the endpoints.
Choose $C_2<c<\min(H(t),q+1/2)$ below the earlier bundle price.
On $C<c$ we have $k=q$.
On $C\ge c$ we claim that $k\le q-\gamma$ for some $\gamma>0$.
Indeed if $k$ approached $q$ or a larger value, pass to a limit
of such triples. For a limit $k>q$ we must have $B=A$ by
\eqref{eq:K29}. For a limit $k=q$ the strict derivative above
still holds, by closedness of conditional optimality under allocation
reductions here, or directly by continuity of the classification test
when $B<A$, and the explicit formula at $B=A$.
In either case first replace $k$ by $k^*=\max(k,q)$ keeping $C$
fixed, at vanishing cost. Then reduce $B,C$ jointly by a fixed
small amount. The gain rate is given by the same formula with
$k^*$ replacing $q$ and stays uniformly positive. The second price
remains above $B_2$, the sum price above $C_2$ and the second
upgrade above $C_2-P_2$ since $P\le P_2$. Every new first award
requires $x>k^*\ge q$, $x+y>C_2$. Thus all new awards are
covered by the later menu, where reverse demand is weakly higher.
This gives a strict gain, proving the claim.

Now apply exactly the two-direction smoothing in the proof of
Proposition~\ref{prop:nocross29}, to the indicator of $C<c$.
The larger upgrade is $q$, with $B<c-q<1/2$, and the smaller
is at most $q-\gamma$, with $P-k\ge\lambda$ and $B\le A$.
The paired-plane gain is therefore uniform. As there, a failure
on positive measure permits fixed rational $c$, uniform positive
margins and two rational subintervals with frequencies differing by
at least $1/2$, by density and countable selection. The resulting
gain of order $\epsilon$ contradicts the smoothing cost of order
$\epsilon^2$. This proves the implication.

By Theorem~\ref{thm:noplateau29} and the lottery comparison in
its proof, $H(t)\ge a+1/2-o(1)$ essentially as $t\uparrow b$.
Indeed on a fixed interior strip $0<d<r<s<R$, one has $P=q$
and $C-q\to1/2>W(R)$, so $C\le H(t)$ by that comparison.

Suppose for some fixed $\eta>0$ there are positive areas
arbitrarily near $b$ from below with $C<a+1/2-\eta$.
On these later points and on every preceding point with $P>q$
we have $C<a+1/2-\eta$, so $k=q$, $B<1/2-\eta/2$
for $t$ sufficiently close. The strict derivative inequality
(or impossibility of separate prices below $1/2$ by raising
$B,C$) forces $P\ge q+\sigma$ for a fixed $\sigma>0$.
By monotonicity in $r$ this means $P$ jumps from $q$ to at least
$q+\sigma$. Its first departure is at $r_0=d_j(q)-t$ by
\eqref{eq:asymfloor}, since this tends to $R$.
Here that formula is used with the reverse second price bound
$M$ for $x>q$, where $R<M<M_-$, just as in the width argument
of Proposition~\ref{prop:one-sided}. Explicitly, $r<r_0$
excludes reverse bundles at $x>q$, while $r_0<r<M$ gives a
positive area with $x>q$, $S<t+r$, $S-D<t$. Thus
$d_j(q+\sigma/2)\le t+r_0=d_j(q)$ by the witnesses in
\eqref{eq:asymallprice} just above departure. Since $q<a$
approaches $a$, this gives the required flat interval.

Otherwise repeat the rectangular exchange of
Theorem~\ref{thm:noplateau29} with any $0<v<1/2$.
On $b-h<t<b$ one now has $C>a+v$ for small $h$.
On $t>b$, $k<a$ implies $C\ge a+1/2$ by \eqref{eq:K29}
along earlier first coordinates approaching $b$.
Thus the reverse cut on $y<v$ is safe. The gain per exchange
area is at least $(3b-2-o(1))v(R-o(1))$ and the forward loss
at most $(3a-2)(R/2+o(1))$, by the essential uniform
convergence on compact interior strips and the uniform width
bound $R+o(1)$ there. Sending $v\uparrow1/2$ contradicts
$b>a$ and $R>0$.
\end{proof}
\subsubsection{A reciprocal bound under bundle dominance}
\label{sec:floor29}
Suppose a deterministic optimizer among all lotteries has
discounted prices satisfying bundle dominance $C_i(t,r)\ge t+r$
for both bidders almost everywhere. Impose no ordering on the
singleton prices. Write $Q_i(t)=\max(A,q_i(t))$ in each item order,
and $m_0=15/32$.

\begin{lemma}[A reciprocal bound at a positive width]\label{lem:tilt29}
In either positive-width case of
Theorem~\ref{thm:one-sided-drop},
$R\ge W(R)-(b-a)$.
Consequently for almost every $t$ with $q_i(t)>\max(t,A)$,
\[
 d_i(t)\ge q_i(t)+2/5.
\]
\end{lemma}
\begin{proof}
In the tilted comparison take $0<w<W(R)$ as reverse strip
height and $c=R-\delta$. In both versions the reverse first
price $p$ approaches $b$ uniformly on the strip, and
$S-p\ge x+y-p\ge y-(b-a)-o(1)$ by bundle dominance.
By discount $D\ge S-p$. If $R<w-(b-a)$, choose $\eta>0$
so small that on a fixed subinterval of $0<y<w$ these
two prices $D,S-p$ exceed $R+2\eta$ throughout for small
parameters. The upper-edge increment $h(r-c)$ in the proof
of Proposition~\ref{prop:one-sided} is then available also
throughout $R+\eta<r<R+2\eta$. This adds a positive constant
to the normalized reverse gain, independent of $\delta$
after the inner limits, since $3b-2>0$. No extra forward loss
is needed. The proof there checked capacity on all $r>c$
and the changed forward prices require $r\le R+o(1)$.
The forward loss after the same limits is $O(\delta^2)$.
Letting $\delta\downarrow0$ proves the first assertion.

Put $b=q_i(t)>\max(t,A)$, at a right continuity point.
For $t\le A$, $p<t$ requires $y\ge m_0$ since otherwise
$p\ge A$ by the uncontested second-coordinate test in
Section~\ref{sec:asymcontact}. Thus $H(t)\ge b+m_0$
and all menus facing first coordinate greater than $t$ have
bundle price at least $b+m_0$ by \eqref{eq:K29} if their
upgrade is below $b$, and by $B\ge m_0$ otherwise.
For $t>A$ set $a=q_j(b)\le t$. If $a\le A$, the inverse
relation gives $q_i(A+)\ge b$ and the endpoint result of
Section~\ref{sec:asymendpoint} suffices. If $a>A$, then
$q_i(a+)=b$ by the inverse relation and right continuity at
$t$ when $a=t$. Indeed $q_j(b)=a$ implies $q_i(v)\ge b$
at almost all $v>a$, and $a\le t$ gives the upper bound.
If $d_i(t)<b+2/5$, apply Proposition~\ref{prop:one-sided}
with the bidder labels exchanged, using $d_i(a-)$ or $d_i(a)$
according to whether the smaller price is attained on a left
interval. Both are at most $d_i(t)$, so the relevant width
is strictly below $m_0$. Corollary~\ref{cor:no-zero-reverse}
and Theorem~\ref{thm:one-sided-drop} apply, whence
$R\ge15/32-19/327>2/5$, since
$b-a\le 19(b-A)/109$. This is a contradiction.
\end{proof}

\begin{theorem}[A bundle floor under discount and bundle dominance]\label{thm:floor29}
Under discount and bundle dominance, in either item order
and for each bidder, almost everywhere,
\[
 C_i(t,r)\ge Q_i(t)+L,\qquad
 r<L\quad\Longrightarrow\quad P_i(t,r)=Q_i(t).
\]
In addition for every $\eta>0$, on $t>Q_i(t)+\eta$,
$Q_i(t)>A+\eta$, the difference $C_i(t,r)-Q_i(t)$
exceeds $L$ by a fixed positive margin, uniformly up
to null sets.
\end{theorem}
\begin{proof}
Let $D$ be the minimum over both bidders and physical orders
of the essential infima of $C_i(t,r)-Q_i(t)$. We have $D\ge0$
by $P_i\ge q_i$ and $C_i\ge\sqrt{2/3}$. Suppose $D\le L$.
For $x>Q_i(t)$ one has $Q_j(x)\ge t$ almost everywhere in
$(x,t)$ by the inverse relation, and hence $S(x,y)\ge t+D$.
Thus $P_i(t,r)=Q_i(t)$ on $r<D$, by \eqref{eq:asymfloor}.

A simultaneous cut also gives
\[
            B_i(t,r)\le C_i(t,r)-D\qquad(r<D).
\]
Indeed impose this cap in all four orientations on these
slices. It is at least $A$. A new second singleton requires
$y>C_i-D\ge t+r-D$. A conflicting reverse second
singleton is impossible since $r<m_0$. A reverse bundle
would require $x+y\le S<t+r$, so $x<D$. But then the
reverse first price was capped at $S-D$, precluding the
bundle at $r<D$. The cuts are strictly profitable whenever
nontrivial by the singleton cut derivative, even when they
create premiums. The simultaneous repair suffices.

We may exclude $D<L$ being approached with $Q_i(t)\to A$.
Otherwise the essential minimum bundle price is $c=A+D<A+L$.
On all menus raise $C$ to at least $c+\epsilon$.
At every rival report of sum at most $c+\epsilon$, cut
both singletons to at most their respective $Q$ values.
A new singleton requires a value above the corresponding $Q$.
A conflicting reverse singleton is excluded by the inverse
relation, and a reverse bundle by the new floor. No new bundle
can result from these changes. Every raised menu has opposing
sum below $c+\epsilon$ and both $Q$ values at most $A+\epsilon$.
One singleton exceeds $A$ by a uniform margin there, since
otherwise the no-sale area in the limit is at most
$A^2-(2A-c)^2/2<1/3$. The gain from cutting this price
to $Q$ is bounded below by a positive constant, by strict
profit of cuts above $A$ and continuity on the compact
price range. Equivalently use \eqref{eq:cutpremium}
on a fixed inner subinterval of the price cut where the
upgrade is bounded away from zero, taking this cut first.
Raising the bundle costs at most $5\epsilon$. Other cuts
have nonnegative gain. Thus for small $\epsilon$ the change
is strictly profitable, a contradiction.

Take a regular sequence of menus in one orientation with
$Q_i(t_n)=q_n\to q>A$, $C_i(t_n,r_n)-q_n\to D$.
If $D=L$ suppose additionally $t_n\ge q_n+\eta$.
For $D<L$ such a sequence without that additional condition
exists by the preceding paragraph. Lemma~\ref{lem:tilt29}
forces $t_n\ge q_n$ eventually since $d_i(t_n)\le C_i(t_n,r_n)$
at regular points. Choose $\epsilon_n\downarrow0$ after
subselection with $s_n=q_n+D+\epsilon_n>C_i(t_n,r_n)$.
The affected set
\[
             u>t_n,\qquad C_i(u,z)<s_n
\]
has positive area by regularity. There $q_n\le Q_i(u)\le q_n+\epsilon_n$
and $z<D+\epsilon_n$.

First suppose $P_i(u,z)\le q_n+o(1)$ uniformly up to null
sets on these affected sets. This holds automatically if
$t_n\ge q_n+\eta$, since $P_i>Q_i(u)$ would require
a positive measure of reverse menus with
$x>Q_i(u)$ and $S<u+z\le C_i<s_n$, impossible since
$S\ge u+D$. Raise the affected bundle prices to $s_n$,
raising $B$ by the same amount up to the ceiling $A$, and
leaving it fixed if already higher. This only removes items
and preserves discount since $B\ge m_0>D+\epsilon_n$.
Cut the reverse first singleton to $t_n$ whenever higher
on $x<q_n$, $x+y<s_n$. As in Section~\ref{sec:asymwidth},
every new reverse first singleton faces neither a positive
forward first singleton nor a positive bundle. At intermediate
level $s$ write $l=s-q_n$, $B_s$ for the moving price,
$k_s=s-B_s<q_n$ and $P=P_i(u,z)$.

For each $u>t_n$ and $s<s_n$
and each affected $z$ with $C_i(u,z)<s$, the strip
$k_s<x<q_n$, $y=s-x$ gave the original forward buyer both
goods. Indeed $x<P$ and the original upgrade is at most $k_s$.
Thus at those points the original reverse prices satisfy
$p\ge u$, $S\ge u+z$, and the reverse second price is at least
$z$. Equalities $p=u$ are negligible after integration. The
gain of the cut through $u$ is at least $(3u-2)z$ by
\eqref{eq:cutpremium}, since $z<D+\epsilon_n<m_0$.
For each $x$ take the essential supremum of these $z$,
which bounds their length, and integrate in $x$. This pays
$(3u-2)(q_n-k_s)$ per $du\,ds\,dz$ on the affected set.
The change of variables $(x,y)\mapsto(x,x+y)$ has Jacobian
one and no reverse cut has been counted twice.

Adding this to the forward derivative as in
Section~\ref{sec:globalstep} gives
\[
 J+3(u-q_n)(B_s-l)+o(1),\quad
 J=1-2B_s+\tfrac32(B_s-l)^2+(q_n+l-B_s)(3B_s-2)_+ .
\]
The error is uniform since $P=q_n+o(1)$, and $D\le l\le D+\epsilon_n$.
For $z<D$ the simultaneous cap already proved gives $B_s\le q_n+2\epsilon_n$.
For $B_s\le A$, $J$ decreases in $B_s$, and for $B_s=A+\beta\ge A$,
\[
 J=1-2A+\tfrac32(A-l)^2+3(q_n-A)\beta-\tfrac32\beta^2.
\]
Thus on $z<D$ the combined rate is bounded below by a fixed
positive constant for large $n$, either from $D<L$ or from
$u-q_n\ge\eta$ and $B_s-l\ge m_0-D-\epsilon_n$.
When $D=0$ the same strict bound holds everywhere even with
$\beta\le1/3$, since $1-2A+3A^2/2-1/6>0$.

For $D>0$ it remains to count $D\le z<D+\epsilon_n$.
If such points occur at level $s$ on a positive length of
the affected section at $u$, then
$u\le q_n+\epsilon_n$ by sum dominance.
All $0<z<D-\epsilon_n$ are then also affected below
that level up to null sets. Indeed one regular witness
has $C_i<s$, $C_i-B_i<q_n$ and first price at least $Q_i(u)$.
For $0<z<D-\epsilon_n$, $P=Q_i(u)$, and a menu with $C_i>s$
would admit the lottery of Section~\ref{sec:lotterytest}
at $P+\beta c'$ with $s-P<c'<C_i-P$ and small enough
$\beta>0$. At a new first award $x$ is near $P$ from below
and $x+y>s$. Thus the witness at this same $u$ gave
the first good, excluding a reverse first singleton.
A reverse bundle is impossible since $S\ge x+y>s>u+z$,
and $z<m_0$ excludes the other singleton. This would be a
strict improvement. Equalities $C_i=s$ are negligible after
integration in $s$. Hence the possible bounded loss on length
at most $\epsilon_n$ is covered strictly by the positive
rate on length $D-\epsilon_n$. Integrating proves a strict
gain.

Finally suppose the uniform bound on $P_i$ fails along a
subsequence. By \eqref{eq:asymallprice} there are regular
reverse menus with $x>q_n+\eta'$ for some fixed $\eta'>0$,
$S(x,y)<s_n$ and $Q_j(x)\ge u\ge q_n$. The last inequality
uses $x>Q_i(u)$ and the inverse relation. Thus
$Q_j(x)\le q_n+\epsilon_n$ and $S(x,y)-Q_j(x)\to D$.
These form another sequence with the same limiting $q>A$,
now with the rival first coordinate exceeding that price by
a fixed margin. The preceding uniform-bound argument applies
to this sequence, giving a contradiction. This proves the theorem.
\end{proof}
\subsubsection{The minimum singleton price without singleton dominance}
\label{sec:minimum29}
\begin{theorem}[A singleton floor of one half under discount and bundle dominance]\label{thm:min29}
For a deterministic optimizer among all lotteries satisfying
discount and bundle dominance, the global essential minimum
singleton price is at least $1/2$.
\end{theorem}
\begin{proof}
Write $m$ for that minimum. Suppose $m<1/2$. By
Proposition~\ref{prop:swap-onset}, along any sequence of
regular prices $B_i(t,r)\to m$, after passing to limiting
report coordinates $(b,r_*)$, one has
\[
            r_*\le L\quad\text{or}\quad b+r_*\le A+L.
\]
Indeed the active minimum is at least $m$ and if larger excludes
both strict inequalities directly. Otherwise use the proposition
at $M=m$ with any fixed positive margin. As in
Section~\ref{sec:asymminimum}, $B_i<A$ implies $t\ge m$,
so $r_*\le A+L-m<m$ and near-minimal prices have $r<m$.

Choose the extreme sequence of that section, passing to a
subsequence in fixed physical order. Thus $B_i\to m$, $P_i\to a$,
$C_i\to c$, $q_i(t)\to Q$, $t\to b$, $r\to r_*$,
$k=c-m\le Q\le a$. The no-sale bound gives $a>A$.
We claim $a=Q$.

Suppose otherwise. For large indices $P_i>Q_i(t)=\max(A,q_i(t))$.
Then $C_i=t+r$. Indeed if $C_i>t+r$ and $C_i>P_i$ add
the lottery $(1,\beta)$ at $P_i+\beta v$ for
$\max(0,t+r-P_i)<v<C_i-P_i$. For sufficiently small
$\beta$ any new first award has $x>Q_i(t)$ and
$x+y>P_i+v>t+r$, excluding a reverse first singleton
and bundle. The reverse second singleton is excluded by $r<m$.
The strict gain in Section~\ref{sec:lotterytest} applies.
If $C_i=P_i>t+r$, a small first-price cut is profitable for
the same reasons, using the derivative immediately below $P_i$.
This proves the equality by bundle dominance.
If $b+r_*\le A+L$, the limiting no-sale area is at most
$m c-m^2/2\le(A+L)/2-1/8<1/3$ by integration up to
$y=m$ under $x+y\le c$. This is impossible. Hence
$b>A$, $r_*\le L$.

For each fixed $x_0\in(\max(A,Q),a)$, at all large indices a
positive measure of reverse menus have $x>x_0$ and
$S<t+r$, by \eqref{eq:asymallprice}. There $Q_j(x)\ge t$
almost everywhere since $x>Q_i(t)$. Thus
$S\ge Q_j(x)+L\ge t+L$ by Theorem~\ref{thm:floor29},
forcing $r_*=L$ and $Q_j(x)\to b$ uniformly on these sets.
If $a>b$, take $x_0>b$. This contradicts the strict part of
Theorem~\ref{thm:floor29}. If $a\le b$, take instead an
interval of regular $x'$ strictly between $\max(A,Q)$ and
$x_0$. Then $Q_j(x')\ge b>x'$ by the inverse relation and
$d_j(x')\le b+L$ by the reverse witnesses above $x_0$.
This contradicts Lemma~\ref{lem:tilt29}, proving $a=Q$.

Now $a-k>0$, since otherwise a limiting separate menu with
$m<1/2$ violates the derivative for raising $B,C$ jointly.
The extreme-sequence inequality in Section~\ref{sec:asymminimum}
reads
\[
 1-2m+\tfrac32(a-k)^2-3(a-\max(A,b))(a-k)\le0 .
\]
Thus $a>b$. We also have $b>A$. For $t\le A$ the first part
of the argument for Lemma~\ref{lem:tilt29} gives
$C_i\ge q_i(t)+m$, using the actual minimum $m$ in place
of $m_0$, precluding such a subsequence. If $t\downarrow A$
from above, then $q_i(A+)=a$ and
Section~\ref{sec:asymendpoint} likewise gives
$C_i\ge a+m$ on these slices. The endpoint proof there works
with the actual price bound $m$. Hence $b>A$ and $r_*\le L$.

For some fixed $\rho>0$ and all sufficiently late first coordinates
$t$ of this sequence, one has
\[
                  d_j(q_i(t))\ge t+L+2\rho .
\]
Otherwise take a subsequence of reverse witnesses with
$x>q_i(t)$, $S<t+L+o(1)$ and $Q_j(x)\ge t$. Then
$Q_j(x)\to b>A$ and $x\ge a-o(1)>b$, contradicting the
strict part of Theorem~\ref{thm:floor29}. Take $\rho$ smaller
if necessary so $L+2\rho<2/5$.

At each such $t$, almost every $0<r<L+\rho$ has
$P_i=q_i(t)$ by \eqref{eq:asymallprice}.
Also $C_i\ge q_i(t)+2/5>t+r$ by Lemma~\ref{lem:tilt29}.
The lottery test at $P_i=q_i(t)$ gives $C_i\le H(t)$
there, since any expansion near the first singleton can be
confined to $x+y>\max(H(t),t+r)$ and $x$ sufficiently close to
$q_i(t)$ from below. Here $r<m$ excludes the remaining reverse
singleton. The original sequence has $k_i<q_i(t)$ and hence
$C_i=H(t)$ by \eqref{eq:K29}. It follows from monotonicity
of $K(t,\cdot)$ that throughout this strip
\[
             B_i(t,r)\le H(t)-K(t,H(t)),
\]
the right side equalling the original near-minimal second price
by \eqref{eq:K29}. Thus on $L+\rho/2<r<L+\rho$ there are
regular prices approaching $m$ with $t\to b>A$.
This contradicts the initial active-set test and proves the theorem.
\end{proof}

\subsubsection{An additional atom forced by a plateau}
\label{sec:asymatom29}
Keep the discount and bundle dominance assumptions and the notation
of Proposition~\ref{prop:one-sided}. Theorem~\ref{thm:min29} and
Theorem~\ref{thm:noplateau29} exclude the nonplateau contacts with
$R<M_-$. Consider instead part 2 of
Proposition~\ref{prop:one-sided}, under its stated hypotheses.
Write $W=W(R)$, $U$ as in Theorem~\ref{thm:one-sided-drop}
and $\Delta=b-a>0$.

\begin{proposition}[An atom at a plateau]\label{prop:asymatom29}
One has
\[
 1/2\le W<U<A,\qquad R\ge W-\Delta.
\]
There is a left neighborhood of $b$ where for almost all
$t$ and almost every $0<r<R$ the prices are
$P_i=a$, $C_i=H(t)$, $B_i=H(t)-k(t)$, with $H(t)\uparrow a+U$
and $k(t)$ uniformly below $a$. For every
\[
       U(a-A)/(b-A)<v<U
\]
there is a positive area of later menus with
\[
   t>b,\quad k_i(t,r)=a,\quad B_i(t,r)<v,\quad
   t+r<a+v.
\]
Consequently $b<1$ and the reverse first price has a jump
across $x=a$ on a positive interval of second values.
\end{proposition}
\begin{proof}
Theorem~\ref{thm:one-sided-drop} and Lemma~\ref{lem:tilt29}
give $W<U\le A$, $R\ge W-\Delta$ and in particular
$U(a-A)/(b-A)>W$. As in Section~\ref{sec:noplateau29}
we have $B_i\le A$ on $t<b,r<R$, and competing second
awards are impossible at $y>W$. Throughout the plateau
$P_i=a$ on $r<R$ since $d_j(a)=b+R$. Thus separate prices
$a,W$ are feasible, using $W\ge1/2$, which holds by Theorem~\ref{thm:min29}. On the positive-area
sets where $C_i-a$ approaches $U$ the menus must be strict,
$C_i=H(t)$ by the lottery test of that section, and
Proposition~\ref{prop:nocross29} gives $C_i\ge H(t)$ for
almost all $r$ even above $R$. Hence on $0<r<R$ these same
$t$ have $C_i=H(t)$ and the same $k=\max(K(t,H(t)),H(t)-A)$.
The discount stays uniformly positive on those sets because
a separate limit with second price $U>W\ge1/2$ would earn
strictly less than separate prices $a,W$. In particular $U<A$.

On the plateau $H(t)$ is nondecreasing. In fact on a final
interval all first coordinates obey the same assertions up
to null sets. Take regular menus on the indicated sets
arbitrarily close to $b$ and compare at the same $r$ to
other first coordinates tending to $b$ as in the proof of
Theorem~\ref{thm:noplateau29}. For almost all $r\in(0,R)$
the common limiting revenue along the indicated sets equals
the essential left limit at $b$, and the paired-plane argument
excludes a subsequence tending to a separate menu. Such a
limit would have second price below $A$ because $a,W$ is
feasible. Thus on a fixed positive length set of $r$ a
uniform positive discount holds up to $b$. There $C_i\ge H(t)$
and eventually $H(t)>a+W$ by monotonicity. The lottery
test again gives equality. This proves the assertions by
Proposition~\ref{prop:nocross29} and the formula for $k$.
The uniform margin for $k$ follows also by comparison with
$a,W$ on the final interval. For $t>b$ we have
\[
 k_i(t,r)<a\quad\Longrightarrow\quad C_i(t,r)\ge a+U
\]
by \eqref{eq:K29} applied with the earlier plateau menus.

Fix $v$ as stated and $v<v'<U$. Suppose there is no
positive area with $t>b$, $k_i=a$ and $B_i<v'$.
For small $h>0$ choose $e\in(0,h^2)$ with
$q_j(a+e)\le b+h^2$, as in Proposition~\ref{prop:one-sided}.
Cut $p$ to $b-h$ wherever higher on $a<x<a+e$, $0<y<v$.
Raise $P_i$ to at least $a+e$ on $b-h<t<q_j(a+e)$.
On $t<b,r<R$ do this at fixed $C_i$. On the remainder of
the strip raise $C_i$ as well by the same increment.
These latter increases have integrated cost $o(eh)$:
above $b$ the strip has width at most $h^2$, and the
changed $r$ above $R$ have length $o(1)$ by the strict
witness argument of Proposition~\ref{prop:one-sided}.
Above $q_j(a+e)$ the first price is already at least $a+e$.
As before, new second sales from the first-price increase on
$r<R$ are safe since they replace a first singleton at $x>a$
and the reverse second price is at least $M_+\ge R$.

On $t>b$ with original $C_i<a+e+v$ and $k_i<a+e$, also raise
the bundle price by $(a+e-k_i)_+$. This only removes awards.
Here $k_i\ge a$ by the preceding implication. The extra cost
is $o(e)$ as $e\downarrow0$, by the absence of the atom
with $B_i<v'$ and bounded convergence after division by $e$.
For each $h$ choose $e$ so small that this cost is at most
$eh^2$. All new reverse singleton sales are now compatible:
a forward first singleton is excluded by construction and a
forward bundle by the new upgrade or by
$C_i\ge a+e+v$, using $H(t)\to a+U$ below $b$.
All changes use the usual simultaneous repair.

The reverse cut passes through every price in $(b-h,b)$,
and $S\ge b+R$, with reverse second price at least $R$.
Thus the gain divided by $eh$ has lower limit $(3b-2)vR$
by the same cut calculation as in Section~\ref{sec:asymwidth}.
On $t<b,r<R$ the cost divided by $eh$ tends to
$(3a-2)UR$. Since $R>0$ this contradicts the choice of $v$.
Taking $v'$ arbitrarily close to the strict lower endpoint
proves the stated positive-area assertion, using sum dominance.

Finally for some $v'<U$ and some $\sigma>0$ a positive measure
of such later menus have $t>b+\sigma$ and $B_i<v'$.
They give item one to every $x>a$, $y>v'$, forcing
$p(x,y)\ge b+\sigma$ there almost everywhere.
For any $v'<v''<U$, take $\lambda>0$ sufficiently small
that $H(t)>a+v''$ on the final plateau interval $b-\lambda<t<b$.
No forward purchase of item one is possible at $x<a$,
$y<v''$, $t>b-\lambda$, by the post-plateau implication
and $P_i\ge a$. Therefore
$p(x,y)\le\max(A,b-\lambda)$ there by \eqref{eq:asymallprice}.
These two estimates give the asserted jump.
\end{proof}
\subsubsection{The rightmost maximum of the first-price discrepancy}
\label{sec:maxgap29}
Assume discount and bundle dominance for a deterministic unrestricted
optimizer. Use the two notations $H_i,H_j$ of
Section~\ref{sec:nocross29}, in one fixed physical order.
Suppose
\[
 \Delta=\max_{A\le x<1}(q_j(x+)-x)>0,
 \qquad a=\text{rightmost maximizer},\qquad b=a+\Delta .
\]
These extrema exist by upper semicontinuity of the right-continuous
nondecreasing price, extending it at one by its left limit.
Call a first coordinate a strict witness coordinate if the hypotheses
on the positive-length section in Proposition~\ref{prop:nocross29}
hold. A uniform discount means the section can be chosen with
$P-k$ bounded below by a common strictly positive constant.

\begin{proposition}[The rightmost maximum of the first-price discrepancy]\label{prop:maxgap29}
Suppose $a>A$, $q_i(b)=a$ and $q_i(t)<a$ for every $t<b$.
It is impossible for almost every coordinate on a left neighborhood
of $b$ for $i$, and on a two-sided neighborhood of $a$ for $j$,
to be strict witness coordinates with uniform discount.
The statement also covers $b=1$.
\end{proposition}
\begin{proof}
Write $P,B,C,k$ for the forward prices and first upgrade at
$(t,r)$, and $p,D,S,k'$ for the reverse ones at $(x,y)$.
By the inverse relation, $q_j(a-)=b$, so $q_j$ is continuous
at $a$ and $q_i(t)\to a$ from below as $t\uparrow b$.
After shortening the intervals the barriers are nondecreasing
on regular coordinates. Indeed for two such coordinates in
increasing order, the upgrade of the later witness is strictly
below the earlier first price by the uniform discount and
small oscillation of the prices. Thus \eqref{eq:K29} forces
the later bundle price to be at least the earlier barrier.
Write
\[
 H_i(b-)=a+U,\qquad H_j(a-)=b+R.
\]
Here $0<U,R<A$ by the floor of Theorem~\ref{thm:floor29}
and the second-price bounds and uniform discount at the witnesses.
Proposition~\ref{prop:nocross29} gives $C\ge H_i(t)$
and $S\ge H_j(x)$ on the respective intervals, up to null sets.
In particular as $h\downarrow0$,
\[
 t>b-h,\ k<a\ \Longrightarrow\ C\ge a+U-o(1),
 \qquad x>a-h,\ k'<b\ \Longrightarrow\ S\ge b+R-o(1).
\]
For coordinates at or beyond $b,a$, respectively, the lower
bounds without error follow by applying \eqref{eq:K29} along
regular coordinates tending up to those endpoints.
In the second implication the upgrade restriction can be
dropped near $a$ by the two-sided witness hypothesis.

We first show $U\ge R+\Delta$. Suppose otherwise.
For $r<R$ bounded away from $R$, $t\uparrow b$, one has
$P=q_i(t)$ almost everywhere by \eqref{eq:asymallprice}:
a blocking reverse bundle at $x>q_i(t)$ would require
$k'<t<b$ and $S<t+r$. Near $x=a$ and for $D<A$,
\eqref{eq:K29} gives $k'\le q_j(x)$, hence
$D\ge R-o(1)$ as $x\to a$ from either side.
Elsewhere on $x\ge a+\eta$ for fixed $\eta>0$,
\[
          D<A\quad\Longrightarrow\quad
          D\ge x+y-q_j(x)\ge y-\Delta+\gamma_\eta
\]
with $\gamma_\eta>0$ by the rightmost choice of $a$ and
compactness. In all cases $D\ge1/2$ by Theorem~\ref{thm:min29}.
It follows that on $x>a-\delta$, $y>U-\delta$,
$D>r$ uniformly almost everywhere for some $\delta>0$
and all $r$ in a fixed small open interval just above
$\max(0,U-\Delta)$, below $R$. Indeed first fix a small
neighborhood of $a$ using $R>U-\Delta$, then use the
strict margin on its complement, and finally choose the
interval and $\delta$ small.

On this rectangle of $(t,r)$ we have
$C\ge t+r>H_i(t)$ with a fixed margin for $t$ near $b$.
Choose $v>U$ close enough to $U$ so that
$H_i(t)<P+v<t+r$. Add $(1,\beta)$ at $P+\beta v$.
Strict winners have $y>v$, $x+y>P+v$ and $x>P-e$ for
arbitrarily small $e$ by taking $\beta$ small.
The reverse first singleton is excluded by $H_i(t)$ near
$P$ from below and by $q_i(t)$ above $P$. A reverse bundle
requires $k'<t$ and was excluded above, with the same lower
bound for $x>P-e$. The reverse second singleton is excluded
by the bound on $D$. The strict gain of
Section~\ref{sec:lotterytest} is impossible. Thus $U\ge R+\Delta$.

Fix small $\epsilon>0$. For $t\uparrow b$, $r<R-\epsilon$,
we now have $C=H_i(t)$ almost everywhere. Indeed $P=q_i(t)$
as before, and $C>H_i(t)$ would allow the same lottery with
$H_i(t)<P+v<C$. For $x>P-e$, $y>v$ the simpler bound
$D\ge\min(A,y-\Delta)$ suffices for small $e$ and late $t$.
These slice tests can use countably many rational parameters.

Perform the rectangular exchange on
$J=(b-h,b)$, $I=(q_i(b-h),a)$ for small $h$.
Raise $P$ on $J$ to at least $a$. Any increase requires
$r\le R+o(1)$: for each fixed positive excess, reverse witnesses
at $x$ approaching $a$ from below have $x>P$, $k'<t$ by
the uniform margin, and $S<t+r$, a contradiction to capacity.
These witnesses have positive area by Fubini.
On $r\ge R-\epsilon$ raise $C$ by the same increment,
which only removes awards. Below this range a new second award
replaces a first singleton and has $x>P$, $y>C-a\ge U-o(1)$,
so $D\ge\min(A,y-\Delta)>r$. A reverse bundle was already
impossible against the old first singleton.

Simultaneously on $x\in I$, $0<y<U-\epsilon$ cut $p$ to
at most $b-h$. A new first singleton requires $t>b-h$.
The forward first price now excludes that item and a forward
bundle would require $k<x<a$, $C<x+y$, impossible by the
first barrier bound. The changes are feasible after repair.
On the same reverse strip $p\le b$ almost everywhere:
any pre-existing forward first purchase at $t>b$ is impossible
since $P\ge a$ there and the same bundle exclusion applies.
Use \eqref{eq:asymallprice} and $q_j(x)\le b$.
Thus $S-p\ge R-o(1)$ and $D\ge R-o(1)$ there.

Divide the net gain by the positive area of
$\{(x,t)\in I\times J:q_i(t)<x\}$.
Every pair in this set crosses the reverse cut for almost
every indicated $y$, by the inverse relation.
The gain is at least $(3b-2-o(1))(U-\epsilon)(R-o(1))$
by the singleton derivative bounds of Section~\ref{sec:asymwidth}.
The forward loss is at most
$(3a-2)(U+o(1))R+O(\epsilon)+o(1)$ since $P\ge q_i(t)$,
$C=H_i(t)$ below $R-\epsilon$ and the joint price increase
has bounded cost per unit on the remaining length
$\epsilon+o(1)$. Let $h\downarrow0$ then $\epsilon\downarrow0$.
The resulting inequality $(3b-2)UR\le(3a-2)UR$ is impossible.
\end{proof}

This excludes a maximum surrounded by the specified strictly
discounted witnesses, even when the reverse width is larger
than the minimum second price. It does not show that such
witnesses must exist at the rightmost maximum. A plateau,
an endpoint at $A$, and failure of the strict witness conditions
remain outside the argument.

\subsection{Proof audit and remaining questions}\label{sec:audit29}
\paragraph{Status.}
The earlier audits describe the state at the end of their respective
sections. Sections~\ref{sec:new29} to~\ref{sec:high29} resolve the common-switch question
under the original hypotheses. It gives a strict randomization
result under bidder symmetry. The general auction problem is open. No uniqueness hypothesis is used.

\begingroup\small\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}p{.31\linewidth}p{.63\linewidth}@{}}
\toprule
Assumptions in addition to a deterministic optimizer among lotteries&
Conclusion\\
\midrule
None &
The minimum monopoly threshold is below $2/3$
(Theorem~\ref{thm:threshold29}). The prices must differ between
bidders and violate at least one of the three comparisons in
Theorem~\ref{thm:asymproj}, each on positive area.\\
Price dominance, or just the three comparisons in Theorem~\ref{thm:asymproj} &
Impossible, by Theorem~\ref{thm:gone29}. The latter implication
uses deterministic optimality first, then optimality against
lotteries.\\
Equality of bidder menus &
Impossible by Theorems~\ref{thm:symmetricdominance} and
\ref{thm:gone29}. Theorem~\ref{thm:gap29} is stable to small
average violations.\\
Only the two high singleton comparisons &
Theorems~\ref{thm:nosum29} and~\ref{thm:half29} give the upgrade
and singleton floors. Theorem~\ref{thm:central29} gives a uniform
first-order comparison near the minimum bundle price.
If $m<M$, Proposition~\ref{prop:residual29} forces
a positive-area set with $S-p=L$ and $S<x+y$.\\
Discount alone &
The four monopoly thresholds coincide. The small-width contact of
Theorem~\ref{thm:noplateau29} forces a constant interval of the
opposing bundle floor by Proposition~\ref{prop:flat29}.\\
Discount and bundle dominance &
Theorem~\ref{thm:min29} raises the common singleton floor to $1/2$,
excluding that small-width case. Propositions~\ref{prop:asymatom29}
and~\ref{prop:maxgap29} give restrictions on plateaus and maximal
price discrepancies. They require the contacts specified there.\\
\bottomrule
\end{tabular}\endgroup

\paragraph{Reconstruction of the contradiction.}
Section~\ref{sec:how} states how the results of this annex were checked. The reading paid particular attention to the two-coordinate
smoothing, the diagonal comparison, the terminal barrier argument and
the transfer near the switch. The first point is to separate the two
uses of $q$. In Proposition~\ref{prop:nocross29} it is a first-item
threshold, equal to $t$ in the application. In the switch calculation
it is a terminal price for the second item. The full barrier $H_i(t)$
uses an essential supremum. The left limit $l$ is chosen for the
bidder with the smaller limit in a minimizing physical order.
This ensures both implications needed in \eqref{eq:wedgepre}.
The floor $g$ uses all four orientations.
Proposition~\ref{prop:cornercap} gives $Q\le T$ since its own
pairwise minimum is at least $g$, and $l<g$.

For $Q>l$, the cost of converting a fraction of the post-switch
menu to separate pricing is exactly the difference of the two
conditional revenues. One can verify it directly by multiplying
prices by the three sale areas
\[
 (1-P)(C-P),\qquad (1-B)(C-B),\qquad
 (1-C+B)(1-C+P)-(P+B-C)^2/2 .
\]
If $Q=l$, this comparison would say nothing. The direct two-sided
variation of Theorem~\ref{thm:diagonal29} is what excludes equality,
including an isolated equality of a left-continuous price schedule.
With $Q>l$ the cost comparison yields $g\le v<21/25$, so the
case $g=T$ also fails because $v<Q\le T$. When $g<T$, the
length $v_i$ is small in the very same physical order. The
argument in Proposition~\ref{prop:ramp29} is allowed to use either
bidder in that order since their near-minimum barriers occur together.
This gives the opposite strict bound.

\paragraph{Feasibility and limits.}
The changes in Theorem~\ref{thm:wedgetransfer} are compared after
averaging the menus. The individual displaced reverse first
slopes may exceed one. Their bounds $1-\epsilon\xi$ average to one,
and the proof compares the two actual expected marginals.
One cannot implement the auxiliary draws as if each draw were
already a feasible auction. After averaging and repair, assign
each good by a categorical draw among the two bidders and withholding
using those marginals. The proportional payment rule in
Section~\ref{sec:model} works with these actual assignments.
In particular a payment is zero when expected assigned value is
zero. Every support inequality is preserved for arbitrary reports,
including deviations across the new regions.

The reverse first-sale charge in the proof is restricted to
$|\xi|<a'<a$. Dropping this buffer would require a capacity
check outside the changed forward strip. The $m/d^2$ density
integrates to $1-m/b$, and the atom is needed. Keeping $b$
fixed when taking the first limit makes $Nm$ strictly positive.
The pre-switch price errors can therefore be made small compared
with the least retained $s$. The integral discarded from the two
ends is $2m\log N=o(M)$ at each fixed $N$, and
$b^2/M\to0$. These estimates do not require a convergence
rate of the one-sided prices. We take the outer parameter limits
only after these two limits. Top and right boundary integrals
in the revenue identity are retained, including the nonnegative
top contribution on the reverse side.

\paragraph{A failed extension to asymmetric prices.}
The bound $D\ge1/2$ on a reverse second singleton does not
exclude a reverse \emph{bundle} at a second value below $1/2$.
For example take $(t,r)=(.80,.48)$, $(x,y)=(.60,.54)$ and
forward and reverse price triples
\[
             (.75,.60,1.33),\qquad (.73,.60,1.20).
\]
They satisfy discount and bundle dominance. The first buyer
receives nothing, and the reverse bundle beats the first
singleton by $.01$. Replacing the first menu by separate
prices $.75,.50$ creates a conflict on the second good.
This extends to a truthful example with strict purchases on open
rectangles. Use the two constant menus on the corresponding
rival squares of radius $.001$ in maximum norm, and only the
empty option elsewhere. At their product the original purchases
are unchanged. Outside the product at most one buyer can buy.
Offer empty on zero-utility ties and use any fixed order on the
remaining ties. The canonical prices off the squares are $1,1,2$.
This example disproves the proposed feasibility shortcut.
It has no claim to optimality.

In particular one cannot deduce the strict witness hypotheses
in Proposition~\ref{prop:maxgap29} by declaring a separate
second price $1/2$ feasible whenever $r<1/2$. In the proofs
where a separate alternative is used one must have control of
\emph{both} kinds of competing purchases, for instance through
the later second-price witnesses in Section~\ref{sec:noplateau29}.
A further difficulty with the sum comparison is that an
$o(s)$ shortfall in Theorem~\ref{thm:central29} has no determined
sign at a fixed positive $s$. Even the elementary increasing
curve $s-s^2$ has the stipulated first-order behavior near zero.

\paragraph{Why an exact upgrade level matters.}
For the last conclusion in Section~\ref{sec:sum29}, the floor
increase at $D=L$ has first-order cancellation. The remaining
increase is bounded by a constant times $h$. Dividing by $h$
and passing to the limit is valid only after removing the set
where the reverse upgrade equals $L$ and the first price remains
strictly above both $A$ and $x$. At such a report with
$S<x+y$, the new first-price cap $x+y-L-h$ can remain strictly
above $p$. There is then no compensating first-price cut. This is
why concentration at exactly $L$ cannot be dismissed on grounds
of the continuous value distribution.

\paragraph{What a complete separation still needs.}
The remaining case would be excluded by showing that an
unrestricted optimizer with zero integrated variance must satisfy
the three hypotheses of Theorem~\ref{thm:asymproj}. That theorem
itself only needs optimality within the deterministic class.
The later arguments use stronger optimality against lotteries
and do not establish an unconditional extension of that theorem.
In particular the asymmetric conclusions in the two preceding
sections cannot be combined by discarding their separate
hypotheses. A useful next test would move the reverse bundle
boundary together with the proposed singleton change at an
asymmetric contact. The step requiring control is the expense
of excluding reverse bundles with small upgrade and a large
first price. The explicit unrestricted optimum would additionally
require an allocation, including its fractional region if any,
that matches a global revenue inequality. None of the local
comparisons certifies such an allocation.

\paragraph{Checks.}
The switches are excluded analytically. The program
\prog{code/step/check.py} independently computes the relevant
derivatives from sale regions, checks cubic identities using four
rational nodes per variable, and checks the exact sign margins.
The two proofs excluding $M=A$ use the previous integer score
field for a different purpose. They rule out a structural
endpoint. In the general proof the two-item maximum is taken
over whole feasible allocations. The second calculation in
\prog{code/step/audit_threshold.py} enumerates all nine allocations
without a bidder symmetry shortcut and uses the independent
survival integral in \prog{code/upper/stream-audit.py}.
Both calculations yielded the same fraction. The other proof excluding $M=A$, in \prog{code/step/edge_check.py}, has no second implementation. Using the cell
center only to decide whether to attempt a saving is harmless.
The saving itself uses convexity on the full cell. The checks
are exact arithmetic, with no linear programming tolerances. The
command \texttt{sh}~\prog{verify-step.sh}, run inside \prog{code/}, runs
\prog{step/check.py}, \prog{step/edge_check.py} and \prog{step/test_threshold.py}.
No formalization or Lean build of these results was made. These checks
are internal; they are not external peer review.

\paragraph{Earlier work.}
The table in Section~\ref{sec:lit} records the benchmark and the limits
on direct access. Earlier work determines the Bayesian optimum and a strict gap between
Bayesian and dominant-strategy revenue (Yin 2026; Atashbar 2026a), and
the optimal auction for shifted uniform values, under compulsory sale
and for two-point values (Okada and Mikami 2026; Liu, Liu and Wang
2026). None of it decides the questions of
Sections~\ref{sec:new29} to~\ref{sec:audit29} for the present model.
The new comparison concerns lotteries within dominant-strategy
mechanisms; the comparison of Bayesian and dominant-strategy revenue in
Butler (2026), Atashbar (2026a) and Yin (2026) cannot decide it.
\clearpage
\section{Reciprocal thresholds and unequal first prices}\label{ann:new}
\subsection{Reciprocal thresholds with unrestricted prices}
\label{sec:reciprocity33}
Suppose a deterministic auction is optimal even against lotteries.
Impose no price comparisons, symmetry or discounts.
Let $m$ be the global essential minimum of singleton prices,
or any smaller positive lower bound. Use $P,B,C$ for bidder $i$'s
prices at $(t,r)$ and $p,D,S$ for bidder $j$'s at $(x,y)$.
Put $\bar P=\max(P,C-B)$, $\bar p=\max(p,S-D)$,
the largest first-item thresholds as the second value varies.
Use zero for null essential suprema. Define
\[
 q_i(t)=\operatorname*{ess\,sup}_{p<t}x,\quad
 q_i^0(t)=\operatorname*{ess\,sup}_{\bar p<t,\ y<m}x,\quad
 D_i(z)=\operatorname*{ess\,sup}_{S<z}x .
\]

\begin{theorem}[Reciprocal thresholds]\label{thm:reciprocity33}
Almost everywhere on the whole square
$P_i(t,r)\le\max\{A,q_i(t),D_i(t+r)\}$.
On $r<m$,
\[
 \bar P_i(t,r)=\max\{A,q_i(t),D_i(t+r)\}.
\]
A premium on this strip requires $\bar P_i=q_i(t)>A$.
For almost every pair $t,x>A$,
\[
            q_i(t)<x\quad\Longleftrightarrow\quad
                    q_j^0(x)>t.
\]
\end{theorem}
\begin{proof}
A strict excess of $P$ above the maximum permits a small
first-price cut. New first singleton choices require $x$ above
the maximum. Neither $p<t$ nor $S<t+r$ holds there.
The cut is strictly profitable by the derivatives of
\eqref{eq:cutpremium}, also when starting at $C=P$ by integrating
just below $P$. Only the lower bound $1/3$ for the other price
is needed in the inactive cases of that calculation.

On $r<m$ the reverse buyer gets item one exactly on
$E=\{p<t\}\cup\{S<t+r\}$ off ties, since it cannot buy the
second singleton. Hence $\bar P\ge\max(q_i(t),D_i(t+r))$.
In a discounted menu $P<A$ permits a strictly profitable rise
at fixed $B,C$, since $C\ge\sqrt{2/3}$.
A new second award replaces an old first singleton and so
faces no competing bundle, and $r<m$ excludes a competing
second singleton. This proves the formula for discounted menus.

For a premium $s=C-P-B>0$, Proposition~\ref{prop:premium-contact}
gives reverse activity with both excesses above $s-\epsilon$
for each small $\epsilon>0$. The reverse purchase must be
a first singleton since the forward buyer is active there and
$r<m$. Thus $q_i(t)\ge P+s=\bar P$, proving equality.
If $\bar P\le A$, a small rise in $P$ at fixed $B,C$ is safe
by the same argument as before. The derivative
$(2-3P)(B+s)-3s^2/2$ is strictly positive since $A-P\ge s$.
All price tests use countably many rational increments on
measurable sets and simultaneous repair.

Since $D_i(t+r)\le q_i(t+r)$, at a continuity point $t$ of
$q_i$ with $q_i(t)<x$ and $x>A$ there is a positive area
of $u>t$, $0<r<m$ where $\bar P_i(u,r)<x$. This gives
$q_j^0(x)>t$. Conversely $q_j^0(x)>t$ gives a positive area
with $u>t$, $r<m$, $\bar P_i(u,r)<x$.
There $q_i(t)\le q_i(u)\le\bar P_i(u,r)$ almost everywhere
by the strip formula. The strip restriction matters. A positive
first singleton option can lose to a second singleton when both
second values are large.
\end{proof}

\subsubsection{Where the rival's bundle sets the threshold}
For $r<m$ write $z=t+r$ and
\[
 E=\{p<t\}\cup\{S<z\},\qquad F=\{S<z,\ S-p<r\}.
\]
These are the reverse first and second awards respectively,
up to ties. No sale is possible on $F\subset E$.

\begin{theorem}[Prices where the rival's bundle sets the threshold]\label{thm:contacts33}
On $r<m$ and $a=D_i(z)>\max(A,q_i(t))$, define
\[
 H=\lim_{n\to\infty}\operatorname*{ess\,sup}_{S<z,\ x>a-1/n}(x+y),
 \quad K=\operatorname*{ess\,sup}_{E,\ x+y>H}x,\quad
 Y=\operatorname*{ess\,sup}_{F}y.
\]
Almost everywhere, prices are the unique highest revenue
feasible candidate among
\[
 (a,\max(1/2,Y),a+\max(1/2,Y)),\qquad
 (a,\max\{Y,\min(A,H-K)\},H).
\]
In the second triple retain only legal strictly discounted prices.
Feasibility means avoiding first awards on $E$ and all sales
on $F$. If $H<a+1/2$, only the second triple is possible.
There the first and bundle prices depend only on the rival sum.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:reciprocity33} forces discount and $P=a$.
The formula for $H$ is unchanged if $S<z$ is replaced by
$E$, since $q_i(t)<a$. We have $H\ge a$ by the definition
of $a$. If $C>H$, add $(1,\beta)$ at $a+\beta v$ with
$H<a+v<C$. For small $\beta>0$ a strict winner has
$x>a-\beta$, $x+y>a+v$, so lies outside $E$ almost everywhere.
The strict gain of Section~\ref{sec:lotterytest} applies.
Hence $C\le H$. For strict discount, $C-B<a$ forces $C\ge H$,
since otherwise a positive area in $E$ with $C-B<x<a$
and $x+y>C$ would receive the bundle.

For separate prices, $a$ prevents every first conflict, and
the second price need only be at least $Y$. Maximizing the
quadratic gives the first triple. With strict discount,
$B\ge Y$ and $H-B\ge K$ are necessary. At fixed $a,H$
a small rise in $B<A$ is profitable if the second inequality
is slack. New first awards require $x>H-B_{\rm new}$
and $x+y>H$, so avoid $E$. No second awards are added.
A small cut of $B>A$ if $B>Y$ introduces only second
singleton awards at $y>Y$, again safe and profitable.
The derivative $(H-B)(2-3B)$ gives a strict gain on the cut
even if initially $H=B$. This proves the second formula.

If both candidates tie at the optimum, write $b_1,b_2$ for their second prices. Either candidate can then be used on these reports without loss, so the bound $C\le H$ proved above applies to both. Then $a+b_1\le H<a+b_2$, so
$b_1<b_2$, $b_1<A$, $b_2\le A$. In the equal mixture raise
the price of the plane pairing the first candidate's second
singleton and the other's bundle. This plane could never
strictly win on $E$. The strict area has sections
\[
       H-b_2<x<a,\qquad \max(b_1,H-x)<y<1.
\]
Every section has height greater than $1/3$. Three times
its area exceeds its top edge length, with no strict right
edge contact. At $a=1$ the separate menu has a tie with its
bundle there, so another maximizing plane remains on that
edge. The derivative is strictly positive as in
Proposition~\ref{prop:unique}. This contradicts optimality.
All candidates and restriction tests are measurable by section
integration. Countably many rational changes or the
conditional option test of Section~\ref{sec:contact} suffice.
\end{proof}
\subsubsection{The two bidders agree at the reserve unless a premium crosses it}
\label{sec:reserve33}
Keep the unrestricted price notation of
Theorem~\ref{thm:reciprocity33}. The first observation puts
an additional restriction on premiums near the reserve $A=2/3$.
\begin{lemma}[A cubic bound on premiums]\label{lem:cubic33}
Without any premium or dominance assumption, almost everywhere
on $r<m$ one has $P>16/25$. More precisely, on a premium
slice with $s=C-P-B>0$ there,
\[
                   A-P\le \frac{s^3}{3(B+s)^2}.
\]
\end{lemma}
\begin{proof}
Change the first singleton plane $x-P$ to
$x-P+\delta(y-B-s)$, with $\delta>0$ small. On $y<B+s$
this lowers the plane, while on $y>B+s$ the bundle beats it.
Thus no first award is added. The only new second awards
replace an old first purchase, against which a competing
bundle was impossible. Since $r<m$ the reverse buyer cannot
buy the second singleton either. Therefore this change is
feasible after repair. Put $a=B+s$. The old first singleton
cell has horizontal width $1-P-(y-B)_+$ at $0<y<a$.
Its only positive length contact with upper edges is on the
right. The derivative from the utility revenue identity is
\[
 \int_0^a (a-y)\big[3(1-P-(y-B)_+)-1\big]\,dy
       =\tfrac12[(2-3P)a^2-s^3]\le0 .
\]
This also holds for $a=1$, since the perturbation vanishes
on the top edge. As usual use dominated convergence and
rational changes on regular slices.

Discount gives $P\ge A$ on this strip. For $P<A$ the
product bound gives $B>1/2$ and $B\ge1/(3P)$.
Consequently $s\le 1-1/(3P)$ and $s\le1-P$.
If $P\le1/2$, then $s\le1/3$ and the cubic bound gives
$A-P\le s/3\le1/9$, impossible. For $1/2<P<A$, the bound
is at most $(1-P)^3/[3(3/2-P)^2]$, decreasing in $P$.
At $P=1/2$ it equals $1/24$, so $P\ge5/8$.
At $P=5/8$ it is strictly below $A-16/25$, as required.
\end{proof}

\begin{theorem}[The reserve without premiums at $A$]\label{thm:reserve33}
For a deterministic maximizer against all lotteries, fix a
physical good. Assume that for both bidders, almost everywhere,
a strictly positive premium $s=C-P-B$ never satisfies
$P\le A\le P+s$ for this good. In particular this hypothesis
holds with discount. No dominance assumption is needed.
Then both bidders satisfy
\[
    q_i(A)\le A,\qquad q_i(t)\ge A\quad(t>A).
\]
In particular $P_i(t,r)\ge A$ almost everywhere on $t>A$.
\end{theorem}
\begin{proof}
Suppose $q_i(t)>A$ on a positive-length subset of $0<t<A$.
On such a regular $t$ there is a positive area of reports
$(x,y)$ with $x>A$ and $p<t$. There $\bar p<A$ by the
assumption. Restrict to a positive area with $\bar p<c<A$
for some $c$. For almost every $(u,z)$ with $u>c$ one has
$P_i(u,z)\ge A$. Otherwise $\bar P_i(u,z)\le A$ by the
assumption, so both buyers obtain this good on a set of
positive measure. Hence $q_j(t)\le c<A$.

Use $0<r<\min(1/3,\sqrt{2/3}-A)$, where reverse buyers
can only take the first singleton. By
Theorem~\ref{thm:reciprocity33}, at such a report $(t,r)$
the two menus have prices
\[
           f:\ (A,B_f,C_f),\qquad
           g:\ (P,B_g,C_g),\qquad P>A .
\]
Indeed $f$ has $\bar P_j=A$ and cannot be premium.
For $g$ the largest threshold is $q_i(t)>A$, hence $P>A$
even in case of a premium. Also $B_f\le A$ by the pure
strip comparison in Section~\ref{sec:purestrip}.
Mix the original auction equally with its bidder relabeling,
which preserves optimality. For the fixed bidder the reverse
buyer paired with $f$ cannot receive the first good for $x>c$
since $q_j(t)\le c$. Neither reverse buyer can receive
anything on $y<m_0=7/20$, since both first prices there are at
least $A$ by Theorem~\ref{thm:reciprocity33} and the assumption. Here $m_0$
is an unconditional lower bound by Sections~\ref{sec:premium}
and~\ref{sec:onset}.

Expand $(f+g)/2$ as the maximum of all pairs of planes.
Replace the plane pairing the first singleton in $f$ with
empty in $g$ by
\[
           (x-A)/2+\delta(y-m_0)
\]
for small positive $\delta$. This preserves normalization,
convexity and the marginal bounds. Below $y=m_0$ there is
no reverse demand. Above that height the only new winner
can be the modified plane. It has first slope $1/2$ and
can win only for $x\ge A-2\delta>c$, so at least half
the first good is available. The second good is always
uncontested. Thus the averaged marginals are feasible.

The old plane had strict cell
\[
    A<x<P,\qquad 0<y<h(x)=\min\{C_f-A,B_g,C_g-x\}.
\]
The height is positive on the open interval since
$C_f>A$ and $C_g\ge P$. Also $h(x)\le B_f\le A$.
Here $A<2m_0$. The revenue identity
gives a lower bound for the gain derivative at zero of
\[
       3\int_A^P h(x)(m_0-h(x)/2)\,dx>0 .
\]
Indeed interior ties are negligible, the top edge cannot
lose utility, and the right edge keeps the old value or
higher since $x=1\ge P$ allows the first singleton in $g$
to substitute for empty. Dominated convergence applies
since the change in utility is at most $\delta$.
Use rational choices on regular slices and the simultaneous
repair to contradict optimality.

Left continuity now gives $q_i(A)\le A$ in each orientation.
This implies $P_j(x,y)\ge A$ on $x>A$ almost everywhere,
and for $x<A$ the pure strip has $P_j(x,y)=A$. The latter
gives $q_i(t)\ge A$ at all $t>A$.
\end{proof}
\subsubsection{How a low premium price extends to lower rival values}
\label{sec:propagate33}
Assume only deterministic optimality against lotteries and write
$m$ for the global singleton floor. Against $(x,y)$ write
$(p,b,S)$ for the three prices, in order $X,Y,XY$, with buyer
values $(t,r)$. The competing menu against $(t,r)$ has prices
$(P,D,C)$. Set
\[
 Q(y)=\operatorname{ess\,sup}_{D(t,r)<y} r,\qquad
 H(y,p)=\operatorname{ess\,sup}_{D(t,r)<y}
                           \big[r-(t-p)_+\big]
\]
with empty suprema zero.

\begin{proposition}[Low premium prices at lower rival values]\label{prop:propagate33}
At almost every $(x,y)$ with $x<m$ and $p<15/32$,
\[
 S=p+Q(y),\qquad b=H(y,p),\qquad
 p(x',y)\le p(x,y)\quad\text{for almost every }0<x'<x.
\]
In particular the other price satisfies
$0\le b(x,y)-b(x',y)\le p(x,y)-p(x',y)$ on these pairs.
\end{proposition}
\begin{proof}
By the discount bound in Section~\ref{sec:onset} write
$S=p+b+s$ with $s>0$, $b\ge1/(3p)>A$.
The opposite bidder cannot purchase the first singleton since $x<m$.
Where $D<y$ this bidder has a positive option and must obtain
the second item. The original menu must therefore satisfy
$r\le b+\min(s,(t-p)_+)$ almost everywhere there.
By Proposition~\ref{prop:premium-contact} there are positive-area
sets with $t>p+s-\eta$, $r>b+s-\eta$ and opposing positive
utility for each sufficiently small $\eta>0$. The opposite
bidder cannot have obtained a bundle against this sale, so $D<y$
there. This proves $Q(y)=b+s$.

Raising $p,S$ jointly by small $h$ has derivative
$1-2p+(3b-2)s+3s^2/2>0$. Only a second singleton replacing
a first singleton can create a conflict, so a positive-area
set must satisfy
\[
 D<y,\quad t>p,\quad r>b+(t-p-h)_+,\quad
                     r\le b+\min(s,t-p)
\]
for every sufficiently small positive rational $h$.
These witnesses give $H(y,p)=b$.

Take a regular earlier menu $(p',b',S')$ at $(x',y)$ with
$x'<x$ and suppose $p'>p$. On all the switch witnesses the
earlier menu cannot assign $Y$, so
\[
 r\le b'+(t-p')_+,\qquad S'\ge r+\min(t,p').
\]
Using $0<h<p'-p$, the strict lower bound on $r$ yields $b'>b$
and the second inequality gives $S'\ge p+b$.
Hence this menu can also be used at $(x,y)$. Indeed where
the original opposing bidder takes only $Y$, the earlier menu
already excludes $Y$ by $D<y$. Where that bidder gets the
bundle, the original menu must have been empty, so $t\le p$
and $r\le b$ and the earlier menu remains empty off ties.
Conversely the original menu may be used at $(x',y)$, since
the opposing buyer has no first singleton and lowering $x$
can only remove goods. Conditional optimality forces equality
of the two revenues.

At $(x,y)$ take the equal mixture and raise only the price of
the plane pairing the original second singleton with the earlier
empty choice. Its strict cell has positive area, since it contains
$0<t<\min(p,(b'-b)/3)$, $b<r<b+(b'-b)/3$ by $S'\ge b'$.
There is no opposing purchase on its strict cell. It has no
strict contact with the right edge since original second
sales require $t\le p+s<1$, and none on the top since
the earlier empty plane cannot win strictly at $r=1$.
The derivative of revenue is therefore three times its positive
area. This contradicts optimality. All the pair comparisons hold
for almost every $(x,x',y)$ by Fubini, fixing a source first
coordinate if there is a positive measure of violations, and
using rational price changes and the usual repair. Finally
$H(y,\cdot)$ is nondecreasing and $1$-Lipschitz when the
defining set is nonnull, giving the stated bound on $b$.
\end{proof}

\begin{corollary}[A revenue comparison for low-price menus]\label{cor:propagate33}
Fix such a regular low-price menu with $Q=Q(y)$. Put
\[
 V(w,h)=Q(1-Q)+1/4-(w-1/2)^2
 +(Q-h)(3Q-2)(w+(Q-h)/2)-3w(Q-h)^2/2-(Q-h)^3/2.
\]
Then for every $p<w\le1$ and
$\max\{H(y,w),Q+w-1\}\le h\le Q$,
\[
                    V(p,b)>V(w,h).
\]
In particular the comparison with separate prices $1/2,Q$ holds
even when the rival can take a bundle.
\end{corollary}
\begin{proof}
At the same $(x,y)$ use candidate prices $(w,h,w+Q)$. They obey
the canonical bounds, with nonnegative premium $Q-h$.
Where $D<y$, the second sale is prohibited, and
$r\le\min(Q,h+(t-w)_+)$ ensures this. If the rival gets a
bundle when $D<y$, or if it gets one elsewhere, $t\le p$
and $r\le b$ follow from the old menu being empty.
Since $h\ge H(y,w)\ge b$, the new menu remains empty there.
The payment is $V(w,h)$ by the premium computation of
Section~\ref{sec:purestrip}. The switch witnesses in
Proposition~\ref{prop:propagate33} force $h>b$ when $w>p$.
Equality of revenues is impossible by the same paired-plane
test at this one fixed rival report. This continuum of tests can
be made using countably many rational $w$ and rational
interpolation weights for the allowed interval of $h$.
Indeed $H$ is continuous in $w$ on each such slice, as are
the menu and paired-plane revenues at a fixed price increment.
Any strict improvement, including one after mixing a tying
candidate, persists under approximation.
\end{proof}

\paragraph{Exact end of a low-price interval.}
In the notation of Proposition~\ref{prop:propagate33}, define
\[
  Z=\min\left(m,
     \operatorname{ess\,inf}_{\{t>p\}\cup\{r>b\}}
                        [C(t,r)-\min(y,D(t,r))]\right).
\]
Then $x\le Z$, and for almost every $x<x'<m$ we have
$p(x',y)=p$ if $x'<Z$ and $p(x',y)>p$ if $x'>Z$.
Indeed, with first values below $m$ the opposing bundle is
purchased precisely when $x'>C-\min(y,D)$ off ties.
The low-price menu sells on exactly the indicated union,
so $Z$ is the last coordinate to which it can be copied,
since competing second singletons only disappear as $x'$ rises.
A smaller price at $x'$ contradicts propagation applied from
$x'$. Equal prices imply equal menus by the identities for
$b,S$. For $x'<Z$ a higher price contradicts the paired-plane
test, as the later menu is feasible at the earlier report too.
\subsubsection{Low prices, arbitrary premiums and the first change from monopoly}
\label{sec:lowatom33}
Throughout this subsection assume a deterministic optimum against
all lotteries. There are no price or symmetry assumptions.
Use $M$ and $D_X$ from Theorem~\ref{thm:threshold29}, $q=b_*=A+L$,
and the physical order in which a menu against $(x,y)$ has prices
$p,b,c$ and the customer has values $(t,r)$. Other menus of that
same bidder against $(u,w)$ have prices $P,B,C$. Let
\[
             d=431/1000,\qquad e=19/36,\qquad f_*=A+1/144.
\]

\begin{lemma}[Low prices and arbitrary premiums]\label{lem:lowatom33}
Almost everywhere, $p\le d$ implies $y\ge e$.
It is also impossible that in every bidder and item order
there is a positive area with $p\le d$, $x<7/20$ and $y<f_*$.
\end{lemma}
\begin{proof}
Whenever $p\le d$ the menu is a premium menu by
Section~\ref{sec:onset}, with $b\ge1/(3p)>A$.
Write $s=c-p-b>0$. Raising $p,c$ together has derivative
$1-2p+(3b-2)s+3s^2/2>0$.
As in the proof of Proposition~\ref{prop:symfloor},
the only possible new award is item two in a switch
from the first singleton to the second. Thus for every
sufficiently small rational increment $h>0$, on a positive area
of $(t,r)$ we must have
\[
        t>p,\quad r>b,\quad r-t\ge b-p-h,\quad D(t,r)<y,
\]
where $D$ is the second singleton price of the opposite bidder.
Indeed the opposite bidder cannot have taken a bundle against the
old sale. Without a conflict on positive area the improvement is
feasible. This is a countable family of tests with measurable
affected sets and the simultaneous repair, so applies almost
everywhere.

Take $a=e$ or $a=f_*$ and suppose the indicated low-price event
with $y<a$ has positive area in one orientation. Choose a regular
witness $(x,y)$ there. Whenever $D(t,r)<y$, the opposite bidder
with values $(u,w)$ satisfying
\[
              w>a,\qquad u<w+1/(3a)-a                         \tag{*}
\]
strictly prefers the second singleton to empty and the first
singleton, since its first price is at least $1/(3D)$.
It must receive good two. Consequently for almost every such
$(u,w)$ the menu $P,B,C$ cannot give good two to almost
any of these $(t,r)$. In particular
\[
       B\ge\min(r,r-t+P),\qquad C\ge\min(t+r,r+P).
\]
The first inequality on the switch witnesses as $h\downarrow0$
gives $B\ge 1/(3p)$. Indeed otherwise $P\ge1/(3B)>p$, which
contradicts that inequality for small $h$.
For $a=e$ the second inequality gives
$C\ge p+1/(3p)$ or $C-P\ge1/(3p)$, by monotonicity in the
witness coordinates and $t>p,r>b$.
Thus, using $1/(3d)>27/36$ and $d+1/(3d)>43/36$,
these menus never award good two off ties on
\[
                   r<27/36,\qquad t+r<43/36.
\]

For the second test take $a=f_*$ and require $x<7/20$ at the
chosen witness. By Proposition~\ref{prop:premium-contact},
for each $\eta>0$ on a positive area we have $t>p+s-\eta$,
$r>b+s-\eta$ and positive opposing utility. For small $\eta$
the opposing bidder cannot take a bundle against this sale,
and $x<7/20$ excludes its first singleton by the unconditional
bounds in Sections~\ref{sec:premium} and~\ref{sec:onset}. Hence again $D(t,r)<y$.
The second inequality above now implies
$C\ge p+b+2s$ or $C-P\ge b+s$.

In fact $p+b+2s\ge 5/4$. Otherwise $p+1/(3p)+2s<5/4$
implies $p>38/100$ and $s<23/1000$. The necessary test $T\le0$
in Section~\ref{sec:premium}, using $p+s<1/2$ and
$b<5/4-p-2s$, gives
\begin{align*}
 0\ge T&>(1/2-p)^2+(3p^2-7p/4)s+(6p-7/8)s^2+2s^3\\
       &\ge (69/1000)^2-(232/1000)s+(1405/1000)s^2>0.
\end{align*}
The last quadratic decreases on this interval and is positive
at $23/1000$. We have proved the stronger exclusion for $a=f_*$
on $r<27/36$, $t+r<45/36$.

\paragraph{Counting the exclusions.}
Use the score bound in Section~\ref{sec:forced} with
$N=36$, $D_0=10^8$, $S=10^{10}$.
In the order $(r,t,w,u)$ let cell indices be $i,j,k,l$.
Use $i<27$ and the following additional restrictions, all sufficient
for the exclusions just proved and for $(*)$ up to boundaries.
\[
\begin{array}{c|ccc|c}
a&i+j+2&k&l+1&\text{number of orientations}\\\hline
 e &\le43&\ge19&\le k+3&1\\
 f_* &\le45&\ge24&\le k-7&4
\end{array}
\]
For $a=f_*$ retain only the last three quarters of the $w$-cell
when $k=24$. Write $v=1$ for that restriction and $v=0$ otherwise.
If the rounded affine score endpoints in units $1/(2D_0)$ are
$\alpha,\beta$ and $\gamma,\zeta$, use
$(4\alpha,4\beta)$ and $(4\gamma+v(\zeta-\gamma),4\zeta)$
on the retained rectangle, in units $1/(8D_0)$.
The cost routine gives the upper-rounded maximum of both scores
and zero, and the same maximum with the first score deleted.
Subtract the second rounded cost and one unit from the first,
take the positive part and multiply by $4-v$. Summing gives
respectively
\[
         67458300865447875235520,\qquad
         16193209651359163229640 .
\]
These are per orientation with denominator $32D_0 S N^4$.
The four savings can be added when all four tests apply. Even
if both scores on one item are excluded, the sum of the two
individual deletion gains is at most the maximum with zero.
Each row with its indicated multiplicity therefore saves more
than $11/10000$ by the integer replay in \prog{code/new/low_atom.py}.
As a second check, the deletion gain at scores $z,w$ equals
$(z-w_+)_+$.
Jensen's inequality for this outer function and the trapezoid
upper bound for the rival positive part give, by a second bounding formula on the same score field,
numerators $13217701087456$ and $12596461888424$ over
$64D_0N^4$, with multiplicities included. Both still exceed
$11/10000$. The pointwise score bound of Section~\ref{sec:field}, from which these deductions are made, is below $0.877964$. This contradicts the deterministic lower example since $0.877964-0.0011<0.876908$. All witnesses use positive-area
sets, so Fubini suffices even if the price at an individual
report does not constrain any other slice.
\end{proof}

\begin{theorem}[Thresholds below $1/\sqrt3$]\label{thm:lowatom33}
If $M<1/\sqrt3$, all four active thresholds coincide with $M$.
The two conclusions of Proposition~\ref{prop:swap-onset}
hold at $M$, allowing arbitrary bundle premiums.
If also $M<d$, in at least one orientation all regular pure menus
for $M<t<M+\epsilon$ for some $\epsilon>0$ have the form
\[
          P=A,\qquad k>L,\qquad C=G(k),\qquad B=G(k)-k<A,
          \qquad k\longrightarrow L\quad(t\downarrow M).
\]
In this orientation every active opposing restriction on this
strip has $y\ge f_*$ up to null sets.
\end{theorem}
\begin{proof}
For this proof use $p,b,c$ as before and use $P,B,C$
for the opposite bidder's prices against $(t,r)$, with buyer
values $(x,y)$. We first check a price bound in every orientation.
\[
                 y<M \quad\Longrightarrow\quad p\ge1/\sqrt3 .
\]
If $p<1/\sqrt3$ in a discounted menu then $c>q$, since
otherwise the no-sale area is at most
$pq-p^2/2\le q/\sqrt3-1/6<1/3$.
Increasing $p$ slightly at fixed $b,c$ is profitable,
and any new second award replaces an old first singleton
by a bundle at $t+r>c$ and $r>c-A>L$. For a premium menu the
same price increase has positive derivative by the last calculation
of Section~\ref{sec:swap-onset} before the simultaneous fee test.
Any new second award there requires $t>p$, $r>b$,
hence $t+r>2/\sqrt3>q$ and $r>L$.
In either case the opposite bidder could not have held a bundle
against the old first sale, and cannot take the second singleton
by $y<M$ and the second active-set definition. The first demand
weakly shrinks. This proves the bound.

We detail the changes needed in the proof of
Proposition~\ref{prop:swap-onset} and its simultaneous fee test.
Below $M$ the pure menu is monopoly. Just above $M$ there is no
reverse pressure at $y<M$ by the price bound. Use the smoothing
there at $M$. Proposition~\ref{prop:mixjump} still gives $B\to A$
in relative measure because pure $B\le A$. Pure premiums have
$B\le7/12$ and occupy only $o(h)$ area. The paired singleton
with empty test applies on the remaining slices with $P>A$
since $y<L<M$. Thus $P\to A$ in relative measure as well.
The same ordering of pure revenues and compactness give one
limiting triple $(A,A,c_0)$, $q\le c_0\le2A$.
Suppose $c_0>q$.

If $M<d$ then all reverse pressure on sufficiently small strips
requires $y\ge e$ by Lemma~\ref{lem:lowatom33}. Since
$\mu(c_0)<51/100<e$, the tilt of the bundle paired with empty
in Section~\ref{sec:swap-onset} with $\mu(c_0)<a<e$ gives a
strict gain. This tilt uses the monopoly bundle only on $D_X$,
where the lower reverse evaluation cannot buy at $T_-<M$.
The other evaluation can buy only at $y\ge a$, as required.

For $M\ge d$ use the same tilt if $\mu(c_0)<M$.
Otherwise the thin simultaneous fee argument of that section
applies with $M$ in place of the global minimum $m$,
subject to one localization check. The fee region
\[
 M\le y<a,\qquad
 -\rho\le \min(A,c_0-y)-x\le 2\delta(a-y)+\rho
\]
is contained in $D_X$ for small $\delta,\rho$. In fact at the
center line either $x=A$ and $x+y\ge A+M>q$, or $x+y=c_0>q$
and $x\ge c_0-a>L$. Thus the first reverse price there is at
least $M$, and only its atom at $M$ enters the limiting cost.
Elsewhere no change is needed in the capacity check. On $D_X$
the lower evaluation is excluded, and off $D_X$ the old winning
pair is unchanged. The resulting inequality
\[
  3R(M)|K(c_0)|(a-\mu(c_0))\le(3M-1)(a-M)^2
\]
contradicts the calculation in that section since $M\ge d>q/2$.
This proves $c_0=q$. Separation of the active prices on the
sets with positive margin follows by choosing one sufficiently
close regular post menu as in Proposition~\ref{prop:swap-onset}.

If some threshold exceeds $M$, mix optimal relabelings as
in Theorem~\ref{thm:threshold29}. There are positive areas of
post menus arbitrarily close to monopoly mixed with monopoly
itself. Such post menus are discounted since the limiting discount
is strict. The singleton and $W_\delta$ tests in that theorem work
since neither reverse bidder puts first pressure at $y<M$.
They force $P=B=A$. The remaining tilt at post price $c>q$
works for $c$ close enough to $q$ since $\mu(c)\to q/2$,
and pressure requires $y\ge M$ when $M\ge d$, or $y\ge e$
when $M<d$. The monopoly component never faces pressure on
$D_X$. This gives the contradiction proving equality.

Finally let $M<d$. By separation, every active price
$p\downarrow M$ has either $x\le L+o(1)$ or $x+y\le q+o(1)$.
Since $y\ge e$ and $q-e<7/20$, all such reports
have $x<7/20$ sufficiently near $M$. By the second assertion of
Lemma~\ref{lem:lowatom33}, in at least one orientation
all active restrictions near $M$ require $y\ge f_*$.
Separation forces $x\le L+o(1)$ on these restrictions,
as $L+f_*>q$. Inactive points have $x\le A$.
On the pure strip $Q\le A$, so a premium is impossible and
$P=A$, $B\le A$, $k\ge L$ by Section~\ref{sec:purestrip}.

In fact the pure prices converge essentially to monopoly, since
the ordered conditional revenues converge essentially to the
monopoly revenue and this maximum is unique on the compact
space of deterministic prices. In particular $k\to L$.
The active restrictions, of positive area for every $t>M$,
have $x>L$, $y>A$ and $x+y>L+f_*>C$ near $M$.
Hence they force $k>L$, with none of these points satisfying
$x>k$. The inactive points with $x>k$ have $x+y\le q$.
Consequently $\Psi(k)\le q<G(k)$ and $C=G(k)$ as claimed.
\end{proof}

\subsubsection{A localized tilt below the first monopoly threshold}
\label{sec:localtilt33}
\begin{theorem}[A localized tilt below the threshold]\label{thm:localtilt33}
Without any price assumptions, every deterministic optimizer
among lotteries satisfies, in all four orientations,
\[
                 y<M\quad\Longrightarrow\quad p>16/25
                 \qquad\text{almost everywhere}.
\]
Consequently if $M<16/25$, all four thresholds coincide, and
the convergence and separation conclusions of
Proposition~\ref{prop:swap-onset} hold at $M$.
\end{theorem}
\begin{proof}
Use $q=b_*$, $p,b,c$ against $(x,y)$, and buyer coordinates
$(t,r)$. If $y<M$, a new second award replacing an old first
singleton is safe whenever $r>L$ and $t+r>q$.
There the other bidder's second price is at least $M$,
and a competing bundle was already impossible.

First take a discounted price $p\le16/25$. We show $c>q$.
Otherwise $b>A$ by the exclusion area bound, since
$(A,A,q)$ attains area $1/3$ and reducing its first price
strictly reduces that area. Use Theorem~\ref{thm:class}
with $b$ as the larger price, $k=c-p$, $\delta=b-A$.
The discount exceeds $3\delta/2$, since
$1-b/2+p-c\ge1-3q/2+1/3>0$.
We would need $G(c-p)-c\le 3\delta^2/16\le3L^2/16$.
But $G(c-p)-c$ decreases in $c$ in this range, and
$G(q-16/25)-q>3L^2/16$ by substitution.
Thus $c>q$. Raising $p$ slightly introduces only safe second
awards by the initial observation, with a strict profit.

For $s=c-p-b>0$ and still $p\le16/25$, a rise of $p$ is again safe, since
$t>p,r>b$ on new second sales and $pb\ge1/3$. Hence
$(2-3p)(b+s)-3s^2/2\le0$. This requires $p\ge1/\sqrt3$.
With $b$ replaced by $1/(3p)$ this concave quadratic is
positive at zero and equals $(1-3p^2)(4-3p)/(6p)$ at $1-p$.
Thus $d=q-p\in(L,.29)$ and $d<b$.

Write $a=b+s$. Replace the first singleton plane by the
maximum of two planes
\[
        t-p-\epsilon(a-d),\qquad t-p+\epsilon(r-a)
\]
for small $\epsilon>0$. Above $a$ the old bundle dominates
both. Below, first demand can only shrink. A newly assigned
second good requires $r>d$ if on the tilted row, and $r>b$
on a switch to a second singleton or bundle, since a bundle
requires $r\ge a-O(\epsilon)$. Thus $t>p$ and $t+r>q$.
This proves feasibility and explains the use of the flat piece.

The first singleton cell has width $1-p-(r-b)_+$ below
$a$. Its right edge has unit density there. The loss of utility
on the top edge is zero, including $a=1$. By bounded convergence
and the revenue identity,
\[
 0\ge \int_0^a (a-\max(r,d))
       [2-3p-3(r-b)_+]\,dr
   =\tfrac12[(2-3p)(a^2-d^2)-s^3].
\]
All these improvements may be tested with countably many
positive increments and simultaneous repair. The ratio
$s^3/((b+s)^2-d^2)$ increases with $s$ since $b>d$.
At $s=1-p$ the denominator is greater than
$.88^2-.29^2>.69$, using $b\ge1/(3p)$.
Hence $A-p\le(1-p)^3/(3\cdot .69)$. First $1-p<.423$
gives $p>.629$. Substituting $1-p<.371$ gives $p>.64$,
a contradiction.

For the last assertion only $1/\sqrt3\le M<16/25$ needs
proof, by Theorem~\ref{thm:lowatom33}. For $t$ immediately
above $M$ all reverse first pressure is now at $y\ge M$.
The singleton paired with empty in
Proposition~\ref{prop:swap-onset} excludes a limiting $P>A$
because its cell is below $y=L$. The bundle paired with empty
then excludes a limiting $C>q$ since $\mu(C)<.51<M$.
Precisely, use the same relative convergence argument and the
absence of post premiums except on $o(h)$ area as in
Section~\ref{sec:lowatom33}. The same relabeling argument
there gives equality of the thresholds.
\end{proof}
\subsubsection{A common threshold without any price hypotheses}
\label{sec:certificate33}
\begin{theorem}[A common first change from monopoly pricing]\label{thm:unconditional33}
Suppose a deterministic auction maximizes revenue among all
measurable randomized mechanisms of Theorem~\ref{thm:main}.
Without symmetry, discounts or price dominance,
\[
 M_{1X}=M_{1Y}=M_{2X}=M_{2Y}=M<23/36 .
\]
In every order, with $R(t)=\min(1/3,\sqrt{2/3}-t)$,
the menu on $0<t<M$, $0<r<R(t)$ is the monopoly triple
$(A,A,b_*)$ almost everywhere. Just above $M$, on
$M<t<M+h$, $0<r<R(t)$, the area outside any fixed
neighborhood of this triple is $o(h)$ as $h\downarrow0$.
For each $e>0$ the reverse first price has essential infimum
strictly greater than $M$ on
\[
       \{x>A+e\}\cup\{x>L+e,\ x+y>b_*+e\}.
\]
\end{theorem}
\begin{proof}
It suffices by Theorem~\ref{thm:localtilt33} and
Section~\ref{sec:swap-onset} to exclude $M\ge23/36$,
since $23/36<16/25$. For the monopoly statement below $M$,
the reverse buyer cannot buy a bundle or the second singleton
and can buy the first only off $D_X$. Uniqueness for the single
buyer then applies.

Suppose $M\ge23/36$. Work with the continuum field of
Section~\ref{sec:field} and its original $n=36$ intervals per
coordinate. Write $i,j,k,l$ for the zero-based indices of
$(x,y,t,r)$, the first two values being those of the buyer
under consideration. Cell boundaries may be ignored in the
integral. The first singleton alone is impossible if
\begin{align*}
 &i<23\quad\text{and}\quad
      \bigl(l<23\ \text{or}\ (k\ge8,\ k+l\ge32)\bigr),
        \\
 &\text{or}\quad k<23,\ l<23,\ k+l\le27
               \quad\text{and}\quad (i<24\ \text{or}\ j\ge8).
\end{align*}
In the first line $l<23$ invokes the localized tilt.
The alternative places the rival report in $D_X$, using
$L<8/36$ and $b_*<32/36$. In the second line
$t+r<29/36<\sqrt{2/3}$ precludes the reverse bundle by
the exclusion area bound. Both rival singleton values lie below
$M$. Thus each reverse singleton is impossible on the demand
set of the same item under the monopoly rule. Replacing the
whole conditional menu with that rule is feasible up to the
usual repair. Uniqueness in Section~\ref{sec:lowmenus} forces
the monopoly menu, whose first singleton requires $x>A$ and
$y<L$. Finally the buyer's own bundle is impossible when
$i+j\le27$ by the same exclusion area bound.

Use the stream in \prog{code/new/newfield.z} with exactly the
antisymmetric encoding, outward rounding and coordinate ironing
of Section~\ref{sec:field}. Let $z_{ijkl}$ be the signed
integer in \prog{code/new/prices.z}, in row-major order with $l$
fastest, using zlib and little-endian 32-bit integers.
After ironing, add $z_{ijkl}/10^8$ to the first score and
$z_{jilk}/10^8$ to the second. Use the same rule with the buyer
indices exchanged for the other bidder.
The checks are
\[
 z_{ijkl}\ge0\ \text{unless the first singleton was excluded},
 \qquad z_{ijkl}+z_{jilk}\ge0\quad(i+j\ge28).
\]
Thus, for each possible deterministic purchase, the sum of
the score corrections on the purchased items is nonnegative.
This is where the deterministic hypothesis enters. Maximizing
the corrected scores separately subject to item capacities
therefore still gives an upper bound. The scores are affine
on the coordinate intervals after ironing. The endpoint
integration of Section~\ref{sec:field}, with $D_0=10^8$ and
$S_0=10^{10}$, gives the bound
\[
 \frac{1471794429624923374898178}
      {1679616000000000000000000}
   <\frac{876908}{10^6},
\]
contradicting the feasible auction of Section~\ref{sec:lower}.
This number bounds only the hypothesized candidate class.
It is not a new upper bound on the original auction problem.

The short verifier \prog{code/new/check.py} tests every sign, and that the integer total is below $0.876908$ times its denominator, using buyer exchange symmetry; \prog{code/new/audit.py} and \prog{code/new/check2.py} assert the exact total. The
ordered-cell check \prog{code/new/audit.py} uses a second
implementation of the field. Finally \prog{code/new/check2.py}
independently reconstructs the triangular stream indices, rational
base coefficients and piecewise quadratic integral using the
midpoint and endpoints. These checks require no optimizer.
\end{proof}
\subsubsection{The menus just after the common threshold}
\label{sec:rate33}
Write $q=A+L$, $G(k)=5/6+3k^2/4$ and use the orientation of
Section~\ref{sec:purestrip}. Impose no price assumptions.
\begin{theorem}[Prices just above the threshold]\label{thm:rate33}
At a deterministic maximizer among lotteries there are constants
$\eta,K>0$ such that for each orientation and almost every
$M<t<M+\eta$ the menu is independent of $0<r<R(t)$ up to null sets.
Its prices satisfy
\begin{align*}
 &P=A,\qquad L<k=C-B,\qquad B\le A,\\
 &C=\max\{G(k),\Psi_t(k)\},\quad
 \Psi_t(k)=\operatorname*{ess\,sup}_{p(x,y)<t,\ x>k}(x+y),\\
 &0<C-q\le k-L\le K\sqrt{t-M}.
\end{align*}
Here $p$ is the opposite first price. In particular for some
$\gamma>0$ we have the global restriction
\[
 p(x,y)\ge M+\gamma\min\{x-L,x+y-q\}^2
 \qquad\text{a.e. on } x>L,\ x+y>q .
\]
\end{theorem}
\begin{proof}
Choose $a$ strictly between $q/2$ and $431/1000$.
There is a uniform right neighborhood of $M$ in which
$p<t$ forces $y\ge a$ almost everywhere. Indeed for
$M\ge431/1000$ use Theorems~\ref{thm:unconditional33}
and~\ref{thm:localtilt33}, taking $t<16/25$.
For $M<431/1000$ take $t<431/1000$ and use
Lemma~\ref{lem:lowatom33}. For $x>A$, $y\ge a$ the two
strict inequalities $x>L$, $x+y>q$ have fixed positive margins.
By Theorem~\ref{thm:unconditional33}, on a possibly smaller
right neighborhood $p<t$ therefore implies $x\le A$.
Section~\ref{sec:purestrip} and Theorem~\ref{thm:reciprocity33}
give discount, $P=A$, $B\le A$, $k\ge L$ and the asserted
formula for $C$. At $k=L$ these require $C=q$ and $B=A$, since $q=G(L)\le C=B+L\le A+L=q$,
which is infeasible since $t>M$ and $p<t$ on a positive
area of $D_X$. Consequently $C\ge G(k)>q$.

The forbidden set $\{p<t\}$ is independent of $r$ on this
strip and nested as $t$ increases. Thus conditional revenue
$V(t)$ is independent of $r$ and nonincreasing up to null
sets, by the copying argument in Section~\ref{sec:swap-onset}.
Proposition~\ref{prop:unique} and the regular-pair argument
in Section~\ref{sec:pressurejump} give independence of the
prices from $r$ as well. Only the common first price, discount
and the same forbidden set at fixed $t$ are needed here.
Theorem~\ref{thm:unconditional33} and the order of $V$ give
essential convergence of $V$ to monopoly revenue as $t\downarrow M$.
By compactness and monopoly uniqueness, the prices converge
essentially to $(A,A,q)$.

\paragraph{The cost of moving the bundle price.}
We prove, for $h$ sufficiently small,
\[
             \int_M^{M+h} (C(t)-q)^2\,dt=O(h^2).
\]
Use the simultaneous smoothing of Proposition~\ref{prop:mixjump}
at $M$, with $\epsilon=h/(1-M)$ and a fixed positive-length
compact interval of second coordinates inside $(0,R(M))$.
Its total cost is $O(h^2)$. Write $s=T_+$ on the crossing strip
$M<s<M+h$. The mean menu is $(f+g)/2$ with $f$ monopoly
and $g$ priced at $(A,B,C)$ from the strip at $s$. Put $z=C-q$.
In the sixteen-plane representation subtract $\delta(A-a)$
from all pairs using the bundle of $f$, adding back
$\delta(y-a)$ only in the pair with empty in $g$.
This change is feasible for $0<\delta<1/2$ as in
Section~\ref{sec:swap-onset}. Indeed its exceptional plane
is no higher than the old maximum even for $y>A$, where
the second singleton in $g$ dominates the increment.
Off the old $f$-bundle region an unchanged winner remains.
On that region the lower evaluation creates no first pressure.
At any upper pressure $y\ge a$, the maximizing $g$ choice has
no first good and can still replace any $g$ choice with the
first good in the same pair. No second good is contested.

The right derivative in $\delta$ from the common subtraction
is zero by the monopoly bundle area identity. The remaining
term has no upper-edge contact. It contributes
\[
       3\int_{\{x<A,\ y<B,\ q<x+y<C\}}(a-y)\,dx\,dy .
\]
Dividing by $z$ gives the strictly positive limit
$3(A-L)(a-q/2)$, by integration in $x+y,y$ and $B\to A$.
In particular the derivative is at least $c z$ for some $c>0$.

Here the gain can be made uniform to second order. At the two
upper edges the integral of the perturbed maximum is at least
its affine first-order lower bound by convexity in $\delta$.
For the area term, each winning pair using the $f$ bundle
beats all pairs with the same slope but a different intercept
by at least $z/2$ for sufficiently small $h$. In fact exchanging
the two components in the bundle--empty, bundle--first and
bundle--second pairs gives gaps $z/2,z/2,(z+A-B)/2$, respectively.
The other pairs of slope $(1/2,1/2)$ have gaps bounded away
from zero. There is no second pair of slope $(1,1)$.
Thus for $\delta<z/8$ such parallel competitors cannot overtake.
Every nonparallel pair has an initial slope difference of at
least $1/2$ in some coordinate. The union of strips where
these differences in utility are within $2\delta$ has area
$O(\delta)$ by slicing. The utility error is at most
$2\delta$ there. Hence the gain is at least
$c z\delta-C_0\delta^2$ with a fixed finite $C_0$.
Taking $\delta$ a fixed sufficiently small multiple of $z$
and integrating over the crossing strip proves the bound,
since $ds/dt=1-\epsilon$ and the initial smoothing costs
$O(h^2)$. The inequalities hold before repair off ties,
and the changes depend measurably on the selected prices.

\paragraph{From the integral to a pointwise estimate.}
Proposition~\ref{prop:mixjump} gives the same integral bound
for $(A-B)^2$. At fixed $P=A$ the gradient of revenue at
$(B,C)=(A,q)$ is zero and its Hessian there is
$\operatorname{diag}(-3L,-2+3L)$, by the two derivatives in
Section~\ref{sec:purestrip}. Hence $V(M-)-V(t)$ is bounded
above and below by positive multiples of
$(A-B)^2+(C-q)^2$ on a sufficiently short strip. This revenue
loss is nondecreasing. Its integral from $M$ to $M+2h$
is $O(h^2)$, so its value at $M+h$ is $O(h)$ at regular
points. This proves the estimate for $k-L$.

Finally on $p<t$ we must have $x\le k$ or $x+y\le C$
almost everywhere, since otherwise both buyers require the
first good. Take a countable dense set of regular $t$
in this strip. The case $p<M$ on this region is null by definition of $M$. On $M\le p<M+\eta$, sending $t$ down to
$p$ gives the last assertion with $\gamma=K^{-2}$.
On $p\ge M+\eta$ it suffices to take $\gamma\le\eta$,
since $x-L\le1$. Taking the smaller constant proves the claim.
\end{proof}

\subsubsection{Comparing the four menus after the threshold}
\label{sec:compare33}
\begin{proposition}[Comparing the four menus after the threshold]\label{prop:compare33}
Use the strip of Theorem~\ref{thm:rate33}, shortening it if
necessary. At a common regular $t$ compare any two of the
four orientations, writing $f,g$ for their utilities and using
subscripts for the corresponding prices. One has
\[
 3k_f(B_f-B_g)\le 2(C_f-G(k_f)).
\]
There is a constant $K_1$ such that if $C_f=G(k_f)$ then
\[
      |C_g-C_f|+|k_g-k_f|\le K_1(B_g-B_f).
\]
In particular every orientation with $C=G(k)$ has the
smallest second price. All attaining that price then have
identical menus. If $M<431/1000$, at least one such
orientation exists throughout this strip up to null sets.
\end{proposition}
\begin{proof}
Mix the two optimally relabeled auctions with equal weights.
On the strip the opponent can only receive the first item.
In each component first pressure is possible only at $y\ge a$,
where $q/2<a<431/1000$ as in the proof above.
Take the change of Proposition~\ref{prop:mixjump} with
$f_0=\max(0,x-A,y-B_f)$ and $g_0=\max(0,x-A)$, namely
\[
  \max\{(f+g)/2-\delta,\ (f_0+g_0)/2,\ (x-A+g)/2\}.
\]
The middle branch never adds a first item because $x>A$ already
suffices in both menus. The last branch can be active only
when $y\le C_f-A+2\delta<a$ for sufficiently small $\delta$.
Thus the change is feasible.

In the limit the utility deficit per unit is one on the
$f$-bundle region and also on $x<k_f,\ y>B_g$, two disjoint
regions up to null sets. On the top edge it is at most one
and on the right edge it vanishes below $C_f-A$. Thus the
revenue derivative is at least
\[
 F_C(f)+k_f(2-3B_g)
       =2(G(k_f)-C_f)+3k_f(B_f-B_g).
\]
Here $F_C(f)$ uses the bundle area, its right contact length
$1-C_f+A$ and top contact length $1-k_f$.
Optimality proves the first inequality.

For the second claim suppose $C_f=G(k_f)$ and put
$e=B_g-B_f\ge0$. Make a different change in the sixteen
pairs. Subtract $\delta(B_g-a)$ in all pairs giving the
second item in $f$. Add back $\delta(y-a)$ in the subset
giving no second item in $g$. The slopes remain admissible
for $0<\delta<1/2$, and zero is still available. At $y<a$
there is no first pressure. At $y\ge a$ and $x<A$,
a choice in $f$ without the second item can still beat
one with it whenever it previously did. Indeed at $y\le B_g$
all changes on its second-item choices are nonpositive,
and at $y>B_g$ the old $f$ buyer already took the second
item since $B_f\le B_g$. The comparison between its bundle
and second singleton never changes with the $g$ choice fixed.
For $g$, choices without the second item only become more
attractive relative to choices with it, at fixed $f$ choice.
Since $x<A$ excludes the first singleton in both menus,
neither component can newly give the first item. At $x>A$
both already gave it. This proves feasibility after repair.

The common subtraction has zero revenue derivative since
$F_C(f)+F_B(f)=0$. Define $b_i(x)=\min(B_i,C_i-x)$
on $0<x<A$, for $i=f,g$. On $x>A$ the two second
thresholds are constant and $3(1-A)=1$ cancels the right
edge exactly. There is no extra tilt on the top. Hence
\[
  0\ge \int_0^A {\bf1}_{b_f(x)<b_g(x)}
                      \int_{b_f(x)}^{b_g(x)}(a-y)\,dy\,dx .
\]
All tests use bounded convergence and may use countably many
rational increments on the common strip.

Suppose $C_g>C_f$. Replace $B_g$ by $B_f$ in the displayed
integral only. Its value changes by at most $Ae$, since the
integrand is bounded by one in absolute value. The modified
integral is exactly
\[
 \int_{C_f}^{C_g} \int_{s-A}^{B_f}(a-y)\,dy\,ds .
\]
Indeed the region is $x<A,\ y<B_f,\ C_f<x+y<C_g$ up to ties.
The inner integral tends uniformly to $(A-L)(a-q/2)>0$
at the threshold. Thus $C_g-C_f$ is bounded by a fixed
multiple of $e$. If $C_g\le C_f$, then
$G(k_g)\le C_g\le G(k_f)$ so $k_g\le k_f$, and
$C_f-C_g\le G(k_f)-G(k_g)\le(k_f-k_g)/2$ after shortening
the strip since $G'(L)<1/2$. But $k_f-k_g=C_f-C_g+e$.
This proves the second estimate in both cases using
$k_i=C_i-B_i$. For the last assertion use
Theorem~\ref{thm:lowatom33}.
\end{proof}

\subsection{The two schedules without bundle dominance}
\label{sec:combined33}
\subsubsection{Which premium menus can remain?}
\label{sec:minus33}
Here and through the results on the two inverse schedules, keep
only the two high singleton comparisons of Theorem~\ref{thm:nosum29}
at a deterministic maximizer among all lotteries, for both bidders.
Write $(P,B,C)$ at $(t,r)$, $(p,D,S)$ in reverse at $(x,y)$,
$k=C-B$, $u=S-p$. Continue to use $A=2/3$,
$L=(2-\sqrt2)/3$, $b_*=A+L$. All assertions on prices
are almost everywhere. We use regular conditional menus and the
simultaneous repair of Section~\ref{sec:rule}. A strict profit on
positive measure from any of the local changes below gives a
contradiction by countable tests, as in Section~\ref{sec:contact}.

\begin{lemma}[Which premium menus remain]\label{lem:highpremium33}
Any premium $s=C-P-B>0$ requires
\[
       t,r\le A,\qquad P,B<A,\qquad t,r,P,B\ge M .
\]
In particular every slice with a singleton price at least $A$ is
discounted. Moreover $\max(A,P)$ is nondecreasing in both rival
coordinates, up to a choice of version.
\end{lemma}
\begin{proof}
Suppose $P\ge A$, so $P\ge t$. On $x>P$ the reverse
first price satisfies $p\ge x>t$. On the positive-excess
witnesses of Proposition~\ref{prop:premium-contact}, the
reverse buyer must therefore buy the second singleton, since a
bundle is impossible against a positive purchase. This requires
$y\le A$, since $y>A$ would imply $D\ge y>B\ge r$
if $r>A$, and $D\ge y>r$ otherwise. Thus $B+s\le A$.
Raise $B$ slightly at fixed $P,C$. The only new awards
can be first goods replacing a second singleton by a first
singleton or a bundle. These require $x>P$ off ties, and the
conflicting reverse first singleton was excluded above. The
revenue derivative $(2-3B)(P+s)-3s^2/2$ is strictly positive,
a contradiction. This proves both strict price bounds by exchange
of goods and hence also $t,r\le A$.

Suppose $r<M$. On the same positive-excess witnesses,
$x,y>1/2$ puts the buyer in both monopoly demand sets,
so $D\ge M$ by Theorem~\ref{thm:commonlow29}.
Only a reverse first singleton can be active, requiring
$x\le A$ and hence $P+s\le A$. Raising $P$ slightly can
only introduce second awards at $y>B$, $x>P$, excluding
that reverse second singleton. The derivative just used
with the goods exchanged is positive. The same argument
applies to $t$. In particular $t,r\ge M\ge1/2$ places the
rival report in both monopoly demand sets up to null sets,
so $P,B\ge M$ as well.

Finally, on $x>A$ the reverse
menu is discounted, since $p\ge x>A$. Thus
\[
 \max(A,P)=\max\big(A,t,
      \operatorname*{ess\,sup}\{x>A:S<t+r,\ S-D<t\}\big).
\]
If $P>A$, the forward menu is discounted and $x>P$ suffices
for a first award. If $P\le A$, then for $x>A$ we must
also exclude a reverse bundle since the forward buyer is
active. This proves the lower bound. A strict excess would
allow a profitable cut of the first price above the bound.
Only new first singletons are possible. They require $x>A$,
$p\ge x>t$, and the other two inequalities for a reverse
bundle fail jointly. The derivative on the discounted side
is strictly negative for $P>A$ by the upgrade floor.
If the cut crosses to a premium the same strict sign follows
from \eqref{eq:cutpremium}. The right side is nondecreasing.
\end{proof}
\subsubsection{A bound on the bundle price at each first price}
\label{sec:sum33}
Assume only the high singleton comparisons of
Theorem~\ref{thm:nosum29} for a deterministic maximizer against
all lotteries. Fix the physical order. For $A<t<1$ let
$(t,b_i(t),c_i(t))$ be the pure prices of bidder $i$ against
$(t,r)$, $0<r<L$, as in Section~\ref{sec:purelow29}. Put
\[
 H_i(t)=\lim_{n\to\infty}\operatorname*{ess\,sup}
  \{v+w:t-1/n<v<t,\ P_j(v,w)<t\},
 \qquad h_i(t)=\min(t+1/2,H_i(t)),
\]
with null supremum zero. In this subsection $H_i$ denotes
the barrier in Section~\ref{sec:lotterytest}.

\begin{proposition}[A bound on the bundle price at each first price]\label{prop:barrier33}
The function $h_i$ has a nondecreasing version, with
$t+L\le h_i(t)\le t+1/2$.
For almost every rival report $(x,y)$, write
$(p,D,S)$ for bidder $j$'s prices. If $p>A$, then
\[
                            S\ge h_j(p-).
\]
In particular, if $p>A$ and $S=p+L$, the pure prices
of $j$ approach $(p,A,p+L)$ essentially from the left.
\end{proposition}
\begin{proof}
First $H_i(t)\ge c_i(t)$, with equality for strict discount,
almost everywhere. Indeed the lottery test of
Section~\ref{sec:lotterytest} works on $r<L$.
A winning report $(v,w)$ with $v>t-e>A$ cannot face
a reverse bundle since the rival's second coordinate is
below the upgrade floor $L$, nor a reverse second singleton.
The first singleton is excluded by high singleton dominance
for $v>t$ and by the defining barrier below $t$ in a violation.
For equality at a strict discount use the original pure
bundle demand on $c_i(t)-b_i(t)<v<t$, $v+w>c_i(t)$.
Thus
\[
 h_i(t)=\min(t+1/2,c_i(t))
\]
since a separate pure menu has second price $1/2$.

For a regular menu of $i$ against $(a,r)$ with $a>A$,
prices $(P,B,C)$ and $A<t\le a$, one necessarily has either
$C-B\ge t$ or $C\ge H_i(t)$. Otherwise a positive area of
buyers with $P_j(v,w)<t$, $C-B<v<t$ and $v+w>C$
would receive the bundle since $v<P$, a contradiction.
This holds for all such $t$ at once by using the
almost-everywhere compatibility of the fixed menu with the
other bidder. Since $B\ge1/2$, this proves $C\ge h_i(t)$.
Applying the result to the pure strip at $a$ gives the asserted
monotonicity on a full measure set. Use its right-continuous
version, keeping only regular points of agreement.
The bound $t+L\le h_i(t)$ follows from Theorem~\ref{thm:nosum29}.

We prove the assertion for $j$ at $p>A$. The preceding
argument suffices if $x\ge p$. Suppose instead
$p>\max(A,x)$ and $S<h_j(p-)$. Choose numbers
\[
        \max(A,x,S-1/2)<d_0<d<p,\qquad h_j(d_0)>S
\]
with $d$ rational and $d_0$ regular. As in the proof of
\eqref{eq:capactual29}, cutting $p$ to $d$ requires
positive-area witnesses $(a,r)$ with
\[
     a>d,\quad C_i(a,r)<H<x+y,\quad
               C_i(a,r)-B_i(a,r)<x
\]
for some fixed $H$. In particular $x+y>d+L$,
and in fact $x+y\ge p+L$ by \eqref{eq:caplow29}.
For $x<v<d$, $v+w>H$, these witnesses sell the bundle
since $v<P_i(a,r)$. Thus $P_j(v,w)\ge d$ almost everywhere
there by Fubini.

Take $d_0<u<d$ and $0<z<1/2$ with
$S<u+z<h_j(d_0)$. This is a set of positive area since
$S\ge p+L>d$ and $d_0>S-1/2$. These buyers purchase
the bundle at the fixed reverse menu, since $u<p$ and
$z<D$. Thus $C_i(u,z)\ge x+y$ almost everywhere there.
At such regular menus $P_i(u,z)=u$. Indeed cutting to $u$
would only add first singletons with $v>u$, precluding
reverse first singletons by high singleton dominance and
reverse bundles by $C_j(v,w)\ge h_j(d_0)>u+z$.
A premium is impossible by Proposition~\ref{prop:premium-contact},
since $v>u$ excludes the first singleton and $z<1/2$
excludes the second.

Choose $\max(0,H-u)<c<x+y-u$ and add $(1,\beta)$
at $u+\beta c$, with $\beta=e/(C_i(u,z)-u-c+e)$.
Strict winners have $v>u-e>d_0$ and $v+w>H$.
Thus the reverse first singleton is excluded by
$P_j(v,w)\ge d$ if $v<d$ and by high singleton dominance
otherwise. The reverse bundle is excluded by $C_j(v,w)\ge h_j(d_0)$
and the other singleton by $z<1/2$. This contradicts the
strict gain in Section~\ref{sec:lotterytest}. The fixed
reverse menus can be taken regular for all rational cuts,
and the lottery tests on the forward side use the conditional
comparison of Section~\ref{sec:contact}.

It remains to prove convergence of the second pure price.
More generally if $t_n>A$ are regular and
$h_j(t_n)-t_n\to L$, then $b_j(t_n)\to A$.
Suppose along a subsequence $b_n=b_j(t_n)\le A-\eta$
for some $\eta>0$. For large $n$ we have strict discount,
$c_n=c_j(t_n)=h_j(t_n)$ and $k_n=c_n-b_n<t_n$.
Exactly as in Theorem~\ref{thm:half29},
\[
 K_j(t_n,c_n):=\operatorname*{ess\,sup}
    \{v:P_i(v,w)<t_n,\ v+w>c_n\}=k_n .
\]
Indeed a slack constraint permits raising $b_n<A$
at fixed bundle price, with no competing first singleton
on the newly gained first awards and no competing reverse
bundle against a pre-existing sale.
Choose $0<\delta_n<1/n$ with
$K_j(t_n,c_n+\delta_n)\ge k_n-1/n$ by right continuity.
For $s_n=c_n+\delta_n$ the set
\[
           E_n=\{(a,r):a>t_n,\ C_j(a,r)<s_n\}
\]
has positive area by right continuity of the pure floor
and the fact that $s_n<t_n+1/2$.
At almost every such menu, with prices $(P,B,C)$,
the same witnesses imply $k=C-B\ge k_n-1/n$.
Also $t_n<a<s_n-L=t_n+o(1)$ and
$0\le P-a\le C-L-a=o(1)$ uniformly.

Raise $C$ to $s_n$ and $B$ by the same amount on $E_n$.
At each intermediate level $s$, put $B_s=s-k$.
We have $1/2\le B_s\le b_n+\delta_n+1/n<A$ and
$s-a=L+o(1)$, so discount persists. Simultaneously
cut the reverse first price to $\max(t_n,v)$ wherever higher
on $v+w<s_n$. The feasibility and width argument of
Theorem~\ref{thm:half29} applies without change.
Explicitly, a new first sale has $a>\max(t_n,v)$ and
cannot conflict with a first singleton or with a bundle
by the new floor. At each $a>t_n$, $s<s_n$, the original
forward menu against $(a,r)$ with $C<s$ gave the bundle
on $k<v<a$, $w=s-v$. These points are in the square since
$s-k=B_s<A$. At fixed $a,s,v$, the length of the set of such
$r$ with $k<v<a$ bounds from below both the reverse second
price and the reverse bundle price less $a$, and the reverse
first price cut crosses $a$ modulo null sets in the volume integral.
Use the full cut bound $(3a-2)\min(D,S-a)$ in the proof of
Theorem~\ref{thm:nosum29}, also for lengths above $1/2$.
Integration in $v$ therefore pays $(3a-2)(a-k)$ per $da\,ds\,dr$.
Adding to the forward derivative of Theorem~\ref{thm:half29}
gives the lower bound
\[
  1-2B_s+\tfrac32(B_s-L)^2-o(1).
\]
This is strictly positive uniformly, since the quadratic
decreases on $[1/2,A]$, vanishes at $A$ and
$B_s\le A-\eta/2$. This contradicts optimality.
Finally $S=p+L$ implies $h_j(p-)=p+L$ by the bounds
just proved. Applying the convergence result completes the proof.
\end{proof}

\begin{corollary}[Second prices on the residual set]\label{cor:barrier33}
On the residual set of Proposition~\ref{prop:residual29},
one has $A\le D\le p$. More generally these bounds hold
whenever $p>\max(A,x)$ and $S=p+L$.
\end{corollary}
\begin{proof}
The upper bound follows from the upgrade floor.
If $D<A$, raise it to $A$ at the fixed reverse menu.
Since the menu is discounted, a new first award can occur
only as a bundle with first value $u>p+L-A$, second
value $z>L$ and $u+z>p+L$. By Proposition~\ref{prop:barrier33},
such a buyer receives the bundle on the pure strip of $j$
against a positive area of reports with first coordinate
arbitrarily close to $p$ from below. Thus $P_i(u,z)\ge p>x$
almost everywhere there, and a competing bundle was already
impossible against the old sale. No second awards are added.
Raising $D$ gives a strict gain by the second-price derivative
for discounted menus. This proves the claim.
\end{proof}

\begin{proposition}[The spread between pure schedules]\label{prop:spread33}
Compare pure schedules in any two bidder and item orders.
At almost every $A<t<1$ suppose their prices are
$(t,b,t+l)$ and $(t,B,t+q)$ with $l<q\le b$ and $l<1/2$.
Here $q$ is the actual second upgrade, without clipping.
Write $d=q-l$, $e=B-q\ge0$, $c=3t-2$.
For every $K>0$ one has
\[
 \frac{d^2}{2(K+1)}
       \left(\frac{2K+1}{K+1}d-c\right)
        \le \frac32t e^2-e^3 .
\]
In particular if the second menu is separate, then $q=1/2$
and $2(1/2-l)\le3t-2$. At $A<p\le1$, if
$h_i(p-)=p+L$, any other orientation having separate pure
menus on a positive length arbitrarily close to $p$ from below
requires $p\ge 1-2L/3$.
\end{proposition}
\begin{proof}
Relabel the two copies of the auction so both schedules
are observed at the same bidder and in the same item order.
Their equal mixture is optimal. On the pure strip $r<L$,
the opposing bidder in neither copy can receive the second
good. Fix a regular $t>A$ as in the statement. Write $f,g$
for the two utilities in the indicated order. Put
\[
 f_0=\max(0,x-t,y-b),\quad f_1=x+y-t-l,\quad
 g_0=(x-t)_+,\quad g_1=\max(y-B,x+y-t-q).
\]
Take $\delta>0$ with $\delta<1/2$ and $\delta K<1/2$.
In the equal mixture use the new utility
\[
 \max\left\{\frac{f+g_1}{2},\quad
 \frac{g_0}{2}+\max\left(
 \frac{f_0}{2},\frac{f_1}{2}-\delta(y-l),
 \frac f2+\delta K(y-q)\right)\right\}.
\]
The maximum is convex and normalized, with all slopes in
the unit square. For $y\le l$ there is no change, since
$f_1\le x-t-(l-y)$ and $\delta<1/2$.
For $l<y<q$, the $g_1$ term cannot win: more explicitly,
the last term exceeds $(f+g_1)/2$ since
$g_0-g_1\ge q-y$ and $\delta K<1/2$.
The result on this strip is
\[
 \frac{g_0}{2}+\max\left\{\frac{f_0}{2},
 \frac{f_1}{2}-\delta H(y)\right\},
 \qquad H(y)=\min(y-l,K(q-y)).
\]
The first allocation can only shrink, since the $f$ component
can only lose a bundle. For $y>q$ the result is
\[
 \frac f2+\max\{g_1/2,g_0/2+\delta K(y-q)\}.
\]
Here the $g$ component can only switch to $g_0$. This cannot
add a first good since $x>t$ already implies a first award
in the discounted menu $g$. Thus capacity holds up to ties.

Compute the right derivative of revenue at zero using the
utility identity, with bounded convergence on the square and
the two upper edges. For $l<y<q$, the $f$ bundle has width
$1-t+\min(y-l,b-l)$, and reaches the right edge. Therefore
the derivative on this strip is
\[
 \int_l^q H(y)\,[3\min(y-l,b-l)-c],dy .
\]
For $y>q$ the $g_0$ branch wins strictly just on
$q<y<B$, $x<t+q-y$ up to null sets. This gives no edge
term and costs $3K\int_q^B(y-q)(t+q-y)\,dy
=K(3te^2/2-e^3)$. The same formulas apply if $b=1/2$,
$B=1/2$ or the second menu has zero discount.
Since $q\le b$, integration of the tent gives its area
$Kd^2/(2(K+1))$ and mean $y-l$ equal to
$d(2K+1)/(3(K+1))$. Optimality bounds the combined derivative
by zero, proving the inequality. Rational choices of $K$
and $\delta$ suffice by continuity and countable selection.
For a separate menu $e=0$, and letting $K\to\infty$
after multiplying by $K+1$ gives the assertion. For the
left limit apply this comparison on the indicated positive
lengths and use Proposition~\ref{prop:barrier33}.
\end{proof}
\subsubsection{Two inverse schedules and their compositions}
\label{sec:compose33}
Continue to assume just the high singleton comparisons.
Use right-continuous versions of $h_i$ from
Proposition~\ref{prop:barrier33}. For $A<a<1$ write
$h_i(a-)$ and $h_i(a+)$ for their one-sided limits.
Use $h_i(1+)=1+1/2$, which need not be the left limit.
Define
\[
 \pi_i(z)=\sup\big(\{A\}\cup\{a\in(A,1):h_i(a)<z\}\big).
\]
These functions need not have ordinary inverses.

\begin{theorem}[Two inverse schedules and their compositions]\label{thm:compose33}
In each physical order, almost everywhere
\[
 P_i(t,r)\le\max\{A,t,\pi_j(t+r)\}.
\]
On $r<1/2$ one has the exact formulas and bounds
\begin{align}
 P=P_i(t,r)&=\max\{A,t,\pi_j(t+r)\},\label{eq:composeP33}\\
 h_i(P-)&\le\min(C_i(t,r),P+1/2)\le h_i(P+)
             \qquad(P>A). \label{eq:composeC33}
\end{align}
In particular, in the interior $A<P<1$ the clipped bundle price
equals $h_i(P)$ almost everywhere except possibly at prices
that are jumps of \emph{both} schedules.
\end{theorem}
\begin{proof}
For the upper bound suppose $P>\max(A,t,\pi_j(t+r))$.
A small first-price cut introduces only new first singleton
sales with $x>\max(A,t,\pi_j(t+r))$. They face
$p\ge x>t$ and $S\ge h_j(x)\ge t+r$ almost everywhere,
by the proof of Proposition~\ref{prop:barrier33}. Hence the cut
is safe and strictly profitable as in Lemma~\ref{lem:highpremium33}.

For $r<1/2$ we have $P\ge\max(A,t)$ by
Theorem~\ref{thm:commonlow29} and the high comparisons.
If $P<\pi_j(t+r)$, take $P<a<\pi_j(t+r)$.
For almost every such $a$, $h_j(a)<t+r<a+1/2$, so
the reverse pure price $c_j(a)$ equals $h_j(a)$.
A reverse buyer $(t,r)$ receives the bundle there, since
$t<a$, $r<1/2$ and $t+r>c_j(a)$. But the forward buyer with
first value $a>P$ is active. This is a conflict of positive
area on the reverse pure strip, proving \eqref{eq:composeP33}.

The lower bound in \eqref{eq:composeC33} follows from
Proposition~\ref{prop:barrier33}. For the upper bound it suffices
to treat $A<P<1$, $h_i(P+)<P+1/2$.
Suppose $C=C_i(t,r)>h_i(P+)$. Choose
\[
                h_i(P+)<P+v<\min(C,P+1/2).
\]
There is a regular $a>P$ close enough to $P$ that
$c_i(a)=h_i(a)<P+v$ and $c_i(a)-b_i(a)<P$.
The latter uses $b_i(a)\ge1/2$. Choose $e>0$ small enough
that $P-e>c_i(a)-b_i(a)$. We claim
\[
       x>P-e,\quad x+y>P+v\qquad\Longrightarrow\qquad
       p(x,y)\ge a
\]
almost everywhere. For $x\ge a$ use high dominance.
For $x<a$ the buyer gets the bundle on the forward pure
slice at $a$, by both strict inequalities. This excludes any
positive reverse first option at first value $a$.
Here $a$ is chosen from the full-measure set where the pure
comparison holds against almost every reverse menu.

By Proposition~\ref{prop:barrier33}, $p\ge a>P$ also implies
$S\ge h_j(a-)\ge t+r$, since $P\ge\pi_j(t+r)$.
Thus the reverse bidder has no positive option on this region,
using $r<1/2$ and $a>t$. Add the lottery $(1,\beta)$ at
$P+\beta v$, with $\beta=e/(C-P-v+e)$. Its strict winners
satisfy the two displayed strict inequalities. The original
menu is discounted by Lemma~\ref{lem:highpremium33}, so for
small $e$ the gain of Section~\ref{sec:lotterytest} is strict.
The fixed-slice tests hold for all these options as in
Section~\ref{sec:contact}. This proves the upper bound.

Finally $P=t$ hits the countable jump set of $h_i$ only on
a null set. At a fixed $P>t$, $A<P<1$, the inverse formula
requires $h_j(P-)\le t+r\le h_j(P+)$. A singleton interval
of sums is null. Countability therefore proves the last claim.
\end{proof}

\begin{corollary}[Unequal bundle schedules]\label{cor:asym33}
If $h_i(t)<h_j(t)$ at a common continuity point $t\in(A,1)$,
then on a positive-area set of rival reports $(a,r)$ with
$a>A$, $r<1/2$,
\[
      P_i(a,r)=a,\qquad C_i(a,r)=h_i(a)<a+r,
      \qquad P_j(a,r)>a.
\]
Conversely, if the two schedules agree almost everywhere, both
bidders satisfy bundle dominance on $t>A$, $r<1/2$ almost
everywhere, except possibly where $P_i=1$ or where the
common schedule has a jump at the first price.
\end{corollary}
\begin{proof}
For the first conclusion choose nearby continuity points $a$ and
$h_i(a)<a+r<h_j(a)$. The theorem gives both prices and the
strictly unclipped bundle formula for bidder $i$. For the converse
use $P_i\ge\pi_j(t+r)$, so $h_j(P_i+)\ge t+r$ at $P_i<1$.
The common continuous value at that price is a lower bound
for $C_i$.
\end{proof}
\subsubsection{Saturation when the pure bundle price reaches its lower bound}
\label{sec:saturation33}
Keep just the high singleton assumptions at a deterministic maximizer
against lotteries. In a fixed physical order write $(P,B,C)$ for the
prices of bidder $j$ against $(t,r)$ and $(p,D,S)$ for bidder $i$
against $(x,y)$. Put
\[
 E=\{t\in(A,1):h_j(t)=t+L\},\qquad
 U_t=\{r:C(t,r)=t+L\}.
\]
\begin{theorem}[Saturation at the pure bundle price]\label{thm:saturation33}
For almost every $t\in E$ there is a number
$h_i(t)-t\le w(t)\le A$ with the following properties.
Up to null sets $U_t=(0,w(t))$, and
\[
         (P,B,C)(t,r)=(t,A,t+L)\qquad (r\in U_t).
\]
On the diagonal $x=t+L-y$ we have, almost everywhere in $y$,
\[
 \begin{array}{ll}
 L<y<A: &p(x,y)=t,\quad S(x,y)=t+w(t),\\
 A<y<t: &p(x,y)<t.
 \end{array}
\]
If $h_i(t)<t+1/2$, then $w(t)=h_i(t)-t$.
\end{theorem}
\begin{proof}
Use common continuity points of the monotone schedules, discarding
a null set. By Proposition~\ref{prop:barrier33} and its proof,
at almost every $t\in E$ the pure prices of $j$ are
$(t,A,t+L)$. Indeed the pure bundle price equals the unclipped
value $t+L$, and the second prices tend to $A$ from the left
at the minimum upgrade, so their Lebesgue values are $A$.
Thus $U_t$ contains $(0,L)$ up to null sets.
On $U_t$ the high singleton bound and
the upgrade bound of Theorem~\ref{thm:nosum29} give $P=t$ and $B\le t$.
In fact $B\ge A$. Otherwise increasing $B$ a little at fixed
$P,C$ would be profitable by the discounted derivative
$(C-B)(2-3B)>0$. Any new first award goes to a former second
singleton buyer, ruling out a competing bundle. The new bundle
requires $x>t+L-A$, $x+y>t+L$ and hence the pure menu against
this same $t$ awards the first good. This excludes a competing
first singleton, since a strictly positive first option would
be impossible against the pure bundle when $x<t$, and when
$x>t$ the high comparison suffices. In the former case the
pure bundle comparison uses $x<t$ and $x+y>t+L$.
All these comparisons hold on regular sections by Fubini.

Take a compact $K\subset E$ of regular first coordinates.
For small $\delta>0$ raise $C$ to at least $t+L+\delta$
for all $r$ at $\operatorname{dist}(t,K)\le\delta$.
Here $t>A$ and $C\ge t+L$ originally.
The normalized loss as $\delta\downarrow0$, dividing by
$\delta$, tends to
\[
 \int_K\int_{U_t}\left[c(t)(A-L)+\tfrac32(B-A)^2\right]dr\,dt,
 \qquad c(t)=3t-2 .
\]
Indeed the utility identity gives a uniform bound of five on
the difference quotients, and only $t\in K$, $C=t+L$ can
contribute to the limit. These menus have strict discount.
The displayed rate is $-F_C(t,B,t+L)$, obtained by differentiating
the discounted revenue and using $1-2A+3(A-L)^2/2=0$.

For $t\in K$ and $L<y<t$ set $x=t+L-y$ and write
$W_t=\{y\in(L,t):p(x,y)=t\}$. The change of variables from
$(t,y)$ to $(x,y)$ has absolute Jacobian one. Almost everywhere
on these diagonals $p\le t$ by the upper bound of
Theorem~\ref{thm:compose33}, since $x<t$ and
$\pi_j(t+L)\le t$.
At the reverse reports with $y\in W_t$, $y>L+\delta$,
cut the first price from $t$ to $t-\delta$ at fixed $D,S$.
A new first singleton at values $(u,r)$ has $u>t-\delta>x$,
so a competing first singleton is excluded by the high comparison.
A competing bundle is also excluded. For $u\le t$ the new floor
at $u$ is at least $u+L+\delta>t+L=x+y$ and for $u>t$
the old floor suffices. The forward increases only remove goods
and the reverse cuts add only first singletons, so joint feasibility
holds after repair.

The original reverse menu on $W_t$ is discounted.
By \eqref{eq:caplow29} we also have $D\le\max(A,y,x+y-L)=t<1$
on this set, so the endpoint $D=1$ cannot affect the left derivative.
Discount follows from Lemma~\ref{lem:highpremium33}. For clarity,
the direct argument is included here.
Indeed suppose $s=S-p-D>0$. On positive-excess witnesses
from Proposition~\ref{prop:premium-contact} the other buyer
could only get the second singleton, since $u>p=t>x$
excludes the first and a purchase excludes the bundle.
This requires $r\le A$, since $r>A$ would imply
$B(u,r)\ge r>y$ by $r>D$ and the high comparison when $y>A$.
Thus $D+s\le A$. But increasing $D$ at fixed $p,S$ gives
derivative $(2-3D)(p+s)-3s^2/2>0$.
A newly awarded first good requires $u>p$ and replaces a
second sale, so no competing first singleton or bundle is
possible. This contradiction proves discount.
The normalized gain in the same limit is therefore
\[
                   \int_K c(t)\int_{W_t}(S(x,y)-t)\,dy\,dt.
\]
The fixed-bundle singleton derivative from the left gives this
formula also at separation by the premium derivative at zero
premium. Bounded convergence again applies by the utility identity.

For $L<y<t$ let $V_{t,y}=\{r\in U_t:B(t,r)>y\}$.
For almost every $(t,y)$ with $|V_{t,y}|>0$ one has
\[
      y\in W_t,\qquad S(t+L-y,y)-t\ge
                \operatorname{ess\,sup}V_{t,y}\ge |V_{t,y}|.
\]
To see this, fix almost every $(t,r,y)$ with $t\in K$ and
$r\in V_{t,y}$. There are $u<t$ arbitrarily close to $t$
with $u\in K$, $C(u,r)=u+L$, $P(u,r)=u$, $B(u,r)>y$
by one-sided density in $u$. These can be chosen compatible with
the reverse report $(x,y)=(t+L-y,y)$ by Fubini in $(u,r,t,y)$.
For $u>x$ sufficiently close to $t$ the forward menu gives both
items, since $x<u$, $y<B(u,r)$ and $x+y>u+L$.
Thus $p(x,y)\ge u$, $S(x,y)\ge u+r$.
Pass to the limit and use $p\le t$ to obtain the assertion.

The normalized reverse gain is consequently at least
$\int_K c(t)\int_{U_t}(B-L)\,dr\,dt$.
Subtracting the normalized forward loss gives the lower bound
\[
 \int_K\int_{U_t}(B-A)\,[c(t)-\tfrac32(B-A)]\,dr\,dt .
\]
This is nonnegative and strictly positive on the integrand level
wherever $B>A$, since $B\le t$.
Optimality forces $B=A$ almost everywhere on these sections
and equality in every preceding estimate. For $L<y<A$ this
gives $V_{t,y}=U_t$ modulo null sets and
$S(x,y)-t=\operatorname{ess\,sup}U_t=|U_t|=:w(t)$.
Hence $U_t=(0,w(t))$ up to null sets. We have $w(t)\le A$
by $B=A$ and the high comparison. For $A<y<t$ the set
$V_{t,y}$ is null, so $y\notin W_t$ almost everywhere there,
since $S-t\ge L$ on $W_t$ by Proposition~\ref{prop:barrier33}.
Finally, apply Theorem~\ref{thm:compose33} to the positive
length $L<y<1/2$, $x=t+L-y$ to obtain
$\min(w(t),1/2)=h_i(t)-t$. The change of variables already
used justifies this almost-everywhere application.
Exhausting $E$ up to null sets by compact subsets completes
the proof.
\end{proof}
\subsubsection{Residual reports and monotonicity at a simultaneous jump}
\label{sec:contactsum33}
Keep only the high singleton assumptions.
\begin{proposition}[Residual reports at a simultaneous switch]\label{prop:residual33}
At a regular report $(x,y)$ where bidder $j$ has prices
$p>\max(A,x)$ and $S=p+L$, one has
\[
 x+y\ge \sup_{\max(A,x)<a<p}H_i(a)\ge h_i(p-).
\]
Here $H_i$ is the unclipped barrier of Section~\ref{sec:sum33}.
If $p<1$ and $h_i(p+)<p+1/2$, then $x+y\le h_i(p+)$.
In particular, at a continuity point in that range
the rival sum must be exactly $h_i(p)$.

For each fixed $A<T<1$, on the strip
\[
 r<1/2,\quad t<T,\quad h_j(T-)<t+r<h_j(T+),
\]
bidder $i$'s first price equals $T$, and
$\min(C_i,T+1/2)$ is a nondecreasing function of $t+r$,
up to null sets. This includes simultaneous jumps.
\end{proposition}
\begin{proof}
For any $\max(A,x)<a<p$ choose a rational $d$ with
$\max(x,a)<d<p$. The first-price witnesses in
\eqref{eq:capactual29} give a positive area of forward
reports $(u,v)$ with $u>d$, $C_i(u,v)<x+y$ and
$C_i(u,v)-B_i(u,v)<x$. This forces
$C_i(u,v)\ge H_i(a)$ by the proof of
Proposition~\ref{prop:barrier33}.

For the upper bound consider $u<p$ close to $p$,
$v<1/2$ close to $L$, with $u+v>p+L$.
The buyer $(u,v)$ purchases the bundle at the reverse
menu, since $u<p$ and $v<D$. Thus $C_i(u,v)\ge x+y$
almost everywhere there. By the high singleton comparison
and \eqref{eq:caplow29}, $P_i(u,v)\to p$. The assumed strict
upper bound on $h_i(p+)$ means the right side of
\eqref{eq:composeC33} is strictly below $P_i(u,v)+1/2$
for all sufficiently close reports. The clipping then does
not bind and the upper limit is at most $h_i(p+)$.

For the last assertion, \eqref{eq:composeP33} gives $P=T$.
Theorem~\ref{thm:reciprocity33} and $q_i(t)\le\max(A,t)<T$
give $D_i(t+r)=T$. The barrier $H$ of
Theorem~\ref{thm:contacts33} is nondecreasing in the sum
on this strip by nesting the sets $\{S<t+r,\ x>T-1/n\}$.
By that theorem, $\min(C_i,T+1/2)=\min(H,T+1/2)$ for
a strict discount. For separate prices one has
$T+1/2\le C_i\le H$ by the price floor and the same
lottery test. This proves the assertion.
\end{proof}

\subsubsection{A jump required on the opposite side of a switch}
\label{sec:switch33}
We give a consequence of the preceding monotonicity for the
case of a jump to pure separation. We use the two-menu
transfer in Section~\ref{sec:wedgetransfer}, now allowing
unrestricted bundle prices. In particular, the reverse buyer
may be entitled to a bundle even with the lower sum.

\begin{theorem}[A jump on the opposite side of a switch]\label{thm:switch33}
Suppose $A<T<1$, $l=h_i(T-)-T<1/2$ and the set of $t>T$
with pure prices $(t,1/2,t+1/2)$ for bidder $i$ has positive
upper right density at $T$. Put $D=1/2-l$ and $c=3T-2$.
Then $h_i(T+)=T+1/2$. On
\[
   x<T,\quad y<1/2,\quad 0<s=x+y-T-l<D
\]
the reverse first price is $T$ and the clipped upgrade
$\min(S-T,1/2)$ is a nondecreasing function of $s$.
Write $U$ for its right limit at $s=0$. Then
\[
 h_j(T+)-T\ \ge\ U,\qquad
 (2-cD/2)(U^2-L^2)\ \ge\ L^2 D^2 .
\]
In particular the opposite schedule cannot remain at its
minimum $T+L$ on the right. If $h_j(T-)=T+L$, it must
jump strictly at the same switch.
\end{theorem}

\begin{proof}
The first assertions follow by monotonicity, clipping,
Proposition~\ref{prop:residual33} and \eqref{eq:composeC33},
with the bidders interchanged where necessary. If $U=1/2$
the inequality is immediate from $L<1/5$, $D<1/2$,
$0<c<1$. Assume $U<1/2$, fix $U<V<1/2$, and choose a
nondegenerate compact interval $J\subset(l,1/2)$.
For sufficiently small $s>0$, almost everywhere on the
indicated reverse reports with $y\in J$ we have
\[
                p=T,\qquad U\le u=S-T<(U+V)/2 .
\]
The reverse prices are discounted by Lemma~\ref{lem:highpremium33}, since their first price $T$ exceeds $A$. On this set $x$ stays bounded away from
both $0$ and $T$.

\paragraph{Smoothing and the two forward changes.}
Use the uniform smoothing of Section~\ref{sec:wedgetransfer},
with $t_\xi=t+\epsilon(1-t)\xi$ for uniform
$-1<\xi<1$, $h=\epsilon(1-T)$ and
$z=(t-T)/(\epsilon(1-t))$. Choose a sequence $h\downarrow0$
on which the separate pure reports occupy length at least
$\rho h$ in $(T,T+h)$, with $\rho>0$. Fix
$0<a'<a<\min(\rho/4,1/2)$. On $|z|<a$ the pre-switch
weight is $\alpha=(1-z)/2$ and, for $r<L$, the weight of
separate post-switch menus is bounded below by a positive
constant. Indeed the upper endpoint of the sampled interval
is at least $T+(1-a)h/(1+\epsilon a)$ and its full length
is at most $3h$ for small $h$. The change of variables is
$dt=h\,dz/(1+\epsilon z)^2$. The initial smoothing is
feasible and costs $O(\epsilon^2)$ as proved there.

For fixed $K\ge1$ use the tent
\[
    H(y)=\max(0,\min(y-l,K(1/2-y))),\qquad H_* =\max_y H(y).
\]
As in Section~\ref{sec:wedgetransfer} sample amplitude $d$
with density $m/d^2$ on $[m,b]$ and remaining mass $m/b$
at zero, where $m=b^{3/2}$. Write $M_b=m\log(b/m)$
for the mean. Take $h\to0$ first and $b\to0$ second.

Change only $|z|<a$. For $0<r<L$ pair a pre-switch menu $f$
of first price $t_-$ with a separate post-switch menu $g$
of first price $t_+$. Use their conditional laws independently.
With $\lambda=dr$, replace $\alpha f+K\lambda g$ as follows,
leaving the other weight of the post-switch mixture unchanged.
Put $l_f=c_i(t_-)-t_-=l+o(1)$ uniformly up to null sets,
since $l<1/2$, and $f_0=\max(0,x-t_-,y-b_i(t_-))$.
Use the convex utility
\[
 K\lambda(x-t_+)_++\max\{\alpha f_0+K\lambda(y-1/2)_+,
 \ \alpha(x+y-t_--l_f)+
          \lambda\max(K(y-1/2),-(y-l_f))\}.
\]
This subtracts $\lambda H_f(y)$ from the weighted bundle
branch on $l_f<y<1/2$, with $H_f$ obtained by replacing
$l$ by $l_f$ in $H$. Elsewhere utility is unchanged:
below $l_f$ the first singleton dominates the altered branch
since $\lambda<\alpha$. As $K$ is fixed, for small $b$
the required post-switch weight is available. First
allocation can only shrink. No reverse second award
was present on $r<L$.

For $L\le r<V$, in every sampled pre-switch menu simply
raise the bundle price to at least
\[
                       T+l+drH_*/\alpha .
\]
The old bundle price is at least $T+l-o(1)$ uniformly by
Proposition~\ref{prop:barrier33}, since the opposing first
report $t_-$ tends to $T$ from below. This change only
removes awards. Per report, the cost after averaging is at
most $2M_b r H_*+o(1)$ by the two upper edges in the utility
identity, since the utility decrease is at most the positive
price increment. No menu with $r\ge V$ is changed.

\paragraph{Capacity released and the reverse lottery.}
Fix $0<r_1<L$, $0<\theta<1/4$, and a sufficiently large
constant $N$ independent of $h,b$. Restrict the reverse change
to $y\in J$, $Nm<s<b/N$. On $|z|<a$, $r_1<r<V$
the original post-switch menus give nothing to these reports:
$x<t_+$, $y<1/2$ and $x+y<T+1/2\le C_i(t_+,r)$ by the
barrier at $T+$. The first and second singletons are also
excluded throughout the pre-switch menus.
In either range of the forward change the available first
capacity within weight $\alpha$ is therefore at least
\[
                       (1-\theta)(m/s)H(y)r .
\]
Here and below the capacity refers to the unused part of
the first good before counting the reverse buyer. For $r<L$
the pre-switch bundle is removed whenever
$d>\alpha(s+o(1))/(rH_f(y))$. For $r\ge L$ it is absent
whenever $d>\alpha s/(rH_*)$, whether or not it was sold
before. The thresholds lie in $[m,b]$ for sufficiently large
$N$ and then small $h$ at fixed $b$, since $\min_J H>0$.
Multiplying the tail probability by $\alpha$ gives the bound
by $s<b/N$, as in \eqref{eq:releasedwedge}. The forward
second allocation on these reports is at most
$\alpha+Kb$.

For each of the indicated reverse reports put
$\gamma=(1-2\theta)(m/s)H(y)$.
In the smoothed reverse menu add, for $|\xi|<a'$, the
branch
\[
                      t_\xi-T+2h\gamma(r-r_1)_+ .
\]
The first and second slopes are admissible after averaging
as in Section~\ref{sec:wedgetransfer}. In particular the first
slope of each component is bounded by $1-\epsilon\xi$
and these bounds average to one.
An extra first sale needs
$T-2h\gamma(r-r_1)<t_\xi<T$. Hence $|z|<a$ for
$N$ sufficiently large, and $r<V$ since a winning branch
must beat the original bundle, requiring $r-u\le2h\gamma$.

Here is the capacity check including possible old reverse
bundles on pre-switch evaluations. A change of first allocation
can only occur when $r-u\le 2h\gamma(r-r_1)_+$.
Under that inequality, any pre-switch reverse first award,
old or new, needs $t_\xi\ge T-2h\gamma(r-r_1)_+$.
For old awards use $r<V<1/2$ and the price $T+u$.
Their total first probability after the change on pre-switch
evaluations is therefore at most
$(1+\epsilon)(1+\epsilon z)\gamma(r-r_1)_+$ by integration
in $\xi$. For the post-switch evaluations the first probability
is at most $1-\alpha$, since the post-switch interval in
$\xi$ is an upper interval and the weighting factor
$1-\epsilon\xi$ is decreasing with mean one. The pre-switch
bound fits within the capacity just proved. Outside the range
of a change in first allocation the forward first awards
could only shrink.

For second allocation on $r<L$, there was no reverse
second purchase and the extra probability is at most
$2h\gamma$ on $|z|<a$. On $L\le r<V$ the forward singleton
sales are excluded on the restricted reports, so the same
pre-switch capacity bound applies to the second good.
Whenever the lottery can win it has $r-u\le2h\gamma(r-r_1)_+$,
and all old or new pre-switch second awards require
$t_\xi\ge T-2h\gamma(r-r_1)_+$, using $r<V$.
The total pre-switch second probability has the same upper
bound as for the first good, and the post-switch weight is
$1-\alpha$. When $|z|\ge a$, any additional second slope
can only replace an old first singleton, since a new first
sale is impossible there. A forward bundle was then impossible
in that component, and a forward second singleton cannot sell
at $y<1/2$. Thus the additional second slope is safe.
These arguments use null-set repair after averaging.

\paragraph{Revenue.}
Normalize by $2hM_b$. The reverse gain in the successive
lower limits is at least
\[
     a'(1-2\theta)c\frac{(U-r_1)^2}{2}\int_J H(y)\,dy .
\]
Indeed at fixed $b$ the utility increase divided by $2h\gamma$
converges almost everywhere and on the right edge to
$(r-r_1)_+{\bf1}_{\{t>T,\ r<u\}}$ with bound one.
The top edge gives no loss and
$\int_{Nm}^{b/N}(m/s)\,ds=M_b-2m\log N$.
For the forward tilt the right-edge loss is at most
$dr(H(y)+o(1))$ and the upper-edge loss is zero.
The interior gain comes from the old bundle region at
$y\in J$, $x>T+l-y+O(b)+o(1)$, where the full reduction
$drH_f(y)$ applies, with nonnegative gain elsewhere.
Here the constant in $O(b)$ can be chosen uniformly since
$\alpha$ stays bounded below and $J$ is interior.
Thus the normalized forward gain has lower limit at least
\[
 a\frac{L^2}{2}\left[-\int_l^{1/2}H(y)\,dy+
       3\int_J(1-T+y-l)H(y)\,dy\right]
       -a(V^2-L^2)H_* .
\]
The last term is the preceding bound for raising pre-switch
bundle prices. The smoothing cost tends to zero after
normalization in the first limit.

By optimality these lower bounds sum to at most zero.
Take $a'\uparrow a$, $\theta\downarrow0$, $r_1\downarrow0$,
let $J$ exhaust $(l,1/2)$ and $V\downarrow U$.
The constants $N$ and the required smallness of $b$ may
depend on these parameters. Dividing by $a/2$ gives
\[
 0\ge 3L^2\int_l^{1/2}(y-l)H(y)\,dy+
    (U^2-L^2)\left[c\int_l^{1/2}H(y)\,dy-2H_*\right].
\]
Let $K\to\infty$. The tents converge to $y-l$ on the
open interval and their maxima tend to $D$. This gives
the asserted inequality upon division by $D>0$.
\end{proof}

\begin{corollary}[Residual reports at a switch]\label{cor:switchatom33}
At every switch $T$ satisfying Theorem~\ref{thm:switch33}
the reverse residual reports must obey
\[
       p\le T,\quad S=p+L\quad\Longrightarrow\quad
                         x+y\le T+l
\]
almost everywhere. In particular no positive area of the
residual set of Proposition~\ref{prop:residual29} can have $p=T$.
\end{corollary}
\begin{proof}
Suppose the contrary, and take a fixed regular reverse menu
with $p\le T$, $S=p+L$, $x+y>T+l+\eta$ for some $\eta>0$.
For each fixed $0<\delta<1/2-L$, on almost every forward
report $(t,r)$ with $|t-T|<\delta/2$ and $r>L+\delta$,
the old bundle price satisfies
\[
                            C_i(t,r)>T+l+\eta .
\]
Indeed the buyer $(t,r)$ buys the reverse bundle at the fixed
menu: $r>S-p$, $t+r>S$, and
$t>S-D'$ where $D'\ge1/2$ is its second price.
Thus the forward buyer must be inactive.

Repeat the proof of Theorem~\ref{thm:switch33}, now raising
the pre-switch bundle prices only on $L\le r<L+\delta$.
On $r>L+\delta$ all forward menus in the crossing window
give nothing on the restricted wedge for small $b$ and
then small $h$, by the preceding strict bound, $x<t_\xi$
and $y<1/2$ on that wedge. Here $x,y$ again denote the
varying reverse reports. Thus there is no need to bound
$u$ from above. At the varying reverse reports the menu
is discounted by Lemma~\ref{lem:highpremium33} since $y<1/2$,
and $u\ge L$. Hence any extra first sale is still confined
to the crossing window by the same estimate. Inside that
window the capacity checks on $r<L+\delta$ apply unchanged,
and above the strip both items are freely available. Outside
the window the extra second slope is safe by the same
first-singleton argument. The reverse revenue estimate uses
$L$ in place of $U$, since for $t>T$ the old first singleton
wins on $r<u$ up to null sets and any top-edge contribution
is nonnegative. The forward estimate uses $L+\delta$ in
place of $V$. In the final limits, sending $\delta$ to zero
gives $0\ge L^2(1/2-l)^3$, a contradiction.

At $p=T$ the lower bound of Proposition~\ref{prop:residual33}
gives $x+y\ge T+l$, leaving only a null line. The switches
are among the countably many jumps of $h_i$.
\end{proof}
\subsubsection{A stronger width bound below clipping}
\begin{proposition}[A width bound below clipping]\label{prop:direct33}
In Theorem~\ref{thm:switch33} one necessarily has
$2D\le c$. If $U<1/2$, let
\[
 R=\min(1,T+l-L),\qquad
 W=\tfrac13-\tfrac32(A-l)^2+c(A-l)
        +\tfrac32\max\{1/6,R-A\}^2 .
\]
Then
\[
                 (W-cD)(U-L)\ge\tfrac32 L D^2 .
\]
When $l=L$ this improves to
\[
                        c(1+c)(U-L)\ge 9 L D^2.
\]
\end{proposition}
\begin{proof}
First use only the initial smoothing and the pure-strip
tilt of Theorem~\ref{thm:switch33}, making no changes
outside $r<L$ and no reverse change after smoothing.
The same forward revenue bound gives
$\int_l^{1/2}[3(y-l)-c]H(y)\,dy\le0$. Sending $K$ to
infinity as there gives $2D\le c$.

For the second bound, take $U<V<1/2$. We refine the cost
of raising bundle prices on $L\le r<V$. In the limit on
affected pre-switch menus one has $P\to T$, $C\to T+l$
uniformly, and $1/2\le B\le R+o(1)$. Indeed $P\ge t_-$,
and $P>T$ would force $C\ge h_i(T+)=T+1/2$,
which excludes a change for small $b,h$. The second-price
bound uses $C-B\ge L$. These changes stay strictly discounted,
since $l<1/2$. The limiting cost derivative at $B$ is
\[
 -F_C(T,B,T+l)=\tfrac13-\tfrac32(A-l)^2+
                   c(A-l)+\tfrac32(B-A)^2 ,
\]
which is bounded above by $W$. If $l=L$, then also
$B\ge A-o(1)$. Otherwise $C-B$ exceeds the pure upgrade
$c_i(t_-)-b_i(t_-)$ by a fixed positive amount, since
$c_i(t_-)=h_i(t_-)\le C$ and $b_i(t_-)\to A$
by Proposition~\ref{prop:barrier33}. A small increase in
$B<A$ at fixed bundle price would be profitable. New first
awards would replace old second singletons, precluding a
competing bundle, and would occur only at $x>C-B_{\rm new}$,
$x+y>C$, hence inside the pure first demand, precluding
a competing first singleton. Thus in this case we can
replace $W$ by $c(A-L)+c^2/6$, using $R=T$.

Repeat the transfer with $H(y)=\max(0,\min(K(y-l),1,
K(1/2-y)))$ on the pure strip. More explicitly take
$\lambda=d$ instead of $dr$, keep post-switch weight
$K\lambda$ in the paired utility and replace the maximum
in the bundle branch by
$\max(K(y-1/2),-K(y-l_f),-1)$. All slope and capacity
checks there apply for $K b<\alpha$. On the other strip
raise the pre-switch bundle price to $T+l+d/\alpha$
if lower. Capacity released on $0<r<V$ is at least
$(1-\theta)(m/s)H(y)$ on the indicated reports,
by the same tail calculation without the factor $r$.
For $|\xi|<a'$ add the branch
\[
                              t_\xi-T+2h\gamma
\]
in place of the reverse lottery. It carries no second
allocation and is normalized after taking the maximum
with the original menu. The bound on the pre-switch
reverse first probability where this branch can win is
now $(1+\epsilon)(1+\epsilon z)\gamma$,
since $r-u\le 2h\gamma$ is required. A new first sale
requires $T-2h\gamma<t_\xi<T$, so the crossing window
and capacity checks still hold.

In the same normalization and limits, the reverse
contribution divided by $a$ is at least
$cU\int_l^{1/2}H(y)\,dy$, since the limiting normalized
utility increment is the indicator of $t>T,r<u$.
The forward tilt contributes at least
$L\int_l^{1/2}[3(y-l)-c]H(y)\,dy$ and the cost on the
other strip is at most $W(U-L)$ after $V\downarrow U$.
Here $W$ may be replaced as above for $l=L$.
Let $K$ tend to infinity. The tents tend to one on the open
interval, and the required inequality follows by optimality.
For $l=L$ use $A-L-D=1/6$ to get the final claim.
\end{proof}

\subsection{Unequal first prices with discounts and a bundle comparison}
\label{sec:highonly33}
\subsubsection{A nonlinear floor and the exact location of short upgrades}
\label{sec:short33}
Assume a deterministic unrestricted maximizer with discount and
bundle dominance. No singleton dominance or symmetry is assumed.
Keep $q_i,Q_i,A,L$ of Section~\ref{sec:floor29}. Work in either
physical order. By Theorem~\ref{thm:reserve33}, $Q_i(t)=q_i(t)$
for $t>A$. Put
\[
 E_i(t)=(t-Q_i(t))_+^2,\qquad
 g_i(t)=t+A-\sqrt{(A-L)^2+E_i(t)}.
\]

\begin{theorem}[A nonlinear bundle floor]\label{thm:quadratic33}
For each bidder and each order the following bounds hold almost
everywhere:
\[
 C_i(t,r)\ge g_i(t),\qquad
 C_i(t,r)\ge g_j(P_i(t,r)).
\]
In particular every upgrade costs at least
$A-1/\sqrt3>0$ almost everywhere.
\end{theorem}
\begin{proof}
Since $0\le E_i(t)\le 1/9$ and $(A-L)^2=2/9$,
\[
       t+A-1/\sqrt3\le g_i(t)\le t+L .
\]
Also $g_i$ is left continuous and strictly increasing. Indeed
$Q_i$ is nondecreasing and left continuous by strict sublevels,
and increasing $Q_i$ at fixed $t$ can only increase $g_i$.
At fixed $Q_i$ the derivative in $t$ is strictly positive.

We use also $B_i(t,r)\le C_i(t,r)-L$ on $r<L$.
To see this, apply this cap simultaneously in all four
orientations on the indicated reports, as in the simultaneous
cut of Section~\ref{sec:floor29}. The cap is at least $A$ by
Theorem~\ref{thm:floor29}. A new second singleton requires
$y>C_i-L\ge t+r-L$. A conflicting reverse second singleton is
impossible by $r<L$. A reverse bundle would require
$x+y\le C_j(x,y)<t+r$, hence $x<L$. The reverse first
price was therefore capped at $C_j(x,y)-L$, precluding
that bundle. No new bundle is introduced, and the cuts are
profitable if nontrivial, including cuts into premiums by
\eqref{eq:cutpremium} and its proof.

Fix just one bidder $i$ and one order. On $C_i(t,r)<g_i(t)$
raise $C_i$ to $g_i(t)$ and let $B_i$ rise by the same amount
until reaching $A$, leaving it fixed if already higher.
All affected reports have $t>Q_i(t)$ and $r<L$ by
Theorem~\ref{thm:floor29} and sum dominance. Thus $P_i=Q_i(t)$.
To check discount during the change, put $e=t-Q_i(t)>0$.
For $d=A-L$ we have
\[
 g_i(t)-Q_i(t)\le A+e-\sqrt{d^2+e^2}
 \le 1-1/\sqrt{3}<1/2
\]
by $e\le1/3$. Hence discount persists by
Theorem~\ref{thm:min29}. The change can only remove awards.
Simultaneously for the reverse bidder $j$ cut its first
price at $(v,w)$ to at most
\[
 \max\{A,q_j(v),G_i(v+w)\},\qquad
 G_i(s)=\sup\{u\in[0,1]:g_i(u)<s\},
\]
using zero for the empty supremum. A new first singleton
requires $t$ above this cap. The reverse first singleton
is excluded by $q_j(v)$ and the bundle by the raised floor.
No other new award occurs. The comparisons are up to null
sets, followed by simultaneous repair.

At intermediate level $s<g_i(t)$ let $U=\{r:C_i(t,r)<s\}$,
$B_s$ be the moving second price and $k_s=s-B_s$ on $U$.
Write $Q=Q_i(t)$ and $q=q_i(t)$. For
\[
             k_s<v<q,\qquad w=s-v
\]
the original buyer facing $(t,r)$ got both goods, since
$v<Q$, $v>C_i-B_i$ and $v+w>C_i$.
The points are in the unit square by $s>Q$ and $B_s\le1$.
The reverse price cut crosses level $t$ almost everywhere
there. Indeed $G_i(s)<t$ by left continuity, and
$q_j(v)<t$ almost everywhere on $v<q_i(t)$, even when
$v<A$. For the latter, the definition of $q_i(t)$ gives
a positive measure of reverse prices $P_j(x,y)<t$
with $x>v$. Since $P_j(x,y)\ge q_j(x)$ we obtain the
strict inequality by monotonicity. The original reverse
first price was at least $t$ by the original bundle sale,
and the reverse bundle price at least $t+r$.
Equality of the first price to $t$ is immaterial by Fubini.

For fixed $t,s,v$ use the essential supremum of the $r\in U$
with $k_s<v<q$. The supremum is at most $L<1/2$, bounds
the length of that set, and is a lower bound for the gap
between the reverse bundle price and $t$. The gain bound
\eqref{eq:cutpremium} with reverse second price at least
$1/2$ therefore pays at least
\[
       (3t-2)\int_U (q-k_s)_+\,dr
\]
per $dt\,ds$. Each cut is counted once by the coordinates
$(t,v,s=v+w)$. All unused gains are nonnegative.

Put $l=s-Q$. The forward derivative is
\[
 1-2B_s+\tfrac32(B_s-l)^2-(3Q-2)(B_s-l)
                  +(Q+l-B_s)(3B_s-2)_+ .
\]
Use $q-k_s=B_s-l$ since $q=Q$ on the affected set.
After adding the cut gain the resulting lower bound is
\[
 J(B_s)=1-2B_s+\tfrac32(B_s-l)^2
 +3e(B_s-l)+(s-B_s)(3B_s-2)_+.
\]
Below $A$ its derivative in $B_s$ is $-2+3B_s-3(s-t)\le0$.
Above $A$ writing $B_s=A+\alpha$ gives
$J(B_s)-J(A)=3(t-A)\alpha-3\alpha^2/2\ge0$,
since the initial cap gives $B_s\le t$.
Finally
\[
 J(A)=\tfrac32\left[(A-(s-t))^2-(A-L)^2-E_i(t)\right]>0
\]
by $s<g_i(t)$. Integration proves the first bound.

For the second bound write $P=P_i(t,r)$.
If $P\le Q_i(t)$ use Theorem~\ref{thm:floor29}.
Otherwise \eqref{eq:asymallprice} supplies reverse reports
$u$ arbitrarily close to $P$ from below or higher, with
$g_j(u)\le C_j(u,z)<t+r\le C_i(t,r)$.
Left continuity and monotonicity prove the claim.
\end{proof}

\begin{proposition}[Short upgrades and plateaus]\label{prop:jump33}
For almost every report with $C-P<L$, writing
$C=C_i(t,r)$, $P=P_i(t,r)$, the whole interval
$I=(C-L,P)$ is a plateau of $Q_j$ at a single value $p$.
One has $t<p\le C-L$, $p\ge A$ and $Q_i(p+)\ge P$.
For all such $p$ one has
\[
 L-(C-P)\le\frac{(P-p)^2}{2(A-L)}.
\]
If $p>A$ then
\[
 Q_i(p-)\le C-L,\quad
 C_j(x,y)=x+y\quad\text{a.e. on }x\in I,\ C-x<y<L.
\]
Thus an upgrade shorter than $L$ requires a jump on the
opposite side of the reciprocal relation, allowing also a
right jump at $A$ from the reserve level.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:floor29}, $P>C-L\ge Q_i(t)$.
For almost every $x\in I$ put $p=Q_j(x)$ provisionally.
Then $p>t$ by the inverse relation if $t>A$, and directly
if $t<A$. For $C-x<y<L$ the reverse menu has first price
$p$ by Theorem~\ref{thm:floor29}. Write $S=C_j(x,y)$.
Assume $p>A$. Choose $x<d<P$ and a positive area of
witnesses $(u,z)$ with
\[
 u>d,\qquad C_j(u,z)<H<t+r,\qquad C_j(u,z)-B_j(u,z)<t
\]
using \eqref{eq:asymallprice} and some fixed $H$.
For almost all $v>t$, $v+w>H$, one has $P_i(v,w)\ge d$.
Indeed the witnesses give the first good to these buyers
by discount, or equivalently use \eqref{eq:asymallprice}.

If $S>x+y$, add to the reverse menu $(1,\beta)$ at
$p+\beta c$ with $0<c<S-p$ and $p+c>x+y$.
Strict winners have $v>t$ for small $\beta$ and
$v+w>p+c>x+y>C\ge t+r>H$.
The opposing first singleton is excluded by $P_i(v,w)\ge d>x$,
the second by $y<L$, and the bundle by
$C_i(v,w)\ge v+w>x+y$. This contradicts the strict gain
of Section~\ref{sec:lotterytest}. Hence $S=x+y$ by bundle
dominance, and $p+L\le C$ by letting $y\downarrow C-x$.

Also $Q_i(p-)+L\le C$. Otherwise choose $y$ close enough
to $C-x$ that $Q_i(p-)+L>x+y$. Repeat the lottery with
$H<p+c<S$. Winners have $v>p-\epsilon$ for arbitrarily
small $\epsilon>0$ by taking $\beta$ small. The opposing
bundle is now excluded by $C_i(v,w)\ge Q_i(v)+L>x+y$.
The singleton exclusions are unchanged. The comparisons
hold on regular slices by the countable conditional tests
of Section~\ref{sec:contact}. Witness thresholds and
intermediate margins may all be chosen rationally.

If two regular points $x_1<x_2$ in $I$ gave
$Q_j(x_1)<Q_j(x_2)=p_2$, then $p_2>A$. For almost every
$v$ strictly between those prices one has $Q_i(v)\ge x_1$
by monotonicity and the inverse relation. This contradicts
$Q_i(p_2-)\le C-L$. Thus $Q_j$ is constant throughout $I$
by monotonicity. The inverse relation gives $Q_i(p+)\ge P$
also when $p=A$. Finally apply Theorem~\ref{thm:quadratic33}
at $P$, using left continuity to get $Q_j(P)=p$ and rationalize the square root.
\end{proof}
\subsubsection{An exact bundle formula below a moving threshold}
\label{sec:moving33}
Continue to assume discount and bundle dominance, without
ordering singletons. In physical order $X,Y$ write
$P,B,C$ against $(t,r)$, and $q=q_i(t)$, $Q=Q_i(t)$,
$d=d_i(t)$. Use $H_i(t)$ from Section~\ref{sec:nocross29}.

\begin{proposition}[The bundle price below a moving threshold]\label{prop:moving33}
For almost all $t$ with $q>A$ (hence $t>A$ by
Theorem~\ref{thm:reserve33}) one has
\[
 \min\{H_i(t),q+1/2\}=\min\{d,q+1/2\}.
\]
For almost every $r<1/2$ at each such regular $t$,
\[
 d<q+1/2\quad\Longrightarrow\quad C=\max\{d,t+r\}.
\]
For any $t$ up to a null set, $r<1/2$ and $P>Q$ imply
$C=t+r$ almost everywhere.
\end{proposition}
\begin{proof}
For $r<1/2$ the proof of \eqref{eq:asymfloor} works with
$m=1/2$ by Theorem~\ref{thm:min29}. If $P>Q$ and $C>t+r$,
the lottery or cut in the proof of Theorem~\ref{thm:min29}
gives a strict gain. Indeed when $C>P$ use
$\max(0,t+r-P)<c<C-P$ in the lottery of
Section~\ref{sec:lotterytest}. Winners have $x>Q$ for
sufficiently small lottery weight and $x+y>t+r$. If
$C=P>t+r$, cut the price slightly, keeping it above
$\max(Q,t+r)$. The same exclusions hold.

Suppose $q>A$ and $d<q+1/2$. If $C>\max(d,t+r)$ it thus
remains to treat $P=q$. Choose
\[
       \max(d,t+r)<q+c<C,\qquad d<h<\min(q+c,q+1/2).
\]
Here $c>0$ since $d\ge q+L$ by Theorem~\ref{thm:floor29}.
On a positive area of reports $(u,z)$ we have
$u>t$, $C_i(u,z)<h$, hence
$C_i(u,z)-B_i(u,z)<h-1/2$.
Thus almost every $(x,y)$ with $x>h-1/2$ and $x+y>h$
faces a reverse price $P_j(x,y)>t$. Indeed the witnesses
force a first award to $(x,y)$ at every such $(u,z)$,
so feasibility and discount give
$P_j(x,y)\ge\operatorname{ess\,sup}u>t$ over the witnesses.
Add the option $(1,\beta)$ at $q+\beta c$. For small $\beta$
strict winners have $x>h-1/2$ and $x+y>q+c>\max(h,t+r)$.
This excludes the reverse first singleton as just shown, the
reverse bundle by sum dominance, and the second singleton
by $r<1/2$. The strict lottery gain proves the formula
since $C\ge d$ almost everywhere.

Finally take $t$ at continuity of $d_i$. For $A<x<q$, $q_j(x)<t$ by the definition of $q$.
For any $0<y<\min(1/2,d-q)$ we have $D_j(x+y)<t$,
using $d_i(t-)=d$. Thus $P_j(x,y)<t$ by
\eqref{eq:asymfloor}. Thus the strip test proves $H_i(t)\ge\min(d,q+1/2)$.
If $d<q+1/2$, the same witnesses $u>t$, $C_i(u,z)<h$
used above with $d<h<q+1/2$ exclude $P_j(x,y)<t$ whenever
$x>h-1/2$ and $x+y>h$. Thus $H_i(t)\le h$ as $h\downarrow d$.
All comparisons can use countably many strict margins and
regular slices as in Section~\ref{sec:contact}.
\end{proof}
\subsubsection{Paired price floors and the location of the largest discrepancy}
\label{sec:balance33}
Keep discount and bundle dominance. Choose one ordering of the
bidders and one ordering of the goods. Group the four orientations
into a forward pair $(i,X),(j,Y)$ and a reverse pair $(j,X),(i,Y)$.
Either pair may be taken as forward. In each oriented calculation
call the first forward price $P$ at $(t,r)$ and the corresponding
reverse price $p$ at $(x,y)$. The reverse second price $D$ is
the other forward price, with reversed physical order. Define
\[
 \Delta=\max\left(0,\ \max_{\rm reverse}\max_{A\le x<1}
                     (q_j(x+)-x)\right).
\]
Here $j$ and the first good run over the reverse pair. Extend
at one by the left limit as in Section~\ref{sec:maxgap29}.
No equality of the two bidders' menus is assumed.

\begin{theorem}[Paired price floors]\label{thm:balance33}
For each forward orientation, $P(t,r)\ge t-\Delta$ almost
everywhere on the entire square. If $\Delta>0$ and $a$ is
the rightmost maximizing coordinate in the pair, then
\[
               a\ \ge\ A+\frac{L}{1-L}\Delta>A .
\]
At least one choice of pairs must have $\Delta>0$.
\end{theorem}
\begin{proof}
First $Q_i(t)\ge t-\Delta$ by the inverse relation. Indeed a
strict violation would give $A<x<t-\Delta$ and $q_j(x)>t$
on a positive length, impossible. The almost-everywhere
statement suffices, or one can use left continuity. Thus for
$0\le d\le\Delta$ with $w=L-\Delta+d>0$ one has
\[
                  C_i(t,r)\ge t-d+w
\]
by Theorem~\ref{thm:floor29}.

In both forward orientations raise $P$ to at least $t-d$
with the bundle price fixed. This preserves discount and
keeps $P\le C$. A new second award can only replace a first
singleton with a bundle. It requires
\[
             x+y>C\ge t+r,\qquad y>C-(t-d)\ge r+d.
\]
Thus $D$ after the other forward increase exceeds $r$,
and reverse bundle dominance precludes a bundle. This is
the reason to vary both menus together.

Simultaneously, in each reverse orientation on $x>A$,
$q_j(x)>x+d$, $y<w$, cut
\[
                p'=x+d,\qquad S'=\min(S,D+x+d).
\]
Here $D\ge1/2>y$, so the same conditional menu does not undergo
a forward increase. The new reverse prices still obey
$S'\ge x+y$. If $S-D\le x+d$ only a first singleton may be
added. Otherwise one reaches separate prices, and at any new
bundle $r>D$ already guaranteed the second item. New first
awards require $t>x+d$. The opposite forward price then
exceeds $x$, and $C\ge t-d+w>x+y$ prevents a competing
bundle. If that opposite menu was itself subject to a reverse
cut in the other physical order, its first price is unchanged
and exceeds $x$ since $t-d>x$ and no forward rise was needed.
In fact that overlap would require $t<w$ while $t>x>A$.
This proves joint feasibility after the simultaneous repair.

For each orientation put
\[
 E=\{(x,t): A<x,\ x+d<t<q_j(x)\},\qquad
 v(x,t)=|\{r:P(t,r)<x\}|.
\]
The positive loss rate on a forward rise through $x$ is at most
$(3x-2)_+$ by the discounted derivative, since $C-x\le1$.
If $A<x<t-d$ and $P<x$, the inverse relation places $(x,t)$
in $E$ up to a null set. Conversely $v\ge L$ there by
Theorem~\ref{thm:floor29}. Each reverse cut passes through
$t$ on $0<y<w$, since $p\ge q_j(x)$. If $t>S-D$ the gain
rate is $(3t-2)(S-t)$, and $S-t\ge v$ since otherwise
$r>S-t$ on a positive length with $P<x$, causing conflicting
first awards in the old auction. If $t<S-D$ separate prices
give rate $2t-1\ge(3t-2)v$. The uncounted cuts have nonnegative
gain. These are volume integrations, so equalities at individual
levels do not contribute. Hence
\[
 \sum_{\rm forward}\int_E v(x,t)\,[w(3t-2)-(3x-2)]\,dx\,dt\le0 .
\]
At $d=\Delta$ the regions are empty up to null sets. All
nontrivial rises must then be below $A$, giving strictly
positive gain if needed on positive measure, by $C>P$ along
the rise. This proves the price floor including low reports.
If both choices of pairs had zero discrepancy the high
singleton comparisons would hold, contrary to
Corollary~\ref{cor:gone29}.

For $\Delta>0$ at least one $E$ has positive area for every
$d<\Delta$ sufficiently close to $\Delta$, by monotonicity
and the right limits. As $d\uparrow\Delta$ we have
$t-x\to\Delta$ uniformly. Every accumulation point of $x$
in these regions is a maximizing coordinate by upper
semicontinuity, hence is at most $a$. If
$(1-L)(a-A)<L\Delta$ both integrands are strictly positive
on their respective regions for all sufficiently late $d$.
This contradicts the inequality.
\end{proof}
\subsubsection{Simultaneous lottery changes at a maximum}
\label{sec:taper33}
Retain the paired orientations and assumptions of
Theorem~\ref{thm:balance33}, with $\Delta>0$. In each forward
orientation write $P,B,C$ against $(t,r)$ and $p,D,S$ in reverse
against $(x,y)$. In particular $D$ is the first price in the
other forward orientation. Write $a$ for the rightmost maximizer
in the pair, and put
\[
 c(d,w)=\frac{11/8+w/2-3d/2-d^2/2}{2(1-d)}.
\]
\begin{proposition}[A simultaneous lottery change at a maximum]\label{prop:taper33}
One necessarily has
\[
          (c(\Delta,L)-L)(a-A)\ge L\Delta .
\]
\end{proposition}
\begin{proof}
Take $0<d<\Delta$ sufficiently close to $\Delta$ and
$w=L-\Delta+d$. Put $g=t-d$.
On forward slices where $P<g$, use an increment $e=g-P$
and the onset
\[
       z=\begin{cases} w & r<1/2,\\ r+d & r\ge1/2 .\end{cases}
\]
For $u=C-P$ we have $u-z\ge e$.
Indeed $C\ge Q_i(t)+L\ge t-\Delta+L$ by the inverse
relation and Theorem~\ref{thm:floor29}, and $C\ge t+r$.
Use the tapered utility
\[
 \max\{0,y-B,x-P+(y-u)_+-eG(y)\},\qquad
 G(y)=\min\{1,(u-y)_+/(u-z)\}.
\]
The last branch has second slopes $0,e/(u-z),1$ and is
a maximum of admissible planes, including when the middle
slope is one. It cannot add first awards. New second awards
can only replace old first singletons and require
$x>P$, $z<y<u$. Indeed at $y<u$ the second singleton is
inactive and at $y>u$ the original utility is unchanged.

In reverse, on $x>A$, $q_j(x)>x+d$, $y<w$ set
\[
           p'=x+d,\qquad S'=\min(S,D+x+d)
\]
and leave $D$ fixed. This does not overlap the forward
modification of $D$ since $D\ge1/2>y$. If $S-D>x+d$
the result is separate pricing and any new bundle replaces
a sale already including the second item. Otherwise only
first singleton sales can be added. A new first sale
requires $t>x+d$. No forward first sale can then occur:
$y<w\le z$ on the altered slices and $C\ge t-d+w>x+y$
on all slices, with the new first price at least $t-d$
below the onset.

We verify that the two forward tapers work together.
At a new second award when $r<1/2$, the reverse buyer
cannot have had a second singleton by the floor or a bundle
against the old first sale. No reverse change adds this
second item. When $r\ge1/2$, a new second award requires
$y>r+d$ and
\[
 x>t-d-\alpha(y-r-d),\qquad \alpha=e/(u-z)\le1 .
\]
Thus $x+y>t+r$. Since $x>P\ge1/2$, the opposite taper
against $(x,y)$ has onset $x+d$ when active. The reverse
buyer cannot obtain a bundle by $S\ge x+y>t+r$.
If $D\ge y-d$ it cannot buy the second singleton either.
Otherwise its tapered branch for this item is strictly
negative: at $t\le x+d$ its value is $r-y+d<0$,
and above $x+d$ it increases at rate at most one, giving
an upper bound $r+t-x-y<0$. This proves feasibility
in both directions, up to the usual simultaneous repair.

In one orientation set
\[
 E=\{(x,t):x>A,\ x+d<t<q_j(x)\},\qquad
 v(x,t)=|\{r:P(t,r)<x\}|.
\]
On $E$ one has $L\le v\le1-d$ almost everywhere:
$q_i(t)<x$ implies $P=Q_i(t)<x$ on $r<L$, and
$P<x$ implies $t+r\le C\le P+1<x+1$.
Each reverse cut passes through level $t$ on $0<y<w$.
At $t>S-D$ the gain rate is $(3t-2)(S-t)$ and
$S-t\ge v$ since any positive length with $P<x$ and
$r>S-t$ would give both bidders the first item.
At $t<S-D$ the moving prices are separate and the rate
is $2t-1\ge(3t-2)v$. Hence the gain is at least
$w\int_E (3t-2)v\,dx\,dt$.

As in Theorem~\ref{thm:one-sided-drop}, the exact loss of
the forward taper is
\[
 \int_0^u [(3P-2)eG(y)+3e^2G(y)^2/2]\,dy
 \le \frac{1+z}{2}\int_P^g (3x-2)_+\,dx .
\]
Here use $G^2\le G$ first, then take the positive part
of the price integrand and use
$\int_0^u G=(u+z)/2\le(1+z)/2$. Thus the bound
includes prices below $A$. The positive contributions are
supported on $E$ by the inverse relation.
For $x>A$, $P<x$ describes an initial interval in $r$
up to null sets by \eqref{eq:asymallprice}.
The mean of $(1+z)/2$ on such an interval of length $v$
is at most its mean on $(0,1-d)$ by monotonicity.
This equals
\[
 \frac{(1+w)/2+\int_{1/2}^{1-d}(1+r+d)\,dr}{2(1-d)}
       =c(d,w).
\]
Adding both orientations, optimality requires
\[
 \sum\int_E v\,[w(3t-2)-c(d,w)(3x-2)]\,dx\,dt\le0.
\]
At least one region $E$ has positive area for every $d<\Delta$
by right continuity of the right-limit schedules. As
$d\uparrow\Delta$ any limiting first coordinate of points
of these regions maximizes the right-limit discrepancy by
upper semicontinuity. Also $t-x\to\Delta$ uniformly
there. Since $c(\Delta,L)>L$, failure of the claimed
inequality would make the brackets uniformly positive
for all sufficiently late $d$, a contradiction.
\end{proof}
\subsubsection{Using the local bundle price in the paired change}
\label{sec:variable33}
\begin{theorem}[A bound of $7/50$ on price gaps under discount and bundle dominance]\label{thm:variable33}
Under the hypotheses of Theorem~\ref{thm:balance33}, in either
choice of pairs $\Delta<7/50$. In particular, without any symmetry
or singleton comparison, each physical singleton price exceeds the
corresponding rival value minus $7/50$, almost everywhere.
\end{theorem}
\begin{proof}
Suppose $\Delta\ge7/50$. As in Proposition~\ref{prop:taper33},
take $0<d<\Delta$, $\theta=\Delta-d$ small, $g=t-d$ and
$E=\{(x,t):x>A,\ x+d<t<q_j(x)\}$. Keep the variable width
$v=v(x,t)$ of that proposition. Use
$d_i(t)=\operatorname*{ess\,inf}_{u>t,r}C_i(u,r)$.
Define
\[
 h(t)=\min(1/2,d_i(t)-g),\qquad
 z=\begin{cases}h(t)&r<1/2,\\ r+d&r\ge1/2.\end{cases}
\]
By Theorems~\ref{thm:balance33} and~\ref{thm:quadratic33},
\[
 d_i(t)-g\ \ge\ d+A-\sqrt{2/9+\Delta^2}
       \ >\ 157/500
\]
for sufficiently small $\theta$, since
$A+\Delta-\sqrt{2/9+\Delta^2}$ is increasing and exceeds
$157/500$ at $7/50$.
On $P<g$ use the taper of Proposition~\ref{prop:taper33}
with the new $z$. It is legal since $C-g\ge z$.
For the corresponding reverse changes at $x>A$, $y<1/2$,
$q_j(x)>x+d$ put
\[
 m(x,y)=\max\{x+d,\operatorname*{ess\,sup}_{C_i(u,s)<x+y}u\},
 \quad p'=\min(p,m),\quad S'=\min(S,D+m),
\]
using zero for an empty supremum. Keep $D$ fixed.
These changes add no second award and do not overlap the
other forward taper.

A new reverse first sale requires $t>m$, so $x<g$ and
$x+y\le d_i(t)\le C$ almost everywhere. With $P\ge g$ no
forward first sale can occur. On a tapered slice it cannot occur
at $y\le z$, since the full rise is then in force. If $y>z$,
we must have $r<1/2$ and $z=d_i(t)-g$. The tapered branch
starts at $x-g$ at $y=z$ and increases at rate at most one.
Thus a sale requires $x+y>d_i(t)$, again impossible.
The check for new second awards in
Proposition~\ref{prop:taper33} applies unchanged: on $r<1/2$
there is no competing old second singleton, and on $r\ge1/2$
the onset is still $r+d$. The simultaneous repair applies.

For every crossed pair $(x,t)\in E$ the reverse cut crosses
$t$ for $0<y<h(t)$ up to null sets: indeed $x+y<d_i(t)$
so $m(x,y)\le t$, with equality negligible by Fubini.
As in Proposition~\ref{prop:taper33} the gain per $dx\,dt$
is at least $(3t-2)vh(t)$.
There is a further gain if $v>7/10$. On $0<y<1/12$,
the reverse second price $D$ is at most $A$ because the only
competing purchase is the first singleton, by the upgrade
floor of Theorem~\ref{thm:quadratic33} and
Section~\ref{sec:purestrip}. Also $p=q_j(x)$ by
Theorem~\ref{thm:floor29}. Thus $S-t\le A+\theta<v$
for sufficiently small $\theta$. Necessarily $S-D>t$ almost everywhere (the equality is null by Fubini),
since otherwise the old capacity test gives $S-t\ge v$.
The rate on this strip is $2t-1$. Since $v>A$, the extra
gain per $dx\,dt$ is at least
\[
        [2t-1-(3t-2)v]/12\ge(1-v)/12.
\]

\paragraph{The bound on the cost.}
Write $h=h(t)$, $u=C-P$. We need a sharper bound when $h<1/2$.
On almost every changed slice with $t>A$, $q_i(t)>A$
and $h<1/2-\theta$, one has
\begin{equation}\label{eq:localcost33}
                 u\le\max(h,r+d)+\theta .
\end{equation}
Indeed, with $H_i$ the first-item barrier of
Section~\ref{sec:nocross29}, $H_i(t)\le d_i(t)$ here.
By definition there are later menus with $C_i$ arbitrarily
close to $d_i(t)=g+h$. Since $g+h<q_i(t)+1/2$ by
$g-q_i(t)\le\theta$, these later menus have first upgrade
below $q_i(t)$ by the singleton floor, so \eqref{eq:K29}
gives the asserted barrier bound.

Suppose $C-P>\max(h,r+d)+\theta$.
Choose $c$ strictly between these quantities and use
$(1,\beta)$ at $P+\beta c$. Its winners have
$y>c$, $x>P-\beta$ and $x+y>P+c$.
Here $P+c>g+h\ge H_i(t)$ since $P\ge t-\Delta$.
This excludes $p<t$ for small $\beta$ by the barrier and
the definition of $q_i(t)$. Also $D\ge y-\Delta>r$ by
Theorem~\ref{thm:balance33} in the other forward orientation,
and $S\ge x+y>P+c>t+r$. Thus the strict gain in
Section~\ref{sec:lotterytest} is impossible, proving
\eqref{eq:localcost33} for $g+h<q_i(t)+1/2$.
All these tests can use countably many rational parameters.

The loss bound in Proposition~\ref{prop:taper33} works
with $(u+z)/2$ in place of $(1+z)/2$. At each $(x,t)\in E$
it suffices to integrate this factor on $0<r<v$, the initial
interval where $P<x$, multiplying by $3x-2$.
If $q_i(t)\le A$, then $x-A<\theta$ because
$t-\Delta\le Q_i(t)$. The unit bound on the cost factor
therefore gives a strictly positive net gain per $v\,dx\,dt$
for small $\theta$.
If $h\ge1/2-\theta$, bound the mean cost factor by
$c(d,1/2)$ as in Proposition~\ref{prop:taper33}. This is
at most $41/50$ for all $0\le d\le1/3$, by the quadratic
formula or completing the square. Hence the net rate divided
by $v$ is at least
\[
     3dh-(1-3d)(41/50-h)>0
\]
for small $\theta$, since $x\le1-d$ and $d\to\Delta\ge7/50$.

In the remaining case $h<1/2-\theta$ implies
$g+h<q_i(t)+1/2$ since $q_i(t)\ge g-\theta$.
By \eqref{eq:localcost33}, the mean cost factor is at most
$h+\theta+J(v,d,h)$ where
\[
 J(v,d,h)=\frac{1}{v}\int_0^v
   (r+d-h)_+\left(\tfrac12+\tfrac12{\bf1}_{r\ge1/2}\right)dr.
\]
Thus after division by $v$ the net rate is at least
\[
  3dh-(1-3d)(J(v,d,h)+\theta)
       +{\bf1}_{v>7/10}\frac{1-v}{12v}.
\]
We check uniform strict positivity at all limiting arguments
$d=\Delta$, $\theta=0$, treating the two ranges of $v$
separately with their endpoints. The expression increases in $h$
so take $h_0=157/500$.
The function $J$ increases in $v$. For $v\le7/10$ use
$J(7/10,7/50,h_0)<4/25$ by direct integration and the
unit Lipschitz bound in $d$. Then
\[
 3dh_0-(1-3d)(4/25+d-7/50)>0\qquad(7/50\le d\le1/3)
\]
by substitution at the lower endpoint and positive derivative.
For $v\ge7/10$ use $v\le1-d$. Substitution $s=r+d$
shows
\[
 J(1-d,d,h_0)
 \le\frac{(1-h_0)^2/2-(1/2+7/50-h_0)^2/4}{1-d}.
\]
Indeed the integral has half weight below $s=1/2+d$
and can only increase if the lower limit is moved to zero and
the half-weight portion shortened. Since $(1-3d)/(1-d)$
decreases and $d/(1-d)$ increases, the net lower bound at
these limiting arguments is at least
\[
 3(7/50)h_0-\frac{29}{43}
 \left[\frac{(1-h_0)^2}{2}-\frac{(1/2+7/50-h_0)^2}{4}\right]
 +\frac{7}{516}>0.
\]
Compactness gives the strict bounds for sufficiently small
$\theta$ as claimed. The regions $E$ have positive combined
area and $v\ge L$ there. Summing contradicts optimality.
\end{proof}

\begin{corollary}[A bound of $2/15$ on price gaps under discount and bundle dominance]\label{cor:finwidth33}
Under the same assumptions both pairs satisfy $\Delta<2/15$.
Thus every singleton price exceeds the corresponding rival
coordinate minus $2/15$. For either item the upgrade exceeds
$A-\sqrt{6}/5>17/100$ almost everywhere.
\end{corollary}
\begin{proof}
First apply Theorem~\ref{thm:variable33} in both directions.
Then $Q_j(s)\ge s-7/50$ and Theorem~\ref{thm:quadratic33}
at the first price gives $C-P\ge A-\sqrt{2/9+(7/50)^2}>17/100$.
The monotone schedules extend the needed bound to every $s$ by
left continuity. Repeat the preceding proof for $\Delta\ge2/15$,
now using the longer strip $0<y<17/100$ for the extra gain,
and $h_0=31/100$. This is permitted since
$A+2/15-\sqrt{2/9+(2/15)^2}>31/100$.
The large-height limiting margin is at least $1/125$.
For $v\le7/10$ one has $J(7/10,2/15,h_0)<4/25$ and the
same increasing quadratic lower bound with $2/15$ in place
of $7/50$ is positive. For $v\ge7/10$ the last display becomes
\[
 3(2/15)h_0-\frac{9}{13}
 \left[\frac{(1-h_0)^2}{2}-\frac{(1/2+2/15-h_0)^2}{4}\right]
 +\frac{17}{100}\frac{2}{13}
 =\frac{1791}{520000}>0.
\]
This excludes the indicated range, including all jumps. Apply
Theorem~\ref{thm:quadratic33} once more using the two strict
bounds to conclude.
\end{proof}
\subsubsection{Strict width requires a jump on both sides}
\label{sec:stairs33}
Assume discount and bundle dominance, with no ordering of the
individual prices. Retain the left-continuous inverse schedules
$q_i,q_j$ and the right-continuous nondecreasing floor $d_j$.
Write $M_\pm(a)$ for the quantities of
Proposition~\ref{prop:one-sided} at $a$.

\begin{proposition}[Jumps on both sides of a strict width]\label{prop:stairs33}
Suppose $A<a=q_i(b)<b\le1$, $q_j(a+)=b$ and
$d_j(a)-b<M_+(a)$. If $b<1$, then $q_i(b+)>a$.
In particular if $d_j(a)-b<M_-(a)$, then $b<1$, $q_i$ is constant
at $a$ on a left neighborhood of $b$ and jumps strictly up at
$b$, while $q_j$ jumps at $a$ and is constant at $b$ on a
right neighborhood of $a$.
\end{proposition}
\begin{proof}
In the stronger case $d_j(a)-b<M_-(a)$, an approach to $a$
strictly from below is impossible by
Theorems~\ref{thm:noplateau29} and~\ref{thm:min29}, since
$d_j(a-)\le d_j(a)$ and $W(R)\ge1/2$.
If $b=1$ and $q_i$ has a left plateau, use
Proposition~\ref{prop:asymatom29} directly to exclude this.
The case $b=1$ without a plateau is excluded whenever
$d_j(a-)-b<M_-(a)$.

Suppose now $b<1$ and $q_i(b+)=a$. The inverse relation
$q_j(a+)=b$ implies $q_i(t)>a$ for all $t>b$.
Hence there is a strictly decreasing sequence of
values $a_n\downarrow a$ taken at coordinates $t_n\downarrow b$.
Let $b_n$ be the rightmost coordinate with $q_i(b_n)=a_n$.
It exists by left continuity and $b_n\downarrow b$, since
$b\le t_n\le b_n\le t_{n-1}$. The inverse relation gives
$q_j(a_n+)=b_n$. For all large $n$,
\[
 A<a_n<b_n,\qquad d_j(a_n)-b_n<M_+(a)\le M_-(a_n),
\]
by right continuity of $d_j$. Thus $q_i$ has a left plateau
at each $b_n$, by the first argument above. Apply
Proposition~\ref{prop:asymatom29} to these plateaus. It gives
numbers $1/2<U_n<A$ with $H_i(t)\to a_n+U_n$ from the
left at $b_n$. Fix $\theta$ strictly between
$(a-A)/(b-A)$ and one, and drop finitely many terms so that
$(a_n-A)/(b_n-A)<\theta$. For every $n$, there is a
$\sigma_n>0$ with
\[
 p_j(x,y)\ge b_n+\sigma_n\quad
  \text{for almost every }x>a_n,\quad y>\theta U_n .
\]
Indeed a positive area of later menus has $k_i=a_n$ and
$B_i<\theta U_n$, and one can restrict to $t>b_n+\sigma_n$.
Here $p_j$ denotes the reverse first price.

Take a subsequence along which $U_n$ converges to $U_*$. For each
fixed $m$ on this subsequence and all sufficiently large $n$ on it,
$b_n<b_m+\sigma_m$, $a_n>a_m$. At a regular point $t$ on the
left plateau of $b_n$, the definition of $H_i(t)$ only tests
$x$ arbitrarily close to $a_n$ from below with $p_j(x,y)<t$.
Such witnesses have $y\le\theta U_m$. Consequently
$H_i(t)\le a_n+\theta U_m$ and $U_n\le\theta U_m$.
First send $n$ to infinity, then $m$ to infinity along the same
subsequence. This gives $U_*\le\theta U_*$ despite $U_*\ge1/2$.

Finally, the claimed behavior of $q_j$ in the stronger case follows
by the inverse relation from the plateau and jump of $q_i$.
\end{proof}

\begin{proposition}[The height at a plateau]\label{prop:poststairs33}
In the plateau case of Proposition~\ref{prop:asymatom29}, assume
$R<M_+$. Then
\[
     U=R+\Delta .
\]
In fact for almost every $t$ close enough to $b$ from below and
almost every $b+R-t<r<M_+$, the first price is strictly above $a$
and $C_i(t,r)=t+r$.
\end{proposition}

\begin{proof}
Write $(p,D,S)$ at reverse reports $(x,y)$, and $(P,B,C)$
at forward reports $(t,r)$. Take $t$ close enough to $b$ from
below that $q_i(t)=a$ and $t>b+R-M_+$. For $t+r>b+R$ and
$r<M_+$, a positive area of reverse menus has $x>a$ and
$S<t+r$ by $d_j(a)=b+R$. On these menus $D\ge M_+>r$
and the reverse bidder strictly prefers some purchase containing
the first item. Hence $P>a$ by discount and capacity.

Suppose $C>t+r$. If $C>P$, choose
$\max(0,t+r-P)<v<C-P$ and add $(1,\beta)$ at $P+\beta v$.
For small enough $\beta>0$ all strict winners have
$x>a$ and $x+y>P+v>t+r$. This excludes a reverse first
singleton since $q_i(t)=a$, a second singleton since $D\ge M_+$
on $x>a$, and a bundle by sum dominance. The strict gain of
Section~\ref{sec:lotterytest} is impossible.
If $C=P$, cut $P$ slightly while keeping it above
$\max(a,t+r)$. The same exclusions hold on new sales and
the gain is strict by the derivative just below the initial price.
Thus $C=t+r$. Finally Proposition~\ref{prop:asymatom29} and
Proposition~\ref{prop:nocross29} give $C\ge H_i(t)$ even on
these later second coordinates. Letting $r$ approach
$b+R-t$ from above gives $H_i(t)\le b+R$, and then
$a+U\le b+R$ follows by letting $t$ increase to $b$.
Conversely, letting $r$ increase to $R$ and $t$ increase to $b$
through the old plateau, where $C=H_i(t)$, sum dominance gives
$a+U\ge b+R$.
\end{proof}

\begin{corollary}[Plateaus and the largest discrepancy]\label{cor:plateauMaximum33}
At every plateau covered by Proposition~\ref{prop:poststairs33}, the
opposite schedule has
\[
 \operatorname*{ess\,sup}_{t>b}(q_i(t)-t)
 \ \ge\ R-W
 \ \ge\ \Delta\left(\frac{2W}{a-A}-1\right)>2\Delta .
\]
In particular, a maximum of the positive first-price discrepancy
over both orientations cannot be at such a plateau.
\end{corollary}
\begin{proof}
Take regular points $t>b-\rho$, $r>R-\rho$ along which
$B_i(t,r)\to W=W(R)$ as $\rho\downarrow0$. These can be
taken in sets of positive measure. Since $W<A$, identity
\eqref{eq:K29} and sum dominance give
\[
 q_i(t)\ge k_i(t,r)=C_i(t,r)-B_i(t,r)\ge t+r-B_i(t,r).
\]
Theorem~\ref{thm:one-sided-drop} and $U=R+\Delta$ give
$R-W\ge\Delta(2W/(a-A)-1)>2\Delta$, using $W\ge1/2$
and $a<1$. The selected coordinates thus have $t>b$ up
to null sets for small $\rho$, since $q_i(t)\le a$ on
$t\le b$. This proves the claim.
\end{proof}

\paragraph{Which jumps survive without bundle dominance?}
Assume discount only. The conclusions of
Proposition~\ref{prop:stairs33} still hold if
\[
                  (a-A)/(b-A)<30/31.
\]
Indeed the nonplateau exclusion under the stronger width
hypothesis follows directly from Theorem~\ref{thm:noplateau29}.
At the plateaus used in the argument (including all sufficiently
late $a_n,b_n$), Theorem~\ref{thm:one-sided-drop} gives
\[
 U\ge \left(2\frac{b-A}{a-A}-1\right)W
    >\frac{16}{15}\frac{15}{32}=\frac12.
\]
The proof of Proposition~\ref{prop:asymatom29} then gives
$H_i(t)\to a+U$ on the final part of the plateau and the same
positive-area assertion about $k_i=a$, $B_i<v$, omitting the
bound on $t+r$. For clarity, replace the separate comparison
$a,W$ throughout by $a,\max(W,1/2)$. It is feasible since
reverse second awards are excluded at $y>W$ by the future
second-price witnesses, and its revenue still strictly beats
the separate limit $a,U$. Uniform strict discount, the lottery
comparison and the paired-plane test therefore work unchanged.
The rectangular exchange there uses $M_+\ge R$ for the reverse
second price, $d_j(a)=b+R$ for the reverse bundle, and the
barrier implication $k_i<a\Rightarrow C_i\ge a+U$ for $t>b$,
each available without comparing $C_i$ to $t+r$. Only the
inference $t+r<a+v$ from $C_i=a+B_i<a+v$ is discarded.
These later menus still force $p_j(x,y)>b$ by a fixed positive
margin on $x>a$, $y>v$ for each fixed admissible $v$, as required
by the preceding subsequence argument.

\paragraph{The equal-width endpoint.}
Return to discount and bundle dominance, and suppose that
$\Delta=b-a>0$ is maximal over both orientations for the
first item. Consider a plateau under
Proposition~\ref{prop:asymatom29} with $R=M_+$ and the
strict witness condition \eqref{eq:strict-witness}.
Set $G=U-R-\Delta$. Then
\[
 G>\Delta,\qquad
 X_*:=\lim_{\rho\downarrow0}\operatorname*{ess\,sup}
 \{x>a:S(x,y)<b+R+\rho,\ S(x,y)-D(x,y)<b\}\ \ge a+G.
\]
In particular, on every $a<x<X_*$ the reverse floor has
$d_j(x)=b+R$. For almost every reverse report with
$a<x<X_*$ and $x+y>b+R$ one has
\[
                 D(x,y)\ge\min(A,x+y-b).
\]
Yet for every $e>0$ there is a positive area of reports with
\[
 x>X_*-e,\quad y>a+U-X_*-e,\quad
 D<R+e,\quad S-D>b+G-e .
\]
Thus the first upgrade required at high sums on the right
is strictly separated from the upgrades producing the floor
on the left.

Indeed, the $W$ witnesses in the proof of
Corollary~\ref{cor:plateauMaximum33} still give $R-W\le\Delta$,
without using the equality for $U$. Thus
$U-W\ge2\Delta W/(a-A)>3\Delta$ proves $G>\Delta$.
In particular $R<A$. By sum dominance $X_*\le b+R$.
For any $x<X_*$ and $s>b+R$, one has $K_j(x,s)\le b$,
where $K_j$ denotes \eqref{eq:K29} in the reverse orientation.
Indeed there is positive area with first coordinate greater than
$x$, bundle price below $s$ and first upgrade strictly below $b$.
Apply \eqref{eq:K29} on this area and use the two monotonicities
of $K_j$. This gives the asserted inequality on $D$ and the
floor assertion follows from the definition of $X_*$.

There are regular forward points with $t\uparrow b$, $r\to R$
from above and $P>a$. To see this, for arbitrarily small
$h>0$ take a positive area of reverse witnesses having
$S<b+R+h$ and $S-D<b-\eta$ for some $\eta>0$.
Use $b-\min(h,\eta)<t<b$ and $R+2h<r<R+3h$.
These witnesses require a reverse first award.
On all such regular points $P\le X_*+o(1)$, uniformly as
$h\downarrow0$, by \eqref{eq:asymallprice} and $q_i(t)=a$.
In fact $P\to X_*$ can be arranged by requiring the reverse
witnesses to have first coordinate above $X_*-h$ before
choosing $\eta$. Also
$C\ge H_i(t)=a+U-o(1)>t+r$ by the plateau and
Proposition~\ref{prop:nocross29}.

At each such point $C>P$, since otherwise the small first-price
cut in Proposition~\ref{prop:poststairs33} works even without
$D>r$. Only the reverse first singleton and bundle need to be
excluded for a new first singleton.
For $0<v<C-P$, apply the lottery test at $P+\beta v$.
The reverse first singleton and bundle are excluded for small
$\beta$ whenever $P+v>t+r$ and $P-\beta>a$.
Thus for $v$ arbitrarily close to $C-P$ from below and
arbitrarily small $\beta>0$, a positive area must have
$x>P-\beta$, $y>v$, $x+y>P+v$ and $D\le r$.
On these sets $D<A$ for late points, so
$S-D\le q_j(x)\le x+\Delta$.
Consequently $y\le r+\Delta$, implying
$C-P\le r+\Delta$ and in the limit $X_*\ge a+G$.
The same sets have $S-D>P+v-r$ by sum dominance.
Choosing the forward points and then $v,\beta$ sufficiently
close gives all four inequalities with error $e$.

\paragraph{A quantitative alternative without bundle dominance.}
Assume discount only, maximality of $\Delta$ in both orientations,
a plateau as in part 2 of Proposition~\ref{prop:one-sided} with
$R<M_+$, and $U>1/2$. Define
\[
  D_*=\max_{\ell\in\{i,j\}}\operatorname*{ess\,sup}_{t,r}
             (t+r-C_\ell(t,r))_+ .
\]
Then
\[
 D_* \ \ge\ \Delta\left(\frac{W}{a-A}-1\right)
       \ >\ \frac{13}{32}\Delta .
\]
Indeed the plateau barrier proof above uses only $U>1/2$ and
$U>W$ for the separate comparison and yields $H_i(t)\to a+U$
with $C_i\ge H_i(t)$ on all second-coordinate slices up to null
sets. In the proof of Proposition~\ref{prop:poststairs33},
a strict excess $C>t+r+D_*$ is impossible by choosing
$P+v>t+r+D_*$, since now $S\ge x+y-D_*$. Thus
$U\le R+\Delta+D_*$. At the $W$ witnesses one has
$W\ge R-\Delta-D_*$ by \eqref{eq:K29}. Subtracting and
using Theorem~\ref{thm:one-sided-drop} proves the bound,
since $a-A<1/3$ and $W\ge15/32$.
In particular the hypothesis $U>1/2$ follows from
$(a-A)/(b-A)<30/31$.
\subsubsection{How a discrepancy can propagate to the other good}
\label{sec:exposure33}
Assume discounted menus and bundle dominance for a deterministic
maximizer against all lotteries. For each physical order use
$q_i,q_j$ of Section~\ref{sec:asymcontact} for the first good $X$,
and use $q_{iY},q_{jY}$ for the switched order.
Take the maximum in Section~\ref{sec:maxgap29} over both bidders
and both goods, and let $a$ be the rightmost maximizer over this
whole collection. Write $b=a+\Delta=q_j(a+)$ in an attaining
orientation. Assume
\[
 \Delta>0,\quad a>A,\quad q_i(b)=a,\quad q_i(t)<a\quad(t<b).
\]
No strict witness assumption is imposed. Write $P,B,C$ at $(t,r)$
and $p,D,S$ at $(x,y)$ as in Section~\ref{sec:maxgap29}. Define
\[
 U=\lim_{e\downarrow0}\operatorname*{ess\,sup}_{x>a-e,\ p(x,y)<b} y,
 \qquad
 V=\lim_{e\downarrow0}\operatorname*{ess\,sup}_{t>b-e,\ P(t,r)<a} r.
\]
Here and below empty essential suprema have value zero.

\begin{proposition}[A discrepancy carried to the other good]\label{prop:exposure33}
One has
\[
 V\ge 1/2,\qquad U\ge 1/2+\Delta.
\]
For every $U-\Delta<r<V$ one has
$q_{iY}(r+)\ge r+\Delta$. More precisely, the reverse menus
have essential limit points satisfying
\[
 (x,y,D,S,S-D)=(a,r+\Delta,r,b+r,b)
\]
when also $r<A$. For $r>A$ the first three coordinates of this assertion hold. Hence if $V>U-\Delta$, then $V\le a$,
and $q_{iY}(r+)=r+\Delta$ throughout
$\max(A,U-\Delta)<r<V$.
\end{proposition}
\begin{proof}
Theorem~\ref{thm:min29} and Theorem~\ref{thm:noplateau29}
give $d_j(a-)\ge b+1/2$. Indeed a smaller value would put
the contact in that theorem with $W(R)\ge 1/2$.
Thus for each $s<1/2$, almost everywhere for $t$ sufficiently
close to $b$ from the left and $r<s$, $P=q_i(t)<a$.
This follows from \eqref{eq:asymfloor} since $q_i(t)\uparrow a$
and $d_j(q_i(t))>t+s$. In particular $V\ge1/2$.

Fix $0<r<V$ with $r+\Delta>U$. For every $s<V$,
$P(t,z)<a$ almost everywhere on $t<b$, $z<s$.
Indeed there are positive areas with $P<a$ arbitrarily close
to $b$ and above $s$ in the second coordinate, and
$\max(A,P)$ is coordinatewise nondecreasing. The same argument
applies with $p,b,U$ at $x<a$. Also $C\le P+1$,
so $r+\Delta<1$ by sum dominance, applying the inequality
at second coordinates slightly larger than $r$.

We claim that for every $e>0$ there is a positive area with
\[
              x>a-e,\qquad y>r+\Delta-e,\qquad D<r+e .
\]
Suppose otherwise, shrinking $e$ if necessary so that the first
two conditions exclude $p<b$ by the definition of $U$.
Put $\rho=\min(e/10,(V-r)/10)$. The reverse bundle is also
excluded on $x>a-\delta$, $y>r+\Delta-\delta$, for all
$t<b$, $z<r+\rho$, if $\delta>0$ is small enough.
Indeed a reverse bundle requires $S<t+z<b+r+\rho$ and
$S-D<t$. The lower bound on $D$ gives $S-D<b-8\rho$.
Choose one regular forward menu with $b-\rho<t'<b$ and
$r+2\rho<z'<r+3\rho$, $P(t',z')<a$.
For $\delta<a-P(t',z')$ this menu gives the first good at
every such $x$, while the two strict inequalities on $S,S-D$
would give the reverse bidder the same good at $(t',z')$.
The claimed exclusion holds outside a null set.

Take regular forward menus with $t\uparrow b$ and $z$ close to
$r$, so $P\to a$ and $C\ge t+z$. Choose $c$ strictly between
$r+\Delta-\delta$ and $r+\Delta$ with $0<c<C-P$ on a
positive area of these menus. Add the option $(1,\beta)$
at $P+\beta c$ for sufficiently small $\beta>0$.
All its strict winners have $y>c$ and $x>a-\delta$, since
comparison with the empty option gives $x>P-\beta$.
There is no reverse demand on this set by the preceding
exclusions. Section~\ref{sec:lotterytest} gives a strict gain,
a contradiction. This proves the claim by the usual rational
tests and simultaneous repair.

Consequently $r\ge1/2$ by the singleton floor, and
$q_{iY}(r+)\ge r+\Delta$ by definition. Applying this at all
eligible $r$ proves $U\ge1/2+\Delta$. For $r\ge A$
maximality gives equality and $r\le a$. Thus $V\le a$
if $V>U-\Delta$.

It remains to locate the reverse menus. For $r<A$, a sequence
of regular points in the claim has $D<A$ eventually, so
$D\ge x+y-q_j(x)$ by \eqref{eq:K29} and sum dominance.
Rightmost maximality forces $x\to a$, $y\to r+\Delta$,
$D\to r$ and $S-D\to b$, as asserted.
For $r>A$, take $e>0$ so small that $r+e$ is in the indicated
open interval. Then $D<r+e$ implies $y\le r+e+\Delta$
almost everywhere by the equality at $r+e$.
Monotonicity of $\max(A,D)$ in $x$ allows the points
in the claim to be taken with $a-2e<x<a$ on sets of
positive area. They have $D\ge r-e$ almost everywhere
by the equality at $r-e$. This proves the remaining assertion.
\end{proof}

\subsubsection{An exchange that also moves the reverse bundle price}
\label{sec:reversebundle33}
Retain the hypotheses of Proposition~\ref{prop:exposure33}.
Suppose that
\begin{equation}\label{eq:barrier33high}
 \lim_{h\downarrow0}\operatorname*{ess\,inf}_{b-h<t<b,\,0<r<1}
 C(t,r)\ge a+U.
\end{equation}
In particular this holds under just the \emph{forward} uniform
strict witness assumption of Proposition~\ref{prop:maxgap29}.
Indeed $H_i(t)$ is then nondecreasing near $b$ on regular
coordinates, as in that proof, and $H_i(b-)=a+U$.
For the latter identity, the upper bound is immediate from
$q_i(t)\uparrow a$ and $p<t<b$. Conversely if
$H_i(b-)<a+U$, choose $y_0<U$ with $H_i(b-)<a+y_0$.
At the strict witnesses $k<a-\eta$, $P=q_i(t)$,
$C=H_i(t)$, every $x$ sufficiently close to $a$ from below and
$y>y_0$ obtains the first item. This gives $p\ge b$ there
by taking a sequence $t\uparrow b$, impossible.
Proposition~\ref{prop:nocross29} now gives
\eqref{eq:barrier33high}.

\begin{proposition}[An exchange that moves the reverse bundle price]\label{prop:reversebundle33}
Under \eqref{eq:barrier33high}, $V>U-\Delta$.
In particular no strict witness assumption on the reverse
bidder is needed when $V\le U-\Delta$.
\end{proposition}
\begin{proof}
Suppose $V\le U-\Delta$ and fix small $\epsilon>0$.
For almost every $t<b$ sufficiently close to $b$, on
$r<V-\epsilon$ we have
\[
          q_i(t)\le P<a,\qquad C\le a+U+o(1).
\]
The price bound follows from monotonicity as before. To see the
second bound, a fixed positive excess would allow the lottery
$(1,\beta)$ at $P+\beta c$ for $c>U$ with $P+c<C$.
Here $U<1$ may be assumed since $C\le P+1$.
Winners have $x>a-\delta$, $y>c$, with $\delta$ arbitrarily small.
Thus $p\ge b$, and $S\ge x+y>t+r$. To exclude $D<r$,
use $D\ge y-\Delta$ whenever $D<A$ by \eqref{eq:K29}.
For $D\ge A$ and $r\ge A$, $D<r$ would imply
$q_{iY}(r)\ge y$ in the essential sense, impossible by
the global maximality of $\Delta$. More explicitly
$D\ge\min(A,y-\Delta)$ always, and for $y>A+\Delta$,
$D\ge y-\Delta$ by testing all rational $r'>A$
with $D<r'$. These bounds apply for $x>A$.
The lottery gain is therefore strict, proving the stated
uniform estimate by fixed rational choices.

Put $T=b-h$, $I=(q_i(T),a)$, $J=(T,b)$ and
$E=\{(x,t)\in I\times J:q_i(t)<x\}$. For $t\in J$ raise
$P$ to at least $a$, and on $r\ge V-\epsilon$ raise $C$
by the same increment. These joint increases only remove awards.
On $r<V-\epsilon$ an additional second award requires an
old first singleton with $x>P$, $y>C-a\ge U-o(1)$.
The preceding bound on $D$ rules out a reverse second singleton,
and no reverse bundle was possible against the old first sale.

For $x\in I$, $0<y<U-\epsilon$, use the reverse prices
\[
        p'=\min(p,T),\qquad D'=D,\qquad S'=\min(S,D+T).
\]
Only an old or new first sale is possible at $t>T$ as far as
increases in item one are concerned. More precisely if
$k'=S-D>T$, the new prices are separate at $T,D$.
Every new bundle has $r>D$ and hence the second item was
already sold. If $k'\le T$ the change adds only first singletons.
A new first sale cannot conflict at $t\in J$ by the new
first prices and \eqref{eq:barrier33high}. For $t\ge b$
even the old forward menu is safe since $p<b$ on $x<a$,
$y<U$ by monotonicity and the definition of $U$. Thus the
simultaneous repair applies.

For $(x,t)\in E$, put $v(x,t)=|\{r:P(t,r)<x\}|$.
Every reverse cut passes level $t$ on the indicated $y$
strip by the inverse relation. If $t>k'$, then
$S-t\ge v(x,t)$: otherwise a positive length of $r>S-t$
with $P<x$ would require conflicting first sales. On this
part the reverse gain rate is $(3t-2)(S-t)$ at fixed $S$.
When $t<k'$ the path has separate prices and the gain rate is
$2t-1\ge (3t-2)v(x,t)$. All these statements hold almost
everywhere by Fubini. The net reverse gain is at least
\[
          (3T-2)(U-\epsilon)\int_E v(x,t)\,dx\,dt.
\]
The forward loss below $V-\epsilon$ is at most
$(3a-2)(U+o(1))\int_E v$. The remaining loss is at most
$O(\epsilon)|E|$, since $P<a$ requires $r\le V+\epsilon$
for small $h$ and joint increases have bounded rate.
For a uniform lower bound note that $P=q_i(t)$ on $r<L$
by Theorem~\ref{thm:floor29}, so $v\ge L$ almost everywhere
on $E$. This set has positive area for each small $h$.
Dividing by $\int_E v$, then taking $h\downarrow0$ and
$\epsilon\downarrow0$, gives $(3b-2)U\le(3a-2)U$,
impossible.
\end{proof}
\subsubsection{An absolute cap at contacts approached from below}
\label{sec:cap33high}
The next bound needs neither a maximality assumption nor
information about either schedule to the right of the contact.
\begin{proposition}[A cap at contacts under discount and bundle dominance]\label{prop:cap33high}
Assume discount and bundle dominance for a deterministic
optimizer among lotteries. If $A<a=q_i(b)<b\le1$ and
$q_i(t)<a$ for all $t<b$, then $b-a<7/40$.
\end{proposition}
\begin{proof}
Write $d=b-a$. As at the start of
Proposition~\ref{prop:exposure33}, $d_j(a-)\ge b+1/2$ and
on each strip $0<r<s<1/2$ one has $P=q_i(t)$ for almost
all $t$ sufficiently near $b$ from the left.
Then $C\le H_i(t)$ there by the lottery test. Indeed when
$H_i(t)<P+c<C$ for positive $c$, the strict winners
of the option $(1,\beta)$ at $P+\beta c$ have $x+y>P+c$
and $x>P-\beta$, excluding the first singleton for sufficiently
small $\beta$. The other two choices are excluded by
$D\ge1/2$ and $S\ge d_j(a-)-o(1)$ near and above $a$.
By $C\ge t+r$ this gives
$H_i(t)\ge b+1/2-o(1)$ as $t\uparrow b$, taking $s\uparrow1/2$.
Consequently $C\ge a+1/2-o(1)$ on all $t>b-h$ as $h\downarrow0$.
Indeed at $t<b$ one has $C\ge H_i(t)$ or $C-B\ge q_i(t)$.
At $t\ge b$ apply \eqref{eq:K29} along earlier regular coordinates
approaching $b$.

Use the rectangle $T=b-h$, $I=(q_i(T),a)$, $J=(T,b)$,
$E=\{(x,t)\in I\times J:q_i(t)<x\}$ of
Proposition~\ref{prop:reversebundle33}. Cut $p,S$ to
at most $T,D+T$ respectively at $x\in I$, $y<w=1/2-\epsilon$.
For $t\in J$, $P<a$, suppress the first sale at
$x<a$, $y<w$. The reverse changes add only first items
and are feasible by this suppression, the bundle bound and
$P\ge a$ at $t\ge b$. They gain at least
$(3T-2)w\int_E v$ with the same variable width $v$.
Here $1/2-o(1)\le v\le1-d+o(1)$ uniformly by the low strips
and $C\le P+1$, $C\ge t+r$.

For $r<1/2$ use the tapered rise of
Theorem~\ref{thm:one-sided-drop} with onset $w$ and increment
$e=a-P$. It is legal since $C-a>w$, and new second sales
are safe because $D\ge1/2$. Its cost is at most
$3(3a-2)e/4$ by $C-P\le1$ and $w<1/2$.

For $r\ge1/2$, write $k=C-B$, $z=P-k$.
Raise $P,C$ jointly by $e$. When $z>e$ also offer
\[
 (1-e/z,0)\text{ at }P-ek/z,\qquad
 (1-e/z,1)\text{ at }C-ek/z .
\]
These rows and the joint increase only reduce assignments.
In fact the best utility among changed first-item rows is
the old first-item branch $x-P+(y-C+P)_+$ minus
$e\min(1,(x-k)/z)$ when $z>e$. For $x<k$ that branch
still loses to the empty or second-only choice by its positive
first slope and the comparison at $k$. Where the old
first-only sale switches to the second singleton one would
need $y>B$ and $y<C-P$, impossible. At $y<w$ and $x<a$,
even the added rows cannot sell since their first-only price
comparison is nonpositive at $x=P$ and the full-price increase
is effective for $x\ge P$.

For $z>e$ the utility loss divided by $e$ on the old first
sales is $\min(1,(x-k)/z)$ except where the two old branches
with and without the first item differ by less than $e$.
This exceptional part has area at most $e$ on first sales,
by horizontal sections. On the upper edges the same formula
is an upper bound. Thus the revenue loss per unit is at most
\[
 1+(1-P)+z/2-3(1-P)-3z(1-B)/2-z^2+3e
 =2P-1+(3B/2-1)z-z^2+3e
 \le 2a-1+1/16+3e.
\]
For $z\le e$ the ordinary joint rise has rate at most
$2a-1+e$ by its derivative.
All perturbations are therefore compatible after repair.

Suppose $d\ge7/40$. Divide by the positive area of $E$,
letting $h$ and then $\epsilon$ tend to zero along a subsequence
on which the average width tends to $v_*\in[1/2,1-d]$.
Optimality implies
\[
 0\le \tfrac38(3a-2)+(2a-1+1/16)(v_*-1/2)
            -\tfrac12(3b-2)v_* .
\]
Substitute $a=b-d$. The expression increases in $b$,
so take $b=1$. It is affine in $v_*$, with endpoint values
$1/8-9d/8$ and $13/32-43d/16+2d^2$.
Both are negative on $[7/40,1/3]$, a contradiction.
\end{proof}
\subsubsection{Ruling out a decrease of the discrepancy}
\label{sec:descending33}
Keep discount and bundle dominance for a deterministic optimizer
among lotteries, and write $\Delta\ge0$ for the largest positive
part of the discrepancy in all four orientations as above. Here
we consider a local contact $A<a<b\le1$ and $d=b-a$, with
\begin{align}
 &q_j(a+)=b,\quad q_i(b)=a,\qquad q_i(t)<a\quad(t<b),
       \label{eq:local33}\\
 &q_j(x)\le x+d\quad (x>a),\qquad
 |\{a-e<x<a:q_j(x)>x+d\}|>0\quad (0<e<a-A).
       \label{eq:descending33}
\end{align}
For example the latter condition holds at a strictly decreasing
point of a continuous discrepancy schedule if no later value
exceeds the current one. Use $U,V$ as in
Proposition~\ref{prop:exposure33} at these local endpoints.
\begin{theorem}[Excluding a decrease of the discrepancy at low height]\label{thm:descending33}
Such a contact cannot satisfy both conditions
\[
 \eqref{eq:barrier33high},\qquad V\le A.
\]
For this assertion $V\le A$ is automatic if $U\le A$ and
$\sup_{A\le r<1}(q_{iY}(r+)-r)<d$.
\end{theorem}
\begin{proof}
The first part of the proof of Proposition~\ref{prop:exposure33}
works unchanged with $d$ for $\Delta$, through the claim giving
positive area with $D<r+e$. It used only \eqref{eq:local33}.
Thus $V\ge1/2$, $U\ge1/2+d$, and
$q_{iY}(r+)\ge r+d$ for $U-d<r<V$.
This proves the automatic bound in the statement.

\paragraph{The reverse menus at low second coordinates.}
Theorem~\ref{thm:quadratic33} gives a uniform upgrade floor
$A-1/\sqrt3>1/12$. On $0<y<\ell=1/12$ the reverse menus against
$(x,y)$ face only the competing first singleton. For $x$
sufficiently close to $a$ from below the reverse first price
is $q_j(x)>A$, the second price is at most $A$, and
separate prices $q_j(x),1/2$ are feasible, by
Section~\ref{sec:purestrip}. By Proposition~\ref{prop:unique}
the menus do not depend on $y$ on this strip, since
$q_j(x)<b\le1$ for $x<a$.

Either the pure discounts are uniformly bounded away from zero
on a left neighborhood of $a$, or the pure prices approach
$(b,1/2,b+1/2)$ essentially as $x\uparrow a$.
To see this, conditional revenue has an essential left limit
by copying later menus to earlier reports. A separate limit
must have second price $1/2$ by comparison with the feasible
separate menu. If both this and a strictly discounted limit
occur, take regular pairs approaching them and mix at the earlier
report. The price increase in Proposition~\ref{prop:unique}
pairs the near-separate second singleton with the other bundle.
It gives a uniform gain because the larger upgrade tends to $b$,
the other stays strictly below $b$, the first second price
tends to $1/2$ and the other is at most $A$.
At $b=1$ use the edge observation in
Proposition~\ref{prop:nocross29}. This contradicts the common
revenue limit. As in Section~\ref{sec:pressurejump} one can
fix the source by Fubini and use a fixed rational price increase.

In the uniformly discounted case $S=H_j(x)$ on the pure strip
by \eqref{eq:K29} and the lottery test (the only opposing demand
is the first singleton). The barrier is nondecreasing near $a$
as in Proposition~\ref{prop:maxgap29}, and has limit $b+V$.
Indeed the upper bound follows from the definition of $V$.
For the lower bound, if the limit were $<b+v$ with $v<V$,
the pure witnesses would give the reverse buyer the first
item at all $t$ sufficiently close to $b$ and $r>v$,
forcing $P\ge a$ there. Hence by
Proposition~\ref{prop:nocross29} on $x\uparrow a$,
\begin{equation}\label{eq:revs33}
       S\ge b+V-o(1),\qquad D\ge V-o(1)\text{ when }D<A.
\end{equation}
The latter follows from \eqref{eq:K29}.

\paragraph{The simultaneous changes.}
Fix small $\epsilon>0$, $T=b-h$, $J=(T,b)$,
$I=(q_i(T),a)$, and let
\[
         g(t)=t-d,\qquad f(x)=\max(T,x+d),\qquad
 E=\{(x,t)\in I\times J:f(x)<t<q_j(x)\}.
\]
This set has positive area for small $h$ by
\eqref{eq:descending33}, and is also given there by
$q_i(t)<x<g(t)$ up to null sets.
Raise $P$ to at least $g(t)$ on $J$. For $r\ge V-\epsilon$
increase $C$ by the same amount, which only removes awards.
Where $r<V-\epsilon$ we keep $C$ fixed.

For $x\in I$ with $q_j(x)>f(x)$, on $y<U-\epsilon$ cut
$p,S$ to at most $f(x),D+f(x)$ respectively. As in
Proposition~\ref{prop:reversebundle33}, this adds no second
awards. Every new first sale has $t>f(x)$, hence is safe by
$P_{\rm new}\ge g(t)>x$ and \eqref{eq:barrier33high} on $J$,
and by $p<b$ for $t\ge b$.
On $y\ge U-\epsilon$ instead increase $D$ to at least
$\min(A,S-f(x))$, holding $p,S$ fixed. This has nonnegative
gain since the changing second prices are at most $A$.
Any new first sale replaces a second singleton by a bundle
and requires $t>f(x)$, $t+r>S\ge x+y$. This excludes a
forward bundle and $P_{\rm new}>x$ excludes a forward first
singleton, using $P\ge a$ for $t\ge b$.

Check a new forward second award on $r<V-\epsilon$.
It replaces a first singleton at $x>P$ by a bundle, so
\[
 x+y>C\ge t+r,\qquad y>C-g(t)\ge r+d,
 \qquad y>U-\epsilon .
\]
An old reverse bundle was impossible. If $D<r<A$, then
$S-D>x+y-r>\max(t,x+d)$. By \eqref{eq:K29},
$q_j(x)\ge S-D$, forcing $x<a$ by \eqref{eq:descending33}.
Thus $x\in I$ and the prescribed increase takes $D$ above
$r$. All changes are feasible after the usual repair.

\paragraph{Rates.}
On changed forward menus below $V-\epsilon$, uniformly
up to null sets,
\[
                 C-P\le \max(U,r+d)+o(1).
\]
Otherwise on a set with fixed excess add the lottery
$(1,\beta)$ at $P+\beta c$ with $c>\max(U,r+d)$ by
a fixed margin and $c<C-P$. Winners have $x>a-o(1)$,
$y>c$, so $p\ge b$ and $S\ge x+y>t+r$. Also $D<r$
would imply $q_j(x)\ge S-D>x+d$ by a fixed margin, impossible
by \eqref{eq:descending33} and $q_j(x)\le b$ on $x<a$.
In the uniformly discounted case of \eqref{eq:revs33}
the bound tightens to $C-P\le U+o(1)$. Indeed a fixed excess
allows choosing $U<c<C-P$ with $c>r+d$ since $P<g(t)$
and $C\ge t+r$. Here the margin over $r+d$ may depend on
the slice. For $x\ge a$ the same test works, choosing
$\beta$ sufficiently small that $x+y>t+r$ everywhere a new
sale occurs. For $x<a$ use \eqref{eq:revs33} instead, which
ensures $D>r$ and $S>t+r$ for late $T$. The strict margins
on each slice suffice for countable rational choices.

Write $v=v(x,t)$ as in Proposition~\ref{prop:reversebundle33},
so $L\le v\le V+\epsilon$ on $E$ for late $T$.
The forward loss per $dx\,dt$ is bounded by
\[
 (3a-2)Uv+\tfrac12\big(\min(A,v)-1/2\big)_+^2
               +O(\epsilon)+o(1).
\]
Indeed $P<x$ describes an initial interval in $r$ up to
null sets. On $r<V-\epsilon$ integrate the previous bound
using $U-d\ge1/2$ and $3a-2\le1$. The remaining length
is at most $2\epsilon$ and joint increases have bounded rate.
In case \eqref{eq:revs33} omit the quadratic term altogether.

The reverse cuts across $t$ on $y<U-\epsilon$ gain at least
$(3t-2)v$ per unit of $y$ by the exact rate calculation of
Proposition~\ref{prop:reversebundle33}. Thus the baseline
surplus at each pair, before the quadratic loss, is at least
$3dUv-O(\epsilon)-o(1)$. When the pure menus approach
separate pricing, for $v>1/2+\epsilon$ and sufficiently late $T$
one has $S-t<v$ throughout $0<y<\ell$. Hence $S-D>t$
there, since otherwise the capacity test gives $S-t\ge v$.
The joint cut therefore gains the additional rate
\[
 \ell[2t-1-(3t-2)v]\ge \ell(1/3-\epsilon)>1/72
\]
for small $\epsilon$, using $v\le A+\epsilon$.
On $v\le1/2+\epsilon$ the quadratic is at most $\epsilon^2/2$.
These cases exhaust the possibilities. Since $d>0$ and $v\ge L$,
taking $\epsilon$ small and then $h$ small makes the total
gain strictly positive. This contradiction proves the theorem.
\end{proof}
\subsection{Audit of \texorpdfstring{Sections~\ref{sec:reciprocity33} to~\ref{sec:highonly33}}{the threshold and price-gap sections} and the remaining gaps}
\label{sec:audit33}
\paragraph{Status.}
This is a partial result. A deterministic candidate in the following
table is required to maximize revenue against all lotteries. The
new restrictions do not apply to an arbitrary best deterministic
auction in the absence of that premise. Earlier audit sections
describe the state of the work at each stage.

\begingroup\small\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{.29\linewidth}p{.65\linewidth}@{}}
\toprule
Additional assumptions & What follows\\
\midrule
None & Theorems~\ref{thm:unconditional33} and~\ref{thm:rate33}
remove the price hypotheses from the common threshold conclusion.
They also give a quadratic lower bound on the active price excess
as a function of distance from the two relevant boundary lines.
Proposition~\ref{prop:compare33} compares actual menus at the same
first value, allowing different bidder and item labels.\\
Both high singleton comparisons & Theorem~\ref{thm:compose33}
determines first prices on $r<1/2$ from the opposite schedule.
Theorems~\ref{thm:saturation33} and~\ref{thm:switch33}
restrict equality at the lower bound and jumps to separation.
The existence of a jump or of a positive-length equality set
is not assumed elsewhere.\\
Discount and $C\ge t+r$ & Theorems~\ref{thm:balance33}
and~\ref{thm:variable33} and Corollary~\ref{cor:finwidth33}
force a positive discrepancy for some pair, exclude the reserve
as its rightmost maximum and bound both discrepancies by $2/15$.
These statements include flat intervals and jumps.\\
All three comparisons in Theorem~\ref{thm:asymnarrow}, or bidder
symmetry & Impossible by Section~\ref{sec:strict29}.
The corresponding deterministic revenue gap is strict.\\
\bottomrule
\end{tabular}\endgroup

\paragraph{Tests of the first change from monopoly.}
On a premium menu a higher first price can transfer a former
first-only buyer to the other singleton, including at low
second values. The localized tilt is constant below its onset.
A linear tilt there would require a second award on reports
for which the opposite second price has no proved lower bound
of $M$. In the integer exclusion test the sign of the sum of
the two corrections matters even when neither singleton can
sell. For example with prices $(A,A,A+L)$ and values
$(1/2,1/2)$ the buyer buys the bundle strictly while both
singleton utilities are negative. Deleting both item scores on
the strength of the singleton exclusions alone would be invalid.
The proof instead tests the bundle constraint independently.
The three calculations of the integer total agree. The frozen
files were also recovered byte for byte in a fresh discovery run.

In Theorem~\ref{thm:rate33} the choice $q/2<a<431/1000$ uses
a strict inequality. Equality at the left endpoint would remove
the leading gain. The parallel planes in the perturbed maximum
require a separate cost estimate. Area estimates for thin strips
apply only to nonparallel pairs. The comparison of orientations
in Proposition~\ref{prop:compare33} charges the common price
rise on \emph{both} second-item choices, which keeps their
comparison unchanged. If one orientation has $C=G(k)$,
every orientation tied for its second price then agrees
with it. This does not establish that all the second prices tie.

\paragraph{Tests of the paired changes.}
The two changes in Theorem~\ref{thm:balance33} run in different
physical orders. The potentially conflicting price is the
opposite bidder's price for the \emph{other} good. Increasing
only the first price in one order gives no such guarantee.
For the simultaneous lotteries, the strict comparisons of
total values exclude two conflicting tilted awards. At a moving
bundle cutoff, a new reverse first sale requires $x+y\le d_i(t)$,
whereas the tilted branch above its onset would require
$x+y>d_i(t)$. The price-level integrations are over actual
crossing sets. They do not differentiate inverse schedules at a
jump. In particular $t=S-D$ can be discarded in the joint
level integral by Fubini, even when $S-D$ has an atom in the
space of rival reports. The initial intervals defining $v$
come from the truncated price identity
\eqref{eq:asymallprice}. The estimates never require a selected
subgradient to be feasible at each tie before the simultaneous
repair. Post-repair the original all-report incentive inequalities
and the realized-payment construction of Section~\ref{sec:rule}
apply.

\paragraph{Review and reproduction.}
Section~\ref{sec:how} states how the results of this annex were checked. The reading paid
particular attention to the pressure and cost estimates for the
threshold, the saturation and diagonal argument, the two price variations
including the moving cutoff, the price comparison in
Proposition~\ref{prop:compare33} and the second use of the width bound.
The program \prog{code/new/check2.py} recomputes the ordered-cell arithmetic
with its own quadrature and shares no code with \prog{code/new/check.py}.
The program \prog{code/new/margins.py} checks the rational signs
in both passes. The command \texttt{sh}~\prog{verify-contacts.sh}, run inside
\prog{code/}, runs these programs. The checks cover finite arithmetic, not the
analytic implications in this paper. No new Lean build, formal
proof of these results or external peer review was performed.

\paragraph{Where the argument stops.}
The three comparisons in Theorem~\ref{thm:asymnarrow} would
suffice for strict separation. The two separate relaxations
above do not establish them together. In the discounted case
with bundle dominance the variable-height proof still allows
small discrepancies. For instance at $d=1/100$, $h=1/2$ the
large-height lower estimate $3dh-(1-3d)(41/50-h)$ equals
$-1477/5000$. Its sign is insufficient. This is a failed
estimate, not a candidate mechanism. A next test is to allow
a reverse first-price cut above the half strip, paying for a
simultaneous change to the reverse second price wherever
the two changes overlap. The missing comparison is whether
this extra gain covers the forward loss as the discrepancy tends
to zero. Without bundle dominance, even the rule excluding
two opposing sales by comparing the buyers' sums can fail.
At $t=r=3/5$, $x=y=11/20$, a conditional bundle price of
$1$ offered to the second pair is below both sums. A purchase
there would not imply $x+y>t+r$. This example tests the
logical inference only.

By Theorem~\ref{thm:detcomp}, a deterministic supremum equal
to the unrestricted optimum could not be unattained. If a
strict gap is proved, no optimal rule can have deterministic
allocations almost everywhere. The reverse implication needed
here, excluding every asymmetric deterministic optimizer, has
not been obtained. Even strict separation would leave the task
of constructing the full optimal utility surfaces and matching
their revenue by a universal inequality. None of the conditional
formulas specifies those surfaces for an arbitrary randomized
optimizer.

\paragraph{Earlier work.}
The source table of Section~\ref{sec:lit} still applies.
Earlier work determines the Bayesian optimum and a strict gap between
Bayesian and dominant-strategy revenue (Yin 2026; Atashbar 2026a), and
the optimal auction for shifted uniform values, under compulsory sale
and for two-point values (Okada and Mikami 2026; Liu, Liu and Wang
2026). None of it decides the questions of
Sections~\ref{sec:reciprocity33} to~\ref{sec:audit33} for the present model.
In particular the shifted-uniform result of Okada and Mikami (2026) does
not cover the zero shift with optional sale, and the Bayesian
separation results compare two incentive requirements; they do not
separate deterministic and randomized auctions within dominant
strategies.
\clearpage
\section{Asymmetric price gaps}\label{ann:gap}
\subsection{Testing asymmetric price gaps by changing both menus}
\label{sec:extension37}
In Sections~\ref{sec:extension37} and~\ref{sec:decline37} a deterministic optimizer means a deterministic
auction attaining the unrestricted optimum. For both bidders and
in both item orders we assume $C\le P+B$ and $C\ge t+r$ almost
everywhere. The other conditions of the benchmark are unchanged.
The first test below needs only the indicated local discount.
The numbers $A=2/3$ and $L=(2-\sqrt2)/3$ and the notation
$(P,B,C),(p,D,S)$ are as in Section~\ref{sec:highonly33}.
Write $q_i(t)=\operatorname{ess\,sup}_{p(x,y)<t}x$ and
$q_j(x)=\operatorname{ess\,sup}_{P(t,r)<x}t$.
For $b>a>A$, the heights $U,V$ refer to
\[
 U=\lim_{h\downarrow0}\operatorname*{ess\,sup}_{x>a-h,\ p<b}y,
 \qquad V=\lim_{h\downarrow0}\operatorname*{ess\,sup}_{t>b-h,\ P<a}r.
\]
The first measures how high the second value can be just below
one first-price threshold. The second does the same after exchanging
bidders. The term pure strip refers here to a strip of low second
rival values where only the first item is contested.
\subsubsection{A pressure test at the first upgrade}
\label{sec:seplift37}
The interpolation of Section~\ref{sec:terminalsecond} can be adapted
to a discounted menu even if the other bidder contests both goods.
No dominance or discount assumption on the other bidder is needed.

\begin{proposition}[A pressure test at the first upgrade]\label{prop:seplift37}
At almost every rival report of a deterministic optimum among
lotteries having discounted prices $(P,B,C)$ with
$0<k=C-B\le P\le1$, $0\le u=C-P\le B\le A$, write
$z=B-u=P-k$. Write $E$ for the set of own values where
the other bidder receives the first item, and put
\[
  W=\lim_{n\to\infty}\operatorname*{ess\,sup}
       \{y:(x,y)\in E,\ x>k-1/n\}.
\]
Use zero for an empty essential supremum. For
$c_0=\max(B,W)\le A$ one has
\begin{equation}\label{eq:pressure37}
  \tfrac32 k(A-c_0)^2-(c_0-1/2)^2
   +(u-1/2)^2-\tfrac32Pz^2+z^3\le0 .
\end{equation}
In particular, for separate prices with $1/2\le B<A$,
\[
  W\ge B,\qquad (W-1/2)^2\ge (B-1/2)^2+
                  \tfrac32P(A-W)_+^2.
\]
Consequently
\[
 W\ge\frac{1/2+A\sqrt{3P/2}}{1+\sqrt{3P/2}},
\]
strictly above $7/12$ for $P>A$.
\end{proposition}
\begin{proof}
Take $\max(B,W)<c<A$. For $0<\epsilon<1$ use the utility
\[
 \max\{0,\ y-B+\epsilon\max(u-y,u-A),\
 x-P,\ x+y-C+\epsilon\max(u-y,u-c)\}.
\]
This maximum of affine options has slopes in the unit square
and is normalized. When $y\le u$ the allocation is unchanged
away from ties. Indeed the changed second-only branch is
nonpositive and the changed bundle branch lies below the first
singleton. On $u<y\le c$ both rows involving the second item
are lowered by the same amount. The changed bundle branch
still strictly beats the first singleton, so no first award
can be added. For $y>c$ the old second allocation is one.
The only possible new first award at such $y$ requires
$x>k-\epsilon(A-c)$ by comparison with the changed
second-only branch. This is safe by the definition of $W$
for sufficiently small $\epsilon$. No second allocation
increases anywhere, up to null ties.

Compute the revenue derivative at zero by integrating the
utility derivative on the two upper edges minus three times
its area integral. The difference quotients are uniformly bounded.
For $u<y<B$ the derivative is $u-y$ on $x>C-y$ and zero
elsewhere. This strip contributes
\[
 \int_u^B [3(C-y)-2](u-y)\,dy
   =-(3P-2)z^2/2+z^3 .
\]
For $y>B$ the derivative is $f(y)=u-\min(y,A)$ on $x<k$
and $g(y)=u-\min(y,c)$ on $x>k$. On the right face it
equals $g$ even at $k=1$ by $g\ge f$.
This strip contributes
\begin{align*}
 &g(1)-2\int_B^1g(y)\,dy
  + k\left[(f-g)(1)-3\int_B^1(f-g)(y)\,dy\right]\\
 &\quad=(B-1/2)^2-(c-1/2)^2-(2B-1)z+\tfrac32 k(A-c)^2 .
\end{align*}
The sum is the left side of \eqref{eq:pressure37} with $c$
in place of $c_0$. It must be nonpositive. Let $c\downarrow c_0$.
For $c_0=A$ instead take $c=A$ directly. In this case there
is no increase in the first award even if $W=A$. Countably
many parameter choices and the usual repair suffice.
For $z=0$ the formula implies the two separate-price bounds
immediately if $W\le A$, while they are automatic for $W>A$.
\end{proof}
\subsubsection{A one-half floor on the more expensive side}
\label{sec:plateau37}
Assume discount and bundle dominance for a deterministic maximizer
among all lotteries. Fix a physical order and write $P,B,C$ against
$(t,r)$ and $p,D,S$ in reverse against $(x,y)$. Use the schedules
$q_i,q_j,d_i,d_j$ of Section~\ref{sec:asymcontact}, writing $q_j(x+)$
for a right limit. The conclusions below also hold in the other
orders. We use almost-everywhere menu comparisons and the same
simultaneous repair as before.

\begin{proposition}[A one-half floor on the more expensive side]\label{prop:positive37}
For every $A\le x<1$ with $b=q_j(x+)>x$,
\[
                  d_j(x)\ge b+1/2 .
\]
Consequently $p(x,y)=q_j(x)$ almost everywhere on
$q_j(x)>x>A$, $y<1/2$.
\end{proposition}
\begin{proof}
Let $a=q_i(b)$. The inverse relation and left continuity give
$A\le a\le x$ and $q_j(a+)=b$. Indeed for each $t<b$ above
$A$ we have $q_j(v)>t$ at $v>x$, so $q_i(t)\le x$ at
regular $t$, and we may take limits. For almost every $v>a$
the bound $q_i(t)\le a$ at $t<b$ implies $q_j(v)\ge b$.
The opposite bound on $q_j(a+)$ follows by $a\le x$.
Here $a\ge A$: for $x'<A$, $x'+y'<A$ and $y'<1/2$, Theorem~\ref{thm:reserve33} gives $q_j(x')\le A$, sum dominance gives $D_j(x'+y')\le A$, and \eqref{eq:asymfloor} gives $P_j(x',y')=A<b$ on this positive area.

If $a=A$, use Section~\ref{sec:asymendpoint} with the actual
singleton lower bound $m=1/2$ from Theorem~\ref{thm:min29},
as in its proof. If $a>A$ and $q_i(t)<a$ for all $t<b$,
then $d_j(a-)\ge b+1/2$ by Theorems~\ref{thm:noplateau29}
and~\ref{thm:min29}. In the remaining case $q_i$ is constant
at $a$ on a left neighborhood of $b$. If $R=d_j(a)-b<1/2$,
then $R<M_+$ in Proposition~\ref{prop:one-sided}, and
Corollary~\ref{cor:plateauMaximum33} gives $R>W(R)\ge1/2$,
a contradiction. In all cases $d_j(x)\ge d_j(a)\ge b+1/2$.
At regular $x$ with $q_j(x)>x>A$, we therefore have
$S\ge q_j(x)+1/2>x+y$ for $y<1/2$.
Proposition~\ref{prop:moving33} gives the price assertion.
\end{proof}

\begin{proposition}[A plateau with a low left floor]\label{prop:thin37}
Suppose $A<a=q_i(b)<b\le1$, $q_j(a+)=b$. If
$d_i(b-)<a+1/2$, then all the following hold.
\begin{enumerate}
\item $d_j(a-)<a+1/2$, and $q_j(v)=q_i(v)=v$ on some
left neighborhood of $a$.
\item $q_i(t)=a$ on $(a,b]$. Almost everywhere on
$a<t<b$, $r<1/2$,
\[
             P=a,\qquad C=\max\{d_i(t),t+r\}.
\]
\item If $b<1$ then $d_i(b)\ge a+1/2$.
\end{enumerate}
\end{proposition}
\begin{proof}
First suppose $d_j(a-)\ge a+1/2$. At regular $t<b$ close
enough to $b$, put $q=q_i(t)$, so $q\uparrow a$,
$q>A$, $d_i(t)<q+1/2$ and $t>q$. By
Proposition~\ref{prop:moving33} we have $H_i(t)=d_i(t)$.
Choose $0<r<1/2$ with
\[
                  d_i(t)<t+r<a+1/2.
\]
Such an open interval exists since $b\le1<a+1/2$ and
$t+1/2>a+1/2$ near $b$. For uniformity choose $t+r$ in
a fixed compact subinterval of
$(\max\{b,d_i(b-)\},a+1/2)$. For $t$ sufficiently close to
$b$, $S(x,y)>t+r$ almost everywhere on $x>q-\eta$
for some $\eta>0$, by the assumed left floor. Thus
\eqref{eq:asymfloor} gives $P=q$. Choose
$H_i(t)<q+c<t+r$ with $c>0$.
The lottery $(1,\beta)$ at $q+\beta c$ has strictly positive
gain for sufficiently small $\beta>0$ by
Section~\ref{sec:lotterytest}, since $C\ge t+r$.
Every winner has $x>q-\beta$ and $x+y>q+c$.
The reverse bundle and second singleton are excluded by the
floor and $r<1/2$. The reverse first singleton is excluded by
the definition of $H_i(t)$ for sufficiently small $\beta$.
The strict margins permit countable rational tests. This is
a contradiction, proving $d_j(a-)<a+1/2$.

If $q_j(a-)>a$, Proposition~\ref{prop:positive37} at regular
points just below $a$ contradicts this bound. If $q_j(a-)<a$,
the inverse relation gives $q_i(t)=a$ for almost every
$\max(A,q_j(a-))<t<a$, so Proposition~\ref{prop:positive37}
in the other order contradicts $d_i(b-)<a+1/2$.
Thus $q_j(a-)=a$, giving $q_i(t)=a$ on $(a,b]$ by inversion
and left continuity. On a left neighborhood of $a$, neither
$q_i(v)>v$ nor $q_j(v)>v$ can hold by
Proposition~\ref{prop:positive37}, since both left floors are
strictly below $a+1/2$. The inverse relation forces equality
of both schedules with the identity there. Indeed for regular
$t$ in this neighborhood, $q_i(t)<t$ would give
$q_j(v)>t$ for almost every $v$ strictly between $q_i(t)$
and $t$ within the neighborhood. Extend by left continuity.

On $(a,b)$ and $r<1/2$ we have $P=a$ by
\eqref{eq:asymfloor} and $d_j(a)\ge b+1/2$.
Proposition~\ref{prop:moving33} gives the stated formula.
Finally if $b<1$ and $d_i(b)<a+1/2$, there are $\eta>0$
and positive area with $t>b+\eta$, $C<a+1/2-\eta$.
Then $C-B<a$ and these menus give the first good at every
$x>a$, $1/2-\eta<y<1/2$. But for $x$ just above $a$ the
reverse price is $q_j(x)<b+\eta$ there almost everywhere by
Proposition~\ref{prop:positive37}. This contradicts capacity.
\end{proof}

\subsubsection{A plateau with a low left floor must extend above one half}
\label{sec:plateauWidth37}
\begin{theorem}[The extent of a plateau with a low left floor]\label{thm:plateauWidth37}
Under the hypotheses of Proposition~\ref{prop:thin37}, including
$d_i(b-)<a+1/2$, let $\delta=b-a$ and put
\[
 V_0=\lim_{\epsilon\downarrow0}\operatorname*{ess\,sup}
   \{r:t>b-\epsilon,\ P(t,r)<a+\epsilon\}.
\]
This is a two-dimensional essential supremum on the indicated
sets of $(t,r)$. Then $V_0\le 1-\delta$ and
\[
 (V_0-1/2)^2+2\delta(V_0-1/2)
       \ \ge\ \tfrac12(7/2-3a)\delta^3>0 .
\]
Almost everywhere on $a<t<b,\ r<V_0$ one has $P=a$.
\end{theorem}
\begin{proof}
The nested sets have positive area and $V_0\ge1/2$ by the
price formula of Proposition~\ref{prop:thin37}. The bound
$V_0\le 1-\delta$ follows from $t+r\le C\le P+1$.
For any $s<V_0$, $a<t_0<b$, positive area has $t>t_0$,
$r>s$, $P<a+\epsilon$ for every sufficiently small $\epsilon$.
Use the coordinatewise monotonicity of $\max(A,P)$ in
\eqref{eq:asymallprice}, then take limits over a countable
set of rectangles, to obtain the asserted equality since $q_i=a$.

Fix $1/2-\delta<c<1/2$. Given $h>0$ small take $0<e<h^2$
so that $t_+=q_j(a+e)\le b+h^2$. On
$a<x<a+e$, $0<y<1/2$, add to the reverse menus
$(1,h)$ at $p+hc$. Almost everywhere there,
$b\le p=q_j(x)\le t_+$ and $S-p\ge1/2$ by
Proposition~\ref{prop:positive37}. At a strict winner we have
\[
             r>c,\quad t>b-h(r-c),\quad
             t+r>b+c>a+1/2+e>x+y ,
\]
for $e$ small enough. Thus the forward bundle and second
singleton are excluded by sum dominance and $B\ge1/2$.
On $r>c$, $b-h(r-c)<t<t_+$ raise $P$ to $\max(P,a+e)$.
At $r\ge1/2$ raise $C$ by the same increment. The first
price is already at least $a+e$ at $t>t_+$ by inversion,
so no first singleton can conflict with the new lottery.
The forward increases are bounded by $e$ since $P\ge a$
throughout the changed strip. Joint increases only remove
items. At $r<1/2$ the price rise at fixed $C$ stays below $C$
and any new second award replaces an old first singleton
with a bundle. A conflicting old reverse bundle was therefore
impossible, as was a reverse second singleton since $D\ge1/2$.
This verifies joint capacity off ties. The usual repair applies.

At fixed $r$ the utility increment $U$ of the reverse lottery
is nondecreasing in $t$, and zero below $b-h$.
For $c<r<1/2$, $U(1,r)=h(r-c)$, also at $p=1$.
The revenue identity in Proposition~\ref{prop:mixjump}
therefore gives a reverse gain divided by $eh$ with lower
limit at least
\[
            \tfrac12(3b-2)\int_c^{1/2}(r-c)\,dr .
\]
Indeed the other upper edge contributes nonnegatively, and
$U(1,r)-3\int_0^1U(t,r)\,dt\ge(3b-2-3h)U(1,r)$.
The part $b<t<t_+$ of the forward changes has area at most
$h^2$ and costs at most $2eh^2$ since the utility decreases
by at most $e$ on each edge. On $t<b$, $c<r<1/2$ where
the change is made, we have $P=a$ and $C=t+r$
by Proposition~\ref{prop:thin37}, since $t+r>b+c>a+1/2$.
Thus the cost is at most
\[
 eh(3(a+e)-2)(1/2+\delta)\int_c^{1/2}(r-c)\,dr
\]
by the fixed-bundle singleton derivative. On $t<b$ and
$r\ge1/2$ the changed slices have $r\le V_0+o(1)$ uniformly
up to null sets by the definition of $V_0$. The utility bound
again gives normalized cost at most
$2\int_{1/2}^{V_0}(r-c)\,dr+o(1)$.
Optimality after $h\downarrow0$ therefore implies
\[
  \big((3b-2)/2-(3a-2)(1/2+\delta)\big)
                  \int_c^{1/2}(r-c)\,dr
       \ \le\ 2\int_{1/2}^{V_0}(r-c)\,dr .
\]
The bracket equals $(7/2-3a)\delta$. Taking
$c\downarrow1/2-\delta$ proves the result.
\end{proof}
\subsubsection{A tilt at a moving contact}
\label{sec:moving37}
Assume discount and bundle dominance for an unrestricted
deterministic optimizer. Use the notation of
Section~\ref{sec:descending33}, in particular \eqref{eq:local33}.
No maximality is assumed here.
\begin{proposition}[A tilt at a moving contact]\label{prop:moving37}
At every such contact one has $V>1/2$. If additionally
\eqref{eq:descending33} holds, the reverse menus on the pure
strip $0<y<1/12$ have essential limit $(b,1/2,b+1/2)$ as
$x\uparrow a$. In that case $d_j(a-)=b+1/2$.
\end{proposition}
\begin{proof}
We begin with a propagation observation. Write
\[
 \Lambda(t,r)=\operatorname*{ess\,sup}
 \{y:D<r\ \text{or}\ (S-p<r,\ S<t+r)\}.
\]
This is nondecreasing in both coordinates. Discount and capacity
imply $B\ge\Lambda$. At a separate menu $C=P+B$ one has
$B=\max(1/2,\Lambda)$, since changing only the independent second
price to that number is feasible and strictly profitable if it
changes. Thus $B$ at a separate menu is a floor for $B$ at almost
every coordinatewise later report. The same conclusion holds at
any menu with $B>A$ by \eqref{eq:asymallprice} in the other
orientation.

Write $R=V$ for the height of Proposition~\ref{prop:exposure33} at this contact. For a contradiction use one of the following cases.
\begin{enumerate}
\item $R=V=1/2$.
\item \eqref{eq:descending33} holds, $R=V>1/2$, and the reverse
pure menus fail to tend to the stated separate limit.
\end{enumerate}
By the proof of Theorem~\ref{thm:descending33} through
\eqref{eq:revs33}, which there uses no forward barrier hypothesis,
in the second case $R\le A$ (on the strictly discounted pure strip $S<p+D\le q_j(x)+A$), $H_j(x)\to b+R$ on regular coordinates,
and $S\ge b+R-o(1), D\ge R-o(1)$ as $x\uparrow a$.
In the first case these last two bounds follow from
$d_j(a-)\ge b+1/2$ and the singleton floor as in
Proposition~\ref{prop:cap33high}. In both cases on $x>a$ one has
\[
               S-D<b\quad\Longrightarrow\quad S\ge b+R .
\]
For the second case, test \eqref{eq:K29} on earlier regular
$x'\uparrow a$, where $q_j(x')\to b$ and $H_j(x')\to b+R$.
Indeed $S-D<q_j(x')$ forces $S\ge H_j(x')$ by nestedness
of the defining sets for $K$. The first case again uses $d_j(a-)$.

Call all $t<b$ eligible in the first case and retain only
$t<b$ with $q_i(t)<t-d$ in the second. These sets have positive
measure arbitrarily close to $b$ from below by the inverse
relation and \eqref{eq:descending33}. For every fixed $s<R$,
almost everywhere at eligible $t$ sufficiently close to $b$
and $0<r<s$,
\begin{equation}\label{eq:moving37}
                    P=q_i(t),\qquad C\le H_i(t).
\end{equation}
The first equality uses $S-D<t<b\Rightarrow S\ge b+R$ on $x>a$ and follows from \eqref{eq:asymallprice} and
the preceding bounds on $S$ for $x>q_i(t)$.
For the second, if $C>H_i(t)$ choose $0<c'<C-P$ with
$P+c'>H_i(t)$, and in case 2 additionally $c'>r+d$, possible
since $C\ge t+r$ and $P<t-d$. Strict winners of $(1,\beta)$ at
$P+\beta c'$ have $x>P-\beta$, $y>c'$ and $x+y>P+c'$.
Thus $p<t$ is excluded by the definition of $H_i(t)$ for small
$\beta$. For $x<a$ near $a$ we have $S>t+r$, $D>r$.
For $x>a$ in case 1 these same bounds hold. In case 2,
$D<r$ would give $S-D\le q_j(x)\le x+d$ by \eqref{eq:K29},
contrary to $S\ge x+y$ and $y>r+d$. A reverse bundle
requires $S-D<t<b$ and is excluded by the displayed implication.
The lottery test is strictly profitable, proving \eqref{eq:moving37}.
Consequently $H_i(t)\ge b+R-o(1)$ along eligible $t\uparrow b$,
by $C\ge t+r$ and then $s\uparrow R$.

The forward pure menus tend to $(a,1/2,a+1/2)$. Otherwise,
the same pure-strip dichotomy proved in
Theorem~\ref{thm:descending33}, with bidder roles interchanged,
gives uniform strict discounts, hence
\eqref{eq:barrier33high} by the argument preceding
Proposition~\ref{prop:reversebundle33}.
In case 2 this contradicts Theorem~\ref{thm:descending33}.
In case 1 use the proof of Proposition~\ref{prop:reversebundle33}
with $V=1/2$, $U\ge1/2+d$ as in
Section~\ref{sec:descending33}. No global maximum is needed
in that proof here. Its upper bound on $C$ on $r<V-\epsilon$
follows from \eqref{eq:moving37} and $H_i(t)\le a+U+o(1)$
by definition. The only other use of the global bound, exclusion
of $D<r$ on this strip, follows from the singleton floor.

In particular at eligible $t$ near $b$, the pure menus have
$C<H_i(t)$ because $d>0$. Thus almost everywhere on the strips
of \eqref{eq:moving37}, either $B>A$ or the menu is separate.
Indeed $C-B<q_i(t)$ there requires $C=H_i(t)$ by
\eqref{eq:K29}, and positive length with $B\le A$ would
contradict Proposition~\ref{prop:nocross29} at this $t$.
By the propagation observation, $B$ is a floor for all later
second prices, up to null sets. Moreover $C$ is also a floor
for later bundle prices $C'$ at $(t',r')\ge(t,r)$.
If $C'-B'<q_i(t)$, use \eqref{eq:K29} at the later coordinate
to get $C'\ge H_i(t)\ge C$. Otherwise
$C'\ge q_i(t)+B\ge C$.

Put
\[
 W=\lim_{s\uparrow R}\lim_{\delta\downarrow0}
 \operatorname*{ess\,sup}_{\substack{b-\delta<t<b,\ t\ {\rm eligible}\\ 0<r<s}}
                 (C-P).
\]
Here $R+d\le W\le U$ by \eqref{eq:moving37}, sum dominance
and the definition of $U$. Fix $0<w<W$. Choose one regular
witness $(t_*,c)$ from the strips just considered with
$t_*<b$, $0<c<R$, $C>a+w$, $B>w$. This is possible by
$P\to a$ and $B\ge C-P$. The same strict lower bounds now hold
almost everywhere for $t>t_*$, $r>c$.

Fix small $\eta>0$ with $c<R-\eta$. Choose $T<b$ arbitrarily
near $b$ and $I=(q_i(T),a')$ of positive length as follows.
In case 1 take $a'=a$. In case 2 take $a'<a$ arbitrarily near
$a$ such that $q_j(a')>a'+d$ at a continuity point, then
$a'+d<T<q_j(a')$ with $q_i(T)<a'$ by the inverse relation.
In either case $q_j(x)\ge T$ almost everywhere on $I$.

On $x\in I$, $0<y<w$, add the reverse lottery $(1,h)$ at
$p+hc$ with $h>0$ small. There $T\le p<b$ by $p\ge q_j(x)$, monotonicity of the truncated price and $w<U$. Also $D\ge R-\eta$, $S-p\ge R-\eta$ for late $T$.
Every new winner requires $r>c$ and $t>p-h(r-c)$.
For $r>c$, $T-h<t<b$, raise $P$ to at least
\[
       G(t,r)=\operatorname*{ess\,sup}
             \{x\in I:q_j(x)<t+h(r-c)\}.
\]
Here empty suprema are zero. On $r\ge R-\eta$ raise $C$
by the same increment. This joint rise only removes awards.
Against a lottery winner the new first price is at least $x$
almost everywhere, by Fubini, and when $t\ge b$ this holds
already. The floors $B>w$, $C>a+w$ exclude both remaining
nonempty forward choices.

On $r<R-\eta$ a new forward second sale can only be a bundle
replacing a first singleton. It cannot conflict with an old
reverse bundle. In case 1, $D\ge1/2$ excludes a reverse second
singleton. In case 2, for small $h$, $t>T-h>a'+d$ on
changing slices. A new second award requires
$x>P\ge q_i(t)$ and $y>C-G(t,r)\ge t+r-a'>r+d$.
For $x<a$ the bound $D\ge R-\eta$ near $a$ suffices.
For $x>a$ use $D\ge y-d$ whenever $D<A$ as before.
The changes are feasible after simultaneous repair.

For fixed $r$, the reverse utility gain as a function of $t$
is nondecreasing and zero below $T-h$. For $c<r<R-\eta$
its value at $t=1$ is $h(r-c)$, since $p<b\le1$ and
$S-p,D\ge R-\eta$. For all $r$, the increment $g_r$ satisfies $g_r(1)-3\int_0^1 g_r(t)\,dt\ge(3T-2-3h)g_r(1)\ge0$, and the top edge is nonnegative. Thus the revenue identity gives a gain
at least
\[
        h|I|(3T-2-3h)w\int_c^{R-\eta}(r-c)\,dr .
\]
For the cost at fixed $r>c$, integrate the first price increase
over $t$. For levels $x\in I$ the crossed $t$ satisfy
$q_j(x)-h(r-c)<t\le q_j(x)$ almost everywhere by inversion.
The additional integral from levels below $q_i(T)$ is at most
$h(q_i(T)-q_i(T-h))=o(h)$ at fixed $T$ by left continuity.
Hence the total increment is bounded by $h|I|(r-c)+o(h)$
uniformly. Every changing slice has $P<a$, so $r\le R+\eta$
for late $T$. It also has eligible $t$, since in case 2
$q_i(t)<a'<t-d$. Thus on $r<R-\eta$ the loss rate at fixed
$C$ is bounded by $(3a-2)(W+\eta)$ by the definition of $W$
and the formula $(3z-2)(C-z)$ along the price rise.
The rest has rate at most five by the revenue identity.
Divide by $h|I|$, take $h\downarrow0$ at fixed $T,I$,
then $T\uparrow b$, then $\eta\downarrow0$. Optimality gives
\[
 (3b-2)w\int_c^R(r-c)\,dr\le(3a-2)W\int_c^R(r-c)\,dr .
\]
Cancel the positive integral before letting $w\uparrow W$,
since $c$ can depend on $w$. This contradicts $b>a$ in both
cases. The final assertion follows by testing the reverse pure
strip in the definition of $d_j$.
\end{proof}

\begin{corollary}[A height bound at a moving contact]\label{cor:moving37}
If \eqref{eq:descending33} holds, then
\[
          V\ \ge\ \frac{1/2+A\sqrt{3b/2}}{1+\sqrt{3b/2}}
          \ >\ 7/12 .
\]
\end{corollary}
\begin{proof}
Suppose otherwise and choose $c$ strictly between $V$ and
the displayed fraction. For reverse pure menus at $x\uparrow a$
replace the current menu by the two-lottery change of
Section~\ref{sec:seplift37} starting from separate prices
$q_j(x),1/2$. This separate starting menu is feasible since the
only forbidden sales are of the first item on $\{P<x\}$.
There is a fixed $\delta_0>0$ such that $P<x$ and $t>b-\delta_0$
force $r<c$ almost everywhere for every $x<a$, by the definition
of $V$. Hence an added first award at $r>c$ and
$t>q_j(x)-\delta(A-c)$ is safe for all sufficiently late $x$
with one fixed sufficiently small $\delta>0$. By the derivative
computed there at $q_j(x)=b$, the gain over separate prices
is strictly positive at the limit for such a fixed $\delta$,
also at $b=1$. It persists by continuity of revenue since the
actual pure menus converge to the separate prices by
Proposition~\ref{prop:moving37}. This contradicts optimality.
\end{proof}
\subsubsection{A necessary loss of separate prices away from the pure strip}
\label{sec:movingwidth37}
At the contacts of Proposition~\ref{prop:moving37} one may test
a reverse tilt on just the part of the menus with second upgrade
close to $1/2$. Define
\[
 W_0=\lim_{s\uparrow1/2}\lim_{\delta\downarrow0}
 \operatorname*{ess\,sup}_{b-\delta<t<b,\ 0<r<s}(C-P).
\]
Without \eqref{eq:descending33} there are still the bounds
$1/2+d\le W_0\le U$ by the proof of
Proposition~\ref{prop:cap33high}.
\begin{proposition}[Separate prices near a moving contact]\label{prop:movingwidth37}
Assume the forward pure menus converge to separate prices as
$t\uparrow b$. For $I_T=(q_i(T),a)$ one has
\[
 \lim_{\eta\downarrow0}\limsup_{T\uparrow b}
 \frac{|\{(x,y):x\in I_T,\ 0<y<W_0,\ S-p\le1/2+\eta\}|}{|I_T|}
        \le \frac{3a-2}{3b-2}W_0 .
\]
Thus on a positive fraction of the rectangle the second upgrade
must stay strictly above the separate pure limit $1/2$.
\end{proposition}
\begin{proof}
Fix $0<w<W_0$. Obtain $0<c<1/2$ such that for all late $T$,
almost everywhere for $t>T$ and $r>c$ one has $B>w$,
$C>a+w$. This is precisely the propagation argument in
Proposition~\ref{prop:moving37}, applied on $r<s<1/2$ to all
$t$ near $b$ by Proposition~\ref{prop:cap33high}.
Repeat its lottery and forward price increase, but select
only reverse menus on $x\in I_T$, $0<y<w$, $S-p\le1/2+\eta$.
For $0<h<\eta$ sufficiently small every strict lottery win
satisfies
\[
            c<r<(S-p-hc)/(1-h)<1/2+2\eta ,
\]
by comparison with the two original first-item choices.
Thus restrict the forward changes to $r<1/2+2\eta$, using the
joint increase only on $r\ge1/2-\eta$. Exactly the same
feasibility argument as in case 1 applies. There are no
conflicting second singletons under $r<1/2$, and the joint
increases add no items. The floors hold even at $t\ge b$.
Divide by $h|I_T|$, then let $h\downarrow0$ at fixed $T,\eta$.
With $m_T$ the selected area divided by $|I_T|$, optimality
implies, for sufficiently late $T$,
\[
 (3T-2)m_T\int_c^{1/2-\eta}(r-c)\,dr
 \le (3a-2)(W_0+\eta)\int_c^{1/2-\eta}(r-c)\,dr +15\eta .
\]
Here $S-p\ge1/2-\eta$ near $a$ by $d_j(a-)\ge b+1/2$
and $p<b$ on the selected strip. Take the upper limit as
$T\uparrow b$, then $\eta\downarrow0$, cancel the positive
integral and bound the omitted fraction by $W_0-w$ before
letting $w\uparrow W_0$.
\end{proof}
\subsubsection{The reverse cut when the other width exceeds two thirds}
\label{sec:bonus37}
Assume the hypotheses and notation of
Proposition~\ref{prop:exposure33}. Suppose
\[
                        V>A,\qquad U\le A+\Delta.
\]
Then $D\le A$ almost everywhere on
$x<a$, $y<A+\Delta$. Indeed, for each
$r\in(A,V)$ sufficiently close to $A$, we have
$r>U-\Delta$. The exposure proposition gives essential
limit points $(x,y,D)=(a,r+\Delta,r)$. Monotonicity of
$\max(A,D)$ in both coordinates gives $D\le r$ almost
everywhere on $x<a$, $y<r+\Delta$. Use a countable
sequence $r\downarrow A$.

Consequently, in the reverse cut calculation of
Proposition~\ref{prop:reversebundle33}, for almost every
crossed pair $(x,t)$ with $v(x,t)>A$ the rate is exactly
$2t-1$ throughout the strip $0<y<U-\epsilon$, up to
null sets. In fact $S-D<t$ would require
$D>S-t\ge v(x,t)>A$, impossible. Equality $S-D=t$
is null by Fubini. This statement about the rate applies
whenever the cut is made. Its joint feasibility must still
be checked in each application.

\subsubsection{Propagation to a positive length of global maxima}
\label{sec:many37}
Write $V_X(x)$ for the height $V$ of Proposition~\ref{prop:exposure33}
with $(x,x+\Delta)$ substituted for $(a,b)$. It is measurable by
section integrals at rational levels.
\begin{theorem}[A positive length of maxima]\label{thm:many37}
Under that proposition's hypotheses, if $V>A$ and $U\le A+\Delta$,
then
\[
 M=\{x>A:q_j(x+)=x+\Delta,\ V_X(x)>A\}
 \quad\text{satisfies}\quad
 |M|\ge 29/114+48\Delta/19 .
\]
\end{theorem}
\begin{proof}
Use $(P,B,C)$ against $(t,r)$, $(p,D,S)$ against $(x,y)$
and put $d=\Delta$. For $A<s<V$ the exposure proposition gives
$q_{iY}(s+)=s+d$. By left continuity and the inverse relation on
this interval, $q_{iY}(s)=s+d$ and $q_{jY}(s+d)=s$. Moreover
\[
       D(x,y)=y-d\quad (x<a,\ A+d<y<V+d)
\]
almost everywhere. Indeed use the essential limit points of
that proposition at rational $s\in(A,V)$. They give $D\le s$
almost everywhere on $x<a$, $y<s+d$ by monotonicity of
$\max(A,D)$. Take the infimum and use Theorem~\ref{thm:balance33}.

Fix $A<s<V$ and small $h>0$. On $s+d-h<y<s+d$ raise $D$
to at least $s$. On $s-h<r<s$, $0<t<w=1/2-\epsilon$ cut
$B,C$ to at most $s+d-h,P+s+d-h$ respectively.
As in Proposition~\ref{prop:cap33high} in the other physical
order, $S\ge s+1/2-o(1)$ uniformly almost everywhere on
$y>s+d-h$, since $(s,s+d)$ is a contact approached strictly
from below. Thus it suffices that no type $(t,r)$ with $r<s$, $t<w$ buys the second good against reports with $y>s+d-h$.

On the triangle $E_h=\{(r,y):s-h<r<s,\ s+d-h<y<r+d\}$
the reverse cuts earn the full rate $2y-1$ throughout $0<t<w$.
Indeed $B\ge q_{iY}(r)=r+d$ and $|\{x:D(x,y)<r\}|\ge a$.
But $P(t,r)<a$ almost everywhere for $t<b$, $r<V$ by the
monotonicity argument of Proposition~\ref{prop:exposure33}.
Thus $C-P<y$ would force $P>C-y\ge a$ by the usual capacity
check. The equality is null by Fubini. All other levels crossed by the cuts lie above $A$ and give nonnegative gains.

On $x<1/2$ hold $S$ fixed in the forward rise. Do the same
on $x>A$ whenever
\[
  |\{(t,r):t>x+d-h,\ r>s-h,\ P(t,r)<x\}|=0.
\]
Any new first award would replace an old second singleton by
a bundle, with $r>D\ge y-d>s-h$ and
$t>S-s\ge x+y-s>x+d-h$. The competing bundle was therefore
impossible. The competing first singleton is excluded by the
price floor or the displayed test. The reverse cut adds no
first item. Elsewhere use the joint rise with optional lotteries
of Proposition~\ref{prop:cap33high}. It only removes awards.
Both versions give the required suppression, since $S-D\ge1/2-o(1)>w$ on changing menus. All comparisons
are measurable and permit the usual repair.

The fixed-$S$ cost per unit rise is at most $3s-2$, and the
joint cost at most $2s-1+1/16+3h$ since $s-D\le h$.
For each $x$ the rises integrate over a subset of $E_h$.
On $x>A$ the exceptional set requiring joint rises decreases
as $h\downarrow0$. Its intersection lies in
$M_s=\{x\in M:V_X(x)\ge s\}$. Indeed positive area in the
test at all scales implies $q_j(x)\ge x+d$, hence
$q_j(x+)=x+d$ by maximality. It also gives $V_X(x)\ge s$.
Divide by $|E_h|$ and let $h,\epsilon\downarrow0$ in that order.
Bounding the fixed-$S$ cost on the full interval gives
\[
 (2(s+d)-1)/2\le 3s-2+(2s-1+1/16)(A-1/2+|M_s|).
\]
Send $s\downarrow A$ to conclude.
\end{proof}
\subsubsection{Excluding a large set of simultaneous price maxima}
\label{sec:bans37}
\begin{theorem}[Excluding large sets of simultaneous maxima]\label{thm:bans37}
Under the hypotheses of Proposition~\ref{prop:exposure33},
\[
                           V>A\quad\Longrightarrow\quad U>A+\Delta .
\]
\end{theorem}
\begin{proof}
Suppose $V>A$, $U\le A+\Delta$. Let $M$ be as in
Theorem~\ref{thm:many37}. Then $|M|\ge29/114$ and $M\subset(A,a]$
by rightmost maximality. Keep the notation of that theorem.
For every $x\in M$, almost everywhere on $t<x+\Delta,\ r<A$
one has $P(t,r)<x$. Indeed $V_X(x)>A$ gives positive areas
with $P<x$, $t>x+\Delta-\epsilon$, $r>A$ for every
$\epsilon>0$. Use monotonicity of $\max(A,P)$ and take
a countable sequence $\epsilon\downarrow0$. Thus off null sets the
forward bidder of type $(x,y)$ always gets the first good here,
by discount. Fix a regular $(x,y)$ with $x\in M$, $y<A$, using
Fubini for this assertion and feasibility. Then the reverse menu
$(p,D,S)$ has $D\le A$ by Section~\ref{sec:bonus37}, since
$x<a$ except on a null set. It must satisfy
\[
                   p\ge x+\Delta,\qquad S-D\ge x+\Delta .
\]
Indeed a violation of the first inequality gives a conflicting
first allocation at $t$ close to $x+\Delta$ from below.
A violation of the second gives $S<x+\Delta+A$, so at
$(t,r)$ close to $(x+\Delta,A)$ from below in both coordinates
one has $t>S-D$, $t+r>S$, also forcing a first allocation.
Both contradictions are on sets of positive area. In particular
the reverse bidder cannot get the first good anywhere on
$t<x$, up to null sets, even for $r>A$.

Apply the rounded and flattened field of Section~\ref{sec:field}.
Let $i,j,k,l$ index $(t,r,x,y)$, and denote the first scores of
the reverse and forward bidders by $f$ and $g$ respectively.
On $k\ge24$, $l<24$, $i<k$ and $x\in M$, we can subtract
\[
             L=\max(0,f,g)-\max(0,g)
\]
from the pointwise upper bound. The following two rational tests
suffice, where all integrals use the original unit-cube measures:
\[
 \int_{\{k\ge24,\ l<24,\ i<k\}} L>
                  \frac{1794}{10^6},\qquad
 \sup_{24\le k<36}\frac1{36}
 \operatorname*{ess\,sup}_{x\ {\rm in\ cell}\ k}
 \int_{\{l<24,\ i<k\}}L\,dt\,dr\,dy
                 <\frac{269}{10^6}.
\]
For the latter test replace $g$ by its lower endpoint on each
joint cell. This only increases $L$, and then $L$ is independent
of $x$ within the cell. In the first test use the two uniform
score intervals as in Section~\ref{sec:field}. Take the first
maximum rounded down (subtract one lattice unit from the upward
rounding) and the second rounded up. For the second test round
the first maximum up and use the exact constant for the second.
The integer checker \prog{code/gap/bans.py} gives, over the common
denominator $3359232000000000000000000$, respectively the lower
numerator $6028732715026734785135$ and upper numerator
$900414894381898508810$. Only one good and one direction of
the prohibition were used.

The complement of $M$ within $[A,1]$ has length at most
$1/3-29/114$. Thus regardless of how $M$ intersects the grid,
the resulting revenue bound is strictly below
\[
 \frac{877964-1794+(12-36\cdot29/114)\,269}{10^6}
       =\frac{4165439}{4750000}<0.876975.
\]
This contradicts the feasible revenue of Section~\ref{sec:lower}.
\end{proof}
\subsection{What a decline from the largest price gap requires}\label{sec:decline37}
\subsubsection{The obstruction persists along varying price gaps}
\label{sec:limits37}
Continue to assume discount and bundle dominance. Let $\Delta>0$
be the maximum over all four orientations. Fix one orientation with
$\sup_x(q_j(x+)-x)=\Delta$. Let $a_*$ be the rightmost maximizer
\emph{in this orientation}, allowing $a_*=A$. For local contacts
$(a_n,b_n)$ satisfying \eqref{eq:local33} use the heights
$U_n,V_n$ of Proposition~\ref{prop:exposure33} and put $d_n=b_n-a_n$.

\begin{lemma}[Limits along varying price gaps]\label{lem:limit37}
If $a_n\to a_*$, $d_n\to\Delta$ and
$\limsup_n(U_n-d_n)\le A$, then $\limsup_n V_n\le A$.
\end{lemma}
\begin{proof}
Suppose on a subsequence $V_n>R>A$. We can shrink $R$ to
have $R+\Delta<1$ by Corollary~\ref{cor:finwidth33}. For each rational $s\in(A,R)$, eventually
$U_n-d_n<s<V_n$. The proof of
Proposition~\ref{prop:exposure33} through its positive-area
claim uses only \eqref{eq:local33}, as explained in
Theorem~\ref{thm:descending33}. Thus for each $e>0$ there is
positive area with $x>a_n-e$, $y>s+d_n-e$ and $D<s+e$.
Coordinatewise monotonicity of $\max(A,D)$, followed by
countable limits, gives
\[
       D(x,y)\le s\quad\text{a.e. on }x<a_*,\ y<s+\Delta .
\]
It follows that $D\le A$ on $x<a_*,\ y<A+\Delta$, and
$D=y-\Delta$ on $x<a_*,\ A+\Delta<y<R+\Delta$ by
Theorem~\ref{thm:balance33}. In particular the definition of
the reverse schedule and maximality imply
$q_{iY}(s)=s+\Delta$ on $(A,R)$, and
$q_{jY}(s+\Delta)=s$ there by inversion.
For almost all $t<1/2$, $r<R$, one also has $P(t,r)\le a_*$.
Indeed at each $n$, monotonicity and $V_n>R$ give $P<a_n$
there. Strict inequality need not persist in the limit.

These are exactly the inputs needed for the price change in
Theorem~\ref{thm:many37} with $(a,V)$ replaced by $(a_*,R)$.
In particular $C-P<y$ on the triangle would imply
$P>C-y\ge a_*$, still impossible with the weak inequality.
The cost estimate only uses the global bound $\Delta$.
Thus the same set of maximizing coordinates has length at least
$29/114$. It lies to the left of $a_*$ up to an endpoint.
The proof of Theorem~\ref{thm:bans37} applies with $a_*$,
using the bound on $D$ just proved. This is a contradiction.
\end{proof}

\begin{lemma}[A height margin at a contact]\label{lem:margin37}
At a contact satisfying \eqref{eq:local33}, \eqref{eq:descending33}
and \eqref{eq:barrier33high}, one has
\[
                          V>A+d/40 .
\]
\end{lemma}
\begin{proof}
If $V\le A$, Theorem~\ref{thm:descending33} applies. Suppose
$A<V\le A+d/40$. Use the change in that proof, with joint
forward rises on $r\ge A-\epsilon$ and fixed bundle price
below. The separate reverse limit follows from
Proposition~\ref{prop:moving37}. All feasibility checks for the
new second awards and the bound
$C-P\le\max(U,r+d)+o(1)$ only use the region $r<A-\epsilon$
here. The other forward changes remove awards, and the
reverse cuts still work under \eqref{eq:barrier33high}.

At a crossed pair $(x,t)$ in that proof let
$v=|\{r:P(t,r)<x\}|$. Then $L\le v\le V+\epsilon$ for
sufficiently late $T$, using Theorem~\ref{thm:floor29}. The extra cost above the previous
quadratic estimate is at most $5(V-A+2\epsilon)$, since the
joint rise changes utility by at most the increment and the
two edges and interior have total absolute weight five.
Thus the net surplus per pair is bounded below by
\[
 3dUv-5(V-A)-\tfrac12(\min(A,v)-1/2)_+^2
   +{\bf1}_{v>1/2+\epsilon}\frac{2t-1-(3t-2)v}{12}
   -O(\epsilon)-o(1).
\]
Here the last positive term uses $0<y<1/12$ and the separate
reverse limit as in Theorem~\ref{thm:descending33}. Its numerator
for late $T$ is at least $1/3-d/40-\epsilon$ because
$2t-1-(3t-2)A=1/3$ and $0<3t-2\le1$. When present, this
term more than pays the quadratic loss, bounded by $1/72$.
Otherwise the quadratic is at most $\epsilon^2/2$.
Since $U\ge1/2+d$ by the local exposure argument, the remaining
limiting lower bound is at least
$d(3L/2-1/8)>0$. Take $\epsilon$ small and then $T$ close to
$b$. The set of crossed pairs has positive area, contradicting
optimality. The error estimates here are for each fixed contact.
\end{proof}

\begin{theorem}[Separate limits near a contact]\label{thm:twosep37}
With $a_*$ and $\Delta$ as above, there is a neighborhood of
$(a_*,\Delta)$ in the $(a,d)$ plane in which every contact
satisfying \eqref{eq:local33} and \eqref{eq:descending33}
has both of the following essential limits on the pure strips
$0<r<1/12$ and $0<y<1/12$.
\[
 \lim_{t\uparrow b}(P,B,C)=(a,1/2,a+1/2),\qquad
 \lim_{x\uparrow a}(p,D,S)=(b,1/2,b+1/2).
\]
In particular both heights $U,V$ are strictly larger than $7/12$.
\end{theorem}
\begin{proof}
The reverse limit holds at every such contact by
Proposition~\ref{prop:moving37}. If the forward limit fails,
the pure-strip dichotomy in the proof of
Theorem~\ref{thm:descending33} gives uniform strict discounts
on a left neighborhood of $b$. In that argument $q_i(t)\to a$
from below, so the opposite roles can be used. The strict
pure menus have $C=H_i(t)$ by the lottery test and
\eqref{eq:K29}, with $B\le A$. As shown before
Proposition~\ref{prop:reversebundle33} their barrier gives
\eqref{eq:barrier33high} and $U\le A$.
If failures occurred arbitrarily close to $(a_*,\Delta)$,
choose a sequence of them. Lemma~\ref{lem:margin37} would give
$\liminf V_n\ge A+\Delta/40$ whereas Lemma~\ref{lem:limit37}
gives $\limsup V_n\le A$. This proves the neighborhood assertion.
For $V$ apply Corollary~\ref{cor:moving37}. For $U$ use exactly
its two-lottery test at the forward separate limit, since $p<t<b$
with $x$ near $a$ forces $y\le U+o(1)$ in the essential sense
used there. The resulting bound uses $a$ in place of $b$,
and $a>A$ gives the strict inequality.
\end{proof}
\subsubsection{Accounting for plateaus and singular price schedules}
\label{sec:layers37}
Keep the hypotheses of Section~\ref{sec:limits37}.
Set $Q(x)=q_j(x+)$ for $A\le x<1$, extending by the left
limit at one. Define
\[
 F(x)=\max_{x\le z\le1}(Q(z)-z)_+ .
\]
Call $\mathcal P$ the open set where $Q$ is locally constant.
For $A<x<1$ call $x$ a member of $\mathcal S$ if
$q_j(x)>x$, both limits in Theorem~\ref{thm:twosep37}
hold at $(x,q_j(x))$, and the pure menu against first coordinate
$x$ is separate at $q_j(x),1/2$ for almost every $0<y<1/12$.
The limits are essential, so this is a measurable test by
integrating the bad sets at rational margins and neighborhood
sizes.

\begin{theorem}[Plateaus and singular schedules]\label{thm:layers37}
For some $0<\eta<\Delta$, writing
$J=\{x:\Delta-\eta<F(x)<\Delta\}$, one has
\[
 \eta=\int_{J\cap\mathcal P}(-F')\,dx+
       \int_{(J\setminus\mathcal P)\cap\mathcal S}(-F')\,dx .
\]
On the contributing part of the first set $-F'=1$ almost
everywhere. On the second, $0\le -F'\le1$.
In particular if the high schedule is strictly increasing,
the second alternative has length at least $\eta$.
\end{theorem}
\begin{proof}
The maximum exists by upper semicontinuity. The running
maximum $F$ is nonincreasing and $1$-Lipschitz. Indeed for
$x<x'$ a maximizing $z<x'$ loses at most $x'-z$ when
replaced by $x'$, since $Q$ is nondecreasing. Thus $F$ is
absolutely continuous even if $Q$ has jumps or singular variation.
We have $F(A)=\Delta$, $F(1)=0$ and $F=\Delta$ up to and
including $a_*$. The integral of $-F'$ on $J$ is $\eta$,
for instance by truncating the absolutely continuous function
between the two levels. By compactness and rightmost maximality
all points of $J$ approach $a_*$ uniformly as $\eta\downarrow0$.
Fix $\eta$ small enough for Theorem~\ref{thm:twosep37}.

At a differentiability point $x\in J$ with $F'(x)<0$ the
maximizer must be $x$, since any later one forces a right
interval of constancy. Hence $Q(x)=x+F(x)$. For every small
$h>0$, $F(x-h)>F(x)$, so at some $z\in[x-h,x)$,
$Q(z)>z+F(x)$. Right continuity gives a positive length of
such points. Since $q_j$ and $Q$ agree off a countable set of jumps, this proves the left strict test in
\eqref{eq:descending33}, and the right weak test follows from
the definition of $F$. On an open plateau the active linear
function $Q(x)-x$ has derivative $-1$, equal to $F'$ at
the contact by differentiability.

Outside $\mathcal P$, discard the countably many discontinuities,
plateau endpoints and boundary points of the full interval.
Then $Q(x)=q_j(x)=b$ and there is no other coordinate with
the same price. The inverse relation gives $q_i(b)=x$.
Indeed for any regular $z<x$ with $q_j(z)<b$ one has
$q_i(t)\ge z$ for almost all $q_j(z)<t<b$. For regular
$z>x$ with $q_j(z)>b$ one has $q_i(t)\le z$ for almost
all $A<t<b$. Take limits by left continuity.
For any $t<b$ above $A$ there are coordinates strictly below $x$ with
$q_j>t$, so $q_i(t)<x$. Monotonicity covers $t\le A$ too.
This proves \eqref{eq:local33}.
Theorem~\ref{thm:twosep37} gives both essential limits.
By one-sided Lebesgue differentiation of the first and second
moments of each price over the low strip, the reverse triple
equals its left limit for almost every such $x$ and almost
every low second coordinate. Thus $x\in\mathcal S$ up to null
sets. This proves the formula. No absolute continuity of
either inverse schedule is required.
\end{proof}
\subsubsection{A switch back to a discount requires a price jump}
\label{sec:phase37}
Keep discount and bundle dominance. Use $q=q_i(t)>A$, so $t>A$ by Theorem~\ref{thm:reserve33}.
The pure strip $0<r<1/12$ has only a first-item restriction
by Corollary~\ref{cor:finwidth33}. The price $P$ is $q$, and
$B\le A$ by Theorem~\ref{thm:floor29} and Section~\ref{sec:purestrip}. Denote pure revenue by $R_i(t)$ and put
$S_0(q)=q(1-q)+1/4$. These definitions use the common
revenue of the pure menus, which can be copied across this
strip. They can also be copied to earlier first coordinates by
nesting of the prohibitions. Consequently $R_i$ is nonincreasing
up to null sets. For these statements, comparisons for almost
all ordered pairs suffice by Fubini. Restrict to Lebesgue
points to order the revenues on a single set of full measure.

\begin{theorem}[A switch back to a discount]\label{thm:phase37}
There is a constant $\gamma>0$, common to all four orientations
of the given optimizer, with the following properties.
\begin{enumerate}
\item Almost everywhere on the pure strip with $q_i(t)>A$,
either the prices are $(q,1/2,q+1/2)$, or they are strictly
discounted and $R_i(t)\ge S_0(q)+\gamma$.
\item On the interval $q_i>A$, up to null sets, the two cases
alternate only finitely often. Each transition from separate
pricing back to strict discount occurs at an upward jump in
$q_i$ of size at least $\gamma$.
\item If that orientation uses continuous prices $q_i$ on this
interval, the separate pure menus, if present on positive
measure, fill a terminal interval up to null sets.
\end{enumerate}
\end{theorem}
\begin{proof}
The key is to rule out a limiting approach to separate
prices through strictly discounted pure menus. Suppose there
are regular such menus with $B\to1/2$ and $C-q\to1/2$.
By \eqref{eq:K29}, $C-B=K(t,C)<q$, so $H_i(t)\le C$.
For late members of the sequence, on $21/100<r'<22/100$,
\[
 t+r'<q+2/15+22/100<C
\]
by Theorem~\ref{thm:balance33} and Corollary~\ref{cor:finwidth33}.
Write $P',B',C'$ for the prices at $(t,r')$.
If $C'>C$, Proposition~\ref{prop:moving33} forces $P'=q$.
Choose $c$ with $C<q+c<C'$ and offer $(1,\beta)$
at $q+\beta c$. Its strict winners have $x>q-\beta$,
$x+y>q+c>C$. For sufficiently small $\beta>0$ this excludes
the opposite first singleton by $H_i(t)\le C$. The opposing
bundle is excluded by sum dominance and the second singleton
by $r'<1/2$. Since $q>A$, the strict gain in
Section~\ref{sec:lotterytest} is impossible. The comparisons
hold for almost all $r'$ at regular $t$ by countable choices
of the two rational parameters on strict margins.

We have proved $C'\le C$. Therefore
\[
 B'\le C'-K(t,C')\le C-K(t,C)=B.
\]
But $(t,r')$ lies a fixed distance inside the second monopoly
demand region. Indeed $r'>21/100>L$ and
$t+r'>A+21/100>b_*$. By Theorem~\ref{thm:unconditional33}
in the second order the essential lower bound for $B'$ there
is strictly above $M$, which is at least $1/2$ by
Theorem~\ref{thm:min29} and the definition of $M$.
This contradicts the assumed limit.

Separate pricing at $q,1/2$ is always feasible on the pure
strip. Thus a separate optimum uses those prices. If strict
discounts had no uniform positive revenue advantage over this
comparison, pass to a converging sequence of price triples
with revenue difference tending to zero. A separate limiting
triple must have second price $1/2$ by the separate quadratic,
already excluded. At a strictly discounted limit the
paired-plane test of Proposition~\ref{prop:unique} with the
separate comparison gives a fixed positive gain over the
mixture. In detail, raise the plane pairing the separate
second singleton and the other bundle. Its cell has positive
width between the limiting first upgrades and height strictly
greater than $1/3$ on that open interval. The right-edge
contribution to the deficit is zero even at $q=1$, since
the separate bundle can replace the separate second
singleton there. The top length is at most the width.
The derivative is strictly positive. A fixed sufficiently small
rational increase retains a positive gain along the sequence
by continuity of revenue for the finite maxima. Feasibility
holds on the actual slices because the plane is never needed
where the first item is forbidden. This contradicts optimality
and proves the first assertion.

For regular $s<t$ with separate pricing at $s$ and strict
discount at $t$, monotonicity gives
\[
 \gamma\le S_0(q_i(s))-S_0(q_i(t))\le q_i(t)-q_i(s).
\]
Every finite ordered list of regular points has at most
$(1-A)/\gamma$ disjoint changes in that direction. Hence
there are finitely many intervals of constant status up to
null sets. For example, take a list with the maximum number
of alternations. Between consecutive entries the status can
switch only once, or one could insert more entries.
At each switch in the indicated direction take one-sided
limits in the last inequality. This proves the remaining claims.
\end{proof}

\begin{corollary}[Plateaus or separate prices after a contact]\label{cor:blocks37}
In Theorem~\ref{thm:layers37}, either $q_j$ has a nontrivial
plateau with positive discrepancy, or both pure strips have
separate prices on nonempty intervals immediately to the right
of $a_*$ and $a_*+\Delta$, respectively. In the latter case
the restrictions $q_j(x)>A$, $q_i(t)>A$ hold on these intervals.

In particular, if both inverse schedules are continuous and
strictly increasing on the high square, a positive maximum
in this orientation forces separate pricing on both pure
strips all the way to one after the corresponding coordinates.
\end{corollary}
\begin{proof}
In the absence of such a plateau, for arbitrarily small
$\eta>0$ the second integral in Theorem~\ref{thm:layers37}
is positive. At its contributing points $x>a_*$ we have
$q_j(x)>a_*+\Delta$, since equality would force a plateau.
They approach $a_*$ and the prices approach $a_*+\Delta$
by right continuity. If $a_*+\Delta=1$ this alternative
is impossible. At the corresponding prices $b=q_j(x)$ the
left pure limits are separate on both sides by
Theorem~\ref{thm:twosep37}. The uniform advantage in
Theorem~\ref{thm:phase37} forces actual separation almost
everywhere in sufficiently short left neighborhoods of each
of these points and prices. Since $q_i(b)=x>A$, these
neighborhoods may be taken where $q_i>A$. The finiteness
of the number of switches and monotonicity now give the two
asserted intervals, including the case $a_*=A$. The continuous
case follows from the same theorem.
\end{proof}
\subsubsection{Exact prices near the upper end of continuous inverse schedules}
\label{sec:term37}
Continue with discount and bundle dominance, and assume the two
inverse schedules for this physical good are continuous and strictly
increasing on $(A,1)$. Suppose both pure strips have separate prices
eventually, as in Corollary~\ref{cor:blocks37}. Use the notation
$P,B,C$ against $(t,r)$ and $p,D,S$ against $(x,y)$. Write
\[
 u(x,y)=S(x,y)-p(x,y),\qquad
 \lambda(r)=\max\left\{\frac12,\
   \operatorname*{ess\,sup}_{u(x,y)<r}y\right\},
\]
using zero for an empty essential supremum.
\begin{proposition}[Prices near the upper end]\label{prop:terminal37}
For some $T<1$ and almost every $T<t<1$, $0<r<1/2$,
\[
 P=q_i(t),\qquad B=\lambda(r),\qquad
 C=\min\{H_i(t),q_i(t)+\lambda(r)\}.
\]
If $\lambda(r)\le A$, the prices are separate. The conclusion
holds also with bidders interchanged, with the reverse quantities.
\end{proposition}
\begin{proof}
The schedules tend to one at one by inversion and strict increase.
Indeed if one had a smaller limit the other would equal one
throughout an interval. On the separate pure tail the two-lottery
test of Proposition~\ref{prop:seplift37} gives almost everywhere
\[
 H_i(t)\ge q_i(t)+7/12 .
\]
Here the only opposing demand is $\{p<t\}$ for the first item,
whose essential supremum in $x$ equals $q_i(t)$. Thus its height
at this supremum in the test is $H_i(t)-q_i(t)$.
The analogous bound holds in reverse. Consequently by
Proposition~\ref{prop:moving33}, almost everywhere on the reverse tail,
\[
                       S(x,y)\ge q_j(x)+1/2 .
\]
Indeed $d_j(x)\ge q_j(x)+1/2$ there, and $S(x,y)\ge d_j(x)$
almost everywhere by the defining infimum and differentiation.

Take $T>A$ large enough that the pure forward tail includes $(T,1)$,
$q_i(T)$ lies inside the reverse tail, and $q_i(t)>t-1/12$ on
$(T,1)$. First we claim
\[
               p>T\quad\Longrightarrow\quad S-p\ge1/2
               \quad\text{almost everywhere}.
\]
If $p=q_j(x)>T$, then $x\ge q_i(T)$ by inversion and the reverse
tail floor applies. Otherwise $p>\max(T,q_j(x))$ by discount and
capacity. By \eqref{eq:asymallprice} there are regular forward
menus with $t\to p$ from below, $C<x+y$, $C-B<x$.
We may choose $t>\max(T,q_j(x))$, so $q_i(t)>x$ by inversion
(or $x\le A$). Hence \eqref{eq:K29} implies
$C\ge H_i(t)\ge q_i(t)+7/12>t+1/2$. This gives
$S\ge x+y\ge p+1/2$ by bundle dominance.

For $t>T$ and $r<1/2$, the reverse bidder therefore receives
item two precisely when $u<r$, up to ties. Indeed $D\ge1/2$
and $u<r$ implies $p\le T<t$. On $x>q_i(t)$ neither a reverse
first singleton nor a reverse bundle is possible, since $p\ge
q_j(x)>t$ and $S\ge q_j(x)+1/2$. Thus $P=q_i(t)=q$ by
\eqref{eq:asymallprice}. Also $B\ge\lambda(r)$ by discount,
capacity and the singleton floor. Separate prices $q,\lambda(r)$
are feasible, and any separate optimum has this second price by
the separate quadratic. If $B>A$, identity \eqref{eq:asymallprice}
in the other order forces $B=\lambda(r)$.

Any strictly discounted menu on this rectangle must have
$C\ge H_i(t)>t+r$ by \eqref{eq:K29}. In fact $C=H_i(t)$.
In case of strict excess choose $0<c<C-q$ with $q+c>H_i(t)$.
The option $(1,\beta)$ at price $q+\beta c$ for small $\beta>0$
is strictly profitable as in Section~\ref{sec:lotterytest}.
Its winners have $x>q-\beta$, $x+y>q+c$, excluding the reverse
first singleton by $H_i(t)$, the bundle by sum dominance and
the second singleton by $r<1/2$. If strictly discounted menus
with $B\le A$ occupied a positive length at a regular $t$, then
Proposition~\ref{prop:nocross29} would give $C\ge H_i(t)$ almost
everywhere at this $t$, contrary to the separate pure menus at
$C=q+1/2$. This proves the claims on every strict branch.

Finally, a separate menu with $q+B>H_i(t)$ admits a small bundle
price cut. Every new bundle requires $x>q-\delta$, $x+y>q+B-\delta$
at a cut $\delta>0$. For sufficiently small $\delta$ all reverse
purchases are excluded as in the lottery test just given.
The derivative of revenue with respect to the bundle price from
the discounted side is $1-2q-2B+3qB<0$ at separation. It is
negative at both $B=1/2$ and $B=1$, since $A<q<1$, and is
affine between. Thus the cut improves strictly. These comparisons
hold on common regular slices by rational choices and the
simultaneous repair, proving the formula.
\end{proof}
\subsection{Tests that relax the price assumptions}\label{sec:relax37}
\subsubsection{Three contacts required by a premium when only one good is contested}
\label{sec:three37}
Suppose a deterministic mechanism is optimal against arbitrary
randomized mechanisms. Impose no price comparisons or symmetry.
In either order write $P,B,C$ at the rival report $(t,r)$
and let $E_t=\{(x,y):p(x,y)<t\}$, with $p$ the opposite first
price. Throughout this subsection take $0<t<\sqrt{2/3}$,
$0<r<\min(1/3,\sqrt{2/3}-t)$. Only the first good is contested,
and precisely on $E_t$, up to null sets.

\begin{theorem}[Three contacts at a premium]\label{thm:three37}
At almost every such premium menu, writing $s=C-P-B>0$,
$Q=P+s=q_i(t)$, one has
\[
 B\le \tfrac12+\frac{s(3Q-2-2s)}4\le\frac{17}{32}.
\]
The active constraint on $B$ in Section~\ref{sec:purestrip}
must be the one from the competitor. In particular
\[
 \operatorname*{ess\,inf}_{E_t\cap\{x>P\}}(y-x)=B-P .
\]
For every $\eta>0$ there is positive area of $E_t$ with
$x>Q-\eta$, $y>B+s-\eta$. If $PB>1/3$, there is also
positive area of $E_t$ with $x>P-\eta$, $y<B$.
These conditions allow the contact at $y-x=B-P$ to occur
in the limit at the upper endpoint of the switch segment.
\end{theorem}
\begin{proof}
For small $\delta>0$ use the menu with utility
\[
 \max\{0,\ x-P,\ x-P+\delta(y-B),\
               y-B+\delta s,\ x+y-C+\delta s\}.
\]
No first award is added. Indeed on $y<B$ the first singleton
is unchanged and the bundle cannot beat it. On $B<y<B+s$
the tilted branch beats the bundle and the second singleton
has risen by more than the tilted branch has risen above the
old first singleton. Above $B+s$ the bundle beats the tilted
branch and the comparison with the second singleton is
unchanged. The second good is free of competing claims.
This proves feasibility after the usual repair.

Compared with lowering every nonempty price by $\delta s$,
the first-order utility gain is reduced only on the old
first singleton cell, by $s$ per unit of $\delta$ below $B$
and by $B+s-y$ above $B$. Its section width is
$1-P-(y-B)_+$ on $y<B+s$ and its right-edge section has
unit density there. At $y=B+s$ the utility correction is zero,
including the case $B+s=1$. The common cut derivative is
$s(3PB-1)$ by the utility identity. Thus bounded convergence gives
\[
 \begin{aligned}
 0&\ge s(3PB-1)+(2-3P)(sB+s^2/2)-s^3/2\\
  &=(2B-1)s+\tfrac12(2-3P-s)s^2.
 \end{aligned}
\]
Division by $2s$ proves the first bound. For the second,
$Q\le1$ and $\max_{s\ge0}s(1-2s)=1/8$.

By Lemma~\ref{lem:cubic33} one has $P>16/25$, so
$1-s\ge P>B$. The stationary second price in
Section~\ref{sec:purestrip} exceeds the new upper bound by
$s(3P-2+2s)/4>0$. For $P<A$ this strict sign follows from
$2-3P\le s^3/(B+s)^2<s$. Thus the only remaining constraint
in the minimum formula there is the essential infimum over
$E_t\cap\{x>P\}$. The upper endpoint property follows from
the definition of $Q$ and the rule excluding first awards
on $E_t$. In particular $x>P$ there implies $y\ge B+x-P$.

Finally if $PB>1/3$, a small common cut of all nonempty
prices strictly raises revenue. It preserves all strict
comparisons among purchases. A new first sale must replace
no sale and requires $x>P-\eta$, $y\le B$ when the cut
is smaller than $\eta$. Thus a positive area of these points
must be forbidden. As in Section~\ref{sec:purestrip} these
tests use rational increments, section integration and the
simultaneous repair.
\end{proof}

\begin{proposition}[Four orientations at a discounted menu]\label{prop:relabeled37}
At a common regular $(t,r)$ on this strip compare all four
orientations. If one is a discounted menu $f$ with first
price $A$ and bundle price $c\le19/20$, none of the four
menus can have a positive premium. If also $t<16/25$ then
all four first prices equal $A$.
\end{proposition}
\begin{proof}
Suppose another menu $g$ has a premium. Denote its prices
by $P,B,C$ and write $b$ for the second price in $f$,
$k=c-b$. Then $b\ge G(k)-k\ge1/2$ by
Section~\ref{sec:purestrip}. In particular
$k\le9/20<P$ and $c-A<1/3<B$.
Mix the two optimal relabelings equally. With
$f_0=\max(0,x-A,y-b)$ and $g_0=\max(0,x-P)$, replace their
mean by
\[
 \max\{(f+g)/2-\delta,\ (f_0+g_0)/2\}
\]
for small $\delta>0$. The second branch cannot newly assign
the first good in $f$. In order to newly assign it in $g$,
one would need $x>P$ and an old second singleton in $g$,
so $y>B$, $x+y>P+B\ge2/\sqrt3$. But then $f$ gives
the bundle by a fixed positive margin over $f_0$,
using $P>16/25>k$, $B>1/3>c-A$, $c\le19/20$.
This prevents the second branch from winning there.

The limiting deficit per unit of $\delta$ is one on the
$f$ bundle and also on $x<k,\ y>B$. On the top edge it
is at most one and on the right edge it vanishes for $y<c-A$
because $c-A<B$. As in Proposition~\ref{prop:compare33},
the gain derivative is at least
\[
             2(G(k)-c)+3k(b-B).
\]
Consequently by Theorem~\ref{thm:three37}
\[
 0\le (2-3k)c-\tfrac53+\tfrac32k^2+3k(17/32).
\]
On $k\le17/60$ use $c\le A+k$ to bound the right side by
$-1/3-3k^2/2+51k/32$, increasing there to $-7/3200$.
On $17/60\le k\le9/20$ use $c\le19/20$.
The resulting polynomial is convex with endpoint values
$-7/3200$ and $-271/9600$. This proves the contradiction.

Finally if $t<16/25$, consider a discounted $g$ with $P>A$.
In the mean raise just the plane pairing the first singleton
in $f$ with empty in $g$. This plane's strict region is
\[
     A<x<P,\qquad
     0<y<\min\{c-A,B,C-x\}.
\]
It has positive area and no strict upper-edge contact.
Neither reverse buyer is active there, since $y<c-A<1/3$
and Lemma~\ref{lem:cubic33} applies in both reverse orientations.
Hence the price change is feasible and its derivative is at
least three times that area, a contradiction. As first prices
on discounted menus on this strip are at least $A$, the claim
follows. All comparisons use regular sections of the finite
set of relabelings and countably many rational changes.
\end{proof}
\subsubsection{A pressure test for arbitrarily small premiums}
\label{sec:premiumlift37}
Here allow all competing prices and consider an arbitrary
premium slice with $r<m$, where $m$ is a common lower bound
on singleton prices. A competing bundle need not be excluded
on the whole slice. Keep the notation $Q=P+s$,
$u=B+s$, and define
\[
 U=\lim_{n\to\infty}\operatorname*{ess\,sup}
      \{y:p(x,y)<t,\ x>Q-1/n\}.
\]
By Theorem~\ref{thm:reciprocity33}, $Q=q_i(t)>A$.
In particular $U\ge u$ by the first-item exclusion condition.
\begin{proposition}[A pressure test for small premiums]\label{prop:premiumlift37}
Almost everywhere on these slices with $U<A$,
\[
  (U-1/2)^2\ge (B-1/2)^2+
       \tfrac32 Q(A-U)^2
       +(2-3P)s(B+s/2)-\tfrac12s^3 .
\]
In particular, on any sequence of regular premium menus
with $r<m$, $s\to0$ and $Q\to Q_0$, one has
\[
 \liminf U\ge
 \frac{1/2+A\sqrt{3Q_0/2}}{1+\sqrt{3Q_0/2}}\ge 7/12 .
\]
On the smaller strip of Theorem~\ref{thm:three37} this implies
$\liminf(U-B-s)\ge1/12$. In particular if $U=B+s$ on
that strip, the premium cannot be arbitrarily small.
\end{proposition}
\begin{proof}
Fix $U<c<A$ and small $\delta>0$. Write the new utility as
$\max\{h(y),x+g(y)\}$, where
\[
 \begin{aligned}
 h(y)&=(y-B)_+-\delta\min((y-B)_+,A-B),\\
 g(y)&=-P+(y-u)_+-\delta\min\{\max(s,y-B),c-B\}.
 \end{aligned}
\]
Each function has successive slopes $0,1-\delta,1$.
Thus the maximum gives a legal normalized menu. On $y\le B$
the first threshold increases by $\delta s$ with no new
second award. On $B<y<u$ it increases by $\delta(u-y)$,
so a new second award can occur only against an old first
singleton. There was no competing bundle there and $r<m$
excludes a competing second singleton. On $u<y<c$ the first
threshold stays at $Q$. On $y>c$ it falls by at most
$\delta(A-c)$, a safe change since $p<t$ is absent almost
everywhere above this height with $x$ sufficiently close
to or greater than $Q$, and the buyer already received the
second item. No second award increases above $u$.

Put $b(y)=-\min((y-B)_+,c-B)$. The contribution to the
revenue derivative treating the utility derivative as
$b(y)$ everywhere is
\[
 b(1)-2\int_0^1 b(y)\,dy
             =(B-1/2)^2-(c-1/2)^2.
\]
Above $c$ the additional change on $x<Q$ is
$-\min(y-c,A-c)$, giving the correction
$3Q(A-c)^2/2$ by integrating the top and the area terms.
This also holds at $Q=1$, since the right edge keeps
the larger first-branch derivative $b(y)$.
Below $u$ there is another correction on the old first
singleton, where the derivative is $-s$ instead of $b(y)$.
Its contribution is
\[
  s B(2-3P)+\int_0^s (s-z)(2-3P-3z)\,dz
    =(2-3P)Bs+(1-3P/2)s^2-s^3/2 .
\]
The sum is nonpositive by optimality. Letting $c\downarrow U$
proves the inequality.
All tests admit countably many rational choices, bounded
convergence and the simultaneous repair.

For the limiting assertion, on a subsequence giving the lower
limit below $A$ take limits $U\to U_0$, $B\to B_0\le U_0$.
If $U_0\le1/2$ the squared difference from $1/2$ is at most
$(B_0-1/2)^2$, contradicting the inequality. Thus $U_0>1/2$
and taking square roots gives the result. On the smaller strip
the first bound of Theorem~\ref{thm:three37} gives
$\limsup B\le1/2$ as $s\to0$, proving the final assertions.
\end{proof}
\subsubsection{A two-sided restriction on gaps in first-item pressure}
\label{sec:gap37}
Use the strip of Theorem~\ref{thm:three37}. Include separate
prices by allowing $s=0$ and assume $Q=P+s>A$. Let $u=B+s$.
For $a=P,Q$, define a compact subset $K_a$ of $[0,1]$ by
putting $y\in K_a$ if every neighborhood $I$ of $y$ and every
$\eta>0$ satisfy
\[
             |E_t\cap\{x>a-\eta,\ y'\in I\}|>0 ,
\]
where $(x,y')$ are the variables of integration.
On a compact interval disjoint from $K_a$ some common
$\eta>0$ works to give zero area, by a finite subcover.

\begin{theorem}[Gaps in first-item pressure]\label{thm:gap37}
At almost every such report, take $0\le c<w<d\le1$ and write
$R=(d-w)(w-c)$.
\begin{enumerate}
\item If $d\le B$ and $(c,d)\cap K_P=\varnothing$, put
$\lambda=(B-w)/(u-w)$. Then
\[
 0\ge(B-1/2)^2-(w-1/2)^2+
 \tfrac12\big[(3P-2)(\lambda R-s(B-w))-\lambda s^3\big].
\]
\item If $c\ge u$ and $(c,d)\cap K_Q=\varnothing$, then
\[
 0\ge(B-1/2)^2-(w-1/2)^2+
 (2-3P)s(B+s/2)-s^3/2+(3Q-2)R/2.
\]
\end{enumerate}
For separate prices $B=1/2$. On either side of $1/2$, every
gap $(c,d)$ of $K_Q$ satisfies
\[
 (3Q-2)(d-c)^2\le8|d-1/2|\,|c-1/2|.
\]
In particular $K_Q$ has points arbitrarily close to $1/2$
on both sides. If $K_Q$ is a finite union of closed intervals
and points, $1/2$ belongs to its interior.
\end{theorem}
\begin{proof}
Write the utility as $\max(h(y),x+g(y))$ with
$h=(y-B)_+$ and $g=-P+(y-u)_+$. Choose a two-point
variable $Z$ with support $\{c,d\}$ and mean $w$. It only
specifies the coefficients of the new menu. Then
\[
 T(y)=\mathbb E(y-Z)_+-(y-w)_+
\]
is nonnegative, supported on $[c,d]$, and has integral $R/2$
by direct integration. Work first with the closed interval
disjoint from the indicated compact set, and use limits for
the endpoints.

Perturb $(h,g)$ by $\delta(H,G)$ for small $\delta>0$.
For the lower gap use
\[
 H=(y-w)_+-(y-B)_+,\qquad
 G=\lambda\big(\mathbb E(y-Z)_+-(y-u)_+\big).
\]
For the upper gap use
\[
 H=(y-w)_+-(y-B)_+,\qquad
 G=\mathbb E(y-Z)_+-(y-u)_+-s .
\]
Both new branches are convex with slopes in $[0,1]$ by
the order of their breakpoints, and normalization is preserved.
For the lower gap $G-H=\lambda T-(1-\lambda)(y-w)_+$
below $B$, then $-\lambda(u-y)$ on $(B,u)$ and zero above.
For the upper gap it is $-s$ below $B$, then $-(u-y)$ on
$(B,u)$ and $T$ above. Thus the only new first awards are
within the chosen gap, with first value arbitrarily close
to $P$ or $Q$ respectively. The second good is uncontested.
This proves feasibility for sufficiently small increments.

The derivative treating $H$ as the utility change everywhere
is $H(1)-2\int H=(B-1/2)^2-(w-1/2)^2$.
The correction from the first branch is
\[
 \int_0^1(3k(y)-2)(G-H)\,dy,\qquad
 k(y)=P+\min\{s,(y-B)_+\}.
\]
Indeed the width of its old winning cell is $1-k(y)$ and
the right edge contributes $G-H$. When $k=1$ on an interval
the change there has $G\ge H$, so that edge still contributes
the same correction. At the top $G=H$. Integrating gives the
two bounds, using
$(1-\lambda)(B-w)^2+\lambda s^2=s(B-w)$ for the lower gap.
As usual the tests can use rational gap endpoints, heights
and increments, followed by continuity and the simultaneous
repair.

At separate prices $B=1/2$ by the unconstrained second-good
choice. Both inequalities reduce to
$(3Q-2)R\le2(w-1/2)^2$. For endpoints on the same side of
$1/2$, take $|w-1/2|$ to be the harmonic mean of the two
endpoint distances, which gives the claimed bound. Pass
to the limit if one endpoint is $1/2$. This forbids any
nonempty one-sided gap starting at $1/2$.
\end{proof}

\begin{corollary}[Pressure near one half]\label{stmt:gap21}
Along any sequence of regular premium menus in this strip with
$s\to0$, $Q\to Q_*>A$, the compact pressure sets $K_P$
below $B$ and $K_Q$ above $u$ cannot omit a fixed interval
$(1/2-\epsilon,1/2)$ or $(1/2,1/2+\epsilon)$ respectively.
More precisely on each side there is a fixed closed subinterval
of the indicated open interval hit by the corresponding set
for every sufficiently late menu.
\end{corollary}
\begin{proof}
The comparison with separate prices $Q,1/2$ in
Section~\ref{sec:purestrip} gives $B\to1/2$. On either side
choose endpoints strictly inside the indicated interval
violating the final gap bound at $Q_*$, by taking one endpoint
sufficiently close to $1/2$. If the gap persisted on a subsequence,
use the corresponding test with the same harmonic mean choice
of $w$ about $1/2$. Since $\lambda\to1$ for the lower test,
taking limits contradicts that strict violation.
\end{proof}
\subsubsection{An equivalent test for premiums outside the central square}
\label{sec:drop37}
Suppose a deterministic optimizer against lotteries exists.
Write $m=1/3$ and, for both bidders and both physical orders, set
\[
 a_i(t)=\operatorname*{ess\,inf}_{0<r<m}P_i(t,r).
\]
Consider the condition
\begin{equation}\label{eq:relative37}
 t>A\quad\Longrightarrow\quad P_i(t,r)\ge a_i(t)
 \qquad\text{almost everywhere}.
\end{equation}
This compares prices with other prices of the same bidder.
It allows $a_i(t)<t$.

\begin{theorem}[An equivalent test for premiums]\label{thm:relative37}
Condition \eqref{eq:relative37} is equivalent to the joint
requirements of discount on $\max(t,r)>A$ and the reserve
$P_i(t,r)\ge A$ on $t>A$ in both orders almost everywhere.
It implies absence of premiums on $\max(P,B)\ge A$ as well.
Under this condition every remaining premium has
$P,B>1/2$. Furthermore $q_i(A)\le A$ and $q_i(t)\ge A$
for $t>A$. One then has, with the notation of
Theorem~\ref{thm:reciprocity33},
\[
 \max(A,P_i(t,r))=\max\left(A,q_i(t),
  \operatorname*{ess\,sup}_{x>A,\ S<t+r,\ S-D<t} x\right)
\]
almost everywhere, so the truncated price is nondecreasing in
both rival coordinates. The high schedules obey
$q_i(t)<x\Longleftrightarrow q_j(x)>t$ for almost every $x,t>A$.
These assertions use no bundle comparison.
\end{theorem}
\begin{proof}
First assume \eqref{eq:relative37}. No premium is possible on
$r<m$. Otherwise $P<\bar P=q_i(t)>A$ there by
Theorem~\ref{thm:reciprocity33}. Thus a positive area of
$(x,y)$ satisfies $x>\max(A,P)$ and $p(x,y)<t$.
By \eqref{eq:relative37}, on a positive length of those $x$
the inequality $p(x,y')<t$ also holds on a positive length
of $y'<m$. But then both bidders obtain the first good,
since $r,y'<m$ and $x>P$, $t>p(x,y')$.
This contradicts feasibility on regular slices.

Thus $a_i(t)=\max(A,q_i(t))$ almost everywhere by the strip
formula, $D_i(t+r)\le q_i(t+r)$ and continuity of $q_i$
almost everywhere. In particular $P_i(t,r)\ge A$ on $t>A$,
so $q_j(A)\le A$. On $t<A$, $r<\min(m,A-t)$ the same strip
formula gives $P_i=A$, hence $q_j(x)\ge A$ at $x>A$.
In comparing $q_j(x)$ to $t>A$ the strict superlevel test
is unchanged if only reports $(u,z)$ with $z<m$ are used,
by \eqref{eq:relative37} at $u>t$. On this strip the largest
threshold equals the singleton price. Thus $q_j(x)>t$
is equivalent to $q_j^0(x)>t$ there, proving reciprocity by
Theorem~\ref{thm:reciprocity33}.

In particular, almost everywhere
\[
 x>P_i(t,r),\quad t>p(x,y)\quad\Longrightarrow\quad
                  \max(x,t)\le A .
\]
For $t>A$ this follows from $P_i\ge q_i(t)$, and for $x>A$
use the reverse argument. Suppose a premium occurs with
$t>A$ or $P\ge A$. On the witnesses of
Proposition~\ref{prop:premium-contact} with both excesses
above $s-\eta>0$, the competing purchase must be the second
singleton. The displayed implication in second-item order
gives $r,y\le A$, hence $B+s\le A$. Raise $B$ slightly
holding $P,C$ fixed. A new first award can only replace
a second singleton, and requires $x>P$ off ties, excluding
a competing first singleton. A competing bundle was already
impossible. The gain derivative
$(2-3B)(P+s)-3s^2/2$ is strictly positive since $A-B\ge s$.
This contradiction and exchange of goods prove both
premium restrictions. The product bound $PB\ge1/3$ gives
the strict $1/2$ bounds.

Conversely assume discount on $\max(t,r)>A$ and both reserve
comparisons. For $t>A$ one has $P_i\ge q_i(t)$. Indeed
$x>P_i\ge A$ guarantees that both menus are discounted,
so $p<t$ would give both buyers the first item.
The strip formula gives $a_i(t)=\max(A,q_i(t))$ at almost
every $t>A$ as before. This proves \eqref{eq:relative37}.

Finally, under \eqref{eq:relative37}, $q_i(t)\le A$ for
$t\le A$, so $\max(A,P_i)\ge q_i(t)$ everywhere up to null sets.
On $x>A$ the reverse menu is discounted, and the two
inequalities in the essential supremum give a reverse first
award. This contradicts $x>P_i$ there, since if the reverse
buyer gets just the first item then $p<t$, while a reverse
bundle conflicts with any positive purchase. A strict excess
of $P_i$ over the right side allows a small first price cut.
Every new first singleton requires $x>A$ above both suprema,
where the reverse menu is discounted and makes no first award.
The derivative in \eqref{eq:cutpremium} and its proof give
strict gain, including by integration below $P_i=C$.
As usual all tests use countably many rational price changes,
Fubini on regular sections and the simultaneous repair.
\end{proof}

\begin{corollary}[Discounts from a relative condition]\label{cor:centralproj37}
Assume \eqref{eq:relative37}, bundle dominance, and the following
singleton comparison, for each bidder in both orders:
\[
 t\le A<r\quad\Longrightarrow\quad P_i(t,r)\ge t
 \quad\text{almost everywhere}.
\]
Then all menus are discounted and all singleton inequalities
at coordinates at most $A$ hold almost everywhere.
\end{corollary}
\begin{proof}
Apply the corrected projection of Section~\ref{sec:asymproj}
only on the central square $t,r\le A$. The unmodified menus
elsewhere are discounted and their first price is at least
$\min(A,t)$ in each orientation. On pairs of central reports
use the identical conflict test and correction from that section,
forming the conflict suprema over central reports only.
The bounds $x,r\le A$ there are automatic.

Against an unmodified menu, any new award of item one by a
changed menu requires $x>t$. For a singleton or separate menu
this follows by dominance. For a strictly discounted bundle
after the change, the new bundle price is at least the old.
If the new second price equals $r$, use sum dominance.
Otherwise its increase is at most the bundle price increase,
by the correction formulas. The old bundle therefore beat
empty and the second singleton, so the buyer already had
the first item. Thus a new first award requires $x>t$ as
asserted and the buyer was already active, since $x>P$ for a new singleton or a separate sale, and $C_{\rm new}\ge C$ for a new strict-discount bundle. A competing bundle
was impossible and a competing first singleton is excluded
by $p\ge\min(A,x)$, off the null slice $t=A$.
This proves feasibility in both orders.

The extra pure menus attaining $V(v)$ in the proof of
Theorem~\ref{thm:asymnarrow} are also central. Their contested
upgrade $v<A$ is safe since every opposite price is now at least
$\min(A,x)$ and all bundle prices remain at least $\sqrt{2/3}$.
The other good is uncontested. The conditional gains and the
three charges in that proof are unchanged. In particular the
direct charges still use the original pure menus, and the last
charge uses only the conflicts defining our essential suprema.
The strict surplus proves the claimed conclusion.
\end{proof}
\subsubsection{A reverse price cut and a translation of the competing menus}
\label{sec:translate37}
Keep only the two high singleton comparisons of
Theorem~\ref{thm:nosum29} in both orientations at a deterministic
maximizer among lotteries. Use $(P,B,C)$ against $(t,r)$ and
$(p,D,S)$ against $(x,y)$ as in Section~\ref{sec:minus33}.
Write $u=S-p$, and write $(t,b(t),c(t))$ for the pure prices
of the first bidder at $t>A$, $r<L$. Set $k(t)=c(t)-b(t)$.
Statements about prices are almost everywhere. Use the repair
of Section~\ref{sec:rule} after simultaneous modifications.

\begin{proposition}[A reverse price cut and a translation]\label{prop:translate37}
If pure prices are separate for $T<t<1$, where $T\ge A$, then
for $0<d<1/2-L$,
\[
 \int_{\{p>\max(T,x),\ u<L+d\}}
                 (3p-2)u\,dx\,dy\le 2d .
\]
In particular $u=L$, $p>\max(T,x)$ is impossible on positive area.
More generally, on $p>\max(A,x)$, $u=L$, one has
\[
 \lim_{a\downarrow0}\operatorname*{ess\,inf}_{p-a<t<p}
       \max\{k(t)-x,c(t)-x-y\}\le0.
\]
Thus the exclusion at $u=L$ holds also for $p$ at the right endpoint
of any open interval of separate pure menus.
\end{proposition}
\begin{proof}
On the set in the integral with $p>\max(T,x)+\eta$ for fixed
$\eta>0$, cut $p$ by $h>0$ leaving $D,S$ fixed. Take $h<\eta/2$
and $L+d+h<1/2$. The menus stay discounted since $D\ge1/2$.
The revenue gain divided by $h$ converges in integral to the
indicated integrand on this set, by the discounted price derivative
and bounded convergence. The only possible extra award is a first
singleton with $p-h<t<p$ and $r<u+h$. For $r<L$ this is safe,
since $t>x$ and the opposing pure prices are separate.

For $T<t<1$, $L<r<L+d+h$, give the first bidder the old menu
from $(t+h,r)$, using no sale for $t+h>1$. This works even where
the reverse price has not changed. Indeed $r<1/2$ rules out the
reverse second singleton. Any reverse purchase at $(t,r)$ after
the cut implies a reverse purchase at $(t+h,r)$ before the cut,
since $t>p-h$ implies $t+h>p$ and $t+r>S$ implies $t+h+r>S$.
Any new reverse bundle implies an old bundle there too, since
$r>S-(p-h)$ implies $r>S-p$. For unchanged reverse prices the
same inclusions hold. Thus reverse allocations are bounded
coordinatewise by the old allocations facing the copied menu.
Null sets remain null under translation. If $W(t,r)$ is the old
conditional revenue, the integrated cost for each such $r$ is
at most $\int_T^{T+h}W(t,r)\,dt\le 2h$, with $W=0$ past $1$.
Divide by $h$ and take $h\downarrow0$ followed by $\eta\downarrow0$.
Then $d\downarrow0$ proves the exclusion.

For the more general assertion, a violation of positive area
would give fixed $a,\eta>0$ and a positive area of reports with
$p>\max(A,x)+\eta$, $u=L$ and the displayed maximum positive for
almost all $p-a<t<p$. This selection is measurable by integrating
the indicator of failure in $t$ and using a countable choice of
widths and margins. Cut on this set with $h<\min(a,\eta/2)$.
For $r<L$ a new reverse first singleton requires $x<t<p$, so the
first bidder could compete only by a bundle. That requires both
$x>k(t)$ and $x+y>c(t)$, impossible up to null sets by Fubini.
On $A<t<1$, $L<r<L+h$ translate as before. The cost is at most
$2h^2$ against a gain of positive first order, a contradiction.
\end{proof}

\begin{corollary}[A switch when second prices are low]\label{cor:tail37}
If $m<M$, then in each orientation with a positive measure of
pure second prices below $M$ there is a switch $A<T<1$.
The pure menus at $A<t<T$ are strictly discounted, and those at
$T<t<1$ are separate. The positive-area residual set of
Proposition~\ref{prop:residual29} lies in $A<p\le T$ up to null sets.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:purehigh29}, $m=1/2<M$ and strictly
discounted pure menus on $t>A$ have $b(t)\ge M$. The terminal
interval argument of Section~\ref{sec:separatetail} applies with
$M-1/2$ for the uniform positive second price gap there. Indeed
$E_t$ is the only pure constraint, separate pricing at $t,1/2$
is feasible by high singleton dominance, and the paired menu
test applies on the common pure strip. Thus $A\le T<1$.
Propositions~\ref{prop:residual29} and~\ref{prop:translate37}
force the residual set into $A<p\le T$ and hence $T>A$.
\end{proof}

\begin{proposition}[Pure revenue before the switch]\label{prop:pre37}
Use a switch from Corollary~\ref{cor:tail37} and let $V$ denote
pure revenue, with its nonincreasing version. For $A<a<b<T$,
\[
 \int_{\{a\le p\le b,\ p>x,\ u=L\}} (3p-2)\,dx\,dy
  +\int_a^b (3t-2)(c(t)-t)\,dt\le V(a-)-V(b+).
\]
For almost every reverse report with $p>\max(A,x)$,
$u=L$ and $p<T$, one also has
\[
 c_-(p)\le x+y\le c_+(p),\quad
 c_-(p)=\lim_{d\downarrow0}\operatorname*{ess\,inf}_{p-d<t<p} c(t),
 \qquad c_+(p)=\operatorname*{ess\,inf}_{p<t<T}c(t).
\]
In particular away from a countable set of $p$ one has $x+y=c_+(p)$
and $y\le A$.
\end{proposition}
\begin{proof}
Restrict the first integral to $p>x+\eta$ for fixed $\eta>0$.
Cut $p$ by $h<\eta/2$ on these reports and translate on $L<r<L+h$
as in Proposition~\ref{prop:translate37}. For $r<L$ translate only
on $a-h<t<b$ and restore the copied first price from $t+h$ to $t$,
keeping $b(t+h),c(t+h)$ fixed. This stays discounted for small $h$.
In fact the strict pure discount is bounded below on any compact
subinterval of $(A,T)$ since otherwise a limit would be separate
with second price at least $M>1/2$, strictly worse than separate
pricing at $t,1/2$. The additional singleton sales require $x>t$,
so the reverse first price is at least $x$ even after any cut, and
there are no competing reverse bundles on $r<L$. The translated
menus were feasible before restoration by the same inclusion as
above. The translation cost on the pure strip is
\[
 L\left(\int_{a-h}^a V(t)\,dt-\int_b^{b+h}V(t)\,dt\right).
\]
The restoration gain divided by $Lh$ converges to the second
integral by changing variables to $t+h$ and using the discounted
price derivative. Divide the optimality inequality by $Lh$,
let $h\downarrow0$, then $\eta\downarrow0$.

The lower bound on $x+y$ follows from Proposition~\ref{prop:translate37}.
For $t>p$ and $r>L$ the reverse bundle wins strictly, since
$S=p+L$, $D\ge1/2$. Hence $C(t,r)\ge x+y$ almost everywhere
there. The pure comparison in the proof of
Proposition~\ref{prop:purehigh29} gives
$\operatorname*{ess\,limsup}_{r\downarrow L} C(t,r)\le c(t)$
for almost every $A<t<T$. Fubini gives the upper bound.
As $c_+$ is nondecreasing and $c_-(p)\ge c_+(p-)$, equality holds
at continuity points of $c_+$. There, the simultaneous approach
in Proposition~\ref{prop:translate37} and $k(t)\ge c(t)-A$ give
$x\ge c_+(p)-A$, proving the final assertion.
\end{proof}
\subsubsection{A restriction on the other bidder at saturation}
\label{sec:paired37}
Assume only the high singleton comparisons, with $E,U_t,w(t)$
and the order of bidders as in Theorem~\ref{thm:saturation33}.
Write $B_i(t,r)$ for the second price in the other copy and
$b_i(t)$ for its pure value. Write $\ell=t+L-A$ for the first upgrade of the saturated menu.

\begin{theorem}[The other bidder at saturation]\label{thm:paired37}
For almost every $t\in E$ and all $1/2\le q<A$ one has
\[
 \int_{\{0<r<w(t),\ q\le B_i(t,r)<A\}}
    (A-B_i(t,r))\,[3\ell+\tfrac32(A-B_i(t,r))]dr
       \ \le\ (3t-2)w(t)(A-q).
\]
In particular either $b_i(t)=A$ or
\[
         (3t-2)w(t)\ \ge\ L[3\ell+\tfrac32(A-b_i(t))].
\]
Thus $b_i(t)=A$ almost everywhere on
$E\cap(A,A+L^2/(A-L))$. On the part with $h_i(t)<t+1/2$ this
extends to $E\cap(A,A+L^2/(1/2-L))$.
\end{theorem}
\begin{proof}
Use the equal mixture of the auction and its bidder interchange.
In this proof add the two utilities before division by two,
and likewise add the two revenue changes. On the forward side
one copy has bidder $j$'s menu and the other $i$'s.
Fix a compact $K\subset E$ of regular points and a rational
$q\in[1/2,A)$. Make the bundle price rise of
Theorem~\ref{thm:saturation33} on the forward $j$ copy, to
at least $t+L+\delta$ when $\operatorname{dist}(t,K)\le\delta$.
On $t\in K$, $0<r<w(t)$ where
\[
             q\le b=B_i(t,r)<A,\qquad C_i(t,r)>t+L+e
\]
for fixed $e>0$, replace that change by the following joint menu.
Write $P=P_i(t,r)\ge t$, $C=C_i(t,r)$ and
\begin{align*}
 f_0&=\max(0,x-t,y-A),& f&=\max(f_0,x+y-t-L),\\
 g_0&=(x-P)_+,&g&=\max(g_0,y-b,x+y-C).
\end{align*}
Use
\[
     W_\delta=\max(f+g-\delta,\ f_0+g_0,\ x-t+g).
\]
After division by two this is convex, normalized and has
all slopes in the unit square. Both menus have discounts by Lemma~\ref{lem:highpremium33}. The middle branch can only
remove goods from each component. Indeed $x>P$ suffices
for an old first allocation in $g$ by discount, and each singleton
winning in $f_0$ receives its good also under $f$.
For $x>t$ the last branch can only remove goods as well.
For $x<t$ it cannot win strictly, since this would require
$y<L+\delta$, hence $g=0$ for $\delta<e$ sufficiently small.

In the reverse $i$ copy, for $t\in K$, $x=t+L-y$ and
$L+\delta<y<q$, cut the first price from $t$ to $t-\delta$
at fixed second and bundle prices as in
Theorem~\ref{thm:saturation33}. Outside the joint change the
proof there applies. A new first award requires first value
$a>t-\delta>x$. On jointly changed menus at $a\in K$ we must
check only $a\le t$, since for $a>t$ the discounted reverse
menu already gave the first good. Here $y<q\le B_i(a,r)$ and
$x+y=t+L<a+L+\delta<C_i(a,r)$. Thus $g=0$ at the forward
evaluation, $f<\delta$, and the middle branch gives zero
utility and zero first allocation. All comparisons hold up to
null sets, with Section~\ref{sec:rule} giving pointwise
feasibility afterward.

Relative to raising just the bundle price of $f$ on a jointly
changed slice, the extra revenue derivative at $\delta=0+$ is
\[
              \ell(2-3b)+\tfrac32(A-b)^2 .
\]
Indeed the normalized utility deficit $(f+g-W_\delta)/\delta$
converges to one on the strict bundle region of $f$, and also
on the additional disjoint sets
\[
    0<x<\ell,\ b<y<1,\qquad
    \ell<x<t+L-b,\ b<y<t+L-x .
\]
It converges to zero elsewhere off boundaries. To check this
for $x<t$ outside the bundle region, a positive choice in $g$
is equivalent to $y>b$, since $x+y\le t+L$ for $x>\ell$,
and for $x<\ell$ the $g$ bundle cannot beat its second singleton
as $C-b>\ell$. For $x>t$ the branch $x-t+g$ prevents
any deficit at $y<L$. These comparisons also hold on the
upper edges away from finitely many endpoints. The extra
area is $\ell(1-b)+(A-b)^2/2$, with extra top length $\ell$
and zero extra right length. Apply the utility identity and
bounded convergence.

The full bundle rise before the joint substitution costs
$\int_K (3t-2)w(t)(A-L)\,dt$ to first order by
Theorem~\ref{thm:saturation33}. The restricted price cuts
recover $\int_K (3t-2)w(t)(q-L)\,dt$ in the same units,
since $S=t+w(t)$ along the indicated diagonals.
Take $\delta\downarrow0$, then $e\downarrow0$.
The extra derivative now integrates over all the slices
in the theorem since $C_i(t,r)\ge t+L$ and equality forces
$B_i(t,r)=A$ almost everywhere there, by applying
Theorem~\ref{thm:saturation33} in the opposite orientation
using Proposition~\ref{prop:barrier33}. Thus the desired
integral inequality holds integrated over each compact $K$,
hence almost everywhere by inner regularity. Approach each
$q$ from below by rational numbers, using $1/2$ directly.
For the pure bound take $q=b_i(t)<A$ and retain only
$0<r<L$. Finally $w(t)\le A$ and, below clipping,
$w(t)=h_i(t)-t<1/2$.
\end{proof}
\subsection{Restrictions shared by unrestricted optimizers}\label{sec:shared37}
\subsubsection{The slopes at which pressure is needed}
\label{sec:slopesp}
Fix an unrestricted normalized optimizer and a bidder. Write $u$ for
its utility on a rival slice, $a(v)$ for its allocation and $b(v)$ for
the opposite bidder's allocation at the same profile. Put
\[
 E_u(x,y)=\max\{0,x-1+u(1,y),y-1+u(x,1)\},
\quad
 T_n=\{v:\exists j,\ b_j(v)>0,\ a_j(v)+b_j(v)>1-1/n\}.
\]
Let $H_n$ be the support in $D\times D$ of the image of area on
$T_n$ under $v\mapsto(v,a(v))$, and $H=\bigcap_{n\ge1}H_n$.
An empty set contributes no planes. Unlike a test using only the
locations of tight constraints, this construction tracks the
allocations at those locations. In particular, assignment of the
whole good to the first bidder alone does not pass the test on
that good.

\begin{proposition}[Slopes that need pressure]\label{stmt:gap28}
On almost every rival slice, simultaneously for all $w\in D$,
\[
 u(w)=\max\left\{E_u(w),\
    \sup_{(v,q)\in H}\{u(v)+q\cdot(w-v)\}\right\}.
\]
If $w$ is an interior differentiability point, $q=\nabla u(w)\ne0$
and $\max_j q_j<1$, then there is a $v$ with $(v,q)\in H$ such
that $u$ is affine on $[v,w]$ with supporting slope $q$.
In particular, if both components of $q$ are strictly between zero and
one, there is a good $j$ such that, for every $\delta>0$, a positive
area of reports $t$ simultaneously satisfies
\[
 \|a(t)-q\|_\infty<\delta,\qquad
 |b_j(t)-(1-q_j)|<\delta .
\]
\end{proposition}
\begin{proof}
Use first $H_n$ in place of $H$, calling the right hand side $e_n$.
Every pair in $H_n$ gives a supporting plane by closure. The two edge
terms are convex minorants by coordinate Lipschitz continuity. Thus
$e_n$ belongs to the normalized utility class, $e_n\le u$, with equality
on the two upper edges and almost everywhere on $T_n$. Measurability
in the rival report follows by expressing the supremum as the
essential supremum over $t\in T_n$ of $u(t)+a(t)\cdot(w-t)$.
Its strict rational level tests are positivity tests on integrals of
indicators. It suffices to do this at a countable dense set of $w$,
by continuity.

Use $(1-1/n)u+e_n/n$ on every slice. At almost every point of $T_n$
the old slope still supports the new utility. Elsewhere, on any good
with $b_j>0$ the slack is at least $1/n$, and on the remaining goods
the unit upper bound suffices. Hence the new gradients respect
capacity almost everywhere. The simultaneous repair in
Section~\ref{sec:rule} gives a feasible mechanism everywhere without
changing the integrals. The conditional gain is
$3\int_D(u-e_n)/n$, since both upper edges were preserved.
Optimality and continuity force $e_n=u$ everywhere on almost every
slice, simultaneously for all $n$. Nested compactness gives the
formula.

At the specified $w$ the zero plane cannot touch, and either upper
edge term touching would force the corresponding derivative to equal
one, by equality in the unit Lipschitz bound toward that edge.
The remaining maximum gives the desired plane by differentiability.
Membership in each $H_n$ gives positive area with slopes within $1/n$
of $q$ on $T_n$. Pass to a subsequence with a common good witnessing
the test on a positive area of each such set. The last assertion
follows by capacity.
\end{proof}

\begin{corollary}[A common choice for conditional maximizers]\label{stmt:gap29}
Fix a measurable binary rival allocation $b:D\to\{0,1\}^2$ on one
slice. Among all continuous normalized convex utilities with gradients in $D$
satisfying $\nabla u+b\le(1,1)$ almost everywhere, all maximizers of
conditional revenue admit a \emph{common} choice at every $(x,y)$ of
one of the four terms
\[
 u(0,y),\quad u(x,0),\quad x-1+u(1,y),\quad y-1+u(x,1)
\]
that equals $u(x,y)$. If $b_1=0$ almost everywhere the first term may
be replaced by zero, and if $b_2=0$ almost everywhere the second may
be replaced by zero. In particular, at almost every own type there is
one common coordinate on which every maximizing utility has derivative
zero or every maximizing utility has derivative one.
\end{corollary}
\begin{proof}
The preceding comparison works verbatim in the fixed conditional
problem. A plane from $H$ has $q_j=0$ for at least one good on which
the opponent takes one with positive probability over own types.
This follows by binary feasibility on $T_n$ and closure of the finite
union of the corresponding zero-coordinate faces. A plane with zero
first component is bounded by $u(0,y)$ everywhere, and similarly
for the second component. The edge terms are all minorants. Thus the
maximum of the listed terms is $u$.

The conditional problem has maximizers by compactness of the utility
class, continuity of the integrated revenue formula, and convergence
of gradients at common interior differentiability points under uniform
convergence of convex functions. The latter follows by bounding each
derivative between forward and backward difference quotients. The
maximizers form a convex set. Average any finite family of them. A term
achieving equality for the average achieves equality for every member
by linearity and the minorant property. The set of terms is finite, so
there is a common term for the whole family of maximizers at the chosen
point. To justify the derivative conclusion with a common null set, take
the closed sets of points where the respective terms touch for \emph{every} maximizer.
On almost every horizontal line and almost every vertical line, almost
every point belonging to any of these sets is a two-sided density point
of it along that line, by Fubini. Along the corresponding coordinate
line every maximizer agrees there with the same prescribed linear
slope. Two-sided secants and convexity give the asserted derivative
for all maximizers. If the common term is zero the same argument gives
both derivatives zero.
\end{proof}

\begin{theorem}[Simultaneous pressure for all members of a family]
\label{thm:simpressure}
Fix any nonempty finite or countable family of unrestricted normalized
optimizers. On almost every rival slice, take any interior own report
$w$ where all the utilities $u_k$ are differentiable. Write
$q_k=\nabla u_k(w)$ and let $a_k,b_k$ be the two allocations in each
mechanism. Assume some $q_k$ is nonzero, and there is no good received
surely at $w$ in every mechanism. There exist a \emph{single} good $j$
and a \emph{single} report $v$ such that each $u_k$ is affine along
$[v,w]$ with supporting slope $q_k$. For every $\delta>0$ and every
finite subfamily $F$ there is positive area of reports $t$ with
$\|t-v\|_\infty<\delta$ and simultaneously
\[
 \|a_k(t)-q_k\|_\infty<\delta,\qquad
 |b_{k,j}(t)-(1-q_{k,j})|<\delta\qquad(k\in F).
\]
\end{theorem}
\begin{proof}
Mix the mechanisms with strictly positive weights $\lambda_k$ summing to
one. The mixture is admissible and optimal by linearity and bounded
normalized payments. Its utility $u=\sum_k\lambda_k u_k$ has supporting
slope $q=\sum_k\lambda_k q_k$ at $w$ and is differentiable there, by
the common Lipschitz bound and dominated convergence for the difference
remainders. By hypothesis $q\ne0$ and $\max_j q_j<1$. Take $v$ from
the first proposition for this mixture.

For each $n$, a positive area of reports $t$ lies within $1/n$ of $v$,
has mixed allocation within $1/n$ of $q$ and satisfies the mixed test
$T_n$. On a positive-area subset fix the witnessing good and restrict
the first $n$ members' allocation pairs to a single box of diameter at
most $1/n$ in maximum norm, by a finite partition. For finite families
use all members once $n$ is large. Choose a representative from this
subset where all supporting and capacity inequalities hold. Along a
subsequence the good $j$ is fixed and all the individual pairs converge
to some $(q'_k,b'_k)$ by diagonal extraction. At the limit
\[
 \sum_k\lambda_k q'_k=q,\qquad
 \sum_k\lambda_k(q'_{k,j}+b'_{k,j})=1 .
\]
All limit pairs satisfy capacity, so every term in the second average
equals one. Moreover $q'_k$ supports $u_k$ at $v$ by continuity.
The nonnegative differences
$u_k(w)-u_k(v)-q'_k\cdot(w-v)$ have weighted mean zero by the
supporting equality for the mixture. Thus $q'_k$ also supports $u_k$
at $w$, forcing $q'_k=q_k$. The whole segment has equality. The
positive-area boxes along this subsequence give every required finite
test since their diameters tend to zero.
\end{proof}

In particular, take any finite collection of deterministic auctions
attaining the unrestricted optimum. For almost every rival report
consider any pattern of own purchases occurring on a set of positive
area. Suppose at least one purchase is nonempty but there is no item
common to all purchases. Then on a positive-area subset with this very
pattern there is a fixed good sold in every auction, in at least one
of them to the opposite bidder. Indeed, use the theorem at a common
interior differentiability point in the pattern with $\delta<1/2$.

Another consequence concerns a rival report at which in one optimizer
the opposite bidder takes nothing almost everywhere. On almost every
such slice, every other fixed optimizer gives zero utility throughout the monopoly exclusion polygon and allocates nothing almost everywhere there. In fact the passive slice in the first optimizer
uses the unique monopoly utility $f$ by the comparison in
Section~\ref{sec:lowmenus}. If the second utility has nonzero gradient
at a common differentiability point inside $\{f=0\}$, the theorem for
this pair would require the first optimizer's opponent to receive a
good with probability arbitrarily near one on positive area, a
contradiction. By continuity and normalization the second utility
therefore vanishes throughout the polygon. It is even bounded above by
$f$ everywhere, since the minimum of
$(x-s)_++(y-t)_+$ over $(s,t)$ in the polygon is $f(x,y)$.
To see this, first cap both coordinates at $A$, then decrease them
further only if needed to meet the sum constraint $s+t\le A+L$, where $A=2/3$ and
$L=(2-\sqrt2)/3$.
This realizes the largest of the three individual deficits and zero.
The comparison is valid for each pair of optimizers with a null set of
slices depending on that pair.
\subsubsection{How many deterministic best replies can tie?}
\label{sec:reply37}
Fix a measurable binary rival allocation on the own square.
Use the conditional problem of the preceding corollary, with no
assumption that the rival allocation comes from a particular pricing
rule. A deterministic reply here must attain the optimum of this
problem against \emph{all} lotteries. We identify utilities up to
normalization and allocations up to area-zero changes. Each such
reply has a canonical menu $(P,B,C)$ by Section~\ref{sec:purestrip}.

\begin{theorem}[Ties between deterministic optimal replies]\label{thm:reply37}
There are at most two distinct deterministic optimal replies, and
at most one with $C\le P+B$. If there are two, then after relabeling
items they must be
\[
 (P,B,P+B+s),\qquad (P+s,1/2,P+s+1/2),
\]
where $P\ge B$, $s>0$, $B+s<1/2$, $PB\ge1/3$ and
\[
       s(1-3PB)-\tfrac32(P+B)s^2-s^3+(1/2-B-s)^2=0 .
\]
Conversely, if a premium optimal reply has these parameters,
then the indicated separate reply is also optimal. Such conditional
ties exist for binary constraints.
\end{theorem}
\begin{proof}
Throughout the proof, two optimal deterministic replies cannot
differ in both goods on an open cell. This is the common-coordinate
conclusion of the preceding corollary. It rules out, in particular,
a first singleton facing a second singleton, or nothing facing a
bundle. The no-sale bound $PB\ge1/3$ and $C\ge\sqrt{2/3}$
follow by the same entry fee test as in Section~\ref{sec:purestrip}.

\paragraph{Two menus without premiums.}
Suppose $C_1\le C_2$. We first prove $P_1\le P_2$ and $B_1\le B_2$.
If $P_1>P_2$ and $P_1>A$, cut $P_1$ slightly at fixed bundle
price in a strict discount, or cut both $P_1,C_1$ equally at
separation. The only additional good is the first, for values
$x>P_2$, where the other menu already gives it. The gain is strict
by $(2-3P_1)(C_1-P_1)$ for the derivative in a strict discount,
integrating just below the starting price if $C_1=P_1$.
At separation use the separate quadratic instead.
If $P_2<P_1\le A$, raise $P_2$ slightly towards $P_1$ at fixed
$C_2$. This is profitable since $C_2>A$. New second awards
require $x+y>C_2$ and $y>C_2-P_1$, so menu 1 already makes them.
Exchange the two items to prove the other inequality.
For equal bundle prices apply this argument in both orders.

Let $C_1<C_2$. A strict discount in menu 1 would give a bundle
inside the rectangle below $(P_1,B_1)$, where menu 2
gives nothing, by taking the sum strictly between $C_1$ and
$\min(P_1+B_1,C_2)$. Here and below take an open set of points,
using $x>C_1-B_1$ and $y>C_1-P_1$ in this first comparison.
Thus menu 1 is separate. If both singletons rose strictly,
the same forbidden pair occurs just above $(P_1,B_1)$. We may
assume $P_1=P_2=P$ and $B_2>B_1$. We have $B_2\le A$, since
otherwise a cut as above is profitable on the second item.
If menu 2 is strict, raising the price of the paired plane
(second singleton in 1, bundle in 2) in their equal mixture
gives the strict gain by the calculation of Proposition~\ref{prop:unique}.
Here its strict cell has $C_2-B_2<x<P$ and $C_2-x<y<1$.
The height is strictly above $1/3$, and the width is positive.
The change is safe even with a contested second good. Wherever
the plane was strictly needed, menu 2 gave both goods, so the
fixed rival takes nothing there. When $P=1$ the unchanged plane
using the bundle in menu 1 instead preserves the right edge.
Finally, two different separate menus cannot both be optimal since the feasible separate prices form a product of intervals,
with each lower endpoint given by the essential supremum of
the corresponding value on the rival's award set for that good.
The objective on this product is strictly concave.

\paragraph{Two premiums.}
For a premium $s>0$ use the notation
$P_0=P+s$, $B_0=B+s$. It awards both goods above the corner
$(P_0,B_0)$. Let $E$ be the set where the rival takes any good.
Then
\[
          s=\operatorname*{ess\,sup}_{E}\min(x-P,y-B).
\]
Indeed feasibility gives the upper bound and a strict deficit
would allow a profitable small reduction of $s$ as in
Proposition~\ref{prop:premium-contact}. Thus there is rival
activity arbitrarily close to or above the corner in both
coordinates, in the sense $x>P_0-\epsilon$, $y>B_0-\epsilon$
on positive area for every $\epsilon>0$.

For two premiums an increase in one singleton price and strict
decrease in the other gives opposite singletons on the intervening
rectangle. Hence after ordering the menus and relabeling items
their singleton prices are $(P,B)$ and $(P+d,B+e)$
with $d\ge e\ge0$. If $e\ge s$, the required rival activity
for the second premium would lie where the first gives both goods.
If $e<s$ and $d>e$, take
$x=P+e+\rho$, $y=B+e+\rho/2$ with
$0<\rho<\min(d-e,s-e)$. The first menu gives just the first
good and the second gives just the second, with strict comparisons.
Thus $d=e<s$. The essential supremum formula shows that the
new premium is $s-e$. This is exactly a common fee $e$ added
to each nonempty price. For $0<z<e$ the revenue derivative
along the fee is $1-3(P+z)(B+z)<0$, by $PB\ge1/3$.
Both singleton prices are strictly below one during this change.
Thus $e=0$ is necessary and the menus coincide.

\paragraph{One premium and one menu without a premium.}
Use $(P,B,P+B+s)$ for the premium and $(p,b,c)$ for the
other menu. Put $k=c-b$, $l=c-p$. Both $p<P_0$ and $b<B_0$
together are impossible by rival activity near the corner,
since then $x>p,y>b$ there. Suppose $p\ge P_0$ and $b<B_0$.
If $k<P_0$ then $l\le b<B_0$ and $c<P_0+B_0$, again giving
both goods on the rival witnesses. If $k\ge P_0$, take
$x=P_0-\rho$, $y=B_0-2\rho$ for small $\rho>0$.
The premium gives only the first good, the other menu only the
second. Both comparisons are strict. The reflected case is
identical. Therefore $p\ge P_0,b\ge B_0$ and $c\ge P_0+B_0$,
the last inequality again by the corner witnesses.

We claim $k\ge P_0$. Otherwise $b>B_0$ and $b\le A$,
since $b>A$ permits a profitable small cut, with new second
sales above $B_0$ where the premium always gives that item.
In the equal mixture raise the price of the plane pairing the
premium's second singleton with the other menu's bundle.
The strict cell is
\[
             k<x<P_0,\qquad c-x<y<1.
\]
Indeed $c-x>B_0$ on this interval, and at $y>B_0$
the premium gives just the second item for $x<P_0$.
Conversely the premium never gives just the second item
for $x>P_0$. The strict cell is free of rival awards since
the second menu gives both goods there. Each vertical section
has height strictly above $1/3$ because $c-x<b\le A$.
There is no loss on the right edge, even if $P_0=1$,
where the premium bundle then ties its second singleton on
the relevant part. The top loss is at most the cell width, so
the paired price increase has strictly positive derivative.
This contradiction proves the claim. By reflection $l\ge B_0$.

If $p>P_0$ and $b>B_0$, then $c=k+b>P_0+B_0$ and
just above the corner the premium gives both goods and
the other menu gives none. Thus at least one price equals its
corner coordinate. Since $k\le p,l\le b$, that equality and
the upgrade bounds force $c=p+b$. The separate menu at
$P_0,B_0$ is feasible because it only removes awards relative
to the premium. The maximizing separate prices must therefore
be $\max(P_0,1/2),\max(B_0,1/2)$ by the separate quadratic and
$p\ge P_0,b\ge B_0$. Order $P\ge B$. Then $P_0>1/2$ by
$PB\ge1/3$, and the exact difference of separate and premium
revenues is $T$ of Section~\ref{sec:premium}. It is strictly
negative unless $B_0<1/2$. Equality gives the stated equation.
Conversely at equality the separate menu is feasible and
earns the same revenue as the assumed optimal premium.
\end{proof}

\paragraph{An actual conditional tie.}
Set $P=9/10$, $B=2/5$ and take the unique root in $(0,1/10)$
of the displayed equation of Theorem~\ref{thm:reply37}.
The left side is positive at zero, negative at $1/10$,
and strictly decreasing between them. Both upgraded prices
are below one. Let the fixed binary rival take the itemwise
complement of this premium menu. Section~\ref{sec:premium}
proves that the premium is optimal for precisely these
allocation upper bounds, and the theorem supplies the other
reply. No claim is made that this fixed constraint extends
to a pair of mutually truthful global optimizers.

\paragraph{A fractional rival.}
The upper bound of two and the necessary form of a tie also
hold for a fixed rival with arbitrary marginals in $[0,1]$.
Replace each positive rival marginal by one. This shrinks the
conditional feasible set but preserves every deterministic reply.
If any deterministic reply attained the original optimum, the
new optimum is the same. The classification thus applies even
though the modified rival need not be strategically implementable.

\begin{corollary}[Deterministic unrestricted optimizers with one common allocation]\label{cor:oneplayer37}
If two deterministic auctions attaining the unrestricted optimum agree on one bidder's
allocations almost everywhere, the other bidder's menus coincide
almost everywhere except possibly for the stated premium tie.
In particular they agree in normalized utility almost everywhere
if both have discounted menus, or if all singleton prices in
both mechanisms are at least $1/2$ almost everywhere.
\end{corollary}
\begin{proof}
The two conditional revenues for the other bidder agree almost
everywhere, since one can choose the higher on each rival slice
and keep the first bidder fixed. All conditional comparisons in
the theorem can be made on these slices. Specifically the
common-coordinate test uses the minorant construction on their
mixture, and each price change uses a countable choice of strict
increments. The separate comparison prices use measurable
essential suprema. Each test with a gain on positive measure
therefore contradicts global optimality by Fubini and the
simultaneous repair. This argument does not require a selection
of arbitrary optimal conditional replies.
\end{proof}
\subsubsection{A local obstruction to smooth fractional allocations}
\label{sec:localcurvature}
Write $(x,y)$ and $(t,r)$ for the two types and $u,v$ for their
normalized utilities. Work on a relatively open rectangular patch
of the four-dimensional cube. Suppose, for some $\eta>0$, that all
four allocations are at least $\eta$ almost everywhere on the patch,
good $Y$ has at least $\eta$ capacity slack almost everywhere, and
each utility is $\eta$-strongly convex in its own variables on the
patch for almost every rival report. The last condition means
convexity after subtracting $\eta/2$ times the squared Euclidean norm
of the own type. Good $X$ may be completely sold.
\begin{proposition}[Smooth fractional patches]\label{stmt:gap33}
No unrestricted optimizer has such a patch touching an outer face
$x=0,1$ or $t=0,1$. For a patch in the interior, an optimizer with
these properties belongs to optimal line segments in infinitely many
linearly independent directions. In particular no extreme optimizer
in the space of almost-everywhere utility classes has such a patch
anywhere.
\end{proposition}
\begin{proof}
Take a smooth function $\phi$ supported inside the patch relative to
the cube. In the outer-face case allow contact with just one specified
face, by shrinking the support away from all other faces. Add the
utility increments
\[
 U=\epsilon\,\partial_t\phi,\qquad V=-\epsilon\,\partial_x\phi .
\]
These leave the total $X$ probability unchanged by commutation of
derivatives. For either sign of sufficiently small $\epsilon$ the
positive lower bounds and $Y$ slack ensure allocation feasibility.
The curvature bound ensures convexity by bounded third derivatives
and local convexity along own line segments. The own origins are
unchanged, since the support stays away from $y=0$ and $r=0$.
Monotonicity follows from the gradient bounds. As before the
simultaneous repair deals with exceptional profiles.

Both increments have zero integrated upper-edge contribution. For
example, on $x=1$ the integral of $\partial_t\phi$ vanishes by
the support condition in $t$, or because the entire support avoids
$x=1$. Similarly on $t=1$ integrate in $x$. Thus the revenue change
is exactly
\[
 3\epsilon\left[
 \int(\phi|_{x=1}-\phi|_{x=0})-
 \int(\phi|_{t=1}-\phi|_{t=0})\right],
\]
where each trace is integrated in its remaining three variables.
At a specified face use a nonnegative bump with positive trace
integral and choose the sign to improve. For an interior patch every
such variation preserves revenue, and disjoint smaller boxes give
linearly independent nonzero variations.
\end{proof}

If an optimizer of minimum norm, for the $L^2$ norm of both utilities together with their own gradients, has such an interior patch, it must
satisfy
\[
 \partial_t\big(u-\Delta_{x,y}u\big)
   =\partial_x\big(v-\Delta_{t,r}v\big)
\]
in distributions. Indeed, differentiate the squared norm along the
two-sided variations just constructed and integrate by parts against
the arbitrary compactly supported test function. This equation uses
the norm criterion. The argument makes no such claim for the other optimizers.

Extreme optimizers exist in this assertion. One may use the weakly
compact convex set of utility and allocation arrays in the Hilbert
space construction, with the closed linear condition of optimal
revenue imposed. Alternatively the normalized feasible set there is
bounded and convex and closed in norm by passing to an almost
everywhere convergent subsequence, using Fubini on the supporting
inequalities and applying the same dyadic repair. It is therefore
weakly compact. Utilities determine allocations almost everywhere.
Successively maximize a countable dense family of linear functionals
on the preceding compact face. The nested intersection is nonempty
and contains at most one point by separation, so is an extreme point.
\subsection{Audit of \texorpdfstring{Sections~\ref{sec:extension37} to~\ref{sec:shared37}}{the price-gap tests}}
\label{sec:audit37}
\paragraph{Status.}
This annex gives partial results. It does not prove
$\Delta=0$ under the hypotheses of Corollary~\ref{cor:finwidth33},
remove both price restrictions or identify an explicit global
optimizer. Section~\ref{sec:lit} and the previous audits give the
source history.

\paragraph{What was checked.}
Section~\ref{sec:how} states how the results of this annex were checked. The reading paid
particular attention to the joint price comparison, the moving-contact
argument, the varying-gap proof and the classification of conditional
deterministic replies. The exchanged coordinates in
Theorem~\ref{thm:many37} matter. With $Y$ first, the menu
whose price is raised has tuple $(D,p,S)$ against $(y,x)$. The other
tuple is $(B,P,C)$ against $(r,t)$. Only the first of these needs
the joint price increase with auxiliary lottery rows. The reduction
in Theorem~\ref{thm:bans37} uses a single good and a single direction
of the forbidden sale. An independent program recomputed the
quantities over the ordered cells using a different implementation
of the uniform score integral. The two programs agree exactly.
The command \texttt{sh}~\prog{verify-variation.sh}, run inside
\prog{code/}, reproduces the checks.
The programs check arithmetic. The incentive, measure and limiting
arguments are on paper. No Lean proof of the new results is claimed.

In the paired comparison in Theorem~\ref{thm:paired37} the two bundle
upgrade thresholds differ: the first upgrade at $(t,A,t+L)$ is $t+L-A$,
not $L$. Using that threshold changes the area and top-edge length as
shown in the proof.
For the conditional classification the boundary cases $P=1$
and $P+s=1$ were checked separately. The displayed conditional
tie also shows why uniqueness with fixed constraints would be
false without its premium exception.

\paragraph{Where the proof stops.}
Three distinct obstacles remain.
\begin{enumerate}
\item The proof against high $V$ needs the bound on $U$.
When $U>A+\Delta$ the interval from $A$ to $U-\Delta$
is missing from the propagation argument. The triangle of
price changes can then have a strictly positive fixed-bundle
cost even at its lower endpoint. The bound $29/114$ does not
follow from that argument.
\item Theorem~\ref{thm:layers37} accounts for a loss of height
through a constant price interval or through contacts with
separate limits. Neither is excluded. In particular, at a
separate limit $C\to a+1/2$, the estimate
$U>7/12$ puts $a+U$ strictly above this value. The forward
bundle barrier used in the reverse cut then fails. A first
price increase alone need not suppress purchases through the
old bundle at all the affected rival reports.
A test still needed is a simultaneous variation on those
reports with $y>1/2$, including the extra second awards when
the reverse bundle price is reduced.
\item The conditional reply theorem holds while the same
rival constraint is imposed. Interchanging bidders in an
asymmetric auction generally changes that constraint. In
particular averaging the two mechanisms need not give a
deterministic rule. A proof against all asymmetric optima must
control those simultaneous differences or obtain a different
global inequality.
\end{enumerate}

To check the logical limits of the inverse-schedule argument,
take on $[A,1]$ the strictly increasing map
\[
    Q(x)=x+(x-A)(1-x)
\]
and its ordinary inverse. Its derivative is $2+A-2x$,
bounded below by $A$. It fixes the endpoints and has a
positive maximum discrepancy $1/36$ at $5/6$. The inverse has
the same absolute bound. This pair meets reciprocity and the
$2/15$ estimate with no jumps. There is no assertion that it
extends to an optimal auction. It tests the insufficient inference
from the two schedule restrictions alone. The conditional tie of
Theorem~\ref{thm:reply37} is a separate example involving actual
optimal menus for a single fixed allocation constraint.

\paragraph{Implications for randomization.}
Theorem~\ref{thm:detcomp} rules out nonattainment in the deterministic
class. It also gives the almost-everywhere implication used here.
If an optimal rule had binary marginals almost everywhere, the
deterministic repair would give a deterministic optimum. Hence strict
revenue separation, if proved, would imply that every optimizer
randomizes allocations on a set of positive probability. The
bidder-symmetric result already established in
Theorem~\ref{thm:gap29} does not imply this unrestricted assertion.

\paragraph{Earlier work.}
Earlier work determines the Bayesian optimum and a strict gap between
Bayesian and dominant-strategy revenue (Yin 2026; Atashbar 2026a), and
the optimal auction for shifted uniform values, under compulsory sale
and for two-point values (Okada and Mikami 2026; Liu, Liu and Wang
2026). None of it decides the questions of
Sections~\ref{sec:extension37} to~\ref{sec:audit37} for the present model.
The distinction between the shifted result of Okada and Mikami (2026) and
the optional-sale benchmark remains material, as does the distinction
between Bayesian and dominant-strategy incentives and randomization
within dominant strategies.
\clearpage
\section{Common bundle prices and prices without symmetry}\label{ann:pivot}
\subsection{When both bidders quote the same bundle price}\label{sec:same42}
\subsubsection{A common bundle price on two low strips is impossible}
\label{sec:common42}
Use the prices $P,B,C$ of bidder $i$ against $(t,r)$ and $p,D,S$
of bidder $j$ against $(x,y)$, with the same physical item first.
Set $I=(21/100,22/100)$. Write $C_i^0(t)$ for the pure bundle
price on $0<r<1/12$ where $q_i(t)>A$. It is unique up to null
sets by Theorem~\ref{thm:phase37} and the pure barrier equality
at a strict menu. Let $\Delta$ be the largest discrepancy over
all four orientations.

\begin{theorem}[Bundle prices on two low strips under discount and bundle dominance]\label{thm:common42}
Suppose a deterministic auction attains the unrestricted optimum
with discount and bundle dominance. For at least one physical
order the two bidders' bundle prices differ on a set of positive
area in
\[
       A<t<1,\qquad r\in(0,1/12)\cup I .
\]
In particular they cannot have the same bundle price function,
even allowing all four singleton prices to differ.
\end{theorem}
\begin{proof}
Suppose there is agreement in both orders. We work on regular
slices, with the same countable tests and simultaneous repair as
before.

\paragraph{Strict discounts occur together.}
Where both $q_i(t),q_j(t)>A$, either both pure menus are strict
or both are separate, in which case $q_i(t)=q_j(t)$.
Indeed, suppose the first is strict and the second separate.
Then $C_i^0(t)=H_i(t)=q_j(t)+1/2$, and on $I$ the bundle
price $C_i(t,r)$ is at least $H_i(t)$ by
Proposition~\ref{prop:nocross29}. This is strictly above $t+r$
since $q_j(t)\ge t-\Delta$ and $\Delta<2/15$.
Hence $P=q_i(t)$ by Proposition~\ref{prop:moving33}.
Strict excess over $H_i(t)$ is impossible. Choose $P+c$
strictly between $H_i(t)$ and $C_i(t,r)$ and add $(1,\beta)$
at $P+\beta c$ for small $\beta>0$. Its strict winners have
$x>P-\beta$, $x+y>P+c$, excluding the first singleton by
the barrier, the bundle by sum dominance and the second singleton
by $r<1/2$. The lottery test gives a strict gain. Thus both
bundle prices are $q_j(t)+1/2$ on $I$. On the second bidder's
side the first price is $q_j(t)$ by the same moving-threshold
result. The second price exceeds $1/2$ by
Theorem~\ref{thm:unconditional33} since $r>L$ and $t+r>b_*$.
This menu is therefore strict and \eqref{eq:K29} requires
its bundle price to be at least $H_j(t)$. But $H_j(t)>q_j(t)+1/2$
by Proposition~\ref{prop:seplift37} on the pure strip, a
contradiction. Interchanging bidders gives the assertion.

There is a common $\kappa>0$ such that every strict pure menu
with $q>A$ satisfies $P-(C-B)\ge\kappa$ up to null sets.
Otherwise a convergent subsequence of triples limits to separate
prices with revenue at most $S_0(P)$, contradicting
Theorem~\ref{thm:phase37}. At such strict menus
\[
        C_i^0(t)=H_i(t)<q+g(q),\qquad
        g(q)=\tfrac12+1/(6+6\sqrt{2/(3q)}) .
\]
Indeed the opposing first prohibition $\{p<t\}$ contains
$x<q,\ y<H_i(t)-q$ up to null sets by monotonicity of
$\max(A,p)$ and witnesses in the defining supremum.
If this height reached $g(q)$, sharpness for a rectangle
immediately before Section~\ref{sec:wider} would exclude a
strict menu since separate prices $q,1/2$ are feasible.

\paragraph{Starting above the reserve.}
By Theorem~\ref{thm:balance33} some discrepancy is positive.
Choose one of its pairs attaining $\Delta$ and let $a_*$ be
the rightmost maximizer in this pair. We claim $a_*>A+\Delta$.
Use the simultaneous increases to $t-d$ of that theorem, with
$d\uparrow\Delta$, $\theta=\Delta-d$. Use its reverse cuts for
$0<y<1/2$, replacing the cut target $x+d$ by
\[
 m(x,y)=\max\big(x+d,\operatorname*{ess\,sup}_{C_i(u,z)<x+y}u\big)
\]
as in Theorem~\ref{thm:variable33}. The new prices are
$\min(p,m),D,\min(S,D+m)$ on the cutting set of that proof.
The cap excludes a forward bundle whenever a reverse first award
is added, and $t>m$ gives $t-d>x$. The cuts preserve sum dominance
and cannot overlap a rise of $D$ since $y<1/2$. The other
feasibility checks in Theorem~\ref{thm:balance33} are unchanged.

On each crossed pair $A<x<t-d$, $t<q_j(x)$, the reverse gain
per $dx\,dt$ is at least
\[
           (3t-2)v\,\min(1/2,d_i(t)-x),\qquad
 v=|\{r:P(t,r)<x\}|,
\]
by the cut calculation there, since $x+y<d_i(t)$ gives
$m(x,y)\le t$ with equalities null in the integration.
The minimum is at least $L-\theta$ by Theorem~\ref{thm:floor29}
and the inverse bound. If $q_i(t)=A$, then $x-A<\theta$,
so this gain exceeds the loss $(3x-2)v$ for small $\theta$.
Here $t>A$, $q_i(t)\ge A$ by Theorem~\ref{thm:reserve33}.
Otherwise $q_i(t)>A$ and $q_j(t)>t$.
For almost every such $t$, $d_i(t)\ge t+1/2$. Indeed for
almost every $u>t$ and almost every second coordinate
the reverse bundle price is at least $q_j(t)+1/2$ by
Proposition~\ref{prop:positive37}. The same holds for the
forward pure price. This is a floor at every such regular $u$
by Proposition~\ref{prop:nocross29} at a strict menu, or by
\eqref{eq:K29} and $B\ge1/2$ at separation.
Thus the minimum is $1/2$.
The loss bound improves to $(3x-2)(v-1/36)$ since on $0<r<1/12$
the first price is $q_i(t)<x$ and the second price is at most
$A$. On that strip the factor $C-x$ in the derivative
is at most $A$. If $a_*\le A+\Delta$ then all limit points of $x$ as
$d\uparrow\Delta$ satisfy $x-A\le\Delta$, while $t-x\to\Delta$.
Hence $\tfrac12(3t-2)v-(3x-2)(v-1/36)$ has strictly positive
lower limit since $L\le v\le1$. This contradicts optimality
by the positive area of crossings and proves the claim.

\paragraph{A maximum on a tail.}
Choose the attaining orientation and keep it fixed. Start at
$a=a_*$ and put $b=q_j(a+)$, $d=b-a$. More generally we need
only
\[
   a>A+\Delta,\quad b=q_j(a+)>a,\quad d=b-a,\quad q_i(b)=a,\quad
   q_j(x+)-x<d\quad (x>a).
\]
If $q_i(b)<a$ at the initial maximum, the inverse relation
would give a strictly larger discrepancy just to its left.
The same observation applies at an interior maximum on any
closed tail. On $a<t<b$ one has $q_i(t)\le a<b\le q_j(t)$,
with $q_i(t)>A$ by the global bound. Therefore throughout
this interval both pure menus are strict. On the left of
$a$ this holds too if $q_j$ is continuous at $a$, since
$q_j(t)>t$ there implies $q_i(t)\le t$ by inversion.
In this continuous case Proposition~\ref{prop:maxgap29} gives
a contradiction. Its proof uses the rightmost inequality
only on $x>a$, and thus applies on a tail. In the last lottery
comparison of that proof, on $x<a$ near $a$ use its two-sided
bound $D\ge R-o(1)$, with $R$ as there. In fact
$q_i(t)<a$ for $t<b$ in that case by inversion. We are left
with $q_i(t)=a$ on a left neighborhood of $b$.

Put
\[
   a+U=H_i(b-),\qquad b+R=H_j(a+).
\]
The first limit exists by nesting on the plateau, and the second
by the uniform discount at the right of $a$. For two sufficiently
nearby coordinates there the later strict upgrade lies below
the earlier first price, so \eqref{eq:K29} orders the barriers.
In particular $U\le g(a)$ and $1/2\le R\le g(b)<A$, the lower
bound following from Proposition~\ref{prop:positive37}.
Near $a$ on the right, $S\ge b+R-o(1)$ by
Proposition~\ref{prop:nocross29}. Moreover on all $x>a$,
\[
                S-D<b\quad\Longrightarrow\quad S\ge b+R
\]
by applying \eqref{eq:K29} at earlier coordinates descending
to $a$. Thus for $t$ sufficiently close to $b$ from the left
one has $P=a$ on $r<R$ by \eqref{eq:asymallprice}.
For each $\epsilon>0$ on $r>R+\epsilon$ one even has
$P\ge a+\delta_\epsilon$ for late $t$, with $\delta_\epsilon>0$.
Indeed a positive area of pure reverse witnesses with $x$
bounded strictly above $a$ has $S-D<b-\kappa/2$ and
$S<b+R+\epsilon/2$, precluding $P<x$.

We show that necessarily $b<1$ and $q_j(b+)\ge b+\kappa$.
Suppose $b=1$ or $q_j(b+)<b+\kappa$, using $q_j(1+)=q_j(1)$.
Then $S-D<b$ on the reverse pure menus just to the left
of $b$, by their uniform discount. The preceding implication
and agreement of pure prices give $a+U\ge b+R$.

\paragraph{The obstruction after the plateau.}
For $t\uparrow b$, $r<R-\epsilon$ we have $C=H_i(t)$
almost everywhere for sufficiently late $t$. The lower bound
holds at all $r$ by Proposition~\ref{prop:nocross29}.
For the upper bound use the lottery test with
$H_i(t)<a+c<C$. We can take $c>R+d-\epsilon/2$.
On $x>a-\beta$, $y>c$, we have $D>r$ for small $\beta$.
Indeed if $D<A$, then $S-D\le q_j(x)$ by \eqref{eq:K29},
and $D\ge x+y-q_j(x)$, where $q_j(x)\le x+d$ on $x>a$
and $q_j(x)\le b$ on $x<a$. Also $a+c>t+r$ and the barrier
excludes the first singleton. This proves the assertion.

We claim there is a positive area of later forward menus
\begin{equation}\label{eq:later42}
                  t>b,\qquad C-B=a,\qquad C<a+U .
\end{equation}
Otherwise choose $0<w<w'<U$ with $(3b-2)w>(3a-2)U$.
At $T=b-h$, choose $0<e<h^2$ sufficiently small that
$q_j(a+e)\le b+h^2$. On $a<x<a+e$, $0<y<w$, cut $p,S$
to at most $T,D+T$, respectively, leaving $D$ fixed.
Raise $P$ to at least $a+e$ on $T<t<q_j(a+e)$.
Increase $C$ by the same increment except on $t<b,r<R-\epsilon$.
Where $C$ is fixed, a new second sale replaces a first
singleton at $x>a$ and $y>C-a-e>R+d-\epsilon/2$,
so the same bound on $D$ works, and an old competing bundle
was impossible. The reverse cuts add no second award.

A new reverse first award requires $t>T$. The forward first
price excludes it as a conflict by construction or inversion.
On $T<t<b$ the bundle is excluded by $C\ge H_i(t)$.
On $t>b$ with original $C<a+e+w$ and $C-B<a+e$,
additionally raise $C$ enough to bring its upgrade to at
least $a+e$. This can only remove awards. The original
upgrade on this set is at least $a$ by \eqref{eq:K29}
at earlier plateau points. For small $e$ we have
$C<a+w'$, so the set shrinks to a null set by the assumed
failure of \eqref{eq:later42}. Its cost is $o(e)$ by the
utility formula and we may take $e$ so small at each fixed
$h$ that the cost is at most $eh^2$. This argument applies
also if $b=1$, when the set is empty.

Divide by $eh$. The portion above $b$ of the original first
price rises costs $O(h)$, and on $t<b$ the joint increases
cost $O(\epsilon)$ in the limit by the strict witnesses above
$R+\epsilon$. On $r<R-\epsilon$ the loss rate at the levels
$z$ crossed is $(3z-2)(C-z)$, tending to $(3a-2)U$.
Every reverse cut crosses $(T,b)$ since $p\ge b$.
At a level $t>S-D$ its rate is $(3t-2)(S-t)$ with
$S-t\ge R-o(1)$ by the right floor near $a$. At $t<S-D$
its rate is $2t-1\ge(3t-2)R$ by separate pricing.
Other crossed levels give nonnegative gain.
Thus after $h\downarrow0$, $\epsilon\downarrow0$, optimality
would give $(3b-2)wR\le (3a-2)UR$, a contradiction.
This proves \eqref{eq:later42} and rules out $b=1$.

On positive area in \eqref{eq:later42} we may take $t>b+\sigma$
and $C<a+U-\sigma$ for some $\sigma>0$.
For $b<s<b+\sigma$ one has $q_i(s)>a$ by inversion,
so \eqref{eq:K29} tested on these later menus gives
$H_i(s)\le a+U-\sigma$. The pure menu against $s$ cannot
be separate, since then $H_i(s)\ge q_i(s)+g(q_i(s))>a+U$.
Thus both pure menus are strict, with the common bundle price
below $a+U-\sigma$. But the reverse first upgrade is below
$b$ by $q_j(b+)<b+\kappa$ and the uniform discount, for
all sufficiently close regular $s$. Applying \eqref{eq:K29}
at earlier $t\uparrow b$, where $q_j(t)\ge b$ and
$H_j(t)=H_i(t)\to a+U$, is a contradiction. This proves
the claimed right jump.

\paragraph{Iteration.}
Take the rightmost maximizer of $q_j(x+)-x$ on $[b,1]$.
Denote it by $z$ and put $b'=q_j(z+)$, $a'=q_i(b')$.
Inversion gives $a'\le z$, $q_j(a'+)=b'$ and $q_j(x+)=b'$
on $a'\le x\le z$ (use left continuity of $q_i$ at $b'$).
We have $b'\ge z+\kappa\ge b+\kappa$ and $a'>a$ since
$q_j(a+)=b<b'$. On $a'<x\le z$ the discrepancy is
strictly smaller than $b'-a'$ by constancy of the price.
On $x>z$ this follows by rightmost maximality on $[b,1]$.
Thus the new pair satisfies all the hypotheses for the same
argument. Its second coordinate has advanced by at least
$\kappa$, so iteration contradicts the upper endpoint one.
\end{proof}
\subsubsection{A common rank for conditional lotteries with a fixed bundle price}
\label{sec:rank42}
The following result uses no price dominance or symmetry.
On each rival slice suppose a bidder receives the mean utility
of a probability distribution on canonical discounted price
triples with \emph{one common bundle price} $C=C_i(t,r)$.
That price may depend on the bidder and both rival coordinates.
The conditional distributions are measurable probability kernels.
Their separate realizations across the two bidders need not obey
capacity. The hypothesis is only that the resulting \emph{mean}
marginals obey capacity almost everywhere.

\begin{theorem}[A common rank for conditional lotteries]\label{thm:rank42}
A single uniform rank can select deterministic auctions feasible
almost everywhere on the whole square of profiles for almost every
rank, reproducing the given conditional utilities and marginals
up to null sets on averaging. Each such deterministic auction has
an everywhere feasible truthful repair preserving its revenue.
Consequently this entire class has revenue at most the deterministic
optimum. If an unrestricted optimizer belongs to the class then
almost every rank attains the unrestricted optimum deterministically.

For a fixed bundle price field $(C_i)_i$, the set of deterministic
discounted optimizers, if nonempty, is closed under simultaneous
minimum and maximum of the singleton prices in the following order.
Use ordinary order for bidder one's first price and bidder two's
second price, and reversed order for the remaining two prices.
The assertion applies to optimality either within this fixed field
or against all lotteries.
\end{theorem}

\begin{proof}
For $P+B\ge C$ the conditional utility decomposes as
\begin{align*}
 u(x,y)&=(x+y-C)_++(\min(x,C-y)-P)_+\\
       &\hspace{28mm}+(\min(y,C-x)-B)_+ .
\end{align*}
Indeed at most one of the last two terms can be strictly positive,
and each is the excess of a singleton over the better of the bundle
and empty, clipped below at zero. Consequently in a conditional
mixture the separate marginal laws of the two prices determine
the whole utility and revenue. Off ties the allocation pair is
\[
 \begin{cases}
 ({\bf1}_{P<x},{\bf1}_{B<y}) & x+y<C,\\
 ({\bf1}_{B>C-x},{\bf1}_{P>C-y}) & x+y>C .
 \end{cases}
\]
These formulas also show why the bundle price must stay fixed in
this comparison.

Take the lower quantiles at rank $z\in(0,1)$ for the two prices
in ordinary order, and at $1-z$ for the two in reversed order.
These maps are jointly measurable by rational sublevel tests.
Canonical bounds other than $P+B\ge C$ use only one price at a
time. For the remaining bound note that $P\ge C-B$ almost surely
under the given conditional law. Therefore the increasing quantile
of $P$ dominates that of $C-B$, which is $C$ minus the decreasing
quantile of $B$ up to a null set of ranks. This proves discount
under the new coupling. By Fubini all ties, including $x+y=C$,
are null in the joint integral over ranks and profiles.

For each profile off the resulting null sets, bidder one's
first allocation is nonincreasing in rank and bidder two's first
allocation is nondecreasing, by either branch of the formula.
Thus their award sets are opposite end intervals up to null sets,
with lengths given by the original mean marginals. These lengths
sum to at most one. For the other good the intervals exchange
directions. Hence almost every rank gives feasible deterministic
allocations almost everywhere. The given conditional utilities
are reproduced on rank averaging by the decomposition, and so are
expected payments almost everywhere. Apply the deterministic repair
of Section~\ref{sec:detproof} separately at each good rank.
The revenue identity holds for the measurable unmodified rank
integrals, so no joint choice of repairs is needed. If average
revenue is optimal, almost every rank must achieve it.

For two deterministic auctions with the same bundle field use the
equal mixture. The two halves of the rank interval give exactly
the stated ordered minimum and maximum. Their revenues add to the
original total, which also proves the fixed-field assertion when
bundle fields and prices are identified almost everywhere.
\end{proof}

\begin{corollary}[A median of three auctions]\label{cor:median42}
Take any two feasible deterministic discounted auctions with the same
bundle field and one more such auction as a reference. Clip each
reference singleton price to the closed interval between the two
other prices on that slice. Keep the bundle field unchanged.
This is feasible after repair.
\end{corollary}
\begin{proof}
Apply the rank construction to the equal mixture of all three
auctions. The middle third of ranks gives the coordinatewise median
in either order.
\end{proof}
\subsubsection{A strict revenue gap even with conditional mixtures}
\label{sec:rob42}
Let $O$ be the union over both physical orders of the open strips
in Theorem~\ref{thm:common42}. Normalize utilities at zero.
For any bidder and any rival slice put
\[
                c_i(z)=2-u_i((1,1),z).
\]
This is the canonical bundle price if the menu is deterministic.
It is still well defined for every normalized truthful utility.

\begin{corollary}[A revenue gap with conditional mixtures]\label{cor:rob42}
There exist $\delta,\eta>0$ with the following property.
In the class of Theorem~\ref{thm:rank42} suppose the bundle
price in each bidder's conditional mixture covers the rival sum.
If revenue is at least $\OPT-\delta$, then
\[
     \int_O |c_1(z)-c_2(z)|\,dz\ge\eta.
\]
In particular no bidder-symmetric auction of this form can approach
the unrestricted optimum. The result permits different singleton
price laws for the two bidders depending arbitrarily on the
opposing report. The price restriction is required before drawing
a menu. Averaging may produce allocations with both coordinates
strictly between zero and one.
\end{corollary}
\begin{proof}
Each constituent discounted menu has canonical bundle price
$C=2-u(1,1)$, preserved by the common-price mixture. If the
conclusion fails, take a sequence approaching $\OPT$ with the
integral tending to zero. By Theorem~\ref{thm:rank42} we can
take deterministic auctions with revenue at least the original
revenue minus $1/n$ and exactly the same integral. Apply repair
as needed. All price conditions used from this point on are
almost everywhere.

For each auction take the law of
$(z,f_1(z),f_2(z))$ for uniform $z$, retaining the two
conditional utilities at the \emph{same} report. These laws are
on the compact metric space $D\times K_0^2$ from
Section~\ref{sec:detproof}. Extract a weakly convergent subsequence.
The limit has uniform first marginal. Its support obeys discount
and bundle dominance by closedness. It also obeys equality of
bundle prices on $O$. Indeed the integral of the nonnegative
lower semicontinuous function
$\mathbf1_O(z)|f_1(1,1)-f_2(1,1)|$ is zero in the limit,
and its strict positivity set is open.

Any two points of this support are compatible when the first
menu at one point is used with the second menu at the other,
including when the rival reports happen to coincide. Otherwise
closedness of compatibility in Section~\ref{sec:detproof}
gives two open neighborhoods every pair from which is
incompatible. Each has positive limiting mass and therefore
positive mass along the same late terms. Two independent draws
at such a term contradict almost-everywhere feasibility.
The support projects onto $D$ by compactness and full support
of its first marginal.

Select on each fiber a pair of menus maximizing $r(f_1)+r(f_2)$
by the closed-cover construction of Section~\ref{sec:detproof}
applied to pairs. The integrated maximum is at least the limit
law's mean, which is $\OPT$ by continuity of $r$. Use disjoint
active choices as in that section. This contradicts
Theorem~\ref{thm:common42}. Keeping the pair in the same fiber
is essential for this argument.
\end{proof}
\subsubsection{An observable restriction on every optimal utility}
\label{sec:identity42}
The mixture hypothesis can be tested using the utility alone.
For a normalized conditional utility $f\in K$ set $c=2-f(1,1)$
and define
\[
 (\mathcal T f)(x,y)=(x+y-c)_+
    +f(\min(x,(c-y)_+),0)+f(0,\min(y,(c-x)_+)).
\]
In particular $\mathcal T$ is continuous in the uniform norm
by the common Lipschitz bounds. Below the line $x+y=c$ the
test asks whether $f$ is the sum of its axis restrictions.
Above it the formula evaluates the two restrictions at the
points determined by this same line.

\begin{lemma}[Means of canonical menus]\label{lem:identity42}
One has $f=\mathcal T f$ if and only if $f$ is a mean of
discounted canonical deterministic menus all with bundle price $c$.
This equivalence respects measurable families of conditional utilities.
\end{lemma}
\begin{proof}
Necessity follows from the decomposition in
Theorem~\ref{thm:rank42}. Conversely suppose equality holds.
Write $h(x)=f(x,0)$ and $k(y)=f(0,y)$.
Use as the distribution functions of $P,B$ on $[0,1)$ the
right derivatives of $h,k$, respectively. These exist, are
nondecreasing and right continuous, and lie in $[0,1]$.
Extend the distribution functions by zero below zero and by
one from one onwards. Integrating gives
$h(x)=\mathbb E(x-P)_+$ and $k(y)=\mathbb E(y-B)_+$.
At $(1,1)$ the identity forces $h((c-1)_+)=k((c-1)_+)=0$,
since $c\le2$. At $(x,0)$ with $x>c$ it forces
$h(x)=x-c+h(c)$, and similarly on the other axis.
Thus both laws are supported on $[(c-1)_+,\min(c,1)]$.

If $0<c<2$, take $\max(0,c-1)<x<\min(1,c)$, $y=c-x$,
at common differentiability points of the two axis restrictions.
Across this point on the horizontal line the left and right
slopes of $f$ are $h'(x)$ and $1-k'(y)$. By convexity
$h'(x)\le1-k'(c-x)$. Consequently the distribution function of
$P$ lies below that of $c-B$ almost everywhere, hence everywhere
by right continuity and the support bounds. The endpoint cases
$c=0,2$ follow immediately from the singleton supports.
Couple $P$ increasingly and $B$ decreasingly by one uniform rank.
Then $P+B\ge c$ almost surely. The support bounds ensure the
remaining canonical inequalities. The decomposition from
Theorem~\ref{thm:rank42} now gives exactly $f$. Measurability
follows from right difference quotients at rational points
and rational tests for the quantiles.
\end{proof}

\begin{theorem}[A restriction on nearly optimal utilities]\label{thm:identity42}
There exist positive $\epsilon_0,\xi$ such that every auction
in the original model earning at least $\OPT-\epsilon_0$ has,
after normalization and with $f_{i,z}=u_i(\cdot,z)$,
\begin{align*}
 &\sum_i\int_D\left[
   \|f_{i,z}-\mathcal T f_{i,z}\|_\infty+
        (|z|_1-c_i(z))_+\right]\,dz
       +\int_O |c_1(z)-c_2(z)|\,dz\ \ge\ \xi .
\end{align*}
No assumptions on prices, symmetry or the number of options
are used in the statement.
\end{theorem}
\begin{proof}
If false, take a sequence with both revenue shortfall and
displayed quantity tending to zero. Use the joint law argument
of Corollary~\ref{cor:rob42}, now on $D\times K^2$. Each
summand of the integrand is lower semicontinuous and nonnegative.
Thus every point in the support of the limit law has zero
defect. Compatibility of any pair uses the closed relation
of feasible supporting slopes in Section~\ref{sec:detproof}.
Select a revenue-maximizing pair on each fiber and then
feasible supporting slopes measurably by the same closed-cover
method. The resulting mechanism is optimal and has zero defect.
Lemma~\ref{lem:identity42} puts it in the class of
Corollary~\ref{cor:rob42}, contradicting that result.
\end{proof}

For a bidder-symmetric optimizer with zero utility at equal
reports almost everywhere, $0=f_{i,z}(z)\ge |z|_1-c_i(z)$
by coordinate Lipschitz continuity. Thus the identity fails on
a positive measure of slices and, by continuity in own type and Fubini, on a positive
four-dimensional volume. Diagonal utility need not vanish by
the original participation constraint. For instance, allocating
each good uniformly between the bidders for free is truthful
and gives strictly positive diagonal utility off the origin.
\subsubsection{A fixed division on a set of report pairs}
\label{sec:split42}
We now dispense with the lower bound on the bundle price.
Agreement of $c_1,c_2$ is required on the entire square.
The conclusion concerns pairs of distinct reports.

\begin{theorem}[A division on a set of report pairs]\label{thm:split42}
There exist constants $e,m_*,s_*>0$ with the following property.
Take a normalized truthful feasible auction earning at least
$\OPT-e$, with $f_{i,z}=\mathcal T f_{i,z}$ and
$c_1(z)=c_2(z)=c(z)$ almost everywhere. There exist a measurable
set $E\subset D$ of area at least $m_*$, an open square $W$
of side $s_*$ containing $E$ up to null sets and a number
$\alpha\in[0,1]$ such that the two allocation vectors are
\[
               (\alpha,1-\alpha),\qquad(1-\alpha,\alpha)
\]
for almost every pair of reports in $E\times E$. In fact each
bidder has the indicated allocation and truthful utility at least
$s_*$ at almost every own report in $W$ against almost every
rival report in $E$. If the auction is bidder-symmetric then
$\alpha=1/2$. If it is deterministic then $\alpha\in\{0,1\}$.
\end{theorem}
\begin{proof}
Take $e=\epsilon_0$ and reduce $\xi$ to at most one in
Theorem~\ref{thm:identity42}. Then $d(z)=(|z|_1-c(z))_+$
satisfies $\int d\ge\xi/2$. Set $\delta=\xi/4$,
$H=\{d>\delta\}$ and $m=\xi/8$. Since $d\le2$,
$|H|\ge m$. Take an integer $n>4/\delta$.
One square $Q$ in the uniform $n$ by $n$ partition has
$|Q\cap H|\ge m_*=m/n^2$. Set $E=Q\cap H$.

Apply Lemma~\ref{lem:identity42} and Theorem~\ref{thm:rank42}.
Fix a good deterministic rank. For almost every $z=(t,r)\in E$
both menus have strictly positive utility at own report $z$,
by the bundle option. Their active choices there must admit
a disjoint pair. Indeed one may use the deterministic repair,
which preserves the entire conditional utility, by continuity,
for almost every rival report. Thus one active choice is the
first singleton for one buyer and the other is the second
singleton for the other buyer. In the first orientation the
chosen prices satisfy
\begin{equation}\label{eq:pair42}
            P_1(z)\le t-d(z),\qquad B_2(z)\le r-d(z).
\end{equation}
The opposite orientation exchanges the bidders. The orientation
is unique since discount precludes a positive tie of the two
singletons. It is constant almost everywhere on $E$.
Otherwise at pairs drawn from opposite orientations both bidders
would strictly beat the first singleton price and therefore
receive the first good, by discount and $1/n<\delta/4$.

In the displayed orientation, for almost every pair in $E^2$,
buyer one must receive the first good and buyer two the second,
by the same price margins. Capacity forces this split.
Write $T,R$ for the essential suprema of the respective
coordinates on $E$. By comparison to the bundle and Fubini,
$c(z)-P_1(z)\ge R$ and $c(z)-B_2(z)\ge T$ almost everywhere
on $E$. Thus the respective singletons are strictly preferred
for every own report in
\[
           W=(T-\delta/2,T)\times(R-\delta/2,R),
\]
by discount and \eqref{eq:pair42}. This square lies in $D$
by nonnegativity of the prices and contains almost all of $E$.
Each buyer can obtain surplus at least $s_*=\delta/2$.
The other orientation reverses the roles.

The square and $E$ are independent of the rank.
Average using the original measurable prices, taking $\alpha$
to be the probability of the displayed orientation. It can
be computed by integrating the indicator of $P_1(z)<t$
over $E$ and dividing by $|E|$ before averaging.
Fubini gives the asserted allocations and utilities almost
everywhere. Symmetry and determinism give the special cases.
\end{proof}

\begin{corollary}[Opposite discrepancies with a common bundle price]\label{cor:crossedsplit42}
A discounted deterministic auction attaining the unrestricted optimum, with a common bundle price almost everywhere on the square, requires opposite discrepancies in the two physical orders.
There are intervals $I_X,I_Y$ of length $2s_*$ such that,
after a single possible interchange of bidders,
\[
 \begin{array}{lll}
 q_{1X}(u)<u<q_{2X}(u),&
 q_{2X}(u)-q_{1X}(u)\ge 2s_* & (u\in I_X),\\
 q_{2Y}(u)<u<q_{1Y}(u),&
 q_{1Y}(u)-q_{2Y}(u)\ge 2s_* & (u\in I_Y).
 \end{array}
\]
Here $q_{iX}(u)$ is the essential supremum of the first coordinate
of reports against which the other bidder faces an $X$ price
below $u$, as in Theorem~\ref{thm:reciprocity33}, with the
analogous convention for $Y$. Neither interval is required
to lie above $A$.
\end{corollary}
\begin{proof}
Use $E$ and orientation \eqref{eq:pair42}.
For $T-\delta<u<T$ all first prices of bidder one on $E$
are below $u$, up to null sets. Hence $q_{2X}(u)\ge T$.
On positive area in $E$ we have $t>u$ and
$q_{1X}(u)\le q_{1X}(t)\le P_1(t,r)\le T-\delta$ by
monotonicity and capacity. The same proof on $(R-\delta,R)$
works for the other good.
\end{proof}

A constant split alone does not contradict feasibility or truthfulness.
For example, offer the first good only to the first bidder and the
second only to the second bidder, each for $1/2$. This gives positive
surplus uniformly on the square of pairs drawn from $(3/4,1)^2$.
There is no assertion of near optimality for this example.
\subsubsection{Conditional lotteries with a varying bundle price}
\label{sec:free42}
One complementary case of Theorem~\ref{thm:rank42} is immediate.
If both singleton prices on each slice are fixed and the bundle
price alone varies, then the same rank conclusion holds with no
discount assumption. Indeed, increasing the bundle price can only
replace a bundle by a subset. Use increasing bundle quantiles for
one bidder and decreasing ones for the other. The two end-interval
arguments now use the same ordering of bidders for both goods.

For a less immediate case fix the same physical good $Y$ for both
bidders. On each slice keep its singleton price $B$ fixed while
allowing an arbitrary joint law for the other singleton price $P$
and the bundle price $C$. As in Theorem~\ref{thm:rank42} the
conditional utility is the mean utility of these menus with
measurable kernels, and only mean capacity is required. Assume
canonical prices, discount and $C\ge t+r$ for almost every menu
at each regular slice. Write $Q_P,Q_C$ for its increasing marginal
quantiles.
\begin{theorem}[Conditional lotteries with a varying bundle price]\label{thm:free42}
Using $P=Q_P(z),C=Q_C(z)$ for bidder one and the corresponding
quantiles at $1-z$ for bidder two gives deterministic auctions
feasible almost everywhere for almost every $z$. In particular
the original revenue cannot exceed the deterministic optimum if,
on almost every slice of both bidders, one of the following holds.
\begin{enumerate}
\item The joint law already coincides with the increasing quantile
coupling.
\item $P\le A=2/3$ almost surely.
\end{enumerate}
More generally the exact change in average conditional revenue is
\[
 \int_0^1\!\!\int_0^2
 (2-3v)
 \left[\min\{\Pr(P>v),\Pr(C>w)\}-\Pr(P>v,C>w)\right]\,dw\,dv .
\]
\end{theorem}
\begin{proof}
The inequalities $P\le C\le P+B$ transfer to increasing quantiles
by stochastic order. The other canonical and sum bounds are
one-variable conditions. Fix an own profile $(x,y)$ away from ties.
The first good is awarded precisely when
\[
             P<x\qquad\text{or}\qquad C<x+\min(y,B).
\]
The union has the smallest possible probability under the increasing
coupling, since the events become initial intervals. Thus each
bidder's mean first allocation weakly decreases. Across the bidders
these intervals are placed at opposite ends, proving feasibility for
the first good.

For the second good, order the two reports by their sums. The
lower-sum type cannot buy the bundle by sum dominance and receives
the second item exactly when its corresponding singleton price is
beaten, by discount. This event is deterministic. If that bidder
receives the item then the higher-sum bidder must originally have
had zero second demand almost surely over its own kernel. Name
the higher type $(x,y)$. Its menu therefore satisfies
\[
                  y\le B,\qquad C\ge y+\min(x,P)
                  \quad\text{almost surely}.
\]
These inequalities transfer to the increasing quantiles as well,
since the right side is nondecreasing and continuous in $P$.
Thus after recoupling the higher type still cannot receive the
second item for almost every rank. Fubini and the deterministic
repair give the assertion about auctions.

At fixed $B$ the only term in the discounted revenue formula
involving both $P,C$ is $C(2P-3P^2/2)$ by
$\partial_P F=(2-3P)(C-P)$.
Integrating this term by layers gives the claimed difference,
since increasing quantiles realize the intersection of two terminal
intervals. The bracket is nonnegative and vanishes if $v\ge A$
under the second condition. Under the first it vanishes everywhere.
\end{proof}
\subsection{Prices without symmetry or price assumptions}\label{sec:noassume42}
\subsubsection{Removing conditional ties and ordering the entire low strip}
\label{sec:ord42}
Assume a deterministic optimizer against all lotteries exists. No
comparison with rival values or discount is assumed. We first
specify a choice among such optimizers.

\begin{lemma}[Removing conditional ties]\label{lem:notie42}
One can simultaneously replace every premium with $T=0$ from
Section~\ref{sec:premium} in both bidders' menus by its indicated
separate menu. This gives another deterministic optimizer with
$T<0$ on almost every remaining premium. Moreover, with this
choice, two such optimizers agreeing on one bidder's allocations
almost everywhere agree on both bidders' normalized utilities
almost everywhere.
\end{lemma}
\begin{proof}
At a premium $(P,B,P+B+s)$ use separate prices
$\max(P+s,1/2),\max(B+s,1/2)$. Each award off ties was already
made. The conditional revenue change at $T=0$ is zero, and no
premium is created. The replacement is measurable. Apply the
deterministic repair, which does not affect the conditional
utilities on almost every slice. The last assertion follows
from Corollary~\ref{cor:oneplayer37} since its only exceptional
case needs $T=0$.
\end{proof}

Let $m$ be any positive common singleton lower bound. Write
$(P,B,C)$ for prices at $(t,r)$ and $(p,D,S)$ in reverse at
$(x,y)$. With $Q=q_i(t)$ in Theorem~\ref{thm:reciprocity33}
put
\[
 E=\{p<t\},\qquad F_r=\{S<t+r,\ S-p<r\},\qquad
 X_t(b)=\operatorname*{ess\,sup}_{E}[x-(y-b)_+] .
\]
Use zero for empty suprema and truncate $X_t$ below at zero.
On $0<r<m$ the reverse first award set is $E\cup F_r$, and
$F_r$ is the reverse bundle set, up to null sets. In particular
these constraints are nested with increasing $r$.

\begin{theorem}[Order on the low strip]\label{thm:ord42}
For the optimizer in Lemma~\ref{lem:notie42}, in every orientation
and for almost every $t$, the following hold up to null sets on
$0<r<m$.
\begin{enumerate}
\item The premium menus occupy an initial interval, possibly
empty. The first singleton price $P$ is nondecreasing on the
whole strip, and the positive part of the premium is nonincreasing.
\item On the premium interval one has $Q>A$, $C=Q+B$ and
\[
 P=\max\left\{X_t(B),\operatorname*{ess\,sup}_{F_r}x,
                                   Q+B-1\right\}.
\]
For $B<1/2$ one has $P=X_t(B)$.
\item On the premium interval $\min(B,1/2)$ is nondecreasing.
If $r_1<r_2$ are in this interval and $B_2<1/2$ then
$0\le P_2-P_1\le B_2-B_1$.
\end{enumerate}
All monotonicity statements admit versions on the stated intervals.
For an arbitrary original deterministic optimizer the only
possible failure of the ordering of $P$ at a pair $r_1<r_2$ is
an earlier separate menu and a later premium forming exactly the
pair in Theorem~\ref{thm:reply37}.
\end{theorem}
\begin{proof}
On a premium $s=C-P-B>0$, one has $Q=P+s>A$ by
Theorem~\ref{thm:reciprocity33}. Menus $(a,b,Q+b)$ with
$a\le Q$ and $Q-a+b\le1$ have no sale exactly on the rectangle
$x\le a,y\le b$ up to ties. They are feasible on this slice
exactly when
\[
 a\ge X_t(b),\qquad
 a\ge\operatorname*{ess\,sup}_{F_r}x,\qquad
 b\ge\operatorname*{ess\,sup}_{F_r}y .
\]
Indeed their first threshold is
$\min(Q,a+(y-b)_+)$, and $x\le Q$ on $E$ almost everywhere.
Write $V(a,b)$ for their revenue. From
Section~\ref{sec:purestrip}, putting $v=Q-a$,
\[
 -V_a=(3a-2)(b+v)+\tfrac32v^2,\qquad
 V_b=1-2b+(3a-2)v+\tfrac32v^2.
\]
At $a=P,b=B$ both $-V_a>0$ and $(3P-2)s+3s^2/2>0$,
since Lemma~\ref{lem:cubic33} gives
$2-3P\le s^3/(B+s)^2$. Thus a small reduction of $P$
proves the maximum formula in part 2. If $B<1/2$, raising
$B,C$ equally is profitable in the absence of a binding first
threshold constraint. Here $P>A$ by $PB\ge1/3$ and
$B+s<1$, so the upper canonical bound does not interfere.
Continuity of the nondecreasing $1$-Lipschitz function $X_t$
therefore gives $P=X_t(B)$.

Compare $r_1<r_2$ with a premium on the later slice. The later
menu is feasible earlier by nesting. Suppose first that the
earlier menu is discounted. Its price $P_1$ is at least $Q$.
For strict discount let $k_1=C_1-B_1$. In fact $P_1=Q$,
since $E\cup F_{r_1}\subset E\cup F_{r_2}$ and
$x\le P_2<Q$ on $F_{r_2}$, by the low strip formula.
Thus $k_1<Q$. There are positive areas on $E$ with $x$
arbitrarily close to $Q$ and $y>B_2+s_2-\epsilon$,
by the first threshold in menu 2. Exclusion of first awards
by menu 1 gives $C_1\ge Q+B_2+s_2$, hence $B_1>B_2$.
Menu 1 is empty on $F_{r_2}$ since
$x\le P_2$, $y\le B_2$. It is therefore feasible later too.
For a separate earlier menu with $B_1\ge B_2$ the same mutual
feasibility follows directly. In either case the two revenues
must agree and Theorem~\ref{thm:reply37} forces the exceptional
premium tie.

For the remaining cases suppose $P_1>P_2$. If $B_1\ge B_2$
and the earlier menu is a premium, mutual feasibility again
holds, since its exclusion rectangle contains that of menu 2.
Two distinct premiums cannot tie by Theorem~\ref{thm:reply37}.
If $B_1<B_2$, then whether the earlier menu is premium or
separate, $P_1\le Q$ and the candidate $(P_2,B_1,Q+B_1)$
is feasible earlier by the three conditions above. It is
strictly more profitable. Indeed on $P_2\le a\le P_1$ at
$b=B_1$ the expression $-V_a$ is positive except possibly
at $a=Q$. For $a\ge A$ this follows directly. Otherwise
$0<2-3a\le s_2^3/(B_2+s_2)^2$, and one can instead check
the endpoints since $-V_a$ has derivative $3b+2-3a$
as a function of $a$, positive for $b\ge1/3$, $a<1$.
At $a=P_2<A$, replacing $B_2$ by the smaller $B_1$
only increases $-V_a$. This proves the strict improvement.

Thus a later premium requires an earlier premium with
$P_1\le P_2$ after the tie removal. If the later menu is
discounted, $P_1\le P_2$ follows immediately from
Theorem~\ref{thm:reciprocity33} and monotonicity of the
largest first threshold. This proves part 1 and the assertion
for arbitrary optimizers.

Finally suppose both menus are premiums and $B_2<1/2$.
If $B_1>B_2$ then $P_1\ge X_t(B_1)\ge X_t(B_2)=P_2$,
forcing equality. Menu 1 is then feasible later as well,
contradicting uniqueness of a premium reply. Consequently
$B_1\le B_2$ and $P_2-P_1\le X_t(B_2)-X_t(B_1)\le B_2-B_1$.

All comparisons hold for almost every ordered pair by Fubini.
If a set of pairs of positive measure allows copying at
strict gain, fix a source coordinate on a positive-measure
set of targets. If revenues agree, use the same procedure
with the further strict tests in Theorem~\ref{thm:reply37}.
The constructed prices, feasibility comparisons and every
rational test are measurable by section integration. Apply the
simultaneous repair. Pairwise order almost everywhere gives
monotone versions by taking essential suprema over earlier
arguments and using one-sided differentiation.
\end{proof}
\subsubsection{A high first value paired with a price below one half}
\label{sec:lowhigh42}
Assume a deterministic optimizer among all lotteries, with no
price or symmetry hypotheses. Continue to use physical orders.
In the pure strip $0<t<1/\sqrt3$, $0<r<\min(1/3,\sqrt{2/3}-t)$
write $g$ for the menu of bidder $i$ facing $(t,r)$, and $f$
for that of $j$ facing the same report, exchanging bidders.
The forbidden sets for first awards are $E_g=\{p_j<t\}$ and
$E_f=\{P_i<t\}$ in the notation of
Theorem~\ref{thm:reciprocity33}. Their first-coordinate essential
suprema are $q_i(t)$ and $q_j(t)$, respectively.

\begin{theorem}[A singleton floor against high rival values]\label{thm:lowhigh42}
If $q_i(t)>A$ at a regular point of this strip, then $g$
is premium with prices $(A,B,q_i(t)+B)$, $1/2\le B\le19/36$.
The reverse menu $f$ is discounted, with first price $A$ and
second price at most $A$. One has $q_j(t)\le A$, and
almost everywhere on $E_f$ with $x>t$,
$y\ge x+1/(3t)-t$.
Consequently in every physical order, almost everywhere
\[
  x>A,\quad p_j(x,y)<1/\sqrt3\quad\Longrightarrow\quad
                      y\ge x-1/6,
 \qquad
  p_j(x,y)<15/32\quad\Longrightarrow\quad y\ge1/\sqrt3.
\]
In particular for either bidder, almost everywhere
\[
                  x>A\quad\Longrightarrow\quad
       p_j(x,y)\ge 1/2.
\]
\end{theorem}
\begin{proof}
The first observation is about the reports exerting pressure.
If $q_i(t)>A$ then on a positive area of $E_g$ one has $x>t$
and $y<x$. For a strict discount in $g$, the pure strip formula
gives $P=q_i(t)>A$ and $C-P\le B\le A$. In taking the
limiting supremum of $x+y$ over $E_g$ as $x\to P$,
the corresponding $y$ therefore approach $C-P<P$.
For separate prices use Theorem~\ref{thm:gap37} at $Q=P>A$
to obtain pressure near $x=P$, $y=1/2$.
For a premium use Theorem~\ref{thm:three37} to obtain
pressure at $x>P>16/25$ with $y-x$ arbitrarily close to
$B-P<0$.

Combine those reports with $(x',y')\in E_f$, $x'>t$.
A menu whose first price is less than $t$ has second price
greater than $1/(3t)$ by the product bound. Against the
report $(x',y')$, the buyer $(x,y)$ must take the first item
since $x>t$, $y<x$ and $t<1/(3t)$. The other buyer must
therefore take the second singleton, which requires
$y'-x'>1/(3t)-t$. This argument uses original capacity on
the product of the two pressure sets and Fubini. In fact
the same bound holds for all $x'>t$ in $E_f$, up to null
sets, as claimed.

Put $d=1/(3t)-t>0$.
We next show $q_j(t)=a\le A$. Otherwise the first observation
applied to $f$ contradicts this pressure restriction. Thus
$f$ is discounted with prices $(A,b,c)$ and $k=c-b$ as in
Section~\ref{sec:purestrip}.

Mix the two bidder relabelings equally. Suppose $P\ne A$
is the first price of $g$. Take the paired plane using the
first singleton in the cheaper menu and empty in the other.
Its strict cell has positive area, with $x$ between $A$ and
$P$ and $0<y<h(x)$, where $h$ is the smaller of the
first singleton's upper cutoff and the empty cutoff in the
other menu. In particular $h(x)\le A$ because either
the first singleton in $f$ requires $y<c-A\le b\le A$ or empty
in $f$ requires $y<b\le A$. The cutoffs are positive in
the interior of this interval. For $P>A$ the cheaper
menu is $f$, and for $P<A$ it is a premium menu with
second price $B>0$.

Add $\delta(y-7/20)$ to this paired plane for small positive
$\delta$. On $y<7/20$ there is no reverse pressure by
Lemma~\ref{lem:cubic33} in both orientations and the
unconditional singleton bound. Above that height any new
winner is the changed plane, which gives half of item one.
If $P>A$, a new winner requires $x>A-2\delta$ and
$y<A+2\delta$, since the first singleton in $f$ must nearly
beat empty and the bundle. If $P<A$ it requires
$x>P-2\delta>16/25-2\delta$ and
$y<x+B-P+2\delta<x$ for small $\delta$, since the first
singleton in $g$ must nearly beat empty and the second
singleton, and $B\le17/32$ by Theorem~\ref{thm:three37}. On this region $E_f$ is
absent by $y\ge x+d$ on $E_f$ with $x>t$. Hence at least
half of item one is available, and the second is uncontested.
The gain derivative is at least
\[
        3\int_{\min(P,A)}^{\max(P,A)}
           h(x)(7/20-h(x)/2)\,dx>0.
\]
The top cannot lose and the right edge retains an alternative
to empty even if the higher first price is one. Thus $P=A$.

This forces $g$ to be premium by the pure strip formula, so
$B\ge1/2$ by $PB\ge1/3$. Also $B\le1/2+s^2/4\le19/36$ by
Theorem~\ref{thm:three37}, where $s=q_i(t)-A\le1/3$.

On $E_g$ with $x>A$, the premium threshold forces
$y\ge x-A+B\ge x-1/6$. This proves the first global implication
by taking a countable dense set of regular $t<1/\sqrt3$.

For the second implication, suppose the first price $p$ in a
menu $(p,D,S)$ facing $(x,y)$ is below $15/32$. This menu
is premium by the discounted bound in Section~\ref{sec:onset}
(which uses only Theorem~\ref{thm:class} on this slice),
and $D\ge1/(3p)>A$. Raise $p,S$ jointly by a small $h$.
Writing $v=S-p-D$, the gain derivative
$1-2p+(3D-2)v+3v^2/2$ is positive. The only new awards
can be second singletons replacing first singletons. Their
values $(u,w)$ satisfy $w>D>A$ and
$w-u>D-p-h>1/6$ for small $h$. The rival could not have
purchased a bundle against the old sale. If $y<1/\sqrt3$,
a competing second singleton would therefore require a
second price below $1/\sqrt3$ against $(u,w)$, impossible
by the first global implication in reverse order.
This proves the second implication.

\paragraph{The pressure forces a large exclusion region.}
Return to $q_i(t)>A$ and suppose $t<1/2$. Put $Q=A+s$
and let $U$ be the limiting upper height of $E_g$ at $Q$,
as in Proposition~\ref{prop:premiumlift37}. We have
\[
             Q+U\ge\max(5/4,\,7/6+2s).
\]
Indeed $U\ge B+s$ proves the second bound. If $Q+U<5/4$
then $1/2<U<7/12-s<A$. Proposition~\ref{prop:premiumlift37}
with $P=A$ implies
\[
 (A-U)^2-(U-1/2)^2\le s^3/2.
\]
But the left side is greater than $s/3$ by $U<7/12-s$,
impossible for $0<s\le1/3$.

For almost every rival report $(v,w)$ with $v>1/2$ and
$w<v+1/6$, bidder $i$ must still avoid first awards throughout
$E_g$ up to null sets. Indeed at every regular $(x,y)\in E_g$
the opposing first price satisfies $p_j<t<1/2$ and the
opposing second price exceeds $A$, so the type $(v,w)$ strictly
prefers the first singleton to empty and to the second singleton.
Apply Fubini. Write $(P',B',C')$ for the prices at $(v,w)$.

If this menu is discounted, $P'\ge Q$. Either $C'-B'\ge Q$
or $C'\ge Q+U$, since otherwise the contacts at $(Q,U)$
would force a first award on positive area of $E_g$.
Thus no first award is possible at $x<A$, $x+y<Q+U$.
If the menu is premium then $P'\ge A-s^2/4$. To see this,
assume $P'<A$. At the positive-area contacts in
Theorem~\ref{thm:three37} with $x>A$ and $y-x$ arbitrarily
close to $B-A$, the first singleton is profitable, hence
must lose to the second singleton. This gives
$P'-B'\ge A-B$. Now $B'>1/2$ by $P'B'\ge1/3$ and
$B\le1/2+s^2/4$, proving the bound. In a premium menu
$x<P'$ alone excludes every first award.

Consequently on the indicated set of rival reports a first
award to bidder $i$ is forbidden, up to null sets, on
\[
 \begin{cases}
   x<A-1/576,\quad x+y<5/4, &s\le1/12,\\
   x<23/36,\quad x+y<4/3, &s>1/12 .
 \end{cases}
\]
Only one fixed regular $(t,r)$ with $q_i(t)>A$ is needed
to give one of these two exclusions on the whole indicated
region.

\paragraph{Checking the exclusion by the fixed score bound.}
Use the score field of Section~\ref{sec:field} with $N=36$,
$D=10^8$ and cell indices $i,j,k,l$ for $x,y,v,w$ here.
Take $k\ge18$, $l<k+6$ and use the two rows
\[
\begin{array}{c|c|r}
  i & i+j+2 &\text{integer sum}\\ \hline
  <24&\le45&200902608791220\\
  <23&\le48&221649004780544
\end{array}
\]
with only the first $15/16$ of the $x$ interval retained
at $i=23$. Write $q=15$ there and $q=16$ elsewhere.
If $a,b$ and $c,d$ are the two first-item score endpoint
pairs in units $1/(2D)$, deletion of the first score saves
at least
\[
 \frac{q}{1024 D N^4}
       [32a+q(b-a)-16(c_++d_+)]_+
\]
on the cell. Indeed the saving is the integral of the positive
part of the first score minus the rival's positive part, with
the outer positive part applied to the difference. Use Jensen
on this difference and the endpoint trapezoid upper bound on
the rival's positive part. The first score mean uses the
truncated $x$ interval. The table sums the numerators, replayed
by \prog{code/pivot/half_check.py} with a second check integrating
the two maxima directly. Each row separately saves more than
$11/10000$. Thus the universal score bound with this exclusion
is below $0.877964-0.0011<0.876908$, contradicting the
deterministic lower example.

The variations above use countably many rational increments
on measurable sets of regular slices, bounded convergence and
the simultaneous repair. The last price bound follows by
monotonicity and left continuity of $q_i$ in both orientations.
\end{proof}
\subsubsection{First prices at the two ends of the low strip}
\label{sec:range42}
Here is a consequence of the same comparison beyond $1/\sqrt3$.
Use any positive common singleton floor $m$.

\begin{proposition}[First prices at the ends of the low strip]\label{prop:range42}
Without price assumptions, almost everywhere on
$0<t<5/8$, $0<r<m$ one has $P_i(t,r)\ge A$.
On the pure strip with $0<t<5/8$, if either of the two bidders
has a premium then their first prices coincide, and the other
menu is discounted. Its discount is strict if the common
first price exceeds $A$.
\end{proposition}
\begin{proof}
Work first on the pure strip. Suppose $g$ in
Theorem~\ref{thm:lowhigh42} is premium at $t<5/8$.
Write $P,B$ for its singleton prices, and put $d=1/(3t)-t$.
Although $d$ can be negative, $d>-11/120$.
On a positive area of $E_g$ one has $x>t$ and $y-x<d$,
by the contact test in Theorem~\ref{thm:three37} since
\[
              B-P<17/32-16/25<-11/120.
\]
Exactly the product comparison of Theorem~\ref{thm:lowhigh42}
gives $y-x\ge d$ on $E_f$ with $x>t$, up to null sets.
Indeed the first item beats the second singleton strictly
on the witness set since the second price minus the first
exceeds $d$. This excludes a premium in $f$ by the same
contact test. It also excludes a separate menu with first
price above $A$ by Theorem~\ref{thm:gap37}, since
$1/2-A<d$.

Write $p\ge A$ for the first price of $f$.
If $p\ne P$, repeat the tilt $\delta(y-7/20)$ of the paired
cheaper first singleton and the other empty choice.
The positive derivative calculation applies since the
height of its strict cell is at most $A$. A new winner when
$P<p$ requires $x>P-2\delta$ and $y-x<B-P+2\delta<d$,
which excludes $E_f$. When $P>p$, it instead requires
$x>p-2\delta$ and $y<B+2\delta$, hence
$y-x<B-p+4\delta<d$ since $17/32-A<-11/120$.
Again $E_f$ is absent. Thus the tilt is feasible by exactly
the same capacity check, a contradiction. This proves
the pure claim.

At fixed $t<5/8$ the pure interval has positive length.
By Theorem~\ref{thm:ord42}, a later first price below $A$
on $r<m$ would therefore require a premium tie of
Theorem~\ref{thm:reply37} with the earlier separate prices.
The first singleton of that earlier menu is at least $A$,
so it is the larger separate price at the tie.
The lower premium price is less than $1/2$, and hence
the higher one is strictly above $A$ by the product bound.
This excludes the exceptional case too.
\end{proof}
\subsubsection{The two orientations cannot both have small second reports}
\label{sec:cross42}
Keep the assumptions of Theorem~\ref{thm:lowhigh42}.
For a fixed physical first good and for bidder $i$, write
$\mathcal P_i$ for the set of rival reports $(x_i,y_i)$
where the menu has positive premium and first price $p_i<1/2$.

\begin{proposition}[Small second reports at low first prices in two orientations]\label{prop:cross42}
At almost every pair from $\mathcal P_1\times\mathcal P_2$,
\[
            3p_2 y_1>1\qquad\text{or}\qquad 3p_1 y_2>1 .
\]
In particular, for any fixed $d<1/2$, for at least one of the
two bidders all such menus with $p_i\le d$ require
$y_i>1/(3d)$ almost everywhere.
\end{proposition}
\begin{proof}
For each original premium use the first price and bundle
price rise in the proof of Theorem~\ref{thm:lowhigh42}.
It applies to every premium with $p_i<1/2$, since the other
price $b_i\ge1/(3p_i)>A$. The gain derivative is positive,
so for every sufficiently small rational $h>0$ there is a
positive area of reports $(u_i,w_i)$ with
\[
   w_i>b_i,\qquad w_i-u_i>b_i-p_i-h,
   \qquad B_{-i}(u_i,w_i)< y_i,
\]
where $B_{-i}$ denotes the other bidder's second price.
Suppose $y_2\le1/(3p_1)$ and $y_1\le1/(3p_2)$.
When using the first buyer's values $(u_1,w_1)$ against
a witness $(u_2,w_2)$ for the second buyer, buyer one faces
a second price $b<y_2\le1/(3p_1)$ and a first price at least
$1/(3b)$. Hence $w_1>b$ and the price difference satisfies
\[
                 b-1/(3b)< 1/(3p_1)-p_1\le b_1-p_1 .
\]
The mirrored strict difference holds for buyer two. To
ensure both inequalities have sufficient margin, note that
the equalities $y_2=1/(3p_1)$ and $y_1=1/(3p_2)$ can each
be discarded in the product space by Fubini. Choose $h$
smaller than both resulting positive margins before choosing
the witnesses. Each buyer must then receive the second good
on the product of two positive-area sets, impossible.
\end{proof}

\begin{theorem}[Common menus on the low strip]\label{thm:commononset42}
On the whole pure strip $0<t<15/32$, the four menus at a
common $(t,r)$ coincide almost everywhere and have prices
\[
                 (A,G(k)-k,G(k)),\qquad
                 k=\max(L,\min_i q_i(t))
\]
where the minimum runs over both bidders and both orders.
If $M<t<15/32$, where $M$ is the common threshold of Theorem~\ref{thm:unconditional33}, each physical good has at least one orientation
with $q_i(t)=k>L$. When also $G(k)-k<1/\sqrt3$, all four
values $q_i(t)$ coincide.
\end{theorem}
\begin{proof}
Take $d=15/32$ and use Proposition~\ref{prop:cross42}.
Every first price below $d$ belongs to a premium menu.
For at least one orientation $f$ the first pressure at $t<d$
is therefore confined to $y>1/(3d)>A$. Every orientation
has first pressure only at $y\ge1/\sqrt3$ and $x\le A$
by Theorem~\ref{thm:lowhigh42}. By Section~\ref{sec:purestrip}
all pure menus are discounted with prices $(A,B,C)$,
$B\le A$, $k=C-B\in[L,A]$ and $C\ge G(k)$.
In $f$, $y>B_f$ on the whole pressure set, so $k_f\ge q_f(t)$.
Then $C_f=G(k_f)$ and $k_f=\max(L,q_f(t))$, by the pure strip
formula and strict decrease of $V$ above $L$. Here $q_f$ refers
to the orientation of $f$.

Take any other orientation $g$, mixing the two relabelings
equally. If the second prices differ, raise the price of
the plane pairing the cheaper second singleton with empty
in the other menu. Its strict cell has positive area, since
for small $x>0$ it contains an interval of $y$ strictly
between the two second prices. There is no upper-edge
contact, and everywhere on the strict cell $y<A$ so $f$
faces no pressure. A new winning pair cannot give the first
item twice, since pairing the same first-item choice of
the dearer component with the cheaper second singleton
beats such a pair, and this alternative was unchanged.
Thus at most half of the first item is needed. The gain
derivative is three times the positive area, impossible.

Write $B=B_g=B_f$. Since $G(k)-k$ is strictly decreasing
on $[L,A]$, we have $k_g\ge k_f$ and $C_g\ge C_f$.
In case of strict inequality add $\delta(y-1/\sqrt3)$
to the plane pairing the bundle in $f$ with empty in $g$.
Below $1/\sqrt3$ neither component faces pressure. Above
that height a new winner can only be this paired plane,
and it requires $y<A+2\delta$ by comparison with the
second singleton in $g$. Choose $\delta$ with
$A+2\delta<1/(3d)$, so at least half of the first item
is available. The second is uncontested. There is no
upper-edge loss since empty in $g$ cannot win strictly there.

The paired cell has positive area and is exactly
$x<A$, $y<B$, $C_f<x+y<C_g$ off ties. Indeed these conditions
imply $x>k_f$ and $y>C_f-A$. Use $z=A-k_f>0$.
At fixed sum $s$ the section is $s-A<y<B$, so the mean
$y$ increases if the upper sum limit increases to $A+B$.
On that full triangle its mean is
\[
 B-z/3=1/2+3z^2/4-z/3 < 1/\sqrt3
\]
by convexity and the endpoint values on $[0,A-L]$.
Consequently integrating three times $1/\sqrt3-y$ on the
cell gives a strictly positive derivative, a contradiction.
The tests use countably many rational increments, bounded
convergence and the simultaneous repair.

This gives the common menu and $C=G(k)$. For any orientation
one has $q_i(t)\le k$ when $B<1/\sqrt3$, since then all
pressure is above $B$. The orientation argument for $f$ applies to at least
one bidder in each physical order.
For $t>M$, $k>L$ by Theorem~\ref{thm:unconditional33}, and
$q_i(t)\ge k$ since a smaller value would admit the candidate
$V(\max(L,q_i(t)))>V(k)$. For $t\le M$ use $k=L$
up to null sets and the previously chosen orientation $f$.
\end{proof}
\subsection{What can be proved by varying only the bundle prices?}\label{sec:bundleonly42}
\subsubsection{Changing bundle prices with arbitrary fixed singleton fields}
\label{sec:bundles42}
The next comparison permits two entirely different bundle price
functions and does not impose bundle dominance on competitors.
It fixes both bidders' singleton fields and requires discounts.
Write $z=(t,r)$, $v=(x,y)$, $|z|_1=t+r$, $|v|_1=x+y$.
Bidder $i$ faces prices $P,B,C$ at $z$, and bidder $j$ faces
$p,D,S$ at $v$. Assume the fields of singleton prices take values
in $[0,1]$, with $PB\ge1/3$ and $pD\ge1/3$ almost everywhere.
These product bounds are automatic at a deterministic optimizer.
All inequalities in this subsection are almost everywhere and empty
essential suprema are zero.

\paragraph{The feasible region.}
Require the singleton inequalities
\[
 P\ge\operatorname*{ess\,sup}_{p<t}x,\qquad
 B\ge\operatorname*{ess\,sup}_{D<r}y
\]
and their counterparts with bidders interchanged.
These are necessary by discount, and separate selling is already
feasible under them. Put
\[
 L_i(z)=\max\left\{P,B,\
    \operatorname*{ess\,sup}_{p<t}(x+\min(y,B)),\
    \operatorname*{ess\,sup}_{D<r}(y+\min(x,P))\right\}
\]
and define $L_j$ by interchange. Define the set of profiles
\[
 \mathcal E=\{(z,v):x<P,\ y<B,\ t<p,\ r<D\}.
\]
For fixed singletons the complete feasibility test on discounted
canonical menus is
\begin{align}
 &L_i\le C\le P+B,\quad L_j\le S\le p+D,\label{eq:bracket42}\\
 &(z,v)\in\mathcal E\quad\Longrightarrow\quad
       C(z)\ge |v|_1\quad\text{or}\quad S(v)\ge |z|_1 .
       \label{eq:conflict42}
\end{align}
Indeed the first good is awarded exactly when $x>P$ or
$x+\min(y,B)>C$, off ties. Thus \eqref{eq:bracket42} together
with the singleton inequalities excludes precisely the conflicts
with a positive singleton option on the contested good. If either
buyer has any positive singleton option, a bundle for the other
buyer is consequently impossible. Any remaining conflict therefore
requires both buyers to take bundles on $\mathcal E$, which is
exactly what \eqref{eq:conflict42} excludes. The upper bound in
\eqref{eq:bracket42} is compatible with the lower one by the
singleton inequalities. The deterministic repair applies throughout.

\paragraph{Conditional marginal revenue.}
Put $J(P,B)=2(P+B)-1-3PB$, $d=3(P+B)-4$, and for $s\le P+B$
write $h=P+B-s$ and
\[
 \lambda_i(z,s)=J(P,B)+d h-\tfrac32 h^2,\qquad
 c_i(z)=\max\left\{L_i(z),\
     P+B-\frac{d+\sqrt{d^2+6J(P,B)}}{3}\right\}.
\]
Here $J\ge0$ since $2/\sqrt3\le P+B\le2$ and
$PB\le(P+B)^2/4$. The derivative of conditional revenue with
respect to $s$ is $-\lambda_i(z,s)$ on this discounted interval.
For example the bundle area at price $s$ is
$(1-P+h)(1-B+h)-h^2/2$ and the two upper contact
lengths are $1-P+h,1-B+h$. The formula follows from the
utility revenue identity. In particular, a price below $c_i$
within \eqref{eq:bracket42} can be raised to $c_i$ with a
strict gain. This removes awards and cannot violate feasibility.
We may henceforth assume $C\ge c_i$, $S\ge c_j$ in all revenue
comparisons. On these intervals $\lambda_i,\lambda_j$ are
nonnegative and strictly positive in the interiors.

For example, relative to the separate-price revenue, the gain
of a feasible pair of such menus is exactly
\begin{equation}\label{eq:rectangle42}
 \int_{\mathcal E}
  \left[
    {\bf1}_{|v|_1>C(z)}
       \frac{\lambda_i(z,|v|_1)}{P+B-|v|_1}
   +{\bf1}_{|z|_1>S(v)}
       \frac{\lambda_j(v,|z|_1)}{p+D-|z|_1}
  \right]\,dz\,dv .
\end{equation}
Indeed $\int_{C}^{P+B}\lambda_i(z,s)\,ds$ can be distributed
uniformly along each segment $x+y=s$, $x<P$, $y<B$ using $dx$.
This segment has length $P+B-s$ in $x$ since $s\ge\max(P,B)$.
Every point charged this way gives both goods to bidder $i$,
so necessarily $t\le p,r\le D$ up to null sets. This proves
the formula by Fubini, with finite integrals even at the
vanishing denominators. The other term follows by interchange.

\begin{theorem}[Bundle prices at fixed singleton prices]\label{thm:cuts42}
Suppose also $P+B\ge |z|_1$ and $p+D\ge |v|_1$. These are
necessary for any discounted comparison with bundle dominance
at the fixed singleton fields. Set
\[
        C^0(z)=\max(c_i(z),|z|_1),\qquad
        S^0(v)=\max(c_j(v),|v|_1).
\]
These prices maximize revenue among bundle-dominant discounted
menus at the given fields. They maximize among \emph{all}
discounted menus at these fields if and only if the following
inequality and its bidder interchange hold.

For each measurable $a$ with $c_i\le a\le C^0$ define
\[
 b_a(v)=\max\left(S^0(v),\
   \operatorname*{ess\,sup}_{z:\ (z,v)\in\mathcal E,\
            a(z)<|v|_1<C^0(z)}
                       |z|_1\right).
\]
The test is
\begin{equation}\label{eq:cut42}
 \int_D\int_{a(z)}^{C^0(z)}\lambda_i(z,s)\,ds\,dz
       \ \le\
 \int_D\int_{S^0(v)}^{b_a(v)}\lambda_j(v,s)\,ds\,dv .
\end{equation}
It suffices to test $a$ of the form
$\min(C^0,\max(c_i,f))$ for simple functions $f$ with rational
values. No regularity of the price fields is assumed.
\end{theorem}
\begin{proof}
The pair $C^0,S^0$ is feasible by \eqref{eq:conflict42}
and optimal with dominance by the derivative formula.
For the proposed cut $a$, the least raising of the other
bundle price above $S^0$ that restores feasibility is exactly
$b_a$. Indeed the only new conflicts have $a(z)<|v|_1<C^0(z)$
on $\mathcal E$, and then require $S(v)\ge |z|_1$.
Equality at $|v|_1=C^0(z)$ is null by Fubini. Also
$b_a\le p+D$ by the definition of $\mathcal E$ and measurability
follows from section integrals. Thus the difference between the
left and right sides of \eqref{eq:cut42} is the exact revenue gain
of this feasible change.

Conversely take any feasible competitor $C,S$ above the floors
$c_i,c_j$. Its two downward changes are
$a=\min(C,C^0)$ and $a'=\min(S,S^0)$.
Necessarily $\max(S,S^0)\ge b_a$ by \eqref{eq:conflict42},
and the analogous inequality holds for $\max(C,C^0)$.
Consequently the two gains from downward changes are together
bounded by the two losses from upward changes if both directed
tests hold. Equivalently, any strict improvement yields a strict
improvement in at least one direction, leaving the other bidder
only an upward change. Finally approximate $a$ from above by
clipped simple dyadic roundings. The left gains converge by
bounded convergence and the required upward changes are weakly
smaller at every rounding, proving the last assertion.
\end{proof}

In particular at an optimum for the fixed fields, if downward
changes are profitable compared with the bundle-dominant optimum,
only one direction is needed to demonstrate it. This test leaves
the choice of the singleton fields open. At fixed fields the
same maximum value applies when using conditional lotteries over
discounted bundle prices, by the first paragraph of
Section~\ref{sec:free42}, interpreted as an equality of suprema if
needed.

\begin{proposition}[Bundle dominance can lower revenue at fixed singleton prices]\label{prop:fixedfailure42}
There exist fixed singleton fields obeying all four singleton
dominance inequalities, with both products at least $1/3$, for
which imposing bundle dominance strictly reduces optimal revenue
even when only discounted menus are allowed.
\end{proposition}
\begin{proof}
All decimals are exact. Write $e=.00001$, $d_0=.02$.
Use
\[
 \begin{aligned}
 P&=\max(.6,\min(1,t+d_0)),&B&=\max(.6,r),\\
 p&=\max(.6,\min(1,x+e)),&D&=\max(.6,\min(1,y+d_0+e)).
 \end{aligned}
\]
These fields satisfy all the stated conditions and the singleton
inequalities in the feasibility test. Start at $C^0,S^0$.
Use coordinates $(t,s)$ with $s=t+r$, and lower $C^0=s$ to
$s-e$ on the rectangle
\[
        \mathcal R=\{.9<t<1,\ 1.61<s<1.65\}.
\]
Indeed on this rectangle $.61<r<.75$, so $B=r$. If $p<t$
then $x<t-e$, and if $D<r$ then $y<r-d_0-e$.
The two pressure terms in $L_i$ are therefore at most $s-e$.
Also $J(P,B)\ge .25$, $3(P+B)-4>.8$ and
$0\le P+B-(s-e)\le .02001$. Hence $\lambda_i(z,s-e)>0$
and $c_i\le s-e$ as required.

Raise $S^0$ minimally as in Theorem~\ref{thm:cuts42}.
Every needed increase is at most $e$, since $S^0\ge x+y$
and $x+y>s-e$ at a new conflict. In coordinates $(x,s')$
with $s'=x+y$, it is confined to
\[
    \mathcal R'=\{.9-e<x<1,\ 1.61-e<s'<1.65\},
\]
since on $\mathcal E$ one has $y< B=r$.
The derivative of $\lambda$ with respect to the moving bundle
price $u$ is $4-3u$, negative on both affected price ranges.
Consequently the net gain divided by $e$ is at least
\[
    \int_{\mathcal R}\lambda_i((t,s-t),s)\,dt\,ds
        -\int_{\mathcal R'}\lambda_j((x,s'-x),s')\,dx\,ds'.
\]
The coordinate changes have determinant one in absolute value.
On $\mathcal R'$ the second integrand is at most one since
$J(p,D)\le .4$ on $[.6,1]^2$ by its corner values, $3(p+D)-4\le2$ and $p+D-s'\le d_0+2e$.

On the common rectangle, identifying $x=t$, $s'=s$, compare both
integrands with the value of $\lambda$ at prices $t,r$ and
bundle price $s$. At fixed $s$ the partial derivatives of $\lambda$
in the two singleton prices are $3P-2$ and $3B-2$ respectively.
For the first bidder the increase is nonnegative throughout
and at least $.7d_0$ on $.9<t<.98$.
For the second it is at most $e+.32(d_0+e)$, since the moving
second price never exceeds $.75+d_0+e$.
Thus the net gain divided by $e$ is at least
\[
  .04\,[.08\cdot.7d_0-.1(e+.32(d_0+e))]
         -e(.14+e)>0 .
\]
This proves the assertion. The fixed fields are not claimed to be
globally optimal. In particular this example cannot preclude
a revenue-improving change of all three prices at once.
\end{proof}
\subsection{Testing price discrepancies with unequal bundle prices}
\label{sec:unequal42}
\subsubsection{A change supported above the second price}
\label{sec:cut42}
Use discount and bundle dominance at a deterministic optimum
among lotteries. Take a local contact $(a,b)$ satisfying
\eqref{eq:local33} and \eqref{eq:descending33}, with the heights
$U,V$ of Proposition~\ref{prop:exposure33}. Write $d=b-a$.

\begin{theorem}[A change above the second price]\label{thm:cut42}
At any such contact,
\[
                U\le A+d\quad\Longrightarrow\quad
                V>A+1/5000 .
\]
\end{theorem}
\begin{proof}
Suppose $U\le A+d$ and $V\le A+1/5000$. Put $m=1/2$,
$\ell=17/100$. The reverse pure menus on $y<\ell$ are separate
at $q_j(x),m$ almost everywhere for $x$ sufficiently close to
$a$ from below. Indeed Proposition~\ref{prop:moving37} gives
the separate limit and Theorem~\ref{thm:phase37} turns this
into separation. The strip extends to $\ell$ by the upgrade
floor of Corollary~\ref{cor:finwidth33}, since the only
opposing demand is the first singleton throughout the strip
and Proposition~\ref{prop:unique} applies at $q_j(x)<b$.

Fix small $\epsilon>0$. From Proposition~\ref{prop:cap33high},
as $T\uparrow b$,
\[
           C(t,r)\ge a+m-o(1)\quad(t>T)
\]
uniformly up to null sets. On $q_i(T)<x<a$, $0<y<m-\epsilon$
one has, for late $T$,
\begin{equation}\label{eq:low42}
 p=q_j(x),\qquad w=S-p\le H_j(x)-p\le V+o(1),
 \qquad S<p+D\ \Longrightarrow\ D>A.
\end{equation}
Indeed $q_j(x)\ge T$ and no competing bundle can be purchased
at $t>T$ on this rectangle. Thus \eqref{eq:asymallprice}
gives the first identity. If $S>H_j(x)$, a small lottery
$(1,\beta)$ at $p+\beta c$ with $0<c<w$, $p+c>H_j(x)$
excludes the opposing first singleton by the barrier, the second
by $y<m$, and the bundle by the same floor, taking $\beta$
small enough to have $t>b-o(1)$ on all new sales. This contradicts
the lottery test. The bound in terms of $V$ follows by definition
since $q_j(x)\to b$ and $P<x<a$ in the barrier. Strict discount
requires $S\ge H_j(x)$ by \eqref{eq:K29}. Positive length
of strict menus with $D\le A$ at a regular $x$ would imply
$S\ge H_j(x)$ on the pure strip by Proposition~\ref{prop:nocross29},
contrary to the separate pure prices and Proposition~\ref{prop:seplift37}.

Use $J=(T,b)$, $I=(q_i(T),a)$, $g(t)=t-d$, $f(x)=\max(T,x+d)$
and
\[
 E=\{(x,t)\in I\times J:f(x)<t<q_j(x)\}.
\]
As in Theorem~\ref{thm:descending33}, $E$ has positive area
and agrees up to null sets with $q_i(t)<x<g(t)$ on $J$.
At $t\in J$, $r>m-\epsilon$, raise $P$ to at least $g(t)$,
keeping $C$ fixed for $r<A-\epsilon$ and increasing $C$ by
the same amount otherwise.

For $x\in I$ with $e=q_j(x)-f(x)>0$, on $y<m-\epsilon$ use
the following reverse changes.
\begin{itemize}
\item If $S=p+D$, reduce $S$ alone by $e$.
\item At strict discounts with $w>m$ add $(1,\beta)$ at
$p+\beta m$, where $\beta=e/(w-m+e)$. Otherwise do nothing.
\end{itemize}
On $y\ge m-\epsilon$ instead increase $D$ to at least
$\min(A,S-f(x))$ as in Theorem~\ref{thm:descending33}.

A new bundle on the separate branch requires $r>D-e\ge m-e$
and $t>p-e=f(x)$. Strict lottery winners require $r>m$ and
$t>p-e$ by comparison with the two old first-item choices
and zero. Thus $r>m-\epsilon$ on all changes for late $T$.
The new forward first price exceeds $x$ for $t\in J$, and
$P\ge a$ at $t\ge b$. There is no second singleton since
$y<m$, and the forward bundle is excluded by $C\ge a+m-o(1)$.

The increases of $D$ gain weakly and can only add a first
item as part of a bundle replacing a second singleton. These
buyers have $r>D\ge m$, $t>f(x)$ and $t+r>S\ge x+y$,
so no forward conflict is possible. A new forward second award
on a fixed-$C$ rise requires $x>P$, $x+y>C\ge t+r$ and
$y>C-g(t)\ge r+d>m-\epsilon$. No old reverse bundle was
possible. If $D<r<A$ then
$S-D>\max(t,x+d)$, so $q_j(x)\ge S-D$ by \eqref{eq:K29},
forcing $x\in I$, $q_j(x)>f(x)$ by \eqref{eq:descending33}.
The prescribed rise takes $D$ above $r$. Thus the changes are
jointly feasible after the usual repair.

For $(x,t)\in E$ let $v=|\{r:P(t,r)<x\}|$ and
$z=(\min(A,v)-m)_+$. We have $v\le V+o(1)$, and the set
in this definition is an initial interval by monotonicity.
On changed forward rows with $r<A-\epsilon$,
$C-P\le\max(U,r+d)+o(1)$ by the first lottery bound in
the rate calculation of Theorem~\ref{thm:descending33}.
That argument uses only $r<A$, $P<g(t)$ and the two
price schedules, without a lower barrier assumption.
Thus the loss rate on crossing $x$ there is at most
\[
       (3a-2)(A+d)+o(1)\le(3b-2)A+o(1).
\]
Joint rises have rate bounded by five, by the utility identity.
The total loss per $dx\,dt$ is therefore at most
\[
          (3b-2)Az+5/5000+O(\epsilon)+o(1).
\]

On the reverse menus the gain per unit $e$ on a separate row is
\[
  2b-1-(3b-2)w+o(1)
\]
by the discounted derivative in $S$. It is $b/2+o(1)$ on
$y<\ell$, and at least $1/3-1/5000-o(1)$ on the other
separate rows. On a strict row $w\ge\min(A,v)-o(1)$ at
almost every crossing. Indeed if $S-D<t$ then $S-t\ge v$
by the capacity test of Theorem~\ref{thm:balance33}. Otherwise
$w\ge D-(p-t)\ge A-o(1)$ by \eqref{eq:low42}.
For $w>m$ the utility increment from the lottery is
nondecreasing in the first value, vanishes below $T$, and at
first value one is $\beta(r-m)$ for $m<r<w$.
The utility identity therefore gives gain at least
\[
 (3T-2)\beta(w-m)^2/2
   \ \ge\ e(3T-2)(w-m-e)/2 .
\]
In particular every row above $\ell$ and below $m-\epsilon$
gains at least $(3b-2)z/2-o(1)$ per unit $e$, including
$w\le m$. Since $e$ is the length of the section of $E$,
we can integrate this bound over the same pairs. The net
gain per $dx\,dt$ is at least
\[
 \ell b/2-(3b-2)z[A-(m-\ell)/2]-5/5000-O(\epsilon)-o(1).
\]
Here $z\le1/6$ and $A<b\le1$. The first two terms are
at least $1/720$, by substituting $z=1/6$ and then $b=1$.
Choose $\epsilon$ small and then $T$ sufficiently near $b$.
The resulting strict gain contradicts optimality.
\end{proof}

\begin{corollary}[Heights near a descending contact]\label{cor:cut42}
In the setting of Theorem~\ref{thm:twosep37} there exist
$\rho,\eta>0$ such that all the indicated descending contacts
with $|a-a_*|+|d-\Delta|<\rho$ satisfy $U>A+d+\eta$.
\end{corollary}
\begin{proof}
The same rate proof permits $U\le A+d+1/1000$, adding at
most $1/6000$ to the limiting cost since $z\le1/6$.
If the conclusion fails, take contacts approaching
$(a_*,\Delta)$ with $\limsup(U-d)\le A$. They must have
$V>A+1/5000$ eventually by this stronger comparison,
contradicting Lemma~\ref{lem:limit37}.
\end{proof}
\subsubsection{Using the menus above the high second price}
\label{sec:cut42high}
Continue with the notation of Theorem~\ref{thm:cut42}.
\begin{theorem}[Menus above the high second price]\label{thm:cut42high}
If $d\ge3/50$ or the largest discrepancy $\Delta$ over all
orientations satisfies $\Delta\le7/100$, then $V>A+1/5000$
regardless of $U$. Consequently this height bound holds
at all descending contacts sufficiently close to the largest
discrepancy.
\end{theorem}
\begin{proof}
Suppose $V\le A+1/5000$ and repeat the previous proof with
$\ell=17/100$ if $d\ge3/50$, and $\ell=47/250$ otherwise.
The latter choice is permitted when $\Delta\le7/100$ because
\[
 A-\sqrt{2/9+(7/100)^2}>47/250
\]
in the upgrade estimate of Corollary~\ref{cor:finwidth33}.
Only the forward cost bound used the hypothesis on $U$.

Put $H=A+d$, $u=C-P$, and for $m<s\le A$ let
\[
 W(s)=\max\left(H,\lim_{T\uparrow b}
     \operatorname*{ess\,sup}_{T<t<b,\ m<r<s,\ P<g(t)}u\right),
 \qquad M=W(A)-H .
\]
Use zero for a null supremum. Then $H\le W(s)\le\max(H,U)$
by the first lottery bound of Theorem~\ref{thm:descending33}.
For $H<y<W(A)$ put
$c(y)=\inf\{s\in(m,A]:W(s)>y\}$. This is nondecreasing.

There is a useful floor for the reverse lottery comparison.
Fix $H<y_0<W(A)$ and choose $c\in(m,A]$ with $W(c)>y_0$
arbitrarily close to $c(y_0)$. There exists $t_*<b$ such that
\[
 t>t_*,\quad r>c \qquad\Longrightarrow\qquad
              B>y_0,\quad C>a+y_0
\]
almost everywhere. Indeed, take a regular witness at $(t_*,r_*)$
with $r_*<c$, $t_*$ arbitrarily close to $b$, $P<g(t_*)$
and $u>y_0$ by a fixed margin. Thus $P\to a$, $B\ge u>y_0$.
We have $H_i(t_*)>a+y_0$ for late enough witnesses.
Otherwise add the lottery $(1,\beta)$ at $P+\beta v$ with
$v$ midway between $y_0$ and $u$. Its strict winners have
$x>P-\beta$ and $x+y>P+v>H_i(t_*)$, excluding $p<t_*$
for small $\beta$; use $P\ge q_i(t_*)$. A reverse bundle
is excluded by $x+y>t_*+r_*$. Also $D<r_*<A$ would require
$q_j(x)\ge S-D>x+d$ by a fixed margin. This is impossible
for $x>a$ by \eqref{eq:descending33} and for $x<a$ by
$x>a-o(1)$, $q_j(x)\le b$. The lottery is therefore strictly
profitable. Now $B>A$ at the selected witness gives the
second price floor by monotonicity. At later menus with
$C-B<q_i(t_*)$, apply \eqref{eq:K29} to get $C\ge H_i(t_*)$;
otherwise use the second price floor, keeping the fixed
margin at the witness and taking $q_i(t_*)$ close to $a$.
This proves the assertion.

On finitely many disjoint intervals in $(H,W(A))$ apply
this floor with $y_0$ their respective right endpoints.
Take $T$ later than all the $t_*$. For each interval and $x$
with $e>0$, add the reverse option $(1,\beta)$ at $p+\beta c$,
where $\beta=e/(w-c+e)$ and $w=S-p$. Indeed $q_j(x)\le p<b$
by monotonicity and the definition of $U$ since $y_0<U$.
Thus $w\ge x+y-p\ge y-d-o(1)>A$ for late $T$,
uniformly if the intervals stay away from $H$.
No increase of $D$ is needed here since $D\ge w>A$.
New winners have $t>p-e\ge f(x)$, $r>c\ge m$ and are
compatible with the same forward first price rises and
the floors just proved. The gain per unit $e$ on this
interval is at least $(3T-2)(y-d-c-o(1))/2$, by the
utility calculation in Theorem~\ref{thm:cut42}.
Approximating $c(y)$ by right-endpoint step functions,
the additional gain per pair, up to arbitrarily small error,
is at least
\[
 \frac{3b-2}2\int_H^{W(A)}(y-d-c(y))\,dy
   =\frac{3b-2}2\left[\frac{M^2}2+
                  \int_m^A (W(s)-H)\,ds\right].
\]
Here $\{s:W(s)>y\}$ is an upper interval of length
$A-c(y)$. All approximations are made by fixed finite
choices before taking $T\uparrow b$. If $M=0$ there are
no additional changes.

For the forward cost at $m<r<\min(v,A-\epsilon)$, the
integrand is bounded by $(3a-2)W(r)$ up to arbitrarily
small integrated error, uniformly in the upper endpoint.
Indeed use a fixed finite partition with upper-endpoint
values of $W$ and then the definition of $W$ at each of
these endpoints, taking $T$ late. Monotonicity controls
the integrated error. Keep the former bounds on the other
parts. Put $k=3b-2$ and $z=(\min(v,A)-m)_+$ as before.
Since $(3a-2)H\le kA-d$ and $3a-2\le k$, after subtraction
of this cost the net comparison per pair is at least
\[
 \ell b/2-kz[A-(m-\ell)/2]+dz
    +k(M^2/4-zM/2)-5/5000
\]
up to arbitrarily small error. Indeed the cost in excess
of the baseline on $m<r<m+z$ is bounded by
$k\int_m^{m+z}(W-H)$, with at least half recovered by
the new reverse options. Completing the square bounds the
parenthesis below by $-z^2/4$. When $\ell=47/250$ discard
$dz$. When $\ell=17/100$ keep $(3/50)z$.
Both resulting polynomials are concave in $z$ and affine in $b$,
so their minima on $0\le z\le1/6$, $A\le b\le1$ occur
at corners. The smaller minimum is $17/18000$.
Thus finite choices and a sufficiently small $\epsilon$
and sufficiently late $T$ give strict gain.
\end{proof}
\subsubsection{Separate pure menus after a one-sided maximum}
\label{sec:right42}
Assume discount and bundle dominance, and let \eqref{eq:local33}
hold, with $d=b-a>0$. Suppose
\[
                 q_j(x+)-x<d\qquad(x>a).
\]
No left decrease condition is imposed.
\begin{proposition}[Separate pure menus after a one-sided maximum]\label{prop:right42}
The reverse pure menus are separate almost everywhere on a
right neighborhood of $a$.
\end{proposition}
\begin{proof}
Otherwise Theorem~\ref{thm:phase37} and continuity of $q_j$
at $a$ give strict discounts throughout a two-sided neighborhood,
uniformly bounded away from zero up to null sets. Indeed the
revenue advantage there is at least $\gamma$, and compactness
of the price triples excludes zero limiting discount since
separate revenue is at most $S_0$.
The proof of Proposition~\ref{prop:maxgap29} now gives
\[
 V<A,\qquad S\ge b+V-o(1),\quad D\ge V-o(1)
          \quad\text{as }x\to a
\]
in the essential sense. For clarity, the strict pure witnesses
have $S=H_j(x)$, with the barrier nondecreasing near $a$.
Its left limit is $b+V$ as in \eqref{eq:revs33}; uniform
discount and $D\le A$ there give $V<A$.
Proposition~\ref{prop:nocross29} gives the first bound on
all menus, and \eqref{eq:K29} gives the second whenever $D<A$.
For $x>a$ one has $S-D<b\Rightarrow S\ge b+V$ by earlier
barriers. For each fixed small $\delta>0$ we also have
\[
 x\ge a+\delta,\quad D<A\quad\Longrightarrow\quad
     D\ge y-d+\gamma_\delta
\]
for some $\gamma_\delta>0$, by upper semicontinuity, the strict
hypothesis, \eqref{eq:K29} and sum dominance. These are all
the uses of rightmost maximality in Proposition~\ref{prop:maxgap29};
the price rises there require only $x>P$ with $P\to a$.
Hence the forward pure menus cannot have uniform strict
discounts on a left neighborhood of $b$.
Theorem~\ref{thm:phase37} gives forward separation there.

We can now use the tilt of Proposition~\ref{prop:moving37},
case 2, making all $t<b$ eligible. We detail the changes
needed to justify this use. For fixed $s<V$, $t\uparrow b$,
$r<s$, the reverse bounds above give $P=q_i(t)$ as in that
proof. If $C>H_i(t)$, take a lottery cutoff $c'<C-P$ above
$H_i(t)-P$ and above $r+d-\gamma_\delta/2$. This is possible
since $C-P\ge t+r-P\ge r+d-o(1)$. First take $\delta$
small enough to have $D>s$, $S>t+s$ when $|x-a|<\delta$.
Then take $t$ sufficiently late. At $x\ge a+\delta$ the
strict margin excludes $D<r$, and a bundle is excluded by
$S-D<b\Rightarrow S\ge b+V$. The first singleton is excluded
by the barrier near $P$ from below and by $q_i(t)$ above.
This proves $C\le H_i(t)$. Thus \eqref{eq:moving37} holds
with all $t<b$ eligible, and the propagation of $B,C$ and
the definitions of $W,w,c$ in that proof apply unchanged.

Take $a'=a$, $I=(q_i(T),a)$ for any sufficiently late $T$,
and use its reverse lottery and forward rises.
At $r<V-\eta$ a new forward second award requires $x>P$
and $y>C-G(t,r)\ge t+r-a\ge r+d-o(1)$ as $T\uparrow b$
and $h\downarrow0$. Near $a$ use $D>V-\eta$ and elsewhere
use the strict margin at $\delta$ as above, now choosing
$\delta$ for this $\eta$. These exclude reverse singleton
conflicts. No bundle could conflict against the old first sale.
This supplies the other use of the eligible inequality in the
tilt. The cost argument integrating over $I$ and the low
reverse gain therefore give
$(3b-2)w\le(3a-2)W$ for every $0<w<W$, where
$W\ge V+d>0$. This is impossible.
\end{proof}

\begin{theorem}[A height bound after a one-sided maximum]\label{thm:right42}
At such a one-sided maximum, suppose $q_j(x)=b$ on some
interval $(a,a+\delta_0)$. Define
\[
 V_0=\lim_{\rho\downarrow0}\operatorname*{ess\,sup}
        \{r:t>b-\rho,\ P(t,r)<a+\rho\}.
\]
If $d\ge3/50$ or $\Delta\le7/100$, then $V_0>A+1/5000$.
\end{theorem}
\begin{proof}
Suppose otherwise. Repeat Theorems~\ref{thm:cut42}
and~\ref{thm:cut42high} with the following modifications.
Let $T=b-h$ and take $\delta\downarrow0$ with
$h+a-q_i(T)=o(\delta)$, possible by left continuity. Use
\[
  g(t)=t-d+\delta,\quad f(x)=\max(T,x+d-\delta),\quad
  I=(q_i(T),a+\delta),\quad J=(T,b).
\]
The forward changes are the same. On $x\in I$, $y\ge m-\epsilon$
use the increases of $D$ as before wherever $q_j(x)>f(x)$,
subject to the same exception for high lotteries.
Indeed $q_j(x)\le x+d-\delta$ for all $x>a+\delta$,
using the plateau first and the uniform gap above
$a+\delta_0$ by upper semicontinuity. Thus $D<r<A$
on a new forward second award implies $S-D>\max(t,x+d-\delta)$,
exactly the bound needed for that increase.

Use the low reverse cuts and high lotteries only on $a<x<a+\delta$.
On this interval $p\ge b$ and $e=b-f(x)$. The comparison
triangle now has sections $f(x)<t<b$; its area is
$h\delta-h^2/2$. All forward crossings below $a$ have
total volume at most $h(a-q_i(T))=o(h\delta)$ and cost at
most five per unit. The width $v$ on the triangle satisfies
$v\le V_0+o(1)$. The pure reverse menus to the right of $a$
are separate by Proposition~\ref{prop:right42}, including
all $y<\ell$ by the same revenue-gap comparison as in
Theorem~\ref{thm:phase37} since these menus face the identical
restriction. The lower barrier $C\ge a+m-o(1)$ on $t>T$
still holds by Proposition~\ref{prop:cap33high}. Therefore
$p=b$, $S-p\le H_j(x)-b\le V_0+o(1)$ on $y<m-\epsilon$
by the same argument as \eqref{eq:low42}, now using the
definition of $V_0$. If $t\ge b$ in the capacity check for
the new sales, $P\ge a+\delta_0$ almost everywhere by
inversion on the plateau. Thus the entire low comparison holds
with $V_0$ in place of $V$.

For the high comparison use $W$ defined with $P<t-d+\delta$
and $T=b-h$ by taking the limit superior as $h\downarrow0$.
The witnesses and the finite upper sums are still valid for
this limit superior. We do not need its upper bound by $U$,
only $W\le1$. In the proof of the propagated floors,
$x>a$ excludes $q_j(x)>x+d$ and $x<a$ gives $q_j(x)\le b$
as before. On fixed intervals above $H=A+d$, $D>A$ by
\eqref{eq:K29}, since $x>a$ and $q_j(x)=b$. Use the high
lottery only when $w>c$. Its feasibility is unchanged as
$p-e\ge f(x)$ and the floors hold. Now $p$ may exceed $b$,
but $p\le1$ gives $w\ge y-d-(1-b)$. Hence the lower bound
on the high gain remains valid with a loss of at most
$k(1-b)M/2\le k(1-b)/6$ per pair, including cases $w\le c$.
The utility argument on the right face remains valid at $p=1$.
To check positivity of the resulting bound use
$k(1-b)\le1-b$ before the corner test of
Theorem~\ref{thm:cut42high}. At $b=1$ the bound is unchanged.
At $b=A$ the bound is at least
$17/300-5/5000-1/18>0$. This proves the contradiction.
\end{proof}
\subsubsection{The lower endpoint of the reverse width}
\label{sec:equal42}
Assume discount and bundle dominance at a deterministic optimizer
among lotteries. Take the maximum $\Delta$ over all four orientations,
and a maximizing contact $A<a=q_i(b)<b\le1$, $q_j(a+)=b$,
$\Delta=b-a>0$. In the notation of Section~\ref{sec:stairs33}
put $R=d_j(a)-b$. Let $M$ be the common threshold of
Theorem~\ref{thm:unconditional33}. Here $M\ge1/2$ by
Theorem~\ref{thm:min29} and its definition.

\begin{proposition}[The lower end of the reverse width]\label{prop:equal42}
Suppose $q_i(t)=a$ on some left neighborhood of $b$ and
\eqref{eq:strict-witness} holds. If $R\le M_+$, then
$R=M_+>M$. In particular, in all cases, including when
$q_i(t)<a$ on $t<b$ or the strict witnesses are absent,
\[
 V_0:=\lim_{\epsilon\downarrow0}\operatorname*{ess\,sup}
        \{r:t>b-\epsilon,\ P(t,r)<a+\epsilon\}>1/2 .
\]
\end{proposition}
\begin{proof}
In the plateau case $R<M_+$ is impossible by
Corollary~\ref{cor:plateauMaximum33} and maximality over both
orientations. Suppose $R=M_+$ with the strict witnesses.
The equal-width argument of Section~\ref{sec:stairs33} supplies
$G>\Delta$ and $X_*\ge a+G$ such that
\[
 d_j(x)=b+R\quad (a<x<X_*),
\]
and, for every $e>0$, positive area with
\[
    x>X_*-e,\qquad y>b+R+G-X_*-e,\qquad D<R+e .
\]
Here we substituted $a+U=b+R+G$ from that argument.
Theorem~\ref{thm:floor29} and the inverse bound in the proof of
Theorem~\ref{thm:balance33} give $S(x,y)\ge x-\Delta+L$
almost everywhere. Hence $d_j(x)\ge x-\Delta+L$, and passing
to the left limit gives $X_*\le b+R-L+\Delta$. On the
positive-area sets just obtained we therefore have
\[
 y>L+G-\Delta-e,\qquad x+y>b+R+G-2e .
\]
Since $R\ge1/2$ by Proposition~\ref{prop:positive37}, these sets
are uniformly inside the second monopoly demand region for all
sufficiently small $e$, with fixed positive margins. By
Theorem~\ref{thm:unconditional33} in the second physical order
their second price is bounded below by a fixed number strictly
above $M$. Sending $e$ to zero proves $R>M$.

For the other assertion, when $q_i(t)<a$ for all $t<b$,
$V_0\ge V>1/2$ by Proposition~\ref{prop:moving37}.
Otherwise $q_i=a$ on a left neighborhood. We have $R\ge1/2$,
so \eqref{eq:asymallprice} gives $P=a$ there for almost
every $r<1/2$. Thus $V_0\ge1/2$. If equality holds, fix
$0<h<1/4$. For sufficiently small $e>0$ one has
$P\ge a+e$ almost everywhere on
$b-e<t<b,\ 1/2+h<r<1/2+2h$. Choose $e$ so the first
coordinates lie on the plateau. By \eqref{eq:asymallprice}
there is then positive area of reverse menus with
$x>a$, $S-D<b$, $S<b+1/2+2h$.
As $h\downarrow0$ this proves both $R=1/2$ and
\eqref{eq:strict-witness}. Since $M_+\ge1/2$, the first
part yields a contradiction.
\end{proof}
\subsubsection{The full lower strip wherever the first price exceeds the rival value}
\label{sec:flatstrip42}
Assume discount and bundle dominance at an unrestricted deterministic
maximizer. Write $P,B,C$ against $(t,r)$ and $p,D,S$ against $(x,y)$.
Use the order with the latter menu as the one being tested.
For $x>A$ with $b=q_j(x)>x$, denote the pure second price
against $(x,y)$, $0<y<1/12$, by $d(x)$.
Define
\[
 \lambda(x,y)=\max\left\{\frac12,\ 
  \operatorname*{ess\,sup}_{t,r}
  \{r:B(t,r)<y\ \text{or}\
            (C(t,r)-P(t,r)<y,\ C(t,r)<x+y)\}\right\}
\]
with zero for an empty supremum. This function is nondecreasing
in both coordinates. Let $H=H_j(x)$ and $K=K_j(x,H)$ in the
reverse version of Section~\ref{sec:nocross29}.

\begin{proposition}[The lower strip above a high first price]\label{prop:flatstrip42}
Almost everywhere on $x>A$, $q_j(x)>x$, $y<1/2$,
\[
             p=b,\qquad D=\max\{d(x),\lambda(x,y)\},\qquad
             S=\min\{H,b+D\}.
\]
If the pure menu at $x$ is strictly discounted, then
$d(x)=\min(A,H-K)$ and $S=H$. If in addition $d(x)<A$,
the pure menu extends unchanged to almost every $y<1/2$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:positive37}, $p=b$, $S\ge b+1/2>x+y$.
The first pure price is $b$, and the pure second price is at
most $A$ as in Section~\ref{sec:phase37}.
We claim $S\le H$. Otherwise choose
\[
                   \max(H,x+y,b)<b+c<S .
\]
The option $(1,\beta)$ at $b+\beta c$ wins only at
$t>b-\beta$, $t+r>b+c$. This excludes $P<x$ for small
$\beta$ by $H$, and the other competing purchases by
$C\ge t+r>x+y$ and $B\ge1/2>y$.
The strict gain of Section~\ref{sec:lotterytest} is impossible,
also at $b=1$ by the upper-edge argument there.
The margins permit countable rational tests.
A strict discount implies $S\ge H$ by \eqref{eq:K29},
proving the bundle formula.

By discount and capacity $D\ge\lambda(x,y)$, since the set
inside its definition describes all opposing second awards off
ties. Equality holds at $D>A$ by \eqref{eq:asymallprice} in
the second order. Equality also holds at a separate menu,
since changing just its independent second price to
$\lambda(x,y)$ is feasible and improves revenue if the price
changes. These conditional comparisons have measurable
thresholds and permit the usual simultaneous repair.

Suppose first the pure menu is strictly discounted.
Then $S=H$, and \eqref{eq:K29} gives $d(x)=\min(A,H-K)$ on
the pure strip. Proposition~\ref{prop:nocross29} gives $S\ge H$
at almost every second coordinate, so $S=H$ on the entire
rectangle being tested. Here $H-b<d(x)\le A$.
When $D\le A$ we again have $D=\min(A,H-K)$, by
\eqref{eq:K29}. When $D>A$ we have $D=\lambda(x,y)$,
and $D\le H-K$ rules out this case if $d(x)<A$.
These observations also give uniqueness of the pure prices
in this branch.

If the pure menu is separate, its second price is $1/2$
by Theorem~\ref{thm:phase37}. By the pure-strip two-lottery
test of Section~\ref{sec:seplift37}, $H>b+1/2$.
Thus a positive length of strictly discounted menus with
$D\le A$ is impossible at this regular $x$, by
Proposition~\ref{prop:nocross29} and the pure bundle price.
Consequently $D=\lambda(x,y)$ almost everywhere in this case,
as required.
\end{proof}

On any open interval $(a,c)\subset(A,1)$ where $q_j=b$
is constant and $x<b$, one has
\[
 H_j(x)=b+\lim_{\epsilon\downarrow0}
        \operatorname*{ess\,sup}_{t>b-\epsilon,\ P(t,r)<x} r .
\]
Indeed $P<x$ implies $t\le b$ up to null sets, and the
identities follow by squeezing $t+r$ between $b-\epsilon+r$
and $b+r$ on these sets. In particular the barrier is
nondecreasing even on a plateau with no continuity imposed
on the other menu. At almost every point with pure separation,
the separate prices extend to every lower-strip coordinate with
$\lambda<H_j(x)-b$, up to null sets.
\subsubsection{A first-price jump beside a second constant interval}
\label{sec:triangle42}
Assume the setting of Proposition~\ref{prop:equal42}, and
choose $a$ rightmost among maximizers in this orientation. Write
$d=b-a=\Delta$, $m=1/2$. Assume $q_i(t)=a$ immediately to the
left of $b$ and $q_j(x)=b$ immediately to the right of $a$.
In particular there is $\sigma>0$ with $P\ge a+\sigma$ almost
everywhere on $t>b$, by inversion (vacuous if $b=1$). Define
\[
 U=\lim_{\epsilon\downarrow0}
   \operatorname*{ess\,sup}_{x>a-\epsilon,\ p<b} y .
\]
Use $V_0$ of Proposition~\ref{prop:equal42}.
\begin{proposition}[A first-price jump beside a constant interval]\label{prop:triangle42}
Suppose the reverse pure prices are separate on a right
neighborhood of $a$, up to null sets. Then
\[
  U\le A+d\quad\text{or}\quad b\le 5/6+3d/2
       \quad\Longrightarrow\quad V_0>A+1/5000.
\]
\end{proposition}
\begin{proof}
Suppose $V_0\le A+1/5000$. We detail the changes needed to
Theorem~\ref{thm:cut42}, because the crossed price levels now
lie strictly to the right of $a$. For $h>0$ small use
\[
 g(t)=t-d+h,\qquad f(x)=x+d-h,\qquad
 E_h=\{b-h<t<b,\ a<x<g(t)\}.
\]
For $b-h<t<b$ we have $P\ge a$. For $a<x<a+h$ the
reverse price is $b$ throughout $y<m$ up to null sets.
By Proposition~\ref{prop:flatstrip42}, there
\[
       w=S-p\le H_j(x)-b\le V_0+o(1),
 \qquad S<p+D\ \Longrightarrow\ D>A .
\]
The uniform bound uses the end formula of Section~\ref{sec:flatstrip42}
and the nested sets defining $V_0$ (for $t>b$ one also
has $P\ge a+\sigma$). The implication for strict menus
follows from the proof of that proposition. The reverse prices
remain separate at $b,m$ throughout $y<\ell=17/100$ by
Corollary~\ref{cor:finwidth33}, since the opposing buyer
cannot get the second good and $\lambda=m$ there.

Use the changes of Theorem~\ref{thm:cut42} on $b-h<t<b$
and $a<x<a+h$ respectively, with $e=b-f(x)$, taking
$h<\epsilon$ and $h<d/4$. Thus raise $P$ to at least $g(t)$
on $r>m-\epsilon$, at fixed $C$ below $A-\epsilon$ and with
the same rise of $C$ above. On $y<m-\epsilon$ cut $S$ by
$e$ at separate menus, and at strict menus with $w>m$ add
$(1,\beta)$ at $p+\beta m$, $\beta=e/(w-m+e)$.
On $y\ge m-\epsilon$ raise $D$ to at least $\min(A,S-f(x))$.
The fixed-$C$ rises stay below $C$ by sum dominance.
A new sale on the low reverse rows has $t>f(x)$ and
$r>m-\epsilon$. A competing first singleton is excluded
by $P_{\rm new}\ge g(t)>x$ for $t<b$ and by $P\ge a+\sigma$
for $t>b$. The second singleton is excluded by $y<m$,
and the bundle by $t+r>b-h+m-\epsilon>x+y$ for $2h<d$.
The reverse rises only add first goods at $t>f(x)$,
$r\ge m$, $t+r>S\ge x+y$, so are safe as well.

For a new forward second purchase on a fixed-$C$ change one has
$x>P\ge a$, $x+y>C$ and $y>C-g(t)\ge r+d-h>m-\epsilon$.
If $D<r<A$, then
\[
 q_j(x)\ge S-D>\max(t,x+d-h)
\]
by \eqref{eq:K29}. This requires $a<x<a+h$.
Indeed $q_j=b$ on a fixed right interval at $a$, and outside
that interval on the right there is a uniform gap from the
maximum discrepancy by upper semicontinuity and rightmost
maximality. Thus the prescribed rise of $D$ takes it above
$r$. These are all possible new conflicts as in
Theorem~\ref{thm:cut42}; apply the usual repair.

At $(x,t)\in E_h$ let $v=|\{r:P(t,r)<x\}|$,
$z=(\min(A,v)-m)_+$. The set measured is an initial interval
and $v\le V_0+o(1)$ uniformly, by definition. On changing
forward menus with $r<A-\epsilon$,
\[
                     C-P\le\max(U,r+d)+o(1) .
\]
Indeed with any fixed excess the lottery $(1,\beta)$ at
$P+\beta c$ with $c$ strictly between these bounds and $C-P$
excludes $p<t$ by $x>P-\beta\ge a-\beta$, $y>c>U$
by a fixed margin. It excludes the bundle by
$x+y>P+c>t+r$ and the second singleton by
$D\ge y-d>r$. This is a strict improvement for small $\beta$.
Consequently the fixed-$C$ cost rate is at most
$(3b-2)A+o(1)$ when $U\le A+d$, and always at most
$3a-2+o(1)$ by $C-P\le1$.

All rate comparisons on the reverse side of
Theorem~\ref{thm:cut42} apply unchanged with $T=b-h$,
including $w\ge\min(A,v)-o(1)$ on the strict branch, since
$D>A$ there. The crossed region has area $h^2/2$, with
section length $e$ at $x$. Thus if $U\le A+d$ the same
strict net gain follows. Otherwise for $b\le5/6+3d/2$
the net gain per pair is at least
\[
 \ell b/2-
 \big[3a-2-(3b-2)(m-\ell)/2\big]z-5/5000
       -O(\epsilon)-o(1).
\]
Before the error terms this is at least $1/4000$: it suffices
to check $z=0$ and $z=1/6$, using $a=b-d$ and the displayed
bound on $b$ at the latter endpoint. Taking $\epsilon$ small
and then $h$ sufficiently small proves the contradiction.
\end{proof}

\begin{corollary}[Double plateaus with reverse separation]\label{cor:trianglehigh42}
Under the same double plateau and reverse separation assumptions
one always has $V_0>A+1/5000$, without the comparisons on
$U$ and $b$.
\end{corollary}
\begin{proof}
Suppose otherwise. Use the triangle of
Proposition~\ref{prop:triangle42}, adding the high lotteries of
Theorem~\ref{thm:cut42high}. Here we set $H=A+d$ and let
$W(s)$ be the maximum of $H$ and the limit superior as
$h\downarrow0$ of the essential supremum of $C-P$ on
$b-h<t<b,\ m<r<s,\ P<t-d+h$. Put $W(m)=H$.
The proof there of the propagated bounds $B>y_0$,
$C>a+y_0$ at $t>t_*$, $r>c$ carries over for every
$H<y_0<W(c)$: witnesses have $P\to a$, $q_i(t)=a$
and $C-P>y_0$ by a fixed margin. The lottery excluding
$D<r$ uses $D\ge y-d$, and $x+y>t+r$ follows from
$P\ge a$, $y_0>A+d$. Use a countable selection of regular
witnesses and rational strict margins. The upper sums in the
cost estimate work with the same limit superior by using
finitely many endpoints before shrinking $h$.

On the finitely many trial intervals in $H<y<W(A)$,
$a<x<a+h$, we have $D>A$ by $D\ge y-d$.
Thus no increase of $D$ was required there. Add the high
lottery only if $w=S-p>c$, at the onset $c$ for the
respective interval in Theorem~\ref{thm:cut42high}.
The same capacity proof works since $p\ge b$ gives
$p-e\ge f(x)$, and above $b$ we have $P\ge a+\sigma$.
As in Section~\ref{sec:right42}, $p\le1$ gives
$w\ge y-d-(1-b)$, so the extra loss compared with the gain
estimate of Theorem~\ref{thm:cut42high} is at most
$(3b-2)(1-b)/6$ per pair. This includes omitted menus
with $w\le c$. Here $d=\Delta$, so the two ranges of that
theorem exhaust the possibilities for the low strip length.
The same corner check applies after subtracting $(1-b)/6$
instead. At $b=1$ the bound is unchanged, and at $b=A$
the remaining bound before vanishing errors is at least
$17/300-5/5000-1/18>0$. This yields the desired contradiction.
\end{proof}

\begin{corollary}[The two cases at a double plateau]\label{cor:missingflat42}
Under the double plateau and maximality assumptions of
Section~\ref{sec:triangle42}, the only possibilities are
\[
 \tfrac12<V_0<g(b)
 \quad\text{or}\quad
 V_0>A+1/5000 ,
 \qquad
 g(b)=\frac12+\frac{1}{6+6\sqrt{2/(3b)}} .
\]
In the first case the reverse pure menus are strictly discounted
almost everywhere immediately to the right of $a$. In the second
they are separate there.
\end{corollary}
\begin{proof}
For $x\in(a,a+\sigma)$ in the plateau put
\[
 v_x=\lim_{\epsilon\downarrow0}
       \operatorname*{ess\,sup}_{t>b-\epsilon,\ P(t,r)<x}r .
\]
It is nondecreasing and tends to $V_0$ as $x\downarrow a$
by the nested definitions (the two infima over widths commute).
The pure first prohibition $\{(t,r):P(t,r)<x\}$ contains
$(0,b)\times(0,v_x)$ up to area zero, by monotonicity of
$\max(A,P)$ and $x>A$. Separate prices $b,1/2$ are feasible,
since $q_j(x)=b$ and the only pure prohibition concerns the first
item. If $v_x\ge g(b)$ the sharp rectangle argument of
Section~\ref{sec:wider} (the paragraph preceding that subsection)
gives separate pricing uniquely on the pure strip.
If $v_x<g(b)$ separate pricing fails the test in
Lemma~\ref{lem:wide}. Conditional uniqueness or strict improvements
here apply at almost every regular $x$ by the same pure-strip
comparisons as in Theorem~\ref{thm:phase37}. Thus $V_0\ge g(b)$
implies separation on a right neighborhood and
Corollary~\ref{cor:trianglehigh42} applies. If $V_0<g(b)$, take
a sufficiently short right neighborhood instead and use
Proposition~\ref{prop:equal42}.
\end{proof}
\subsubsection{What must block a cut of the two prices on a strict step}
\label{sec:obstruction42}
Use the double plateau of Section~\ref{sec:triangle42}
in the case $1/2<R=V_0<g(b)$. In this subsection use
$\lambda(x,y)$ and $d(x)$ from Section~\ref{sec:flatstrip42}.
Define the nondecreasing function
$\lambda_+(y)=\lim_{x\downarrow a}\lambda(x,y)$.
\begin{proposition}[What blocks a cut on a strict step]\label{prop:obstruction42}
The limit $d_*=\operatorname*{ess\,lim}_{x\downarrow a}d(x)$
exists, and $z=d_*-R$ is strictly positive.
If $b-z>q_j(a-)$, then
\[
 \left|\{0<y<1/2:\lambda_+(y)<d_*\}\right|
 \ \le\ \frac{2a-5/6}{3b-3z/2+(2R-1)/z}<\frac{14}{33}.
\]
If also $d_*<A$, then $\lambda_+(y)=d_*$
on $14/33<y<1/2$. Thus a strict step with interior limiting
upgrade and limiting second price below $A$ is impossible if
$\lambda_+$ has no constant interval at that price.
\end{proposition}
\begin{proof}
The reverse pure menus immediately to the right of $a$
are strictly discounted by Corollary~\ref{cor:missingflat42}.
Their bundle price $H_j(x)$ tends to $b+R$ from the right by
the heights $v_x$ in its proof. Their revenue has a limit by
the monotonicity in Section~\ref{sec:phase37}. At limiting
first and bundle prices $b,b+R$, revenue is strictly increasing
in the second price on $[R,A]$, by the derivative
$(b+R-D)(2-3D)$ and continuity. Thus all limiting pure
second prices agree. The uniform revenue gap in
Theorem~\ref{thm:phase37} prevents a separate limit,
giving $z>0$.

Assume $k_*=b-z>q_j(a-)$. Then $q_j(a-)\ge A$ by
Theorem~\ref{thm:reserve33}, and $q_i(t)=a$ throughout
$(q_j(a-),b]$ by inversion and left continuity.
Fix $0<w<1/2$ with $\lambda_+(w)<d_*$.
For $h>0$ small choose $0<e<h^2$ so that on $a<x<a+e$
both $|d(x)-d_*|<h^2$ and
$|H_j(x)-(b+R)|<h^2$ hold almost everywhere, and
$\lambda(x,w)<d_*-2h$.
By Proposition~\ref{prop:flatstrip42} throughout this interval
and $0<y<w$ the reverse prices are $b,d(x),H_j(x)$ up to
null sets. Lower the second and bundle prices together by $h$
on this rectangle.

Every additional second award requires $r>d(x)-h$ if a
second singleton and thus avoids any competing second award
by the definition of $\lambda$. For a new bundle, one has
$t+r>H_j(x)-h>x+y$ since $x<a+e$, $y<1/2$, $b>a$
and $R>1/2$. A competing bundle and second singleton are
therefore impossible by sum dominance and $B\ge1/2$.
Any additional first award must be part of a bundle with
\[
 k_*-2h^2<t<b,\qquad b+R-h-h^2<t+r<b+R+h^2 ,
\]
since the first upgrade is unchanged and $t>b$ already
sufficed for the first award. On this indicated band
raise the forward price $P$ to $\max(P,a+e)$ and increase
$C$ by the same increment. For small $h$, $P\ge a$
there by the first-price plateau. The increases only remove
awards and exclude a forward first singleton at all new reverse
first sales. This verifies capacity up to null sets.

The band has area at most $(z+2h^2)(h+2h^2)$.
The forward cost per unit increase is at most
$2(a+e)-1+1/6$ by the joint derivative
\[
   2P-1+\tfrac32[(B-A)^2-(C-P-A)^2],
\]
using $1/2\le B\le1$. On the reverse side the gain per unit
decrease tends uniformly up to null sets to
$2d_*-1-3z^2/2+(3b-2)z$ by the discounted price derivatives.
This formula also holds at $b=1$ by differentiating on the
fixed first-price face, or by taking the continuous limit of
the integrated derivative with $b\uparrow1$.
Divide by $eh$ and let $h\downarrow0$ to obtain
\[
 w\big[(2R-1)+3bz-3z^2/2\big]
       \le (2a-5/6)z.
\]
Since $\lambda_+$ is nondecreasing, taking the supremum of
such $w$ proves the first bound, with the empty case automatic.
The second uses $0<z<1/6$, $a<b$, and
$(2b-5/6)/(3b-1/4)\le14/33$ for $A<b\le1$.

If $d_*<A$, the pure prices extend unchanged throughout $y<1/2$
for almost every $x$ sufficiently close to $a$ from above by
Proposition~\ref{prop:flatstrip42}. Thus $\lambda_+(y)\le d_*$
there, using monotonicity and the limit of $d(x)$.
The bound just proved gives equality on the stated interval.
\end{proof}

\begin{corollary}[Upgrades on a strict step]\label{cor:obstruction42}
With the same strict branch, if $d_*<A$, then
\[
             C(t,r)-P(t,r)\ge1/2
   \qquad\text{a.e. on }r>d_*,\quad P(t,r)\le a .
\]
In particular this holds on $r>d_*$ throughout the pure strip
$0<t<1/12$ for the other physical order.
This conclusion does not require $b-z>q_j(a-)$.
\end{corollary}
\begin{proof}
Near $a$ from above the reverse menu has $D=d(x)$ for
almost every $0<y<1/2$, by Proposition~\ref{prop:flatstrip42}.
At a regular $(t,r)$ with $r>d_*$ and $P\le a$,
one has $r>D$ on such rectangles sufficiently close to $a$,
so the reverse buyer gets the second item. If $C-P<1/2$,
the forward buyer gets the bundle on $x>a$, $C-P<y<1/2$
since $x>P$, contradicting capacity. On the pure strip
the second singleton in the switched order is at most $A$,
by Section~\ref{sec:purestrip} and the upgrade bound.
\end{proof}
\subsubsection{Sharing the second good to raise a terminal barrier}
\label{sec:coupled42}
Keep both separate tails and the hypotheses and notation of
Proposition~\ref{prop:terminal37}. Write $q(t)=q_i(t)$,
$Q(x)=q_j(x)$ and $\ell(t)=H_i(t)-q(t)$.
Recall that $q$ and $Q$ are continuous inverse functions on
$(A,1)$ and tend to one at one. Put $\lambda_*=\lambda(1/2-)$.
\begin{theorem}[Sharing the second good at a terminal barrier]\label{thm:coupled42}
Suppose at least one of the following holds.
\begin{enumerate}
\item $\lambda_*\le A$.
\item $Q$ is $3$-Lipschitz on a final interval.
\item $\lim_{x\uparrow1}(1-Q(x))/(1-x)$ exists and lies in $(0,3]$.
\end{enumerate}
Then $\ell(t)>A$ on a positive length in every final interval.
In particular, if the two schedules have finite strictly positive
endpoint slopes, this conclusion holds in at least one direction.
\end{theorem}
\begin{proof}
Suppose $\ell\le A$ almost everywhere sufficiently near one.
On the indicated pure tails the common upgrade floor is $L$ in
the following sense: $S-p\ge L$ almost everywhere on the entire
reverse square. Indeed a violation forces a plateau of the
truncated first schedule on the interval $(S-L,p)$, by
Proposition~\ref{prop:jump33}. Since $S\ge b_*=A+L$ this
interval is in the strictly increasing range. Thus $\lambda(r)=1/2$
for $r<L$. Use the formula of Proposition~\ref{prop:terminal37}
on the entire terminal rectangle $T<t<1$, $0<r<1/2$,
choosing $T$ sufficiently close to one. Also $S\ge Q(x)+1/2$
and $p\ge Q(x)$ for $x$ near one. Changes below are made
up to null sets and followed by the simultaneous repair.

\paragraph{When the second price stays below or at $A$.}
Suppose $\lambda_*\le A$. All these forward menus are separate.
For $0<\eta<1/2-L$ cut just the bundle price by $\delta>0$
on $T<t<1$, $0<r<1/2-\eta$. The gain per unit cut tends to
$2q(t)-1-(3q(t)-2)\lambda(r)$ by the discounted derivative.
This is at least $1/3$ and equals $q(t)/2$ on $r<L$.
For all small $\delta$ any new second award is safe. Indeed it
requires $x>q(t)-\delta$ so the reverse bundle is excluded by
$S\ge Q(x)+1/2$, uniform continuity and the margin $\eta$.
The reverse second singleton is impossible as well.

A new first award requires $x>q(t)-\delta$, $y>1/2$.
For $x>q(T)-\delta$, $y>1/2$ increase $p,S$ jointly by
\[
 h=\big(Q(\min(1,x+\delta))-p\big)_+ ,
\]
using $Q(1)=1$. Include the companion rows of
Proposition~\ref{prop:cap33high}. They only remove allocations
and suppress any purchase on the region just described where
$t<p+h$: there $r<1/2-\eta\le S-p$ for sufficiently small
$\delta$ if $h>0$, and the extra rows cannot win below the
raised first threshold. At unchanged menus the first singleton
is already excluded by $p\ge t$. The cost is at most
$(17/16+3\sup h)\int h$ by the same proposition, with
$\sup h=o(1)$ in the essential sense.

By Fubini, $h$ counts intermediate levels $t$ with
$p<t<Q(\min(1,x+\delta))$. They satisfy $q(t)-\delta<x<q(t)$
and $t>Q(q(T)-\delta)$. For fixed $t$, in this shrinking
strip with $p<t$ one has $y\le\ell(t)+o(1)$ up to null sets
by the definition of $H_i$. Thus bounded convergence in its
upper-limit form gives
\[
 \limsup_{\delta\downarrow0}\frac{1}{\delta}\int h
 \le \int_T^1(\ell(t)-1/2)_+\,dt\le(1-T)/6 .
\]
The cost per unit and per unit length is therefore at most
$17/96$. Sending $\eta\downarrow0$, the gain per unit and
per unit length is at least
$1/6+L(q(T)/2-1/3)>17/96$ for $T$ close enough to one.
This rules out the first case.

\paragraph{When $\lambda_*>A$.}
Choose $b>A$ such that $\lambda(r)>b$ on a positive length
below $1/2$. For these $r$ the terminal menus have
$C=H_i(t)\le q(t)+A$ and $C-B\le q(t)+A-b$.
Thus
\begin{equation}\label{eq:topcap42}
 x>1+A-b,\quad x+y>1+A\quad\Longrightarrow\quad p(x,y)=1
 \quad\text{almost everywhere}.
\end{equation}
Indeed the forward bidder receives the first item at a positive
area of such menus with $t$ arbitrarily near one, forcing $p\ge t$
by capacity. Fix $r_b<1/2$ with $\lambda(r)>b$ on $r_b<r<1/2$.
Then $B\ge b$ for almost all $t>T$, $r>r_b$
by monotonicity of $\max(A,B)$.

For $B\le A$ let
$\phi_B(y)=\min((y-B)_+,A-B)$ and set $a= q(T)$.
For $t>T$, $r<1/2$ and $\lambda(r)\le A$ the original menu is
separate with $B=\lambda(r)$. Replace the utility there by
\[
 \max\{(y-B)_+-\delta(1-r)\phi_B(y),\
           x-q(t)+(y-B)_+\}.
\]
Both branches are valid convex menu utilities with slopes in
the unit square. The only change to the second allocation
is a decrease of $\delta(1-r)$ for $B<y<A$ where the first
branch wins. A new first award requires
$x>q(t)-\delta(1-r)\phi_B(y)$ and $y>B$.
The conditional revenue gain divided by $\delta$ is at least
\[
 (1-r)q(t)\left[3\int_0^1\phi_B(y)\,dy-\phi_B(1)\right]-O(\delta)
 =\tfrac32(1-r)q(t)(A-B)^2-O(\delta).
\]
Indeed the utility deficit divided by $\delta$ on $x<q(t)$
is $(1-r)\phi_B(y)$ except within $\delta/6$ of $q(t)$.
The right edge contributes zero and the top deficit is bounded
by this same formula on $x<q(t)$. In particular the total
gain is at least
\begin{equation}\label{eq:gain42}
 \delta(1-T)\left[q(T)(L-L^2/2)/24-O(\delta)\right],
\end{equation}
using just $0<r<L$ in the nonnegative main term.

For $a<x<1$, $1/2<y<A$ choose $k_\delta(x)\in[0,3]$
and $e_\delta\ge0$ so that for all $0\le z\le\delta/6$
\[
 Q(\min(1,x+z))\le Q(x)+k_\delta(x)z+e_\delta.
\]
Write $m=\delta k_\delta(x)(y-1/2)\le\delta/2$.
Keep empty, the second singleton and the bundle fixed.
Replace the first singleton by the single lottery with utility
\[
                  t-p-e_\delta-m(1-r).
\]
It only lowers that branch. Any strict winner has $t>p\ge Q(x)>T$
and originally won only the first item. This lottery gives the
reverse bidder $m$ of the second item. The forward bidder could
not have bought a bundle against that old first sale. If the
forward menu was not changed, then $B>A$ by the terminal formula
and the preceding monotonicity, so $y<A$ precludes a second
singleton. At a changed menu with $y>B$, the forward first
award is impossible: it would require
\[
 t<Q(\min(1,x+\delta(1-r)\phi_B(y)))
 \le p+e_\delta+m(1-r).
\]
Thus the forward bidder receives at most $1-\delta(1-r)$ of
the second item, leaving room for $m$. At $y<B$ it takes no
second singleton. A switch from the old first singleton to a
full reverse bundle requires $r>S-p-e_\delta-m>r_b$ for
sufficiently small parameters. Here $S-p\ge1/2$ by
Proposition~\ref{prop:terminal37}, since $p>T$.
Thus $B>b$ or $B=b$ on such a switch, and there is no
new conflict because $y<A$ and the old reverse first award
already excluded a forward bundle. An old first singleton
cannot switch to a second singleton since it required
$r\le S-p\le D$. This checks all changes on the rectangle.

On $a-\delta/6<x<a$ and $y>1/2$, and also on $x>a$ and
$y>A$, use instead the ordinary joint increase of $p,S$ by
$(Q(\min(1,x+\delta/6))-p)_+$. It only removes awards.
Every new forward first award replaces a second singleton
at $y>B$, so that an old reverse bundle was impossible.
The increase excludes the reverse first singleton by the
inverse relation. No other region requires compensation.

The reverse lottery costs at most $e_\delta+m/2+e_\delta$ by
the revenue identity: its utility deficit on the right edge is
bounded by $e_\delta+m(1-r)$, on the top edge by $e_\delta$,
and the area contribution can be dropped for this upper bound.
After integration this costs at most
\[
              2e_\delta(1-a)+\frac{\delta}{144}
                               \int_a^1 k_\delta(x)\,dx .
\]
The joint increases on the lower strip cost
$O(\delta[Q(a+\delta/6)-Q(a-\delta/6)])$.
On $x>a,\ y>A$ they can cost only on $y-A<1-x$ by
\eqref{eq:topcap42}; their total cost is
$O((1-a)\delta(1-T))$, by integrating the increments of
the nondecreasing $Q$ over $x>a$ with $Q$ extended by one.

If $Q$ is $3$-Lipschitz near one, take $e_\delta=0$ and
$k_\delta(x)$ the supremum of the positive right secant slopes
through distances at most $\delta/6$, using the constant
extension. Then $\int_a^1 k_\delta\to1-T$ by differentiation,
absolute continuity and dominated convergence. Divide by
$\delta(1-T)$ and first take $\delta\downarrow0$ at fixed $T$,
then $T\uparrow1$. If instead $Q$ has endpoint slope
$k\in(0,3]$, take $k_\delta(x)=k$, $\delta=\rho(1-a)$ with
fixed small $\rho>0$, $e_\delta=o(1-a)$ by the endpoint
expansion. Divide as before, let $a\uparrow1$, then
$\rho\downarrow0$. The lower strip cost after division is
$O(\rho)+o(1)$ since $1-T\sim k(1-a)$.
In either case optimality forces
\[
                  (L-L^2/2)/24\le1/144 ,
\]
contradicting $L-L^2/2>1/6$. This proves the theorem.
\end{proof}
\subsection{Joint changes under high singleton price comparisons}\label{sec:highsingle42}
\subsubsection{The reverse bundle price above the pure strip}
\label{sec:crossprice42}
Keep only the high singleton comparisons of
Theorem~\ref{thm:nosum29} at a deterministic maximizer among
lotteries. Use the schedules of Section~\ref{sec:compose33}.
For reverse prices $(p,D,S)$ at $(x,y)$ define
\[
 R_i(t,y)=\operatorname*{ess\,sup}
     \{r:(a,r)\in[0,1]^2,\ a>t,\ B_i(a,r)<y\}.
\]
The measure here is area in $(a,r)$, with empty supremum zero.
This function is nonincreasing in $t$ and nondecreasing in $y$.
It is at most $L$ for $y<M$, since $a>t>A$, $r>L$
put $(a,r)$ in the second monopoly demand set. It is zero
for $y<m$ by the global singleton floor.

\begin{proposition}[The reverse bundle price above the pure strip]\label{prop:crossprice42}
For almost every reverse report with $A<p<1$ one has
\[
 S-p\ge\max\{h_j(p-)-p, R_i(p,y)\}.
\]
If also $h_j(p+)<p+1/2$ and $x+y<h_i(z)$ for every $p<z<1$,
then
\[
 S-p\le\max\{h_j(p+)-p,R_i(p-,y)\}.
\]
There is no restriction to $y<1/2$.
\end{proposition}
\begin{proof}
Use Proposition~\ref{prop:barrier33} and the fact that for
$a>p$, $r>S-p$ the discounted reverse menu awards both items.
This precludes an opposing positive second option, proving
the lower bound.

For a violation choose $v$ strictly between the proposed upper
bound and $S-p$. Add $(1,\beta)$ at $p+\beta v$ with
$\beta>0$ small. Every strict winner has $r>v$, $a>p-\beta$.
Choose $v'<\min(v,1/2)$ above $h_j(p+)-p$, and then choose
$e>0$ so small that $h_j(p+2e)<p+v'-2e$.
On $a>p-e$, $v'<r<\min(v,1/2)$ the formula
\eqref{eq:composeP33} gives $P_i(a,r)\ge p+2e$.
By Lemma~\ref{lem:highpremium33} this extends to larger $r$.
Thus $C_i(a,r)\ge h_i(p+e)>x+y$ almost everywhere there.
The opposing first price exceeds $x$, since $p\ge x$.
The definition of $R_i(p-,y)$ excludes an opposing second
singleton for all sufficiently small $\beta$ almost everywhere
on the new winning set. The lottery gives a strict gain by
Section~\ref{sec:lotterytest}. These tests can use rational
$v,\beta$ on regular sections.
\end{proof}

\begin{corollary}[Points of increase of a schedule]\label{cor:diagonal42}
Let $s=x+y$, $t=\pi_i(s)\in(A,1)$. Suppose $h_i(t)=s$,
$t$ is a point of increase of $h_i$ in the sense that
$h_i(a)<h_i(t)<h_i(b)$ for all $A<a<t<b<1$,
and $h_i(t)<t+1/2$, $h_j(t)<t+1/2$ at common continuity
points. Put
\[
 b_-(t)=\lim_{\epsilon\downarrow0}
   \operatorname*{ess\,sup}_{t-\epsilon<a<t} b_i(a).
\]
For almost every such report with $s-t<y<b_-(t)$,
\[
             p=t,\qquad S=\max(h_j(t),t+R_i(t,y)).
\]
In particular $S=h_j(t)$ for $s-t<y<\min(M,b_-(t))$.
\end{corollary}
\begin{proof}
Since $x<t$ the first-price upper bound of
Theorem~\ref{thm:compose33} gives $p\le t$.
There are regular $a\uparrow t$ with $a>x$, $b_i(a)>y$,
$c_i(a)=h_i(a)<s$. The strict inequalities ensure that
the forward pure buyer gets the bundle, so $p\ge a$.
The comparisons hold for almost every reverse report by
Fubini, since in every left neighborhood a positive length
of $a$ works. Apply Proposition~\ref{prop:crossprice42}.
For each fixed $y$ only countably many $t$ can have a
jump of $R_i(\cdot,y)$, hence only countably many sums $s$
in this statement. The change of variables $(x,y)\mapsto(s,y)$
finishes the proof.
\end{proof}

\subsubsection{A price change in the opposite direction on a growing pure schedule}
\label{sec:down42}
Keep only the high singleton comparisons of
Theorem~\ref{thm:nosum29} at a deterministic maximizer among
lotteries. Use the two schedules of Section~\ref{sec:compose33}.
Write $m$ for the global singleton floor and $M$ for the common
threshold of Theorem~\ref{thm:commonlow29}. We may use $m\le M$, since $M$ is either $A$ or an essential infimum of singleton prices. Only countably many distinct heights of a nondecreasing
schedule can fail the point of increase condition above.

\begin{lemma}[Reverse upgrades at a point of increase]\label{lem:extended42}
At a common continuity point $t$ of the schedules write
$l=h_i(t)-t<1/2$ and $d=h_j(t)-t<1/2$.
Suppose $t$ is a point of increase of $h_i$.
For reverse menus $(p,D,S)$ at $(x,y)$ with $y<M$, $p\to t$,
$x+y\to t+l$ and $x<t-\epsilon$ for some fixed $\epsilon>0$,
one has $S-p\to d$, up to a fixed null set of reports.
\end{lemma}
\begin{proof}
The lower bound follows from Proposition~\ref{prop:barrier33}.
Otherwise fix $d<v<1/2$ such that $S-p>v$ with a fixed margin
along a sequence of regular reports. In the reverse menu
add $(1,\beta)$ at $p+\beta v$, with $\beta>0$ small.
Every winner has values $(a,r)$ satisfying $r>v$, $a>p-\beta$.
For all such $a,r$ with $a$ sufficiently close to $t$ from
below or higher, the opposing first price satisfies
$P_i(a,r)>t+e$ a.e. for some $e>0$.
Indeed take $v'<v$ with $v'>d$ and choose $e>0$ so small
that $h_j(t+2e)<t+v'-2e$, using continuity.
On $r\in(v',v)$, $a>t-e$, the formula
\eqref{eq:composeP33} gives the bound, which extends to larger
$r$ by Lemma~\ref{lem:highpremium33}. Hence the opposing bundle
price is at least $h_i(t+e)>t+l$ by the barrier at the first
price. The opposing second price is at least $M$ since $a>A$,
$r>L$ put the opponent in the corresponding monopoly demand set.
Thus every strict lottery winner faces no opposing purchase
for late reports and sufficiently small $\beta$. The lottery
gives a strict gain by Section~\ref{sec:lotterytest}, a
contradiction. The tests can use rational $v,\beta$ and fixed
regular sections. All bounds from a.e. comparisons with the
opposing menu may also use rational strict margins.
\end{proof}

\begin{theorem}[A price change on a growing schedule]\label{thm:down42}
At almost every $t$ as in Lemma~\ref{lem:extended42} where
the pure second price $b_i(t)=A$, put
\begin{align*}
 c&=3t-2,\qquad H=2t-1+\tfrac32[\min(1,t+l-L)-A]^2,\\
 J&=2t-1+\tfrac32\left[
    \max\{1/6,\min(1,t+d-L)-A\}^2-(A-d)^2\right].
\end{align*}
Then
\begin{align*}
 L\left[c(A-l)+\tfrac32\big((A-L)^2-(A-l)^2\big)\right]
 \ \le\ c d(m-l)+J(M-m)+H(A-M).
\end{align*}
When $d=L$ this implies
\[
 \tfrac32 L(l-L)(2A-l-L)
 \le (J-cL)(M-m)+(H-cL)(A-M).
\]
These are necessary conditions for an asymmetric separation of
the schedules, with no condition on the premium outside the
tested reports. If $d>L$, the first inequality holds with
$m$ replaced by $M$ on its right side.
\end{theorem}
\begin{proof}
Let $G$ denote the set of regular $t$ in the assertion.
Restrict to a compact $K\subset G$ whose points are all
left density points of $G$. Such compact sets exhaust $G$
up to null sets. The pure prices at $t\in K$ are
$(t,A,h_i(t))$ by strict nonclipping.
Fix $0<\eta<L$. On $t\in K$, $r<L-\eta$, reduce the second and bundle prices by
$\delta>0$ together. This preserves the first upgrade
$k(t)=h_i(t)-A$. New second awards are safe against the old
reverse menu. A new first award requires
\[
        k(t)<x<t,\qquad h_i(t)-\delta<x+y\le h_i(t)
\]
off ties. In particular $y<A$.
For every reverse report $(x,y)$ increase $p$ to the maximum
of its old value and the essential supremum of $t\in K$
satisfying these inequalities. Use zero for an empty supremum.
For $y\ge m$ increase $S$ by the same amount, except that
for $m\le y<M$ keep $S$ fixed when $S-p_{\rm new}\ge L$. This is a
measurable rule by integration, and almost every indicated pair
of reports is covered, by Fubini.

The increases occur only at $p>A$ and have size less than
$\eta$ for small $\delta$, up to null sets. Indeed for each
$t_0\in K$ choose a regular $u\in G$ with
$\max(A,t_0-\eta/2)<u<t_0$. On a neighborhood of $t_0$ in $K$
one has $u<t<u+\eta/2$ and $h_i(t)>h_i(u)$ by a uniform
positive margin. For $\delta$ smaller than that margin, the
displayed reports have $x>k(u)$ and $x+y>h_i(u)$.
If $x<u$ the old pure menu at $u$ gives the bundle, forcing
$p\ge u$. For $x>u$ use the high singleton comparison.
Apply a finite subcover to prove the claim. The same argument
shows that the largest essential increase tends to zero.

All reverse menus being changed are discounted since $p>A$.
The joint increase of $p,S$ only removes awards. A
fixed-bundle increase can add only a second good replacing
a first singleton. When $m\le y<M$ this requires $a>p>A$,
$r>S-p_{\rm new}\ge L$, hence $B_i(a,r)\ge M$ as above.
At $y<m$ the opposing second singleton is excluded
by the floor off the modified pure strip. An opposing bundle
was impossible against the old first sale. On the modified strip
$r<L-\eta$ excludes reverse second allocations even after
the increase by the upgrade floor. The raised first price
excludes reverse first singletons wherever needed. Apply
Section~\ref{sec:rule} to repair exceptional reports.

We detail the volume estimate for the reverse increases since
the selected schedules need not be absolutely continuous.
Integrate their costs over crossed first-price levels $v$,
with $p<v<p_{\rm new}$. Put $t_v=\min(K\cap[v,1])$ when
this minimum exists. There are no crossings otherwise.
For almost every such pair of level and reverse report,
\[
                h_i(t_v)-\delta<x+y\le h_i(t_v).
\]
Indeed the lower inequality follows from a target $t>v$ in
the change, by monotonicity of $h_i$. Also
$x>k(t)\ge k(t_v)$, and $x<v$ by high singleton dominance.
If $x+y>h_i(t_v)$ the old pure bundle at $t_v$ would force
$p\ge t_v$. The pointwise-in-$v$ comparison is valid by
regularity of each selected pure menu and Fubini.
In particular the measure of crossing reports per $v$ is at most
$\delta$, since in the coordinates $(x+y,y)$ the Jacobian is one.
As all increases tend uniformly to zero, every crossing level
lies within a vanishing distance of $K$. This proves that
levels outside $K$ contribute $o(\delta)$ by dominated convergence,
using a uniform cost bound from the utility identity.

For $v=t\in K$ parametrize reports in the last display by
$x=t+l-\delta z-y$, $0<z<1$, so $dx\,dy=\delta\,dz\,dy$
in absolute value. Only $l-\delta<y<A$ can enter.
Along crossings $p\to t$, and for fixed $l<y<M$,
Lemma~\ref{lem:extended42} gives $S-p\to d$. For $y<m$
the rate at the crossed level is $(3t-2)(S-t)$.
For $m<y<A$ the rate when using the joint increase is
\[
        2t-1+\tfrac32[(D-A)^2-(S-p-A)^2]
\]
as in Section~\ref{sec:separatetail}. For $y<M$ use
$1/2\le D\le\min(1,S-L)$ to bound its limiting upper
value by $J$. For $m<y<M$ the fixed-bundle rate has limit
$cd\le J$, since direct subtraction gives
$J-cd=c(A-d)+1/3+\tfrac32[\max\{1/6,\min(1,t+d-L)-A\}^2-(A-d)^2]\ge0$, since $d\ge L$ by Proposition~\ref{prop:barrier33} gives $(A-d)^2\le(A-L)^2=2/9$.
If $d>L$, the fixed-bundle choice eventually applies throughout
these crossings. For $y>M$ the cap \eqref{eq:caplow29}
gives $D\le\min(1,t+l-L)$ and discount gives $S-p\le D$.
If $D<A$ the difference of squares is nonpositive. This
proves the upper bound $H$ in all cases with $y>M$.
The rate bounds are nonnegative, so they apply also when
counting only crossings. Along any null sequence of $\delta$
the changes of variables avoid all exceptional reverse reports
almost everywhere. Applying bounded convergence to an upper
envelope, the limsup of the cost divided by $\delta$ is at most
the integral over $K$ of the stated right-hand side.

The direct gain divided by $\delta$ tends to
\[
   (L-\eta)\int_K
      \left[c(A-l)+\tfrac32((A-L)^2-(A-l)^2)\right]dt ,
\]
by the discounted derivatives, since $F_B=0$ at $B=A$.
Let $\eta\downarrow0$ and use the freedom to choose $K$.
The assertion at $d=L$ follows by subtraction.
\end{proof}

\begin{corollary}[A monotone second-price bound]\label{cor:future42}
Define a nondecreasing function from pure prices alone,
\[
 \beta(t)=\operatorname*{ess\,inf}_{t<a<1}
 \begin{cases}
       b_i(a),& c_i(a)\le a+1/2,\\
       1/2,& c_i(a)>a+1/2.
 \end{cases}
\]
Under the hypotheses of Theorem~\ref{thm:down42}, for almost
every tested $t$ one has the additional restriction
\[
 \tfrac32 L\big[(A-L)^2-(A-l)^2\big]
 \le c(d-L)(A-l)+(H-cd)(A-\beta(t)).
\]
Consequently, a minimum upgrade on the opposite side ($d=L$)
and $l>L$ require either later pure clipping $c_i(a)>a+1/2$
on a positive length or a drop in later pure second prices
of essential size at least
\[
 \frac{3L(l-L)(2A-l-L)}{2(H-cL)}.
\]
In particular if pure second prices stay at $A$ and
$c_i(a)\le a+1/2$ on the remaining interval, $d=L$ forces $l=L$.
\end{corollary}
\begin{proof}
For almost every $a>A$ with $c_i(a)\le a+1/2$ we claim
$B_i(a,r)\ge b_i(a)$ almost everywhere in $r$.
Indeed the forward prices satisfy $P\ge a$, $C\ge h_i(a)=c_i(a)$.
If $B<b_i(a)$, increase $B$ at fixed $P,C$ to a number still
below $b_i(a)$. By discount, any new first award replaces
a second singleton with a bundle. This excludes an opposing
bundle. For $x>a$ the high singleton comparison excludes
an opposing first singleton. For $x<a$, the winner has
$x>C-B_{\rm new}>c_i(a)-b_i(a)$ and $x+y>C\ge c_i(a)$.
Hence the pure menu at $a$ awards the bundle as well, precluding
a competing first option. The change is profitable by
$F_B=(C-B)(2-3B)>0$, a contradiction.

Thus $B_i(a,r)\ge\beta(t)$ for almost all $a>t,r$.
Use the same change as in Theorem~\ref{thm:down42}, now
keeping $S$ fixed precisely on the changed reports where
$y<\beta(p)$. For an additional reverse second award outside
the modified strip, $a>p$ precludes a competing second singleton
by the bound just obtained. The comparison holds at every
fixed $p$ up to null sets in $(a,r)$ by the essential infimum.
On crossing levels $v=t\in K$ take continuity points of
$\beta$. For almost every $l<y<\beta(t)$ we have $S-p\to d$.
Indeed the proof of Lemma~\ref{lem:extended42} applies since
$y<\beta(t-e)$ for small $e>0$, excluding an opposing second
singleton at $a>t-e$. Hence the cost bound now is
$cd(\beta(t)-l)+H(A-\beta(t))$, using $H$ on the entire
remaining range $\beta(t)<y<A$ by the same price cap.
Subtract $cL(A-l)$ to get the assertion.
\end{proof}
\subsubsection{Allowing the second price to vary along a growing schedule}
\label{sec:slope42}
Retain the high singleton hypotheses and the notation of
Theorem~\ref{thm:down42} and Corollary~\ref{cor:future42}.
In particular $l=h_i(t)-t$, $d=h_j(t)-t$, $c=3t-2$,
$b=b_i(t)$, $k=h_i(t)-b$. In this subsection let $k_i(a)$
denote the first upgrade $c_i(a)-b_i(a)$ on the pure strip.

\begin{theorem}[A varying second price on a growing schedule]\label{thm:slope42}
For almost every $t\in(A,1)$ with $l,d<1/2$ and
$h_i'(t)>0$, put $z=\min(\beta(t),b)$ and, when $b<A$,
$\Gamma=(-k_i'(t))_+/h_i'(t)$, taking derivatives on the
full measure set of regular points. Put $\Gamma=0$ for $b=A$.
Then
\begin{align*}
 L\left[2b-1-\tfrac32(b-l)^2-\Gamma k(2-3b)\right]
 \le c(d-L)(b-l)+(H-cd)(b-z).
\end{align*}
In particular, at a minimum opposite upgrade $d=L$ with
$\beta(t)\ge b$ and nondecreasing first upgrade locally,
one must have $b<A$ or $l=L$, and
\[
                    l\le b-\sqrt{2(2b-1)/3}.
\]
\end{theorem}
\begin{proof}
Use common continuity points and finite derivatives almost
everywhere. At $b=A$ the result follows from
Corollary~\ref{cor:future42}. On the remaining set $h_i$
equals $c_i$ at all sufficiently close regular points by
strict nonclipping. Pure revenue has a nonincreasing version
by nesting the first restrictions. At continuity and
differentiability points of this revenue and $h_i$ the pure
second price is differentiable on regular points whenever
$b<A$. Indeed $F_B=(h_i-b)(2-3b)>0$ and the revenue function
is strictly increasing in the second price on the relevant
discounted interval up to $A$. Thus the nearby second prices
converge by compactness and uniqueness of this root, and the
implicit function theorem gives the derivative. The polynomial
formula extends to a neighborhood at $b=1/2$.

Fix a rational $\gamma>\Gamma$. Work on compact sets $K$
of such regular points. We can and do require $h_i'$ to be
bounded above and away from zero, and $k_i'$ bounded. We use
a common $\epsilon>0$ small enough that, for $t\in K$ and
$\delta>0$ sufficiently small, the following hold for
every nearby regular $u$:
\begin{align*}
 0<t-u<(1+2\epsilon)\delta/h_i'(t)
   &\quad\Longrightarrow\quad k_i(u)<k_i(t)+\gamma\delta,\\
 1+\epsilon<(t-u)h_i'(t)/\delta<1+2\epsilon
   &\quad\Longrightarrow\quad c_i(u)<h_i(t)-\delta .
\end{align*}
These requirements lose no positive-measure violations.
Indeed first separate the strict derivative margin
$\gamma-\Gamma$ and the clipping margin from zero, then use
the defining derivative inequalities with a common radius
and small uniform error. The derivative inequalities may be
required essentially in $u$ and then extended to all regular
$u$ by using only Lebesgue points, with a strict margin.
This uses measurable sets by Fubini and a countable choice of
bounds, followed by inner regularity. We can also require
$h_i$ Lipschitz on $K$ by the same derivative inequalities.

On $t\in K$, $r<L-\eta$, reduce $c_i(t)$ by $\delta$ and
$b_i(t)$ by $(1+\gamma)\delta$. Discount persists since
$b-l$ is separated from zero on $K$. A new first award requires
\[
   k_i(t)+\gamma\delta<x<t,\qquad h_i(t)-\delta<x+y\le h_i(t).
\]
As before, raise $p$ to at least the essential supremum of
the indicated target $t$ and use the fixed-bundle convention
at $y<\beta(p)$, with joint increases elsewhere.
In the second displayed range of $u$ above the old pure menu
at $u$ awards the first item and, if $x<u$, awards the bundle.
Thus $p\ge u$ by feasibility or the high comparison.
For almost every target pair this follows by Fubini since a
positive length of $u$ works. All required increases are
therefore $O(\delta)$ uniformly, and the same feasibility
argument as in Corollary~\ref{cor:future42} applies.

At a crossed level $v\in K$, choose a target $t>v$. The
preceding bound on $t-p$ and the first displayed implication
give $x>k_i(v)$. Hence $x+y\le h_i(v)$ by the old pure menu
at $v$, while $x+y>h_i(v)-\delta$ by monotonicity.
Only $h_i(v)-v-\delta<y<b_i(v)$ can occur. Levels outside
$K$ contribute $o(\delta)$ in total. Indeed all are within
$O(\delta)$ of $K$, and for each such level the target
values $h_i(t)$ occupy an interval of length $O(\delta)$
by the Lipschitz bound on $K$. Thus the volume estimate and
the reverse derivatives of Corollary~\ref{cor:future42}
give the upper cost per unit $\delta$, integrated over $K$,
with integrand $cd(z-l)+H(b-z)$.

The direct gain per unit $\delta$ tends to the integral of
\[
 (L-\eta)\left[2b-1-\tfrac32(b-l)^2+c(b-l)
                         -\gamma k(2-3b)\right].
\]
This follows from $-F_B-F_C-\gamma F_B$.
Let $\eta\downarrow0$, use the arbitrary compact sets and
let rational $\gamma$ decrease to $\Gamma$ pointwise off
a common null set. The claimed special case follows from
$\Gamma=0$ and $b\ge1/2$.
\end{proof}
\subsubsection{The opposite inequality at the minimum upgrade}
\label{sec:up42}
Retain the high singleton comparisons and notation of
Theorem~\ref{thm:slope42}. The following direction requires no
derivative of the schedule.

\begin{theorem}[The opposite inequality at the minimum upgrade]\label{thm:up42}
At almost every common continuity point of increase of $h_i$
with $l<1/2$ and $d=L$,
\[
           2b-1-\tfrac32(b-l)^2\ge0 ,
       \qquad l\ge b-\sqrt{2(2b-1)/3}.
\]
In particular $b>1/2$. At the points of
Theorem~\ref{thm:slope42} with $d=L$, $\beta(t)\ge b$ and
either $k_i'(t)\ge0$ or $b=A$ the last bound is exact.
\end{theorem}
\begin{proof}
Work on a compact subset $K$ of the indicated regular points.
For $t\in K$ on the pure strip $0<r<L$ raise both $b_i(t)$
and $c_i(t)$ by $\delta$. This only removes goods.
On the remaining slices $a>A$ with
$\operatorname{dist}(a,K)\le\rho(\delta)$ raise just the
bundle price to at least $h_i(a)+\delta$. Here $\rho(\delta)$
can be chosen tending to zero so that
\[
    t\in K,\quad a>t+\rho(\delta)
       \quad\Longrightarrow\quad h_i(a)\ge h_i(t)+\delta.
\]
Indeed for any fixed positive distance the gap has a uniform
positive lower bound by compactness, continuity at each point
of $K$ and strict increase to the right there. We use the
barrier $C_i(a,r)\ge h_i(a)$ almost everywhere.

This additional change costs $o(\delta)$. The normalized
utility change is bounded by one and only $a\in K$, $r>L$
can contribute in the limit. At these points
$P_i(a,r)>a$ almost everywhere, by
\eqref{eq:composeP33} on $L<r<1/2$, $h_j(a)=a+L$ and
continuity, and by Lemma~\ref{lem:highpremium33} on the rest.
Consequently $C_i(a,r)\ge h_i(P_i(a,r)-)>h_i(a)$ by
strict increase to the right. Apply bounded convergence
to the revenue identity.

For a reverse report $(x,y)$ put $s=x+y$. Cut the first
price to at most
\[
   \max\left(x,\inf\{t\in K:h_i(t)+\delta>s\}\right)
\]
with empty infimum one. This function is measurable by
monotonicity in $s$. A newly awarded first singleton has
$a>x$ and $a>t$ for some $t\in K$ with $h_i(t)+\delta>s$.
Hence $a>A$, the opposing first singleton is excluded by the
high comparison and the opposing bundle by the new price floor.
Only first singleton purchases can be added. The comparison
is feasible after repair.

Integrate the gain over crossed first-price levels $t$.
At almost every $t\in K$ there are points of $K$ arbitrarily
close on the left. For
\[
       t+l<s<t+l+\delta,\qquad k_i(t)<x<t,\quad y=s-x
\]
the reverse first price was at least $t$, since the pure
forward buyer received the bundle. The new price is strictly
below $t$ by the left accumulation and continuity, except at
irrelevant endpoints. These changes of variables have unit
Jacobian and equality of the old price to a crossed level
is null in volume. The strip is in the square since
$y<b+\delta$. The price cut earns at least $(3t-2)L$ per unit
price decrease there by the full cut estimate of
Theorem~\ref{thm:nosum29}, since $S-t\ge L$ and $D\ge1/2$.
The remaining cuts only help. Thus the reverse gain is at least
\[
              \delta L\int_K (3t-2)(b-l)\,dt .
\]
The pure forward derivative equals the integral over $K$ of
$L[1-2b+3(b-l)^2/2-(3t-2)(b-l)]$.
Optimality and the choice of $K$ give the claimed sign.
Equality in the last case follows from
Theorem~\ref{thm:slope42} with $z=b$.
\end{proof}
\subsubsection{How contact in one physical order constrains the other}
\label{sec:axis42}
Assume only the high singleton comparisons. Use the notation
of Theorem~\ref{thm:saturation33} with bidder $j$ and item
$X$ first. Write $iY$ for bidder $i$ when $Y$ is listed
first and $k_{iY}(v)=c_{iY}(v)-b_{iY}(v)$ for the pure
upgrade from $X$ to the bundle. Define
\[
 K_{iY}=\operatorname*{ess\,inf}_{A<v<1} k_{iY}(v).
\]
\begin{theorem}[Contact in one order and the other]\label{thm:axis42}
On $E_{jX}=\{t:h_{jX}(t)=t+L\}$ one has
\[
 h_{iX}(t)-t\le w(t)\le K_{iY}
\]
almost everywhere. In particular, at such points where
$b_{iX}(t)<A$,
\[
            (t-A)(K_{iY}-L)
               \ge L\,[L+(A-b_{iX}(t))/2].
\]
If $K_{iY}=L$ then $E_{jX}\subset E_{iX}$ modulo null sets.
Moreover, in that case $b_{jX}(t)=A$ at almost every
strictly discounted pure menu with $t>A$, whether or not
$t\in E_{jX}$. The condition $K_{iY}=L$ holds in particular
if $E_{iY}$ has positive length in every right neighborhood
of $A$.
\end{theorem}
\begin{proof}
For almost every $(t,r)$ with $t>A$, bidder $j$'s
second price satisfies
\[
 B_{jX}(t,r)\ge
    \operatorname*{ess\,sup}\{v>A:k_{iY}(v)<r\}
\]
with null supremum zero. Indeed use reverse reports
$(x,v)$ with $0<x<L$, $v>A$. Against these reports
bidder $i$ has prices $(b_{iY}(v),v,c_{iY}(v))$
in physical order $X,Y$. Since $t>A\ge b_{iY}(v)$,
bidder $i$ purchases the bundle when $r>k_{iY}(v)$.
Thus $v\le B_{jX}(t,r)$ on these comparisons, by Fubini.
It follows that $B_{jX}>A$ on $t>A$, $r>K_{iY}$ almost
everywhere. The first assertion follows from
Theorem~\ref{thm:saturation33} and the inequality with the
product follows by substituting into Theorem~\ref{thm:paired37}.
When $K_{iY}=L$, the upgrade floor forces $h_{iX}(t)=t+L$
on $E_{jX}$.

To prove the remaining pure assertion take a regular $t>A$
with strictly discounted pure prices $(t,b,c)$ for bidder $j$.
By the comparison in Proposition~\ref{prop:purehigh29},
the prices $(P,B,C)$ against $(t,r)$ as $r\downarrow L$
satisfy $P\to t$, $\operatorname*{ess\,limsup}C\le c$.
Here $B>A$ at almost every such $r$ by $K_{iY}=L$.
If $b<A$, fix $b<b'<A$ and on the pure strip offer
$(t,b',\max(C,c))$ instead. This is discounted for
sufficiently close regular $r>L$. New first singletons
are excluded by the unchanged first price and discount.
New bundle buyers have
\[
 x>\max(C,c)-b'>C-B,\qquad x+y>C,\qquad
 y>\max(C,c)-t\ge C-P.
\]
They therefore received the bundle at the source menu as
well, precluding a positive reverse first singleton at $t$.
There is no other pure constraint. The limiting gain is
$F(t,b',c)-F(t,b,c)>0$, a contradiction by the same measurable
comparisons as in Proposition~\ref{prop:purehigh29}.
Finally on $E_{iY}$ one has $k_{iY}(v)=v+L-A$ almost everywhere
by saturation, proving the sufficient condition.
\end{proof}
\subsubsection{Changing the no-first-item options of a paired menu}
\label{sec:tilt42}
Use the assumptions of Theorem~\ref{thm:paired37}, with
$\ell=t+L-A$. A different perturbation strengthens the pure
consequence of that theorem.

\begin{theorem}[No-first-item options of a paired menu]\label{thm:tilt42}
For almost every $t\in E_{jX}$ with $b=b_{iX}(t)<A$,
\[
                 (3t-2)w(t)\ge L[3\ell+2(A-b)].
\]
In particular, in the equality case of Theorem~\ref{thm:up42}
with $l>L$ one must have $b<13/25$.
\end{theorem}
\begin{proof}
Use the two relabeled copies of Theorem~\ref{thm:paired37}
and the same initial rise of $j$'s bundle price on a
$\delta$-neighborhood of a compact $K\subset E_{jX}$.
Choose regular points with $q\le b<A$ and $c_i(t)>t+L+e$
for fixed rational $1/2\le q<A$, $e>0$. The latter separation
is possible on exhausting sets since $c_i(t)=t+L$ would force
$b=A$ by saturation in the other order. Take $0<\delta<\min(e,A-q)$.

On $t\in K$, $0<r<L$ write $f,g$ for the old pure utilities
of $j,i$, with the same notation as in Theorem~\ref{thm:paired37}.
Replace the initial rise there by the following utility before
division by two.
\[
 \begin{split}
   H_\delta(y)&=\max\{0,y-b-\delta(A-y)/(A-q),2y-b-A\},\\
   W_\delta&=\max\{f+g-\delta,H_\delta(y),x-t+g\}.
 \end{split}
\]
This is convex with coordinate slopes in $[0,2]$ and is
normalized. At $x<t$ the last term cannot win strictly,
since this would give $y<L+\delta$, $g=0$ for small $\delta$.
At $x>t$ both old first allocations were full. Thus total
first allocation can only shrink. On this pure strip neither
reverse copy awards the second item.

For $t\in K$, $x=t+L-y$, $L+\delta<y<A$,
cut the reverse $i$ first price from $t$ to
$t-\delta(1-J(y))$, where
\[
 J(y)={\bf1}_{q<y<A}(A-y)/(A-q).
\]
Off the jointly changed menus this is a smaller version of
the safe cuts of Theorem~\ref{thm:saturation33}. On a jointly
changed menu at $a\in K$ with
$t-\delta(1-J(y))<a\le t$, we have $x<a$, $y<A$,
$x+y=t+L<a+L+\delta<c_i(a)$. Thus $g=(y-b_i(a))_+$,
$f=t-a$, and $H_\delta(y)\ge g-\delta J(y)$ off endpoints.
It follows that $H_\delta$ beats the first branch and the
last branch cannot win. This proves feasibility after repair.

Compared with the initial rise of the $f$ bundle price alone,
the extra normalized deficit in the limit $\delta\downarrow0$
is $J(y)$ on $b<y<A$, $0<x<t+L-y$ and zero elsewhere
off boundaries. Indeed outside the $f$ bundle, below $x=t$,
the old no-first-item utility $H_0(y)$ wins and the deficit
comes only from changing it. On the strict $f$ bundle the
deficit remains one, and elsewhere above $x=t$ the last branch
preserves utility. At $y=1$ there is no extra deficit since
$H_\delta(1)=H_0(1)$, and at $x=1$ there is none either.
Use bounded convergence in the utility identity. The smaller
reverse cut costs $(3t-2)w(t)J(y)$ compared with the full one.
Thus the cancellation in Theorem~\ref{thm:saturation33} gives
\[
    3L\int_b^A (t+L-y)J(y)\,dy
        \le (3t-2)w(t)\int_q^A J(y)\,dy
\]
almost everywhere by the arbitrary choice of $K$. Let rational
$q$ increase to $b$, taking $q=1/2$ directly if necessary.
The limiting weighted mean of $A-y$ is $2(A-b)/3$,
proving the first assertion.

For the last claim suppose $l=b-\sqrt{2(2b-1)/3}>L$.
Then $b<A$ and $w(t)=l$ by saturation. Since $0<t-A<1/3$,
the new bound gives
\[
             l>L+3L^2+2L(A-b).
\]
The function $b-\sqrt{2(2b-1)/3}-L-3L^2-2L(A-b)$
is convex on $[13/25,A]$. It is negative at both endpoints.
At $A$ this is immediate, and at $13/25$ use
$L>39/200$, $\sqrt{2/75}>4/25$.
This rules out the stated interval.
\end{proof}

\begin{corollary}[The tilt in every orientation]\label{cor:tilt42}
For almost every $t\in E_{jX}$ the inequality of
Theorem~\ref{thm:tilt42} applies to the pure second price
$b<A$ in \emph{every} bidder and item order, with the same
$w(t)$. In particular if any orientation has a positive length
of pure separate prices on $E_{jX}$, then
\[
                      K_{iY}>L+3L^2+L/3.
\]
\end{corollary}
\begin{proof}
Use the auction and any relabeling of it in place of the two
copies. A pure second price below $A$ in the other copy still
requires a bundle price strictly above $t+L$ by saturation in
that order. The changed reverse price is only in the initial
copy. Neither reverse copy can sell the second item on the
pure strip, which is the only place the two utilities interact.
Thus all the comparisons remain valid. At a separate price use
$b=1/2$, $w(t)\le K_{iY}$ and $t-A<1/3$.
\end{proof}
\subsubsection{A positive interval of second values at the first upgrade}
\label{sec:vertical42}
Retain the high singleton assumptions of
Theorem~\ref{thm:slope42} and let $p$ denote the reverse
first price as a function of $(x,y)$. Define
\[
  Y(t)=\lim_{e\downarrow0}\operatorname*{ess\,sup}
        \{y:x>k_i(t)-e,\ p(x,y)<t\}.
\]
Use zero for null suprema.

\begin{theorem}[Second values at the first contact]\label{thm:vertical42}
At almost every $t>A$ where $l=h_i(t)-t<1/2$,
$b=b_i(t)<A$, $k=k_i(t)>A$ and $k_i'(t)>0$ on regular
points, one has
\[
                 (2t-5/6)(Y(t)-b)\ge Lk(2-3b)>0.
\]
On $b<y<Y(t)$ the left limit of $p(x,y)$ at $x=k$ is
$t$ for almost every $y$, using the monotone version on $x>A$.
\end{theorem}
\begin{proof}
Work on compact sets $K$ of regular points with the same
derivative convention and uniformity argument as in
Theorem~\ref{thm:slope42}. For some $0<\lambda<\Lambda$,
uniformly for $t\in K$ and nearby regular $u<t$,
\[
       \lambda(t-u)< k_i(t)-k_i(u)<\Lambda(t-u).
\]
We also take $b_i$ continuous on $K$, by Lusin's theorem,
with $A-b_i$ and $k_i-A$ bounded away from zero. On
$t\in K$, $0<r<L$, raise $b_i(t)$ by $\delta$ at fixed
first and bundle prices. Any added first award, up to ties,
must be in
\[
             k_i(t)-\delta<x<k_i(t),\qquad y>b_i(t),\qquad x+y>c_i(t).
\]
At each reverse report increase $p$ to the maximum of the
old price and the essential supremum of all target $t\in K$
in this display. Increase $S$ by the same amount. On these
reports $x>A$, so $p\ge x>A$ and the old reverse menu is
discounted. The joint increase removes allocations only, and
on $r<L$ the reverse second good is still excluded. This
gives joint feasibility after repair.

Every increase in $p$ is uniformly $O(\delta)$.
Indeed for a target $t$ take regular
$t-3\delta/\lambda<u<t-2\delta/\lambda$.
Then $x>k_i(u)$ and $x+y>c_i(t)$. Here
$c_i(u)=h_i(u)\le h_i(t)$, since $l<1/2$ with a uniform
margin on $K$ and $u<t$ sufficiently close. The old pure
menu at $u$ awards the first good and forces $p\ge u$
as in Theorem~\ref{thm:slope42}.

At a crossed level $v\in K$, choose such a target $t>v$.
Then $k_i(v)-\delta<x$ by the derivative bound and
$x+y>h_i(t)\ge h_i(v)$. Moreover $x<v$ since $p<v$.
The old pure menu at $v$ thus forces $x\le k_i(v)$,
giving width at most $\delta$. The lower limit of possible
$y$ is at least $b_i(v)$ since $t-v=O(\delta)$ and $b_i$
is continuous on $K$. The upper limit up to null sets is
at most $Y(v)$ by the definition of that height. Each
level outside $K$ within $O(\delta)$ of it has width
$O(\delta)$ by the uniform Lipschitz bound on $k_i$ on $K$.
The joint cost rate is at most $2v-5/6$ by the derivative
of Section~\ref{sec:separatetail}. Integrating in $v$ and
using bounded convergence for the slice bounds gives a
normalized upper cost at most the integral on $K$ of
$(2t-5/6)(Y(t)-b_i(t))_+$. The direct gain divided by
$\delta$ tends to the integral on $K$ of $Lk(2-3b)$.
The arbitrary compact sets prove the inequality.

Finally for $b<y<Y(t)$ and $x<k$ sufficiently close to $k$
there are witnesses with larger $x,y$ and price below $t$.
Monotonicity of the truncated first price gives $p(x,y)\le t$
on this range up to null sets. For regular $u<t$ near $t$
with $k_i(u)<k$, the earlier pure comparison gives
$p(x,y)\ge u$ for $x<k$ sufficiently close, since
$k+y>c_i(t)\ge c_i(u)$. Take a sequence $u\uparrow t$
to conclude.
\end{proof}

\begin{corollary}[Bundle and second price at a contact]\label{cor:vertical42}
At almost every $t$ as in Theorem~\ref{thm:vertical42},
write
\[
    e(t)=\min\left(A-b,\frac{Lk(2-3b)}{2t-5/6}\right)>0.
\]
On $C_i(t,r)<c_i(t)+e(t)$ one has almost everywhere
\[
              B_i(t,r)=C_i(t,r)-k .
\]
Consequently if $h_j(t)=t+L$ and the schedules are continuous at
$t$, then almost everywhere on a positive interval immediately
above $L$ the three prices are given by
\[
    P_i(t,r)=\pi_j(t+r),\qquad
    C_i(t,r)=h_i(P_i(t,r)),\qquad B_i(t,r)=C_i(t,r)-k
\]
except possibly at joint jumps for the middle equality.
\end{corollary}
\begin{proof}
We have $C=C_i(t,r)\ge c_i(t)$ by the barrier at $t$.
If $C-B_i(t,r)<k$, then first-price witnesses with
$p<t$, $x>C-B_i(t,r)$ and $x+y>C$ have positive area.
Indeed $Y(t)\ge b+e(t)>C-k$, so the defining witnesses
with $x>k-\epsilon$ and $y>C-k+\epsilon$ suffice for
small $\epsilon$. Since $p<t$ implies $x<t$ and $P\ge t$,
the opposing buyer gets a bundle against that positive option,
a contradiction. In the strict other direction we would have
$B_i(t,r)<C-k<A$, allowing an increase towards $C-k$ at
fixed $P,C$ exactly as in Corollary~\ref{cor:future42}.
This proves equality. For the last assertion, as $r\downarrow L$
the first price is between $t$ and $t+r-L$. By
\eqref{eq:composeC33} and continuity, the bundle price tends
essentially to $c_i(t)<t+1/2$, so the clipping is inactive
there. Apply Theorem~\ref{thm:compose33}.
\end{proof}
\subsection{Audit of \texorpdfstring{Sections~\ref{sec:same42} to~\ref{sec:highsingle42}}{the common-price sections}}\label{sec:audit42}
\subsubsection{What was checked}

The statements in these sections concern the original, unrestricted
dominant-strategy benchmark. The hypothesis of a deterministic
optimizer means a deterministic rule attaining that benchmark.
No uniqueness is assumed. The first-price bound in
Theorem~\ref{thm:lowhigh42} imposes no price hypothesis. It is
weaker than requiring a price at least equal to the other bidder's
value. Theorem~\ref{thm:common42} uses discount and bundle dominance.
Theorem~\ref{thm:split42} drops the latter but needs agreement of the
bundle prices everywhere up to null sets, together with the utility
identity. The constants from compactness are existential.

\paragraph{Checks and scope.}
Section~\ref{sec:how} states how the results of this annex were checked. The reading paid
particular attention to the common-price proof, in particular the reserve
comparison, the two sides of a jump, the endpoint $b=1$ and the finite
iteration. The essential
point in the iteration is the growth of $b$, since the next
first coordinate can be less than $b$. In the rectangle transfer
one first fixes the height loss, then chooses the width small
enough for the specified error. An estimate $o(e)$ along arbitrary
joint sequences would not justify division by $eh$.

The reading also addressed atoms in the rank coupling, closure of
the support compatibility relation, the axis test, the split
argument, the one-half price bound and the example with fixed
singletons. The diagonal step in Theorem~\ref{thm:split42}
uses compatible active choices from the repaired mechanism.
The sign of the orientation can be recovered from a measurable
set of positive area. No assertion about values of an integral on
a null diagonal can substitute for that step.

\paragraph{Exact calculations.}
The command \texttt{sh}~\prog{verify-prices.sh}, run inside \prog{code/}
with assertions enabled, runs these checks.
The program \prog{code/pivot/half_check.py} checks the two
prohibitions of Theorem~\ref{thm:lowhigh42} by trapezoid bounds
and by direct integration with conservative integer rounding.
Both use the same stored field in \prog{code/upper/stream.z}.
They are two checks on the loss, not independent constructions
of the field. The revenue comparison uses the raw bound
$0.87796395512931$ rounded upwards further to $0.877964$.
The smaller value after other deductions is unnecessary, and
subtracting both losses from a bound already using the same
slack could count it twice. The feasible comparator is in
Section~\ref{sec:lower}. The price counterexample has an exact
gain lower bound $177471/10^{15}$ by \prog{code/pivot/check_bundle.py}.
The endpoint inequalities used in the high comparison are
in \prog{code/pivot/corners.py}. The arithmetic tests do not
establish incentive compatibility. That argument uses menus,
both capacity constraints, and the repairs for null profiles
proved in the earlier sections.

\subsubsection{Failed implications and the remaining steps}

\paragraph{Changing one plane in the mean menu.}
An asymmetric optimum can be averaged with its relabeling.
This alone does not allow a price increase of a fractional
plane even when that plane has no upper edge contact.
For an explicit test, use two auctions indexed by
$q=7/10,4/5$. Sell separately to buyer one at prices
$q,1/2$, assigning the first good to buyer two free when
buyer one's first value is below $q$. Buyer two otherwise
receives nothing. At equality sell to buyer one. Each rule is
feasible and truthful at every report. In their equal mixture
buyer one's normalized utility below $y=1/4$ is the maximum of
\[
          0,\qquad (x-7/10)/2,\qquad x-3/4 .
\]
Raise the payment on the middle plane by $h$, with
$0<h<1/40$, keeping the rival fixed. On
$4/5-2h<x<4/5$ the last plane now wins, requiring the entire
first good when the rival still gets half. This violates
capacity on positive volume. Thus the capacity checks in
Theorems~\ref{thm:lowhigh42} and~\ref{thm:commononset42}
cannot be omitted. The example tests this inference only.

\paragraph{The missing comparison.}
In Theorem~\ref{thm:common42}, the later menus in
\eqref{eq:later42} force the forward barrier down. Agreement
of bundle prices links this to a fall in the reverse barrier.
With unequal prices the reverse menu can keep its old barrier
or sell separately. There is then no proof of the next jump of
size $\kappa$. Even the two alternatives in
Corollary~\ref{cor:missingflat42} leave both a strict branch
and a high separate branch. To continue that exchange one
must either pay for the reverse change or avoid it. A specific
test is to vary the reverse second price above $A$ jointly
with the forward upgrade, including all the changes of demand
where the reverse bidder was taking a singleton. A cut at fixed
bundle price can have negative net gain there.

There is also no reduction from general prices to these two
inequalities. Proposition~\ref{prop:fixedfailure42} excludes a
universal projection to bundle dominance with the singleton
fields fixed. The crossed intervals in
Corollary~\ref{cor:crossedsplit42} give a test when dominance
fails and the bundle fields agree. They do not preclude both
intervals, and the rank argument depends on its menu hypothesis.
In particular the previous conditional bound $\Delta<2/15$
does not yield $\Delta=0$ here.

\paragraph{Economic conclusion.}
Theorem~\ref{thm:detcomp} excludes equality of the suprema with
nonattainment in the deterministic class. If the unrestricted
optimum strictly exceeds the deterministic one, every optimizer
must randomize allocations on positive volume. Neither strict
inequality nor equality has been established for the asymmetric
problem. Theorem~\ref{thm:main} remains an existence and limit
result. There is no explicit attaining formula.

\paragraph{Earlier work.}
Earlier work determines the Bayesian optimum and a strict gap between
Bayesian and dominant-strategy revenue (Yin 2026; Atashbar 2026a), and
the optimal auction for shifted uniform values, under compulsory sale
and for two-point values (Okada and Mikami 2026; Liu, Liu and Wang
2026). None of it decides the questions of
Sections~\ref{sec:same42} to~\ref{sec:audit42} for the present model.
The Bayesian separation and the shifted or compulsory-sale theorems
answer different questions.
\clearpage
\section{What one good tells about the other}\label{ann:orbit}
\subsection{What one good tells us about the other}\label{sec:open48}
Among global optimizers, knowing both bidders' marginal
allocations of just one good determines all marginal rules.
The precise injectivity statement is Theorem~\ref{thm:one48}.
The proof allows arbitrary randomized mechanisms, including
continuous menus, and does not assume uniqueness of the optimizer.
The consequences for deterministic auctions are in
Theorems~\ref{thm:axisunique48} and~\ref{thm:orbit48}.

We first derive the needed regularity at singular prices and at the
axes. The axis constraint maximizes revenue over all truthful menus
against one fixed reverse allocation. Its compactness and selection
are given in the first paragraph of the proof of
Theorem~\ref{thm:continuous48}. That paragraph needs no
determinism. In this section and the next, $X,Y$ denote the
physical goods, and $D=[0,1]^2$.
\subsubsection{An optimal item price does not charge its own allocation ties}
\label{sec:reflect48}
Use minimizing prices $\pi_j$ from the zero-surplus dual,
and fix any pointwise feasible normalized Borel optimizer.
The Borel restriction is harmless for testing existence of
an optimal mechanism with specified properties up to prior null
sets, by the simultaneous repair. The assertions below are for
each such representative. Write $a_{ij}$ for its allocation
of good $j$, and $D^\pm_j u_i$ for its one-sided coordinate
derivatives, taken in the direction of increasing own value.

\begin{theorem}[Item prices and own allocations]\label{thm:noties48}
For either bidder $i$ and item $j$, write $x=v_{ij}$ for that
bidder's value of the item. At $\pi_j$-almost every profile,
\[
 \begin{array}{ll}
 D^-_j u_i=D^+_j u_i=a_{ij} & (0<x<1),\\
 D^+_j u_i=a_{ij}=0 & (x=0),\\
 D^-_j u_i=a_{ij}=1 & (x=1).
 \end{array}
\]
In fact $\pi_j\{x=0\}=0$, and on the upper face every
supporting slope in $D$ has the indicated component.
Thus the prices do not charge an interior tie that changes the
assignment probability of the priced item. This is a property
of optimizers. For arbitrary comparison menus one must still
use the minimum charge.

Quantitatively, for $0<\epsilon<1/4$ and $x\ge\epsilon$ put
$x_\pm=x\pm\epsilon(1-x)/2$. With all other coordinates fixed,
\begin{equation}\label{eq:osc48}
 \int_{\{x\ge\epsilon\}}
 [a_{ij}(x_+)-a_{ij}(x_-)]\,d\pi_j=O(\epsilon)
\end{equation}
with an absolute implied constant.
\end{theorem}

\begin{proof}
For any feasible normalized Borel comparison mechanism, the
difference from optimal revenue is at least the integrated
capacity slack at the minimizing prices. This follows by
applying \eqref{eq:fullcover} to the actual supporting slopes
and adding the two inequalities. In particular at optimality
each positively priced item is exhausted almost everywhere at
its own price measure.

We perturb just $x$, averaging at reports
\[
 T_s=x+s(1-x),\qquad w_s=|T_s|,\qquad
 d\omega(s)=\frac{ds}{2\epsilon Z(1-s)}
   \quad(-\epsilon<s<\epsilon),\qquad
 Z=\frac1{2\epsilon}\int_{-\epsilon}^\epsilon\frac{ds}{1-s}.
\]
Every other coordinate stays fixed. For bidder $i$ use the
averaged utility evaluated at $w_s$, subtracting its value at
the new own origin. Composition with $|T_s|$ preserves
convexity by monotonicity in the changed coordinate.
For the other bidder simply average its utilities evaluated
at the same rival reports. The allocations are the corresponding
ordinary averages except for
\[
 \widetilde a_{ij}(x)=
       \int(1-s)\operatorname{sgn}(T_s)a_{ij}(w_s)\,d\omega(s).
\]
These are supporting slopes by the affine supporting inequalities
and the supporting inequality for the absolute value, since the
original allocation is nonnegative. We use sign zero at zero.
All averages are Borel.

Put $a=a_{ij}$ on the line. It is nondecreasing by truthfulness.
Pair $s$ with $-s$, $s>0$. The factors $1-s$ in the numerator
and density cancel for the new slope. Since
$w_s\ge w_{-s}$, the new slope is nonnegative even where the
negative branch reflects. It is at most the ordinary average.
Indeed when $T_{-s}>0$ the difference, ordinary minus new,
from the pair is
\[
     \frac{s}{2\epsilon Z}
       \left(\frac{a(w_s)}{1-s}
                  -\frac{a(w_{-s})}{1+s}\right)ds\ge0 .
\]
When $T_{-s}\le0$ each branch separately has nonnegative
difference. Hence the new mechanism satisfies capacity, with
its slack on item $j$ at least this difference. Nonnegativity
of all slopes ensures participation.

Its loss is at most $O(\epsilon^2)$. In fact
$1\le Z\le 1+O(\epsilon^2)$ by pairing opposite parameters.
For uniform $x$, the density of $w_s$ after averaging over $s$
is $1/((1-\epsilon^2)Z)$ above $\epsilon$.
Below $\epsilon$ at value $w$ it equals
\[
 \frac{1}{2\epsilon Z}
 \left(\int_{-\epsilon}^{w}\frac{ds}{(1-s)^2}
             +\int_{-\epsilon}^{-w}\frac{ds}{(1-s)^2}\right)
       =1+O(\epsilon)
\]
uniformly, since the interval lengths add to $2\epsilon$.
The integrated absolute difference from one is $O(\epsilon^2)$.
In the utility revenue identity for either bidder every integral
involving $x$ therefore changes by at most this order before
normalization, since utilities are bounded by two. The upper
edge at $x=1$ stays fixed. The subtracted normalization constant
is nonnegative and can only increase revenue.

For $x\ge\epsilon$ there is no reflection. Integrate the paired
difference over $\epsilon/2<s<\epsilon$. The resulting slack
is at least
\[
 \frac{3\epsilon}{16 Z}\,[a(x_+)-a(x_-)] .
\]
The price bound on slack proves \eqref{eq:osc48}.
Fatou's lemma gives equality of the two coordinate derivatives
at $\pi_j$-almost every interior coordinate, using the monotone
limits of the supporting slopes. At $x=0$ the new slope is
zero by the paired formula. The ordinary average tends to the
right derivative. The same slack bound and Fatou's lemma force
it to be zero there. The selected slope lies between zero and
this derivative.

Finally the other bidder faces a rival report in a prior
null set on either face $x=0,1$. The density $\alpha_{-i}$ is
zero there for $\nu_{-i}$-almost every such rival report.
By conditional equality in \eqref{eq:fullcover} and
nonnegativity, that bidder's minimum charge is zero almost
everywhere there for $\sigma=\pi_1+\pi_2$. Hence by joint
equality bidder $i$ has minimum charge one. Since
$\sum_j w_j=1$, every supporting slope in $D$ must give
probability one on each positively priced good. On $x=0$
the slope in this coordinate can be reduced to zero while
retaining support, so this face is $\pi_j$-null. On $x=1$
take a limit of supporting slopes along the line from below.
Its indicated component equals the left derivative, proving
the last line.
\end{proof}
\subsubsection{A two-sided dilation and exact behavior at the axes}
\label{sec:dilate48}
Suppose a deterministic auction attains the unrestricted optimum.
Designate one bidder as $j$ and the other as $i$. Use $z=(t,r)$
for the report of $j$ and $v=(x,y)$ for that of $i$. Let
$P(v),B(v),C(v)$ be the canonical prices of $j$, and define
\[
 H_j=\int_D [P(1-P)+B(1-B)]\,dv,\qquad
 D_j=\int_D(2-P-B)\,dv .
\]
Write $r_j,r_i$ for their respective unconditional expected
payments, $a_j$ for the expected number of goods received
by $j$, and $R_i(t,r)$ for the conditional revenue of $i$.
Define two conditional \emph{values}:
\begin{itemize}
\item $U_X(t)$ is the maximum revenue of $i$ subject only to
not awarding the first good on $\{v:P(v)<t\}$ almost everywhere.
\item $U_Y(r)$ is the corresponding maximum with only the second
good prohibited on $\{v:B(v)<r\}$.
\end{itemize}
These maxima allow lotteries, and they and measurable maximizing
choices exist by the conditional compactness and selection argument
above. Put $Y_i=\int_0^1[U_X(t)+U_Y(t)]\,dt$ and write $M_0$ for
the maximum conditional revenue without any rival constraints.

\begin{theorem}[A two-sided dilation]\label{thm:dilate48}
With no price comparisons or symmetry assumption,
\[
                     3r_j+2r_i=a_j+H_j+Y_i.
\]
For almost every $r$, $R_i(t,r)$ has essential limit $U_Y(r)$
as $t\downarrow0$, and similarly with the goods exchanged.
This conclusion applies on the entire axes, even beyond
the pure strip of Section~\ref{sec:purestrip}. Moreover
\begin{align*}
 &\limsup_{h\downarrow0}\frac1{h^2}
 \int_0^h\int_0^1
 \left[U_Y(r)-R_i(t,r)+U_X(r)-R_i(r,t)\right]dr\,dt
 \\
 \le{}& 3\OPT-D_j-Y_i-M_0
 +\int_D\left[(3B/2-1)\mathbf1_{C=B}+(3P/2-1)\mathbf1_{C=P}\right]dv .
\end{align*}
Each difference inside the double integral is nonnegative for
almost all sufficiently small $t$.
\end{theorem}
\begin{proof}
By Section~\ref{sec:purestrip}, $P,B\ge1/3$ and
$C\ge\sqrt{2/3}$ almost everywhere. For $0<t<1/3$ the reverse
bidder $j$ demands at least the second good whenever $r>B(v)$.
Thus $R_i(t,r)\le U_Y(r)$, and the corresponding other inequality
holds as well. For fixed $r$ the two reverse awards are
nondecreasing with $t$ in this range, up to null ties: there
is no first singleton and only the bundle utility rises.
Hence by conditional optimality $R_i(t,r)$ has a nonincreasing
version there for almost every $r$. When both coordinates are
less than $1/3$, $j$ buys nothing and $R_i=M_0$ almost everywhere.

For $0<|h|<1/3$ substitute $w=h(1,1)+(1-h)z$. Transform the
menu of $j$ by replacing each price $p$ for a bundle of size $k$
by $(p-kh)/(1-h)$. All these prices are nonnegative and the
transformed choices are the old ones at $w$, evaluating the same
affine options even at negative coordinates. For $w\in D$ use
the old responding menu of $i$ at $w$. If $w_1<0<w_2$ the
canonical bounds $C\ge B$, $P\ge0$ imply that $j$ can only buy
the second good, exactly at $w_2>B$ off ties. Use a maximizing
menu for $U_Y(w_2)$. The case $w_2<0<w_1$ is reflected, and
if both are negative use an unconstrained maximizing menu.
These are truthful conditional menus for both bidders, with
capacity almost everywhere by change of variables and Fubini.
As usual apply simultaneous repair.

For $h>0$ put
\[
 E(h)=\int_0^h\int_0^1
 [U_Y(r)-R_i(t,r)+U_X(r)-R_i(r,t)]\,dr\,dt .
\]
Set $E(h)=0$ for negative $h$. The new expected payment by $i$
is exactly
\[
      (1-h)^{-2}\,[r_i-hY_i+h^2M_0+E(h)] .
\]
For positive $h$ this is inclusion-exclusion of the two strips.
For negative $h$ it is the sum over the old square, two added
rectangles and the added corner.

Write the transformed expected payment by $j$ as
\[
 (1-h)^{-3}\,[r_j-ha_j-hH_j+h^2D_j-F(h)] .
\]
For negative $h$ the expression is exact with $F(h)=0$ by
integrating the singleton payments and quantities on the new
strips. For positive $h$, $F(h)$ accounts for deviations on
the removed strips from the same singleton calculation.
On $0<t<h$ the deviation from the second singleton rule occurs
only for $t>C-B$ where the bundle threshold in $r$ is $C-t<B$.
After subtracting $h$ per allocated good, the excess payment
integrated in $r$ is then
\[
       (C-B-h)(1-B)+(C-2h)(t-C+B).
\]
Indeed above $B$ the bundle replaces the second singleton,
and between $C-t$ and $B$ it replaces no sale. Integrate this
expression over $t\in(C-B,h)$ when nonempty, average over $v$
and add the reflected expression to obtain $F(h)$. There is
no price or allocation correction on the corner. The integral
in $t$ is uniformly $O(h^2)$ and eventually zero at each
strictly positive upgrade. Thus by dominated convergence
\[
 \lim_{h\downarrow0}F(h)/h^2
 =\int_D[(3B/2-1)\mathbf1_{C=B}+
                  (3P/2-1)\mathbf1_{C=P}]\,dv .
\]

Subtract the old revenue and multiply by $(1-h)^3$.
Optimality requires
\begin{align*}
 0\ge{}&h[3r_j+2r_i-a_j-H_j-Y_i]
    +h^2[D_j+Y_i+M_0-3\OPT]\\
 &\qquad+h^3[\OPT-M_0]+(1-h)E(h)-F(h).
\end{align*}
Negative $h$ requires the linear coefficient to be nonnegative.
Positive $h$ gives the opposite inequality since $E(h)\ge0$
and $F(h)=O(h^2)$. The identity follows, as does the displayed
bound. In particular $E(h)/h\to0$, so bounded convergence and
the monotone versions on the two strips prove the assertions
about essential limits, using nonnegativity of the deficits.
\end{proof}

\begin{corollary}[Deterministic maximizers at the axes]\label{cor:dilate48}
At \emph{every} $0<t\le1$, the conditional problem defining
$U_X(t)$ has a deterministic maximizing menu, even compared
with all lotteries. It can be chosen so that its normalized
utility $f$ vanishes at every $v_*$ for which some
$(v_*,P_*,B_*,C_*)$ in the closed support of the joint law
of $(v,P(v),B(v),C(v))$ satisfies
\[
                          C_*=P_*<t .
\]
The analogous statement holds for $U_Y$. In particular the
deterministic menu classifications for the pure problems apply
up to $t=1$, whether or not any positive width of pure strip
has been established there.
\end{corollary}
\begin{proof}
First take a regular $t$ with the asserted trace in
Theorem~\ref{thm:dilate48}, and take a sequence $r_n\downarrow0$
of regular slices with conditional revenues tending to $U_X(t)$.
Extract a convergent subsequence of the canonical price triples.
The normalized utilities converge uniformly, so revenue converges
and the limit is deterministic. Every menu along the sequence
is feasible for the pure problem as $r_n<1/3$, so the limit is
also feasible by almost everywhere convergence of gradients.
At a support point as in the assertion, $j$ would strictly
demand the bundle at $(t,r_n)$ for every sufficiently large
$n$. Indeed $t>P_*=C_*$, $r_n>0$, and $C_*-B_*\le P_*$.
For each such $n$ these strict inequalities persist in a
neighborhood in the joint law of reports and prices. Thus the
responding menu at $(t,r_n)$ must have utility zero at $v_*$,
since otherwise positive area of profiles on that slice would
demand an incompatible sale. This proves the support assertion
after passing to the limit.

For any other $t>0$ approach by regular $t_k\uparrow t$.
Pass to a convergent subsequence of the chosen pure menus.
Their feasible sets decrease to the feasible set at $t$ since
the union of the forbidden sets is $\{P<t\}$. Thus the
limit is feasible and maximizes revenue, by continuity and
monotonicity of the values. The zero-utility assertion persists
for every witness since $P_*<t_k$ eventually.
\end{proof}
\subsubsection{Stationarity and boundary constraints for all optimizers}
\label{sec:axisgeneral48}
The first-order content of the dilation does not require a
deterministic menu on either side. Let $g_v(t,r)$ be bidder
$j$'s normalized utility in an arbitrary unrestricted optimizer.
Keep $r_i,r_j,a_j$ and $R_i$ as in
Theorem~\ref{thm:dilate48}. On the vertical axis put
\[
      b_Y(v,r)=\partial_r g_v(0,r),\qquad
      b_X(v,r)=\partial_t^+ g_v(0,r).
\]
Define these at regular points, using arbitrary measurable
values at exceptional points. Define $U_Y(r)$ to be the
maximum revenue achievable by $i$ under only the constraint
$\partial_y f(v)\le 1-b_Y(v,r)$ almost everywhere in $v$,
and $V_Y(r)$ to impose in addition
$\partial_x f(v)\le1-b_X(v,r)$. Define $U_X(t),V_X(t)$ by
reflection at the other axis, exchanging goods. As before
put $Y_i=\int_0^1[U_X(t)+U_Y(t)]\,dt$. In this generality
write $H_j$ for the sum of the integrals of the two
one-dimensional payments, namely
\[
 H_j=\int_D\int_0^1\big[
    r\partial_r g_v(0,r)-g_v(0,r)
   +r\partial_t g_v(r,0)-g_v(r,0)\big]\,dr\,dv .
\]
All derivatives here are measurable by difference quotients
using measurable versions of the utilities. The conditional
maxima and measurable maximizers exist by the compactness
and selection argument above.

\begin{theorem}[Stationarity and boundary constraints]\label{thm:axisgeneral48}
For every unrestricted optimizer,
\[
        3r_j+2r_i=a_j+H_j+Y_i,\qquad
        V_Y(r)=U_Y(r),\quad V_X(r)=U_X(r)
        \quad\text{almost everywhere}.
\]
Moreover
\[
 \lim_{h\downarrow0}\frac1h\int_0^h\int_0^1
       |R_i(t,r)-U_Y(r)|\,dr\,dt=0 ,
\]
with the corresponding conclusion on the other axis.
Thus each pure constrained optimum on almost every axis report
can be attained under the extra constraint from the one-sided
derivative, even when that derivative is positive.
\end{theorem}
\begin{proof}
Fix a regular $r$. For almost every $v$, at any sequence
$(t_n,r)$ with $t_n\downarrow0$ the supporting slopes from
the interior converge to $(b_X(v,r),b_Y(v,r))$. For the
second component use secants in $r$ and the almost everywhere
differentiability of the restriction to the axis. For the first
component bound it between the secant from zero to $t_n$ and
the secant from $t_n$ to a fixed positive point, then send
that point to zero. Fubini lets us take $t_n$ in a conull
set of levels at which the two menus are feasible almost
everywhere in $v$. Therefore compactness of $K$, convergence
of gradients almost everywhere in $v$ along every uniformly
converging subsequence of the responding menus and continuity
of revenue imply
\[
     \operatorname*{ess\,limsup}_{t\downarrow0}R_i(t,r)
                     \le V_Y(r)\le U_Y(r).
\]
This also shows by dominated convergence that the average over
the strip of $(R_i(t,r)-V_Y(r))_+$ tends to zero.
The reflected assertion holds as well.

Repeat the dilation with $w=h(1,1)+(1-h)z$, extending the
utility to negative arguments by
$\bar g_v(w)=g_v((w_1)_+,(w_2)_+)$. This extension is convex
by monotonicity and convexity of $g_v$, with slopes still in
the unit square. Use utility $\bar g_v(w)/(1-h)$ for $j$.
Normalization at zero if necessary only increases revenue.
On the added strip $w_1<0<w_2$ the reverse demands are
$(0,b_Y(v,w_2))$ almost everywhere, so one may use the
measurable maximizer for $U_Y(w_2)$. Reflect on the other
added strip and use an unconstrained maximizer on the
negative corner. On the original square in $w$ use the
original response at $w$. Feasibility and repair are as
in Theorem~\ref{thm:dilate48}.

The payment at a transformed report before normalization is
the payment at $w$ minus $h$ times the sum of its allocations,
all divided by $1-h$. On the removed strips, old payments
converge to the indicated one-dimensional payments at almost
every axis parameter and $v$ by the supporting-slope argument.
On the added strips they equal the axis payments. Bounded
convergence, the area change and the $O(h^2)$ corner area
therefore give transformed receipts of at least
\[
      (1-h)^{-3}[r_j-ha_j-hH_j+o(|h|)]
\]
for either sign of $h$. For $i$ the receipts are
$(1-h)^{-2}[r_i-hY_i+E(h)+O(h^2)]$, where $E(h)=0$ for
$h<0$ and otherwise $E(h)$ is the integral of
$U_Y(r)-R_i(t,r)+U_X(r)-R_i(r,t)$ over
$0<t<h$, $0<r<1$. The positive-part bound just proved gives
\[
     \liminf_{h\downarrow0} E(h)/h
       \ \ge\ \int_0^1[U_Y-V_Y+U_X-V_X]\,dr\ \ge0 .
\]
Optimality with $h<0$ forces $3r_j+2r_i-a_j-H_j-Y_i\ge0$.
With $h>0$ it forces this coefficient plus the upper limit
of $E(h)/h$ to be nonpositive. Thus the coefficient is zero,
$E(h)/h\to0$, and both nonnegative gaps $U-V$ vanish almost
everywhere. The positive-part bound then gives the asserted
absolute convergence.
\end{proof}
\subsubsection{An identity for each good and two uniqueness tests}
\label{sec:axes48}
Here all mechanisms can use arbitrary lotteries. Write
$A_{jX}$ for the ex ante probability that bidder $j$ gets $X$,
and $H_{jY}$ for the term of $H_j$ from payments on the $Y$
axis. Use $U_Y$ for bidder $i$'s best response value under
the single capacity constraint from that axis, with $i\ne j$,
as in Theorem~\ref{thm:axisgeneral48}. Let $b_X,b_Y$ be
bidder $j$'s two allocations. Fix any minimizing zero-surplus
prices from Corollary~\ref{cor:zeroprofitprices}, and set
$Q_{jX}=\int b_X\,d\pi_X$ in the appropriate report order.
Use pointwise Borel representatives throughout. These exist
without changing the conditional utilities off a null set of
rival reports. Indeed, by retaining only tuples in the support
of the joint law of report and utility and taking closed limits
of original allocations, one may choose supporting slopes
measurably as in Section~\ref{sec:detproof}.

\begin{theorem}[An identity for each good]\label{thm:single48}
At every unrestricted optimum,
\[
  A_{jX}-Q_{jX}=\OPT-H_{jY}-\int_0^1 U_Y(r)\,dr .
\]
In particular the left side is independent of the choice of
minimizing zero-surplus prices. It depends on the mechanism only
through bidder $j$'s utility on the other axis at almost every
rival report.
\end{theorem}
\begin{proof}
On bidder $j$'s report $z=(t,r)$ set $z_h=(h+(1-h)t,r)$
for $0<h<1$. Against $v$ give $j$ utility
$g_v(z_h)-g_v(h,0)$ and supporting allocation
$((1-h)b_X(z_h,v),b_Y(z_h,v))$. Give $i$ its old menu
and allocations against $z_h$. Truthfulness follows
from the affine substitution. Capacity slack on $X$ is at
least $hb_X(z_h,v)\ge hb_X(z,v)$, by own monotonicity.
Hence the loss is at least $hQ_{jX}$ by conditional cover.

Before normalization the payment of $j$ is the old payment
at $z_h$ less $h b_X(z_h,v)$. Its integrated payment after
normalization is therefore at least
\[
 r_j+h(r_j-H_{jY}-A_{jX})+o(h).
\]
Indeed the change of variable has factor $(1-h)^{-1}$,
and the omitted strip has average payment tending to $H_{jY}$
by the axis argument in Theorem~\ref{thm:axisgeneral48}.
The other bidder's revenue becomes
$r_i+h(r_i-\int U_Y)+o(h)$ by the absolute strip convergence
in the same theorem. Thus
\[
        A_{jX}+H_{jY}+\int U_Y\ \ge\ \OPT+Q_{jX}.
\]
Add the exchanged inequality. The two charges sum to $r_j$
by zero surplus and Theorem~\ref{thm:noties48}, and $a_j+H_j+Y_i=2\OPT+r_j$ by dilation.
Both inequalities must therefore be equalities.
\end{proof}

\begin{corollary}[Mean utilities from axis utilities]\label{cor:volume48}
For $g_v$ as above and $\mathcal I g(t,r)=g(t,r)-g(t,0)-g(0,r)$ one has
\[
 3\int_D\!\!\int_D\mathcal I g_v(z)\,dz\,dv+
 \int_D[g_v(1,0)+g_v(0,1)]\,dv+Y_i=2\OPT .
\]
In particular if two optimizers agree in bidder $j$'s axis
utilities then this bidder's mean utility agrees as well.
If in addition one utility is weakly larger almost surely,
the utilities coincide at all own reports on almost every
rival slice.
\end{corollary}
\begin{proof}
Write $a_j$ as the integral of the upper edge utilities
minus the integral of the lower edge utilities, by integration
of the two coordinate derivatives. Subtract the edge formula
for $r_j$ and add $H_j$, using integration by parts on each
lower edge. This gives the first two terms on the left.
Apply dilation. The value $Y_i$ depends only on the axis
utilities. With the latter fixed, equality of mean interactions
gives equality of mean utilities. Under ordering, the difference
vanishes almost everywhere, and then by continuity in own type.
\end{proof}

\begin{theorem}[Singleton prices identify a deterministic unrestricted optimizer]\label{thm:axisunique48}
Among deterministic auctions attaining the unrestricted optimum,
the two singleton price fields for both bidders determine the
whole normalized mechanism up to null sets. In particular no
deterministic optimizer can have both singleton prices common
to the two bidders almost everywhere. This requires no condition
on the bundle price.
\end{theorem}
\begin{proof}
Take two such auctions with the same singleton fields.
Give bidder one the smaller bundle price pointwise and
bidder two the larger. Also make the reverse choice.
Increasing the bundle price only replaces a bundle by a subset
off ties. Thus on either good the respective allocation indicators
in the first comparison are the maximum for bidder one and
minimum for bidder two of the old indicators. These obey
capacity, as do the reversed choices. The two revenue sums
together equal the two old sums, so after repair both
comparisons are optimal. For either bidder the utilities are
now ordered with the same axes, so Corollary~\ref{cor:volume48}
forces equality. Evaluating at $(1,1)$ recovers the canonical
bundle price. Apply this result to the original auction and
its bidder interchange, then use Theorem~\ref{thm:gap29}.
\end{proof}
\subsubsection{Either good determines all the marginal allocations at optimality}
\label{sec:one48}
We compare allocations under the original four-dimensional prior.
No restrictions on the number of options, conditional randomization,
price comparisons or bidder symmetry will be imposed.

\begin{lemma}[One good and the marginal allocations]\label{lem:one48}
Compare two unrestricted optimizers. Suppose that for \emph{one}
bidder $j$ their $Y$ allocations coincide almost everywhere.
Write $\Delta$ for first minus second and $z=(t,r)$ for
$j$'s own report. Then
\[
  \int_{D^2}(1-t)\,\Delta b_X(z,v)\,dz\,dv=0 .
\]
In particular if $j$'s first allocations are ordered almost
everywhere, they agree almost everywhere. The other bidder's
two allocations can differ arbitrarily in this test.
\end{lemma}
\begin{proof}
Off a null set of $v$, $\Delta g_v(t,r)=d_v(t)$ for all $t,r$.
Indeed the $r$ derivative is zero almost everywhere by the
hypothesis, so integrate on almost every vertical line and
use continuity. In particular $d_v(0)=0$, so the $Y$ axes
agree. Theorem~\ref{thm:single48} gives
$\Delta A_{jX}=\Delta Q_{jX}$.

Use the same minimizing zero-surplus prices in both auctions.
We claim $\Delta Q_{jY}=0$. On the exceptional prior-null
rival set the actual charge of $j$ in either mechanism is zero,
by conditional equality and $\alpha_j=0$ almost everywhere
there with respect to $\nu_j$. Elsewhere both $Y$ derivatives
agree wherever defined, including one-sided versions on the
faces. By Theorem~\ref{thm:noties48} the actual $Y$ allocations
therefore agree $\pi_Y$-almost everywhere. This proves the claim
even for singular prices. Consequently
$\Delta r_j=\Delta Q_{jX}=\Delta A_{jX}$.
But the difference in payment is $t d_v'(t)-d_v(t)$ almost
everywhere. Integrating it gives
$\Delta r_j=\int_{D^2}(2t-1)\Delta b_X\,dz\,dv$ by Fubini and
$d_v(0)=0$. Subtraction proves the assertion. The weight
$1-t$ is positive off a prior-null face.
\end{proof}

\begin{theorem}[One good determines the other]\label{thm:one48}
If two unrestricted optimizers have the same marginal allocations
for one good to \emph{both} bidders almost everywhere, they have
the same marginal allocations for the other good and the same
expected payments almost everywhere. Their normalized utilities
agree at all own reports for almost every rival report.
The conclusion concerns marginal rules. No uniqueness of the
joint realization of the lotteries is asserted.
\end{theorem}
\begin{proof}
Suppose the common good is $Y$. For either bidder and almost
every rival report, let $f,g$ be the two utilities, with
$f(t,r)-g(t,r)=d(t)$ as above. Form the two functions
\[
        g(t,r)+\int_0^t (d'(s))_+\,ds,\qquad
        g(t,r)-\int_0^t (-d'(s))_+\,ds .
\]
Their first derivatives in $t$ are the pointwise maximum
and minimum of the old ones almost everywhere, while both
derivatives in $r$ are unchanged.

Here convexity needs proof. On any smaller open square with
closure in the interior, convolve $f,g$ with the same smooth
nonnegative probability kernel supported in a ball of radius
$\epsilon$ tending to zero. Their smooth difference
$d_\epsilon(t)$ is still independent of $r$. Apply the same
integral construction with lower limit an interior fixed
$t_0$ and add the original integral up to $t_0$ as a constant.
The resulting functions have locally Lipschitz gradients.
Their Hessians almost everywhere are those of one or the other
smoothed utility, since only the $tt$ entry changes and the
positive-part derivative equals the original derivative on
the positive set and zero elsewhere almost everywhere.
Thus the Hessians are positive semidefinite. Convolving once
more locally gives convex functions on smaller squares, so
the constructed functions are convex there by passage to
the limit. Finally $d_\epsilon'\to d'$ in local $L^1$ by the
approximate identity property. Thus the original two formulas
are convex in the interior and by continuity on the closed square.
They vanish at zero, are coordinatewise nondecreasing, and
have coordinate Lipschitz bounds one by line integration
and continuity. Measurability in rival reports follows from
difference quotients and integration.

Give the first constructed utility to bidder one and the
second to bidder two, then also use the reverse prescription.
For the first good, at each regular profile
$\max(a,a')+\min(b,b')\le1$ whenever $a+b,a'+b'\le1$,
giving capacity in both prescriptions. For the second good
capacity is unchanged. The almost-everywhere feasible gradients
have a simultaneous truthful repair as in Section~\ref{sec:rule}.
Their sum of utilities across the two prescriptions is the old
sum bidder by bidder, and therefore their total revenues add
to $2\OPT$. Both prescriptions are optimizers. Apply
Lemma~\ref{lem:one48} to the ordered allocations of each bidder.
The maximum equals the minimum almost everywhere. Equality
of normalized utilities follows by integration and of payments
by the payment identity. Optimal utilities already have zero
origin value on almost every rival slice by normalization.
\end{proof}

\begin{corollary}[Symmetry in one good]\label{cor:one48}
An optimizer symmetric in the allocation of just one physical
good under bidder exchange almost everywhere is symmetric in
both marginal rules almost everywhere. It must randomize on
positive volume by Theorem~\ref{thm:gap29}.
\end{corollary}
This is an injectivity conclusion. The proof does not select a
maximizing allocation for the first good. For instance, comparing
an optimizer to its bidder exchange requires first establishing
agreement of one marginal if this theorem is to force symmetry.
\subsection{Testing asymmetry with both singletons and bundles}\label{sec:asymtest48}
\subsubsection{High singleton prices on the separate region}
\label{sec:projection48}
Suppose a deterministic optimizer among all lotteries has a
measurable set $S$ of reports on which both bidders use separate
pricing. Off $S$ their canonical menus coincide. Fix a physical
first item, write $z=(t,r)$, $v=(x,y)$ and let $P_i(z)$ be bidder
$i$'s first price. With $j\ne i$ set
\[
 Q_i(t)=\operatorname*{ess\,sup}_{v\in S:\ P_j(v)<t} x .
\]
Off $S$ write $(P(v),B(v),C(v))$ for the common prices. Define
\[
 m(t,r)=\operatorname*{ess\,sup}_{v\notin S:\
  \max(t-P(v),\,t+r-C(v))>\max(0,\,r-B(v))}x .
\]
Use zero for null suprema. These functions are measurable by
section integration and nondecreasing in $t$ at fixed $r$.
Here $m$ denotes the external first-item constraint only.

\begin{lemma}[High singleton prices on the separate region]\label{lem:high48}
Almost everywhere on $S$ one has
\[
 \begin{array}{ll}
 P_i(t,r)=\max(t,m(t,r)) & (t>A),\\
 P_i(t,r)\le\max(A,m(t,r)) & (t\le A).
 \end{array}
\]
Moreover $P_1=P_2$ on $S$ almost everywhere where $t<1/3$
or $r<1/3$. Both conclusions hold in the other physical order.
\end{lemma}
\begin{proof}
On $S$ the optimal separate first price satisfies
\[
             P_i(t,r)=\max(1/2,m(t,r),Q_i(t)).
\]
Indeed the last two terms are precisely the constraints from
the rival's first awards off and on $S$, up to null ties.
At fixed rival the separate revenue in this coordinate is
$a(1-a)$. Replacing one bidder's prices by the maximizing
choices and keeping all other prices fixed proves the formula.
Off $S$ we also have
\[
             P_i(t,r)\le\max(A,m(t,r),Q_i(t)).
\]
A strict excess permits a small cut in just this singleton
price at fixed second and bundle prices. New first awards
have first value above both constraints, and no second
award can be added. The cut is strictly profitable by
\eqref{eq:cutpremium} and its proof, integrating below the old
price if $C=P_i$. The case formulas in that proof give a strictly negative derivative for $a>A$ with any $B\in[0,1]$, so the lower bound $1/3$ on the other price
suffices. These tests use measurable sections, countably
many strict cuts and the simultaneous repair.

On $S$ simultaneously replace each first price by
\[
 \widehat P_i(t,r)=
 \begin{cases}
 \max(t,m(t,r)),&t>A,\\
 \min(P_i(t,r),\max(A,m(t,r))),&t\le A .
 \end{cases}
\]
Keep separate selling and the old second prices.
The external constraint is respected. Between two reports
in $S$, if both first values exceed $A$ a first sale requires
a strictly larger first value than the rival's. If only one
exceeds $A$, the lower one cannot buy. When both are at most
$A$ there is no new award, up to null ties. This proves
joint feasibility after repair.

A loss can arise only from a rise on $z\in S$, $t>A$,
$P_i(t,r)<t$. For almost every such triple $(t,r,x)$ with
$P_i(t,r)<x<t$, put $v=(x,r)$. Then
\[
     m(x,r)\le m(t,r)<x,\qquad Q_i(x)\le Q_i(t)<x .
\]
We claim $v\in S$. Otherwise the common first price at $v$
is at most $\max(A,x)<t$. At the diagonal $(v,v)$ the
two common menus must have compatible maximizing choices.
Consequently $r-B(v)\ge t-P(v)>0$ is impossible, since
then $r-B(v)>x-P(v)$ would force both bidders to receive
the second good. Thus the buyer of type $(t,r)$ against
$v$ must receive the first good. But the buyer of type
$v$ against $(t,r)$ must also receive it, a contradiction.
Here and in the next comparison we use the actual truthful
mechanism at these profiles. On a full-measure set of rival
reports the canonical menus reproduce utilities at all own
reports, and any chosen deterministic bundle is maximizing.
Almost every triple uses two such reports by Fubini.
This argument does not infer anything on an equal-coordinate
slice from capacity almost everywhere in four dimensions.

It follows that $v\in S$ and $P_j(x,r)\ge t$ by the same
first sale at $z$. But $\widehat P_j(x,r)\le\max(A,x)<t$.
Thus the rise through level $x$ is matched to a cut through
level $t$ for the other bidder. Equality at the old endpoint
is null in triple volume. The matching
$(i,t,r,x)\mapsto(j,x,r,t)$ is injective and preserves
volume. The gain rate $2t-1$ strictly exceeds the cost
rate $2x-1$. Integrating these rates over the crossed
levels shows that any positive area of rises is impossible.
With no such rises, every nontrivial cut strictly helps,
so the stated prices already hold.

Finally $t<1/3$ gives $Q_i(t)=0$ for both bidders.
If $r<1/3$, then $P_i\ge A$ on $S$. Otherwise a small
increase at fixed bundle price gains strictly by
$(2-3P_i)(C_i-P_i)>0$. A new second award replaces a
first purchase, against which the rival could not have
taken the bundle, and $r<1/3$ excludes its second singleton.
For $t\le A$ this gives equality at $\max(A,m(t,r))$
by the proved bound and the separate formula. For $t>A$
the two prices already agree.
\end{proof}
\subsubsection{What must differ between two deterministic bidders?}
\label{sec:orbit48}
For a normalized utility $f$ set
\[
 \mathcal I f(x,y)=f(x,y)-f(x,0)-f(0,y).
\]
This function vanishes for a separate menu at \emph{any}
pair of prices. In general it retains all rectangular differences
of utility and discards the two axis restrictions.

\begin{theorem}[The interaction terms of a deterministic unrestricted optimizer]\label{thm:orbit48}
No deterministic optimizer against unrestricted lotteries can satisfy
\[
              \mathcal I f_{1,z}=\mathcal I f_{2,z}
                        \quad\text{for almost every }z\in D.
\]
Thus at a deterministic optimum there must be a positive area of
rival reports at which the menus differ and at least one is not
separate. This conclusion allows arbitrary discounts, premiums,
asymmetric prices on the separate region and positive utility at
equal reports.
\end{theorem}
\begin{proof}
For deterministic menus, equality of $\mathcal I$ means that
the menus agree or both are separate. Indeed take the mixed
distributional derivative on $(0,1)^2$. Put $k=C-B$ and $l=C-P$.
For a strict discount, the first award at fixed $y$ starts at
$\max(k,\min(P,C-y))$. Thus the derivative is positive line
measure parametrized by $dy$ on the segment
$(C-y,y)$, $l<y<B$. Its endpoints recover $P,B,C$.
For a premium $s=C-P-B>0$ the threshold is
$\min(P+s,\max(P,y+P-B))$. This gives negative line measure
parametrized by $dy$ on $(y+P-B,y)$, $B<y<B+s$,
again identifying all three prices. These descriptions follow
by differentiating the indicator of strict first demand in $y$
against a smooth test function. A nonzero segment has positive
length inside the square even when an endpoint is on a face,
by the canonical bounds. At separation the measure is zero.
Subtracting axis functions does not change this derivative,
proving the assertion.

Suppose the equality in the theorem holds. Put
$S=\{z:\text{both menus are separate}\}$. Then off $S$
both menus coincide. Apply Lemma~\ref{lem:high48} and its
conclusion about the strips next to the axes.

On $S$ assign the smaller of the two first prices to bidder one
and the larger to bidder two, leaving each second price with
its original bidder. Keep both outside menus fixed. This
defines auction $+$, and reversing this sorting defines
auction $-$. These auctions are feasible. Against an outside
menu either original first price works by commonality.
For two separate menus, if one buyer clears the minimum at one report,
the reverse buyer cannot clear the maximum at the other report,
since it could not clear the original opposite price. The
second awards are unchanged. Each separate menu has its bundle
price adjusted to the sum. Sorting preserves the sum of conditional
revenues and hence gives two more unrestricted optimizers.
All these arguments are off null ties, with pointwise repair
preserving the indicated conditional utilities almost everywhere.

Use $\Delta$ for the difference between $+$ and $-$, and take
$j=1$, $i=2$ in Theorem~\ref{thm:dilate48}. Then
\[
 \Delta r_i=-\Delta r_j,\qquad
 \Delta H_j=\Delta r_j,\qquad \Delta Y_i=0,\qquad
 \Delta a_j=\int_S |P_1(z)-P_2(z)|\,dz .
\]
Indeed separate revenue is exactly the sum of the two axis
revenues. The axis term $Y_i$ is determined by limiting
conditional revenue on the two strips, where both auctions
are identical almost everywhere. The sale probability of the first
item at price $P$ is $1-P$. Subtracting the two identities gives
\[
 \Delta r_j=3\Delta r_j+2\Delta r_i
   =\Delta a_j+\Delta r_j .
\]
Thus the integral vanishes. Sorting only second prices proves
their equality as well. The menus now coincide almost everywhere,
contradicting Theorem~\ref{thm:gap29}.
\end{proof}

\begin{corollary}[Equal interactions and lotteries]\label{cor:orbit48}
There exist $\delta,\eta>0$ such that every mechanism of revenue
at least $\OPT-\delta$ satisfies
\[
 C(M)+\int_D\|\mathcal I f_{1,z}-\mathcal I f_{2,z}\|_\infty\,dz\ge\eta .
\]
Here $C(M)$ is the integrated sum of marginal allocation variances.
Thus every optimal mechanism with equal interactions randomizes
on a set of positive probability.
\end{corollary}
\begin{proof}
Repeat the compact joint graph and minimum-cost selection in
Theorem~\ref{thm:gap29}, using the displayed discrepancy instead
of $D_{\rm sym}$. It is continuous on $K^2$ since
$\|\mathcal I f-\mathcal I g\|_\infty\le3\|f-g\|_\infty$.
The resulting zero-cost optimizer would contradict
Theorem~\ref{thm:orbit48}. Each of the four variances is at
most $1/4$ and vanishes at integral allocations, giving the
last assertion.
\end{proof}

\paragraph{A second proof and a stronger identification statement.}
The two sorts in the proof agree in the allocation of the
second good to both bidders. Theorem~\ref{thm:one48} therefore
identifies their first allocations directly. This avoids any
diagonal comparison or high-price assumption.

More generally consider two arbitrary unrestricted optimizers.
Suppose that on each bidder's rival slices their menus are either
identical or both separate, with that partition allowed to depend
on the bidder. The common menus may be randomized. Sort first
prices only where both are separate, using the smaller price for
bidder one and the larger for bidder two, and also form the
reverse sort. On the separate regions give both sorts their
second prices from the same source auction, chosen to have
the larger total contribution of second-price revenue on those
regions, integrated over both bidders. On every remaining slice
keep the common menu. The first awards obey capacity by the
maximum and minimum comparison of Theorem~\ref{thm:one48},
and second awards are those of the chosen source. Average revenue
is at least $\OPT$ since the first-price terms average exactly
and the second-price terms weakly improve. Both sorts are
optimal, so all first prices on the separate regions coincide
by Theorem~\ref{thm:one48}. Exchange goods for second prices.
In particular within the deterministic part of the optimal set,
either the two bidders' axis restrictions alone, or their two
interaction functions alone, determine the entire normalized
auction almost everywhere.

\paragraph{A joint separation from four kinds of symmetry.}
In addition to the interaction discrepancy $D_I$ of
Corollary~\ref{cor:orbit48}, use the sum $D_0$ of the two
integrated sup norm discrepancies of the axis restrictions and
\[
       D_j=\int_D\int_D|\partial_j f_{1,z}(v)
                        -\partial_j f_{2,z}(v)|\,dv\,dz
                   \qquad(j=X,Y).
\]
There are $\delta,\eta>0$ such that all mechanisms earning
at least $\OPT-\delta$ satisfy
\[
              C(M)+\min(D_0,D_I,D_X,D_Y)\ge\eta .
\]
Indeed each integrand after the inner integration is continuous
on the compact utility pairs, by uniform convergence on the
axes and almost-everywhere convergence of gradients under
uniform convergence of convex functions. Apply the proof of
Corollary~\ref{cor:orbit48} separately to the four discrepancies
and take the minimum of the constants. The zero sets are
excluded by Theorems~\ref{thm:axisunique48}, \ref{thm:orbit48}
and Corollary~\ref{cor:one48}. One must first choose a single
discrepancy on a subsequence. This is a minimum of four integrals,
not an integral of a pointwise minimum.

\paragraph{Randomizing only the price of the pair.}
Suppose in a globally optimal auction each conditional utility
is a mean of deterministic canonical menus (each bundle price at least both singleton prices) with two fixed singleton prices,
as in the first paragraph of Section~\ref{sec:free42}.
Both fixed prices may depend on bidder and rival report.
The opposite bundle quantiles used there give deterministic
global optimizers for almost every rank. Fix one such rank.
Theorem~\ref{thm:axisunique48} identifies every other good rank
with it up to null sets of rival reports. By joint measurability
of the quantiles and Fubini, the conditional law of the canonical
bundle price is therefore a point mass on almost every slice.
Thus any allocation randomization of positive volume in an optimizer
cannot arise solely from mixing bundle prices at fixed singletons.
\subsubsection{Why the high-price projection need not work at low prices}
\label{sec:fixed48}
The following is a counterexample to a projection step with
specified outside menus. Here the common outside menus are
truthful and feasible, and the separate menus are optimal
among arbitrary separate replacements on the designated set.
No conditional optimality against lotteries is claimed.

Put $A=2/3$ and
\[
     S=\{(t,r):1/2<t<A,\quad 1/2<r<1/2+(2t-1)^2\}.
\]
Off $S$ prescribe both bidders' menus with prices
\[
       P=.9+.1t,\qquad B=1,\qquad C=1.8+.2t .
\]
On $S$ use separate prices $P_1=1/2$, $P_2=A$ and
$B_1=B_2=r$. These rules are feasible. Indeed off $S$
the second good is sold only together with the first, up
to ties, and the first threshold is at least
$.8+.2t\ge t$. In particular a buyer of true type in $S$
buys nothing against an outside report. Inside $S$ only
bidder one buys the first good and the higher second value
wins the second good. Ties can be repaired as usual.
The external first pressure is zero throughout $S$.

For completeness, consider arbitrary feasible separate
replacements on $S$. Use prices in $[1/2,1]$, since truncating
a lower singleton price upwards to $1/2$ only removes demand
and increases conditional revenue. On a first-value section
of positive length $l(t)$ put $q_i(t)$ equal to the essential
infimum of bidder $i$'s first price there. By Fubini, for
almost every distinct pair $x,t$ of such first values,
\[
           q_1(t)<x\quad\Longrightarrow\quad q_2(x)\ge t
\]
and conversely with the bidders interchanged. Replacing
prices on such a section by the infima weakly improves
revenue and preserves feasibility almost everywhere.
Outside interactions impose no additional restriction.

The first-price revenue at $a$ is
$a(1-a)=\int_a^1(2x-1)\,dx$. Contributions from $x>A$
are individually maximized in the proposed rule. For
$1/2<x<t<A$ the combined contributions at $(t,x)$
and $(x,t)$ are at most
\[
        (2x-1)l(t)+(2t-1)l(x).
\]
Indeed $l(t)=(2t-1)^2$ so the first weight is larger.
Each award of this larger weight excludes one of the two
smaller ones by the displayed implication. Both larger
awards cannot occur since that would force both $q_i(t)<t$
on a positive-length set, impossible by taking two points
of the set in a sufficiently short interval with uniform strict
margins. The proposed prices attain the bound pointwise.
For the second good the section length in $r$ is decreasing
on its support $(1/2,1/2+1/9)$, so the corresponding larger
weight is realized twice by giving the item to the higher
second value. Values above the support contribute in full,
and those below the support are irrelevant since the lowest
admissible price is $1/2$. Hence this rule is optimal among
all separate replacements on $S$.

Even imposing equality of only the first
prices forces $q_1(t)=q_2(t)\ge t$ almost everywhere.
The first-good revenue loss on replacing the priority rule
by the best common rule is exactly
\[
 \int_{1/2}^A(2t-1)^2
  [2(t-1/2)^2-(A-1/2)^2]\,dt
    =\tfrac4{15}(A-1/2)^5>0.
\]
Thus even optimal separate replies for the given outside
menus cannot always be made common. The outside menus of this
example are fixed by construction. They have no claim to
unrestricted optimality.
\subsubsection{When a common bundle field also forces common singleton prices}
\label{sec:rankshift48}
A translation in one coordinate gives a second stationarity
identity. Unlike the dilation, it involves the top edge.
We need only the deterministic setting of Theorem~\ref{thm:dilate48}.

\begin{lemma}[Revenue with a common bundle field]\label{lem:rankshift48}
Suppose $j$ has discounted menus and $P<1$ almost everywhere.
Let $a_{jX}$ be the probability that $j$ receives the first
good. Write $W(r)$ for the maximum responding revenue under
no first awards and no second awards on $\{v:r>C(v)-P(v)\}$,
with both restrictions almost everywhere. Then
\begin{align*}
 a_{jX}+\int_D B(1-B)\,dv+\int_0^1U_Y(r)\,dr
 &=\int_D[C-(C-P)^2]\,dv+\int_0^1W(r)\,dr,\\
 \operatorname*{ess\,lim}_{t\uparrow1}R_i(t,r)&=W(r)
                  \qquad\text{for almost every }r .
\end{align*}
Here and below conditional maximum revenues allow lotteries.
\end{lemma}
\begin{proof}
As $t$ increases with $r$ fixed, the reverse demands are
nested up to null ties by discount. At the top they converge
almost everywhere to first demand one and second demand
$\mathbf1_{r>C-P}$, since $P<1$ and $C-B\le P$. Hence the
conditional revenue $R_i(t,r)$ has a nonincreasing version
for almost every $r$ and its essential limit is at least
$W(r)$. Take a sequence of regular levels tending to the
top and a convergent subsequence of their price triples.
The limiting utility is feasible at the top by almost
everywhere convergence of gradients and of the opposing
demands. Continuity of conditional revenue gives the reverse
inequality and hence the trace formula. In particular the
limiting menu is a separate menu selling only the second
good, with first price one and second price equal to its
bundle price minus one. Indeed its first derivative in the
first coordinate vanishes almost everywhere, so it is
independent of that coordinate by continuity and absolute
continuity on almost every horizontal segment.

Translate the first coordinate of the report of $j$ by $h$
of either sign. Use the original four options of $j$ at
$(t+h,r)$, subtracting $h$ from each price of an option
containing the first good. For $|h|<1/3$ prices stay
nonnegative. In the original square in translated coordinates
copy the old responding menu of $i$. For $t+h<0$ only the
second singleton can sell, at $r>B$. Use a maximizing reply
for $U_Y(r)$. For $t+h>1$ the first item always sells and
the second sells exactly at $r>C-P$ off ties. Use a maximizing
reply for $W(r)$. As in the dilation the maximizing choices
are measurable, and capacity holds almost everywhere before
repair.

Before the price subtraction the mean receipts of $j$ on
the first-coordinate lower and upper edges, respectively,
are
\[
            \int_D B(1-B)\,dv,\qquad
            \int_D[C-(C-P)^2]\,dv .
\]
For the upper formula combine the payments $P$ below $C-P$
and $C$ above. Inward strip averages converge to these same
values by bounded convergence, including at the lower edge
when $C=B$, since an added bundle in the limit then pays
exactly $B$. For $i$ the corresponding strip limits are
$\int U_Y$ and $\int W$ by Theorem~\ref{thm:dilate48} and the
top trace. Thus the two-sided derivative of total revenue at
zero is the sum of the two upper values minus the two lower
values minus $a_{jX}$. Optimality sets it to zero.
\end{proof}

\begin{theorem}[Singleton prices from a common bundle field]\label{thm:rankshift48}
Suppose a deterministic unrestricted optimizer has discounted
menus with $C_1=C_2=C$ and both singleton prices strictly
below one almost everywhere. Suppose also, only where the
corresponding two singleton prices differ, that
\[
  P_1+P_2<C+2/3,\qquad
  B_1+B_2<C+2/3
\]
respectively, almost everywhere. Then the bidders have the
same canonical menus almost everywhere. In particular it
suffices for singleton prices above $2/3$ to be common,
with no comparison to the rival's values.
\end{theorem}
\begin{proof}
Mix the auction with its bidder exchange and apply the common
rank argument of Theorem~\ref{thm:rank42}. We obtain two
deterministic unrestricted optimizers with unchanged common
bundle price, exchanged by swapping bidders. Denote by
$P_-\le P_+$ and $B_-\le B_+$ the pointwise extrema.
For a designated bidder $j$ the two respective menus are
$(P_-,B_+,C)$ and $(P_+,B_-,C)$. For either good the two
terms $\int W$ of Lemma~\ref{lem:rankshift48} coincide.
Indeed for almost every remaining coordinate choose common
regular levels tending to one and a subsequence on which
both responding price triples converge. Their bundle prices
agree at every chosen level. The trace proof gives two
separate limiting menus selling only the other good, at
the same price because the limiting bundle price is common.
Thus the limiting revenues agree.

In the first-good comparison the first of the two menus has
weakly larger $U_Y(r)$ for every $r$, since its price $B_+$
forbids second sales on a smaller set. For the first menu
minus the second, the difference in
\[
                 a_{jX}+\int_D[B(1-B)-C+(C-P)^2]\,dv
\]
must therefore be nonpositive. The first sale probability
at a fixed discounted menu is
\[
          1-P+\int_{C-B}^{P}(1-C+x)\,dx .
\]
Consequently the displayed functional has pointwise price
derivatives $-3(C-P)$ and $2-3B$ at fixed $C$. These formulas
are separable in the two prices, so differences can be evaluated
by integration even if not all intermediate price pairs in
the enclosing rectangle are discounted. We obtain
\[
     \int_D\left[
         \int_{P_-}^{P_+}3(C-u)\,du+
         \int_{B_-}^{B_+}(2-3u)\,du\right]dv\le0 .
\]
Interchange goods and take the opposite difference of menus.
Adding the resulting inequality to this one gives
\[
     \int_D\left[
         \int_{P_-}^{P_+}(2+3C-6u)\,du+
         \int_{B_-}^{B_+}(2+3C-6u)\,du\right]dv\le0 .
\]
The first inner integral is exactly
$(P_+-P_-)[2+3C-3(P_++P_-)]$, and similarly for the other.
Thus each is strictly positive on a nondegenerate interval
by hypothesis. Both intervals must be degenerate almost
everywhere. Finally if varying prices are at most $2/3$,
the smaller is strictly below $2/3$ while the larger is
at most $C$.
\end{proof}
\subsubsection{Removing bundle dominance from the one-fixed-price coupling}
\label{sec:quantile48}
The next result applies to conditional mixtures with varying
bundle prices, even when the two original draws from their
respective kernels need not fit together. It also yields a
uniqueness result when the single remaining upgrade is small.

\begin{theorem}[The one-fixed-price class without bundle dominance]\label{thm:quantile48}
Every conclusion of Theorem~\ref{thm:free42} holds after
deleting $C\ge t+r$ entirely. Keep the discount assumption
and the fixed singleton price of the same physical good $Y$
on each slice. The fixed prices may differ across bidders.
\end{theorem}
\begin{proof}
The canonical bounds, the first-good comparison and the
revenue identity in that proof do not require sum dominance.
For clarity, the first award is the union
$\{P<x\}\cup\{C<x+\min(y,B)\}$. Coupling the increasing
quantiles nests the two events, minimizing its probability.
The two bidders use opposite ranks, so the two award intervals
are disjoint up to null sets by original mean capacity.

If neither buyer beats its fixed second price, either must
get a bundle to receive the second good. They cannot both
do so by the first-good result. If a buyer beats its fixed
second price, it always receives the second good by discount.
The other buyer, say $(x,y)$, must therefore have had zero
second demand almost surely in its original kernel. This means
$y\le B$ and $C\ge y+\min(x,P)$ almost surely. These
inequalities persist under increasing quantiles by stochastic
order. Thus either way the second good is feasible. Integrate
over profiles and ranks to discard ties and apply the same
repair as in Theorem~\ref{thm:free42}.
\end{proof}

\begin{theorem}[Two optimizers with the same second-price field]\label{thm:quantileunique48}
Compare two discounted deterministic unrestricted optimizers
with the same $B$ field for each bidder. Assume $P<1$ almost
everywhere. On each bidder's rival slices write $P_-,P_+$
and $C_-,C_+$ for the increasing orders of the two first
and the two bundle prices. Suppose almost everywhere
\[
 \frac{(C_--P_-)+(C_+-P_+)}2\le A
\]
on the set where $C_-<C_+$. Assume in addition that wherever
the two prices move in strictly opposite directions across the
two auctions, $P_-+P_+\le 2A$. Then the auctions agree in
normalized menus almost everywhere. Neither bundle dominance
nor a comparison of $P$ with the rival's first value is needed.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{thm:quantile48} to the equal mixture.
Conditional revenue cannot decrease on average. Indeed on
a crossing of $P,C$ the change is
\[
 \tfrac12(C_+-C_-)(P_+-P_-)
          [2-\tfrac32(P_++P_-)]\ge0,
\]
and elsewhere it vanishes. Both sorted auctions are optimal.
Fix bidder $j$ and subtract from its low-price comparison
the high-price comparison. The opposite bidder has the high
prices in the former, low in the latter. In
Lemma~\ref{lem:rankshift48} the lower-edge terms agree since
$B$ is unchanged. The difference of the upper response terms
$\int W$ is nonpositive. To verify this, take common regular
sequences approaching the top as in that lemma. The limiting
responding menus sell only $Y$, with ordinary price equal
to the limiting bundle price minus one. Both prices are at
least $1/2$, since raising a lower one to $1/2$ only removes
awards and strictly improves revenue in the top conditional
problem. The first price of $Y$ in this comparison is the
larger one by the order of the opposite bundle prices. This
proves the sign.

At fixed $B$, write $a_X$ for the first sale probability
at a menu and $l=C-P$. The derivatives of
$a_X+l^2-C$ in $P,C$ are $-3l,3l-2$, respectively,
using the sale formula in Theorem~\ref{thm:rankshift48}.
Integrate on the straight line between the sorted endpoints.
For $\bar l=((C_--P_-)+(C_+-P_+))/2$ the shift identity gives
\[
 \int_D[3\bar l(P_+-P_-)+(2-3\bar l)(C_+-C_-)]\,dv
      \le0 .
\]
Every term is nonnegative. Hence a positive difference in $P$
requires $\bar l=0$, which requires both $C_-=P_-$ and
$C_+=P_+$, and therefore a positive difference in $C$.
The second term is then strictly positive, impossible.
Thus both original $P$ fields agree. Use
Theorem~\ref{thm:axisunique48} to conclude.
\end{proof}

In particular the theorem applies to a discounted deterministic unrestricted optimizer and its bidder
interchange when $B$ is common, $P<1$, both upgrades $C-P$
are at most $2/3$, and the first and bundle prices are ordered
together. Bidder symmetry would then contradict
Theorem~\ref{thm:gap29}. This test leaves open large upgrades,
prices equal to one, and high first-price crossings.
\subsection{Local behavior of dual prices and conditional revenues}\label{sec:local48}
\subsubsection{A dual with a positive semidefinite matrix of measures}
\label{sec:stress48}
The zero-surplus dual in Corollary~\ref{cor:zeroprofitprices}
uses an inequality for every convex menu, with a tie convention.
We give a differential form using only linear identities and
positivity of measures. All derivatives below are with respect
to the two own coordinates, unless specified. Write
$X=D^2$ (in this section $X$ no longer denotes the first good), let $\lambda$ be area on $D$, and use the signed measure
\[
 \rho=\delta_{(0,0)}+
   \delta_1\otimes{\rm Leb}+{\rm Leb}\otimes\delta_1-3\lambda
\]
on $D$, with $\mathrm{Leb}$ length on $[0,1]$. Thus $\rho$ has
zero mass and zero first moments. Its integral on a normalized
utility is the conditional revenue.

\begin{theorem}[A dual with a matrix of measures]\label{thm:stress48}
The unrestricted optimum is the attained minimum of
$\pi_1(X)+\pi_2(X)$ over the following finite Borel measures.
The two nonnegative item prices $\pi_j$ are common to the bidders.
Each bidder $i$ also has two nonnegative measures $\xi_{ij}$
on $X$, supported on its own face $v_j=0$, and a symmetric
positive semidefinite $2$ by $2$ matrix of measures $G_i$ on $X$.
The latter means that $n^{\mathsf T}G_i n$ is a nonnegative
measure for every $n\in\mathbb R^2$.
For every smooth real test $\phi(v,z)$ on the closed cube,
in the appropriate own and rival order, require
\begin{equation}\label{eq:weak48}
 \sum_j\int_X \partial_j\phi\,d(\pi_j-\xi_{ij})
      -\int_X\phi(v,z)\,\rho(dv)\lambda(dz)
       =\int_X \nabla^2\phi:dG_i .
\end{equation}
Here $:$ denotes the sum of all entrywise products.
In particular, only polynomial tests with rational coefficients
are needed. Any minimizing pair from
Corollary~\ref{cor:zeroprofitprices} can be used as the prices.
\end{theorem}
\begin{proof}
For the last statement fix those prices. For one bidder map the
space of smooth real tests into the product of the continuous
functions on its two lower faces and the continuous symmetric
matrix fields on $X$, by
\[
 T\phi=\left((\partial_j\phi|_{v_j=0})_{j=1,2},\nabla^2\phi\right).
\]
Use pointwise nonnegativity on the scalar components and the
positive semidefinite order on the matrix component. If $T\phi\ge0$,
then $\phi$ is convex on every own square. Its derivative in
each coordinate is nonnegative, since it starts nonnegative on
the corresponding lower face and is nondecreasing along that
line. Subtract $\phi(0,z)$ and divide by a sufficiently large
constant to obtain utilities in $K$ with the smooth gradients
as supporting slopes. Apply \eqref{eq:fullcover}, bounding the
minimum charge by the charge of these slopes. Thus
\[
 \mathcal L(\phi)=\sum_j\int_X \partial_j\phi\,d\pi_j
          -\int_X\phi\,d(\rho\otimes\lambda)\ge0 .
\]
The functional vanishes on $\ker T$ by both signs, so it is a
positive functional of $T\phi$. The range contains the order
unit $\mathbf e=(1,1,I)$ from $\sum_j(v_j+v_j^2/2)$.
In the maximum of the two uniform norms and the uniform matrix
operator norm, its norm is exactly its value on $\mathbf e$.
Extend with unchanged norm by Hahn--Banach. The extension is
positive, since $0\le W\le\mathbf e$ implies
$\|\mathbf e-W\|\le1$. The Riesz representation theorem gives
the required measures, taking the two equal off-diagonal
entries to be half the representing measure for the single
off-diagonal variable. Positivity on nonnegative scalar multiples
of $nn^{\mathsf T}$ gives the stated matrix positivity.

Conversely approximate any normalized feasible mechanism by
smooth mechanisms as in Section~\ref{sec:measuredual}.
Take independent smooth offset densities supported in
$(0,\epsilon)^2$ obtained by scaling a fixed compactly
supported smooth probability density, and use the same pair of
offsets for both bidders. Replace own and rival reports by
$(1-\epsilon)(v,z)$ plus these offsets, average the allocations,
and divide the averaged utility difference from the shifted own
origin by $1-\epsilon$. Normalization, truthfulness, capacity
and convergence of revenue follow as in that section.
The convolutions are smooth near the closed cube and the
gradients are the averaged allocations. Applying \eqref{eq:weak48}
to the two smooth utilities expresses the difference between
the dual objective and their total revenue as the sum
\begin{equation}\label{eq:gap48}
 \sum_j\int_X (1-a_{1j}-a_{2j})\,d\pi_j
  +\sum_{i,j}\int_X\partial_j u_i\,d\xi_{ij}
  +\sum_i\int_X\nabla^2u_i:dG_i .
\end{equation}
All terms are nonnegative, by capacity, monotonicity and
convexity. For the matrix term one may take densities relative
to the trace measure, which are positive semidefinite almost
everywhere by testing rational directions. Taking the limit
proves the upper bound. Finally multivariate Bernstein polynomials
approximate a smooth function together with its first two
derivatives uniformly on the cube. Indeed the differentiated
Bernstein sums use scaled forward differences, which approximate
the corresponding derivatives uniformly by continuity, times
factors tending to one. Approximate the finitely many coefficients
of each polynomial by rationals in the same norm.
\end{proof}

There are exact consequences of \eqref{eq:weak48} on every line
of projection. For bidder $i$ disintegrate over the rival
measure $\nu_i$ in Corollary~\ref{cor:zeroprofitprices}, writing
$\alpha=d\lambda/d\nu_i$ and using the same measure symbols for
the conditional measures on the own square.
This is legitimate for all the extra measures. Indeed applying
\eqref{eq:weak48} to $v_j$ and $v_j^2/2$, each multiplied by
an arbitrary smooth rival test, gives
\[
 \xi_{ij}(D)=\pi_j(D),\qquad
 (G_i)_{jj}(D)=\int v_j\,d\pi_j-\alpha/6 .
\]
These identities first hold as identities of rival marginals,
giving absolute continuity by trace domination. Testing products
of rational polynomials in both variables gives the conditional
identity for every smooth own test on a common conull set.

\begin{proposition}[Projections of the dual matrix]\label{prop:projection48}
On these slices, for every $n\in\mathbb R^2$, the image of
$n^{\mathsf T}G_i n$ under $v\mapsto n\cdot v$ has density
\[
 H_n(s)=\sum_j n_j(\pi_j-\xi_{ij})\{n\cdot v>s\}
        -\alpha\int(n\cdot v-s)_+\,d\rho(v).
\]
This right-continuous expression is nonnegative at every $s$.
In particular the projection of $(G_i)_{jj}$ onto $v_j$ has
density $\pi_j\{v_j>s\}-\alpha s(1-s)$ for $0<s<1$.
If the conditional utility of an optimizer has a summand
$c(n\cdot v-p)_+$ with $n\ge0$, $p\ge0$, $c>0$, and the
remainder is convex, nondecreasing, normalized and Lipschitz,
then on almost every such slice
\[
 H_n(p)=0,\qquad
 \sum_j n_j\xi_{ij}\{n\cdot v>p\}=0 .
\]
Here the summand and remainder may vary across slices.
\end{proposition}
\begin{proof}
Test the conditional identity with $g(n\cdot v)$ and write $g$
as its affine part plus the integral of $(\cdot-s)_+g''(s)$
on a compact interval strictly containing the projection.
Affine parts vanish by the mass and moment identities.
Fubini gives the stated density since $g''$ may be any smooth
test there. Right continuity gives pointwise nonnegativity.

The smooth conditional inequality from \eqref{eq:weak48}
implies \eqref{eq:fullcover} by the approximation in
\eqref{eq:cheapest}. Indeed continuous convex gradients may
first be smoothed by interior shifts, with uniform convergence
of the gradient and utility. Hence every minimizing tuple
has the zero-surplus property. By the directional formula
in Section~\ref{sec:faces} the minimum charge is additive on
a sum of monotone convex Lipschitz utilities, scaling each into
$K$ as necessary before using the formula. Both summands
therefore attain equality in the conditional cover on every
regular optimal slice. The minimum charge of the hinge integrates
to $c\sum_j n_j\pi_j\{n\cdot v>p\}$. This and the formula for
$H_n$ prove the two equalities.
\end{proof}
\subsubsection{Two-sided tangency at posted prices}
\label{sec:tangent48}
Continue with the prices and optimizer of
Theorem~\ref{thm:noties48}. For a fixed bidder and item write
$x=v_j$, $\nu=\nu_i$, $\alpha=\alpha_i$ and
$\pi_{j,z}=w_j(\cdot,z)\kappa_{i,z}$. The univariate
conditional slack is
\[
 g_z(t)=\pi_{j,z}\{x>t\}-\alpha(z)t(1-t)\ge0,\qquad 0<t<1 .
\]
Its nonnegativity follows directly by offering just that item.
For an optimal separate menu with price $p$ it must vanish at $p$.
An additional consequence of the joint capacity constraints is
that it has zero derivative there, even though $\pi_{j,z}$
need not have a density.

\begin{theorem}[Tangency at posted prices]\label{thm:tangent48}
Suppose on a Borel set of rival reports the optimal utility
has the form
\[
 f_z(v)=c(z)(x-p(z))_++b_z(v),
\]
with Borel $c>0$, $0<p<1$ and $b_z$ convex, nondecreasing,
normalized and Lipschitz. Then for $\nu$-almost every such $z$,
for every $\eta>0$, as $h\downarrow0$,
\[
 g_z(p)=0,\qquad
 \sup_{|t-p|\le h}g_z(t)=o(h^{3/2-\eta}).
\]
In particular each of the two adjacent intervals of length $h$
has $\pi_{j,z}$-mass
\[
 \alpha(z)(2p-1)h+o(h^{3/2-\eta})
\]
under the projection to $x$, regardless of endpoint conventions.
Thus $p\ge1/2$ when $\alpha>0$, and for $p>1/2$ and
$\alpha>0$ the rival must receive the item on a set of positive
price measure immediately below the threshold whenever bidder
$i$ has zero allocation there.
\end{theorem}
\begin{proof}
Work first on a subset $E$ on which $c\ge d$,
$d\le p\le1-d$ for some fixed $d>0$. Apply the perturbation
of Theorem~\ref{thm:noties48} with $\epsilon<d/2$.
The perturbed conditional utility is the sum of the perturbed
normalized remainder and
\[
 \frac{c}{2\epsilon Z}\int_{-\epsilon}^{\epsilon}
       \left(x-\frac{p-s}{1-s}\right)_+\,ds .
\]
Indeed the reflected part cannot exceed $p$, and the affine
factor $1-s$ cancels the density denominator. The remainder
stays convex and nondecreasing by the paired argument of that
theorem, applied to the remainder alone (or using its one-sided
derivatives). It remains Lipschitz. The charge less scaled
revenue is nonnegative on each of these terms by scaling into
$K$, and adds across them by the directional formula in
Section~\ref{sec:faces}. It also commutes with this integral of
hinges by dominated convergence in that same formula.
The integrated nonnegative gap over all slices for this bidder
is bounded by the joint revenue loss, by capacity and the
other bidder's cover. Consequently
\[
 \int_E\frac{c}{2\epsilon Z}
 \int_{-\epsilon}^{\epsilon}
     g_z\left(\frac{p-s}{1-s}\right)\,ds\,d\nu(z)
      =O(\epsilon^2).
\]
The change of variable has absolute derivative
$(1-p)/(1-s)^2$ bounded above and below in terms of $d$.
Taking $\epsilon=4h/d$ for small $h$ gives
\[
 \int_E\int_{p-2h}^{p+2h}g_z(t)\,dt\,d\nu(z)=O_d(h^3).
\]
For $a\le t$ the monotonicity of the price tail gives
$g_z(t)\le g_z(a)+t-a$. Average this inequality in $a$
from $t-h^{3/2}$ to $t$. For $|t-p|\le h$ this bounds the
supremum by $h^{3/2}/2$ plus $h^{-3/2}$ times the last
inner integral. The supremum is measurable by right continuity,
using rational offsets and the right endpoint. Its integral
over $E$ is $O_d(h^{3/2})$. On dyadic $h$ divide by
$h^{3/2-\eta}$ and sum. Almost everywhere convergence to zero
follows by summability, then the bound extends to all small
$h$ by monotonicity of the supremum. Use countably many $d$
and $\eta$ tending to zero. The mass formula follows by
subtracting tails at $p$ and $p\pm h$, using left limits
for closed endpoints. The statement about the rival follows
by capacity equality at the item price.
\end{proof}
\subsubsection{A local bound on the overlap of curvature and the dual measures}
\label{sec:curvature48}
Fix a minimizing tuple from Theorem~\ref{thm:stress48} and a
normalized Borel optimizer. Use the own square variable $p$,
the rival report $z$ and the conditional measures relative
to $\nu=\nu_i$ for a fixed bidder $i$. Write $G_z$ for the
conditional matrix measure, $f_z$ for the utility and
$F_z=\nabla^2 f_z$ for its distributional Hessian on $D^\circ$.
This is a locally finite positive semidefinite matrix of measures.
Indeed each directional second derivative is a positive distribution
by nonnegativity of second differences, hence a positive measure;
polarization gives the matrix. It is a Borel kernel locally by
testing smooth compactly supported functions and approximation.
Set
\[
 B(p)=\operatorname{diag}(1-p_1,1-p_2),\quad
 \widehat G_z(dp)=B(p)^{-1}G_z(dp)B(p)^{-1},\quad
 \widehat F_z(dq)=B(q)F_z(dq)B(q).
\]
For a product of two matrix measures the colon means summation
of the products of corresponding entries. This gives a nonnegative
measure for two positive semidefinite matrices of measures, as
is seen by taking densities relative to their respective traces.

\begin{theorem}[Overlap of curvature and charges]\label{thm:curvature48}
For every compact $K_0\subset D^\circ$, as $h\downarrow0$,
\[
 \int\!\!\int_{p\in K_0}
      \int_{\|p-q\|_\infty<h}
       \widehat G_z(dp):\widehat F_z(dq)\,d\nu(z)=O_{K_0}(h^4).
\]
There is also a bound for slack $S_j(q,z)=1-\sum_k a_{kj}(q,z)$,
with profiles written in bidder $i$'s order:
\[
 \int_{p\in K_0}
      \int_{\|p-q\|_\infty<h} S_j(q,z)\,dq\,d\pi_j(p,z)
       = O_{K_0}(h^4).
\]
No regularity of the menus as functions of rival reports is needed.
\end{theorem}

\begin{proof}
First, for any conditional utility $f\in K$ smooth on a
relatively compact open set $U\subset D^\circ$ one has
\[
 \int_U \nabla^2 f:dG_z
 \le \int_D m(f,v,w)\,d\kappa_{i,z}(v)-\alpha(z)r(f)
\]
on the common conull set of the conditional dual identity.
To verify this, the approximations in \eqref{eq:cheapest} may
be taken to converge in $C^2$ on each compact subset of $U$.
In fact on such a subset the unique maximizer defining
$g_\delta(y)$ there is $\nabla f(t)$, where
$t+\delta^2\nabla f(t)=y$. This follows from the implicit
function theorem for small $\delta$ and the supporting
inequality at $t$: the candidate maximizes because
$P_f(q)\ge t\cdot q-f(t)$ with equality at $q=\nabla f(t)$.
Thus $g_\delta$ converges locally in $C^2$ to $f$, also after
the polynomial shift and correction with fixed polynomial.
The resulting global $C^1$ approximations can then be smoothed
by interior contraction and convolution, with global $C^1$
convergence and local $C^2$ convergence on these compact sets.
For a fixed compact set apply the conditional identity to these
smooth approximations, retain only its nonnegative matrix term
on that set, and take limits, first of the smoothing, next of
$\delta$, then of the polynomial approximation error in
$L^1(\kappa_{i,z})$ as in \eqref{eq:cheapest}. Exhausting $U$
gives the claim.

Apply the change in Theorem~\ref{thm:noties48} successively
and independently to both coordinates of this bidder only.
Use the smooth density proportional to
$\epsilon^{-1}k(s/\epsilon)/(1-s)$ in each, for a fixed
even smooth probability density $k$ supported in $(-1,1)$
and positive on $[-1/2,1/2]$. The same feasibility proof applies.
The loss bound holds as well: this perturbation can be
analyzed by pairing $s$ with $-s$, conditional on $|s|$.
For $a=|s|$ the probabilities of $a,-a$ are $(1+a)/2,(1-a)/2$.
The density of the transformed uniform report above $a$ is
$(1+a)/(2(1-a))+(1-a)/(2(1+a))=1+O(a^2)$ and below $a$
it is $(1-a)/(1+a)=1+O(a)$. Thus the loss at each step
is at most $O(\epsilon^2)$ uniformly across the intervening
mechanisms. The expected ordinary slack at the shifted profile
is pointwise no larger than the final slack, by the same paired
comparison at both steps.

On any fixed open neighborhood $U$ of $K_0$ with closure in
$D^\circ$, for small $\epsilon$ there is no reflection. Write
$L_\epsilon(p,q)$ for the density of the transformed own report
$q=p+B(p)s$, with $s$ now the pair of perturbations. This is
smooth there and at least $c_{K_0}\epsilon^{-2}$ for $p\in K_0$,
$\|q-p\|_\infty<c_{K_0}\epsilon$, reducing the constant if
necessary. The perturbed utility $\widetilde f_z$ on $U$ is
the average of $f_z(q)$ up to an additive constant. It is smooth
there, and
\[
 \nabla^2\widetilde f_z(p)
 = B(p)^{-1}
       \left[\int L_\epsilon(p,q)\,\widehat F_z(dq)\right]
           B(p)^{-1}.
\]
For smooth $f_z$ this is the chain rule, since
$1-s_j=(1-q_j)/(1-p_j)$. For general $f_z$, approximate on
a slightly larger neighborhood by convolutions. Their Hessians
converge as distributions, while differentiating the smooth
kernel gives convergence of the left side.

The integrated conditional gap of this bidder, as well as
the integrated item slack at its price, is bounded by the
joint revenue loss. Apply the first paragraph to the changed
utility and substitute the Hessian formula. The lower bound
on the kernel and nonnegativity give the first estimate with
$h=c_{K_0}\epsilon$. The same argument using expected ordinary
slack gives the second.
\end{proof}

In particular suppose on an open own rectangle the utility for
$z$ in a Borel set $E$ is affine plus $c(z)(v_j-P(z))_+$,
with $c(z)$ bounded below by a positive constant and the functions
Borel. Then on every compact subrectangle $K_0$,
\[
 \int_E (G_z)_{jj}\{p\in K_0: |p_j-P(z)|<h\}\,d\nu(z)=O(h^3).
\]
Indeed the curvature is $c(z)e_je_j^{\mathsf T}$ times length
on the switch line. A square of radius $2h$ about each displayed
point captures at least $2h$ of that length within the open
rectangle, and the diagonal factors are bounded away from zero.
This conclusion applies to a local switch even when the utility
has no global posted-price summand.
\subsubsection{Variation in revenue as a function of the rival's report}
\label{sec:bv48}
Write $R_i(z)=r(u_i(\cdot,z))$. Ordinary measurability of a
mechanism alone gives no uniform rate of continuity in the
rival's report, even on average. At optimality there is such a
rate. The following conclusion uses neither price dominance
nor bundle discounts.

\begin{theorem}[Variation of revenue in the rival's report]\label{thm:bv48}
For any optimizer, every compact $K_0\subset D^\circ$ and
$\|a\|_\infty=h$ sufficiently small,
\[
  \int_{K_0}|R_i(z+a)-R_i(z)|\,dz\le C_{K_0}\sqrt h .
\]
If the other bidder has deterministic allocations almost
everywhere, the right side improves to $C_{K_0}h$, and
$R_i$ belongs to $BV_{\rm loc}(D^\circ)$. Both constants can
be chosen independently of the optimizer.
\end{theorem}

\begin{proof}
Use Borel representatives and minimizing prices from
Corollary~\ref{cor:zeroprofitprices}. For a fixed shift use
the conditional cover against the menu from $z+a$ and
subtract equality at $z$. Write $b_j(z,v)$ for the other
bidder's allocation of good $j$ at own report $z$, and
use the prices $\pi_{j,z}$ of Section~\ref{sec:tangent48}.
Since positively priced capacity is exhausted at the
unshifted profile and the actual allocations are feasible at
the shifted profile, we obtain
\[
 \alpha_i(z)[R_i(z+a)-R_i(z)]
 \le \sum_j\int [b_j(z,v)-b_j(z+a,v)]\,d\pi_{j,z}(v)
\]
for $\nu_i$-almost every $z$ with $z+a\in D$.
In particular the positive part on the left is bounded by
the sum of the integrals of the absolute differences.
Integrating against $\nu_i$ recovers the ordinary Lebesgue
integral of the positive part of the revenue change. The
negative part is treated by the opposite shift on a slightly
larger compact set.

To control the integrals on the right, take $\delta>0$
small and write $g$ for the other bidder's utility at fixed
$v$. By the supporting inequalities and the coordinate
Lipschitz bounds,
\begin{align*}
 b_j(z+a,v)&\le
 \frac{g(z+a+\delta e_j)-g(z+a)}{\delta}
 \le b_j(z+\delta e_j,v)+4h/\delta,\\
 b_j(z+a,v)&\ge b_j(z-\delta e_j,v)-4h/\delta .
\end{align*}
By monotonicity the oscillation between the two outside
allocations integrates against $\pi_j$ to $O_{K_0}(\delta)$
on $K_0$, by \eqref{eq:osc48} with $\epsilon$ a fixed
multiple of $\delta$ large enough for that compact set.
Taking $\delta=\sqrt h$ proves the first bound.

For deterministic allocations almost everywhere we may zero
the other bidder's menu on its null set of exceptional rival
slices; this preserves optimality and feasibility and leaves
$R_i$ unchanged. Thus every nonempty reverse slice has the
canonical utility from Section~\ref{sec:purestrip}. In the
order $j$ first, its first allocation at $(x,y)$ is zero
below and one above
\[
                   x=\min(P,C-y)+(y-B)_+ .
\]
This follows by comparing the best option containing $j$
with the best option omitting it, in the interior. The
threshold is $1$-Lipschitz in $y$ since its two terms have
opposite monotonicities and are $1$-Lipschitz. Hence for
$\delta=3h$ the same outside allocations bound the shifted
one with no additive error, including at ties. This gives the
second bound. Finally test each coordinate difference
quotient against smooth compactly supported functions.
Its local $L^1$ bound implies that the distributional
derivative is a locally finite signed measure, proving
the asserted bounded variation.
\end{proof}
\subsubsection{Continuity at regular rival reports, including possible premiums}
\label{sec:continuous48}
The bounded variation conclusion has a further consequence for
deterministic candidates. Mere measurability of the price fields,
or even bounded variation of revenue on the square, would not
by itself imply the following continuity.

\begin{theorem}[Continuity at regular rival reports]\label{thm:continuous48}
Suppose the other bidder has deterministic allocations almost
everywhere in an unrestricted optimizer. There is a conull Borel
set $Z\subset D^\circ$ on which $R_i$ is continuous in the
relative topology. For $z_n,z\in Z$ with $z_n\to z$, every
uniform cluster limit of the normalized menus $u_i(\cdot,z_n)$
is a best response to the fixed reverse allocation at $z$,
even compared with lotteries.

If both bidders are deterministic, every such cluster limit is
the menu at $z$, except possibly for the two alternatives of
Theorem~\ref{thm:reply37}. In particular, on a conull domain
the canonical price triples vary continuously at all points
where the menu is neither member of one of those exceptional
pairs. If the bidder's menus are discounted almost everywhere,
the triples are continuous on a conull domain, irrespective of
the signs of the reverse bundle discounts.
\end{theorem}

\begin{proof}
We first justify conditional optimality on a single conull set.
Take Borel versions and denote the fixed reverse marginals by
$b_j(z,v)$, with $v$ the own type of bidder $i$. On each slice
the feasible normalized utilities in $K$ are exactly the zeros of
\[
       L(z,f)=\sum_j\int_{D^\circ}
       (\partial^-_j f(v)+b_j(z,v)-1)_+\,dv ,
\]
where the allocation constraints are imposed almost everywhere
on that square. The derivatives agree with the unique supporting
slope at differentiability points. The function $L$ is Borel
by difference quotients, and continuous in $f$ by bounded
convergence: gradients at simultaneous differentiability points
converge under uniform convergence of convex functions, by
the supporting inequalities. The feasible set is nonempty
and compact. Its maximum revenue and a maximizing menu can
be chosen measurably. In detail, on each fixed compact subset
of $K$ maximize $r(f)-nL(z,f)$ by taking the supremum on a
countable dense subset. The decreasing limit gives the constrained
maximum there, or $-\infty$ if the subset contains no feasible
point, by compactness. Start with $K$ and successively intersect
with the first member of a finite closed cover of mesh $2^{-n}$
retaining the global maximum. The nested compact sets shrink to
a measurable maximizer by the countable tests just given.
Its gradients give an almost everywhere feasible replacement.
For clarity, average those gradients and utilities on dyadic boxes:
averaging each fixed own comparison at almost every common rival
and own differentiability point yields \eqref{eq:dyadic}, and
capacity holds on every box. Simultaneous repair as in
Section~\ref{sec:rule} recovers a pointwise mechanism with the
same revenue. Strict improvement on a positive area of slices
would contradict optimality. Hence the original menus maximize
conditionally almost everywhere.

Use coordinates $s=(z_1+z_2)/2$, $d=(z_1-z_2)/2$ for the
rival report. For a regular fixed $v$ each reverse award is
nondecreasing in $s$ at fixed $d$ away from ties, by the
$1$-Lipschitz threshold formula in the preceding proof.
By Fubini we may restrict the rival domain to a conull Borel
set $Z_0$ of regular reports at which for almost every $v$
the reverse utility is differentiable, as well as requiring
conditional optimality there. For any two points in $Z_0$ on
the same $d$-line, the reverse awards are thus ordered almost
everywhere in $v$. The conditional feasible sets are nested,
so $R_i$ is nonincreasing in $s$ on these sections of $Z_0$.

Consider any open rectangle with closure inside the transformed
domain. Almost every horizontal section $d\mapsto R_i(s,d)$
has bounded variation on its interval. To see this directly,
integrate absolute difference quotients in $d$ along a sequence
of steps decreasing to zero. Their double integrals are bounded
by Theorem~\ref{thm:bv48}. Fatou gives finite lower limit
of the inner integral for almost every $s$. Testing a subsequence
against smooth functions as in that theorem yields a finite
measure as distributional derivative in $d$. Such a section
agrees almost everywhere with a function of bounded variation,
continuous except at countably many points (integrate the
positive and negative parts of this derivative separately).

Choose a countable dense set of such $s$-levels at which the
sections of $Z_0$ have full length. Discard a null set of
$d$-coordinates so that on every chosen level the actual
value is that of the continuous-at-$d$ representative and the
point belongs to $Z_0$. At any remaining point in $Z_0$,
use the levels immediately bracketing $s$ in successively
finer finite subsets of the dense set. By monotonicity the
values there bound the value at the point. Almost everywhere
these bounds have the same limit: on each remaining vertical
line their limits can differ only at the countably many
jumps of a monotone function. This exceptional set is
measurable by the countable tests. At any point of agreement,
first choose two strictly bracketing levels with arbitrarily
small difference in values. At nearby points of the retained
domain the same bounds hold, and vary continuously at the
original $d$. This proves relative continuity. Use countably
many rectangles covering the interior and discard the union
of their null exceptions to get $Z$.

Suppose now $z_n,z\in Z$, $z_n\to z$ and a subsequence of
the own menus converges uniformly to $f$. For almost every
$v$ all own menus in the subsequence and $f$ are differentiable
at $v$, and the reverse utility at fixed $v$ is differentiable
at $z$ and all the $z_n$. Both sets of gradients converge by
closedness of the supporting inequalities. Thus $L(z,f)=0$,
and $r(f)=R_i(z)$ by continuity, proving optimality.
When both bidders are deterministic, also restrict to the
conull domain of canonical deterministic menus. Their class
is closed by compactness of the price triples. Apply
Theorem~\ref{thm:reply37} at $z$. The three canonical prices
are continuous functionals of the utility by their corner
formulas. If all the approaching menus are discounted, the
limit is discounted as well, which rules out the only
possible distinct limit when the menu at $z$ is discounted.
\end{proof}
\subsubsection{Eliminating the last deterministic best-reply tie}
\label{sec:ties48}
Theorem~\ref{thm:reply37} allows two deterministic replies
to a given binary capacity constraint. We show that the tie
cannot persist on positive area in this auction.

\begin{lemma}[One common allocation and the other bidder]\label{lem:unilateral48}
Suppose two unrestricted optimizers have the same allocation
of bidder $i$ almost everywhere. For $j\ne i$, one has
\[
       \Delta(A_{jY}+H_{jX})=\Delta(A_{jX}+H_{jY})=0 .
\]
\end{lemma}
\begin{proof}
Normalized utilities of $i$ agree by line integration and
continuity off a null set of rival reports. Hence the actual
charges to $i$ agree on each item by Theorem~\ref{thm:noties48}
and the zero charge on exceptional rival slices, exactly as
in Lemma~\ref{lem:one48}. By exhaustion of positively priced
capacity, each item charge to $j$ also agrees. Furthermore
$R_i$ is the same almost everywhere, so the integrals of
$U_X,U_Y$ are identical by the strip convergence of
Theorem~\ref{thm:axisgeneral48}. Apply Theorem~\ref{thm:single48}
in the two orders.
\end{proof}

\begin{theorem}[Deterministic replies at a deterministic unrestricted optimizer]\label{thm:ties48}
In a deterministic unrestricted optimizer the optimal conditional
reply to the rival's allocation is unique among deterministic
menus at almost every rival report, even allowing premiums.
Consequently any two deterministic unrestricted optimizers
agreeing in one bidder's allocations almost everywhere agree in
both bidders' allocations and expected payments almost everywhere.
No preliminary change of the optimal mechanism is needed.
\end{theorem}
\begin{proof}
Fix the responding bidder $j$. Suppose there is positive
area with two distinct deterministic optimal replies against
all lotteries. By Theorem~\ref{thm:reply37} we may restrict
to positive area in one physical order with the following pair:
\[
    (P,B,P+B+s),\qquad(P+s,1/2,P+s+1/2),
        \quad s>0,\quad B+s<1/2,\quad PB\ge1/3 .
\]
Both can be chosen measurably there. To see this, restrict to
the compact parameter sets with $s\ge1/n$, $B+s\le1/2-1/n$,
the displayed product bound and the two sets of closed canonical
price bounds. Minimize the sum of the two feasibility violations
$L$ of Theorem~\ref{thm:continuous48} and the absolute deviations
of the two revenues from the optimal conditional value.
This is measurable in the report and continuous on each
parameter set. Zero minima and minimizing choices are measurable
by countable dense tests and nested closed covers. The countable
union over $n$ covers the asserted tie set. This also proves
measurability of the event in question off the null exceptions
of conditional optimality.

Use the premium on that set in the first comparison and the
separate menu in the second. Elsewhere keep the original rule.
Both are global optimizers after repair, since the conditional
maxima are achieved and the other bidder is unchanged almost
everywhere. But $P>2/3$ since $B<1/2$. Hence
\[
              P(1-P)>(P+s)(1-P-s).
\]
The premium's second award includes all $r>B+s$, since the
bundle then beats the first singleton and the second singleton
beats empty. Thus it gives strictly more second awards on
average than the separate price $1/2$. Both $H_{jX}$ and
$A_{jY}$ strictly increase, contradicting
Lemma~\ref{lem:unilateral48}. The last conclusion follows by
conditional optimality with a common reverse allocation almost
everywhere.
\end{proof}

\begin{corollary}[Continuous canonical prices]\label{cor:continuous48}
Both triples of canonical prices of any deterministic
unrestricted optimizer are continuous relative to a common
conull Borel domain of rival reports. In particular all three
prices have full two-dimensional essential limits agreeing with
their values almost everywhere. The ordering in
Theorem~\ref{thm:ord42} holds without its preliminary tie removal.
\end{corollary}
\begin{proof}
Intersect the conull sets of
Theorems~\ref{thm:continuous48} and~\ref{thm:ties48}. All
cluster limits now equal the actual menu by uniqueness.
Compactness of the price triples gives the result.
The tie removed in Lemma~\ref{lem:notie42} would supply the
pair of optimal replies just excluded, so that change is null.
\end{proof}

\begin{corollary}[Any two of the four marginal allocations]\label{cor:two48}
Among deterministic mechanisms attaining the unrestricted
optimum, \emph{any two} of the four marginal allocation functions
determine the other two and both expected payments almost
everywhere. In particular two different such solutions have to
differ in at least three marginal functions on positive volume.
If the two given functions belong to different bidders, the same
identification holds among \emph{all} unrestricted optimizers.
\end{corollary}
\begin{proof}
Two given functions for one bidder are covered by
Theorem~\ref{thm:ties48}. Two for one good are covered by
Theorem~\ref{thm:one48}. Suppose then that two arbitrary optimal
auctions $M,N$ agree on bidder one's $X$ and bidder two's $Y$.
Combine bidder one's entire menu field from $M$ with bidder
two's from $N$, and also combine them the other way round.
In the first combination the pair of $X$ allocations agrees
almost everywhere with that in $N$, and the pair of $Y$
allocations with that in $M$. Capacity follows, and the same
argument applies to the second combination. After repair their
revenues add to $2\OPT$, so both are optimal. Comparing the
first combination to $N$ on $X$ and to $M$ on $Y$ proves
the assertion by Theorem~\ref{thm:one48}. Here determination
means uniqueness within this set of solutions, with equality
of functions taken modulo prior-null changes.
\end{proof}
\subsection{Audit and remaining obstacles}\label{sec:audit48}
\subsubsection{Proof checks and scope}

The new main claim is injectivity on the optimal set. It applies
to the original domain with all reports and all deviations,
including lotteries and asymmetric mechanisms. It is a statement
of identification up to prior-null sets, not a pointwise
uniqueness claim on ties. The following were separate checks.

\begin{itemize}
\item The dilation removes or adds two strips. The corner has
area $h^2$. The added strips are filled using the single-axis
optimization over all truthful menus. The compact conditional
maximization proof in Theorem~\ref{thm:continuous48} also works
with a single constraint, by dropping the other term in $L$.
The changed mechanism is feasible almost everywhere before the
simultaneous repair. The one-coordinate shrink, in contrast,
uses the original pointwise comparison at a shifted profile and
is directly feasible at every report.
\item The step from an inequality to an identity in
Theorem~\ref{thm:single48} needs zero surplus. For prices with
a positive individual surplus the item charges need not sum to
the bidder's revenue. The face calculation in
Theorem~\ref{thm:noties48} uses both price disintegrations.
Fubini under uniform area alone would not settle the charge of
a tie.
\item An independent check on the common $Y$ charge in
Lemma~\ref{lem:one48} is possible by joint repair. For each
bidder retain the support of the law of rival report and
\emph{both} conditional utilities. At any two retained tuples,
approximate by pairs of reports at which all gradients exist,
both mechanisms satisfy capacity and the indicated $Y$ slopes
agree. Such pairs exist by positivity of the two neighborhood
preimages, independence and the almost-everywhere identities.
Take limits in the compact slope cubes. The common-component
constraint is closed. Nested closed covers as in
Section~\ref{sec:detproof} select simultaneous slopes measurably.
Zero the utilities and allocations on exceptional rival slices.
When only one tuple is retained, take limits for that bidder
alone with own reports approaching the required one. This gives
representatives agreeing in the relevant slopes even at
singular price profiles. The uniform-prior quantities in the
conclusion are unchanged.
\item The choice of which component to sort matters. The
mollification argument in Theorem~\ref{thm:one48} modifies
only the first diagonal Hessian entry. It makes no claim
that pointwise maxima of general gradients are gradients.
The proof of Theorem~\ref{thm:orbit48} was checked both
through the diagonal high-price comparison and through
one-good identification. With fixed outside menus the
counterexample in Section~\ref{sec:fixed48} explains why
a direct low-price projection fails.
\end{itemize}

Section~\ref{sec:how} states how the results of this annex were checked. The reading paid particular attention to the key
one-good comparison, including the signs in the strip identity, sorting,
the mollification, and the singular-measure qualification. The algebra
file \prog{code/orbit/check.py} checks coefficient identities,
the exact examples and the two price derivatives by symbolic
arithmetic. It is not a proof of the compactness, selection
or analytic claims. Earlier numerical certificates and limitations
remain as documented in the corresponding audits.

\subsubsection{Why the last inference is still missing}
One cannot in general sort \emph{both} derivative components
while preserving convexity. On the unit square take
\[
 f(t,r)=(t+r)^2/8,\qquad
 g(t,r)=t^2/4+tr/4+r^2/16 .
\]
Both are convex, nondecreasing with slopes in the unit square,
vanish at zero and have identical interactions. The smaller
first derivative is $f_t$ and the smaller second derivative
is $g_r$. The matrix of derivatives of this combined field is
\[
       \begin{pmatrix}1/4&1/4\\1/4&1/8\end{pmatrix}
\]
with determinant $-1/32$. Thus even preserving the mixed
derivative need not preserve convexity for lotteries. These
are individual feasible utility surfaces, not claimed optimizers.

There is an obstruction even for two deterministic menus if
their interactions differ. Compare separate prices $3/5,3/5$
to the menu with the same singletons and bundle price $1$.
On $(2/5,3/5)^2$ the former gives nothing and the latter
gives the bundle above the line $t+r=1$. Combining the larger
first allocation with the smaller second gives
$(\mathbf1_{t+r>1},0)$ there. A utility whose
second coordinate slope vanishes almost everywhere
would be independent of $r$ on this square. Its first slope
cannot have that form. The example breaks independent
coordinate sorting, not the simultaneous bundle-price order
in Theorem~\ref{thm:axisunique48}.

At this point a deterministic optimizer would have to be
asymmetric in both goods, with both the axes and the interaction
fields differing between bidders. The tests need not detect
these differences on the same slices. Neither the shift
identities nor continuity relative to a conull domain exclude
such a pair. In particular taking the average with the
bidder interchange does not put the two original auctions in
a common fiber of Theorem~\ref{thm:one48}. A concrete next test
is the price crossing in Theorem~\ref{thm:quantileunique48}.
For $P_-+P_+>4/3$ the recoupling can lose revenue. The
first-good slack created by nesting the two sale events would
need to fund a joint change on the opposing slices. Simply
repeating the recoupling gives the wrong sign. There is still
no proof that $\Delta=0$ in the earlier contact problem or a
classification of the remaining unconstrained price fields.

Deterministic attainment excludes equality with nonattainment.
A strict gap would force every optimum to randomize on positive
volume. Whether there is such a gap and the explicit maximizing
rule remain unresolved here.

\paragraph{Earlier work.}
Earlier work determines the Bayesian optimum and a strict gap between
Bayesian and dominant-strategy revenue (Yin 2026; Atashbar 2026a), and
the optimal auction for shifted uniform values, under compulsory sale
and for two-point values (Okada and Mikami 2026; Liu, Liu and Wang
2026). None of it decides the questions of
Sections~\ref{sec:open48} to~\ref{sec:audit48} for the present model.
The shifted uniform and compulsory-sale results of Okada and Mikami
(2026) and the Bayesian characterization and separation of Yin
(2026) have different conclusions.
\clearpage
\section{One known allocation, the upper edges and an exact conditional solution}\label{ann:edge}
\subsection{When just one of four allocations is known}\label{sec:start52}
Theorem~\ref{thm:one48} uses both awards of one good and
Corollary~\ref{cor:two48} uses two of the four awards.
We now keep only one. With arbitrary lotteries, this already
pins down how the revenue of the other bidder can change
as a function of both rival coordinates. The main formula
is Theorem~\ref{thm:lawx52}. Theorem~\ref{thm:block52}
identifies which conflicting pairs can still prevent the
sorting argument. The next sections test prices, including
the case where an option can disappear at price one.
Throughout, an optimum means a global optimum against all
lotteries. Differences of allocations and payments refer to
the prior, unless price measures are expressly specified.
\subsubsection{A common marginal fixes the direction of the other bidder's revenue change}
\label{sec:independent52}
For two optima $M,N$ let $\Delta$ denote the difference $M-N$.
Write $(t,r)$ for the report of bidder $j$ and $v$ for the
report of bidder $i$. Use $X,Y$ in that physical order and
$U_X$ from Theorem~\ref{thm:axisgeneral48}. The following
argument uses only primal feasibility and the lower strip limit.

\begin{theorem}[One shared allocation]\label{thm:independent52}
Let $M,N$ be unrestricted optimizers with the same $Y$
allocation of bidder $j$ almost everywhere. Then the difference
of conditional revenues of bidder $i\ne j$ satisfies
\[
          \Delta R_i(t,r)=\Delta U_X(t)
                           \qquad\text{almost everywhere}.
\]
In particular, for almost every $t$, the difference is
constant in $r$, even though the two revenues may vary.
\end{theorem}
\begin{proof}
Extend each of bidder $j$'s normalized utilities to $r<0$
by its value at $(t,0)$. This preserves convexity and
monotonicity. For almost every $v$ the difference
$g^M_v(t,r)-g^N_v(t,r)=d_v(t)$ is independent of $r$
throughout the extended domain, by line integration and
continuity. For $0<h<1/2$ put $r_\pm=r\pm h(1-r)$.
In sum units use for $j$
\[
             g^M_v(t,r_+)+g^N_v(t,r_-).
\]
This is unchanged upon exchanging $M,N$, even on the added
strip. Its average is convex with slopes in the unit square.
Normalize at the origin. The derivative at $h=0+$ of its
integrated revenue before normalization is zero. Indeed the
two utility derivatives in $h$ cancel almost everywhere in
the area and along the right edge by independence of the
difference from $r$. The top edge is fixed, and the difference
quotients are bounded. Normalizing can only improve revenue.

At each report $(t,r)$ give $i$ the sum of responding menus
of $M$ at $(t,r_+)$ and $N$ at $(t,r_-)$, with a maximizing
response for $U_X^N(t)$ when $r_-<0$. One may exchange
$M,N$ on any measurable set of $(t,r)$, using $U_X^M(t)$
instead on the exchanged part of the negative strip.
Indeed either ordering fits the same summed utility of $j$.
To check capacity almost everywhere, differentiate using
the chosen order. Each unscaled pair fits by the original
constraints or the definition of $U_X$. The scaling of the two
second allocations of $j$ by $1-h,1+h$ only reduces the sum,
by monotonicity and the common derivative in $r$, with
zero derivative at negative arguments. All assertions hold
simultaneously for the two orders almost everywhere since
the substitutions in the interior have positive Jacobian.
Divide the menus by two and apply repair.

Extend the revenue difference $D_0(t,r)=\Delta R_i(t,r)$ to
negative $r$ by $\Delta U_X(t)$. Choose the order giving
the larger revenue at each $(t,r)$. In sum units the gain
of $i$ over the average of the two orders equals
\[
            \tfrac12\int_D|D_0(t,r_+)-D_0(t,r_-)|\,dt\,dr.
\]
The integrated revenue of this average of the orders differs
from $r_i^M+r_i^N$ by $o(h)$. Indeed, for either auction
separately the two substitutions give opposite derivatives
$\pm(r_i-\int U_X)$ by change of variables and the strip
limit of Theorem~\ref{thm:axisgeneral48}. Optimality thus forces
the displayed integral to be $o(h)$.

For a smooth test function $\psi$ compactly supported
in the open square, multiply the signed difference by
$\psi/(2h)$ and integrate. Changing variables separately in
the two terms and taking limits gives
$\int_D D_0\,\partial_r[(1-r)\psi]=0$. Since $1-r$ is strictly
positive in the interior, $\partial_r D_0=0$ in distributions.
Thus $D_0(t,r)$ is a function of $t$ alone almost everywhere,
as follows for example by local convolution and passage to
the limit in local $L^1$. The lower strip limit identifies
that function as $\Delta U_X$.
\end{proof}
\subsubsection{Recovering the rival's revenue change from one allocation}
\label{sec:lawx52}
Compare two optimal auctions $M,N$, including arbitrary lotteries.
Use $z=(t,r)$ for bidder $j$'s report, $v$ for that of $i\ne j$,
and $g_v^M,g_v^N$ for the normalized utilities of $j$.
Suppose just $j$'s allocation of $Y$ agrees almost everywhere.
Then $g_v^M-g_v^N=d_v(t)$ throughout the square for almost
every $v$, by integration and continuity. Put
$H(t)=\int_D d_v(t)\,dv$.

\begin{theorem}[The rival's revenue change from one allocation]\label{thm:lawx52}
One has $d_v(t)=0$ on $[0,1/2]$ for almost every $v$, and
\[
   R_i^M(t,r)-R_i^N(t,r)=2H(t)-(2t-1)H'(t)
                   \qquad\text{almost everywhere}.
\]
If $j$ is deterministic in both auctions, with first prices
$P_M(v),P_N(v)$, the difference on the left is therefore
\[
 \int_D\big[(1-2P_M)\mathbf1_{P_M<t}
                    -(1-2P_N)\mathbf1_{P_N<t}\big]\,dv .
\]
The other bidder can have arbitrary menus. No order on prices
or allocations is required.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:independent52} it suffices to find
$D_0(t)=\int_0^1(R_i^M-R_i^N)(t,r)\,dr$.

\paragraph{Separating the changing part.}
On a regular slice the two utilities can be written
\[
 g_v^e(t,r)=k_v(t,r)+\int_{[0,1)}(t-p)_+\,d\mu_v^e(p),
                       \qquad e=M,N ,
\]
with the same convex nondecreasing normalized $k_v$, and
positive measures of mass at most one. Take the measures of
second derivatives of the horizontal axis restrictions,
including the initial right slopes as atoms at zero. Use
the positive and negative parts of their difference for
$\mu_v^M,\mu_v^N$. The remainders agree since $d_v(0)=0$.
In the interior the difference of Hessian measures has only
its first diagonal entry nonzero, equal to
$(\mu_v^M-\mu_v^N)\otimes dr$ there. On the positive part
of a Hahn partition in $t$ the Hessian of the remainder
equals that of $g_v^N$, and on the complement it equals
that of $g_v^M$. Thus it is positive semidefinite, giving
convexity by local convolution and continuity. On each
horizontal line the initial right slope after subtraction
is the smaller initial slope. This gives monotonicity.
The second slope is unchanged. The kernels are measurable
by right difference quotients and variation of signed measures,
computed on intervals by countable partitions from a generating
algebra and regularity. The construction needs only a conull
set of rival reports.

Almost every removed hinge has price at least $1/2$.
Otherwise replacing all lower prices by $1/2$ in the relevant
auction only removes first awards and strictly raises revenue,
by the revenue $p(1-p)$ per unit mass. Apply simultaneous
repair. Hence the first claim holds. In particular the two
opposing conditional problems coincide for almost every
$t<1/2,r$, so $D_0=0$ there.

\paragraph{Two different mixing weights.}
Fix a smooth test $\phi$ supported in $(0,1)$ with
$\|\phi\|_\infty\le1/8$. For small $h>0$ put
\[
 w_\pm(t)=|t\pm h(1-t)|,\qquad
 p_+=\frac{p-h}{1-h},\qquad p_-=\frac{p+h}{1+h}.
\]
As a baseline take each of the two auctions with weight
$(1\pm h)/4$ on branch $w_\pm$. For $j$ compose utilities
with the horizontal map, then average and normalize.
For $i$ average the corresponding old menus at the shifted
rival reports. This is the paired perturbation of
Theorem~\ref{thm:noties48} with $|s|=h$ in each auction.
It is feasible and loses at most $O(h^2)$ in all. Indeed
the two horizontal slope factors cancel the asymmetry of
the two weights and monotonicity makes the new first award
no greater than the unscaled average. The shifted uniform
density in each pair is $1+O(h^2)$ above $h$ and $1+O(h)$
below $h$, by the affine changes of variables and reflection.
The endpoint one is fixed, giving the bound by the edge
formula and boundedness of normalized payments. Origin
normalization can only improve revenue.

For $i$, change the four weights in the order $M+,M-,N+,N-$
by adding
\[
               \phi(t),\ -\phi(t),\ -\phi(t),\ \phi(t).
\]
This preserves truthfulness since the weights depend on the
rival report. For $j$, using a weight chosen by its own
report could destroy truthfulness. Instead put
\[
    L_h(p)=\min_{|u-p|\le h}\phi(u),\qquad
    U_h(p)=\max_{|u-p|\le h}\phi(u)
\]
with the test extended by zero. Add to $j$'s baseline utility
\[
 \int \big[(t-p_+)_+-(t-p_-)_+\big]
       \big[L_h(p)\,d\mu_v^M(p)-U_h(p)\,d\mu_v^N(p)\big].
\]
Only prices away from the endpoints are affected for small
$h$. Reflection cannot activate these hinges. Their two
transformed copies each have coefficient $(1-h^2)/4$ per
unit in the baseline. The new coefficients remain nonnegative
and sum to the old sum within each pair. The result is convex,
nondecreasing and unchanged at the origin.

Write $J_p(t)=\mathbf1_{p_+<t<p_-}$. Where $\phi(t)\ne0$,
the change in $j$'s unscaled first assignment under the new
weights of $i$ would be
\[
           \phi(t)\int J_p(t)\,(d\mu_v^M-d\mu_v^N).
\]
The common remainder cancels. The second assignment has zero
change. The actual change for $j$ is at most the displayed
amount, since $J_p(t)=1$ implies $|t-p|\le h$, hence
$L_h(p)\le\phi(t)\le U_h(p)$. Where $\phi(t)=0$ the actual
change is nonpositive. Thus the baseline slack from the
slope factors suffices. These comparisons hold almost
everywhere by the affine changes of variables and Fubini.
They imply the slope bounds as well as capacity. Apply
the repair of Section~\ref{sec:rule}.

\paragraph{First variation.}
Write $d\mu=\int_D(d\mu_v^M-d\mu_v^N)\,dv$.
Relative to baseline the change for $j$ divided by $2h$
tends to
\[
         \int (1-p)(2p-1)\phi(p)\,d\mu(p).
\]
Indeed take the difference of the two hinge revenues at
$p_+$ and $p_-$ with $L_h,U_h$ converging uniformly to
$\phi$. The quotients are uniformly bounded on their support.
The corresponding change for $i$ divided by $2h$ is
\[
  \int_0^1 \phi(t)\frac{D_0(w_+(t))-D_0(w_-(t))}{2h}\,dt
    \ \longrightarrow\ -\int_0^1 D_0(t)[(1-t)\phi(t)]'\,dt
\]
by changing variables on the interior support. The baseline
loss is $o(h)$. Optimality with both $\phi$ and $-\phi$
forces the sum of limits to vanish. Scaling the tests and
dividing out $1-t$ on interior compact sets gives
$D_0'=-(2t-1)\mu$ in distributions. Since $H''=\mu$ in the
interior and both sides of the asserted formula vanish below
$1/2$, integration proves the result. In the deterministic
case use $d_v(t)=(t-P_M)_+-(t-P_N)_+$.
\end{proof}

\begin{corollary}[A vanishing revenue change]\label{cor:zerochange52}
If $D_0=0$ then $H=0$. This also follows if $D_0$ has one
weak sign and the signed atom $\mu\{1/2\}$ vanishes.
In either case, deterministic first prices, when present,
have the same distribution. If the functions $d_v$ are all
nonnegative or all nonpositive they vanish almost everywhere.
\end{corollary}
\begin{proof}
If $D_0=0$ then $H''=0$ on $(1/2,1)$, so $H$ is a multiple
of $(t-1/2)_+$. In the second case use
$(H/(2t-1))'=-D_0/(2t-1)^2$ to the right of $1/2$.
The ratio has initial limit zero by the atom condition, so
$H$ has a fixed sign there too. Lemma~\ref{lem:one48} gives
$\int H=0$ by integration by parts, proving the conclusion.
Use right derivatives of the averaged axis utilities and
completion to mass one at the last endpoint for the distribution
claim. Use integration and continuity for the sign assertion.
\end{proof}
\subsubsection{An obstruction at the same pair of rival menus}
\label{sec:block52}
The comparison below needs neither deterministic menus nor
any price assumptions. Keep the common $Y$ allocation of
bidder $j$. Write $b^e$ for $j$'s first allocation, $a^e$
for $i$'s first allocation and $e=M,N$. In this subsection
both are written at $(z,v)$ in that order. Consider the sets
\[
   E_M(z)=\{v:a^M(z,v)+b^N(z,v)>1\},\qquad
   E_N(z)=\{v:a^N(z,v)+b^M(z,v)>1\}.
\]
These are capacity failures when a menu is used in the
opposite auction.

\begin{theorem}[An obstruction at a pair of rival menus]\label{thm:block52}
If $j$'s first allocation differs on positive volume, there
is a positive area of $z$ where \emph{both} sets have positive
area. In particular, if on almost every $z$ the two first
allocations of $i$ are ordered across own types, then $j$'s
first allocation is identified. The order may depend on $z$.
For deterministic optima this identifies the entire auction.
\end{theorem}
\begin{proof}
Give $j$ the larger first marginal in one comparison and the
smaller in the other, keeping its second marginal. These are
truthful utility gradients with the same sum of normalized
utilities as before by the convolution argument of
Theorem~\ref{thm:one48}. If at most one set has positive
area for almost every $z$, choose for $i$ at that $z$ an old
menu whose set is null in the larger comparison. Give the
other comparison the remaining menu. Section integrals make
the choice measurable. The chosen menu in the larger comparison
fits both old first allocations and hence their maximum.
The remaining menu fits their minimum. The second good fits
in both by commonality. After repair the two revenues still
sum to $2\OPT$. Now Lemma~\ref{lem:one48} identifies $j$'s
two ordered first allocations, a contradiction. Ordered first
allocations of $i$ make the smaller one fit either source.
For deterministic mechanisms apply Corollary~\ref{cor:two48}.
\end{proof}

When the auctions are deterministic this test and
Theorem~\ref{thm:lawx52} give a geometric condition. On
$S=\{P_M\ne P_N\}$ both menus of $j$ must be separate with
the same second price. Indeed equal slopes in the second coordinate give
equal mixed distributional derivatives. The proof of
Theorem~\ref{thm:orbit48} leaves only separation when the
first prices differ. Thus the two sets in the theorem require
respectively $P_N<t<P_M$ and $P_M<t<P_N$ almost everywhere,
as well as a first award in the indicated menu of $i$.
At each such $z$ the threshold curves of $i$ given by
$\min(P,C-y)+(y-B)_+$ must cross. They have to cross
on types relevant to the switched sales. Merely knowing that
the prices in some two menus differ would be insufficient.

\paragraph{Why automatic compatibility fails.}
In two feasible auctions have $j$ never receive $Y$.
In $M$ sell only $X$ to $i$ at $3/5$. In $N$ sell just
the bundle to $i$ at $11/10$. Break ties by no sale.
In either auction have $j$ face no first offer if $i$
buys and a first price $1/2$ otherwise. All these menus are
truthful and feasible, with nonnegative payments and
utility at truthful reports. For every $t>1/2$ both cross
tests fail, on neighborhoods of $(4/5,1/10)$ and
$(2/5,9/10)$ respectively. This is a feasibility example,
with no optimality claim.
\subsection{Moving the two auctions in opposite directions}
\label{sec:move52}
The next proof begins with a fixed second price. We then
derive a test allowing the sign to change and a version for
arbitrary lotteries. Write $A=2/3$.
\subsubsection{A convex test for ordered changes of one allocation}
\label{sec:convex52}
Consider two deterministic unrestricted optimizers $M,N$, both
discounted. No comparison with the rival values is assumed. For each bidder
the price of good $Y$ is the same across the two auctions at
almost every rival report. Prices can differ between bidders.
Fix bidder $j$, write $z=(t,r)$ for the report of $j$ and
$v$ for that of $i\ne j$. Write $b_X$ for $j$'s allocation
of $X$, $R_i(z)$ for $i$'s conditional revenue and
$\Delta$ for the difference $M-N$.
Suppose that $\chi(z,v)=\Delta b_X(z,v)\ge0$ almost everywhere.
Set
\[
   a(t)=\int_D\int_0^1\chi(t,r,v)\,dr\,dv,\qquad
   b(t)=\int_D \chi(t,1,v)\,dv,
\]
using the derivatives along the upper edge in the last formula.
This definition is unambiguous up to null sets in $t$.

\begin{theorem}[A convex test for ordered changes]\label{thm:convex52}
Under these hypotheses
\[
  \int_0^1 (s-t)_+ [b(t)-3a(t)]\,dt\le
    \Delta r_j-\Delta A_{jX} \qquad(0\le s\le1),
\]
with equality at $s=1$. If also the bundle prices are at least
the sum of the rival values almost everywhere, the right side
vanishes. In particular, in the notation
$P,B,C$ for the prices faced by $j$ and $k=C-B$, and
with $\bar l$ the mean of the two values of $C-P$, one has
\[
 \int_D [3\bar l(P_N-P_M)+(2-3\bar l)(k_N-k_M)]\,dv\le0 .
\]
There is no restriction $P<1$ and no hypothesis on the order
of the other bidder's prices. If
$B\le2/3$ almost everywhere on $\{k_M<k_N\}$,
the two auctions agree almost everywhere.
\end{theorem}
\begin{proof}
Use one tuple of optimal prices from
Corollary~\ref{cor:zeroprofitprices}. First,
\begin{equation}\label{eq:ycoincide52}
       \Delta b_Y\ge0,\qquad \Delta a_{iY}\le0
                       \quad\text{$\pi_Y$-almost everywhere},
\end{equation}
where $a_{iY}$ denotes the other allocation of $Y$.
For precision, use closed-graph selections as in
Section~\ref{sec:detproof}, retaining the common singleton
condition, discount, bundle dominance when assumed, and the order of the
$X$ allocations. The last condition at the level of utilities
is just monotonicity of their difference in $t$, a closed
condition. One may retain the original utilities on a common
conull set and select missing tuples from the compact closure.
Each auction admits compatible slopes by passing to limits.
At a priced profile where a buyer gets $Y$ in only one
auction, it must buy a bundle in that auction. Indeed strict
excess over the common $Y$ price would give the item in both
by discount. A second singleton at equality could be replaced
by empty at no utility loss, forbidden by
Theorem~\ref{thm:noties48}. The bundle must also strictly beat
empty. Exhaustion of priced capacity forces the other buyer to
switch the other way, requiring a strict bundle purchase there
as well. This is impossible under the two sum bounds.
In any case this switch must favor $j$ in $M$. Indeed at the
two switched sales all active planes must award the bundle.
Empty and the second singleton cannot tie as just shown, and
a first singleton tie would violate the no-tie theorem for $Y$.
Thus, if $j$ buys the bundle in $N$, it requires the first good
there and must have first slope zero in $M$ by the other strict
bundle sale. This contradicts the order of first derivatives
at interior $t$. At $t=1$, the left first derivative in $N$
is one and in $M$ is zero since the selected slope is zero.
At $t=0$ a strict bundle cannot beat the second singleton
by canonicity. These arguments also apply to the supporting
slopes at boundary reports: a strict winning plane in a given
item direction forces its slope through the corresponding
one-sided derivative except that an item of value zero could
be deleted, but that face is null at its own item price.
The order of $X$ allocations holds $\pi_X$-almost everywhere
by monotonicity of utility differences and the same no-tie
theorem, using one-sided derivatives on the faces.

In particular $\Delta r_j-\Delta Q_{jY}=\Delta Q_{jX}=\Delta A_{jX}$
by conditional equality and Theorem~\ref{thm:single48},
since the $Y$ axis of $j$ is fixed. Also, by conditional
equality for $i$, exhaustion on $X$, and
\eqref{eq:ycoincide52}, the following identity holds
for every bounded Borel $m$:
\begin{equation}\label{eq:cancel52}
     \int_D m(z)\Delta R_i(z)\,dz
            =-\int m(z)\chi(z,v)\,d\pi_X
              -\int m(z)\Delta b_Y(z,v)\,d\pi_Y .
\end{equation}

Fix $0<s<1$ with $\sigma\{t=s\}=0$, and put $\phi(t)=(s-t)_+$.
In $M,N$ respectively, substitute
$t_+=t+h\phi(t)$ and $t_-=t-h\phi(t)$ in the common report
coordinate, for $0<h<1/4$. For $j$ take the sum of the two
resulting utilities. For $t_-<0$ use the extension by the
$Y$ axis, which is exactly the original four-plane menu formula
there. We work with sums until dividing both bidders' utilities
by two. The utility of $j$ is convex. On either side of $s$
this follows by affine substitution. At $s$ the change in the
horizontal slope from the left to the right is nonnegative:
even with ties, the sum of the original right derivatives
dominates the sum of the two left derivatives weighted by
$1-h,1+h$, respectively, since the first left derivative
dominates the second. For a general line crossing this seam,
use the same two supporting slopes at the seam to bound its
left derivative from above and its right derivative from below,
choosing the horizontal left derivatives of both utilities.
The sign of the derivative jump in the direction of increasing
$t$ is the same. The sum is coordinatewise nondecreasing,
with partial slopes at most two. Subtract the own origin value,
which is zero for small $h$ by the first price floor.
For $i$ use the old responding menus at the shifted rival
reports. At $t_-<0$ use a maximizing reply to the $Y$ axis
of $N$, common in value to both auctions. Almost everywhere
the transformed allocations would fit with the ordinary
unscaled allocations at the two shifted profiles, and on
$t<s$ the adjusted first allocation of $j$ is smaller by
\[
       h\,[b_X^M(t_+,r,v)-b_X^N(t_-,r,v)]\ge0.
\]
Here the second allocation is unchanged.

We detail the price calculation because ordinary almost
everywhere repair need not retain slack at a singular price.
The construction can be evaluated off the seam $t=s$
for purposes of the integrated cover. At negative $t_-$
use the following direct limiting choice.
For each $r$ choose a compact cluster limit of responding
utilities at levels $t_n\downarrow0$. To have the correct
value for almost every $r$, take a fixed sequence of regular
levels for which the slice revenues converge to the axis
value almost everywhere, using the strip convergence of
Theorem~\ref{thm:axisgeneral48}. Select a cluster point
measurably by nested closed covers. Compatibility with the
extended $Y$ axis action holds at every $v,r$: use limits
of feasible slopes and delete the first item from bidder $j$,
which retains support on the extension. Measurable compatible
choices follow by closed-cover selection.

At the two shifted profiles the original supporting slopes
can be used without any tie convention except as follows.
At $t<s$, take the original choices, since
$b_X^M(t_+,r,v)\ge b_X^N(t_-,r,v)$ by the strict separation
of the arguments, monotonicity within each menu and the order
of the two derivatives. The transformed slopes are supporting
on the corresponding piece, hence globally. The seam has both prior and price measure zero.
There one may use any supporting slopes separately since
we are only applying the individual cover inequalities.
Thus the common price bound on integrated slack gives, in
sum units, a loss at least
\[
             h\int_{t<s}\chi\,d\pi_X ,
\]
since the bracket dominates the old difference almost
everywhere at that price by original monotonicity.
The $i$ revenue change divided by $h$ tends to
$\int_{t<s}\Delta R_i(z)\,dz$. Indeed the two changes
of variables have factors $(1-h)^{-1}$ and $(1+h)^{-1}$
on the indicated interval, and the two opposite strips
at zero cancel by the common $Y$ axis and strip convergence.
By \eqref{eq:cancel52} the increase of $j$'s revenue per
unit $h$ in the limit is therefore at most
$\int_{t<s}\Delta b_Y\,d\pi_Y\le\Delta Q_{jY}$.
The conditional utility change of $j$ divided by $h$
converges to $\phi(t)\chi$ in the area and along the top
edge almost everywhere. The right edge is fixed.
The difference quotients are bounded by two, giving the
claimed integral inequality by the utility revenue formula.

The inequality extends to every $s\in[0,1]$ by continuity
since the excluded atoms are countable. At $s=1$ its left side is the difference of the upper
$Y$-edge combination minus three times the area integral
of the integrated $X$ derivatives, namely
$\Delta r_j-\Delta A_{jX}$ by the fixed $Y$ axis and
integration by parts. Thus it equals the right side. Taking the left
derivative in $s$ there gives $\int b\ge3\int a$.
At the top, $X$ is purchased above $k$, so
$\int b=\int_D(k_N-k_M)$. The first sale formula in
Theorem~\ref{thm:rankshift48} gives
$\int a=\int_D[\bar l(P_N-P_M)+(1-\bar l)(k_N-k_M)]$.
This proves the price inequality. Both price differences
are nonnegative, by comparing $X$ thresholds at the bottom
and top. When $B\le2/3$ on the set of strict $k$ changes,
all terms of that inequality are nonnegative. A strict
$k$ change on a set where $\bar l=2/3$ would force
$l_M=l_N=B=2/3$, hence $k_M=P_M$, $k_N=P_N$, contradicting
the first term. Hence $k$ agrees, as does $C$ since $B$ is
fixed. A strict $P$ change would then give $\bar l>0$ by
canonicity, impossible. Thus bidder $j$'s menu is common,
and Theorem~\ref{thm:ties48} gives full agreement.
\end{proof}
\subsubsection{Changes of order between first values}
\label{sec:sections52}
Keep the notation and price hypotheses of
Theorem~\ref{thm:convex52}, but drop the ordering of the first
allocation. Suppose only that at almost every $t$, the function
$(r,v)\mapsto\chi(t,r,v)$ is either nonnegative almost everywhere
or nonpositive almost everywhere. The direction can be any
measurable function of $t$. This condition is equivalent to
the disjointness up to length zero of the two open sets
\[
 \mathcal P=\{t:|\{(r,v):\tau_M(r,v)<t<\tau_N(r,v)\}|>0\},
 \quad
 \mathcal N=\{t:|\{(r,v):\tau_N(r,v)<t<\tau_M(r,v)\}|>0\},
\]
where $\tau(r,v)=\max(k(v),\min(P(v),C(v)-r))$.
Openness follows from Fatou's lemma, and hence these two
sets are actually disjoint.

\begin{theorem}[Changes of order between first values]\label{thm:sections52}
Put
\[
 H(s)=\int_0^1(s-t)_+[b(t)-3a(t)]\,dt,\qquad
 M_Y(s)=\int_{t<s}\Delta b_Y\,d\pi_Y,\qquad F=H-M_Y.
\]
The function $M_Y$ is absolutely continuous. For almost every
$s$, if $a(s)>0$ then $F(s)\le0$ and $M_Y'(s)\ge0$.
Both inequalities reverse for $a(s)<0$, and both are
equalities for $a(s)=0$.

If $|b(s)|<3|a(s)|$ almost everywhere that $a(s)\ne0$,
the two mechanisms agree almost everywhere. This holds in
particular if $B\le A$ almost everywhere on $\{k_M\ne k_N\}$.
More generally, if the two mechanisms differ, on a positive
length of first values $s$ one must have $|b(s)|\ge3|a(s)|>0$.
No ordering is needed on the other bidder.
\end{theorem}
\begin{proof}
Retain the joint graph version used in Theorem~\ref{thm:convex52},
now imposing the sign at each first value up to null sets.
More precisely take a Borel sign $e(t)=\operatorname{sgn}a(t)$
and require
\[
              \int_{D} (|\chi(t,r,v)|-e(t)\chi(t,r,v))\,dt\,dr=0
\]
at every retained rival report $v$. This constraint is closed
on the price pairs, since gradients converge almost everywhere
under uniform convergence of convex menus. Hence it is preserved
at selected limits on exceptional slices. At almost every $s$,
the sign $e(s)$ occurs on a set of left density one at $s$.
For every $v$ the corresponding order holds for the two
left horizontal derivatives at $s$ for every $r$. Indeed
choose $t_n\uparrow s$ with this sign, approximating $r$ by
regular $r_n$ with $|r_n-r|=o(s-t_n)$. Each threshold is
$1$-Lipschitz in the second value, so the comparison with
$t_n$ converges to the left-derivative comparison, also when
a threshold equals $s$. If the sign is zero the derivatives agree.

The variation at $s$ in Theorem~\ref{thm:convex52} now applies
in the order indicated by $e(s)$, or in both orders if zero.
Indeed only the convexity check at the seam needs this order.
Away from the seam use the individual cover inequalities on
the two averaged menus. Even if the resulting pair exceeds
capacity, the loss still bounds from above the \emph{signed}
integrated slack. Each averaged menu separately has slopes
in the unit square, since the two nonnegative scaling factors
sum to two. For $t<s$ the first allocation difference at
the two shifted reports is bounded below by the difference
at the original report by monotonicity within each menu,
regardless of sign. Formula~\eqref{eq:cancel52} uses only
exhaustion and conditional equality and needs no sign either.
Consequently $e(s)F(s)\le0$, and $F(s)=0$ when $e(s)=0$.
As before, $F(1)=0$ by the fixed axis and the individual
charge identity, once we know the endpoint has no atom in
the signed difference.

For the other sign, any discrepancy at the $Y$ price requires
opposing strict bundle purchases as in the preceding proof,
independently of order. On this event the projection of
$\pi_Y$ onto $z$ is absolutely continuous with respect to area.
Indeed the opposite bidder receives $Y$ in one of the auctions
there. Its charge against a null set of rival reports vanishes
in both by conditional equality. This proves absolute continuity
of $M_Y$ and allows us to use the left-derivative order at
almost every priced discrepancy. A bundle for $j$ in $M$
and the opposite strict bundle in $N$ forces $j$'s left
first derivatives to be one in $M$ and zero in $N$.
Thus $e(t)=1$ there, and the reversed switch requires $e(t)=-1$.
This gives the assertions about $M_Y'$.

Now assume the strict inequality on the sizes. The sign of
$b(s)$ agrees weakly with $e(s)$ by continuity of the thresholds
up to the top edge, or by the left-derivative order there.
Thus $H''=b-3a$ has the opposite sign to $a$ almost everywhere,
and vanishes exactly where $a=0$ up to null sets.
On any component $(p,q)$ of $\{F<0\}$ we have $H''\le0$
and $M_Y'\ge0$ almost everywhere. Since $F(q)=0$, the
nonincreasing derivative $H'$ must be nonnegative throughout
this component: if it became negative, $F$ would decrease
strictly thereafter. On each component of $\{F>0\}$ instead
$H''\ge0$ and $H'\le0$. On $\{F=0\}$, $H'=M_Y'$
almost everywhere by absolute continuity, giving $H'H''\le0$
there as well. Consequently the absolutely continuous function
$(H')^2$ is nonincreasing and starts at zero. Hence $H''=0$
almost everywhere and $a=0$. The sectional order gives
$\chi=0$ almost everywhere. The two thresholds are then
identical for every second value on almost every rival slice,
by continuity. Their endpoints recover $P,k$, and the common
$B$ recovers $C$. Apply Theorem~\ref{thm:ties48}.

Finally if $B\le A$ wherever the top thresholds differ,
a strict discrepancy on the top edge at a given $t$
persists for all $r>B$ since both first thresholds are
constant there. It also persists on some interval below
$B$ by continuity, up to the null set of edge ties in $t,v$.
Hence it persists on a length strictly greater than $1/3$.
Integrating with the sectional order proves the strict
size inequality whenever $a(t)\ne0$.
\end{proof}
\subsubsection{A comparison at a single first value for arbitrary lotteries}
\label{sec:generalhinge52}
The argument of Theorem~\ref{thm:convex52} localizes without
any price hypotheses. Take two arbitrary unrestricted optimizers
$M,N$, and use $\chi,a,b$ of that theorem for bidder $j$,
using the horizontal derivatives of the upper-edge utilities
for $b$. Let $\chi_Y$ denote the difference in the other
allocation of $j$. Use the lower responding values
$U_Y^M,U_Y^N$ of Theorem~\ref{thm:axisgeneral48} and put
$D_Y=\int_0^1(U_Y^M-U_Y^N)$. Define
\[
  G(s)=\int_0^s (s-t)[b(t)-3a(t)]\,dt
      -sD_Y-\int_{t<s}\chi_Y\,d\pi_Y .
\]
\begin{theorem}[A comparison at one first value]\label{thm:generalhinge52}
$G$ is absolutely continuous, $G(0)=G(1)=0$.
For almost every $s$,
\[
    \chi(s,r,v)\ge0\ \text{for almost every }(r,v)
             \quad\Longrightarrow\quad G(s)\le0.
\]
The implication reverses both signs upon interchanging $M,N$.
There is no order hypothesis at any other first value.
\end{theorem}
\begin{proof}
For each bidder, the difference of its two charges for $Y$
is the negative of that of the opposite bidder, as measures,
by saturation. Its variation therefore has absolutely continuous
projection onto either report square: against any null set of
rival reports the actual charge vanishes for each mechanism,
by conditional equality. This proves the asserted regularity
and excludes boundary atoms in the price difference.
Write $d_v=f^M_v-f^N_v$ for the difference of utilities of $j$.
Then $\int_0^1(1-t)\partial_t d_v(t,r)\,dt$
equals $\int_0^1 d_v(t,r)\,dt-d_v(0,r)$.
Applying this also at $r=1$ gives
\[
  \int_0^1(1-t)(b-3a)\,dt
      =\Delta r_j-\Delta A_{jX}-\Delta H_{jY}
      =\Delta Q_{jY}+D_Y
\]
by Theorem~\ref{thm:single48}. This proves the endpoint claims.

Let $E$ be the measurable set of $s$ in the hypothesis.
On all rival slices retain the property
$\int_{E\times[0,1]}(-\chi)_+\,dt\,dr=0$
by taking the common compact graph closure and selections as
in Theorem~\ref{thm:convex52}. The property is closed by
almost everywhere convergence of gradients under uniform
convergence. The conditional utilities at the origin are
normalized. Take a left density point $s$ of $E$ with
$\sigma\{t=s\}=0$. For every $v$ and $r$ the horizontal left
derivative of the first utility at $(s,r)$ is at least the
second. Indeed take common differentiability points
$(t_n,r_n)$ with $t_n\in E$, $t_n\uparrow s$,
$|r_n-r|=o(s-t_n)$ and ordered first slopes.
For either utility the slopes converge to its left derivative
on the line at $r$. Bound the slope between the secants using
the first arguments $s-2(s-t_n)$ and $s$, respectively, at
second argument $r_n$. Replacing $r_n$ in these secants by
$r$ changes them by $o(1)$ by the common Lipschitz bound.
Both secants at $r$ converge to the left derivative.

Use the two horizontal substitutions of
Theorem~\ref{thm:convex52}. The seam proof uses only the
just established derivative comparison. Extend the second
utility by its $Y$ axis at negative first values, a convex
extension by monotonicity. Subtracting the value of the summed utility at the own
origin if necessary only improves revenue.
On the negative strip choose the responding menu of $N$
by the same compact cluster argument, using the average strip
convergence in Theorem~\ref{thm:axisgeneral48}. A limit of
original supports for the transformed bidder, with its first
component replaced by zero, supports the extended utility
since its second component supports the axis restriction.
The averaged menus each have slopes in the unit square.
The price inequality can again use signed slack, as in
Theorem~\ref{thm:sections52}, independently of the order
outside the seam. In sum units the resulting loss is at
least $h\int_{t<s}\chi\,d\pi_X$ by monotonicity within
each of the two original menus.

Using the unnormalized edge expression for $j$, the two directional derivatives
of the revenue sums at $h=0+$ are respectively
\[
  \int_0^s(s-t)(b-3a)\,dt,\qquad
  \int_{t<s}\Delta R_i(z)\,dz-sD_Y .
\]
The first uses the unnormalized edge expression, a lower
bound on normalized revenue, and bounded convergence.
The second follows from the two strip limits and the same
changes of variables as before. Substituting the general
charge identity \eqref{eq:cancel52} proves $G(s)\le0$.
\end{proof}

\begin{corollary}[Revenue changes on rival strips]\label{cor:singleprofile52}
If two unrestricted optimizers have the same $Y$ allocation
of bidder $j$, then for every Borel $I\subset[0,1]$,
\[
 \int_{r\in I}\Delta R_i(t,r)\,dt\,dr
                 = |I|\Delta r_i .
\]
If moreover for almost every first value $t$ bidder $j$'s
$X$ allocation difference has a fixed weak sign across
almost every $(r,v)$, both allocations of $j$ agree almost
everywhere. The sign may change with $t$. For deterministic
optimizers this implies agreement of both mechanisms.
\end{corollary}
\begin{proof}
Use the preceding theorem first with the goods exchanged.
Its hinge term vanishes since the $Y$ derivative agrees even
on the upper edge in the other coordinate by continuity and
line integration. Thus $G=0$ and the signed difference in
the $X$ charges has constant density in the $Y$ direction.
To obtain the displayed assertion, note also that
$\chi(t,r,v)$ is independent of $r$ almost everywhere, since
the utility difference is independent of $r$. Conditional
equality and exhaustion equate the opposite revenue difference
to minus the two charge differences, with the $Y$ term zero
as in Lemma~\ref{lem:one48}. Integrating gives the assertion
with $I$ restricting the $Y$ coordinate.

For the rest use the original order. The charge correction
and $D_Y$ vanish and $a=b$. Therefore $G''=-2a$ almost
everywhere, and $GG''\ge0$ by the assumed sign condition and
the theorem. Integration by parts using the zero endpoints
gives $-\int (G')^2\ge0$. Thus $a=0$ almost everywhere.
The sectional order forces $\chi=0$ almost everywhere.
Use Theorem~\ref{thm:ties48} in the deterministic case.
\end{proof}
\subsubsection{A constraint on ordered awards and identification by upgrade prices}
\label{sec:upcharges52}
Take two deterministic unrestricted optimizers $M,N$ and
write $\Delta$ for $M-N$. Fix one bidder $j$ with report
$z=(t,r)$ and rival report $v$. Use $b_X,b_Y$ for its
allocations and $\chi_X,\chi_Y$ for their differences.
Put $k=C-B$ and $l=C-P$, so $k,l$ are the marginal prices
of adding the first and the second item respectively.
Write $Q_{jX}$ for the charge of Theorem~\ref{thm:single48}
at a common pair of minimizing zero-surplus prices.

\begin{theorem}[Ordered awards]\label{thm:orderedcharges52}
If $\chi_X,\chi_Y\ge0$ almost everywhere, then
\[
 0\le\Delta Q_{jX}
  \le\int_D\big[(l_N-l_M)(l_N+l_M-1)-(P_N-P_M)\big]\,dv.
\]
The reflected bound holds for $Y$. There are no restrictions
on the other bidder, price comparisons, or prices at one.
\end{theorem}
\begin{proof}
Choose pointwise Borel versions with the two utilities
ordered in both derivatives. More precisely, retain common
conull sets of deterministic menus and use the joint compact
graph construction in Section~\ref{sec:detproof}. The closed
condition used here is that $f^M_v-f^N_v$ is coordinatewise
nondecreasing, which follows from line integration and continuity.
At priced profiles the slope order holds by
Theorem~\ref{thm:noties48}, including at the faces.
In particular the charges are ordered. By exhaustion of priced
capacity and the rival bidder's conditional equality we have
for every bounded Borel $m$
\[
 \int_D m(z)\Delta R_i(z)\,dz
  =-\int m(z)\chi_X\,d\pi_X-\int m(z)\chi_Y\,d\pi_Y .
\]

For $0<s<1$ put $\phi(t)=(s-t)_+$ and
\[
 L(s)=\int_D\left[\int_0^1\phi(t)\chi_X(t,1,v)\,dt
                  -3\int_D \phi(t)\chi_X(t,r,v)\,dt\,dr
            \right]dv .
\]
Use the derivative along the upper edge there.
The two substitutions in the proof of
Theorem~\ref{thm:convex52} give, whenever
$(\pi_X+\pi_Y)\{t=s\}=0$,
\begin{equation}\label{eq:orderedcharges52}
 L(s)\le\int_{t<s}\chi_Y\,d\pi_Y+
                       s\int_0^1\Delta U_Y(r)\,dr.
\end{equation}
We detail the changes. Use the sum of the $M,N$ utilities
for $j$ at $t+h\phi(t),t-h\phi(t)$ respectively and the
corresponding shifted rival menus. The slope comparison at
the seam and the nonnegative slack for $X$ use just the
order of first awards. The lower extension of the second
utility by its $Y$ axis needs no discount by the canonical
bounds $C\ge B$, $P\ge0$. For negative arguments take the
lower limiting response from $N$ as in that proof. This
gives the same bound on the loss in sum units,
$h\int_{t<s}\chi_X\,d\pi_X$, and the derivative for $j$
is $L(s)$. For $i$ the derivative now equals
\[
        \int_{t<s}\Delta R_i(z)\,dz-s\int_0^1\Delta U_Y(r)\,dr,
\]
because the two strips at zero belong to different auctions.
Indeed the changes of variables on $(0,s)$ have factors
$(1-h)^{-1}$ and $(1+h)^{-1}$ and the removed and added
intervals have length $sh$. Substitute the charge identity
above to obtain \eqref{eq:orderedcharges52}.

At $s=1$, integration by parts in $t$ gives
\[
 L(1)=\Delta r_j-\Delta A_{jX}-\Delta H_{jY}
      =\Delta Q_{jY}+\int_0^1\Delta U_Y(r)\,dr ,
\]
using Theorem~\ref{thm:single48} and
$r_j=Q_{jX}+Q_{jY}$. Since $\chi_Y\ge0$ at its prices,
subtracting \eqref{eq:orderedcharges52} along regular
$s\uparrow1$ gives
\[
   \int_D(k_N-k_M)\,dv-3\Delta A_{jX}
    =L'(1-)\ge\int_0^1\Delta U_Y(r)\,dr.
\]
Here the first term is the upper-edge first-award difference.
This comparison is valid even if the price measure charges
the upper edge. Consequently the single-good identity yields
\[
     \Delta Q_{jX}\le\int_D(k_N-k_M)\,dv
                     -2\Delta A_{jX}+\Delta H_{jY}.
\]
On any deterministic menu, with $d=P+B-C$ of either sign,
the first sale probability is $1-P+d(1-B)+d^2/2$. Thus
the conditional expression for $-k-2A_{jX}+H_{jY}$ equals
$P+l-l^2-2$, by substitution of $k=P-d$, $l=B-d$.
Taking differences proves the bound.
\end{proof}

\begin{theorem}[Upgrade prices identify a deterministic unrestricted optimizer]\label{thm:upgradeunique52}
Among deterministic mechanisms attaining the unrestricted
optimum, the two upgrade price fields of both bidders determine
all allocations and payments up to null sets. In particular a
deterministic optimizer cannot have both upgrade prices common
to the bidders.
\end{theorem}
\begin{proof}
Compare two optimizers with both upgrades fixed. On each
rival slice their three nonempty prices differ by a common
fee since $P=C-l$, $B=C-k$. Choose the cheaper triple for
bidder one and the dearer triple for bidder two. Also make
the opposite choices. A fee changes only the comparison
with the empty choice, so for each good the cheaper rule
gives the maximum of the old awards, the dearer rule their
minimum, off ties. These choices satisfy capacity because
$\max(a,a')+\min(b,b')\le1$ if $a+b,a'+b'\le1$.
After repair their total revenues add to $2\OPT$, so both
are optimizers. Comparing the two for bidder one in this
order, Theorem~\ref{thm:orderedcharges52} gives
$0\le-\int_D(P_N-P_M)\,dv$. Since $P_N\ge P_M$ in this
comparison the two triples must agree almost everywhere.
Reverse the order for bidder two. The final statement follows
by comparing with the bidder exchange and applying
Theorem~\ref{thm:gap29}.
\end{proof}

\begin{corollary}[Comparable deterministic optimizers]\label{cor:comparable52}
Suppose on each bidder's rival slices the two menus from
two deterministic unrestricted optimizers are comparable
in allocations, meaning one gives weakly more of both goods
at almost every own report. The order can depend on bidder
and rival report. Suppose also that on each such slice either
\begin{enumerate}
\item the menu with larger awards has weakly smaller signed
discount $P+B-C$, or
\item the two menus have at least one common upgrade,
with either physical item allowed.
\end{enumerate}
Then the two auctions agree almost everywhere.
\end{corollary}
\begin{proof}
Sort the two triples by this allocation order and assign the
larger awards to bidder one and the smaller to bidder two, then
reverse both choices. The order is measurable by integration
of positive parts of the allocation differences. As in
Theorem~\ref{thm:upgradeunique52}, these are two optimizers.
For each bidder compare the sorted auctions in the order
with larger awards in $M$. Thus
\[
 a=P_N-P_M,\quad b=B_N-B_M,\quad e=k_N-k_M,\quad f=l_N-l_M
\]
are all nonnegative almost everywhere, by comparing the first
and second allocation thresholds at the two ends of the
other coordinate. Write $c=C_N-C_M$, so $e=c-b$, $f=c-a$.
The signed discount comparison gives $c\le a+b$, also
automatic if $e=0$ or $f=0$. Thus $e+f\le a+b$.
The sum of the two upper bounds in
Theorem~\ref{thm:orderedcharges52} has integrand
\[
          e(k_N+k_M-1)+f(l_N+l_M-1)-a-b\le0 .
\]
The sign is strict wherever the menus differ, since a
strictly positive upgrade difference forces the corresponding
sum of upgrades to be strictly less than two. The lower
charge bounds prove equality of the menus almost everywhere.
\end{proof}
\begin{corollary}[Upgrade prices of comparable optimizers]\label{cor:largeupgrade52}
More generally under the allocation comparison of
Corollary~\ref{cor:comparable52}, take the local larger-award
menu as $M$ and the smaller as $N$ for each bidder separately.
If the two optimizers differ then for each bidder on a positive
area of rival reports one must have simultaneously
\[
  C_N-C_M>(P_N-P_M)+(B_N-B_M),\qquad
                      (C_N-B_N)(C_N-P_N)>1/3 .
\]
The excess in the first inequality is the larger menu's
advantage in signed discount.
\end{corollary}
\begin{proof}
Use the two sorted optima of the preceding proof.
For a fixed bidder compare the one receiving the larger
awards to the other. At a rival report let $F$ denote
conditional revenue, and use $a,b,c,e,f$ as in that proof.
The sum of the two charges to this bidder equals its own
revenue. Therefore
\[
 \int_D\Big[
     F_M-F_N+a+b-e(k_N+k_M-1)-f(l_N+l_M-1)
                 \Big]dv\le0.
\]
On almost every slice $F_M\ge F_N$ by conditional equality
and the order of allocations at each price. Thus on
$c\le a+b$ the integrand is strictly positive for distinct
menus by the preceding calculation.

For $c>a+b$ integrate along the segment of price triples
from $M$ to $N$, with $k=C-B$, $l=C-P$, $d=P+B-C$
at the intermediate triple. The integrand above equals the
average along this segment of
\[
   3P l a+3B k b+(1-3kl)c
       +\tfrac32\big[(d_+)^2 c+((-d)_+)^2(a+b)\big].
\]
Indeed the partial derivatives of $-F$ in $P,B,C$ are
respectively $(3P-2)l+3((-d)_+)^2/2$,
$(3B-2)k+3((-d)_+)^2/2$ and
$2(k+l)-1-3kl+3(d_+)^2/2$, by the allocation areas.
The formulas coincide at separation and may be integrated
to a boundary by continuity. Since $e,f>0$, both upgrades
increase strictly. Hence if $k_Nl_N\le1/3$, the third
term is strictly positive in the interior and all others
are nonnegative. This proves the claim since each bidder's
menus must differ on positive area by Theorem~\ref{thm:ties48}.
\end{proof}
\subsection{Inactive options and asymmetry at both upper edges}
\label{sec:top52}
The main conclusion of this section is
Theorem~\ref{thm:crossedge52}. First we compute the revenue
correction at price one and the restrictions on its support.
\subsubsection{A translation identity even when a price reaches one}
\label{sec:upper52}
Assume a deterministic unrestricted optimizer with discounts
almost everywhere. Use bidder $j$'s report $z=(t,r)$ and
bidder $i$'s report $v=(x,y)$, with $P(v),B(v),C(v)$ the
prices offered to $j$. Retain the notation of
Lemma~\ref{lem:rankshift48}. Define
\[
 M_X(v)=
 \begin{cases}
 0,&P<1,\\
 C-1,&P=1,\ C<1+B,\\
 1,&P=1,\ C=1+B .
 \end{cases}
\]
For fixed $v$, denote the limiting demands of $j$ as
$t\uparrow1$ by $b^*(r,v)$. They are, off ties,
\[
 \begin{array}{c|cc}
  &X&Y\\ \hline
 P<1&1&\mathbf1_{r>C-P}\\
 P=1,\ C<1+B&\mathbf1_{r>C-1}&\mathbf1_{r>C-1}\\
 P=1,\ C=1+B&0&\mathbf1_{r>B}.
 \end{array}
\]
Thus $M_X(v)$ is the length of the set of $r$ where the
first item is not demanded at that limit. Let $V(r)$ be
bidder $i$'s maximum conditional revenue against these demands
with the capacity inequalities imposed almost everywhere.
This maximum allows all lotteries.

\begin{theorem}[A translation identity at the upper edge]\label{thm:upper52}
For almost every $r$ one has
$\operatorname*{ess\,lim}_{t\uparrow1}R_i(t,r)=V(r)$.
The following identity includes all three cases of the table:
\[
  a_{jX}+\int_D B(1-B)\,dv+\int_0^1U_Y(r)\,dr
   =\int_D[C-(C-P)^2-M_X]\,dv+\int_0^1 V(r)\,dr .
\]
\end{theorem}
\begin{proof}
By discount the reverse demands are nondecreasing in each
coordinate, up to ties, so conditional optimality gives an
essentially nonincreasing revenue along almost every line
of fixed $r$. The limit is at least $V(r)$ by nesting.
Take a sequence of regular levels and a subsequence with
converging canonical price triples. Uniform convergence
of the utilities gives convergence of revenue and almost
everywhere convergence of the gradients to those of the
limit. By the table and Fubini the limiting menu is feasible
for $V(r)$, giving equality. Thus a deterministic maximizing
reply exists for almost every $r$. A measurable choice can
be made by the compact maximization argument of
Theorem~\ref{thm:continuous48}, now on the compact set of
deterministic menus. The same holds with any additional
closed constraint met by the limiting menus.

The limiting payment of $j$ integrated over $r$, at fixed
$v$, is $C-(C-P)^2-M_X$. Indeed the three cases give
$P(C-P)+C(1-C+P)$, $C(2-C)$ and $B(1-B)$, respectively.
Write $T$ for its integral over $v$.

Translate $t$ to $t+h$ as in Lemma~\ref{lem:rankshift48},
subtracting $h$ from each price containing $X$. Before doing
so, on $P=1$ omit the first singleton and on $P=1,\ C=1+B$
omit the bundle as well. Both omissions preserve the old
utility on the square and its almost everywhere allocations.
On the part with $0<t+h<1$, copy the response at $(t+h,r)$.
For $h<0$ fill $t+h<0$ with the maximizing pure response
for $U_Y(r)$, precisely as in that lemma.

For $h>0$ on $t+h>1$ give $i$ a maximizing response for
$V(r+h)$ when $r+h<1$, and nothing otherwise. Indeed in
the first and third rows of the table the extended menu
gives the demands in the table at $r$, bounded by those at
$r+h$. In the middle row it sells the bundle exactly at
$r>C-t-h$, which implies $r+h>C-1$ as $t<1$.
This is enough for capacity, using the measurable replies
and Fubini, followed by the usual repair.

On the upper strip the payments of $j$ before the price
subtraction average to $T+o(1)$, whether adding or removing
the strip, by the table and bounded convergence. The responding
revenues on that strip average to $\int V+o(1)$ by the
limit just proved and by the change of variables in $r$.
On the lower strip the corresponding limits are
$\int B(1-B)$ and $\int U_Y$ by
Theorem~\ref{thm:dilate48}. The price subtraction contributes
$-ha_{jX}+o(|h|)$. The derivative at zero must vanish, giving
the identity.
\end{proof}

\begin{lemma}[First prices tending to one]\label{lem:sepend52}
Suppose, in addition, that the first price offered to $i$
at $(t,r)$ has essential limit one as $t\uparrow1$ for almost
every $r$. Then the set of $v$ on which $P=1,\ C=1+B,\ B<1$
has area zero.
\end{lemma}
\begin{proof}
Every limiting maximizing response constructed in
Theorem~\ref{thm:upper52} now has first price one. Select such
responses measurably. In particular, at almost every own type
a first award in a selected response always includes a second
award.

On the indicated set of $v$ lower the bundle price to $1+B-h$
for small $h>0$, leaving the singletons unchanged. An added
award requires $t>1-h$ and $r>B-h$. Only on $t>1-h$
replace bidder $i$'s menus by the selected top response at
$r+h$, using no sale if $r+h\ge1$. On this strip the
unchanged reverse demands are bounded by those in the table
at $r+h$. At any added award the last row of that table
already gives $j$ the second item at $r+h$, so the response
of $i$ gives neither good. This proves feasibility almost
everywhere and the usual repair applies.

The response change costs $o(h)$ by the top trace. On each
changed reverse menu the bundle gains the first item at
$t>1-h$, $r>B$ with payment increase $1-h$. Other changes
there only replace no sale by a positive payment. Thus the
integrated gain is at least $h(1-h)$ times the integral of
$1-B$ over the indicated set, before the response cost.
Optimality proves the assertion.
\end{proof}
\subsubsection{When upper-edge supply cannot go unused}
\label{sec:supply52}
Use Theorem~\ref{thm:upper52}. Write $W(r)$ for the maximum
responding revenue when the first item is completely forbidden
and the second has the same restrictions as for $V(r)$.
Select any deterministic maximizing reply for $V(r)$ obtained
as a measurable limit of the old replies as $t\uparrow1$.
Use its canonical prices $(p(r),b(r),c(r))$ in that physical
order. Define $a=1-p$, $d=p+b-c$, and $S(r)$ to be the first
sale probability in this reply. Put
$m(r)=\int_D(1-b_X^*(r,v))\,dv$.

\begin{theorem}[Upper-edge supply under discount]\label{thm:supply52}
For any discounted deterministic unrestricted optimizer,
\[
 \int_0^1[m(r)-S(r)]\,dr
 +\int_0^1\!\left[
 a^2+\tfrac32ad^2+\tfrac12d^3
       +(2-3b)(ad+d^2/2)\right]dr\ \le0 .
\]
In particular, if $m$ has positive integral, a positive length
of upper-edge reports must have $d>0$ and $b>2/3$.
\end{theorem}
\begin{proof}
For $h>0$ repeat the forward translation in
Theorem~\ref{thm:upper52} but now retain the inactive options.
For $t+h>1$ the first item sells for sure, and the second
item still sells exactly at $r>C-P$. Thus the responding menu
on the added strip may earn $W(r)$. In the derivative the
reverse payment term rises by $\int_D M_X=\int_0^1m$,
and the responding term changes by $\int(W-V)$.
Optimality and the identity with omitted options therefore imply
$\int V\ge\int(W+m)$.

The separate sale of only the second good at price $b$ is
feasible for $W$ since the selected discounted menu sells
that good whenever $y>b$. Also $S(r)\le m(r)$ by capacity.
Writing $F$ for conditional revenue, direct subtraction gives
\[
 F(p,b,c)-b(1-b)-S
 =-a^2-\tfrac32ad^2-\tfrac12d^3
                 +(3b-2)(ad+d^2/2).
\]
Indeed the first singleton cell has area $a(b-d)$,
the bundle cell area $(a+d)(1-b)+ad+d^2/2$,
and the second singleton cell area $(1-b)(p-d)$.
Insert this formula in the integrated inequality.
If the indicated set with $d>0$ and $b>2/3$ has length
zero, all terms on the left are nonnegative, so $a=d=0$
and $m=S=0$ almost everywhere.
\end{proof}

\begin{corollary}[Singleton prices with prices at one]\label{cor:supply52}
Theorem~\ref{thm:rankshift48} remains valid on replacing
the requirement that both prices be strictly below one by
the following alternative for both bidders and both physical
orders. In the limiting response as the first rival coordinate
tends to one, either there is no strict discount or the second
price is at most $2/3$, for almost every remaining coordinate.
It suffices that such limits can be selected measurably.
\end{corollary}
\begin{proof}
The theorem forces $\int M_X=0$ in all orientations. This
property holds also in both rank comparisons, because the
canonical prices there use the same common bundle price,
and $M_X=0$ when $P<1$ or when $P=C=1$. These two cases
exhaust the zero set by the canonical bounds.
Thus all the limiting responses in the ordered optimizers
receive no first good, almost everywhere. Their revenues
agree by the common limiting bundle price as in
Theorem~\ref{thm:rankshift48}. The translation identity of
Theorem~\ref{thm:upper52} now has zero edge correction, so
that proof applies unchanged.
\end{proof}
\subsubsection{Localizing the value of upper-edge capacity}
\label{sec:support52}
Keep Theorem~\ref{thm:upper52} and its notation.
For a Borel set $E\subset D$ let $V_E(r)$ denote the same
conditional value as $V(r)$ except that the first item
is also forbidden on $E$ almost everywhere. Use $W=V_D$.
Choose any measurable family of maximizing responses to
$V(r)$, possibly using lotteries, and let $a(r,v)$ be their
first marginal. Put
\[
         N(E)=\{r:\ \int_E a(r,v)\,dv>0\}.
\]

\begin{theorem}[The value of upper-edge capacity]\label{thm:support52}
Every such choice satisfies
\[
        \int_E M_X(v)\,dv
         \ \le\ \int_0^1[V(r)-V_E(r)]\,dr
         \ \le\ \int_{N(E)} [V(r)-W(r)]\,dr .
\]
Consequently the reports $v$ with $M_X(v)>0$ are exactly
those with $\int_0^1 a(r,v)\,dr>0$, up to an area-null set.
This equivalence concerns positive measure of use, even when
a particular report could be assigned a good on ties.

In particular the set
\[
               \{(x,y):P(x,y)=1,\ C(x,y)>1\}
\]
agrees up to null sets with $\{(x,y):x>K(y)\}$ for a
nonincreasing $1$-Lipschitz function $K:[0,1]\to[0,1]$.
It is determined by any measurable family of deterministic
maximizing edge replies obtained in
Theorem~\ref{thm:upper52}.
\end{theorem}
\begin{proof}
Use the positive translation in Theorem~\ref{thm:upper52},
retaining all four affine options on $E$ and using that
theorem's omissions elsewhere. On $t+h>1$ the buyer
receives the first item everywhere on $E$. The second demand
there is $\mathbf1_{r>C-P}$, as in the table. Use a maximizing
response for $V_E(r+h)$ on $r+h<1$, with no sale otherwise.
The same comparison and measurability proof applies. The
first-order change from the zero derivative in that theorem
is exactly $\int_E M_X+\int(V_E-V)$, so must be nonpositive.
Outside $N(E)$ the original response remains feasible,
and everywhere $V_E\ge W$. This gives both inequalities.

Apply the inequalities to a Borel version of the set where
$\int a(r,v)\,dr=0$. Fubini makes its neighborhood $N(E)$
null, proving one implication. The other follows from
$\int a(r,v)\,dr\le M_X(v)$ by capacity. To identify the set,
write $(p_r,b_r,c_r)$ for the selected deterministic limiting
prices. For almost every $r$ the first assignment is made
above the threshold
\[
  \tau_r(y)=\max(c_r-b_r,\min(p_r,c_r-y))
\]
up to area-null ties. The essential infimum of these thresholds
over $r$ is a nonincreasing $1$-Lipschitz function $K$,
by the common bounds. Fubini now gives the stated description
since $M_X>0$ is precisely $P=1,\ C>1$ by the singleton floor $B\ge1/3$.
\end{proof}
\subsubsection{A pressure test with no exclusions at the top}
\label{sec:end52}
Suppose two unrestricted deterministic optimizers have discounted
menus with common bundle price on each bidder's slices. Sort the
singletons by Theorem~\ref{thm:rank42}, retaining both optimal
sorts. For bidder $j$ write $+$ for the sort with first price
$P_-$ and second price $B_+$, and $-$ for the other sort with
prices $P_+,B_-$. Bidder $i$ has the opposite assignment of
ranks. Here subscripts $-,+$ mean the smaller and larger prices.
Write $z=(t,r)$ for $j$'s report, $v=(x,y)$ for $i$'s report,
$b$ for $j$'s allocation and $\Delta$ for the value in the $+$ sort less its value in the $-$ sort.
Put $\chi=\Delta b_X$, $\eta=-\Delta b_Y$, both nonnegative
away from ties. Use any common minimizing zero-surplus prices.
\begin{theorem}[A pressure test at the top]\label{thm:end52}
Without any restriction at price one,
\[
 \liminf_{h\downarrow0}\frac1h
       \int_{\{t>1-h\}}\eta\,d\pi_Y
 \ \ge\ \Delta Q_{jX}+
 \int_D (P_+-P_-)(2C-P_+-P_-)\,dv .
\]
In particular strict disagreement in the first prices on
positive area requires a positive first-order mass of
\emph{second}-good differences right up to the first-coordinate
edge. The same test applies in the other physical order.
\end{theorem}
\begin{proof}
Use Borel optimal representatives with the stated price
relations on every rival slice. This can be done by taking
limits in the compact joint price graphs as in
Section~\ref{sec:detproof}, keeping both auctions together.
The price relations are closed. The order of the two
allocation differences holds almost everywhere at their
respective prices by Theorem~\ref{thm:noties48} and the
threshold formulas. No difference can be charged on $t=1$:
the opponent faces a prior-null rival set there, hence pays
zero charge in both auctions, and $j$ exhausts each priced
item there almost everywhere. This applies on $t=0$ too.

Set $D_Y=\int_0^1\Delta U_Y(r)\,dr$ and let
\[
 a(t)=\int_D\int_0^1\chi(t,r,v)\,dr\,dv,\qquad
 e(t)=\int_D\chi(t,1,v)\,dv
\]
using the tangential derivatives on the edge. For $0<s<1$
with zero price mass on $t=s$, set $\phi(t)=(s-t)_+$.
In the two auctions substitute $t_\pm=t\pm h\phi(t)$,
$0<h<1/4$. For bidder $j$ use the sum of the utilities at
$t_+$ and $(t_-)_+$, keeping the second report fixed. For $i$
use the sum of its two menus at the shifted rival reports
$t_+$ and $|t_-|$. Work in sum units, dividing by two at the end.

The first sum is convex on both sides of $t=s$, and across
the seam as well. At a point of the seam take supporting
slopes of the two original menus using their left first
derivatives. These are ordered by the first demand thresholds.
In any line crossing the seam toward increasing $t$ the
left directional derivative is at most the sum obtained
using these slopes with horizontal coefficients multiplied
by $1-h,1+h$, respectively. The right derivative is at
least the corresponding sum with no multipliers. Their
order gives convexity. Off the seam take the transformed
supports. Below $s$ they reduce the first allocation relative
to the two ordinary shifted profiles by at least $h\chi$
at $\pi_X$-almost every profile. Indeed the reduction is
$h[b_X^+(t_+)-b_X^-(t_-)]$ for positive $t_-$, and
at least $h b_X^+(t_+)$ otherwise, using monotonicity.
In the latter case use first allocation zero and second
allocation $\mathbf1_{r>B_-}$ for the clamped branch,
which does not exceed the second demand at the reflected
report by discount. These choices preserve capacity off
the seam. They are supporting slopes on the convex sums.
The conditional cover applies directly to the two sums,
using any supporting slopes on the null seam. The sum
utilities vanish at the origin by the singleton floor.

The revenue change of $j$ divided by $h$ tends to
$\int_0^s(s-t)[e(t)-3a(t)]dt$ by the edge identity and
bounded convergence.
For $i$ the limit is
$\int_{\{t<s\}}\Delta R_i(z)\,dz-sD_Y$
by the change of variables and the strip convergence in
Theorem~\ref{thm:axisgeneral48}. In fact reflection adds a
copy of $0<t<hs$ in the minus auction, while the plus auction
omits this strip. By saturation and conditional equality,
\[
 \int_{\{t<s\}}\Delta R_i(z)\,dz
       =-\int_{\{t<s\}}\chi\,d\pi_X
         +\int_{\{t<s\}}\eta\,d\pi_Y .
\]
The first term accounts for the price bound on slack.
Consequently
\[
 I(s)=\int_0^s(s-t)[e(t)-3a(t)]\,dt
       +\int_{\{t<s\}}\eta\,d\pi_Y-sD_Y\le0.
\]
Approaching from above extends the bound with $t\le s$
in the price term.

At $s=1$ one has equality. Indeed the first integral is
$\Delta r_j-\Delta H_{jY}-\Delta A_{jX}$ by integrating
the derivative of utility in the first coordinate.
The assertion follows from
Theorem~\ref{thm:single48} and $\Delta r_j=\Delta Q_{jX}
+\Delta Q_{jY}$. Subtract the bound at $s=1-h$ with
$t\le s$ from this equality and divide by $h$.
It gives the required lower bound with right side initially
$D_Y+\int_0^1(3a-e)$. Now $\int e=\int_D(B_+-B_-)$ and
the two sorted menus give
\[
 \int a=\int_D\left[
  (C-(P_-+P_+)/2)(P_+-P_-)
   +(1-(B_-+B_+)/2)(B_+-B_-)\right]dv
\]
by the discounted sale formula. Substitute
$D_Y=\Delta Q_{jX}-\Delta A_{jX}-\Delta H_{jY}$
and $\Delta H_{jY}=\int_D(1-B_--B_+)(B_+-B_-)\,dv$
to finish.
\end{proof}
\begin{corollary}[First-price limits at the top]\label{cor:wedge52}
For a deterministic unrestricted optimizer and its bidder exchange, under discount with a common bundle field, take the two sorts above. Suppose
both first prices tend essentially to one as $t\uparrow1$
for almost every $r$. Then
\[
      \operatorname*{ess\,sup}_{P_+(x,y)<1}x=1 .
\]
In particular the first price limits are uniform in the
other coordinate up to null sets. Moreover
$\{P_+=1,\ C=1,\ x+y<1\}$ is null.
\end{corollary}
\begin{proof}
Write $a_0$ for the displayed supremum, zero if the set is
null, and suppose $a_0<1$. Use the sort with bidder $j$
offered $P_+$ and $i$ offered $P_-$. On $x>a_0$ we have
$P_+=1$. Every selected limiting response in
Theorem~\ref{thm:support52} here has first price one and
bundle price at least one, so its first awards require $x+y>1$.
Consequently $C=1$ almost everywhere on the wedge
\[
             E=\{(x,y):x>a_0,\ x+y<1\}.
\]
Because the bundle field is common this equality holds
for both sides of the comparison.

For small $h>0$ lower the price $P_+=1$ to $1-h$ on $E$
at fixed other prices. This remains discounted by the singleton
floor $1/3$. Each changed menu earns an additional
$\int_0^h(1-3s)s\,ds=h^2/2-h^3$ by the discounted price
derivative. New first sales require
\[
        (t,r)\in T_h=\{1-h<t<1,\ 0<r<1-t\}
\]
up to null ties, since $r<h$ and an old bundle already
wins above the line $t+r=1$.
On $T_h$ raise the opposite first price $P_-$ to one at
fixed $B_+,C$. Here $C=1$ by the common field, as $T_h$
is contained in the same wedge for $h<1-a_0$.
There is now no first sale to a report in $E$. This price
rise adds at most a second item replacing an old first
singleton, against which the old rival could not have taken a
bundle. The rival's second singleton is excluded by $r<h<1/3$
and its first-price cut cannot add second demand. Thus
capacity holds almost everywhere and the usual repair applies.

By discount and capacity $P_-(t,r)\ge q(t)$ almost everywhere,
where $q(t)=\operatorname*{ess\,sup}_{P_+(x,y)<t}x$.
Hence the cost on each changed response is at most
\[
       \int_{\max(A,q(1-h))}^1(3u-2)(1-u)\,du .
\]
Divide total gains and costs by $|T_h|=h^2/2$ and let
$h\downarrow0$. Since $q(1-h)\to a_0$, optimality would imply
\[
  \int_{a_0}^1(1-u)\,du
          \le \int_{\max(A,a_0)}^1 (3u-2)(1-u)\,du .
\]
The strict inequality in the other direction contradicts
$a_0<1$. The uniform conclusion follows from the lower bound
by $q$.

Finally if $x+y<1$ and $P_+=1$ on a positive area then
the singleton cut there also adds first sales only on
$T_h$ when $C=1$. Restrict to a positive area with
$x<1-\delta$ for some $\delta>0$. For all sufficiently
small $h$, $P_-$ exceeds $1-\delta$ on $T_h$ and $C(t,r)$
does too. To exclude a bundle, further restrict the
changed positive area to $x+y<1-\delta$ for some such
$\delta$. Thus the cut is already feasible at strict
gain with no change to the response. This proves the last
assertion.
\end{proof}
\subsubsection{A necessary asymmetry at both upper edges}
\label{sec:crossedge52}
Suppose a deterministic unrestricted optimum has discounts and
a common bundle field $C$ under bidder exchange. Sort it with
its bidder exchange by Theorem~\ref{thm:rank42}. Call the two
menus $L=(P_-,B_+,C)$ and $H=(P_+,B_-,C)$, where signs are
pointwise minima and maxima. In auction $M$ give $L$ to
$j$ and $H$ to $i$, in $N$ reverse both. Both are optima.
Write $z=(t,r)$ for the report of $j$, $v=(x,y)$ for that
of $i$. Put $b=B_+-B_-$.

\begin{theorem}[Conditions at both upper edges]\label{thm:crossedge52}
In each physical order of the goods, all the following are
necessary.
\begin{enumerate}
\item The first prices differ on positive area and
\[
 \liminf_{h\downarrow0}\frac1h
               \int_{t>1-h} b(t,r)\,dt\,dr>0 .
\]
\item The set $\{P_+=1,\ C>1\}$ has positive area. In the
limiting reply to $H$ as the first rival coordinate tends
to one, there is a positive length of remaining coordinates
with strict discount and second price above $2/3$.
\item If the sets $\{P_+=1\}$ and $\{P_-=1\}$ coincide
up to null sets, then on a positive length of the first
coordinate's upper edge the limiting second prices
satisfy $b_-<b_+$ and $b_-+b_+>4/3$. Moreover
$\operatorname*{ess\,sup}_{P_+(x,y)<1}x=1$.
\end{enumerate}
In particular even one physical order with a common limiting
second price is impossible, without excluding prices
equal to one or large interior singleton prices.
\end{theorem}

\begin{proof}
If one singleton were common, put that good second. The two
sorts have ordered first awards, common $B$ and common $C$,
so $k=C-B$ is unchanged. Theorem~\ref{thm:convex52}
identifies the two auctions. This gives bidder symmetry in the
original mechanism, forbidden by Theorem~\ref{thm:gap29}.

Put $\eta=b_Y^N-b_Y^M$ for the difference of $j$'s awards.
By Theorem~\ref{thm:end52} the nonnegative measure
$\omega=\eta\,\pi_Y$ satisfies
\[
 \liminf_{h\downarrow0}h^{-1}\omega\{t>1-h\}
 \ge\Delta Q_{jX}+\int_D(P_+-P_-)(2C-P_+-P_-)>0
\]
where $\Delta=M-N$. Strict positivity follows by canonicity
and the price difference. This measure is also the charge on
the additional second awards of $i$ in $M$, by saturation.
Each of its projections to a report square is bounded by
twice area by conditional equality and the bound two on
normalized revenue.

\paragraph{A diagonal equality is negligible.}
On regular reports $v$ the two sorted menus must admit
compatible active allocations at $(v,v)$, by pointwise repair
and preservation of conditional utilities. In particular
$C(v)\ge x+y-b(v)$. For if $C<x+y$ the two buyers must take
opposite singletons, with $L$ taking the first. Each has
utility at least $x+y-C$, so $B_-\le C-x$ and $B_+\ge y$.
If $P_-=1$ this split is impossible and $C(v)\ge x+y$.

In fact
\[
       \{P_-=1,\ C=1+B_-,\ C=x+y\}
              \quad\text{has area zero}.
\]
On this set $B_-=x+y-1<y$ off the boundary.
If the set had positive area take an interior density point
and two nearby reports $v,w$ in the set with both coordinates
of $v$ strictly higher and $w_2>B_-(v)$. Such pairs have
positive product measure by taking two separated subsquares
near the density point and using the strict margin $1-x$ there.
The buyer with $L$ at $w$ must get $Y$ at $v$, since
$C(w)=w_1+w_2$ and $P_-(w)=1$. The buyer with $H$ at $v$
strictly buys $Y$ at $w$. This violates capacity.

\paragraph{Charging the two kinds of switches.}
On $\omega$ the buyer $i$ gets $Y$ under $H$ at $z$ and
loses it under $L$. We may work in the interior at regular
slices by the two absolutely continuous projections. The
no-tie theorem applies to $Y$ for both buyers, so a switch
has unit size. At discounted menus the active bundles have
a smallest member under inclusion, since the active family
is closed under intersection and union. Use these choices
in tests of the conditional dual. At either item's own price
they agree in that component with actual optimal awards.

First consider a switch where the second singleton is active
for $i$ under $H$, including a tie with the bundle. Then
$B_-(z)<y\le B_+(z)$. In the conditional cover for $i$
replace its utility $f(x,y)$ in $M$ by $f(x,(y-b(z))_+)$.
Both awards weakly decrease by discount, and the second
award disappears on this event, using the minimum choice
at ties. The conditional revenue loss is at most $5b(z)$
by the edge formula and the uniform utility change.
Subtraction from conditional equality bounds this part of
$\omega\{t>1-h\}$ by $5\int_{t>1-h}b(z)\,dz$.

In every other switch $i$ must take a strict bundle under
$H$. Since $x+y>C(z)$ and $i$ does not take $Y$ under $L$,
it must then take $X$ under $L$. Consequently $j$ takes
nothing in $M$ and only $Y$ in $N$. In particular
\[
      t\le P_-(v),\quad B_-(v)<r,\quad
      t+r\le C(v)\le1+B_-(v),\qquad x+y>C(z).
\]
On $t>1-h$ the $Y$ purchase in $N$ has utility less than
$h$. Charge an entry fee $h$ to $j$ under $H$ at those
rival slices, using $(g-h)_+$. This only removes sales,
kills this purchase, and costs at most $5h$ in conditional
revenue. Thus the mass of such switches with $v$ restricted
to any measurable set $E$ is at most $5h|E|$, by the same
cover comparison.

Suppose the mean of $b$ on the upper strip tends to zero
along a sequence. For fixed $\delta>0$ the mass where
$b(z)>\delta$ is $o(h)$ by the projection bound. Elsewhere
the switches of the second kind require
\[
 P_-(v)>1-h,\quad 0\le1+B_-(v)-C(v)<h,\quad
              C(v)-x-y<h+\delta ,
\]
by the diagonal bound on $C(z)$. Apply the fee estimate
to this set, divide by $h$ and take the upper limit.
It is bounded by five times the area where $P_-=1$,
$C=1+B_-$ and $C-x-y\le\delta$. This tends to zero as
$\delta\downarrow0$ by the diagonal argument. Both kinds
therefore give $o(h)$ in total, contradicting the strict
lower bound. This proves the first part.

\paragraph{Inactive prices.}
If $\{P_+=1,C>1\}$ were null, then by the singleton floor the edge corrections in
Theorem~\ref{thm:upper52} would both be zero. Both responding
limits must then sell only the second good, at the same price
since the common limiting bundle price is one plus that price.
Along any common sequence of regular levels tending to one,
take a convergent subsequence of both price triples.
The trace proof gives the asserted form of each limit.
This suffices by bounded convergence to contradict the
first part. The last assertion of part two now follows from
Theorem~\ref{thm:supply52} in $N$.

If the price-one sets coincide, put
$q(t)=\operatorname*{ess\,sup}_{P_+(x,y)<t}x$.
Capacity gives $P_-(t,r)\ge q(t)$ almost everywhere by
discount. If $q(1-)=1$ both first prices tend to one
uniformly off null sets. Otherwise both equal one on
$x>q(1-)$ up to null sets, giving the same limits.
Corollary~\ref{cor:wedge52} gives $q(1-)=1$.
Lemma~\ref{lem:sepend52} removes separate first prices
of one with second price below one. Thus the first edge
corrections in $M,N$ coincide, including at $C=2$.
For almost every $r$ both limiting triples exist, since
every cluster limit is an optimal discounted response to
the same binary constraints within its own auction, unique
among discounted replies by Theorem~\ref{thm:reply37}.
Write these triples of $i$ as $(1,b_-,c)$ in $M$ and
$(1,b_+,c)$ in $N$. Subtract Theorem~\ref{thm:upper52} and
use Theorem~\ref{thm:single48} to get
\[
 0<\Delta Q_{jX}+\int_D(P_+-P_-)(2C-P_+-P_-)
       =\int_0^1\int_{b_-}^{b_+}(3u-2)(c-u)\,du\,dr .
\]
The inner integral is nonpositive if the midpoint is at
most $2/3$, by expanding about the midpoint. This proves
the third assertion.
\end{proof}
\subsection{Price crossings under asymmetric competition}\label{sec:crossing52}
\subsubsection{What an opposite ordering of first and bundle prices costs}
\label{sec:law52}
Consider any two deterministic unrestricted optimizers, with
discounts on both sides almost everywhere. They may be a single
optimizer and its bidder interchange. Use the same minimizing
prices of Corollary~\ref{cor:zeroprofitprices} for both auctions.
At a fixed bidder's rival report $z=(t,r)$ write
$\pi_{X,z},\pi_{Y,z}$ for the conditional price measures of
Theorem~\ref{thm:tangent48}, $\alpha=d\lambda/d\nu$.
The coordinate pair $v=(x,y)$ is this bidder's own report.

At each regular report where the smaller first price is paired
with the larger bundle price, label the auctions locally as
\[
           u=(p,b_1,c+s),\qquad v'=(p+d,b_2,c),
                     \qquad d>0,\quad s\ge0.
\]
For this same labeling let $T_1(v),T_2(v)$ and $D_1(v),D_2(v)$
be the opponent's first and second prices, respectively, in the two auctions. Put
\[
     k=c-b_2,\quad a=\max(p,k),\quad \ell=c+s-p,\quad
     E=\{a<x<p+d,\quad c<x+y<c+s\},
\]
and
\[
 \begin{aligned}
   G&=\{\,p<x\le k,\ x+y>c+s,\ T_2(v)<t<T_1(v)\,\},\\
   J&=\{\,x>p,\ \ell-d\le y\le \ell,\ 
                        D_1(v)<r<D_2(v)\,\},\\
   K&=\int_p^a[2w-1-(3w-2)(c-w)]\,dw .
 \end{aligned}
\]
These are measurable in the relevant reports. If prices are
undefined on an exceptional reverse slice, omit that slice
from $G$ and $J$.

\begin{theorem}[Opposite orders of first and bundle prices]\label{thm:law52}
At almost every such rival report,
\[
 \pi_{X,z}(E)+\alpha K
    \ \le\ \alpha ds(3p+3d/2-2)+\pi_{Y,z}(J)+\pi_{X,z}(G).
\]
Here $K\ge0$ with equality only if $a=p$. This permits
different second prices at the two displayed menus. In
particular, if the second price fields of both bidders are
unchanged, then $p+d/2\ge A$ on all strict crossings up
to null sets. The same conclusion holds wherever
$k\le p$ and the reverse second prices are nonincreasing
from the first to the second auction, in the labeling of
this slice.
\end{theorem}
\begin{proof}
Work at a regular slice with $\alpha>0$, which suffices
for prior almost-everywhere assertions. Use the two
conditional comparisons
\[
    u'=(p+d,b_1,c+s),\qquad
    v''=(p,b_2,\min(c,p+b_2)).
\]
Both have canonical discounted prices by the original
canonical bounds. These are individual tests against the
same dual, so we need no assertion of joint feasibility.
Choose allocations omitting either good at its threshold,
using the maximizing bundle minimal under inclusion at
ties. This bundle exists for a discounted menu, since two
maximizing bundles have maximizing intersection and union,
by the discount inequality. The same convention reproduces
the original allocations at their own price measures by
Theorem~\ref{thm:noties48}.

In either comparison the first good is always allocated
above its first price, and below or at its first price
precisely when $x>C-B$ and $x+y>C$. Hence the first
award count is unchanged outside $p<x\le p+d$.
Within this interval the first old menu gives $X$ and
the second new menu gives $X$. On $E$ both old menus
give $X$ and only one new menu does. A gain in the count
requires the first new menu to give $X$ while the second
old menu does not. This requires $x+y>c+s$ and $x\le k$,
so $y>b_2$ and the second old menu gives $Y$.
At $\pi_X$ the second reverse buyer must then buy $X$
alone and the first reverse buyer must not get $X$.
By discount and the reverse no-ties assertion this
requires $T_2(v)<t<T_1(v)$, giving precisely the
restriction defining $G$. Hence the first charge
changes by at most $\pi_{X,z}(G)-\pi_{X,z}(E)$.

For the second good, the second comparison $v''$ can
only remove awards. In fact lowering the first price
raises the threshold $\min(B,C-\min(x,P))$, including
clipping at separation. The first comparison can add $Y$
only at $x>p$ and $\ell-d\le y\le \ell$. There the first
old menu sells $X$ and the second old menu sells $Y$.
For the latter assertion an added $Y$ requires
$y>c+s-\min(x,p+d)$, which exceeds or equals
$c-\min(x,p+d)$. Moreover the first old menu does
not sell $Y$. At the second item's price measure,
capacity equality requires that the first reverse buyer
receives $Y$, necessarily alone since the first forward
buyer has $X$. In the second auction the reverse buyer
cannot receive $Y$. Consequently $D_1(v)<r<D_2(v)$,
using the no-ties result for the reverse second allocation
and discount. An exceptional set of reverse slices has
zero reverse charge in both auctions by conditional
equality where the reverse density vanishes. Thus it
cannot contribute to either of the two gains just bounded. The added charge for
$Y$ is at most $\pi_{Y,z}(J)$.

The revenue loss from the two comparisons together is
\[
 \begin{aligned}
 &\int_p^{p+d}(3w-2)(c+s-w)\,dw\\
 &\quad-\int_a^{p+d}(3w-2)(c-w)\,dw
        -\int_p^a(2w-1)\,dw
       = ds(3p+3d/2-2)-K ,
 \end{aligned}
\]
by the discounted first-price derivative and separate
revenue below $k$ on the second comparison. The integrand
of $K$ is nonnegative. Indeed on $(p,a)$ we have
$1/3\le b_2\le c-w\le1$ by the original price bounds.
For $w\le A$ use $2w-1+(2-3w)/3=w-1/3$ as a lower
bound. For $w>A$ use $2w-1-(3w-2)=1-w$.
This proves strict positivity if $a>p$.

Apply the conditional dual cover in the two comparisons,
using equality for the original pair. The minimum charges
in the cover are at most the charges of the chosen
slopes. The charge estimates and the last display give
the result. When $b_1=b_2$ we have $k\le p$ and $G$
is empty. When $D_2\le D_1$ almost everywhere the strict
comparison in $J$ fails up to an exceptional set of
reverse reports, which cannot supply the missing charge.
\end{proof}
\subsubsection{A low first price restricts the bundle price and the other upgrade}
\label{sec:lowprice52}
Use the same two auctions and conditional measures as in
Theorem~\ref{thm:law52}. Here label the own prices by
$(p_i,b_i,c_i)$ for the two source auctions $i=1,2$,
in either order. Write $l_i=c_i-p_i$.

\begin{theorem}[A low first price]\label{thm:lowprice52}
Suppose $c_1\ge c_2$ and $l_1>l_2$. Almost everywhere
on these slices where $p_1<A$, for every
$0<h<\min(l_1-l_2,A-p_1)$,
\[
 \alpha\int_{p_1}^{p_1+h}(2-3w)(c_1-w)\,dw
   \le \pi_{Y,z}\big\{x>p_1,\ l_1-h<y\le l_1,\
             x+y>c_1,\ D_1(v)<r<D_2(v)\big\}.
\]
Thus if $D_2\le D_1$ almost everywhere in the reverse
reports, $p_1\ge A$. In particular when the opposite bidder's
second prices agree between the two auctions, any first
price difference with lower endpoint below $A$ forces a
strict bundle price difference in the same direction.
Equal first prices below $A$ force equal bundle prices
even if the two own second prices differ. If both first
prices are below $A$, then
\[
       p_1\le p_2\quad\Longrightarrow\quad
            0\le c_2-c_1\le p_2-p_1 .
\]
\end{theorem}
\begin{proof}
Increase only $p_1$ to $p_1+h$ in the first conditional menu,
without changing $c_1$ or $b_1$. We have $h<l_1$, and
the menu stays discounted and loses or retains its first
awards. Every new second award must be a bundle replacing a
first singleton, with
\[
          x>p_1,\qquad x+y>c_1,\qquad l_1-h<y\le l_1 .
\]
Since $l_1-h>l_2$ and $x+y>c_2$, the second old menu
already gives $Y$ there. This holds also at $x\le c_2-b_2$,
since then $y>b_2$. As in Theorem~\ref{thm:law52},
at the price of $Y$ a change can therefore contribute an
extra charge only where the first reverse buyer gets
a second singleton and the second reverse buyer does
not get the second item, giving the two strict comparisons
in the bound. The conditional dual cover and the derivative
in the first price prove the claim, with the same minimum
tie convention. For $p_1<A$ the integral is strictly positive.

If $D_1=D_2$ almost everywhere and $p_1<p_2$, $p_1<A$,
then $c_1\ge c_2$ would imply $l_1>l_2$, impossible.
The same reasoning in either order gives the assertion
for equal first prices. If also $p_2<A$ and $c_2>c_1$,
the exchanged test requires $l_2\le l_1$, yielding
the upper bound for the price difference.
\end{proof}

\paragraph{When the comparison menus have arbitrary premiums.}
For the qualitative assertion $p_1\ge A$ under
$c_1\ge c_2$, $l_1>l_2$, only the first own menu
needs a discount, provided the reverse ordering is
strengthened to
\[
             \max(D_2,S_2-T_2)\le D_1
                          \quad\text{almost everywhere},
\]
where $S_2$ is the reverse bundle price. Indeed the second
old buyer must still get $Y$ since the bundle strictly
beats the first singleton and empty. The second reverse
buyer therefore cannot get $Y$, so $r\le\max(D_2,S_2-T_2)$
off ties. In the first auction an old first sale already
excludes a reverse bundle, and $r\le D_1$ excludes a
reverse second singleton. Thus the original price rise
can be made directly in that auction with no conflict.
This uses only prior-volume comparisons and countable
rational increments followed by simultaneous repair.
\subsubsection{The first price below $A$ and the opposing second price}
\label{sec:edgeface52}
For a discounted deterministic unrestricted optimizer at a report
$(t,r)$ let $(P,B,C)$ be its prices and $D(x,y)$
the opposite second price. Define
\[
 \begin{aligned}
 H(p,r)&=\operatorname*{ess\,sup}_{D(x,y)<r}
                      [y+\min(x,p)],\\
 R(p,r)&=\operatorname*{ess\,sup}_{D(x,y)<r,\ x>p}y ,
 \end{aligned}
\]
using zero for empty essential suprema. Thus $H$ is
nondecreasing and $1$-Lipschitz in $p$. The second formula
extends the notation in Section~\ref{sec:crossprice42}
to low prices.

\begin{proposition}[The first price below $A$]\label{prop:edgeface52}
For almost every rival report with $P<A$,
\[
                C=H(P,r)=P+R(P,r).
\]
Indeed for every $\epsilon>0$ there is positive area with
\[
 D(x,y)<r,\qquad x>P,\qquad C-P-\epsilon<y\le C-P,
             \qquad x+y>C .
\]
In particular the following comparison holds at different
first rival coordinates as well as between different discounted deterministic unrestricted optimizers. For any two regular
menus $i=1,2$ at $(t_i,r_i)$ suppose
$\{D_1<r_1\}\subseteq\{D_2<r_2\}$ up to null sets.
If $P_1<A$ and $P_2>P_1$ then $C_2>C_1$.
With the same opposing second-price field and $r_1=r_2$,
one has $0<C_2-C_1\le P_2-P_1$ if also $P_2<A$.
\end{proposition}
\begin{proof}
On $\{D<r\}$ the opposite buyer gets $Y$ by discount,
hence $y\le B$ and $y+\min(x,P)\le C$ almost everywhere.
This proves $H(P,r)\le C$ and $R(P,r)\le C-P$.
Increase $P$ slightly at fixed $B,C$. The revenue
derivative $(2-3P)(C-P)$ is positive since $C\ge\sqrt{2/3}$.
A newly awarded second good must be a bundle replacing a
first singleton and requires the last three displayed
comparisons for a price increment below $\epsilon$.
A competing reverse bundle was already excluded by the old
purchase. Thus absence of the stated witnesses would
give a profitable change, using rational increments on
measurable sets and simultaneous repair. This proves the
two equalities.

For the comparison use witnesses of the first menu with
$\epsilon<P_2-P_1$. Then both $x+y>C_1$ and
$P_2+y>C_1$. The inequality $C_2\ge H_2(P_2,r_2)$
gives a strict difference even if $P_2\ge A$.
When both prices are low and the opposing restrictions
are identical use the Lipschitz bound on $H$ as well.
\end{proof}
\subsubsection{Where the discrepancy must reach a high price}
\label{sec:highneeded52}
Compare two discounted deterministic unrestricted optimizers
with unchanged $B$ on both sides, as in the preceding tests.
For each bidder let $P_-,P_+$ and $C_-,C_+$ denote the two
sorted price pairs and set
$\bar l=(C_-+C_+-P_--P_+)/2$.

\begin{corollary}[Where a discrepancy reaches a high price]\label{cor:highneeded52}
If the optimizers differ on positive volume, then for at least
one bidder a positive area of rival reports has a strict crossing
\[
            A\le P_-<P_+,\qquad C(P_-)>C(P_+),
\]
where $C(P)$ denotes the original bundle price paired with $P$,
or a positive area of rival reports has
\[
 P_+\ge A,\quad B>A,\quad\bar l>A,\quad
     (3\bar l-2)(C_+-C_-)\ge3\bar l(P_+-P_-),\qquad C_+>C_- .
\]
In particular if the price differences in both bidders'
menus are confined to reports with $P_+<A$, the two
auctions coincide. This places no further restriction on the
second price.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:lowprice52} rules out every other strict
crossing. Suppose the first alternative fails on both sides.
Give bidder one the lower $P,C$ pair everywhere and bidder
two the upper pair, then do the reverse. The sorted auctions
are feasible by the fixed second price comparison of
Theorem~\ref{thm:quantile48}, and optimal since on each
slice only existing triples are used, preserving the total
across the two auctions. The first allocations are ordered
for each bidder by discount and the common second price.

For either bidder set $d=P_+-P_-$ and $s=C_+-C_-$.
Theorem~\ref{thm:convex52} gives
\[
           \int_D [3\bar l\, d+(2-3\bar l)s]\le0.
\]
When $s=0$ and $d>0$ the mean upgrade is positive.
For $P_+<A$ use $0\le s\le d$ by
Theorem~\ref{thm:lowprice52}, giving
$3\bar l(d-s)+2s>0$ for a nontrivial difference.
If the second alternative fails on both sides, both
integrands are nonnegative, since a negative value would
imply the stated strict inequalities, with $B>A$
following by discount. Hence both integrands vanish
almost everywhere. The only nontrivial differences left
obey $P_+\ge A$, $s>0$, $\bar l\ge A$ and
$(3\bar l-2)s=3\bar l d$. The possibility $\bar l>A$ is
excluded by the failure of the second alternative.
Consequently $d=0$ almost everywhere for both bidders.
With both singleton fields common across these auctions,
Theorem~\ref{thm:axisunique48} gives full agreement.
\end{proof}
\subsection{An exact conditional solution with lotteries}
\label{sec:exact52}
The rival need not impose a constant quantity constraint.
This section treats one unrestricted good and a second
whose availability can depend on both coordinates of value.
It gives a way to recognize when a conditional optimum
must randomize, even under a binary constraint.
\subsubsection{Exact optimization when one item is free of rival demand}
\label{sec:quantile52}
Consider a conditional buyer on $D$ with the uniform prior.
For the first good impose an arbitrary measurable upper bound
$\partial_x f\le k(x,y)$ almost everywhere, where $0\le k\le1$.
For the second good impose only the ordinary bound of one.
Let $\mathcal K(k)$ denote this subset of the normalized utilities
$K$. Throughout this subsection, assume that for almost every
$x$ the cap $k$ admits a nondecreasing version in $y$.
We do not require monotonicity in $x$.

\begin{theorem}[One buyer under a monotone supply cap]\label{thm:quantile52}
There is a unique utility maximizing conditional revenue on
$\mathcal K(k)$, including over arbitrary lotteries. It gives
the second item with certainty almost everywhere on $y>A=2/3$.
If $k$ is binary, this optimum assigns the first good deterministically
almost everywhere.
\end{theorem}
\begin{proof}
Existence follows from uniform compactness of $K$ and almost
everywhere convergence of gradients to the limit gradient
under uniform convergence of convex functions. Thus the cap
defines a closed subset, containing zero, and revenue is continuous
by the edge formula.

\paragraph{The top third.}
For any regular level $a$ with $A<a<1$ replace $f$ above
$y=a$ by $f(x,a)+y-a$. This preserves convexity since the new
function is the maximum of $f$ and $f(x,a)+y-a$ over the whole
square, by the second-coordinate slope bounds. For almost
every $a$ the old cap holds on the slice at $a$ and
$k(x,y)\ge k(x,a)$ almost everywhere above it, so the extension
is feasible. Take regular $a\downarrow A$ and pass to the
uniform limit. If $d$ is the resulting utility increment, then
$d\ge0$ is nondecreasing in $y$, with $d(x,A)=0$. Its revenue
contribution is
\[
 \int_0^1d(1,y)\,dy+
 \int_0^1\left[d(x,1)-3\int_A^1d(x,y)\,dy\right]dx\ge0.
\]
Since $3(1-A)=1$, continuity gives strict inequality if $d$
is nonzero. Thus each maximizer has this extension already.

\paragraph{Interpolating horizontal sale thresholds.}
At each fixed $y$, the nondecreasing right derivative of
$f(\cdot,y)$ on $[0,1)$ is the distribution function of a
probability on $[0,1]$, completing it to one at the last endpoint.
For $0<s<1$ denote its increasing quantile by $T_f(s,y)$.
This choice is Borel by right differences and rational tests. Then
\[
 f(x,y)=b_f(y)+\int_0^1(x-T_f(s,y))_+\,ds,
 \qquad b_f(y)=f(0,y).
\]
For $0\le p\le1$ the lower envelope
\[
 L_f(p,y)=\min_{0\le x\le1}\{f(x,y)-px\}
          =b_f(y)-\int_0^p T_f(s,y)\,ds
\]
is convex, nondecreasing and $1$-Lipschitz in $y$. Indeed
partial minimization preserves convexity by joint convexity
in $(x,y)$, and the other properties hold uniformly before
minimization. The equality follows by taking a $p$-quantile
as minimizer, with the endpoints obtained by continuity.

For $f,g\in\mathcal K(k)$ form
\[
 h(x,y)=\max_{0\le p\le1}
   \left\{px+\tfrac12[L_f(p,y)+L_g(p,y)]\right\}.
\]
The preceding properties give $h\in K$. Its axis is
$(b_f+b_g)/2$ and its quantiles are $(T_f+T_g)/2$ almost
everywhere in $s$, for every $y$. In fact maximizing the
integral of $x-(T_f+T_g)/2$ over initial rank intervals
integrates its positive part. The distribution function of
the new thresholds at any $x<1$ lies between the old two
distribution functions, since both threshold families are
ordered by the same rank. Hence the cap holds almost everywhere.

For $T=T_f$ the edge formula gives
\begin{align*}
 R(f)={}&b_f(1)-2\int_0^1 b_f(y)\,dy\\
 &+\int_0^1\!\left\{\int_0^1
      \left[(1-T(s,y))-\tfrac32(1-T(s,y))^2\right]dy
                +\tfrac12(1-T(s,1))^2\right\}ds .
\end{align*}
Consequently with $D_T=T_f-T_g$,
\[
 R(h)-\frac{R(f)+R(g)}{2}
   =\frac18\int_0^1\left[3\int_0^1D_T(s,y)^2\,dy
                               -D_T(s,1)^2\right]ds .
\]
For two maximizers the thresholds are constant in $y$ on
$[A,1]$ by the top extension. These terms cancel exactly,
leaving a nonnegative integral on $[0,A]$. It must vanish, so the thresholds agree for almost every level below $A$; then $f-g$ depends on $y$ alone below $A$, hence at $A$ by continuity, and the first allocations agree almost everywhere.

\paragraph{The other coordinate.}
The difference $g-f$ now equals $d(y)$ independently of $x$
by line integration and continuity. Use the utility
\[
 f(x,y)+\int_0^y\left[
  \mathbf1_{u<1/2}\min(d'(u),0)
      +\mathbf1_{u>1/2}\max(d'(u),0)\right]du .
\]
It retains the first allocation and selects the smaller second
allocation below $1/2$ and the larger one above. To check
convexity use the local convolution argument of
Theorem~\ref{thm:one48} with the roles of coordinates exchanged.
On each side the resulting Hessian is that of one or the other
smoothed utility almost everywhere, and on the dividing line
the jump in the vertical derivative is $|d_\epsilon'(1/2)|\ge0$
with no horizontal jump. Thus the distributional Hessian is
positive semidefinite. Pass to the limit using local $L^1$
convergence of the one-dimensional derivatives, taking the
integration constant at $1/2$ before restoring the normalization.
The coordinate bounds follow by line integration. The revenue
increment over $f$ is the integral of $2u-1$ times the chosen
derivative adjustment, by integration by parts. It is
nonnegative and must vanish, so the adjusted derivative agrees
with that of $f$. Comparing the same choice with $g$ proves
equality of all derivatives, hence uniqueness.

\paragraph{Binary caps.}
For the maximizer $f$ use
\[
 h_0(x,y)=\max\{f(0,y),\,x-1+f(1,y)\}.
\]
This is in $K$, with unchanged axis $b_f$ and constant-in-rank
threshold $\bar T(y)=\int_0^1 T_f(s,y)\,ds$. Wherever a
horizontal derivative of $f$ vanishes, $x\le\bar T(y)$ by
monotonicity. Thus the binary cap is preserved up to the
null graph of the threshold. The same quadratic calculation gives
\[
 R(h_0)-R(f)=
 \frac32\int_0^A\int_0^1 (T_f(s,y)-\bar T(y))^2\,ds\,dy .
\]
The top extension ensures the cancellation as before. By
uniqueness $h_0=f$, proving the deterministic first allocation.
\end{proof}

\subsubsection{A squared-distance formula and explicit conditional lotteries}
\label{sec:projection52}
Take a binary cap as in Theorem~\ref{thm:quantile52}. Set $m=1/2$,
and define the nonincreasing prohibition threshold
\[
 F(y)=\operatorname*{ess\,sup}\{x:k(x,y)=0\}
\]
with zero for a null set. Use the monotone version, available by
taking a jointly measurable nondecreasing version of the cap in
$y$ via right interval averages and ignoring null sections in $x$.
The choice on null levels does not matter.

\begin{theorem}[One buyer under a binary supply cap]\label{thm:projection52}
The optimum is given by
\[
 f(x,y)=\max\{b(y),x+a(y)\},\qquad T(y)=b(y)-a(y)
\]
with $0\le T\le1$, $T\ge F$ almost everywhere, $b(0)=0$,
and $a,b$ convex with slopes in $[0,1]$ equal to one above $A$.
Write $\nu_a,\nu_b$ for the laws on $[0,A]$ with distribution
functions the respective right derivatives, extended by zero to
the left and one to the right. The exact revenue for every such
choice is
\begin{align}
 R(f)=\frac7{12}
    &-\frac32\int_0^A (T(y)-A\mathbf1_{y<m})^2\,dy
     -\int_{[0,m)}(m-s)^2\,d\nu_b(s)
     -\int_{(m,A]}(s-m)^2\,d\nu_a(s).
 \label{eq:projection52}
\end{align}
In particular suppose $F$ on $[0,A]$ has a nonincreasing
$1$-Lipschitz version, concave on $[0,m]$, convex on $[m,A]$,
with $F(m)\ge A$. Then the unique optimal rule has
$T=F$ on $[0,A]$, constant afterwards. Its two branches are
given by $a(0)=-T(0)$, $b(0)=0$ and
\[
 \begin{array}{c|ccc}
 &0<y<m&m<y<A&A<y<1\\ \hline
 a'(y)&-F'(y)&1&1\\
 b'(y)&0&1+F'(y)&1
 \end{array}
\]
almost everywhere. If the slope of $F$ is in $(-1,0)$ on a
set of positive length within $[0,A]$ then the second item must be randomized
on positive area.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:quantile52} gives the representation with
$b(y)=f(0,y)$, $a(y)=f(1,y)-1$. Conversely, any choices as
stated are feasible, since off the null threshold graph the
first sale requires $x>T(y)$. The first-order slope constraints
and convexity follow by taking a maximum of the two branches.

Put $K_*=T(A)$ and $\mu=\nu_b-\nu_a$. Since $\mu$ has total
mass zero, integrating the difference of the two distribution
functions gives
\[
 T(y)=K_*+\int_{[0,A]}(s-y)_+\,d\mu(s).
\]
The revenue formula of Theorem~\ref{thm:quantile52} reduces to
\[
 \frac14-\int_{[0,A]}(s-m)^2d\nu_b(s)
 +\frac19-\frac32\int_0^A(T-A)^2\,dy+\frac{1-K_*}3 .
\]
Here the first two terms are the revenue on the vertical axis,
by integration of its hinge representation. For the rest one
uses $u-\frac32u^2=\frac16-\frac32(u-\frac13)^2$ and
constancy above $A$. Now
\[
 \int_{(m,A]}(s-m)^2d\mu(s)
       =2\int_m^A (T(y)-K_*)\,dy .
\]
Substitution cancels $K_*$ since $2(A-m)=1/3$. Completion
of the squares proves \eqref{eq:projection52}.

In the explicit case every feasible $T$ lies above $F$ almost
everywhere, so the squared distance is minimized pointwise by
$F$ on $[0,A]$. The two displayed derivatives are nondecreasing
within their bounds and their jumps at the joining points are
nonnegative, by the hypotheses on $F$. Their difference gives
the required $T'$, and the two price penalties vanish. This
attains the bound. On points of differentiability with $x<T(y)$
the allocation is $(0,b'(y))$ with payment $yb'(y)-b(y)$.
With $x>T(y)$ it is $(1,a'(y))$ with payment $ya'(y)-a(y)$.
At a threshold the lower branch may be taken, and one-sided
derivatives supply supporting allocations at kinks. All capacity
statements for this conditional problem are almost everywhere.
If $0<-F'<1$ below $m$, the upper branch has positive horizontal
length there, except possibly at one level with $F=1$ and
nonzero derivative. Above $m$ the lower branch has positive
length by $F(y)\ge F(m)-(A-m)\ge1/2$. This proves the assertion
on randomization.
\end{proof}

For example take $F(y)=1-\min(y,A)/2$ and
$k(x,y)=\mathbf1_{x>F(y)}$. Below $m$ the upper branch gives
both the first good and half the second, charging one. Between
$m$ and $A$ the lower branch gives half the second good at
price $1/4$. Direct payment integration gives $91/216$.
Indeed on $[0,m]$ the two branch utilities before adding
$x$ to the upper branch are $0,-1+y/2$. On $[m,A]$
they are $(y-m)/2,y-5/4$ and above $A$ they are
$y-7/12,y-5/4$. Weight the two payments at each $y$
by $F(y)$ and $1-F(y)$ and integrate over the three intervals.
This example concerns a prescribed conditional constraint. It
does not assert that any optimal rival generates this cap.

\paragraph{Application to two bidders.}
At a deterministic unrestricted optimizer with discounted menus consider
almost any fixed opposing report $(t,r)$ on which only the
opposing first singleton can be purchased almost everywhere.
The first cap is then $\mathbf1_{p(x,y)\ge t}$ up to null
ties. Whenever $t>A$ and the truncated price $\max(A,p)$
is nondecreasing in $y$, the hypotheses of
Theorem~\ref{thm:quantile52} hold. In particular this applies
on the corresponding pure strips under discount alone by \eqref{eq:asymallprice}. Conditional optimality against every lottery follows
from the measurable choice and repair argument in
Theorem~\ref{thm:continuous48}. Thus the conditional maximizer
there is unique among \emph{all} menus, and the explicit
fractional case of Theorem~\ref{thm:projection52} is impossible
on positive area of those opposing reports at such a deterministic unrestricted optimizer. In the reciprocal high-price setting, monotonicity
of the truncated first price in $x$ gives the same cap from its
horizontal threshold $F$, up to null sets.

\begin{corollary}[Thresholds for a cap below $A$]\label{cor:lowprojection52}
Suppose instead $F\le A$ almost everywhere and put
\[
 G(y)=\operatorname*{ess\,sup}_{0<s<A}\{F(s)-|s-y|\}
                    \qquad(0\le y\le A).
\]
If $G$ is convex on $[m,A]$, the unique optimal threshold
on $[0,A]$ is
\[
 T_h(y)=
 \begin{cases}
 \min(A,h+m-y),&y\le m,\\
 \max(G(y),h+m-y),&y\ge m .
 \end{cases}
\]
Here $h$ is the unique minimizer on $[G(m),A]$ of the explicit
strictly convex scalar function
\[
 \int_0^m (A-h-m+y)_+^2\,dy+
 \int_m^A \max(G(y),h+m-y)^2\,dy
\]
(with the singleton interval allowed). Extend $T_h$ constantly
above $A$. The branch and payment formulas of
Theorem~\ref{thm:projection52} apply with $T_h$ replacing $F$.
\end{corollary}
\begin{proof}
The function $G$ is the least $1$-Lipschitz majorant of $F$
up to null sets on this interval. It is nonnegative and
nonincreasing, since for interior $y$ only $s\le y$ is
needed in the essential supremum by monotonicity of $F$,
and the same conclusion extends by continuity. In particular
$G\le A$. Every feasible threshold is $1$-Lipschitz since it is
the difference of two functions with slopes in $[0,1]$.
A threshold above $A$ at $m$ cannot improve the squared
distance over the constant $A$ up to $m$ followed by
$\max(G(y),A+m-y)$, by the slope bound. For a fixed value
$h\in[G(m),A]$, on the left the closest possible value to
$A$ is $\min(A,h+m-y)$, above $G$ by its Lipschitz bound.
On the right the closest to zero is the stated maximum.
The resulting function is nonincreasing, $1$-Lipschitz,
concave to the left and convex to the right. Thus the two
branch formulas realize it with zero penalties. The scalar
objective is convex by nonnegativity of the quantities being
squared. Its first integral is strictly convex on $[0,A]$:
for any two distinct parameters below $A$ their positive
parts are both positive and distinct near $m$, and if the
larger parameter equals $A$ the two positive parts still
differ on a positive length. Strict convexity of the square
finishes the comparison.
\end{proof}

\begin{corollary}[General caps by mixing]\label{cor:randomprojection52}
Return to arbitrary caps of Theorem~\ref{thm:quantile52}.
For $0<s<1$ put
\[
 F_s(y)=\operatorname*{ess\,sup}\{x:k(x,y)<s\}.
\]
If almost every $F_s$ satisfies the explicit shape assumptions
of Theorem~\ref{thm:projection52}, the optimal menu is obtained
by mixing its explicit binary-cap menus with one uniform rank
$s$. The first-good quantile is exactly $F_s(y)$ for almost every rank up to height $A$,
and $F_s(A)$ above $A$, with continuous versions used on
$[0,A]$.
\end{corollary}
\begin{proof}
For any feasible $f$ with the top extension let
$b(y)=f(0,y)$, $a(y)=f(1,y)-1$, so that
$b-a=\int_0^1 T_f(s,\cdot)\,ds$. The calculation of
\eqref{eq:projection52} remains valid with the squared-distance
term replaced by
\[
       \frac32\int_0^A\!\int_0^1
       (T_f(s,y)-A\mathbf1_{y<m})^2\,ds\,dy.
\]
Indeed the terms linear in the thresholds use their mean, while
the quadratic terms retain the full integral, by the first
revenue formula in Theorem~\ref{thm:quantile52}.
The cap implies $T_f(s,y)\ge F_s(y)$ for almost all $(s,y)$,
since $x>T_f(s,y)$ entails right derivative at least $s$.
Thus the squared-distance term is minimized pointwise up to
$A$ by $F_s$. The binary menus for these prohibitions attain
the bound after mixing. In fact $F_s(y)$ is nondecreasing in
$s$, and extending constantly above $A$ preserves the order.
Hence these are the quantiles of the first allocation of the
mixture. For almost every $(x,y,s)$ the first award implies
$k(x,y)\ge s$, giving feasibility on integration in $s$.
Both penalties vanish by the displayed branch derivatives of
Theorem~\ref{thm:projection52}. All mixing can be done measurably:
the essential suprema use section integrals, the continuous
versions use limits of interval averages on $[0,A]$, and the
branch derivatives use difference quotients.
\end{proof}
\subsubsection{Two tests on the same region where a singleton disappears}
\label{sec:shape52}
Return to the two sorted auctions of Theorem~\ref{thm:crossedge52}.
Consider the smaller first price $P_-$, and write
$S=\{v:P_-(v)=1\}$. Use $u=1-x$ for distance to the right
edge. The following argument combines the conditional calculation
with the cost of giving up the first item on this edge.

\begin{theorem}[The region where a singleton price is one]\label{thm:shape52}
Let a deterministic unrestricted optimum have discounts and a common bundle field, sorted with its bidder exchange as in Theorem~\ref{thm:crossedge52}. Up to null sets, $S=\{(x,y):x>K(y)\}$ for a nonincreasing
$1$-Lipschitz function with $K(0)=1$. The following restrictions
hold.
\begin{enumerate}
\item If $K$ is concave up to $1/2$, convex on $[1/2,2/3]$
and $K(1/2)\ge 2/3$, then on $[0,2/3]$ it has the form
\[
               K(y)=\max(k,\min(1,c-y))
\]
for constants $k,c$. In particular it cannot have a strictly
intermediate slope on a positive length in that interval.
\item Put $w=1-K(1)$. When $0<w\le1/3$, write the sections of
$S$ as $0<u<w$, $y>u+H(u)$ up to null sets. Then
\[
       \frac{3}{2}\int_0^w uH(u)^2\,du
          \ \ge\ \frac{w^2}4-\frac{2w^3}3+\frac{3w^4}8 .
\]
For instance $0<w\le1/4$ and $H\le1/3$ almost everywhere
are incompatible. If the two bidders' price-one sets agree
then $w>0$ is necessary.
\end{enumerate}
\end{theorem}
\begin{proof}
Use $M$ of Theorem~\ref{thm:crossedge52}, so $j$ faces $L$.
We have $P_+(t,r)\ge t$ by diagonal compatibility and
discount. If $P_-=1$ then $C\ge x+y$ by that same diagonal
test. The part of $S$ with $C=1$ is null. Otherwise restrict
to positive area where $x+y<1-\delta$ for some $\delta>0$.
Lower $P_-$ there to $1-h$ for $0<h<\min(1/3,\delta)$.
New first sales require $t>1-h$, where the opposite
first price is at least $t$ and the opposite bundle price
at least as high, so no opposing first demand is possible.
No second demand is added. The gain $h^2/2-h^3$ on each
changed slice contradicts optimality.

Theorem~\ref{thm:support52} now gives the stated graph.
The limiting response to $L$ at the first upper edge
has first price one by $P_+\ge t$. Thus its first sale
requires a bundle, and its bundle price is at least one.
The threshold description in that theorem gives $K(0)=1$.
At the pure axis report $t=1$ of Corollary~\ref{cor:dilate48}
the first cap is precisely $\mathbf1_S$, since only prices
strictly below one create the prohibition. There is a
discounted deterministic optimal reply by the limit proof
of that corollary. Theorem~\ref{thm:projection52} applied
to $F=K$ identifies the asserted threshold with the response
threshold whenever the shape hypotheses hold. Its first
price must be one by $K(0)=1$ and continuity. This proves
the first claim.

For the second claim write the limiting response at $r$ as
$(1,b_r,1+d_r)$ and $w_r=b_r-d_r\ge0$. Its first sale
region is $0<u<w_r$, $y>u+d_r$ off ties. If $w_r>0$
then $d_r\ge r$. Indeed otherwise for first coordinates
sufficiently close to one, the responding buyer at the
diagonal strictly wants the bundle since $1+d_r-b_r<1$
and $r>d_r$. The other buyer has strictly positive utility
there by the same bundle price. Use regular levels converging
to the edge and diagonal compatibility. This proves the bound
for almost every $r$ with $w_r>0$.
The positive-use statement of Theorem~\ref{thm:support52}
therefore gives
\[
 w=\operatorname*{ess\,sup}_r w_r,\qquad
 H(u)=\operatorname*{ess\,inf}_{r:w_r>u}d_r \quad(0<u<w).
\]
For the first identity one may take the limit of the horizontal
thresholds as $y\uparrow1$, using their common Lipschitz bound.
In particular $0\le H(u)\le1-u$.

The integrated edge correction is at least
\[
  \int_S(x+y-1)\,dx\,dy
     =\frac12\int_0^w [(1-u)^2-H(u)^2]\,du
\]
by $C\ge x+y$ on $S$. By Theorem~\ref{thm:supply52} and
its proof it is at most the total responding revenue less
$\int b_r(1-b_r)\,dr$. For each $r$ this latter difference
of revenues equals
\[
 w_r(1-d_r)-\tfrac32(1-d_r)w_r^2+w_r^3
   =\int_0^{w_r}[(1-3u)(1-d_r)+3u^2]\,du .
\]
For fixed $0<u<w\le1/3$ the integrand is nonnegative and
nonincreasing in $d_r$. On $w_r>u$ we have $r<1-u$ and
$d_r\ge\max(r,H(u))$ almost everywhere, using Fubini for
the essential infimum. Thus an upper bound on this layer is
\[
 \int_0^{1-u}[(1-3u)(1-\max(r,H(u)))+3u^2]\,dr .
\]
Subtracting the lower layer bound gives
$u(1-u)(3u-1)/2+3uH(u)^2/2$.
Integrate to obtain the claim. When $w\le1/4$ and
$H\le1/3$, division by $w^2$ bounds the left side by $1/12$
while the right side is at least $1/12+3/128$.
The last assertion follows by Theorem~\ref{thm:crossedge52}.
\end{proof}

\subsubsection{If only the higher first price reaches one}
\label{sec:empty52}
The case $w=0$ in Theorem~\ref{thm:shape52} has a
different restriction. It follows by looking along the first
edge and taking both pure limits at its endpoint.

\begin{proposition}[When only the higher first price reaches one]\label{prop:empty52}
Keep the setting of that theorem and suppose $P_-<1$ almost
everywhere. Put $a=\operatorname*{ess\,sup}_{P_+(x,y)<1}x$,
using zero for an empty set. Then
\[
 a>\alpha_*,\qquad
 \liminf_{\epsilon\downarrow0}
 \operatorname*{ess\,inf}_{t>1-\epsilon,\ 0<r<1} C(t,r)\ge 3/2 .
\]
Here $\alpha_*$ is the unique real root of
$432s^3-972s^2+864s-307=0$ and $\alpha_*>91/100$.
Almost every report with $P_+=1$ has $C>1$, and on the
whole region $x+y<3/2$ we have
\[
               P_+(x,y)=1\quad\Longleftrightarrow\quad x>a
\]
up to area-null sets.
\end{proposition}
\begin{proof}
In $M$ the first sale probability of $i$ against $(t,r)$
is bounded above by $|\{v:P_-(v)\ge t\}|$ almost everywhere,
by discount. This tends to zero uniformly in $r$ off null
sets. For any sequence of regular reports with $t\to1$ take a
convergent subsequence of the responding triples. The limit
has zero first sale probability by convergence of gradients,
so is $(1,b,1+b)$ for some $b$. At each original report
selling just $Y$ at price $\max(B_-,1/2)$ is feasible,
since the original discounted menu awards $Y$ whenever
$y>B_-$. Passing to the limit in the revenue comparison gives
$b(1-b)\ge \max(b,1/2)(1-\max(b,1/2))$, hence $b\ge1/2$.
This proves the uniform bound.

At $t=1$ in the pure problems take the two deterministic
discounted maximizers from Corollary~\ref{cor:dilate48}
using common sequences of reports for both auctions. This
is possible by the conull trace and compactness argument
there, taking joint subsequences, first on regular $t$
and then as $t\uparrow1$. Their bundle prices coincide.
The reply to $L$ must sell only $Y$ at $1/2$ since the
first item is forbidden almost everywhere, so the common
bundle price is $3/2$. The pure reply to $H$ has
first price $\max(A,a)$ and second price at most $A$
by Section~\ref{sec:purestrip}. Discount gives
$\max(A,a)\ge3/2-A=5/6$.

We give the strict bound on $a$. The pure reply to $H$ has
prices $(a,b,3/2)$ with $l=3/2-a\le b\le A$. Denote its
revenue by $R_b$. Separate prices $a,1/2$ are feasible since
the prohibited set lies in $x\le a$ almost everywhere and
the second good is unconstrained. Write $R_0=a(1-a)+1/4$
for this comparison revenue. Both menus have the top extension
in Theorem~\ref{thm:quantile52}. Their horizontal thresholds
are $T_b=a-\min((y-l)_+,b-l)$ and $a$. Interpolate these
thresholds with weights $1-\theta,\theta$ and their axis
utilities with the same weights. The construction by partial
minimization in that theorem works with any such weights,
and preserves the cap since the threshold lies between the two.
The revenue is
\[
 (1-\theta)R_b+\theta R_0+\theta(1-\theta)J_b,\qquad
 J_b=\tfrac32\int_0^A(a-T_b)^2\,dy
     =\tfrac12(b-l)^3+\tfrac32(A-b)(b-l)^2 ,
\]
by the same quadratic identity and cancellation above $A$.
Letting $\theta\downarrow0$ gives $R_b-R_0-J_b\ge0$.
For fixed $a,C=3/2$ the derivative of this last expression
in $b$ is $3(A-b)(3/2-2b+l)\ge0$ by the discounted
revenue derivative. Thus substitution at $A$ yields
\[
 432a^3-972a^2+864a-307
   =432(R_A-R_0)\ \ge\ 216(a-5/6)^3 .
\]
The cubic on the left has strictly positive derivative
and is negative at $91/100$ and positive at one.
Consequently $a>91/100$, making the right side strictly
positive and proving $a>\alpha_*$.

To exclude $P_+=C=1$, consider $x+y>1$ first.
Diagonal compatibility requires $P_-\le1-y$, $B_-\le1-x$
as both buyers have positive utility. Thus $x,y\le2/3$
by the singleton floor and $x+y\le4/3$. By the uniform
bound already proved, the essential supremum of the first
coordinate on $\{C<4/3\}$ is strictly below one.
The first pressure from singletons at $x<A$ is at most $A$
by Theorem~\ref{thm:reserve33}. The upper bound of
Theorem~\ref{thm:reciprocity33} therefore excludes $P_+=1$
there, ignoring the null lines of equality.

Suppose now $P_+=C=1$ on a positive area with $x+y<1$.
We must have $x\ge a$ there almost everywhere. Indeed, on
any positive area with $x<a-\delta$ for some $\delta>0$
cut just $P_+$ by $h$ with $0<h<1/3$. New first sales
require $t>1-h$. On these reports $P_-(t,r)\ge q(t)$
with $q(1-)=a$ as in Theorem~\ref{thm:crossedge52},
and $C(t,r)>4/3$ for small $h$. This rules out both
competing first demands, giving the same strict gain as
before. Thus there must be positive area with $x>a+\delta$
for some $\delta>0$.

For $1<s<1+1/12$ put
$D(s)=\operatorname*{ess\,sup}_{C(x,y)<s}x$.
This is at least $a+\delta$. Near that supremum all
witnesses with $C(x,y)<s$ satisfy $x+y\le C(x,y)$
almost everywhere. Otherwise the diagonal split requires
$B_-(x,y)\le C(x,y)-x<1/3$, since $x>5/6$.
Consequently the limiting supremum of $x+y$ among these
witnesses as $x$ approaches $D(s)$ is at most $s$.

Now take regular reports $(t,r)$ with $t$ sufficiently near one, $0<r<1/3$ and $1<t+r<1+1/12$, and put $s=t+r$. This is a set of positive area. In menu $L$ the bound $D(s)$ strictly
exceeds $\max(A,q(t))$. Theorem~\ref{thm:contacts33}
forces the bundle price at most $s$, since the limiting
supremum just obtained is at most $s<D(s)+1/2$.
This contradicts the uniform bound and excludes the
remaining case $C=1$.

Finally $P_-(t,r)\ge q(t)\to a$ gives a lower bound $a$
on the first price in every selected limiting reply to $H$
off null sets. Its bundle price is at least $3/2$. Thus
below that sum a first award requires $x>a$. Apply
Theorem~\ref{thm:support52} and the exclusion of $C=1$
for the forward implication. The converse follows from the
definition of $a$.
\end{proof}
\subsection{Audit and unresolved cases}\label{sec:audit52}
\subsubsection{Scope and independent checks}
\paragraph{Status.}
These are partial theorems for the auction of Section~\ref{sec:model}.
Theorem~\ref{thm:lawx52} applies to two actual optimal allocations
sharing one marginal. It describes the change in the other
bidder's revenue, even when the change in prices varies in
direction. It does not imply that the two allocations agree.
Theorem~\ref{thm:upgradeunique52} identifies a deterministic mechanism attaining the unrestricted optimum from the two prices of adding either item to the other,
for each bidder. An entry fee alone cannot account for the
asymmetry. Neither result assumes uniqueness of a minimum-norm
selection. Theorem~\ref{thm:crossedge52} imposes two edge
conditions simultaneously in the common bundle case. It uses
no bundle dominance or high singleton dominance.

\paragraph{Audit of the new arguments.}
Section~\ref{sec:how} states how the results of this annex were checked. The reading paid particular attention to the two
perturbations in Section~\ref{sec:start52}, the sign at the seam and the
projection of switched charges in Section~\ref{sec:move52}, the two kinds
of switches in Theorem~\ref{thm:crossedge52}, the conditional projection
formula and the price region estimates in Theorem~\ref{thm:shape52} and
Proposition~\ref{prop:empty52}.

\begin{itemize}
\item In Theorem~\ref{thm:lawx52} using the same report weight
on both sides could violate convexity for $j$. The lower and
upper envelopes are chosen at the hinge price, before the
buyer reports. They preserve the coefficient sum, respect
capacity on each crossing, and give the same derivative
because the price displacement is uniformly small. The
derivative of $D_0$ is only distributional. No smoothness of
the prices as functions of the rival is assumed.
\item The ordered variation can create a crease.
The horizontal derivative jump in the sum is nonnegative
because the two slope factors on the left are $1-h$ and
$1+h$, in precisely that order. Outside the ordered
section only the individual dual bounds and signed slack
are used in Theorem~\ref{thm:generalhinge52}.
\item At price one the missing item has different lengths
of absence at strict and separate menus. Removing an
inactive plane before translation changes the derivative.
For example, at $(P,B,C)=(1,3/5,8/5)$ the actual limiting
payment integrated over $r$ is $6/25$. Keeping the inactive
first offer on an added strip instead gives $31/25$.
The opposing response must change as well.
\item The proof of Theorem~\ref{thm:crossedge52} counts a
tie between the second singleton and the bundle in the
singleton case. The switch measure is bounded on either
report projection, even though the original price measures
need not be absolutely continuous. The entry-fee estimate
is taken at fixed $\delta$ before sending $\delta$ to zero.
The diagonal contradiction uses positive-measure products
of nearby reports. It cannot be deduced from an integral
over a null diagonal.
\item In Theorem~\ref{thm:shape52} the width bound $w\le1/3$
is used to fix the sign of $1-3u$. Dropping it from that
argument would reverse one of the estimates. In
Proposition~\ref{prop:empty52} the pressure comparison is
on a strip of positive area, not at the single corner.
\end{itemize}

\paragraph{Arithmetic.}
The command \texttt{python3 -B}~\prog{edge/check.py}, run inside
\prog{code/} with assertions enabled, runs these checks.
It checks the hinge shift, the charge formula on each side of
separation, the terminal correction, the layer integral,
and the endpoint cubic. The $91/216$ conditional revenue is
computed from the payment regions and again from the
squared-distance expression. The script checks algebra.
The mechanism and dual arguments are in the proofs.
Earlier programs and their recorded outputs remain in \prog{code/} with
their original qualifications.

\subsubsection{What still blocks a global answer}
A deterministic maximizer compared with its bidder exchange
would differ in both goods by Theorem~\ref{thm:one48} and
Theorem~\ref{thm:gap29}. Thus the hypothesis of
Theorem~\ref{thm:lawx52} is precisely what cannot be assumed
for this pair. A missing step for a sorting proof is to turn
different menus into two globally optimal comparisons having
at least one common allocation, while preserving a difference
that Theorem~\ref{thm:block52} or
Corollary~\ref{cor:two48} would then rule out. Crossing on
the two sets in Theorem~\ref{thm:block52} defeats a direct
exchange. The example there isolates this failure.

In the discounted common bundle case there must now be
nontrivial differences at both edges. Even the cost inequality
in Theorem~\ref{thm:shape52} by itself does not preclude
$w=1/4$, $H=1/2$. The two sides are $3/256$ and
$1/64-1/96+3/2048$, respectively. This tests the inequality
only. Those numbers do not define two optimal menus.
A next test is to use the localized inequality of
Theorem~\ref{thm:support52} on nested subsets of that region,
accounting for the loss of second demand when the first
threshold changes. Outside the common bundle case, the
opposing second-price term in Theorem~\ref{thm:law52} has
no general sign after subtracting the other contributions.
The argument does not reduce arbitrary prices to discounts.
The earlier $2/15$ comparison has not been reduced to zero.

Finally, the cap in Section~\ref{sec:exact52} is an input.
The existence of caps forcing a lottery does not prove that
every maximizing auction induces one. A strict revenue gap
would force every optimizer to randomize on positive volume
by deterministic attainment and repair. That strict gap,
and an explicit global rule with a matching upper proof,
remain unproved.

\paragraph{Earlier work.}
Earlier work determines the Bayesian optimum and a strict gap between
Bayesian and dominant-strategy revenue (Yin 2026; Atashbar 2026a), and
the optimal auction for shifted uniform values, under compulsory sale
and for two-point values (Okada and Mikami 2026; Liu, Liu and Wang
2026). None of it decides the questions of
Sections~\ref{sec:start52} to~\ref{sec:audit52} for the present model.
The comparison of incentive concepts in Atashbar (2026a) and the
shifted and compulsory-sale cases of Okada and Mikami (2026) do not
give a rule for the optional-sale model without shift.
\clearpage
\section{Price restrictions without symmetry or dominance}\label{ann:research}
\subsection{Price restrictions without symmetry or dominance}\label{sec:start58}
The two questions are whether any deterministic auction attains
the unrestricted optimum and which explicit prices and allocations
attain it. The following results are necessary conditions and
local comparisons. The unrestricted asymmetric case remains open.
Here and below a deterministic optimizer means one attaining
the optimum against all lotteries. We impose discount only where
specified. The first result applies also to randomized optimizers.
\subsubsection{One exclusion region shared by all optimizers}
\label{sec:intersection58}
Use normalized utilities. A deterministic menu's exclusion
region is the set where even the best option has utility zero,
including ties. We first allow arbitrary lotteries.

\begin{theorem}[A common exclusion region]\label{thm:intersection58}
There is a Borel field of compact convex lower sets $N(z)\subset D$
common to both bidders, each invariant under the simultaneous
exchange of coordinates and goods in the sense
$N((r,t))=\{(y,x):(x,y)\in N((t,r))\}$, with the following
properties. In every unrestricted optimizer, for almost every
rival report $z$, each bidder's conditional utility vanishes on
all of $N(z)$. For almost every $z$,
\[
 3|N(z)|\ \ge\ 1+
      |\{y:(1,y)\in N(z)\}|+
      |\{x:(x,1)\in N(z)\}|.
\]
A single optimal symmetric mechanism realizes precisely these
zero sets on almost every slice. They are maximal among common
fields in the almost-everywhere inclusion order. The exception
set of rival reports in the first assertion can depend on the
optimizer.
\end{theorem}
\begin{proof}
The space $L^1(D,C(D)^2)$ with the sum of the two integrated
uniform norms is separable, for instance by approximating with
rational polynomials on a finite dyadic partition of the rival
square. Take a countable dense family in the subspace of
normalized optimal pairs and mix them with strictly positive
weights summing to one. Also mix uniformly over the four
bidder and item relabelings. This gives a normalized optimal
mechanism by boundedness and linearity, truthful and feasible
at every profile. Let $N(z)$ be the zero set of its common
conditional utility. The asserted graph and symmetry properties
follow by construction, convexity and monotonicity.
For each member of the family both utilities vanish on $N(z)$
by nonnegativity. For any other optimum approximate by a
sequence in the family with summable errors, and use uniform
convergence on almost every rival slice. Maximality follows
from realization by the mixture.

For any normalized optimum replace a utility $f$ at a rival
report by $(f-h)_+$, with $h>0$. At $f\le h$ select no sale
and at $f>h$ keep the allocation and add $h$ to payment.
This is feasible and truthful, and can be used on arbitrary
measurable sets of rival reports for just one bidder. For every
positive rational $h$ there is almost surely no positive
conditional revenue gain. By the edge formula the derivative
of the gain at zero from the right is
\[
       3|\{f>0\}|-|\{y:f(1,y)>0\}|-|\{x:f(x,1)>0\}|,
\]
by bounded convergence. Apply this to the mixture.
\end{proof}

\begin{corollary}[An area bound for countably many optimizers]\label{cor:intersection58}
Take any finite or countable collection of deterministic
unrestricted optimizers, both bidders and both physical
orders, with all prices put back in a common order.
At each rival report write $p,b,c$ for the three infima
of the respective prices. Then almost everywhere
\[
 pb-\tfrac12(p+b-c)_+^2\ \ge\ 1/3.
\]
At any report where one of these menus is the monopoly menu,
all others have first and second prices at least $A$ and bundle
price at least $b_*$. The latter conclusion holds also for the
three canonical corner prices of any other unrestricted
optimizer, with exceptions as in Theorem~\ref{thm:intersection58}.
\end{corollary}
\begin{proof}
The intersection of the no-sale sets is
$\{x\le p,y\le b,x+y\le c\}$ with $c\ge\max(p,b)$.
It contains the common exclusion set. At the monopoly menu
the exclusion set has area exactly $1/3$, so the closed common
set contains it all by density of its interior. The bounds on
canonical prices follow by the coordinate Lipschitz estimates
at $(A,0)$, $(0,A)$ and $(A,L)$.
\end{proof}
\subsubsection{A restriction on high first values with small sums}
\label{sec:frontier58}
Throughout this subsection the hypothetical deterministic
optimizer can use \emph{any} prices consistent with the model.
Use the notation of Section~\ref{sec:reciprocity33} with
$m=1/3$. Thus $P,B,C$ are offered to $i$ against $(t,r)$
and $p,D,S$ to $j$ against $(x,y)$. Write
$A=2/3$, $L=(2-\sqrt2)/3$, $b_*=A+L$.

\begin{theorem}[Rival demand at higher sums]\label{thm:frontier58}
Suppose a deterministic mechanism attains the unrestricted optimum.
There is $\rho>0$ such that for every $0<T\le1$,
\[
 q_i(T)>A\quad\Longrightarrow\quad
   \operatorname*{ess\,sup}_{p(x,y)<T,\ x>A}(x+y)\ \ge\ b_*+\rho .
\]
This holds for both bidders and both physical items.
\end{theorem}
\begin{proof}
Consider an orientation with $q_i(1)>A$, since otherwise
there is nothing to prove. Put $\mu=\inf\{t:q_i(t)>A\}$.
There is a strict gap $M<\mu$ by the proof of
Theorem~\ref{thm:rate33}, which excludes $x>A$ on the
first pressure sets just above $M$. Fix $M<t_0<\mu$.
By the definition of $M$ the set $p<t_0$ has positive
area in the monopoly demand region $D_X$. Since $q_i(t_0)\le A$,
one can fix $0<\lambda<L$ so that a positive area satisfies
\[
       p<t_0,\qquad x>L+\lambda,\qquad x+y>b_*+\lambda .
\]
Choose a constant $\rho>0$ so small that
$\rho<\lambda/2$, $c=b_*+\rho<1$ and
\[
  |\{x\le A,\ y\le A-\lambda/2,\ x+y\le c\}|<1/3 .
\]
This is possible by continuity since cutting that horizontal
strip off the monopoly exclusion set removes positive area.

Suppose $q_i(T)>A$ but $x+y\le c$ almost everywhere on $\{p<T,\ x>A\}$. Then $\mu<T$, since $q_i$ is left continuous. We pass through the change
at $\mu$ using actual menus on a strip of positive width.

\par\noindent\textbf{Crossing at different locations on different lines.}\quad
At almost every $(t,r)$ with $r<1/3$, $t+r<T$ the whole reverse demand
is supported on
\[
              E=\{p<t\}\cup\{S<t+r\}\subseteq\{p<T\}.
\]
It consists of first singletons or bundles. By
Theorem~\ref{thm:reciprocity33} the highest first threshold
is $a(t,r)=\max(A,q_i(t),D_i(t+r))$. If $a>A$ it is at
most $c$. A premium is impossible since its witnesses from
Proposition~\ref{prop:premium-contact} would have $x$
approaching $a>A$ and $y$ at least $1/3-o(1)$ in $E$.
Hence $P=a$ and $C\le c$. For the latter, otherwise offer
$(1,\theta)$ at price $a+\theta b$ with $c<a+b<C$.
A strict winner has $x>a-\theta>A$, $x+y>a+b$ and so
is outside $E$. The gain calculation of
Section~\ref{sec:lotterytest} applies. When $a=A$,
necessarily $P\le A$.

Furthermore when $a>A$ and $t>t_0$, the fixed positive
area above requires $C-B\ge L+\lambda$. Otherwise those
buyers would receive the first item by discount, in conflict
with the reverse first purchase. Thus $B\le A-\lambda/2$.

For fixed $r$ small the nondecreasing function $a(t,r)$
first exceeds $A$ at a threshold $\mu(r)\in[\mu-r,\mu]$,
with endpoints immaterial, since $D_i(t+r)\le q_i(t+r)$.
The threshold is measurable by rational tests.
Choose a fixed interval of positive $r$ below
$\min(1/3,(\mu-t_0)/4,(T-\mu)/4)$. Use the smoothing
$T_\pm=t\pm h(1-t)$ of Proposition~\ref{prop:mixjump}
at cost $O(h^2)$. At each such $r$ the interval
$T_-<\mu(r)<T_+$ has length at least $h(1-\mu)$ for
small $h$. Both arguments stay on the controlled strip.
The zero set of the average utility there lies in
\[
               \{x\le A,\ y\le A-\lambda/2,\ x+y\le c\}.
\]
The bound has area strictly below $1/3$. An entry fee of
sufficiently small fixed size $d>0$ applied only to the
averaged menus crossing the threshold now gains uniformly.
Indeed the gain is at least $3d$ times the area with
average utility greater than $d$, less $2d$ from the edges.
The positive area with average utility at most $d$ is
at most $12d$ by testing the three nonempty planes of
each original menu up to height $2d$. This gain is of
order $h$ after integration. It contradicts optimality,
after the usual simultaneous repair. Take the minimum of
the positive constants over the finitely many applicable
orientations. If none apply any positive constant suffices.
\end{proof}

\begin{theorem}[A bundle floor at low rival sums at a deterministic optimum]\label{thm:lowfull58}
Suppose a deterministic mechanism attains the unrestricted optimum. Without any price assumptions, almost everywhere
\[
   C_i(t,r)<b_*\quad\Longrightarrow\quad t+r>b_* .
\]
On any such low slice either $q_i^X(t),q_i^Y(r)\le A$
or the rival has both singleton options strictly profitable
on a set of positive area and $tr>1/3$.
In particular the first alternative holds if $t+r\le2/\sqrt3$.
\end{theorem}
\begin{proof}
In fact the alternative holds whenever $C<b_*+\rho$,
shrinking $\rho$ so that $b_*+\rho<1$. Such a menu has strict discount since $P+B\ge 2/\sqrt3$.
Suppose $q_i^X(t)>A$. By Theorem~\ref{thm:frontier58}
a positive area has $x>A$, $p<t$ and $x+y>C$.
Here $x>C-B$ since $B\ge1/3$. Thus the forward buyer
takes $X$, and the rival has a strictly profitable first
option but must take $Y$ alone. This requires $D<r$,
so $tr>pD\ge1/3$. The same reasoning applies to the
other physical order. It even shows that on this area
$x>P$, $y<C-P$ and the reverse menu has a premium.
For the former assertions, a forward bundle is impossible,
so the forward buyer must take the first singleton.
For the latter, with a reverse discount, the strictly
profitable first option would force a first award.

It remains to exclude low menus with $t+r<b_*$.
Both thresholds are at most $A$ on all such regular
slices. Simultaneously at every such menu for both bidders
replace the prices by
\[
                 \min(P,A),\quad\min(B,A),\quad b_* .
\]
The old and new menus are discounted, using $A+1/3>b_*$
if either singleton is cut. No new bundle can sell.
A new first award requires $x>A$. The old opposing first
singleton cannot be profitable by $q_i^X(t)\le A$.
An opposing cut cannot give a simultaneous first award
either. It would require $t>A$, $x>A$ and $q_j^X(x)\le A$.
Then $q_j^0(x)\le A<t$ and $q_i^X(t)\le A<x$, contrary
to Theorem~\ref{thm:reciprocity33}. If a reverse bundle
were purchased, it was already purchased before the changes,
hence $x+y\le C<b_*$. Its price was below $t+r<b_*$
so it too was changed, excluding this sale.
Interchange the goods for a new second sale, and the bidders for a new award to the other bidder.

For strict profit, at least one singleton exceeds $A$ by
the exclusion area test. If both are at least $A$ use
monopoly uniqueness. Otherwise write $P=A+e$, $B=A-f$,
with $e,f>0$, interchanging items if needed. Put $l=C-A$.
Then $e\le l$ and
\[
        (l-e)^2+(l+f)^2\le C^2-2/3<2l^2
\]
by the exclusion area test, so $f<e$. Cutting $P$ first
gains $3e^2(l-2e/3)/2\ge e^2l/2$.
For $C\le s\le b_*$ the derivative
$F_C(A,B,s)=F_C(A,A,s)-3f^2/2\ge-3f^2/2$.
Hence the loss from raising $C$ is at most
$3e^2(b_*-C)/2<e^2l/2$, since
$3(b_*-\sqrt{2/3})<\sqrt{2/3}-A$.
Simultaneous repair yields a contradiction on a positive
area, and $t+r=b_*$ is a null set.
\end{proof}
\subsubsection{Translation when bundle premiums are allowed}
\label{sec:upper58}
Assume a deterministic mechanism attains the unrestricted
optimum. There are no price hypotheses. Use $z=(t,r)$ for
bidder $j$ and $v=(x,y)$ for bidder $i$. The canonical menu
of $j$ against $v$ is $(P,B,C)$, $k=C-B$, $\ell=C-P$.
In particular $P,B\ge1/3$ and $0\le k,\ell\le1$.
As $t$ increases to one the limiting demands $b^*(r,v)$
are $\mathbf1_{r\notin J(v)}$ for the first item and
$\mathbf1_{r>\ell}$ for the second, with intervals given
up to endpoints by
\[
\begin{array}{c|c|c}
 &J(v)&M(v)=|J(v)|\\ \hline
 P<1,\ k<1 &\varnothing&0\\
 P=1,\ k<1 &(0,\ell)&\ell\\
 P<1,\ k=1 &(\ell,1)&1-\ell\\
 P=k=1 &(0,1)&1 .
\end{array}
\]
Indeed for $P=1$ the first singleton can be omitted and for
$k=1$ the bundle can be omitted, preserving utility on the
square. In the third case the two singletons compete at
$\ell=1+B-P$. The mean limiting payment integrated in $r$
is $C-\ell^2-M$ in all cases.
Let $V(r)$ be the largest revenue for $i$ from a normalized
utility with marginals at most $\mathbf1-b^*(r,v)$ almost
everywhere in $v$. Use $V_E$ when the first item is forbidden
also on a Borel set $E\subset D$. These values allow arbitrary
lotteries. The compact conditional maximization argument in
Theorem~\ref{thm:continuous48} applies.

\begin{theorem}[Translation with bundle premiums]\label{thm:upper58}
The integrated top trace of the opposing revenue satisfies
\[
 \lim_{h\downarrow0}\frac1h\int_{1-h}^1\int_0^1
                |R_i(t,r)-V(r)|\,dr\,dt=0 .
\]
Almost every limiting problem has a deterministic maximizing
reply. In the notation of Theorem~\ref{thm:single48},
\[
 A_{jX}+H_{jY}+\int_0^1U_Y(r)\,dr
    =\int_D(C-\ell^2-M)\,dv+\int_0^1 V(r)\,dr .
\]
Furthermore for every Borel $E$,
\[
              \int_E M(v)\,dv\le\int_0^1[V(r)-V_E(r)]\,dr .
\]
\end{theorem}
\begin{proof}
\par\noindent\textbf{Approaching the edge.}\quad
For fixed $r_0$ consider $(t,r)=(1-d,r_0-d)$, $d\downarrow0$.
For almost every $r_0$ there is conditional optimality on
almost every such slice and the opposing demands converge
to $b^*(r_0,v)$ for almost every $v$. For the latter take
$r_0\ne\ell(v)$ and use the table. Each demand
is nondecreasing along this diagonal off ties, since each
own-value threshold is $1$-Lipschitz in the other value.
Thus the conditional values are at least $V(r_0)$. Every
sequence of regular points approaching this end has a
subsequence of triples converging to a feasible limiting
reply by convergence of gradients almost everywhere. Its
revenue is at most $V(r_0)$ by continuity. This gives
essential convergence and deterministic attainment.
Use bounded convergence of strip averages, the change
$r_0=r+d$ with lost intervals of length $d$ and translation
continuity of $V$ in $L^1$ for the integrated statement.

For a small negative $h$ use the old menu of $j$ at
$(t+h,r)$ with payment reduced by $h$ times the first award.
For $t+h<0$ only the second singleton can sell, so a pure
maximizing reply for $U_Y(r)$ fits. For $t+h>0$ use the old
responding menu there. The new utility vanishes at the origin.
By the trace and the lower and upper mean payments the change is
$hD_0+o(|h|)$ where
\[
 D_0=\int_D(C-\ell^2-M)\,dv+\int_0^1V
           -A_{jX}-H_{jY}-\int_0^1 U_Y .
\]
Thus $D_0\ge0$.

\par\noindent\textbf{Positive translations.}\quad
For $h>0$ translate as before, retaining every plane on $E$
and elsewhere making the two omissions specified above whenever
applicable. In the strip $1<t+h<1+h$ on $E$ the first item
always sells and the second sells at $r>\ell$. Off $E$ the
first item in the second row of the table sells at
$r>\ell-(t+h-1)$, while in the third row it sells at
$r<\ell+(t+h-1)$. One displacement of $r$ cannot generally
accommodate both changes. In the first and fourth rows the
limiting demands are unchanged. For each item and fixed $v$,
the set of remaining coordinates on which the translated
buyer omits the item contains its limiting interval with at
most $h$ removed from one end. Include the extra prohibition
on $E$ when stating this for the first item.

\par\noindent\textbf{Averaging the remaining coordinate.}\quad
Put $\epsilon=h^{2/3}$, $Z=(2\epsilon)^{-1}
\int_{-\epsilon}^{\epsilon}(1-s)^{-1}\,ds$. In the translated
auction average the menu utilities of $j$ at
\[
      u=|r+(1-r)s|,\qquad
      d\omega(s)=\frac{ds}{2\epsilon Z(1-s)}
             \quad(-\epsilon<s<\epsilon).
\]
Use the supporting slopes of the composition and normalize.
By Theorem~\ref{thm:noties48} and its pairing argument, the
first award is the ordinary average and the second is between
zero and its ordinary average. On $t+h<1$ use the ordinary
average of the old replies at $(t+h,u)$. Capacity holds there.
The smoothing loss for the translated buyer is at most
$O(\epsilon^2)$. Indeed the upper $r$ edge is fixed and the
averaged uniform density differs from uniform in $L^1$ by
$O(\epsilon^2)$ as proved there. The translated utilities are
uniformly bounded. The old replies on $t+h<1$ likewise have
revenue change $O(\epsilon^2)$ by boundedness of payments.

On the new strip give $i$ nothing if
$r<2\epsilon$ or $1-r<h^{1/6}$. Otherwise put
\[
 J_r=[r-\epsilon(1-r),r+\epsilon(1-r)],\qquad
 J'_r=[\inf J_r+2h,\sup J_r-2h].
\]
Give $i$ the integral of maximizing menus for $V_E(u)$
on $J'_r$ with respect to ordinary length times
\[
                    m_r=\frac{1}{2\epsilon(1-r)Z(1+\epsilon)} .
\]
Complete the weight to one with no sale. The density $m_r$
is a lower bound for the averaging density on $J_r$.
To see capacity for either good, let $I$ be the limiting
permitted interval at $v$ including the extra prohibition.
The responding allocation is at most $m_r|I\cap J'_r|$.
For an initial or final interval this intersection has length
at most the intersection of $J_r$ with the translated
permitted interval by the endpoint margins. For a full or
empty interval the bound also holds. Thus the ordinary
average leaves enough capacity. Each comparison holds almost
everywhere by Fubini. Apply the simultaneous repair.
All mixtures of responding menus have weights independent of
the responding buyer's own report.

The weight $m_r|J'_r|$ tends uniformly to one on the retained
domain since $h/(\epsilon(1-r))\le h^{1/6}$. The omitted
$r$ intervals have length tending to zero. Lebesgue
differentiation and bounded convergence give revenue
$h\int V_E+o(h)$ from the response strip. Before smoothing,
retaining the inactive planes on $E$ increases the mean
limiting payment by $M(v)$ there by the table. The mean
translated first award tends to $A_{jX}$, and the removed
lower response strip has mean tending to $\int U_Y$ by
Theorem~\ref{thm:axisgeneral48}. Since $\epsilon^2=o(h)$,
optimality requires
\[
           D_0+\int_E M+\int(V_E-V)\le0 .
\]
First take $E=\varnothing$ and then general $E$.
\end{proof}

\subsubsection{Which rival types can receive the first item at the edge?}
\label{sec:tiltfull58}
Let $A_r(v)$ be the first award in a measurable selection of
maximizing replies for $V(r)$.

\begin{theorem}[First-item recipients at the edge]\label{thm:tiltfull58}
For almost every $v$ the following statements hold simultaneously.
\begin{align*}
 P=1 &\quad\Longrightarrow\quad
             \int_s^\ell A_r(v)\,dr>0\quad(0\le s<\ell),\\
 k=1 &\quad\Longrightarrow\quad
             \int_\ell^s A_r(v)\,dr>0\quad(\ell<s\le1).
\end{align*}
When $P=k=1$ both conclusions apply.
The set $\{M>0\}$ equals $\{v:\int_0^1 A_r(v)\,dr>0\}$
up to null sets. For any measurable deterministic selection
$(p_r,b_r,c_r)$ it therefore agrees up to null sets with
\[
 \{x>K(y)\},\qquad
 K(y)=\operatorname*{ess\,inf}_{0<r<1}
       [\min(p_r,c_r-y)+(y-b_r)_+] .
\]
Here $K$ is $1$-Lipschitz, with no monotonicity assumed.
\end{theorem}
\begin{proof}
For either failure take a positive-area set $E$ with common
rational $s$ and $|\ell-s|>\delta>0$. In the first case add
to the old menu of $j$ on $E$ the row $(1,h)$ priced at
$1+hs$. In the second case add $(1,1-h)$ priced at $1+B-hs$.
Retain all old options. Only strict winners matter.
Each new sale has $t>1-h$, by comparison with empty or
the second singleton.

In the first case on $s<r<\ell$ the old purchase was empty
and the new row wins on a $t$ interval of length $h(r-s)$.
For $r\ge\ell$ a new winner requires $r<\ell+h$ by the
bundle comparison, and $r\le s$ cannot give a new sale.
In the second case on $\ell<r<s$ the old purchase was
the second singleton and the payment increases by $1-hs$
on a $t$ interval of length $h(s-r)$. For $r\le\ell$ a
winner requires $r>\ell-2h$ for small $h$, since the row
must beat the first singleton. It cannot win for $r\ge s$.
Thus in both cases the total revenue gain before smoothing
is at least $|E|[(1-h)h\delta^2/2-4h^2]$.

Apply the averaging in $r$ from Theorem~\ref{thm:upper58}
without the translation in $t$. Outside the strip $t>1-h$
use the averaged old replies. On the strip use the selected
replies defining $A$, with $J'_r$ trimmed by $3h$ instead
of $2h$, and additionally scale these replies by $1-h$.
The revenue cost for both bidders is $o(h)$ by that proof,
using the integrated trace for the displaced responses.

Here are the capacity details. Before any new row, for
$t>1-h$ the first demand is bounded by its limiting demand,
by own monotonicity. The second demand is bounded by
$\mathbf1_{r>\ell-h}$ by the Lipschitz threshold.
Outside $E$ the earlier interval argument suffices.
On $E$ in the second case, an extra second demand can only
occur above $\ell-2h$. In the first case at most $h$
extra second demand is introduced, covered by the additional
scaling since the new average is bounded by $h$ plus
$1-h$ times the average of the old second demand.

For the first item the responding award $A_u(v)$ vanishes
almost everywhere outside $J(v)$ and, on $E$, also between
$s$ and $\ell$. The part of $J(v)$ remaining after this
deletion consists of an initial or final interval or both.
When both occur their gap exceeds $\delta$, so $J_r$
can meet at most one for small $h$. In each such interval
at most $2h$ at the end bordering the deletion can be
lost to a new purchase. Thus trimming gives capacity exactly
as in Theorem~\ref{thm:upper58}. Repair now gives the
contradiction. The two positivity statements and capacity
give the support equivalence, including at $\ell=0,1$ by
the table. For deterministic replies use their horizontal
thresholds and Fubini. The common Lipschitz constant passes
to the essential infimum.
\end{proof}

\subsubsection{From one upper edge to a restriction on the opposite corner}
\label{sec:escape58}
Fix the preceding orientation and write $a_X=K(0)=
\operatorname*{ess\,inf}_r p_r$. This number is independent
of the deterministic selection. Indeed two continuous thresholds
in $[0,1]$ with equal strict upper regions modulo area zero
agree everywhere. Use $a_Y$ for the exchange of the two goods
with the same bidders. For $x>a_X$ put
\[
 G_x=\{r:p_r<x\},\qquad
 \alpha(x)=\operatorname*{ess\,inf}G_x,\qquad
 \beta(x)=\operatorname*{ess\,sup}G_x .
\]
Essential endpoints refer to length measure.

\begin{theorem}[The opposite price at the corner]\label{thm:escape58}
For almost every $v$, the following implications hold.
\begin{enumerate}
\item If $k=1$ and $\ell<1$, then $x>a_X$ and $G_x$
has positive length in every interval immediately to
the right of $\ell$.
\item If $x>a_X$ and $y<1/3$, then $P=1$ or $k=1$.
When $P<1$ we have $\ell=\alpha(x)$.
When $k<1$ we have $\beta(x)\le\ell\le\beta(\min(1,x+y))$,
where the upper bound is interpreted as one for $x+y\ge1$.
\end{enumerate}
Moreover for the opposite buyer's first singleton price
$P_i(t,r)$,
\[
 \operatorname*{ess\,liminf}_{(t,r)\to(1,1)}P_i(t,r)\ge a_X .
\]
If $a_X=a_Y=1$, both upgrade prices of $j$ are strictly
less than one almost everywhere except possibly at menus
$(1,1,2)$.
\end{theorem}
\begin{proof}
On $r>\ell$ the limiting buyer $j$ takes the second good.
Every responding first sale there is therefore a first
singleton with $x>p_r$ up to ties. Use
Theorem~\ref{thm:tiltfull58} for the first implication.
The deterministic replies satisfy $b_r\ge1/3$ by the entry fee test of Section~\ref{sec:purestrip} applied to the conditional problem, since the zero area is at most $b_r$. For $y<1/3$, every $r\in G_x$ forces a responding first
sale up to null sets. Thus $G_x\subset J(v)$ modulo null sets.
This proves the second implication by the table and the first
implication, using also that any first sale requires
$p_r<x+y$ since $c_r\ge p_r$. The latter fact and the
left-hand contact at $\ell$ give the upper bound on $\ell$.

Suppose for some $b<a_X$ there are regular reports
$(t_n,r_n)\to(1,1)$ with $P_i(t_n,r_n)<b$. On the rectangle
$b<x<a_X$, $0<y<1/3$ buyer $i$ then receives the first
good almost everywhere for all $n$. Thus $k=1$ almost
everywhere there. Indeed if $k<1$ then $C<2$ and
eventually $t_n>k$, $t_n+r_n>C$, $t_n>P$ if $P<1$,
and $r_n>\ell$ if $P=1$. This forces the first award to $j$.
By the first implication $\ell=1$ too. All these menus have
the form $(P,P,1+P)$.

For almost every such $x$ take a sequence of regular $y$
decreasing to zero and a convergent subsequence of prices.
By Theorem~\ref{thm:dilate48} the limiting menu
$(p,p,1+p)$ attains the pure optimal value under just the
first-item constraint. Feasibility passes to the limit
off ties since the constraint holds on every approaching
slice. We have $p^2\ge1/3$ by the exclusion test.
If $p=1$ the revenue is zero although selling the second
item alone at $1/2$ earns $1/4$. Otherwise put $s=1-p$
and use the utility
\[
 \max\{0,t-p,t-p+\delta(r-p),r-p+\delta s,
                  t+r-1-p+\delta s\}.
\]
For $0<\delta<1$ small this adds no first award. Below $p$
the second coordinate cannot improve the first option, and
above $p$ the second singleton gains at least as much
as the first option. The derivative computed in the proof
of Theorem~\ref{thm:three37}, which only uses the pure
constraint, is $(2p-1)s(1-s/2)>0$. This contradicts optimality.

Finally if both edge infima are one, an upgrade equal to
one forces both upgrades equal to one by the first implication
in the two orders. On such a slice with $P=B<1$,
Proposition~\ref{prop:premium-contact} requires positive
opposing utility on positive area arbitrarily close to
$(t,r)=(1,1)$. The bundle is impossible there since $j$
buys a singleton. Both opposing singleton prices converge
essentially to one by the preceding bound, excluding that
utility for fixed $x,y<1$. This leaves only $(1,1,2)$.
\end{proof}
\subsection{What must happen when a price changes}
\label{sec:dual58}
\subsubsection{Where a change in the rival's revenue must be paid for}
\label{sec:flow58d}
Fix any minimizing zero-surplus prices. Write $z=(t,r)$ for
bidder $j$'s report, $v=(x,y)$ for bidder $i$'s report,
$b_k(z,v)$ for $j$'s allocation of $k=X,Y$ and $a_k(z,v)$
for $i$'s. Take normalized pointwise Borel representatives. Where a
deterministic hypothesis is made, retain that hypothesis and
the closed price bounds of Section~\ref{sec:purestrip} on
every slice by the compact graph construction of
Section~\ref{sec:detproof}.
Write $R_i(z)$ and $R_j(v)$ for the conditional revenues,
$A(v)=\int b_X(z,v)\,dz$ and $H(v)$ for $j$'s conditional
payment integrated over its $Y$ axis. Let
\[
 Q(v)\,dv=(\operatorname{pr}_v)_\#(b_X\pi_X),\qquad
 \mathcal D(v)=Q(v)+R_j(v)-H(v)-A(v).
\]
This density exists because both of $j$'s charges together
project to $R_j(v)\,dv$ by conditional equality. Here
$\operatorname{pr}$ denotes coordinate projection and
$\#$ in the subscript means image of measures.
For $0<h<1/4$ put $z_h=(t+h(1-t),r)$ and form the signed
measure
\[
 \Lambda_h=\frac1h\sum_{k=X,Y}
                    [b_k(z_h,v)-b_k(z,v)]\pi_k .
\]
Norms of measures below mean total variation. The following
estimates concern the \emph{same} measure in both projections.

\begin{theorem}[Payment for a change in the rival's revenue]\label{thm:flow58d}
For every unrestricted optimum,
\begin{align*}
 \left\|(\operatorname{pr}_z)_\#\Lambda_h
       -\frac{R_i(z)-R_i(z_h)}h\,dz\right\|&=O(h),\\
 \left\|(\operatorname{pr}_v)_\#\Lambda_h-\mathcal D(v)\,dv\right\|&=o(1).
\end{align*}
If $j$ is deterministic almost everywhere, the second bound
improves to $O(h)$ and $\|\Lambda_h\|=O(1)$, with no price
or discount conditions. In this case the measures admit
weakly convergent subsequences as $h\downarrow0$.
Each limit has second marginal $\mathcal D(v)\,dv$ and first marginal
equal on $D^\circ$ to $-(1-t)\partial_t R_i$ in distributions.
With the price triples of $j$ retained as extra coordinates,
every limit is supported on the threshold
\[
           t=\min(P,C-r)+(r-B)_+ .
\]
A negative contribution is possible only from a premium
singleton switch, or its limit.
\end{theorem}

\begin{proof}
Use the conditional cover on bidder $i$ against the menu
at $z_h$. Disintegrating prices in $z$ relative to $\nu_i$,
write $\pi_{k,z}$ for the kernels and $\alpha_i=d\lambda/d\nu_i$.
The gap
\[
 G_i(z)=\sum_k\int a_k(z_h,v)\,d\pi_{k,z}(v)
                              -\alpha_i(z) R_i(z_h)
\]
is nonnegative. Put $S_k(z,v)=1-a_k(z,v)-b_k(z,v)$.
By exhaustion and conditional equality the first comparison
in the theorem, subtracted in the indicated order, is minus
\[
 h^{-1}\left[G_i\,d\nu_i+
       (\operatorname{pr}_z)_\#\sum_k S_k(z_h,v)\pi_k\right].
\]
Both nonnegative terms in brackets have mass $O(h^2)$.
Indeed pair the positive branch with the reflected negative
branch of Theorem~\ref{thm:noties48} at parameters $\pm h$
with weights $(1\pm h)/2$. That coupling has loss at most
$O(h^2)$ by the two constant densities in
Theorem~\ref{thm:lawx52}. Its ordinary averaged slack is no
larger than the actual slack, and bidder $i$'s conditional
gap is the average of the two gaps. This proves the first
assertion.

For bidder $j$ take the positive branch utility at $z_h$
with the new origin value subtracted. Its supporting slopes
are $((1-h)b_X(z_h,v),b_Y(z_h,v))$. In this paragraph use
that branch alone. By Theorem~\ref{thm:single48} and its
proof the resulting joint loss is at most
$h\int Q(v)\,dv+o(h)$, while slack costs at least the
first term. Hence $j$'s integrated conditional gap is $o(h)$.
On each $v$ its transformed revenue before normalization
is
\[
 \frac{R_j(v)-h A(v)-\int_{t<h}
      [p_j(z,v)-h b_X(z,v)]\,dz}{1-h}.
\]
The lower strip average of payment tends to $H(v)$
almost everywhere by the axis argument in
Theorem~\ref{thm:axisgeneral48}. It does so in $L^1$
by boundedness. The integrated gain from normalization is
$o(h)$ by the same loss and slack comparison, since the
pre-normalization revenues already give the stated loss
bound. Also $b_X(z_h,v)\to b_X(z,v)$ at $\pi_X$-almost
every profile by Theorem~\ref{thm:noties48}.
Subtraction of the old conditional equality gives the
second comparison in total variation.

Now suppose $j$ is deterministic. Use the compact graph
construction of Section~\ref{sec:detproof} so that every
slice has canonical deterministic prices with
$P,B\ge1/3$, $C\ge\sqrt{2/3}$. These inequalities hold on
ordinary slices by Section~\ref{sec:purestrip} and persist
under limits. On the lower strip only $Y$ or the bundle
can sell. Relative to $Y$ offered at $B$, an upgrade there
changes the payment by at most $h$, and an additional sale
requires $B-h<r\le B$. Thus the displayed revenue equals
$R_j(v)+h[R_j(v)-H(v)-A(v)]+O(h^2)$ uniformly. The
normalization is zero.

In the paired comparison above one can clamp the negative
branch of $j$ at zero instead of reflecting, while still
reflecting for $i$. Indeed on the clamped strip the reverse
buyer $j$ demands only $Y$ at price $B$, which at a positive
first coordinate below $h$ is still obtained for $r>B$.
Use zero at the tie for this clamped demand. The comparison
thus preserves capacity. It changes the utility by at most
$h$ on a strip of width $h$ and its upper horizontal edge,
so the loss remains $O(h^2)$. The negative branch of $j$
is now by itself convex and nondecreasing. Even though its
first slope can exceed one, its conditional gap remains
nonnegative by scaling. Hence the positive branch's
integrated gap is $O(h^2)$ as well. For the first component
the excess of the ordinary average over the transformed
one is at least
\[
         \tfrac h2 [b_X(z_h,v)-b_X(z,v)] .
\]
Above the clamped strip this follows by own monotonicity
and the paired weights. On that strip the negative branch
contributes zero to the transformed first award. The
integral of the difference in brackets against $\pi_X$
is consequently $O(h)$. This proves the improved second
estimate.

On each slice $v$ the change in $Y$ is nonnegative for
a discount and nonpositive for a premium at $\pi_Y$-almost
all profiles. This follows from the deterministic threshold
formula with exchanged coordinates, since the original
priced component is unambiguous by
Theorem~\ref{thm:noties48}. At price separation it is
zero. Its total variation after multiplication by $\pi_Y/h$
is therefore exactly the variation of its projection onto
$v$. This is bounded by the second estimate and the first
component bound just proved. Weak subsequences exist on
the compact product, also after adjoining the price triple.
The first marginal on the interior follows by changing
variables against smooth compactly supported tests.

Finally a nonzero change of $X$ crosses its indicated
threshold or lands on it. A change of $Y$ caused by $t$
requires a switch between empty and bundle or between the
two singletons, including endpoints of the switching segments.
Indeed horizontal segments of a $Y$ indifference curve at
the shifted point can only cause such a change by crossing
one of those endpoints, since there was no original priced
tie. In both cases the $X$ threshold is crossed or attained.
This statement uses active deterministic planes. At a shifted
face one may equivalently use supporting slopes obtained
as limits of interior slopes, except that $t=1$ is unchanged
and $t=0$ is never the shifted value. At $r=1$ all active
$Y$ planes force that component to be one whenever the
left derivative is one, and $\pi_Y$ does not charge $r=0$.
Thus the measures in marked coordinates are concentrated
within horizontal distance $h$ of the stated closed set.
The negative contribution can occur only at the premium
switch, with $B\le r\le C-P$, $t=r+P-B$ in the limit.
\end{proof}
\subsubsection{A positive transport law allowing every deterministic menu}
\label{sec:diagonal58d}
Take a deterministic mechanism attaining the unrestricted
optimum, without assumptions on either bidder's prices.
Use the notation of Theorem~\ref{thm:flow58d}. For the
first good use $M$ from Theorem~\ref{thm:upper58} and put
\[
   K_X(v)= C-\ell^2-M-B(1-B)-A(v),\qquad
    \ell=C-P,\quad k=C-B .
\]
Define $K_Y$ by interchanging the coordinates. Write
$K_\Sigma=K_X+K_Y$. In this subsection a contact means a
tie between two active deterministic planes one of whose
bundles strictly contains the other. A tie of the two
singletons alone is excluded.

\begin{theorem}[A transport law along diagonals]\label{thm:diagonal58d}
There is a finite nonnegative measure $\Theta$ on pairs
$(z,v)$ with marginals
\[
   -(\partial_t+\partial_r)R_i(z),\qquad
                      K_\Sigma(v)\,dv ,
\]
where the first distributional derivative is taken in the
open square and extended by zero on its boundary.
At $\Theta$-almost every pair there is a contact for $j$
at $z$ against $v$. For $\Theta$-almost every pair with $z$ in the conull
continuity domain of Corollary~\ref{cor:continuous48}, the responding
bidder $i$ has a tie at $v$ against $z$ changing a good in
that contact.

On the strict premium region $C>P+B$ one can moreover
split the transport into two nonnegative parts. The part
on ties involving the empty choice has second marginal
density $3PB-1$. The other part has second marginal density
\[
    \mathbf1_{\{k<1,\ \ell<1\}}\,[\,2(k+\ell)-1-3k\ell\,]
\]
and uses ties involving the bundle. These are constraints
on the same transport even when some conditional revenues
are discontinuous in the rival report.
\end{theorem}
\begin{proof}
Shift both coordinates of $j$ down by $h>0$, with
$h<1/4$, and use the original four planes at
$(t-h,r-h)$, including negative coordinates. This
utility vanishes at the origin. At a negative coordinate
only the other singleton or empty can win by canonicity,
and its price is at least $1/3$. Write $\beta_k$ for
these awards, retaining the original awards when both
coordinates after shifting are interior. Define
\[
        \Theta_h=h^{-1}\sum_{k=X,Y}(b_k-\beta_k)\pi_k.
\]
This is nonnegative. Indeed on a diagonal line the
four planes have slopes $0,1,1,2$, and the two singleton
planes have constant difference. Except at a persistent
tie between singletons, each switch in increasing order
is to a strict superset. At a persistent tie the original
priced choice is unambiguous in its priced component by
Theorem~\ref{thm:noties48}. These facts also give
monotonicity for the supporting allocations in that
component. At a boundary one can use limits of interior
allocations. Every active plane is a supporting slope,
so it has the unambiguous original priced component.

By conditional cover the second projection is bounded above
by $h^{-1}(R_j-R_j^h)\,dv$, where $R_j^h$ is the substituted
conditional revenue. This bound converges in variation to
$K_\Sigma(v)\,dv$. In fact the translation removes the two
top strips and adds the two bottom strips up to squares
of area $O(h^2)$. For fixed $v$ the strip averages of the
old payments converge to the four edge means in
Theorem~\ref{thm:upper58} and its reflection. The price
increase is $h$ per good still sold. Bounded convergence
applies to all contributions.

For the first projection the lower bound on $t,r>h$ is
\[
           [R_i(t-h,r-h)-R_i(t,r)]\,dz/h .
\]
The excess there dominates the shifted ordinary slack
integrated against the two prices and divided by $h$,
as in Theorem~\ref{thm:flow58d}. The lower bound is
nonnegative by nesting along diagonals and conditional
optimality. It converges weakly on the closed square to
the first measure in the theorem. Indeed use coordinates
$t-r$ and $\min(t,r)$, with absolute Jacobian one. On
each regular line the difference counts a length at most
$h$ per point of the negative derivative measure, and
exactly $h$ eventually at each interior point. These line
measures have masses at most two. Fubini and bounded
convergence give the claim against each continuous test.

The mass of the lower bound tends to the sum of the two
integrated lower traces of $R_i$ minus its two integrated
upper traces, by removing and adding strips. By
Theorems~\ref{thm:axisgeneral48} and~\ref{thm:upper58}
this equals $\int K_\Sigma$. Both residuals thus vanish in
total variation. Take a weak subsequential limit, retaining
$j$'s prices as marks. The second projections converge in
variation, so the limiting marks agree with $j$'s prices
at almost every pair under the limit. Every change of a
priced component crosses or touches an active contact on
a diagonal segment of length at most $\sqrt2 h$. The contact
condition, with the changed item specified, is closed in
the marked variables by the finite lists of planes.
Consequently $\Theta$ is carried by the stated contacts.
On $t,r>h$ the old responding buyer cannot get the changing
item since $b_k=1$ on its summand. There
$1-\beta_k=a_k(t-h,r-h,v)+S_k(t-h,r-h,v)$.
Discard the slack whose mass vanishes as above, and mark
a winning active bundle at the shifted reply and a losing
one at the original reply. This is possible up to vanishing
mass since $v$ on the boundary has vanishing mass by
the second projection, and a positive supporting component
at an interior point requires a winning active plane in
that component. Do this with the two responding price
triples in the closure of the regular graph. At points
of relative continuity on that graph the two limiting
triples coincide. The marked active bundles prove the
assertion about the responding tie.

Finally restrict the second variable to $C-P-B>\delta$
for fixed $\delta>0$. Take $h<\delta/3$. On each such
menu the shift in prices is exactly a rise of $h$
on every nonempty option, followed by another rise of
$h$ on the bundle alone. Those two changes affect disjoint
regions even if tested separately. Indeed the bundle
could originally win only at $t\ge k,\ r\ge\ell$, where
both singleton utilities exceed $\delta$. There the first
change cannot cause exit and the second only removes
goods. On all other reports a higher bundle price does
nothing. At ties one can use the same original choices
whenever unchanged, and the shifted choices on the
affected regions. The diagonal loss of allocated items
is thus the sum of the two separate losses at the original
priced profiles, each nonnegative.

Apply individual conditional cover to each change. For
the entry fee its upper bound per unit $h$ tends to
$3PB-1$ by the exclusion rectangle and the two full
selling edges, since $P,B<1$. For the bundle price it
tends to the second displayed density by the premium
derivative of Section~\ref{sec:purestrip}, or to zero
if $k=1$ or $\ell=1$ so the bundle was inactive almost
everywhere. Both bounds converge in $L^1$ since a utility
change bounded by $h$ costs at most $5h$. Their sum equals
the upper bound from the full shift, so both residuals
vanish. Mark the two changes before taking the weak limit.
On this region entry contacts and bundle contacts are
disjoint, and by the total variation convergence of the
second projection the restricting indicator can be
retained as an additional mark. Use countably many
$\delta\downarrow0$ to finish.
\end{proof}
\subsubsection{Which price differences can cause a jump across diagonal lines?}
\label{sec:angular58d}
Continue with arbitrary deterministic optimizers against all
lotteries. For $-1<d<1$ put
\[
 W(d)=\int_{\max(0,-d)}^{\min(1,1-d)}R_i(d+r,r)\,dr .
\]
Write $\mathcal P=\{v:C(v)>P(v)+B(v)\}$,
$\delta(v)=P(v)-B(v)$.
Use $V_X(r)=V(r)$ from Theorem~\ref{thm:upper58} and
$V_Y(t)$ for the corresponding trace with goods exchanged.
Here these two symbols denote upper traces, not the
constrained lower axis values of Section~\ref{sec:axisgeneral48}.
Define
\[
 e(d)=\begin{cases}U_Y(-d)&d<0,\\ U_X(d)&d>0,\end{cases}
 \qquad
 q(d)=\begin{cases}V_Y(1+d)&d<0,\\ V_X(1-d)&d>0.\end{cases}
\]
These are respectively the lower and upper diagonal traces
of $R_i$ almost everywhere. Indeed the strip trace proofs
and $L^1$ continuity of translations identify the ends of
almost every monotone section.

\begin{theorem}[Jumps across diagonals]\label{thm:angular58d}
$W$ has bounded variation on $(-1,1)$. Its distributional
derivative has the form
\[
 DW=
   [\,\mathbf1_{d<0}e(d)-\mathbf1_{d>0}q(d)-g(d)\,]\,dd
     -\delta_\#(\mathbf1_{\mathcal P}L\,dv),
 \qquad
 \begin{cases}
  0\le g\le e-q,\\
  -K_Y\le L\le K_X\quad\text{on }\mathcal P .
 \end{cases}
\]
Here $g,L$ are bounded measurable functions.
Thus every jump requires a positive area of strict premium
menus with exactly that difference between the two singleton
prices. In the absence of atoms of this difference on
$\mathcal P$, $W$ has a continuous representative. Absolute
continuity of the distribution there implies absolute
continuity of $W$.
\end{theorem}
\begin{proof}
Form the horizontal analogue of the negative diagonal change.
Write $\beta_k^X$ for the award at $(t-h,r)$, with the same
extension by the affine planes, and put
\[
           \Xi_h=h^{-1}\sum_k (b_k-\beta_k^X)\pi_k .
\]
This signed measure need not have the immediate positivity
of $\Theta_h$ in Theorem~\ref{thm:diagonal58d}. Nevertheless
\[
 \|(\operatorname{pr}_v)_\#\Xi_h-K_X\,dv\|\longrightarrow0 ,
 \qquad
 \lim_{h\downarrow0}\int\phi(t-r)\,d\Xi_h
 =
 \int_{-1}^1\Big[
     \phi' W+\phi(\mathbf1_{d<0}e-\mathbf1_{d>0}q)\Big]\,dd
\]
for every smooth compactly supported $\phi$ on $(-1,1)$.
Indeed the second projection has an upper bound by conditional
cover converging in total variation to $K_X\,dv$, exactly
as for the diagonal. On $t>h$ the first has the lower bound
$[R_i(t-h,r)-R_i(t,r)]\,dz/h$ by the same cover subtraction.
On $0\le t\le h$ the component changes are nonnegative at
their prices since a first singleton cannot win and the old
buyer still gets $Y$ whenever $r>B$. Hence the lower bound
extended by zero is valid on the full square. The limiting
masses of the two bounds agree by Theorem~\ref{thm:upper58}.
This proves variation convergence for the second projection
and a vanishing variation discrepancy from the first lower
bound, even though the latter is signed. In the lower bound
change variables in the first term and apply the integrated
traces at both ends. This gives the displayed test limit.

For $v\notin\mathcal P$ one has
$0\le\Xi_h\le\Theta_h$ on those slices, by discount,
apart from potential choices at shifted ties. We may take
$h$ in a full-length set so that shifted isolated ties
carry zero price by Fubini. A persistent horizontal tie
for the changed component could only be on a second price
or upgrade line. If the old component was strict, the
diagonal shift lowers the second coordinate as well, so
cannot give more of that item than any choice on this
plateau. The first component on the horizontal shift is
unambiguous away from its single threshold. These arguments
also hold on $r=1$, using the original priced derivative
there. At $r=0$ there is no second price mass, and negative
coordinates have only the axis option.

On $\mathcal P$ remove the band
$|t-r-\delta(v)|\le 2h$. Off the band we again have
$0\le\Xi_h\le\Theta_h$. To check this put $a=t-P$,
$b=r-B$, $s=C-P-B>0$. Where $a>b+2h$, the two
changes cannot alter the winning singleton in favor of
$Y$. First purchase occurs at $a>0$, second purchase
at $b>s$. The horizontal change can only remove the first
item across $a=0$, and the diagonal change removes it there
too. If $b>a+2h$ the first sale occurs at $a>s$,
second sale at $b>0$. Again the horizontal change removes
only the first good, across $a=s$, also removed by the
diagonal change. The no-tie property at the original price
and the full-length choice of $h$ justify the endpoints.

Let $\Psi_h$ be the positive restriction to these off-band
profiles and the nonpremium profiles. Pass to a weak limit
$\Psi$ along a subsequence also giving $\Theta$ as above.
Then $0\le\Psi\le\Theta$. As for $\Theta$ we may retain the
prices and the premium indicator as marks, since the second
projection of $\Theta_h$ converges in variation. The angular
projection of $\Theta$ under $(t,r)\mapsto t-r$ has density
$e-q$ by the diagonal derivative on each line. Thus $\Psi$
has angular density $0\le g\le e-q$. Write its second
projection as $H(v)\,dv$, with $0\le H\le K_\Sigma$.

On the omitted band replace $\phi(t-r)$ by $\phi(\delta(v))$.
The absolute integrated error is at most
\[
 2\|\phi'\|_\infty\sum_k\int |b_k-\beta_k^X|\,d\pi_k=o(1),
\]
by the no-tie theorem and bounded convergence, without a
uniform bound on the variation of $\Xi_h$.
The corrected integral tends to
$\int_{\mathcal P}\phi(\delta(v))(K_X(v)-H(v))\,dv$
by the second projection limit and the marks. This proves
the formula with $L=K_X-H$ on $\mathcal P$. Its asserted
bounds follow from $0\le H\le K_\Sigma$. Finally integrating
the resulting finite signed measure gives the bounded variation
representative and the stated regularity properties.
\end{proof}
\subsubsection{Two prescribed marginals and a conditional moment under discount}
\label{sec:transport58d}
Now assume a deterministic unrestricted optimizer with discounts.
No comparisons between the two bidders' prices are imposed.
Maintain the notation of Theorem~\ref{thm:flow58d} and use $M_X,V$
from Theorem~\ref{thm:upper52}. Put
\[
 k=C-B,\qquad l=C-P,\qquad
 K(v)= C-l^2-M_X-B(1-B)-A(v).
\]
Let $\mu$ be the positive measure on the open $z$ square
given by $-\partial_t R_i$, extended by zero on its boundary.
Here $R_i$ is nonincreasing in $t$ on almost every horizontal
line by nestedness and optimality, and the derivative is
understood distributionally.

\begin{theorem}[Two marginals and a moment condition]\label{thm:transport58d}
There is a finite nonnegative measure $\Gamma$ on pairs
$(z,v)$ with
\begin{align*}
 (\operatorname{pr}_z)_\#\Gamma&=\mu,
 &(\operatorname{pr}_v)_\#\Gamma&=K(v)\,dv,
 &(\operatorname{pr}_v)_\#((1-t)\Gamma)&=\mathcal D(v)\,dv .
\end{align*}
It is concentrated on
\[
                   t=\max(k(v),\min(P(v),C(v)-r)).
\]
For $\Gamma$-almost every pair with $z$ in the continuity
domain of Corollary~\ref{cor:continuous48}, the responding
menu has an allocation tie at $v$ in a good changing on
that threshold.
In particular, if $\mu$ is absolutely continuous then such
a tie is necessary at $\Gamma$-almost every pair.

For almost every $v$ one has $K(v)\ge0$ and
\[
   (1-P)K(v)\le\mathcal D(v)\le (1-k)K(v).
\]
For almost every $s\in(0,1)$ one has
\[
 \int_D K(v)\mathbf1_{\{P(v)\le s\}}\,dv
 \ \le\int_0^1[U_Y(r)-R_i(s,r)]\,dr
 \ \le \int_D K(v)\mathbf1_{\{k(v)\le s\}}\,dv .
\]
One may also restrict the middle integral to a closed interval $I$ by replacing
the left indicator with the requirement that every point of
the displayed threshold graph belongs to $\{t\le s,\ r\in I\}$
and the right indicator with the requirement that some point
does.
\end{theorem}

\begin{proof}
Fix $m(t)=1+c(1-t)$, using $c=0,1$.
Write $u=t-hm(t)$ for small $h>0$. Let $\beta_k$ be the old
award $b_k(u,r,v)$ if $u\ge0$, and the axis award
$(0,\mathbf1_{r>B(v)})$ when $u<0$. Put
\[
        \Gamma_h^m=h^{-1}\sum_k (b_k-\beta_k)\pi_k .
\]
These measures are nonnegative by discount and the
unambiguity of the original priced component.
On negative arguments use the extension of the utility
constant in its first coordinate. This extension remains
convex and nondecreasing. Conditional cover for this
substituted utility, whose first slope is $(1+ch)\beta_X$,
gives the measure bound
\[
  (\operatorname{pr}_v)_\#\Gamma_h^m
  \le c(\operatorname{pr}_v)_\#(\beta_X\pi_X)
        +h^{-1}(R_j-R_j^h)\,dv ,
\]
where $R_j^h$ is the transformed conditional revenue.
The first term converges in variation to $c Q(v)\,dv$
by left differentiation and the no-tie theorem.
The second term tends in variation to
$[K+c(R_j-H-A)]\,dv$. Indeed use the edge formula and
bounded difference quotients to take the first variation,
linear in $m$. For $m=1$ the payment calculation removes
the top strip, adds the lower strip and adds $h$ per
first award, giving the loss coefficient $K$ precisely by
the three cases in Theorem~\ref{thm:upper52}. For
$m=1-t$ the change of variables has factor $(1+h)^{-1}$,
adds the lower strip and adds $h$ per first award,
giving $R_j-H-A$. The pointwise edge derivatives for
this calculation are taken along the displaced horizontal
lines, including on the top edge. At $t=1$ use the left
derivative and at the other edge with zero displacement
use zero. Thus the right side tends to $(K+c\mathcal D)\,dv$.

On $u\ge0$ the same subtraction of conditional covers as in
Theorem~\ref{thm:flow58d} gives a lower bound on the
$z$ projection. In detail it is
\[
 \mathbf1_{u\ge0}\,[R_i(u,r)-R_i(t,r)]\,dz/h.
\]
The excess on that region includes the projection of
$\sum_k S_k(u,r,v)\pi_k/h$. The lower bound is a positive
measure and converges weakly on the closed square to $m\mu$.
For a fixed regular $r$ the difference of revenues is the
mass of the interval from $u$ to $t$ under the negative
derivative on that line, up to null endpoints. Each
interior point $s$ of that line is counted for a length
$h m(s)/(1+ch)$ in $t$ for sufficiently small $h$.
The lengths divided by $h$ are uniformly bounded. Fubini and
bounded convergence against continuous tests give the limit.

By the strip limits, Fubini and integration by parts,
\[
 \int m\,d\mu=\int_0^1(U_Y-V)\,dr+
              c\left(\int_0^1 U_Y\,dr-r_i\right)
          =\int_D(K+c\mathcal D)\,dv .
\]
The last equality uses Theorems~\ref{thm:upper52}
and~\ref{thm:single48}. Thus the upper and lower bounds
have equal limiting masses. Both nonnegative residuals
vanish in total variation. In particular the second
projection converges in total variation and the first
converges weakly with no limiting mass at the edges.

\paragraph{Getting the moment in the same coupling.}
Average each $\Gamma_h^m$ with weight $dh/(nh)$ over
$e^{-2n}<h<e^{-n}$ for large integers $n$.
Write $\Gamma_h^1$ for the constant speed $m=1$.
In these averages $\Gamma_h^m$ can be replaced by
$m(t)\Gamma_h^1$ with error tending to zero in total
variation. Indeed in the defining integrals against
each $\pi_k$ substitute $s=h m(t)$. The density of
the change becomes $m(t)$ times that of $\Gamma_s^1$,
with the logarithmic interval shifted by $\log m(t)$.
Only strips of width at most $\log 2$ at the two ends
differ. The mass error is $O(1/n)$ since the component
measures are nonnegative and the total mass at constant
speed is uniformly bounded. Take a weak subsequential
limit at constant speed on the compact report product.
Subtract the two second marginal formulas for $c=1,0$
to obtain the asserted moment.

\paragraph{Where the measure is concentrated.}
The original priced component is unique. Any change in
it requires a contact with the indicated first threshold
between $u$ and $t$, including endpoints, by the two
discounted demand formulas. A second award changes only
at an empty-to-bundle boundary or an endpoint thereof.
Retain the price triple at $v$ as a mark when taking the
weak limit. This gives the closed threshold equation there.
The projection onto $v$ converges in variation, so the
marks still agree with the original Borel prices almost
everywhere in the limit. Indeed the marked second
projection converges in variation as well since the marks
are deterministic functions of $v$.

To make the assertion about the opposite menu precise,
on $u\ge0$ retain the two responding triples at $z$ and
$(u,r)$, and the index $k$ of the summand in $\Gamma_h^1$.
If a supporting slope at the shifted point is fractional
on a tie, one may instead mark separate active deterministic
bundles, using a convex decomposition of its slope.
On the open square at $v$ all supporting slopes are convex
combinations of active deterministic bundles. Boundary
reports $v$ have vanishing limiting mass by total variation
of the second projection. Since $j$ originally receives
the charged item on each nonzero summand, the old reply
cannot receive it. The mass of summands with no recipient
in the shifted reply can be discarded up to a vanishing
error. More precisely on these summands $b_k=1$ and
$1-\beta_k=a_k(u,r,v)+S_k(u,r,v)$. Use the part
$a_k(u,r,v)\pi_k/h$ for marking a winning active bundle in
the shifted reply, and discard the slack as proved above.
Finite active tests are closed in prices and values, so the
limiting marks give a losing active bundle in the old
reply and a winning active bundle in the other. This
requires a tie if both limiting triples agree. The
triples can throughout be taken in the closure of the
graph on the regular conull domain of
Corollary~\ref{cor:continuous48}. At each point of that
domain the closure has just one triple by relative
continuity. This proves the assertion in the absolutely
continuous case.

Finally integrate the graph restriction using the three
marginals. For the cumulative inequalities use the set
$\{t\le s\}$, observing that the minimum and maximum first
coordinates on the graph are $k$ and $P$. For a closed
interval in the second coordinate the restricted tests
are measurable by continuity and compactness of the
marked graph. This proves all the bounds.
\end{proof}
\subsubsection{A local identity on the entire optimal face}
\label{sec:stress58r}
Theorem~\ref{thm:generalhinge52} tests the order of the
first allocation at one value. One can replace its sign test
by an identity, including for lotteries and for comparisons in
which that sign changes on every section. The identity also
allows localization in the second coordinate.

Use any minimizing tuple from Theorem~\ref{thm:stress48}.
Write $z=(t,r)$ for bidder $j$'s report, $v$ for bidder $i$'s,
$G$ for bidder $j$'s matrix measure and $\xi_Y$ for its
lower-face measure on $r=0$. All measures are written in
$(z,v)$ order. Use $\rho$ in the $z$ square.
For two arbitrary normalized optimizers let $\Delta$ denote
their difference. Set
\[
  \chi_X=D_t^\pm \Delta g_v(t,r),\qquad
  \chi_Y=\Delta b_Y(z,v),
\]
where $g_v$ and $b_Y$ are bidder $j$'s utility and second
award. In the first expression use the right derivatives
of both utilities, or the left derivatives of both.
The derivatives are those of the restrictions to horizontal
lines, including at $r=0,1$.

\begin{theorem}[A local identity on the optimal face]\label{thm:stress58r}
For every smooth $h(t,r)$ on the square vanishing near
$t=0,1$, and for either choice of the derivative,
\begin{align}
 \int h\chi_X\,\rho(dz)\,dv
  ={}&\int(\chi_X h_r-\chi_Y h_t)\,d\pi_Y
     -\int h_r\chi_X\,d\xi_Y
     -\int \chi_X\nabla^2 h:dG .\label{eq:stress58r}
\end{align}
In particular the measure on the first coordinate obtained
by projecting $\chi_X\,dG_{XX}$ has continuous density
\[
      -G_0(s),\qquad 0\le s\le1 ,
\]
where $G_0$ denotes the scalar function called $G$ in
Theorem~\ref{thm:generalhinge52}. The density is thus
independent of the minimizing matrix measure when the item
prices are fixed.
\end{theorem}
\begin{proof}
We first work with one optimizer. Use its actual Borel
supporting slopes, with a pointwise feasible representative.
Let $a_k(z,v)$ be bidder $i$'s award of item $k$, $b_k$
bidder $j$'s, and $R_i(z)$ bidder $i$'s conditional revenue.
Derivatives in the proof are in $z$.

\par\noindent\textbf{A smoothing estimate.}\quad
Fix a compact interval inside $(0,1)$ containing the first
projection of the support of $h$ in its interior.
Use the changes of variables
\[
 q_t=|t+(1-t)s|,\qquad q_r=(1-3\epsilon^2)r+
                         \epsilon^2(1+u)
\]
for $|s|<\epsilon$, $|u|<1$. On the indicated interval and
for small $\epsilon$ the first change uses no reflection.
Choose independent smooth compactly supported probability
densities for $s/\epsilon$ and $u$ in $(-1,1)$. Call the
resulting smoothing operator in $z$ alone $S$, with kernel
$L(z,q)$. We use the argument below for arbitrary such
densities, including ones supported on a single side in $s$.
For domination use wider smooth densities on the same
intervals, strictly positive on neighborhoods of the two
supports. For the first density choose an even one and
multiply by $1/(1-s)$ before normalizing. Write $S_*$ and
$L_*$ for this latter pair of densities and their kernel.
On the compact strip
\[
       |L|+\epsilon|\partial_t L|\le c L_* .
\]
This follows from the affine change of variables and the
lower bound on $1-t$ there. All constants can depend on
the original densities and strip.

The average with $S_*$ gives a feasible comparison.
For $j$ use $S_*g_v$ with its origin value subtracted.
For $i$ average the original menus at $q$.
For the first good the ordinary average award of $j$
dominates the transformed one by the paired proof of
Theorem~\ref{thm:noties48}, and for the second good the
multiplier $1-3\epsilon^2$ reduces the average award.
Thus for both goods $S_*(1-a_k-b_k)$ is no larger than the
new slack. The first change costs at most $O(\epsilon^2)$
by that theorem. The second costs at most $O(\epsilon^2)$
as well. In the own utility identity it moves every second
coordinate by at most $3\epsilon^2$. For the other bidder,
conditional on $u$, the changed uniform second report has
density $(1-3\epsilon^2)^{-1}$ on an interval of length
$1-3\epsilon^2$, so bounded revenues suffice. These
arguments apply successively since the changes commute.
The averaged utility of $j$ is smooth wherever $t<1$,
including the two $r$ faces.
Indeed near $t=0$ one convolves the even extension at a
smoothly varying positive scale. At $t=1$ one need only
smooth on the compact strip below, where the argument is
local. More precisely, no differentiability at $t=1$ will
be used.

Write $F_*=\nabla^2 S_*g_v$ on that strip and
$\nu_i$ for the conditioning measure on $z$ for bidder $i$,
with $\alpha_i=d\lambda/d\nu_i$ as in the dual. Set
\[
  D_i(z,q)=\sum_k\int a_k(q,v)\,d\pi_{k,z}(v)
                  -\alpha_i(z)R_i(q).
\]
Here $\pi_{k,z}$ disintegrates the item price relative to
$\nu_i$. The conditional cover gives $D_i\ge0$ on a
common conull set of $z$ for all $q$. Integrating the
slack and the two nonnegative conditional gaps gives
\begin{align}
  &\sum_k\int S_*(1-a_k-b_k)\,d\pi_k
      +\iint L_*(z,q)D_i(z,q)\,dq\,d\nu_i(z) \notag\\
  &\hspace{10mm}+\int F_*:dG
       +\int \partial_r S_*g_v\,d\xi_Y
        =O(\epsilon^2) .\label{eq:cost58r}
\end{align}
All integrals in this display are restricted in $z$ to the strip.
For clarity on the boundary in this estimate, the local
smooth-test argument of Theorem~\ref{thm:curvature48}
must retain the lower-face term as well. One can do this
directly. Further smooth the averaged own utility by
interior affine contractions and convolution in both
coordinates, subtracting the value at the origin. These
smooth tests converge in $C^2$ on the strip, including at
$r=0$, by the positive smoothing scale there. The gradients
converge to the selected ones at every $t<1$, since the
averaged utility is smooth there. At $t=1$, the $Y$ component
within the chosen support agrees with the derivative along
the edge, because of smoothing in $r$ with image strictly
inside the square. For the $X$ component at this face take
the additional smoothing in $r$ at a scale little-oh of
the inward displacement in $t$. The slopes converge to the
left derivative in $t$, by the secant argument below.
That derivative is no larger than any selected first slope
at $t=1$. Thus the limiting charge is no larger than the
actual charge. Apply \eqref{eq:weak48} to the smooth tests
on the conditional slices, discarding all but the indicated
nonnegative terms. Bounded convergence and the common
conull conditional identities give \eqref{eq:cost58r}.

\par\noindent\textbf{Differentiating through switches.}\quad
Put $f=Sg_v$, $F=\nabla^2 f$, and $d=\partial_t f$.
On the compact strip $F$ is positive semidefinite and
$F\preceq c F_*$, because both are averages of the Hessian
of the input utility under the same affine changes with
dominated weights. The following estimates follow:
\[
  \int F:dG=O(\epsilon^2),\qquad
  \int |G'\nabla d|\,d\gamma=O(\epsilon^{1/2}),\qquad
  \int |\partial_t F:G'|\,d\gamma=O(\epsilon^{1/2}),
\]
where $\gamma=\operatorname{tr}G$ and $G'=dG/d\gamma$.
For the middle bound use
$|G' F e_X|^2\le F_{XX}(F:G')$ by matrix Cauchy--Schwarz.
Here $F_{XX}=O(1/\epsilon)$ by differentiating the kernel
for the averaged bounded first slope. For the last bound
write
\[
 F=A(t)\left[\int L(z,q)\,B(q)
      (\nabla^2 g_v)(dq)B(q)\right]A(t),
\]
where
\[
 A(t)=\operatorname{diag}((1-t)^{-1},1-3\epsilon^2),\
 B(q)=\operatorname{diag}(1-q_t,1).
\]
This follows by the affine chain rule, or by first
convolving the input on a slightly larger interior set.
The kernel derivative contributes at most
$c\epsilon^{-1} F_*:G'$ in absolute value after contraction
with $G'$. The two derivatives on $A$ contribute at most
$c|G' F e_X|$ since only the first diagonal entry changes.
The lower-face term satisfies
$\int |\partial_r d|\,d\xi_Y=O(\epsilon)$ on the strip by
the kernel derivative bound applied to the average of
$(1-3\epsilon^2)b_Y$ and \eqref{eq:cost58r}.

For the price terms we have
\begin{equation}
    \sum_k\int h\,\partial_k d\,d\pi_k
        \longrightarrow \int h_t(z)R_i(z)\,dz .
     \label{eq:price58r}
\end{equation}
Indeed $\partial_k d=\partial_t(\partial_k f)$ and
we may replace $\partial_k f$ inside this last derivative
by $S b_k$. For $Y$ the derivative error is $O(\epsilon)$.
For $X$ the error is the $t$ derivative of the kernel
average with additional multiplier $-s=-(q_t-t)/(1-t)$.
This signed derivative kernel has mass zero, uniformly bounded
total variation and shrinking support. At $\pi_X$-almost
every point, $b_X(q,v)\to b_X(z,v)$ as $q\to z$ within the
square by Theorem~\ref{thm:noties48} and the closed graph
of supporting slopes. Bounded convergence removes this error.
By \eqref{eq:cost58r} and kernel domination, the derivatives
of the ordinary averaged slacks contribute $O(\epsilon)$,
so it suffices to use $-S a_k$ instead of $S b_k$.
Applying the same two bounds to $D_i$ replaces the sum
by $-\int h\,\partial_t(S R_i)\,dz$ up to $O(\epsilon)$.
Now integrate by parts. These affine averages converge to
$R_i$ in $L^1$ on the strip, by continuous approximation
and the uniform bound on their Jacobians and inverses.
This proves \eqref{eq:price58r}.

\par\noindent\textbf{The limit with a chosen side.}\quad
Take the density of $s/\epsilon$ supported inside $(1/4,1/2)$
or inside $(-1/2,-1/4)$. On the strip, $d$ tends everywhere
to the corresponding one-sided derivative $b_X^\pm$ of
$g_v$. Indeed the displacement in $t$ is bounded above
and below in magnitude by positive multiples of $\epsilon$,
whereas that in $r$ is $O(\epsilon^2)$. Bound the sampled
first slope between its horizontal secants to $t$ and to
$t+2(q_t-t)$. Replacing $q_r$ by $r$ in these secants
costs $O(\epsilon)$ by the Lipschitz bound. Both secants
converge to the desired derivative. The affine multiplier
$1-s$ tends to one.

Use $h d$ as test in \eqref{eq:weak48} on the regular
conditional slices. The cross derivatives in its Hessian,
the term $h\partial_t F$ and the term $h\partial_r d$
at the lower face disappear by the preceding estimates.
Equation~\eqref{eq:price58r} and bounded convergence give
\[
 \int h b_X^\pm\,\rho(dz)\,dv
  =\sum_k\int b_X^\pm h_k\,d\pi_k+\int h_t R_i\,dz
    -\int h_r b_X^\pm\,d\xi_Y
    -\int b_X^\pm\nabla^2 h:dG .
\]
Subtract the two optimizers' identities. Conditional equality
and exhaustion give
$\int h_t\Delta R_i\,dz=-\sum_k\int h_t\Delta b_k\,d\pi_k$,
and the first price terms cancel by the no-tie theorem.
This proves \eqref{eq:stress58r}.

\par\noindent\textbf{The affine constants in the projection.}\quad
Use tests depending only on $t$. With $a,b$ as in
Theorem~\ref{thm:generalhinge52}, the projection $\mu$ of
$\chi_X\,dG_{XX}$ satisfies
\[
 \int h''\,d\mu=-\int h(b-3a)\,dt-\int h'\chi_Y\,d\pi_Y
                  =-\int h''G_0\,dt .
\]
In the interior $\mu$ therefore has density $-G_0$ plus an
affine function. There are no endpoint atoms by
Proposition~\ref{prop:projection48}.

We check the constant and slope separately from any prior
almost-everywhere assertions. On almost every conditional
slice $v$, the measures on $r$ obtained by projecting
$G_{XX,v}$ restricted to $1-\delta<t<1$ and dividing by
$\delta$ converge weakly to the projection of
$\pi_{X,v}|_{t=1}$. At $0<t<\delta$ the corresponding limit
is the projection of $\xi_{X,v}$, where $\xi_X$ denotes
bidder $j$'s first lower-face measure.
Indeed in \eqref{eq:weak48} use the tests
\[
 \psi(r)(t-1+\delta)_+^2/(2\delta),\qquad
 \psi(r)(\delta-t)_+^2/(2\delta)
\]
for smooth $\psi$. Smooth approximation is legitimate
because $G_{XX,v}$ has an absolutely continuous first
projection. Terms containing the undifferentiated quadratic
factor are $O_v(\delta)$, and mixed matrix terms tend to
zero since $G_{XY,v}$ gives zero mass to each endpoint by
positive semidefiniteness. The first derivative terms give
the indicated limits, using also $\pi_X\{t=0\}=0$.
The projected masses are bounded by $\pi_{X,v}(D)$ by
Proposition~\ref{prop:projection48}, so continuous tests
follow by density and the bound is integrable over the
conditioning measure.

At $\pi_X$-almost every point of $t=1$, both utilities have
left first derivative one by Theorem~\ref{thm:noties48}.
At $\xi_X$-almost every point of $t=0$, both have right
first derivative zero. To prove the latter claim, take the
smooth feasible approximations of Theorem~\ref{thm:stress48}
with inward displacement of order $\delta$ in $t$ and
$\delta^2$ in $r$. For bidder $j$ use the averaged utility
without rescaling, subtracting the own origin value. For
bidder $i$ average the menus at the transformed rival reports,
smoothing also the remaining coordinates if desired.
The own slope multipliers no greater than one preserve
capacity. For this argument leave $v$ unchanged so that
each sampled $j$ menu retains its original rival $v$.
The conditional identities in $v$ apply to the resulting
smooth own tests for $j$ and the conditional cover suffices
for $i$. The revenue tends to the optimum by boundedness,
the edge identity and the density changes of the transformed
reports. Thus the nonnegative first-face term for $j$
tends to zero. Choose smooth inward offsets placing $q_t$
between $\delta/4$ and $\delta/2$ at $t=0$.
The same secant argument as above identifies its limit as
the integral of the right derivative against $\xi_X$.

At either limiting face and almost every point of the
corresponding limit measure, all supporting slopes in the
unit square consequently have the same first component in
both mechanisms. At fixed $v$ the absolute difference of
the chosen derivatives in the interior is bounded by the
maximum absolute difference over all pairs of supporting
slopes on that slice. This is upper semicontinuous on the
closed own square by compactness and the closed graph.
The just proved weak limits thus give zero limiting averages
of $|\chi_X|$ against the rescaled matrix strips, viewing
the measures also in $t$ where their supports approach
the respective faces. Integrate over $v$ by dominated
convergence. The density of $\mu$ must vanish at both
endpoints. Since $G_0$ does too, its affine correction
vanishes.
\end{proof}

\begin{corollary}[A bound on the hinge function]\label{cor:trace58r}
For any two optimal menus in the theorem and
almost every $s$,
\[
 |G_0(s)|\ \le\
      \int\big[\pi_{X,v}\{t>s\}-\alpha(v)s(1-s)\big]\,
                                  d\nu_j(v).
\]
Here $\nu_j$ is bidder $j$'s conditioning measure on $v$ in the dual, $\alpha=d\lambda/d\nu_j$, and $\pi_{X,v}$ is the conditional first price on the slice $v$. The bound can be restricted to slices $v$ for which the two
horizontal slopes differ somewhere on the vertical line
$t=s$. Here it suffices to retain slices where the maximum
absolute discrepancy of supporting first components, allowing
all $r$ and all supporting slopes of the two utilities, is
positive. More precisely one may multiply the integrand by
that maximum.
\end{corollary}
\begin{proof}
Use the projected density from the theorem and disintegrate
$G_{XX}$ first over $v$, then in $t$. The conditional density
in $t$ is the bracket by Proposition~\ref{prop:projection48}.
The maximum is measurable by the compact graph of permissible
slopes as a function of the two utilities in the uniform
topology and $s$.
\end{proof}
\subsection{Singleton competition and the shape of a premium}
\label{sec:low58}
\subsubsection{Premium menus at fixed first rival value on the low strip}
\label{sec:corner58}
Suppose a deterministic optimizer against lotteries exists.
Use any common positive singleton floor $m$.
At $(t,r)$ write $(P,B,C)$ for the menu, and at $(x,y)$
write $(p,D,S)$ for the opposite menu. Define
\[
 E_t=\{p<t\},\quad Q(t)=\operatorname*{ess\,sup}_{E_t}x,
 \qquad U(t)=\lim_{n\to\infty}
       \operatorname*{ess\,inf}_{E_t\cap\{x>Q(t)-1/n\}} y .
\]
Only $Q(t)>A$ will be used for $U$. Define
$F_{t,r}=\{S<t+r,\ S-p<r\}$, the reverse bundle set for $r<m$,
and $X(t,r),Y(t,r)$ to be the two coordinate essential suprema
on $F_{t,r}$, zero for null sets.

\begin{theorem}[Premium menus on the low strip]\label{thm:corner58}
For almost every fixed $t$, the premiums in $0<r<m$ form
an initial interval modulo null sets. If this interval has
positive length, $Q=Q(t)>A$ and $U=U(t)$.
The menu on the entire premium interval has the form
\[
 P=Q-s,\quad B=U-s,\quad C=Q+U-s,
 \qquad s=\min\{s_0(t),Q-X(t,r),U-Y(t,r)\}
\]
almost everywhere there. Here $s_0(t)>0$ is the premium
of a deterministic optimal reply to the pure first-item
constraint $E_t$, allowing all lotteries in that problem.
In particular $P-B$ is constant. For each $\eta>0$,
\[
   |E_t\cap\{|x-Q|<\eta,\ |y-U|<\eta\}|>0 .
\]
\end{theorem}
\begin{proof}
The initial interval and monotonicity of $s$ are
Theorem~\ref{thm:ord42}, now without any exceptional ties
by Corollary~\ref{cor:continuous48}. For a premium $s=C-P-B$
on the interval, Theorem~\ref{thm:reciprocity33} gives
$P+s=Q>A$. Put $u=B+s$. Feasibility implies
$y\ge x+B-P$ almost everywhere on $E_t$ with $x>P$.
Indeed the opposing buyer with first option profitable
cannot take the second singleton, so the forward buyer
with first option profitable must prefer the second singleton.
Consequently $U\ge u$.

We prove the reverse inequality by making an additional
offer near the corner. The old utility is
$\max\{(y-B)_+,x+g(y)\}$ where $g(y)=-P+(y-u)_+$.
Choose $0<e<\min(s,Q-A)$ and add to $g$ the tent
$\delta T(y)=\delta(e-|y-u|)_+$ for $0<\delta<1/2$.
The slopes of the modified $g$ are $0,\delta,1-\delta,1$
in order, restricted to the square. Convexity, monotonicity,
normalization and marginal bounds are preserved.
A new first award requires $|y-u|<e$, $Q-2e<x\le Q$.
The buyer previously got the second good there since $y>B$.
A new second award requires an old first purchase.
Thus no reverse bundle can interfere. A reverse second
singleton is excluded by $r<m$. The only remaining
obstruction is $E_t$ in the displayed neighborhood.

If the obstruction were absent up to area zero, the
revenue derivative in $\delta$ would be at least
\[
     \int_0^1 (3k(y)-2)T(y)\,dy>0,
       \qquad k(y)=P+\min(s,(y-B)_+).
\]
In fact the right edge gains $T$, including on any
ties at $k=1$, the area term subtracts $3(1-k)T$ and
the top edge cannot lose. Bounded convergence applies.
Use rational tests on measurable sets and the simultaneous
repair. This proves positive-area contact at $(Q,u)$
and $U=u$, including when $Q=1$ or $u=1$.

For a regular $t$ with a positive premium interval,
let $s_0$ be the essential limit of $s$ as $r\downarrow0$.
This exists by monotonicity and is positive. By the trace
of Theorem~\ref{thm:dilate48} and continuity of menu revenue,
$(Q-s_0,U-s_0,Q+U-s_0)$ attains the pure optimum.
It is feasible there since each approaching menu is and
the allocation limits hold off ties. At any later premium
slice we must have $s\le s_0$ and $s\le Q-X,U-Y$ by
the exclusion rectangle on $F_{t,r}$. Conversely decreasing
the limiting premium from $s_0$ to any nonnegative value
amounts to adding the same fee to every nonempty option.
This keeps first awards out of $E_t$ by only removing
purchases, and excludes all awards on $F_{t,r}$ when
$s\le Q-X,U-Y$. These are the full reverse constraints
up to null sets. Revenue strictly decreases in the fee,
since the derivative at fee $a$ equals
$1-3(Q-s_0+a)(U-s_0+a)$ and the initial product is at
least $1/3$. This proves the maximum feasible premium
formula.
\end{proof}
\subsubsection{A violation on the low strip requires an atom in the opposite price}
\label{sec:atomstrip58}
Keep the notation of Theorem~\ref{thm:corner58}.
Let $V(t)$ denote optimal conditional revenue when the only
constraint beyond the usual bounds is that the first award
must vanish almost everywhere on $E_t$. This is the pure
value called $U_X(t)$ earlier, distinct from the height $U(t)$.
Write $A=2/3$. On a premium menu the two thresholds at which
the bundle starts are called $Q=P+s$ and $U=B+s$.
The difference $U-Q=B-P$ locates the line where the two
singletons exchange rank.

\begin{theorem}[An atom required by a premium]\label{thm:atomstrip58}
Fix either bidder and either physical order. Let
$\beta>-1/6$ and $0<d\le1$.
If a positive area on $t<d,\ 0<r<m$ has a premium
with $B-P\ge\beta$, there exists $a\in(0,d)$ such that
\[
            V(a)>V(a+),\qquad |\{(x,y):p(x,y)=a\}|>0.
\]
At this transition a pure menu approached from the right
has a strictly positive premium, $Q=Q(a+)>A$ and
$U-Q\ge\beta$. If $Q>Q(a)$, the atom has positive area
in every neighborhood of $(Q,U)$.

Consequently, absence of opposite singleton atoms below $d$
implies $B-P\le-1/6$ almost everywhere on premium slices
in the indicated strip. It also implies $P\ge A$ throughout
that strip up to a null set, including the discounted slices.
No assumption about bundle dominance or the prices on the
rest of the square is made.
\end{theorem}
\begin{proof}
For every $t\in(0,1]$ choose one pure optimal deterministic
menu as in Corollary~\ref{cor:dilate48}. In particular it is
empty in the utility sense on the projection of the closed
support satisfying $S=p<t$. At regular $t$ admitting a
positive length of low-strip premiums choose the limiting
menu in Theorem~\ref{thm:corner58}, which has the same support
property by the proof of Corollary~\ref{cor:dilate48}.
Only sequences of these choices are used, so no joint
measurability of the choices is needed.
The pure-menu comparisons in Section~\ref{sec:purestrip}
hold for each such fixed problem. In particular any premium
has $Q(t)=P+s>A$. Its contact at $(Q(t),B+s)$ follows from
the tent argument of Theorem~\ref{thm:corner58} with no
second constraint.

Consider the set of $t<d$ where these choices have a premium
and $B-P\ge\beta$. It is nonempty by hypothesis.
Its premiums are bounded below by some $\gamma>0$. Indeed
along a sequence $s\to0$ the comparison with separate prices
$Q(t),1/2$ forces $B\to1/2$ by the premium revenue formula
in Section~\ref{sec:purestrip}, whereas
$\liminf P\ge A$. This contradicts the choice of $\beta$.
The infimum $a$ of the set is at least $m$ and less than $d$.

The function $Q(t)$ is nondecreasing and left continuous since
the sets $E_t$ increase to $E_a$ as $t\uparrow a$.
In fact $a$ does not belong to the set. If it did, its
premium would have $Q(a)>A$. The chosen pure menus on a
sequence $t_n\uparrow a$ have a cluster limit maximizing at
$a$, since the constraints increase to those at $a$ and
the gradients converge almost everywhere under uniform
convergence of the utilities. This also proves left continuity
of $V$. The premium chosen at $a$ cannot be in the tie of
Theorem~\ref{thm:reply37}, since $B+s=Q(a)+B-P>1/2$
and $P+s>A$ in this physical order. The limit must therefore
be the chosen menu at $a$. In particular along the subsequence
the menus eventually have premiums. For large $n$,
$Q(t_n)>P(a)$, and the contact of the earlier premium
belongs to the closure in positive area of $E_a$.
First-item exclusion for the later premium then forces
\[
             B(t_n)-P(t_n)\ \ge\ B(a)-P(a).
\]
Indeed at $x>P(a)$ the later prohibition demands
$y\ge x+B(a)-P(a)$ almost everywhere on $E_a$.
This contradicts the infimum.

Take now $t_n\downarrow a$ in the set, and pass to a
subsequence with prices converging to $(P,B,C)$.
The limit has premium $s\ge\gamma$ and
\[
 Q=Q(a+)=P+s,\qquad U=B+s,\qquad U-Q\ge\beta .
\]
Here $Q>A$, since otherwise the separate comparison at
$Q,1/2$ would strictly beat this limit by the premium
formula. Its revenue is $V(a+)$ and it is feasible for $E_a$.
By the support property the limit vanishes on the projection
of all closed support points with $S=p\le a$. Thus all these
points satisfy $x\le P$, $y\le B$.

\par\noindent\textbf{A joint change near the transition.}\quad
The following observation will be used twice. Suppose a
fixed normalized menu $f$ is feasible for $E_a$, vanishes on
$[0,P]\times[0,B]$ and has revenue above $V(a+)$. Charge
a sufficiently small positive additional entry fee to $f$,
obtaining $f'$ still of strictly higher revenue. The new
menu assigns nothing on an open neighborhood of the indicated
rectangle, relative to the square. There are $\eta>0$ and
$h_0>0$ such that at $a<t<a+h_0$, $0<r<\eta<m$ every
reverse bundle sale, up to null sets, has $(x,y)$ in that
neighborhood. Otherwise compactness of the closed support
would give a limit point outside the neighborhood with
$S-p\le0$ and $S\le a$, impossible since $S\ge p$.

Offer $f'$ on $a<t<a+h$, $0<r<\eta$, with $0<h<h_0$.
At the same time charge the reverse buyer an additional
entry fee $h$ on
\[
       \{a\le p<a+h\}\cap\{\text{the first award of }f'
                                      \text{ is positive}\}.
\]
This fee only removes purchases. A possible retained reverse
first singleton must have had $p<a$ at a conflicting profile,
which is excluded by feasibility for $E_a$. A retained bundle
is harmless by the neighborhood property, and $r<m$ excludes
the second singleton. These changes involve only measurable
sets and are followed by simultaneous repair. Originally
the responding revenue was at most $V(t)\le V(a+)$ almost
everywhere there, since on $r<m$ the reverse buyer obtains the
first good whenever $p<t$ off ties. The integrated gain is
therefore at least a fixed positive constant times $h$.
The cost of the fee is at most $5h$ per changed reverse menu
by the utility formula. Hence $V(a)>V(a+)$ and an atom at
$p=a$ of positive area is necessary where $f$ awards the
first good. We used continuity from above of area and the
fact that the fee to $f$ can only remove awards.

\par\noindent\textbf{A jump in the largest threshold.}\quad
If $Q(a)<Q$, use the upper-branch tent at $(Q,U)$ from
Theorem~\ref{thm:corner58}, applied to the limiting menu.
Choose its radius $e$ smaller than $s$, $Q-A$ and
$(Q-Q(a))/2$. It raises revenue, adds first awards only at
$|y-U|<e$, $Q-2e<x\le Q$, and remains empty on the rectangle
since the support of the tent lies above $B$. It is feasible
for $E_a$. On $\{p=a\}$ the limiting menu assigned no first
good almost everywhere, since each approaching menu did not.
The observation therefore forces positive area of this atom
inside the stated neighborhood for arbitrarily small $e$.

\par\noindent\textbf{No jump in the largest threshold.}\quad
Suppose $Q(a)=Q$. On $E_a$ almost everywhere the limiting
menu prohibits first awards, so for $x>P$ one has
$y\ge x+U-Q$. In particular points of $E_a$ with first values
approaching $Q$ have limiting lower height at least $U>1/2$.
The earlier choice at $a$ cannot be premium, for then its
contact at first value $Q$ forces its price difference at
least $U-Q$, contradicting $a$ not belonging to the set.
It cannot be separate either. Its prices would be $Q,1/2$,
and the gap test of Theorem~\ref{thm:gap37} requires contacts
at heights approaching $1/2$. That test applies to this
fixed pure problem because its proof uses just the first
prohibition $E_a$ and unrestricted availability of the
second item.

The chosen pure menu at $a$ thus has strict discount and
prices $(Q,b,c)$. Since $c-b<Q$, the pressure approaching
$Q$ forces $c\ge Q+U$, or else the menu would give the
bundle there. Hence $b>U$. This menu vanishes on the
rectangle and its revenue is strictly above $V(a+)$,
since otherwise the limiting premium would also maximize
for $E_a$, impossible by the tie classification.
Apply the joint change with this earlier menu.

Finally on discounted low slices $P\ge A$ by
Theorem~\ref{thm:reciprocity33}. For a premium $P<A$
implies $B>1/2$ by $PB\ge1/3$, and hence $B-P>-1/6$.
Take a countable sequence of $\beta$ decreasing to $-1/6$
to conclude.
\end{proof}

\subsubsection{How much of the atom is needed at the corner?}
\label{sec:tents58}
Consider any $0<a<\sqrt{2/3}$ with $Q(a)<Q(a+)=Q$.
Suppose a sequence of pure optimal menus at $t_n\downarrow a$,
$t_n>a$, tends to prices $(P,B,C)$ with $s=C-P-B>0$
and $P+s=Q>A$. Write $U=B+s$. These assumptions do not
require the lower bound on the difference of prices in
Theorem~\ref{thm:atomstrip58}. Let
\[
 w=\min(m,\sqrt{2/3}-a),\qquad
 Z(v)=|\{z:g_v(z)=0\}|,\qquad J(k,l)=2(k+l)-1-3kl ,
\]
where $g_v$ is the opposite bidder's normalized utility at
rival report $v=(x,y)$. Define $W(v)=3Z(v)-1$ on
$\{p=a\}$. In particular $0\le W(v)\le 3a-1$ there
almost everywhere since the first price is $a$.

\begin{theorem}[The atom at the corner]\label{thm:tents58}
For $0<e<\min(s,Q-Q(a))$,
\[
 w\int_0^e J(Q-z,U-z)\,dz
 \ \le\
 \int_{\{p=a,\ Q-e<x<Q,\ y>U-e\}} W(v)\,dv.
\]
Thus $wJ(Q,U)\le(3a-1)(1-U)$. Moreover, writing
$D_e=[Q-2e,Q]\times[U-e,U+e]$ intersected with the report
square, we have
\[
 \liminf_{e\downarrow0} e^{-2}
 \int_{\{p=a\}\cap D_e}W(v)\,dv
          \ \ge\ \tfrac14 w(3Q-2)>0 .
\]
In particular the singleton atom cannot approach the
corner through a set of vanishing relative area.
\end{theorem}
\begin{proof}
The limiting menu is feasible for $E_a$ and makes no
first awards almost everywhere on $\{p=a\}$, by almost
everywhere convergence of gradients. Write $R$ for its
revenue, necessarily $V(a+)$. If a menu of revenue $R'$
is feasible for $E_a$ and $G$ is its first sale region,
then
\[
                 w(R'-R)\le\int_{\{p=a\}\cap G}W(v)\,dv .
\]
Indeed take any $0<w'<w$, substitute the menu on
$a<t<a+h,\ 0<r<w'$, and charge the opposite entry fee $h$
on $\{a\le p<a+h\}\cap G$. As in the preceding theorem
the old revenue on these slices is at most $R$.
Only a first singleton could interfere for small $h$.
The fee loss divided by $h$ is bounded by five and on
$\{p=a\}$ tends to at most $W$. In fact the loss
derivative is the length of the two active upper edges
minus three times active area and is at most
$2-3(1-Z)=W$, including inactive price-one options.
Use bounded convergence and then $w'\uparrow w$.

Apply this comparison to a reduction of $C$ by $e$ with
the other prices fixed. The gain is the stated integral by
the premium derivative. All new first buyers previously got
the second singleton and have $Q-e<x<Q$ and $y>U-e$.
The lower endpoint is above $Q(a)$, so there is no conflict
on $E_a$. This proves the first bound and taking $e\downarrow0$
proves the second.

Finally apply the same comparison for small $e$ to the
tent from Theorem~\ref{thm:corner58} with $\delta=1/2$.
Writing $T(y)=P+\min(s,(y-B)_+)$ and $H(y)=(e-|y-U|)_+$,
the gain is at least
\[
 \int_0^1 \left[\tfrac12(3T(y)-2)H(y)
                       -\tfrac38 H(y)^2\right]dy .
\]
Indeed the right edge gains $H/2$, the area change is
$(1-T)H/2+H^2/8$ at fixed $y$ and the top edge cannot lose.
On the support of $H$ we have $T\ge Q-e$ and $H\le e$.
For small $e$, $\int H\ge e^2/2$, even when $U=1$.
This proves the asserted lower bound,
since all new first buyers lie
in $D_e$ up to null boundaries and $Q-2e>Q(a)$.
\end{proof}
\subsubsection{A measure on the binding first-item constraints}
\label{sec:pressure58}
Consider one conditional buyer. The first good is forbidden on
a measurable set $E\subset D$ and the second is free of rival
demand. No monotonicity of $E$ is required. Write a feasible
canonical deterministic utility as
\[
 f(x,y)=\max\{b(y),x+a(y)\},\qquad
 b(y)=(y-B)_+,\qquad a(y)=-P+(y-\ell)_+ .
\]
Here $0<P\le1$, $0<B<1$, $0<\ell=C-P\le1$, and
$T=b-a$ takes values in $(0,1]$ with $k=T(1)=C-B$.
The compact set of contacts is
\[
 S=\{y:(T(y),y)\in\operatorname{supp}(\mathbf1_E\,dx\,dy)\}.
\]

\begin{theorem}[Binding first-item constraints]\label{thm:pressure58}
If $f$ maximizes revenue against all lotteries, there is a
nonnegative measure $\lambda$ on $S$ of mass
$L_0=1-k+\int_0^1(3T-2)\,dy$. Define the signed measures
\[
 \alpha=(3T-2)\,dy+(1-k)\delta_1-\lambda,\qquad
 \beta=-3T\,dy+k\delta_1+\lambda.
\]
Then the functions
\[
 A_0(v)=\int (y-v)_+\,d\alpha(y),\qquad
 B_0(v)=\int (y-v)_+\,d\beta(y)
\]
on $[0,1]$ have global maxima at $\ell,B$, respectively.
Conversely these conditions suffice for optimality against all
lotteries when $B,\ell\le A$ and $\mathbf1_{D\setminus E}$ has a
version nondecreasing in $y$ for almost every $x$.
\end{theorem}
\begin{proof}
Take increments
\[
 d_a(y)=c+\int(y-v)_+\,d\nu_a(v)-(y-\ell)_+,\qquad
 d_b(y)=\int(y-v)_+\,d\nu_b(v)-b(y)
\]
with arbitrary probability measures $\nu_a,\nu_b$ on $[0,1]$
and $c\in\mathbb R$. Perturb $a,b$ by $\epsilon d_a,\epsilon d_b$
for sufficiently small positive $\epsilon$. Convexity, the slope
bounds and normalization hold. Since $x\le T(y)$ on the support
of the forbidden area, strict negativity of $d_a-d_b$ on $S$
preserves first-item feasibility by compactness. The edge formula
for any such pair of branches with positive threshold is
\[
 b(1)-2\int b+\int_0^1\big[(1-T)_+-\tfrac32(1-T)_+^2\big]dy
                  +\tfrac12(1-T(1))_+^2 .
\]
At $T=1$ clipping can only increase the directional derivative
relative to the unclipped formula. The latter derivative is
\[
 J=\int d_a\,d[(3T-2)dy+(1-k)\delta_1]
        +\int d_b\,d[-3T\,dy+k\delta_1].
\]
Thus $J\le0$ when $d_a-d_b\le0$ on $S$, by first subtracting
a positive constant from $c$ and then letting it tend to zero.
Negative constant increments alone give $L_0\ge0$. If $S$ is
empty, $L_0=0$ and $J\le0$ always. Otherwise translating $c$
gives $J\le L_0\max_S(d_a-d_b)$.

There is one measure $\lambda$ of the stated mass giving
$J\le\int(d_a-d_b)d\lambda$ simultaneously for all increments.
Indeed if no such measure exists, compactness of measures of
fixed mass on $S$ in the weak topology yields a finite list of
incompatible tests. The compact convex set of their vectors
of residuals $J-\int(d_a-d_b)d\lambda$ would be disjoint from
the nonpositive orthant. Strict separation gives nonnegative
weights summing to one whose average test fails for every
measure. This average is again an allowed increment, contradicting
the maximum bound. The integrals against $\alpha,\beta$ separate,
and $\alpha$ has mass zero. Taking point masses in the increments
proves the two maximum conditions.

For sufficiency, by Theorem~\ref{thm:quantile52} a maximizing
competitor gives the first item deterministically almost everywhere
and the second for sure above $A$. Thus its utility has the same
two-branch form with $b'(y)=f'(0,y)$ and $a'(y)=f'(1,y)-1$.
This follows on almost all horizontal slices by convexity and
then everywhere by continuity. Both branches are convex with
slopes in $[0,1]$, so their differences from $a,b$ are increments
of the displayed kind by integrating the right derivatives,
completing each slope distribution to mass one at $1$.
The new threshold $T'=b'-a'$ takes values in $[0,1]$ and
satisfies $T'\ge T$ on $S$ by feasibility and continuity.
The maximum conditions imply $J\le\int(T-T')\,d\lambda\le0$.
Both thresholds are constant on $[A,1]$. Hence the exact
revenue change is $J-\tfrac32\int_0^A(T'-T)^2\,dy$ by
cancellation at the top, as desired.
\end{proof}

\begin{corollary}[Masses of the constraint measure]\label{cor:budget58}
There is no atom of $\lambda$ at $B$, and
\[
 L_-=\lambda([0,B])=3\int_0^B T-1,\qquad
 L_+=\lambda([B,1])=3\int_B^1 T-k.
\]
If $L_->0$, let $v_-<B$ solve $3\int_0^{v_-}T=1$.
If $L_+>0$, let $v_+>B$ solve $3\int_{v_+}^1 T=k$.
For the respective positive masses,
\[
 \min S\le\frac3{L_-}\int_{v_-}^B yT(y)\,dy,\qquad
 \max S\ge\frac3{L_+}\int_B^{v_+} yT(y)\,dy .
\]
Also $\ell\in S$ whenever $T(\ell)>A$ and $\ell<1$.
\end{corollary}
\begin{proof}
An interior maximum of $B_0$ cannot have an upward derivative
jump, so $\lambda\{B\}=0$. Now $B_0'(B)=0$ gives the masses.
Integrating the second derivative of $B_0(B)-B_0(v)$ on either
side of $B$ gives
\[
 \int_{[0,B]}(y-v)_+\,d\lambda\le3\int_v^B(y-v)T(y)\,dy
              \quad(0\le v<B),
\]
and the reflected bound with $(v-y)_+$ on $[B,1]$ for $v>B$.
At the indicated $v_\pm$, replacing the positive parts on the
left by the signed differences gives the assertions by averaging.
Finally $A_0$ would be strictly convex near an interior $\ell$
with $T(\ell)>A$ and $\ell\notin S$, an impossibility.
\end{proof}

\subsubsection{An asymmetric price bound by pairing two first-item constraints}
\label{sec:jump58}
Assume a deterministic optimizer among lotteries with no
price or symmetry assumptions. Use the pure strip and $E_t$ of
Section~\ref{sec:purestrip} in any physical order.
The tests in Theorem~\ref{thm:pressure58} apply almost
everywhere on this strip. Indeed use rational finite hinge
mixtures, constants and step lengths. A strict contact inequality
persists under uniform approximation, as does a strict gain
in $J$. Feasibility is tested by section integration and the
simultaneous repair applies.

\begin{theorem}[A first-price bound if $M>37/72$]\label{thm:jump58}
Suppose $M>37/72$. In every physical order, $q_i(t)\le A$
whenever $0<t\le16/25$ and
\[
                  \max\{1/(3t),M\}-t\ge1/2-M.
\]
Consequently the first price equals $A$ almost everywhere
on this part of the pure strip. At almost every rival report
with $x>A$ the reverse first price is at least
\[
 \min\bigg\{\frac{16}{25},
   \max\bigg\{2M-\frac12,\
    \frac{M-1/2+\sqrt{(M-1/2)^2+4/3}}{2}\bigg\}\bigg\}.
\]
This is at least $1/\sqrt3$ and equals $16/25$ for
$M\ge57/100$.
\end{theorem}
\begin{proof}
Put $m'=\min(M,7/12)$ and $d=1/2-m'\ge-1/12$.
Under the hypothesis on $t$ we also have
$\max\{1/(3t),m'\}-t\ge d$, since $t\le16/25$.
In particular $t<m'+1/12$. This follows immediately if
$t\le2m'-1/2$, using $m'\le7/12$ and $t\le16/25$.
Otherwise $1/(3t)\ge t+1/2-m'$, which fails for
$t\ge m'+1/12$ since $m'>1/2$ and $(7/12)^2>1/3$.

First note a constraint on any discounted pure menu
$(P,B,C)$ with $P\ge A$ and $B\le A$, writing $\ell=C-P$.
One necessarily has
\[
                       \ell-P<-1/12 .
\]
Indeed separate prices $(P,1/2)$ are feasible as $P\ge q_i(t)$.
If $\ell\ge P-1/12$ then $v=P-A\in[0,1/12]$ and
$z=P+A-C\in[0,1/12-v]$. Raising $B$ to $A$ at fixed $C$
weakly increases conditional revenue since $F_B=(2-3B)(C-B)$.
This is just a numerical comparison, requiring no feasibility
of the higher second price. The excess over the feasible
separate revenue is bounded by
\[
 F(P,A,C)-P(1-P)-1/4
         =3vz^2/2-z^3/2+z/3-1/36<0.
\]
Indeed the polynomial is increasing in $z$ on this interval and
at $z=1/12-v$ equals $2v^3-3v^2/8-5v/16-1/3456<0$.
This proves the constraint.

Take a regular $(t,r)$ satisfying the hypotheses with
$t<16/25$. Write $g$ for bidder $i$'s menu and $f$ for
the other bidder's menu at the same report, in the same physical
order. Let $E_g,E_f$ be their respective first prohibitions.
By Theorem~\ref{thm:localtilt33}, both sets lie in $y\ge M$
up to null sets. Suppose $q_i(t)>A$. We claim there is a
positive area of $E_g$ where $x>t$ and $y-x<d$.
For a strictly discounted $g$ the formula $C=H$ in
Section~\ref{sec:purestrip} gives contact at $(P,\ell)$
with $P=q_i(t)>A$. The preceding bound proves the claim.
For separate prices use Theorem~\ref{thm:gap37} at
$(P,1/2)$. For a premium use Theorem~\ref{thm:three37}
and Lemma~\ref{lem:cubic33} to find $x>P>16/25$ with
$y-x$ arbitrarily close to $B-P\le17/32-16/25<-1/12$.

Since $q_i(t)>A$, some positive area of $E_g$ has $x>A$
and $y\ge M$, in both monopoly demand sets. Hence $t>M$
by the common threshold. Every point of either pressure set
with $x>t$ now lies in both monopoly demand sets, up to null
sets. At almost every such point the first price is less
than $t$ and the second at least $\max\{1/(3t),M\}$.
Combine the positive area just found with points of $E_f$
having first coordinate greater than $t$. As in
Theorem~\ref{thm:lowhigh42}, the buyer in the former set
must take the first item, since its singleton beats empty
and the second singleton strictly. The other buyer must
therefore take the second singleton. Fubini gives
\[
              y-x\ge d\quad\text{a.e.\ on } E_f\cap\{x>t\}.
\]
Thus the same positive-area test in the other direction
precludes $q_j(t)>A$. Hence $f$ is discounted with prices
$(A,b,c)$, $b\le A$.

In fact $l=c-A<m'$. Otherwise its threshold $T_f$ equals $A$
up to $l\ge m'$, so $L_->0$ and $v_-=1/2$ in
Corollary~\ref{cor:budget58}. The $T_f$-weighted mean of
$[1/2,b]$ is at most the midpoint by monotonicity and is
strictly below $7/12$. Indeed equality would require
$b=A$ and $l=A$, excluded by $l-A<-1/12$.
Thus $f$ has a contact at some $y<7/12$ with
\[
 x=T_f(y)\ge A-(y-l)_+>m'+1/12>t.
\]
Here the strict inequality also holds for $y\le l$ since
$l<A-1/12$ and $m'\le l$. But then $y-x<1/2-m'=d$,
contradicting the support restriction just proved.

Mix the two bidder relabelings equally. The second item is
free, and on $y<M$ so is the first. If $g$ is premium and
$P\ne A$, add $\delta(y-7/20)$ to the half sum plane pairing
the cheaper first singleton with the other empty option, for
small $\delta>0$. Below $7/20$ this is safe. Above it
the only possible new winner is that plane, needing half
the first good. For $P<A$ it requires $x>P-2\delta>t$ and
$y-x\le B-P+2\delta<d$. For $P>A$ it requires $x>A-2\delta>t$
and $y<B+2\delta$, whence $y-x<B-A+4\delta<d$.
Thus $E_f$ is absent. The strict cell of that plane has
positive area between the first prices, each vertical section
extending from zero to height at most $A$. The revenue
derivative is positive since the section means are at most
$1/3<7/20$. Neither upper edge loses, by the empty tie at
first price one if necessary. This rules out $P\ne A$ for
a premium. With $P=A$ we have $1/2\le B\le19/36$ by
Theorem~\ref{thm:three37}. If $B>1/2$ then $L_->0$ for $g$
and Corollary~\ref{cor:budget58} gives a contact at height
at most $(1/2+B)/2\le37/72<M$. Thus $B=1/2$.

Finally group all planes giving the first item with certainty.
Their maximum in sum units is
\[
         2x-A-P+(y-l)_++(y-\ell)_+,\qquad \ell=C-P.
\]
Choose $\max(1/2,l)<w<m'$ and add to this branch alone
$\delta H(y)=\delta(w-\max(y,l))_+$ for $0<\delta<1$.
The slope drop at $l$ is absorbed by the unit upward jump
there. The altered branch is convex and its slopes lie in
$[0,2]$ in each coordinate. The maximum with the remaining
branches divided by two is normalized, with new first awards
possible only at $y<M$. On the support of the change the
threshold for the altered branch before perturbation is
$T=\max(T_f,T_g)$. The right edge gains $H/2$ per unit
change, including any ties at $T=1$. The top is unchanged.
Thus the revenue derivative equals
\[
                 \frac12\int_0^w(3T(y)-2)H(y)\,dy.
\]
For discounted $g$ we have $P=q_i(t)>A$ and $T_g=P$ below
$w$, since contact at $(P,\ell)$ requires $\ell\ge M$
for a strict discount. For separate prices $T_g=P$ everywhere.
For premium $g$ the threshold is $A+\min(s,(y-1/2)_+)$
with $s>0$. The derivative is strictly positive in all cases.

All paired improvements can be applied on measurable sets
of regular slices using rational parameters and the usual
repair. They contradict optimality whenever $q_i(t)>A$
on positive length. Monotonicity and left continuity give
the pointwise assertion, and inverting the inequality on
$t$ gives the final price bound.
\end{proof}

\subsubsection{The full open range above one half}
\label{sec:small58}
\begin{theorem}[A first-price bound if $M>1/2$]\label{thm:small58}
If $M>1/2$, then $q_i(1/\sqrt3)\le A$ in all four physical
orders. Equivalently the opposite first singleton price at
$x>A$ is at least $1/\sqrt3$ almost everywhere.
\end{theorem}
\begin{proof}
Assume the contrary and take regular pure pairs $g,f$ as in
Theorem~\ref{thm:jump58} with $t<1/\sqrt3$ and $q_i(t)>A$.
By Theorem~\ref{thm:lowhigh42}, $g$ has premium prices
$(A,B,Q+B)$, $Q=A+s$, $1/2\le B\le1/2+s^2/4$, and $f$
has discounted prices $(A,b,c)$ with $1/2\le b\le A$.
The set $E_f$ is absent on $x>t,\ y<x$. Put $l=c-A$.
Then $l\le1/2$. Otherwise $L_->0$ for $f$ with $v_-=1/2$,
and Corollary~\ref{cor:budget58} gives contact at $y\le7/12$
and $x\ge A-(y-l)_+>7/12$, impossible.

\par\noindent\textbf{Excluding large premiums.}\quad
We first prove $s<9/100$ by the same fixed score field as
Theorem~\ref{thm:lowhigh42}. For almost every opposing report
$(v,w)$ with $v>1/\sqrt3$ and $w<v$, the forward menu must
avoid first awards throughout $E_g$ up to null sets. Indeed
the reverse first price there is below $t$ and the second
above $1/(3t)>t$, forcing a reverse first award. Write $T'$
for the resulting forward threshold. By
Theorem~\ref{thm:three37} and the definition of $Q$, the
set $E_g$ has contacts with $x\to Q$ and $y\ge B+s-o(1)$.
There is also contact at $(Q,U)$ for $U=B+s$ by
Corollary~\ref{cor:budget58}, since $T_g(U)=Q>A$ and
$U\le19/36+1/3<1$. Thus $T'(U)\ge Q$.

If the new menu is discounted then $T'$ is nonincreasing,
hence at least $Q$ up to $U$. If premium with first price
$P'<A$, the contact forces its second price $B'$ to satisfy
$B'-P'\le U-Q=B-A$. As $B'>1/2$ by the product bound,
$P'\ge A-s^2/4$. Every premium threshold is nondecreasing
and every deterministic threshold is $1$-Lipschitz.
It follows that a first award is impossible whenever
\[
 x<Q,\quad x+y<7/6+2s,\qquad
 \bigl(x<A-s^2/4\ \text{or}\ x-y<1/6-s^2/4\bigr).
\]
Indeed for $y>U$ use $Q+U\ge7/6+2s$ and for $y\le U$
use $Q-U=A-B\ge1/6-s^2/4$.

Use the zero-based cell indices $i,j,k,l'$ for $x,y,v,w$.
Take $k\ge21$, $l'<k$. For $9/100\le s\le1/9$ set
$(z,e)=(81,100)$, and for $1/9\le s\le1/3$ set
$(z,e)=(100,900)$. The first $h/900$ fraction of the $x$
interval is excluded for
\[
 h=\max\{0,\min(900,21600+36z-900i,
   37800+72z-900(i+j+1),900\max(24,j+6)-e-900i)\}.
\]
Here $s\ge z/900$ and $36s^2/4\le e/900$.
Using the endpoints $a,b',c',d'$ in units $1/(2D)$ from
Theorem~\ref{thm:lowhigh42}, Jensen's inequality and the
same trapezoid argument bound the saving below by
\[
 \frac{\sum h[1800a+h(b'-a)-900(c'_++d'_+)]_+}
      {4\cdot900^2DN^4}.
\]
Summing only over $i<28$, the two respective numerators are
$602844038307003840$ and $674760820632840000$,
replayed by \prog{code/research/check58.py} with the path of
\prog{code/upper/} as argument. Both savings exceed $0.001056$,
contradicting the feasible revenue $0.876908$ since the score
bound is below $0.877964$.

\par\noindent\textbf{Three tests on the paired menu.}\quad
Thus $B\le B_* =1/2+81/40000$. Mix the bidder relabelings
equally. The common no-sale area of $f,g$ must be at least
$1/3$, by applying the entry fee of Section~\ref{sec:purestrip}
to the mixture. Both upper edges have positive utility.
Writing $b_0=\min(b,B)$ gives
$A b_0-(b_0-l)^2/2\ge1/3$, since $b_0\ge1/2\ge l$.
Consequently
\[
   T_f(B)=A-(b_0-l)\ge A-\sqrt{4(B_*-1/2)/3}>3/5.
\]
As before the second good is free, and below $y=M$ so is
the first.

If $l<49/100$, add $\delta(y-M)$ to the half sum plane
pairing the bundle of $f$ with empty in $g$. Any new winner
above $M$ needs just half the first good. It requires
$y\le B+2\delta$ and $x\ge T_f(y)-2\delta$ by comparison
with the unchanged planes pairing the same bundle with
the second singleton and pairing empty or the second singleton
with empty. Hence $x>t$ and $y<x$ for small $\delta$, so
$E_f$ is absent. Below $M$ the change is safe. The strict
cell has heights $l<y<B$ with widths
$\min(y-l,b-l)$, since $g$ is empty at $x<A,y<B$.
Its mean height is at most $(l+2B)/3<1/2$, by comparison
with the density proportional to $y-l$. Neither upper edge
loses. The derivative is therefore strictly positive.

Suppose now $49/100\le l\le1/2$. If $b<B$, lower the
paired second singleton of $f$ and empty of $g$ by a
small constant. The strict cell has positive area with
$b<y<B$ and $x<T_f(y)\le A$. Any replacement giving the
first good must have $x\ge T_f(y)-2\delta$ for a reduction
$\delta$, by comparison with the previous paired plane.
It cannot give more than half because the unchanged plane
pairing the bundle of $f$ with empty in $g$ beats every
full first award there whenever the bundle is the best
first award in $f$, as holds for $y>b$. Thus absence of
$E_f$ suffices. The upper edges do not lose, a strict gain.

For $b>B$, instead change the plane pairing empty in $f$
and the second singleton of $g$ by $\delta(y-z_0)$, with
\[
            z_0<\min(c-t,c/2).
\]
Where the change is positive only a zero first allocation
can be new. Where negative the strict cell has $B<y<b$,
$x<c-y\le A$. An unchanged pairing of the best first award
in $f$ with the second singleton in $g$ beats every full
first award there since $g$ strictly chooses that singleton.
A new half award requires $x\ge c-y-2\delta>t$ and $x>y$
for small $\delta$, so again $E_f$ is absent. Its strict
cell has mean height
\[
 \mu=\frac{B+b}{2}-\frac{(b-B)^2}{12(c-(B+b)/2)} .
\]
It suffices to have $\mu<\min(c-t,c/2)$, choosing $z_0$
strictly between, since neither upper edge loses.
For the remaining estimates take $l\ge1/2-2(B_*-1/2)$.
The mean is largest at $b=A,B=B_*,c=A+1/2$, by restricting
the interval at the lower end, extending it at the upper end
and increasing the intercept of the decreasing density.
Substitution yields $\mu<581/1000$ whereas
$\min(c-t,c/2)>581/1000$ using $t<1/\sqrt3$.

If $b=B$, the lower pressure mass of $f$ vanishes because
$T_f(y)>3/5$ for $y\le B$ and $E_f$ is absent there near
the threshold. Thus $0=2B-1-3(B-l)^2/2$. For $B>1/2$
this forces $1/2-l>2(B-1/2)$ since $B-l<4/9$.
The first paired test then again applies, since its mean
bound $(l+2B)/3$ is strictly below $1/2$.
In fact that test covers the entire omitted range
$49/100\le l<1/2-2(B_*-1/2)$ for all $b$.

Finally when $B=1/2$, the last full first-allocation
perturbation in Theorem~\ref{thm:jump58} applies directly
since $l\le1/2<M$ and $s>0$. The changes are normalized
and have valid slopes for small positive parameters.
Countable rational tests and the same repair finish the proof.
\end{proof}
\subsection{The reserve and the lowest bundle price}
\label{sec:bundle58}
\subsubsection{A positive strip and exact contact without price dominance}
\label{sec:strip58}
Assume an unrestricted optimum has a deterministic representative
with discounted prices. There is no dominance or symmetry assumption.
Use $m=15/32$, $Q_i(t)=\max(A,q_i(t))$ and the notation of
Sections~\ref{sec:asymcontact} and~\ref{sec:purestrip}.
Take the minimum over both bidders and both physical orders in
\[
 D=\min\big\{L,\min_{i,\,\text{orders}}\operatorname*{ess\,inf}_{t,r}
          (C_i(t,r)-Q_i(t))\big\}.
\]
In this subsection $D$ denotes a number.

\begin{theorem}[A strip of exact contact under discount]\label{thm:strip58}
For a deterministic unrestricted optimizer with discounted
menus almost everywhere, and without dominance or symmetry,
\[
 D\ge \sqrt{5/3-(A+19/327)^2}-1>1/15,\qquad
 P_i(t,r)=Q_i(t)\quad\text{a.e. on }r<D .
\]
For almost every $t>A$ with $b=q_i(t)>A$ and
$d_i(t)<b+m$, we have
\[
         H_i(t)=d_i(t),\qquad
 C_i(t,r)=d_i(t)\quad\text{a.e. on }0<r<D+Q_j(b)-t .
\]
Here $H_i(t)$ is the supremum of sums approached at the right edge
of $\{P_j(x,y)<t\}$ as in Section~\ref{sec:purestrip}.
\end{theorem}
\begin{proof}
For $t\le A$ use $Q_i(t)=A$ from Theorem~\ref{thm:reserve33}
and $C_i\ge\sqrt{2/3}$. For a regular $t>A$ take
$b=q_i(t)\ge A$. If $b>t$ and $d_i(t)<b+m$, put $a=q_j(b)\le t$.
If $a\le A$ the inverse relation gives $q_i(A+)\ge b$, contrary
to Section~\ref{sec:asymendpoint}. Otherwise $q_i(a+)=b$ by
the same relation and right continuity at $t$. Use
Proposition~\ref{prop:one-sided} with the labels exchanged.
Its reverse width is $d_i(a-)-b$ in the nonplateau case and
$d_i(a)-b$ in the plateau case. Both bounds are strictly
below $m$ so Corollary~\ref{cor:no-zero-reverse} and
Theorem~\ref{thm:one-sided-drop} give
$b-t\le b-a\le19(b-A)/109\le19/327$.
This argument uses only the results prior to the extra
bundle comparison of Lemma~\ref{lem:tilt29}.
For either ordering of $b,t$ whenever $d_i(t)<b+m$,
Section~\ref{sec:asymwidth} now gives
\[
 d_i(t)-b\ge\sqrt{b^2+2/3-(A+19/327)^2}-b
 \ge\sqrt{5/3-(A+19/327)^2}-1 .
\]
The last strict numerical bound follows by squaring.
For $x>Q_i(t)$ the inverse relation gives $Q_j(x)\ge t$
almost everywhere, also directly when $t\le A$.
Hence $C_j(x,y)\ge t+D$ there. This proves the strip
price identity by \eqref{eq:asymfloor}.

For the contact claim, use a regular continuity point $t$ of
$d_i$ and $q_i$. In the infimum defining $d_i(t)$, menus
sufficiently near this value have $C_i-B_i<b$ since $B_i\ge m$.
They forbid $x+y>C_i$ on $\{P_j<t\}$ close to $x=b$
from the left, proving $H_i(t)\le d_i(t)$.
Conversely, for $A<x<b$ we have $q_j(x)<t$ almost everywhere.
For $0<y<m$ and $x+y<d_i(t)$ one also has
$D_j(x+y)<t$ by testing the defining infimum at an argument
strictly below $t$ close enough to $t$.
By \eqref{eq:asymfloor}, $P_j(x,y)<t$ there.
Since $0<d_i(t)-b<m$, this gives the reverse inequality.
Finally if $r<D$, $P_i=b$ and $C_i>d_i(t)$, choose
$0<c<C_i-b$ with $b+c>d_i(t)$ and offer $(1,\theta)$
at $b+\theta c$ for small $\theta>0$. Strict winners require
$x>b-e$, $x+y>b+c$ with $e$ arbitrarily small, so avoid
$\{P_j<t\}$ by $H_i(t)=d_i(t)$.
They avoid a competing bundle since
$C_j(x,y)\ge Q_j(x)+D$ and $Q_j$ is left continuous at $b$, provided
$r<D+Q_j(b)-t$. Since $Q_j(b)\le t$ this condition implies
$r<D$, so the competing second singleton is also impossible.
The strict gain of Section~\ref{sec:lotterytest} proves the claim.
\end{proof}
\begin{corollary}[Pure maximizing menus at a contact]\label{cor:floorpure58}
At almost every contact $b,t$ as above with $d_i(t)<b+m$,
the discounted pure maximizing menu of Corollary~\ref{cor:dilate48} has $P=b$, $B\le A$, $C=d_i(t)$.
In particular, if $q_i(A+)=A$ and $q_i(t)>A$ for every $t>A$,
then $d_i(A)\ge b_*$.
The last inequality holds also if $q_i(A+)>A$.
\end{corollary}
\begin{proof}
Use Corollary~\ref{cor:dilate48}, whose price limits preserve
discount, and Section~\ref{sec:purestrip}, where the separate
case is impossible since $H_i(t)<b+1/2$. In the continuous
onset case, if $d_i(A)<b_*$ take a sequence of these menus as
$t\downarrow A$. Their exclusion areas are at least $1/3$ by
the fee test. In the limit $P=A$, $B\le A$, $C<b_*$ instead
give an area strictly below $1/3$. For a right jump at $A$
apply Section~\ref{sec:asymendpoint}.
\end{proof}

\begin{proposition}[Plateaus at short upgrades]\label{prop:jump58}
At almost every report with $C-P<D$, where $C=C_i(t,r)$
and $P=P_i(t,r)$, the interval $(C-D,P)$ is a plateau
of $Q_j$ at a value $p>t$. If $p<1$, $Q_i(p+)\ge P$.
If $p>A$, then
\[
          Q_i(p-)\le C-D,\qquad d_i(p-)\le C .
\]
\end{proposition}
\begin{proof}
Repeat the comparison of Proposition~\ref{prop:jump33}
with the following changes. For almost every $C-D<x<P$
put $p=Q_j(x)>t$ by the inverse relation since $C-D\ge Q_i(t)$,
or directly when $t<A$. If $C-x<y<D$ the reverse first price
is $p$ by Theorem~\ref{thm:strip58}. Here $x<P$, $y<B_i(t,r)$
and $x+y>C$, so the forward buyer gets a bundle and
$S=C_j(x,y)\ge t+r$.
For $x<d<P$ choose a positive measure of witnesses
$u>d$, $C_j(u,z)<H<t+r$, $C_j(u,z)-B_j(u,z)<t$ by
\eqref{eq:asymallprice}. Thus $P_i(v,w)\ge d$ almost everywhere
at $v>t$, $v+w>H$ by the same formula.

Suppose $p>A$ and $d_i(p-)>C$. Take $y$ close enough to
$C-x$ that $d_i(p-)>x+y$. Since $S\ge p+D$ and $S>H$,
add the reverse lottery $(1,\theta)$ at $p+\theta c$
with $0<c<S-p$, $p+c>H$.
Strict winners have $v>p-e>t$, $v+w>p+c>H$ for arbitrarily
small $e>0$ by taking $\theta$ small. Hence $P_i(v,w)\ge d>x$,
$B_i(v,w)>y$, and $C_i(v,w)\ge d_i(p-e)>x+y$.
This contradicts Section~\ref{sec:lotterytest}.
Thus $d_i(p-)\le C$, proving also $Q_i(p-)\le C-D$.
As in Proposition~\ref{prop:jump33}, distinct values
$p_1<p_2$ at regular $x_1<x_2$ in the interval would give
$Q_i(p_2-)\ge x_1>C-D$. Monotonicity and the inverse
relation finish the proof. All comparisons use strict margins
and the countable regular-slice tests as there.
\end{proof}

\begin{lemma}[Upgrades on the strip]\label{lem:cap58}
For either bidder, in either physical order, almost everywhere
on $r<D$ one has $B_i(t,r)\le C_i(t,r)-D$.
Consequently on this strip both upgrades are at least $D$.
\end{lemma}
\begin{proof}
Cap the indicated prices simultaneously for both bidders
and both orders. The caps are at least $A$ by definition of $D$.
All new sales are singleton awards. A new second award has
$y>C_i(t,r)-D$. The competing second singleton is excluded by
$r<D<m$. If the other bidder were to buy the bundle after the
cuts, this bidder had also bought it before. Hence before
the cuts the forward buyer obtained nothing, and
$x+y\le C_i(t,r)$. This is the needed sum comparison and
uses only feasibility. Thus $x<D$, so the reverse first price
was capped at $C_j(x,y)-D$, precluding that bundle at $r<D$.
As in \eqref{eq:cutpremium}, any nontrivial cut is profitable
even if it creates a premium. This proves the bound after
the usual repair. The other upgrade already satisfies the bound
by Theorem~\ref{thm:strip58}.
\end{proof}
\subsubsection{Excluding a jump at the first monopoly price}
\label{sec:restore58}
The next comparison makes a fractional sale in an average
of two menus. The first step creates a small loss on one
singleton cell. The second step recovers revenue where both
menus would sell the first item. It matters that the reverse
price change is made before averaging.

\begin{theorem}[The first monopoly price under discount]\label{thm:restore58}
For a deterministic unrestricted optimizer with discounted menus almost everywhere, and without dominance or symmetry, for both bidders and both physical orders,
\[
                q_i(A+)=A,\qquad q_i(t)>A\quad(t>A).
\]
\end{theorem}
\begin{proof}
Suppose $b=q_i(A+)>A$. For $0<h$ sufficiently small
raise the first price of $j$ to at least $A+2h$ on
$x>A$, $0<y<m$. Here $m=15/32$. On this region the price
was already at least $A$ by Theorem~\ref{thm:reserve33}.
The bundle price exceeds $A+2h$ by the elementary
$\sqrt{2/3}$ floor. The price change can only remove
first awards. A new second award replaces a first singleton,
which rules out a competing bundle, and $y<m$ rules out
a competing second singleton. The change costs $O(h^2)$
in total because the singleton revenue derivative
$(2-3p)(S-p)$ vanishes at $A$ and is uniformly $O(h)$
during each change.

Now smooth $j$'s first coordinate with
$T_\pm=t\pm h(1-t)$, copying the two corresponding menus
of $i$, just as in Proposition~\ref{prop:mixjump}.
This costs $O(h^2)$ uniformly, including for the menus just
modified. On the crossing interval $T_-<A<T_+$ take
$0<r<1/20$. This gives a set of area at least
$h(1-A)/20$. Both shifted reports lie on the pure strip,
where $i$'s menus are unchanged by the first step. Write
$f,g$ for the menus at $T_-,T_+$ with respective prices
\[
 (A,B_f,A+\ell),\qquad (P,B_g,P+\ell_g).
\]
Indeed the pure formula and Theorem~\ref{thm:reserve33}
give the first price $A$ and $P=q_i(T_+)\ge b$.
By Theorem~\ref{thm:strip58}, $\ell,\ell_g>1/15$ since
both first prices equal their corresponding $Q_i$.
Fix $w=1/20$. On this crossing strip $j$ cannot purchase
either good when $x>A$, $0<y<w$. Both shifted first
values are below $A+2h$, the second is below $m$,
and neither sum can reach the bundle price.

Work in sum units until dividing by two. In $f$ change the
first singleton plane to $x-A-\delta(\ell-y)$ where
$\delta>0$ is small and fixed independently of $h$.
Write $f_\delta$ for the resulting utility.
Above $\ell$ the bundle still dominates this plane.
Below $\ell$ only empty competes, and the threshold
moves right by $\delta(\ell-y)$. No first award is added
and a second award is safe since the rival has only the
first singleton on these shifted slices. By horizontal
integration the loss is exactly
\[
 \int_0^\ell [(3A-2)\delta(\ell-y)+
                       3\delta^2(\ell-y)^2/2]\,dy
       =\delta^2\ell^3/2 .
\]
Now use the conditional utility
\[
        \tfrac12\max\{f_\delta+g,\
                        2x-A-P-\delta(\ell-w)\}.
\]
It is normalized, with all slopes in the allowed square.
In sum units the gain in utility is at most
$\delta(w-y)_+$ by comparison with the two first
offers. A strict new winner requires $y<w$ and
$x>P-\delta(w-y)>A$ for $\delta w<b-A$, by comparison
with the tilted offer paired with empty. There is full
capacity exactly where needed. At $x=1$, $0<y<w$ both
first offers are maximizing in $f_\delta,g$, even if
$P=1$, so the utility increment is exactly $\delta(w-y)$.
Thus the additional revenue in sum units is at least
\[
 \int_0^w \delta(w-y)[1-3(1-P+\delta(w-y))]\,dy
     =(3P-2)\delta w^2/2-\delta^2w^3 .
\]
Choose $\delta$ small enough for this to exceed the
first loss by a uniform positive amount. The integrated
gain after halving is bounded below by a fixed positive
constant times $h$, contradicting the $O(h^2)$ costs after
simultaneous repair. Hence $q_i(A+)=A$. Applying the result
also to $j$, for any $t>A$ choose $x>A$ sufficiently close
to $A$ with $Q_j(x)<t$. On a positive area of the pure
strip $P_j<t$ with first coordinate above $A$, so
$q_i(t)>A$.
\end{proof}

\subsubsection{A global bundle floor and an exact restriction near it}
\label{sec:global58}
\begin{theorem}[A bundle floor at all rival sums under discount]\label{thm:global58}
Let a deterministic unrestricted optimizer have discounted
menus almost everywhere. Put $q=b_*=(4-\sqrt2)/3$.
Then both bidders satisfy, almost everywhere,
\[
   C_i(t,r)\ge q,\qquad
   C_i(t,r)<q+\rho\quad\Longrightarrow\quad
       t,r\le A,\quad P_i(t,r),B_i(t,r)\le A
\]
for some common $\rho>0$. In particular no high singleton
price comparison or bundle dominance is required.
\end{theorem}
\begin{proof}
Use the $\rho$ of Theorem~\ref{thm:frontier58} reduced
so $q+\rho<1$ and $L+\rho<m$. For any regular menu
with $C=C_i(t,r)<q+\rho$ we have $q_i(t)\le A$ in
the first order. Otherwise a positive area with $p<t$,
$x>A$, $x+y>C$ would force both buyers to take the
first item since $C-B<A$ and both menus are discounted.
Thus $t\le A$ by Theorem~\ref{thm:restore58}, and
likewise $r\le A$. In particular $C_i(v,w)\ge q+\rho$
almost everywhere for $v>A$, in either order.

Suppose $P=P_i(t,r)>A$. For almost every
\[
                 A<x<P,\qquad C-x<y<q+\rho-x
\]
we have $y<m$. The reverse first price is $p=q_j(x)>A$.
Indeed $D_j(x+y)\le A$ by the preceding bound on $C_i$,
so \eqref{eq:asymfloor} and Theorem~\ref{thm:restore58}
give the equality. The reverse bundle price $S$ is
strictly larger than $p$ by Theorem~\ref{thm:strip58},
and $S\ge t+r$ because the forward buyer gets a bundle.
Here $x<P$, $y<m\le B$ and $x+y>C$.

Choose $x<d<P$. By \eqref{eq:asymallprice} and
$q_i(t)\le A$ there are positive-area witnesses
$(u,z)$ with $u>d$, $C_j(u,z)<H<t+r$ and
$C_j(u,z)-B_j(u,z)<t$, for some $H<t+r$.
Thus $P_i(v,w)\ge d$ almost everywhere on
$v>t$, $v+w>H$ by discount and capacity. Indeed the reverse
buyer takes the first item against each such witness, so
$P_i(v,w)<d$ would create a conflict on a product set.

Offer the reverse lottery $(1,\theta)$ at $p+\theta c$
where $0<c<S-p$ and $p+c>H$. For small $\theta>0$
a new buyer has $v>p-\theta>A\ge t$ and $v+w>H$.
Consequently $P_i(v,w)\ge d>x$, $B_i(v,w)>y$ and
$C_i(v,w)\ge q+\rho>x+y$. Neither item is contested.
The gain calculation of Section~\ref{sec:lotterytest}
is strictly positive since $p>A$. At $p=1$ new sales
below $S-p$ have area $\theta(S-p-c)^2/2$, and any
loss above $S-p$ is $O(\theta^2)$ by the bundle
comparison. All these tests use regular slices, rational
parameters and simultaneous repair. In particular choosing
one regular forward report would produce a positive area
of reverse reports with an improvement. This proves $P\le A$
and the same proof gives $B\le A$.
Finally if $C<q$ the exclusion area would be at most
$A^2-(2A-C)^2/2<1/3$, impossible.
\end{proof}

\begin{corollary}[Prices near the floor under discount]\label{cor:central58}
All the conclusions of Theorem~\ref{thm:central29} hold for a deterministic unrestricted optimizer with discounted menus, without the high singleton dominance assumed there. More precisely let $H_i(s)$ be as
there and $s=|z|_1-q$. On some interval $0<s<s_0$,
\[
 C_i(z)\ge q+H_i(s)\quad\text{almost everywhere},
 \qquad C_i(z)=q+H_i(s)\quad\text{if } z\in(0,M)^2
\]
up to null sets. For sufficiently small $s>0$ one has
\[
 H_i(s)=\sup\{0<u<s_0:H_j(u)<s\},
 \qquad H_i(s)/s\longrightarrow1\quad(s\downarrow0).
\]
Use zero for an empty supremum.
\end{corollary}
\begin{proof}
For $C_i<q+h$ and small $h>0$ both singletons are at
most $A$ by Theorem~\ref{thm:global58} and at least
$A-O(h)$ by the exclusion area. Indeed each of $C_i-P_i$
and $C_i-B_i$ is at least $L$, and the sum of their squares
is at most $(q+h)^2-2/3=2L^2+O(h)$. Also $t,r<M+\omega(h)$
up to null sets with $\omega(h)\to0$. Otherwise for some
fixed $\epsilon>0$ we can take $t>M+\epsilon$ along
a sequence. On a fixed positive area of $D_X$ the reverse
first price is below $M+\epsilon$ and the monopoly first
purchase is strict. The forward menus converge to monopoly,
so both would demand the first good by discount. The other
coordinate works identically.

On $(0,M)^2$, increasing a singleton below $A$ as
in Proposition~\ref{prop:edge29} is profitable since a
new second sale replacing a first singleton requires
$y>C_i-A\ge L$ and $x+y>q$, precluding reverse
singletons for that item. The reverse bundle was impossible
against the old purchase. Thus both prices are at least $A$.
They are exactly $A$ for sums below $q+h$ with $h$ small,
by Theorem~\ref{thm:reciprocity33}, Theorem~\ref{thm:reserve33}
and the coordinate bound for reverse menus with $C_j<q+h$.

These are the inputs to the remaining proof of
Theorem~\ref{thm:central29}. To make the dependence precise,
on the central square any strictly profitable reverse
bundle option against the current sum has coordinates below
$A$ and hence rules out a forward bundle at that report.
Cutting to $q+H_i(s)$ is safe by $M$ and the definition
of $H_i$, so equality follows by strict revenue monotonicity.
Raising $C$ through an interval within $[q,q+h]$ costs
$O(h^2)$ per menu because the two singletons are
$A+O(h)$ and $F_C(A,A,q)=0$. For the comparison of the
two central changes the only needed lower bound on $M$
is $2M>q$, true since $M\ge15/32$. Thus the two changes,
the estimate with $R(h)=\max_iH_i(h)$ and the monotonicity
argument in that proof apply unchanged, including its
uniform conclusion on the entire square.

For the sharper inequality, first take $s_0$ small
enough that $H_i(s)$ is uniformly small on $(0,s_0)$.
If $C_i(z)<q+H_i(s)$ then the two singleton prices at
$z$ are close to $A$. There is a positive area of $v$
with $C_j(v)<q+s$ and $|v|_1>C_i(z)$. Both coordinates
of these reports are bounded by $M+o(1)<A$, below both
singletons at $z$. Hence $i$ must get the bundle, despite
a positive option for $j$. This proves the inequality.
For small $s$, the uniform sum bound from the definition
of $H_i(s)$ confines positive excess sums on $C_j<q+s$
to $(0,s_0)$. There the inequality and central equality
identify their essential supremum with the displayed
supremum, using monotonicity and the positive central
width at each such sum.
\end{proof}
\subsubsection{A comparison that allows premiums}
\label{sec:compare58}
Here is the part of the argument at the reserve that survives
without discount. Mix two deterministic optimizers against
all lotteries, including for instance an optimizer and its
bidder exchange. On the pure strip of Section~\ref{sec:purestrip}
at $(t,r)$ use $f,g$ for the conditional menus in the
same physical order. Write $P_j,B_j,C_j$ for the prices
of $j=f,g$ just in this subsection, $\ell_j=C_j-P_j$,
$s_j=(\ell_j-B_j)_+$ and $w_j=\min(B_j,\ell_j)$.

\begin{theorem}[A comparison allowing premiums]\label{thm:compare58}
Almost everywhere with $P_f<P_g$ and $0<w<\min(w_f,w_g)$,
suppose the reverse buyer in both auctions has no first
award almost everywhere on a rectangle
\[
                   P_g-e<x<P_g,\quad 0<y<w
\]
for some $e>0$. Then
\[
          (3P_g-2)w^2\le (3P_f-2)\ell_f^2+s_f^3 .
\]
For $t<16/25$ the condition holds for every such $w<M$.
In particular, on this range a discounted first price
$A$ in one menu precludes a strictly higher first price
in the other. For two discounted menus there with
$w_f\le\min(w_g,M)$ one cannot have $P_f<P_g$.
\end{theorem}
\begin{proof}
Replace the first plane of $f$ by
$x-P_f-\delta(\ell_f-y)$ and keep $g$ fixed.
As before the change adds no first award, and the entire
second item is free of rival claims. For $y<\ell_f$
the first singleton cell has horizontal length
$1-P_f-(y-B_f)_+$. The upper horizontal edge has
unchanged utility, and the right edge loses
$\delta(\ell_f-y)$ to first order below $\ell_f$
almost everywhere since $P_f<1$. Thus by bounded
convergence the loss rate in sum units is
\[
 \int_0^{\ell_f}(\ell_f-y)
        [1-3(1-P_f-(y-B_f)_+)]\,dy
       =[(3P_f-2)\ell_f^2+s_f^3]/2 .
\]
Add to the sum the option
$2x-P_f-P_g-\delta(\ell_f-w)$.
As in Theorem~\ref{thm:restore58} strict winners require
$y<w$ and $x>P_g-\delta(w-y)$. Below $P_g$ this is
safe by the rectangle assumption for small $\delta$.
Above it both original first offers already won for
$y<w$, off ties. The additional revenue rate is
$(3P_g-2)w^2/2$ by the same horizontal integral, including
when $P_g=1$. A strictly positive combined gain contradicts
optimality by rational parameter tests, Fubini and repair.
For $t<16/25$, $y<M$, both reverse first prices exceed
$t$ by Theorem~\ref{thm:localtilt33}. Discounted pure
menus have $P\ge A$ and $\ell>0$ by the pure classification
and the contacts there. For clarity, if $P>A$ on this range,
the points with reverse first price below $t$ have $y\ge M$,
so the contact forces $\ell\ge M$ for a strict discount.
For $P=A$ the elementary bundle floor suffices. A premium
also has $w_j>0$. Taking $w$ up to the indicated endpoint
proves the two assertions.
\end{proof}
\subsection{When a singleton sale disappears}
\label{sec:edge58}
\subsubsection{An inactive price can be tested by a small lottery on the other item}
\label{sec:tiltedge58}
Take any discounted deterministic optimizer without any
assumption about the two bundle prices. Use the notation
of Theorem~\ref{thm:upper52}, and write $A_r(v)$ for the
first allocation in any measurable family of optimal replies
to the limiting demands there. For $P(v)=1$ put
$\ell(v)=C(v)-1$. Complete all definitions on null sets
arbitrarily.

\begin{lemma}[A small lottery at an inactive price]\label{lem:tiltedge58}
For almost every $v$ with $P(v)=1$, $\ell(v)>0$ and
either $\ell(v)<B(v)$ or $\ell(v)=1$, and
for every $0\le s<\ell(v)$,
\[
                  \int_s^{\ell(v)} A_r(v)\,dr>0 .
\]
In particular, if the selected replies are deterministic
with first price one, the response prices tend to one
in the sense of Lemma~\ref{lem:sepend52}, and the limiting bundle
prices $c(r)$ satisfy $c(r)\ge1+r$ whenever the reply has
positive first sales, then $C(v)\le x+y$ almost everywhere
on $\{P=1,\ C>1\}$.
\end{lemma}
\begin{proof}
Suppose the first assertion fails. By restricting to a
positive-area set $E$ of reports choose constants
$s\in[0,1)$, $\epsilon>0$ such that $\ell>s+\epsilon$
and the integral is zero there. This uses a countable
choice of rational parameters and Fubini.

On $E$ add to the menu of $j$ the lottery $(1,h)$ at
price $1+hs$, with $0<h<1/2$. A strict new winner requires
$t>1-h$, $r>s$. On $t>1-h$ replace the responding utility of $i$ by $1-h$
times the selected limiting response at $r$. The unscaled
response fits every old demand by monotonicity in $t$, off
null sets. Its first award vanishes wherever the new
lottery wins. For $s<r<\ell$ this follows on $E$ from the
zero integral, and for $r>\ell$ the limiting demand on $E$
already includes the first item by strict discount or
the interval is empty. The common scaling frees enough
of the second item. Capacity therefore holds almost
everywhere, and we use the usual simultaneous repair.
The entire loss for $i$ is $o(h)$, by the upper trace
in Theorem~\ref{thm:upper52} and bounded convergence.

For $s<r<\ell$ the old buyer on $E$ gets nothing, since
$B\ge\ell$. On $s<r<s+\epsilon$ the lottery now wins on a
horizontal interval of length $h(r-s)$ and earns at least
one. Losses can come only from $r\ge\ell$, where the bundle
comparison requires $r-\ell<h(r-s)\le h$ for a strict
winner. This has area at most $h^2$ per menu. Thus the total
gain is at least $|E|(h\epsilon^2/2-2h^2)+o(h)$, impossible.

For the last assertion Lemma~\ref{lem:sepend52} discards
the remaining separate menus. A positive first award in the
limiting reply requires a bundle, hence $x+y>1+r$ off null
sets by Fubini. Apply the first assertion as $s\uparrow\ell$.
\end{proof}

\subsubsection{Exact sums on the sets with price one}
\label{sec:exactedge58}
Now suppose discounts and a common bundle field hold, with
the sorted prices of Theorem~\ref{thm:crossedge52}. Define
\[
 E_\pm=\{(x,y):P_\pm(x,y)=1,\ C(x,y)>1\},\qquad
 a=\operatorname*{ess\,sup}_{P_+<1}x
\]
with zero for the empty supremum.
\begin{theorem}[Exact sums on the price-one sets]\label{thm:exactedge58}
Almost everywhere on $E_-$ one has
\[
             C(x,y)=x+y,\qquad B_-(x,y)\ge y .
\]
If $a=1$, then on $E_+$ almost everywhere one has
\[
          C(x,y)=x+y,\qquad B_+(x,y)\ge y,\quad\big[P_-(x,y)<x\iff B_-(x,y)<y\big] .
\]
\end{theorem}
\begin{proof}
For $E_-$ use the sort giving $P_-$ to $j$. Since $P_+(t,r)\ge t$,
the limiting replies have first price one, and their bundle
prices are at least $1+r$ whenever they have positive first
sales, by the diagonal argument of Theorem~\ref{thm:shape52}.
Lemma~\ref{lem:tiltedge58} gives $C\le x+y$. The opposite
inequality holds by the diagonal test of
Theorem~\ref{thm:crossedge52}. If $a=1$, the bound
$P_-(t,r)\ge q(t)\to1$ from that theorem gives first price
one for the replies in both sorts. Their limiting bundle
price $c(r)$ is common and at least $1+r$. Indeed $C<t+r$
would require a diagonal split, in particular
$P_-(t,r)\le C(t,r)-r$. Thus the same upper bound $C\le x+y$
holds on $E_+$.

To prove the reverse inequality on $E_+$ use
Theorem~\ref{thm:support52} there and write $E_+=\{x>K(y)\}$
up to null sets. Define $\eta=\inf\{y:K(y)<1\}$, equal to
one for the empty set. By monotonicity and the Lipschitz
bound, $x>K(y)$ implies $x+y>1+\eta$ (if $\eta=0$ use
$C>1$ and the preceding upper bound).
Suppose $C(v)<x+y$ on positive area in $E_+$. On a subset
of positive area there is a fixed open interval of $r>\eta$
with $C(v)<1+r<x+y$ by fixed margins and with $x$ bounded
away from one. Shorten this interval away from $\eta$.
For all $t$ sufficiently close to one, $z=(t,r)$ is in
$E_+$ almost everywhere on the strip, so $C(z)\le t+r$.
Give the menu with $P_+$ to $j$. At $z$ against $v$ this
bidder strictly prefers some nonempty purchase and must
receive $Y$, as $P_+(v)=1$. The reply at $v$ against $z$
also has strictly positive utility and cannot buy just $X$
since $P_-(z)\to1$ uniformly off null sets. This violates
capacity on positive volume.

Finally on either set with $C=x+y$ take nearby reports
$v,w$ with both coordinates of $v$ strictly larger than
those of $w$. Each test of a strict inequality failing
on positive area uses an interior density point of that
set after making the strict margin uniform. Ordered pairs
of reports in it have positive product measure by taking
two separated small squares near this point.
On $E_+$, at $v$ facing the menu $H$ at $w$, whose first price is $P_+(w)=1$, the buyer must get $Y$ by positive utility. Thus $B_+(v)\ge v_2$ almost everywhere. Otherwise discount of $L$ gives $P_-(v)\ge C(v)-B_+(v)>v_1>w_1$, so the buyer at $w$, facing $L$ at $v$, would also get $Y$. On $E_-$ exchange the roles of $H$ and $L$: at $v$ facing $L$ at $w$ the buyer gets $Y$ since $P_-(w)=1$, and the buyer at $w$ faces $H$ at $v$ with $P_+(v)=1$, so $B_-(v)\ge v_2$ almost everywhere. If $B_-(w)\ge w_2$ then $C(w)-B_-(w)\le w_1$
so the first buyer also gets $X$, excluding $P_-(v)<v_1$
by the same pairs. Conversely if $P_-(w)\ge w_1$, give
the buyer at $v$ the menu with $P_-$ at $w$. Since
$C(w)-P_-(w)\le w_2$ this buyer gets $Y$, excluding
$B_-(v)<v_2$. This proves all the claims.
\end{proof}
\subsubsection{The two upper edges determine the same corner}
\label{sec:width58}
Continue with Theorem~\ref{thm:exactedge58}. In each physical
order use $E=E_-$, or $E=E_+$ when $a=1$. By
Theorem~\ref{thm:support52} write $E=\{x>K(y)\}$ modulo null
sets with $K$ nonincreasing and $1$-Lipschitz. Then $K(0)=1$
by $C=x+y>1$ on $E$. Set
\[
 w=1-K(1),\quad \eta=\inf\{y:K(y)<1\},\quad
 U(s)=\left|\{0<u<1-s:u<1-K(s+u)\}\right| .
\]
Here $\eta=1$ if $w=0$. Denote by $(1,b_r,1+d_r)$ the
limiting replies to the buyer whose price-one set is being
tested, using the same physical order. Thus $b_r$ is the lower
second price at the edge when $E=E_-$ and the higher one
when $E=E_+$.

\begin{theorem}[The corner of the two upper edges]\label{thm:width58}
For almost every $r>\eta$ the limiting prices satisfy
\[
                   d_r=r,\qquad b_r=r+U(r).
\]
In particular $b_r=1$ on $r>1-w$. For almost every $r<\eta$
a reply with positive first sales has $d_r=\eta$ and
$b_r\le\eta+U(\eta+)$.

For $E_-$ the widths $w$ of both physical orders coincide.
If $w>0$ then both bidders sell only a bundle, at price $x+y$,
against almost every report in $x+y>2-w$. This describes
the conditional choices off ties. If both values of $a$ are
one, the widths for $E_+$ also coincide, and both bidders
post the same bundle price $x+y$ on its corresponding triangle.
\end{theorem}
\begin{proof}
Use $u=1-x$ and $s=x+y-1$. For $s>0$ the section of $E$
in these coordinates is $0<u<U(s)$ up to endpoints, since
$u\mapsto 1-K(s+u)-u$ is nonincreasing. Extending
$K(y)=K(1)$ for $y>1$, the untruncated length is
nondecreasing in $s$, and $U$ is its minimum with $1-s$.
Thus $U$ is continuous except possibly at countably many
points, $U(s)>0$ for $s>\eta$, and $U(s)=1-s$ for
$s>1-w$ by the Lipschitz bound at one. No part of $E$
has $s<\eta$ up to null sets.

On the right edge, a first sale in the limiting reply
must occur in $E$, by the demand table and the vanishing
of the separate exception in Lemma~\ref{lem:sepend52}.
It occurs exactly for $u<b_r-d_r$, $s>d_r$ off ties.
At $r>\eta$ all sufficiently high first-coordinate reports
$(t,r)$ belong to $E$ up to null sets, hence $C(t,r)=t+r$
and $d_r=r$. At continuity points of $U$, containment of
the first sales gives $b_r-r\le U(r)$ by looking at
sections just above $r$. On sections just below $r$ in
$E$, the limiting demand of the opposite buyer contains
the second good because $C(v)-P(v)=s<r$. Thus $y=s+u\le b_r$
almost everywhere there, giving $b_r\ge r+U(r)$.

If $r<\eta$ and the limiting reply has positive first sales,
containment in $E$ gives $d_r\ge\eta$. Suppose $d_r>\eta$.
Choose $\max(r,\eta)<c<d_r$ and offer the additional row
$(1,h)$ at $1+hc$ in this conditional problem. A strict
winner requires $x>1-h$, $y>c$. For sufficiently small $h$
this region lies in $E$ and $s>r$ there, so neither good is
demanded by the opponent. The new first sales at
$c<y<d_r$ gain at least $h(d_r-c)^2/2$, and losses require
$y\in[d_r,d_r+h)$ by comparison with the bundle, hence cost
at most $2h^2$. Thus $d_r=\eta$. Taking sections just above
$\eta$ gives the upper bound on $b_r$.

For each physical order the width $w$ is the essential
supremum of $b_r-d_r$ over the edge, by the representation
of $E$ as the union in positive measure of the first
sales. Equivalently, take $y$ tending to one in the
horizontal thresholds of Theorem~\ref{thm:support52}.
If $w>0$ in the $X$ order, the entire triangle $x+y>2-w$
belongs to $E$ modulo null sets. At the $Y$ upper edge
with remaining value $x>1-w$, the second price in the
corresponding sort therefore tends to one, and the bundle
price tends to $1+x$. In the $E_-$ comparison the first
price of this reply tends to one by the upper singleton
bound $P_+\ge t$ in that order. In the $E_+$ comparison
this follows from $a=1$ in that order. Hence the opposite
width is at least the essential supremum of $1-x$ on
$x>1-w$, namely $w$. Reverse the two orders. In the
$E_-$ case both singleton prices are one on the common
triangle, proving the bundle assertion.
\end{proof}

\begin{corollary}[Agreeing price-one sets]\label{cor:lowedge58}
If the two price-one sets agree in a physical order, then
in that order
\[
                           \eta+U(\eta+)>2/3 .
\]
In particular a continuous start $U(\eta+)=0$ is impossible.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:crossedge52} one has $a=1$ and a
positive length with $b_-<b_+$ and $b_-+b_+>4/3$ for the
limiting second prices. The two sets $E$ agree and the
prices agree above $\eta$ by Theorem~\ref{thm:width58}.
Below $\eta$ on the indicated length, the reply with
price $b_+$ has strictly positive first sales since its
bundle price is shared and $b_-<b_+$. Therefore
$U(\eta+)\ge b_+-\eta>0$, giving both claims.
\end{proof}
\subsubsection{An empty smaller price-one set}
\label{sec:zeroedge58}
Suppose $w=0$ for the smaller price in Theorem~\ref{thm:width58}.
This holds for both goods. Keep one physical order and put
\[
 q_\pm(t)=\operatorname*{ess\,sup}_{P_\mp(x,y)<t} x,\qquad
 \Lambda=\operatorname*{ess\,sup}_{C(x,y)-P_-(x,y)<37/100}y,
\]
using zero for null sets.

\begin{theorem}[An empty smaller price-one set]\label{thm:zeroedge58}
If $a=1$, let $\eta,U$ be the data of $E_+$ in this
order. Then $1/2\le\eta<1$. At almost every $r>\eta$
the limiting menus of $H,L$ are, respectively,
\[
              (1,r,1+r),\qquad (1,r+U(r),1+r).
\]
The second of these has strictly positive discount.
In fact $U(\eta+)>0$, and a positive length of $r<\eta$
has limiting menus $(1,\eta,1+\eta)$ and
$(1,\eta+h_r,1+\eta)$ with $0<h_r\le U(\eta+)$.
Throughout the square one has
\[
           y>\eta\quad\Longrightarrow\quad C(x,y)-P_-(x,y)\ge y
\]
almost everywhere. Also $B_-(x,y)\le y$ for almost every
$y>\max(\eta,A)$ and almost every $x$.

In this same zero-width case, without assuming $a=1$, if
$\Lambda>1/2$ then $a=1$, and there exists $t_0<1$ with
\[
 q_+(t)=q_-(t)=t\qquad(t_0<t<1).
\]
Both pure optimal menus obtained as $r\downarrow0$ are then
separate at $t,1/2$ for almost every such $t$.
The hypothesis $\Lambda>1/2$ holds, in particular, if
the common threshold $M$ of Theorem~\ref{thm:unconditional33}
is at least $1/2$.
\end{theorem}
\begin{proof}
The set $E_+$ has positive area by Theorem~\ref{thm:crossedge52}.
When $a=1$, the upper edge formula of
Theorem~\ref{thm:width58} gives the second reply, with $U>0$
above $\eta$. The first reply has no first supply by $w=0$
and the proof of Proposition~\ref{prop:empty52}, so its
second price equals the limiting bundle price minus one,
and is at least $1/2$. This gives $\eta\ge1/2$. At these
levels $r$ the first reply sells $Y$ wherever $y>r$,
so the table of Theorem~\ref{thm:upper52} gives
$C(v)-P_-(v)\ge r$ almost everywhere there. Take a countable
dense set of such levels. Finally any $Y$ sale in the
opposing menu requires that buyer's second value to exceed
$C-P_-$, by discount. The upper bound on $B_-$ follows from \eqref{eq:asymallprice} in the other physical order. Its floor term is at most $y$ by the upper singleton bound $B_+(u,z)\ge z$ in that order, as in the proof of Theorem~\ref{thm:width58}. Its witness term is at most $y$, since $C-P_-\ge z$ almost everywhere on $z>\eta$.

For the further assertion use the integrated comparison
in the proof of Theorem~\ref{thm:supply52} for the replies
of $L$ to $H$. The cost $\int M_X$ equals
$\int_\eta^1 rU(r)\,dr$ by Theorem~\ref{thm:exactedge58}
and Lemma~\ref{lem:sepend52}. The responding revenue
less the revenue from selling just the second item at
the same second price must integrate to at least this cost.
On $r>\eta$ the difference after subtracting $rU(r)$
is, by the formula in Theorem~\ref{thm:shape52},
\[
 (1-2r)U(r)-\tfrac32(1-r)U(r)^2+U(r)^3<0
\]
since $r>1/2$ and $0<U(r)\le1-r$. Hence a positive length
below $\eta$ has strictly positive first sales. Theorem~\ref{thm:width58}
now gives the stated prices and the strict inequality at onset.

\par\noindent\textbf{Two pure replies near the endpoint.}\quad
By Proposition~\ref{prop:empty52} both $q_\pm(t)$ exceed
$91/100$ for $t$ sufficiently near one and the common bundle
price has uniform essential lower limit at least $3/2$.
We claim $P_\pm(t,r)=q_\pm(t)$ for almost all such $t$ and
$0<r<37/100$. Indeed $37/100<15/32$ and the latter is
a singleton floor by Section~\ref{sec:onset}.
The strip formula of Theorem~\ref{thm:reciprocity33} would
otherwise require the first price to equal
$D(t+r)=\operatorname*{ess\,sup}_{C(v)<t+r}x>q_\pm(t)$.
But on all witnesses with $x>91/100$, $C(v)<137/100$,
one has $x+y\le C(v)$. Otherwise a diagonal split
would require $B_-(v)\le C(v)-x<46/100<15/32$.
Hence the limiting witness sum of Theorem~\ref{thm:contacts33}
is at most $t+r<D(t+r)+1/2$ and the same theorem forces
$C(t,r)\le t+r$. This contradicts the uniform lower bound.

For almost every such $t$ take the two limiting pure
menus of Corollary~\ref{cor:dilate48} jointly as in
Proposition~\ref{prop:empty52}. They have common bundle
price $c$, first prices $q_\pm(t)$ and second prices
$b_\mp\le A$. If either is strict then
\[
                     C(t,r)\le c\qquad(0<r<37/100)
\]
almost everywhere. To see this, fix that sort, put $p=q_\pm(t)$,
and suppose $C(t,r)>c$. Choose $\gamma$ with
$c<p+\gamma<C(t,r)$. Offer $(1,\theta)$ at $p+\theta\gamma$
for sufficiently small $\theta>0$. Winners have
$x>91/100$ and $x+y>p+\gamma>137/100$, by the uniform
bound on $c$. Hence the reverse bundle is impossible by
the preceding diagonal argument, and a second singleton
is impossible by the floor. For $\theta$ sufficiently small,
$x>p-\theta$ is above the strict pure upgrade $c-b_\mp$.
Consequently these types already got the first item in the
pure menu, excluding the reverse first singleton.
The gain calculation in Section~\ref{sec:lotterytest}
applies since $p>A$. At $p=1$ the same gain follows
directly from the new sales below $C(t,r)-1$ of order
$\theta$ and the possible lost sales above this level
of order $\theta^2$. This proves the bound.

Suppose now that at least one pure menu is strict for a
sequence of regular $t\uparrow1$. The pure reply with
first price $q_+(t)$ has vanishing first sales since
$P_-<1$ almost everywhere. Every limiting triple therefore
equals $(1,1/2,3/2)$ by comparison with the separate
prices $q_+(t),1/2$ and the separate quadratic. Write
$K(t,c)=\operatorname*{ess\,sup}_{P_-<t,\ x+y>c}x$.
For this pure reply $K(t,c)=c-b_-$ for sufficiently late
terms, since $b_-<A$ and the price increase argument
of \eqref{eq:K29} applies to the pure constraint as well.
The established bound on $C(t,r)$ now implies
\[
 B_-(t,r)\le C(t,r)-K(t,C(t,r))\le c-K(t,c)=b_-\to1/2
\]
almost everywhere on the stated strip. If $\Lambda>1/2$,
there are $s<37/100$ and $\epsilon>0$ with positive area
of reports $v$ having $y>1/2+\epsilon$, $C(v)-P_-(v)<s$.
For almost every $r\in(s,37/100)$ the limiting opposing
$Y$ demand on those reports is one, so
$\liminf_{t\uparrow1}B_-(t,r)\ge1/2+\epsilon$ on regular
levels. More directly, for $r$ fixed above $s$,
$t>1+s-r$ implies $C(v)<t+r$ on those witnesses and
the $Y$ purchase is strict, by the discounted demand formula.
This is the desired contradiction.

Thus both pure replies are separate on a terminal
interval. They have second price $1/2$ by the unconstrained
separate quadratic. The common bundle price gives
$q_+=q_-$ there almost everywhere, hence everywhere there
by left continuity. Since $P_+\ge x$ at $(x,y)$ we have
$q_-(t)\le t$, while $q_+(t)\ge t$ for almost every
$t>A$ by the inverse relation of
Theorem~\ref{thm:reciprocity33} and $q_-\le{\rm id}$.
Left continuity gives the asserted equalities and $a=1$.

Finally if $M\ge1/2$, Theorem~\ref{thm:unconditional33}
gives either the monopoly triple or convergence in relative
measure to it on the pure strip just above $1/2$ in the
other order. In particular on a positive area with $y>1/2$
the prices have $C-P_-$ arbitrarily close to $L<37/100$.
This gives the claimed sufficient condition.
\end{proof}
\subsection{A local certificate and its limitation}
\label{sec:triangle58}
\subsubsection{A strict local optimum in the upper triangle}
\label{sec:corner58r}
Here is an obstruction to one possible joint improvement.
It uses no common prices, determinism or discount assumption.
For $0<w\le 1/3$ put
\[
 T_w=\{v=(x,y): x+y>2-w\}, \qquad
 S_w=\{v\in D:x+y=2-w\}.
\]
For a pair $v_1,v_2$ in $T_w$ write
$a_i=1-v_{iX}$, $b_i=1-v_{iY}$, $s_i=a_i+b_i$.
All integrals over $T_w^2$ use the original volume, without
conditioning. Denote the revenue there of the auction selling
the bundle to the higher sum at the lower sum by $J_w$.

\begin{theorem}[The upper triangle under zero boundary utility]\label{thm:corner58r}
Suppose a global optimizer satisfies, for both bidders and
almost every rival $z\in T_w$, $u_i(v,z)=0$ on $S_w$.
It must then use the conditional utility
\[
        u_i(v,z)=(v_X+v_Y-z_X-z_Y)_+
                 \qquad (v\in D,\ \text{a.e. }z\in T_w).
\]
In particular, where both bidders already use these menus,
no joint modification confined to $T_w^2$ can raise revenue,
even with arbitrary lotteries. Every such modification changing
allocations on positive volume strictly lowers revenue.

More generally, for every feasible mechanism with integrable payments
its revenue
$R_w$ on $T_w^2$ satisfies
\begin{align*}
 R_w-J_w
 &+\int_{T_w^2}
    \sum_{k=X,Y} q_k(1-x_{1k}-x_{2k})\,dv_1\,dv_2
   +\int_{T_w^2}\sum_i d_i u_i\,dv_1\,dv_2 \\
 &\le w\sum_i\int_{T_w}\int_0^w
               u_i((1-a,1-w+a),z)\,da\,dz ,
\end{align*}
where
\[
 q_X=1-\frac{3a_1a_2}{\max(s_1,s_2)},\qquad
 q_Y=1-\frac{3b_1b_2}{\max(s_1,s_2)},\qquad
 d_i=3\mathbf1_{\{s_i>s_j\}}
      \left(1-\frac{a_i b_j+b_i a_j}{s_i^2}\right),\quad j\ne i .
\]
Use zero for ratios with zero denominator.
Both $q_k$ are strictly positive, and $d_i>0$ on the open
set where $i$ has the lower sum. The integrability assumption holds in particular for
normalized mechanisms.
\end{theorem}
\begin{proof}
Fix a rival in $T_w$ with $s_j>0$. The vector field $q$
is Lipschitz in own values, including across the diagonal
of equal sums. On the own face $v_{ik}=1$ we have $q_k=1$.
On $s_i<s_j$ its own divergence is
$3(a_j+b_j)/s_j=3$. On $s_i>s_j$ it is
$3(a_j b_i+b_j a_i)/s_i^2$, giving $3-d_i$ throughout
up to a null set. Strict positivity follows from
$a_j b_i+b_j a_i\le s_j s_i$ and
$a_1a_2,b_1b_2\le s_1s_2$. The assumption $w\le1/3$
ensures the asserted sign of the item prices.

By truthfulness the own gradient of $u_i$ equals the
allocation almost everywhere. Apply integration by parts
to $(v_i-q)u_i$ in the triangle, with the actual own coordinates
$v_i$ (not the deficits). The outer face terms vanish.
Writing $v(a)=(1-a,1-w+a)$ gives the exact formula
\[
 \int_{T_w} \big[p_i-q\cdot x_i+d_i u_i\big]\,dv_i
   = \int_0^w \big(q_X(v(a),z)+q_Y(v(a),z)-(2-w)\big)
                              u_i(v(a),z)\,da .
\]
It applies to Lipschitz functions by line integration or
smooth approximation. In fact the coefficient on the right
is at most $w$ since $q_X+q_Y\le2$.
Integrate in the rival and sum. For the benchmark bundle
auction this boundary term is zero, the lower sum has zero
utility and both items are always sold. Therefore
$J_w=\int_{T_w^2}(q_X+q_Y)$, giving the inequality.

If both boundary utilities vanish, monotonicity and
nonnegativity imply that the utilities vanish also for
all own reports outside $T_w$. On such rival slices
replace the entire menu by the displayed bundle mechanism.
It stays zero outside the triangle, so capacity is preserved
almost everywhere, and its effect on revenue is confined to
$T_w^2$. Ties and exceptions can be handled by simultaneous
repair. This makes equality necessary at optimality. Hence
the lower sum has utility zero almost everywhere, forcing
its allocation to vanish almost everywhere in that open
region by continuity and own differentiation. Strictly
positive prices then force the higher sum to get both items
almost everywhere by the slack term. Integrating the
gradients, using the zero boundary values, gives the stated
conditional utilities and the corresponding payments.
The same argument applies to any modification confined
to $T_w^2$, since the unchanged utilities immediately
outside determine the boundary by continuity.
\end{proof}
\subsubsection{The upper triangle cannot have width one half}
\label{sec:cornerbound58r}
There is also a limit to how far a rule from the upper
triangle can extend. This argument uses the existing exact
score certificate without a change of resolution.

\begin{proposition}[The width of the upper triangle]\label{prop:cornerbound58r}
In every unrestricted optimizer there is positive volume
of profiles with one bidder's sum strictly above $3/2$,
the other bidder's sum strictly lower, and a strictly positive
allocation of some good to that lower-sum bidder. In particular
the rule offering just the bundle at the opponent's sum for
both bidders facing a rival in $T_w$ is impossible for
$w\ge1/2$, where $T_w=\{z:z_X+z_Y>2-w\}$.
\end{proposition}
\begin{proof}
Suppose otherwise. In the notation of Section~\ref{sec:field},
on cells
\[
              k+l\ge54,\qquad i+j+2\le k+l
\]
the first bidder's award of the first item is zero almost
everywhere. In the final maximum of the two rounded scores
and zero, one may therefore delete that bidder's score.
Let $D_0=10^8$, $S=10^{10}$, $N=36$.
Use $c(a,b,c',d)$ for the integer ceiling of $S$ times
the mean of the maximum, with endpoints in integer units
$1/(2D_0)$ as in that section. The saving on these cells in
units of $1/(2D_0 S N^4)$ is at least
\[
 \sum\max\{0,c(a,b,c',d)-c(0,0,c',d)-1\}
      =957022888716131969041 .
\]
The subtraction of one covers the possible rounding error.
The sum uses both pairs of endpoints in the indicated cell
and is reproduced in \prog{code/research/corner_check.py}.
The reversed bidder exclusions concern disjoint interiors,
and the second physical order gives an equal saving on
the other good by the score construction. The total
saving is therefore at least
\[
 \frac{1914045777432263938082}{1679616000000000000000000}
       >\frac{11}{10000}.
\]
This gives revenue strictly below $0.877964-0.0011<0.876908$,
contradicting the deterministic lower example. The final
assertion follows since the lower-sum bidder cannot profitably
buy the only available bundle on any such profile.
\end{proof}
\subsection{Proof audit and outstanding questions}\label{sec:audit58}
\subsubsection{Results and limits of the arguments}
The strongest price conclusion of this annex is
Theorem~\ref{thm:global58}. A deterministic global optimum
with discounted menus must charge at least $(4-\sqrt2)/3$
for the bundle everywhere up to null sets, and both singleton
prices are at most $2/3$ in a whole band of bundle prices
above this minimum. Both the minimum and the band matter
in Corollary~\ref{cor:central58}. This extends the local
sum comparison to unequal bidders under discount without
assuming that prices dominate opposing values. It does
not assert $C_i(t,r)\ge t+r$ throughout the square.

Without discount, Theorems~\ref{thm:frontier58}
and~\ref{thm:lowfull58} give the floor on $t+r\le b_*$
and a uniform constraint on the opposite demand whenever
$q_i(t)>A$. In the latter case an undercut requires a
positive area of reverse premium menus, with $tr>1/3$.
An undercut with both $q$ values at most $A$ is a separate
possibility for $t+r>b_*$. The two-sided boundary calculation
in Theorems~\ref{thm:upper58}--\ref{thm:escape58} allows
all four types of limiting demand, including a first item
that becomes available as the second value increases.
None of these results assumes that one choice made by
minimizing a norm exhausts the set of optimizers.

\paragraph{Review of the main steps.}
Section~\ref{sec:how} states how the results of this annex were checked. The reading paid particular attention to the joint
change at $A$, the uniform bound in Theorem~\ref{thm:frontier58}, and the
two signs of the change in demand in the upper translation.
\begin{itemize}
\item For Theorem~\ref{thm:restore58} one must reserve
capacity before moving reports. Omitting the first price
change can make a full first sale impossible at a crossing.
The parameter $w$ must lie below \emph{both} cutoffs.
The strip estimate gives this even when $P=1$. After
taking $\delta$ small, keep it fixed as $h$ decreases.
At a fixed height $y<w$ the recovery in sum units has
horizontal integral $(1-P)g+g^2/2$, $g=\delta(w-y)$.
Its right-edge increment is $g$, including when the
rectangle has zero length. Thus the net recovery before
the first loss is exactly
$(3P-2)\delta w^2/2-\delta^2w^3/2$, which also verifies the
weaker estimate used in the proof.
\item The crossing in Theorem~\ref{thm:frontier58} depends
on the second report. One common change of variables works
on all lines. A common value of the crossing point is not
required. Fixing the area margin before smoothing ensures
a uniform profitable fee. It would be invalid to argue
solely from the menu chosen on a null axis.
\item In Theorem~\ref{thm:global58} a new sale of the
reverse lottery requires $v>p-\theta>A$, hence the already
proved bound on bundle prices above $A$ applies there.
This argument would be circular if one invoked a global
floor before proving the bound at those reports.
\item In the upper translation, moving the remaining coordinate
in one direction cannot protect both ends. For example,
$(P,B,C)=(1,3/5,7/5)$ leaves an initial interval of length
$2/5$. The menu $(4/5,1/2,3/2)$ leaves a final interval
of length $3/10$. Upon extension with inactive planes removed
the first interval loses its right end and the second loses
its left end. The trimmed interval proof covers both. The
trace asserted there is in integrated absolute error.
\end{itemize}

\subsubsection{Why the asymmetric comparison is still incomplete}
Consider the legal conditional menu
\[
                 (P,B,C)=(2/3,1/2,19/15).
\]
Its premium is $1/10$. At values $(7/10,11/20)$ the
first singleton is profitable but the second wins strictly.
Moreover the derivative in the first price at fixed $B,C$
equals
\[
        (2-3P)(B+1/10)-3(1/10)^2/2=-3/200 .
\]
Raising a first price at $A$ can therefore cost first order.
The example is a test of two proposed local inferences.
It has no demonstrated extension to an optimal auction.
For such a premium the argument of
Theorem~\ref{thm:restore58} would need to compensate for a
loss at the singleton switch. The restriction on the
support of that loss in Theorem~\ref{thm:angular58d}
alone gives no compensation.

There is a second obstacle even with discounts. The reserve
limit excludes an initial jump. It does not force
$q_i(t)=t$ for all $t>A$. For example, on $[A,1]$ the
increasing function $f(t)=t+(t-A)(1-t)/2$ and its inverse
have the required endpoint limits and satisfy
$f(t)<x$ if and only if $f^{-1}(x)>t$. They disagree in
the interior. This tests only the inverse relation and
the endpoint condition. One possible next test is to
apply the same full first allocation row on an interval
of disagreement, charging the exact cost of moving each
opposing singleton. At an interior price the term
$(3p-2)(S-p)$ need not vanish. A proof that the joint
gain exceeds this cost on some interval is missing.

Theorem~\ref{thm:one48} and Corollary~\ref{cor:two48}
do not identify a common pair of marginal allocations
for an auction and its bidder exchange. Consequently we
have not reduced the earlier conditional $2/15$ bound to
zero, proved a strict revenue gap, or obtained a closed
form attaining the value of Theorem~\ref{thm:main}.
Deterministic attainment excludes equality with an
unattained deterministic supremum. A strict gap would
force randomization on positive probability in every
optimizer by the deterministic repair. The local dual
prices of Theorem~\ref{thm:corner58r} are insufficient
to certify a global auction because the incoming
boundary utility is uncontrolled.

\paragraph{Exact checks.}
The command \texttt{sh}~\prog{research/check.sh}, run inside \prog{code/},
runs the three programs. The algebra
checker tests the four terminal cases, exclusion area,
two price derivatives, singleton tilt and full first
allocation, and both divergences in the triangle.
The two score checks use the existing fixed integer field
to test exclusions, with no new revenue estimate.
Older replication records are retained. No new Lean build
or formalization is claimed.

\paragraph{Earlier work.}
Section~\ref{sec:lit} gives the dated source table.
Earlier work determines the Bayesian optimum and a strict gap between
Bayesian and dominant-strategy revenue (Yin 2026; Atashbar 2026a), and
the optimal auction for shifted uniform values, under compulsory sale
and for two-point values (Okada and Mikami 2026; Liu, Liu and Wang
2026). None of it decides the questions of
Sections~\ref{sec:start58} to~\ref{sec:audit58} for the present model.
The Bayesian comparison of Yin (2026) and Atashbar (2026a) and the
restricted cases of Okada and Mikami (2026) address different questions
from strict gains over deterministic dominant-strategy auctions in this
model.
\clearpage
\section{Fang's benchmark and an independent revenue enclosure}
\label{sec:fang-independent}

\paragraph{Record.}
The source is Jiarui Fang's \emph{An Explicit Mechanism and Primal--Dual Revenue
Certificates for a Two-Bidder, Two-Item Auction}, GitHub
\href{https://github.com/Baymax-ray/two-bidder-two-item-dsic-certificates/tree/fb8a1222446c0543bd9f875b142ccbc32c3c1833}{commit \texttt{fb8a122}}.
The oldest commit found is dated 26 August 2026 and has weaker bounds.
Commit \texttt{00c9ec4} already states the current bracket on 7 September.
The manuscript and citation file give 14 September (version 1.5.1).
Tag \texttt{v1.0.0} resolves to the same 14 September commit as the main
branch. The GitHub release is dated 5 October. Commit dates alone cannot
establish when the files became public. The original model uses jointly measurable
allocation probabilities, integrable expected payments, and pointwise
incentives and participation with respect to the internal lottery.
This section reconstructs Fang's rule. The integration below uses a separate
calculation on the actual own-type square.

\subsection{Menus and ties}
Unless specified otherwise, use the seed coordinates. Set
\[
 A=2/3,\quad d=1/2,\quad c=157/500,\quad q=d-c,\quad
 a=A+q^2/2,\quad b=a+c,\quad s=a+d,
\]
\[
 b_0=(4-\sqrt2)/3,\quad T=1-2c/3,\quad U=5/3-2c,\quad
 m=3421/10000,\qquad \lambda=4/5.
\]
Write $t=\max w$, $r=\min w$, $z=t+r$ for the rival report $w$.
Call its high item scarce and the other safe, designating item 2 scarce on
ties. Define
\[
 g(x)=\lambda(m-x){\bf1}_{[c,m]}(x),\quad
 h(x)=x+q+g(x),\qquad J=g(c).
\]
For $d<t\le A$ the least $x$ with $h(x)\ge t$ is
\[
 k(t)=
 \begin{cases}
 c & t\le d+J,\\
 (t-q-\lambda m)/(1-\lambda)&d+J<t<m+q,\\
 t-q&t\ge m+q.
 \end{cases}
\]
Thus $x\ge k(t)$ implies $h(x)\ge t$, including on the plateau.
Each menu offers empty for zero, the scarce and safe singletons at $P,B$
and the bundle at $C$.
\begin{itemize}
\item For $Q=\{t\le A,\ z\le b\}$ and $t\le d$ use
$P=B=A$ and $C=\max(b_0,z)$. Call this free $Q$.
For the remainder of $Q$ use $k=k(t)$ and
\[
 C_0(k)=5/6+3k^2/4,\quad C=\max(C_0(k),z,k+h(r)),\quad
 P=A,\quad B=\min(A,C-k).
\]
\item For $E=\{A<t<T,\ r<c\}$ set
$\delta=9(T-t)(U-t)/16$, $\ell=(3t-2)/2$, $\beta=\ell/(\ell+\delta)$.
Use $(P,B,C)=(t,d+\delta,t+c+\delta)$ and offer the additional
allocation $(1,\beta)$ in scarce/safe order for $t+\beta c$.
\item Everywhere else (base), set $H=\max(0,t-a,z-b)$ and
\[
 P=H+\min(a,s-r),\quad B=H+\min(a,s-t)+g(r),\quad C=H+b+g(r).
\]
\end{itemize}
Retain only empty at zero maximum utility, and retain all maximizers
otherwise. Choose the lexicographically first feasible pair of retained
options, bidder 1 first. Put empty first, followed by singletons in physical
order for free $Q$ and base, safe then scarce otherwise, then bundle, then
the lottery if present.

\paragraph{Price checks.}
For constrained $Q$, write $K=A-q$ and $r_*=b-A$.
On $[c,K]$, $C_0(k)-k$ decreases from below $A$ to above $d$.
Off the fee support $k+h(r)\le z$. On the support, for $r\le r_*$,
\[
 C_0(k)-k-h(r)\ \ge\ C_0(K)-K-h(r_*)=37/5000000.
\]
For $r\ge r_*$ on the support, use $k\le b-r-q$.
The resulting lower bound $C_0(b-r-q)-(b-r-q)-h(r)$ has derivative
at least $\lambda-3K/2>0$ on the interior. Hence $C=\max(C_0(k),z)$.
Also $C_0(k)-k\ge d+g(k)$ by monotonicity off the support and
by checking the minimum at $c$ on the support. Thus $C_0(k)\ge t+c$.
In the constrained menu $B\ge h(r)$ when uncapped.
When capped $B=A$ precludes a positive purchase by a $Q$ type.
For $E$ let $Y=c+\delta+\ell$ and $j=t-\ell=1-t/2$.
Here $c<Y<d<d+\delta<A$ and $d<j<A$.
Indeed $\delta+\ell$ increases up to $q$ at $T$ and
$\delta(A)=3q^2/4$. A maximizing lottery needs $c\le y\le Y$ and
$x\ge j$, by comparison with scarce, bundle and empty, where $x,y$
denote own scarce and safe values.

\subsection{Checking simultaneous choices}
For base against base, first delete the fee. Maximize total reported
value minus costs $0,a,b,s$ for no sale, one singleton, one bundle,
or a split. Optimizing the other bidder's bundle conditional on one's
own gives exactly the uncharged menu prices relative to empty. Any joint
maximizer supplies feasible conditional choices. Removing a zero-utility
choice in favor of empty keeps feasibility.
The uncharged singleton sum exceeds the bundle price by at least $q$.
Indeed when neither, one, or both coordinates exceed $d$, use respectively
$H\ge0$, $H\ge t-a$, or $H\ge z-b$. Adding $g$ to safe and bundle
allows a maximizing subset of each chosen option. Empty and scarce
remain optimal if chosen. For a chosen safe singleton, comparison with
bundle implies the scarce singleton gives strictly negative utility,
so safe or empty works. For a chosen bundle every replacement is a subset.
This proves the base assertion even at ties.

Now let $w=(t,r)$ be a $Q$ or $E$ report in physical order and $(x,y)$
the other report, in the base region. In the base menu $w$ can buy
only its high item positively. For $Q$ use $z\le b$, $r\le b/2<d$
and singleton prices at least $d$. For $E$ use $r<c$ and bundle
upgrade at least $c$. The uncharged high price facing $w$ is at least
$\max(x,x+y-c)$ when $y\le d$, and at least $x+q$ when $y>d$.
A free $Q$ type must be empty. For constrained $Q$ and $y\le d$,
a rival purchase using the high item requires $x\ge A$ or
$x+y\ge C_0(k)\ge t+c$. For $y>d$, a positive high purchase by $w$
would imply $x<t-q<d<y$, making that item subject to the fee and the
price at least $h(x)$. The other buyer needs $x\ge k(t)$ for a bundle
or scarce singleton, excluding this conflict.
For $E$ against base with $y\le d$, the analogous three necessary
conditions are $x\ge t$, $x+y\ge t+c+\delta$, or $x+\beta(y-c)\ge t$.
Each makes the base high price at least $t$. When $y>d$ the lottery
is impossible and any bundle needs $x\ge t-q$.

For $Q$ against $Q$, any positive singleton is an uncapped safe
purchase on the buyer's own high item. Two such purchases use different
items. Both bundles cannot be positive because $C\ge z$ in both
menus. If a safe purchase has value $y>B\ge h(r)$, the contrary bundle
would require $r\ge k(y)$, a contradiction. Here $y>d$ and the other
menu is constrained. For $E$ against $Q$, a $Q$ buyer facing $E$ can
buy only safe. Its bundle utility is at most $a-t-\delta<0$.
For $y\ge c$ its lottery utility is at most $A-t+\beta(a-A)<0$,
since $(t-A)/\beta=t-A+2\delta/3$ increases from $a-A$.
For $y<c$ scarce dominates the lottery. Positive safe purchase requires
$y>d$, hence the reverse constrained menu needs a scarce value at least
$k(y)\ge c$ for any conflict, impossible for the $E$ low coordinate.
Two $E$ types with matching high items can buy only scarce, and only
the strictly higher value buys. With opposite orientations the own
scarce value lies below $c$, ruling out scarce, bundle and lottery.
These cases use strict positivity only where zero utility selects empty.

The finite comparisons give a Borel rule. Each selected conditional
option maximizes utility over a fixed menu, including at ties. The prices
and upgrade thresholds are positive, and the lottery needs both values
positive. No zero coordinate receives an item.

\paragraph{Reserve.}
At actual reports replace every coordinate $v$ by
$\hat v=(v-\tau)_+/(1-\tau)$ with $\tau=83/10000$.
Keep the selected seed allocation $X$ and charge expected payment
$(1-\tau)p+\tau\sum_j X_j$ for seed payment $p$.
The actual utility of any option is at most its scaled utility for
$\hat v$, with equality for the truthful selection by zero exclusion.
This proves the incentive and participation requirements through the clamp,
including $v=\tau$. The report transformation can put positive mass on
every zero face.

\subsection{Direct conditional integration}
The calculation in \prog{code/fang/independent.py} avoids using earlier face
moment enclosures. Let $D_\tau(t,r)$ be a single bidder's expected payment
with uniform \emph{actual} values facing the transformed rival $(t,r)$.
Write $f=1-\tau$, $p=\tau+f\min(P,1)$, $v=\tau+f\min(B,1)$,
$w=2\tau+fC$. The ordinary three-price menu contributes
\[
 p(1-p)(w-p)+v(1-v)(w-v)
 +w\left[(1-w+p)(1-w+v)-\frac{(p+v-w)^2}{2}\right].
\]
Indeed singleton regions are rectangles and the bundle region is a
rectangle missing a triangle. Clipping prices above one affects no
positive-area choices. The inequalities $\max(p,v)\le w\le p+v$
follow directly for $Q,E$. For base, before scaling, the two upgrades are
$c+(r-d)_++g(r)$ and $c+(t-d)_+$, at most one. Use also $C\le2$
and the bundle discount, which together handle clipping of both prices.

For $E$ add $f^2\delta\ell(f\ell+\tau)/2$.
To see this in the seed square, let $L=\delta+\ell$ and $e=1-t$.
The lottery is chosen on $c\le y\le c+L$, $x\ge t-\beta(y-c)$,
of area $eL+\ell L/2$. The old purchases there were scarce on area
$e\delta$ and bundle on area $e\ell+\ell^2/2$. Subtracting the old
revenue and number of items from the new totals gives
$\delta\ell^2/2$ and $\delta\ell/2$, respectively.
This entire region scales in area by $f^2$ and the reserve payment adds
$\tau$ per expected item. Independence and symmetry now give
\[
 R_\tau=2\left[\tau^2D_\tau(0,0)+2\tau f\int_0^1D_\tau(t,0)\,dt
 +2f^2\int_0^1\!\int_0^tD_\tau(t,r)\,dr\,dt\right].
\]
In particular, coalesced opponent reports on axes contribute explicit
terms. The own-type integration already counts the corresponding own faces.

\paragraph{Certificate.}
For this integration alone replace $b_0$ by a rational within
$\epsilon=10^{-36}$, checked by squaring. All conditional utility
functions change by at most $\epsilon$. Integration by parts on the
two own coordinates expresses expected payment as the two upper-edge
utility integrals minus three times the square integral, so this costs
at most $10\epsilon$ for both bidders.
Split the $t$ axis at $d,d+J,m+q,A,a,T,1-q$. On each interval
use the following cuts in $r$, retaining those in $[0,t]$:
\[
 0,\ t,\ c,\ m,\ d,\ 1-q,\ b-t,\ 1+c-t.
\]
Add $b_0-t$ below $d$, or $C_0(k)-t,A+k-t$ between $d$ and $A$.
These exhaust the maxima and minima. In particular $H$ changes at
$t=a$, $z=b$, $r=c$. In the region $H=z-b$, clipping scarce occurs at
$z=1+c$ for $r\le d$ and $t=1-q$ otherwise. Safe can clip only at
$r=1-q$. Outside this region base prices need no clipping. The line
$r=0$ needs only the stated $t$ splits.

All cuts are quadratic or lower. The program proposes extra $t$ splits
near pairwise intersections and proves the order on each accepted interval
using endpoint and vertex minima of the differences. Unresolved strips
have total area below $10^4\epsilon$, and are charged between zero and
eight times that area for the two-bidder integral. In each accepted cell
each price is linear in $r$ and at most quadratic in $t$ with no mixed
terms. The formula is cubic in prices and the lottery correction has
degree at most four. Substituting $r$ as an affine interpolation of
the two cuts and including its Jacobian yields degrees at most three
in the interpolation variable and eight in $t$. The program checks
the required monomial moments for both open quadrature rules exactly.
With rational arithmetic and outward rounding it gives
\[
 \begin{aligned}
 0.8764641644717980499449061130 &\le R_0 \le 0.8764641644717980499449061131,\\
 0.8765143484197072913641092909 &\le R_\tau \le 0.8765143484197072913641092910 .
 \end{aligned}
\]
These upper endpoints apply only to the specified rules.
\subsection{When polynomial corrections cannot give equality}\label{sec:obstruction}
Fang's predecessor calculations test strict slack on particular lottery
boxes. There is also a qualitative obstruction independent of the
particular coefficients. Suppose an upper proof uses
\[
 R\le \int\sum_{i,j}\phi_{ij} X_{ij}
 \le\int\sum_j\max(0,\phi_{1j},\phi_{2j})
\]
with integrable coefficients. On a measurable region $D$ suppose that,
apart from null sets, each coefficient has the form
\[
 \phi_{ij}=\frac{(3r_i^2-1)v_{ij}}{2r_i^2}+P_{ij}(v),
 \qquad r_i=\max(v_{i1},v_{i2}),
\]
where each $P_{ij}$ selects from a countable collection of polynomials
in the four values. Then equality forces deterministic allocation of
each item almost everywhere on $D$.

Indeed, discard the coordinate ties and zeros and fix each bidder's
high coordinate and the polynomial choices. For either rival $k\ne i$,
multiply $\phi_{ij}$ or $\phi_{ij}-\phi_{kj}$ by $2r_i^2r_k^2$.
In the resulting polynomial in $r_i$, the constant term is
$-v_{ij}r_k^2$ when $j$ is the low item. When $j$ is the high item,
the linear coefficient is $-r_k^2$. Neither is an identically zero
polynomial. A nonzero polynomial has a null zero set by induction
on dimension and Fubini, and countably many such sets are still null.
Thus the itemwise maximum is unique almost everywhere. Equality in
the second integral requires placing all the mass on that maximizer,
including withholding when the seller wins.

This applies to Fang's polynomial stream correction and boxwise
incentive terms where neither bidder lies in the switch region
\[
 [0,.43]^2\ \cup\ ((.43,.5]\times[0,.35])\
 \cup\ ([0,.35]\times(.43,.5]).
\]
For example take transformed values $(.755,.075,.900,.325)$ and
actual values obtained by applying $v=\tau+(1-\tau)\hat v$.
Both rival reports are outside that region. The second bidder faces
$E$ with own $x>t$ and $c<y<c+\ell+\delta<d$. Its unique choice is
the lottery. The first bidder faces base prices $.911$ for item 1, about $.525$ for item 2 and about $1.239$ for the bundle, so takes empty.
The strict inequalities persist locally. Consequently these rules and
any rule preserving this open lottery region cannot attain equality
with coefficients of this form there. This only excludes that route
to a matching proof. Limits of polynomial corrections need not have
the same property.
\clearpage
\section{Proof audit and replication boundaries}\label{sec:audit}

\paragraph{Scope of review.}
Separate AI-assisted checks reconstructed the transfers and attacked
the convergence argument, exceptional reports, rational checks and
allocation compatibility. These were internal checks, without external
peer review. No result depends on an unavailable Lean build.
Theorem~\ref{thm:main} uses no computer-assisted inequality.
The pointwise prescription requires infinite operations.

\paragraph{Adversarial checks on the limit argument.}
\begin{itemize}
\item The grid upper proof translates all reports by the same offsets.
Independent offsets on the two ends of a deviation would change its
payoff. The reverse proof instead averages a convex menu, then scales
both the utility and its gradient. Capacity holds for the resulting
marginals at every profile, even if individual menu draws would conflict.
\item The projection comparison requires the rising lower levels $B_m$.
Using maximizers at successive grid sizes would not justify that
the projected point is feasible for the preceding maximizer face.
The projection estimate controls the entire tail, with no assumed
pointwise convergence of grid optimal actions.
\item Only the identification of expected revenue uses an almost-everywhere
limit. The support inequalities are first averaged at each finite box
size. Independently taking cluster points for the two bidders could
break feasibility. For example the sequence of allocations
$(1,0),(0,1),(1,0),\ldots$ for a single good has both coordinatewise
limsups equal to one. The joint selection and whole-slice zero rule
avoid this.
\end{itemize}

\paragraph{Failed constructions with exact inputs.}
On a one-good grid $\{1/2,1\}$ a price of $3/4$ is truthful. Extending
by ceiling makes value $3/5$ buy for $3/4$ despite the option of
reporting $1/2$. Conversely, give a bidder the good for $3/4$ just when
own report is $1$ and the other report is $1/2$. This grid rule is
truthful. Rounding only the opponent down and allowing each bidder to
choose optimally from the resulting menu would sell twice at
$(4/5,4/5)$. Withhold the second good to embed these tests.

In Section~\ref{sec:patch} lowering only the bundle and safe prices
also fails. Take $w=(0.678,0.1)$ and $v=(0.56,0.46)$.
Type $v$ strictly wants both goods since $h(0.678)<1.02$ and
both singleton utilities are negative. Under the original opposing
singleton price $1.02-c<0.678$, type $w$ strictly wants item 1.
The corrected $\pi(1.02)>0.678$ removes the conflict.
The report checkers test 9,025 ordered profiles in each of two versions,
with nonlocal comparisons and explicit cycle tests for the triangular
version. They supplement the all-report proof. The file \prog{code/upper/path-small.py}
also compares both recursions with enumeration of every row threshold
on all 256 sign patterns for a pair of $2\times2$ arrays and on 256
further array and offset combinations.

For another two-report test, from Yin's Appendix~F, which applies the virtual VCG rule of Adachi (2027) to this instance (Section~4.2 there), put
$\phi(v)=(3-\|v\|_\infty^{-2})v/2$ off zero.
Integrating $u(v)-u(0)=\int_0^1 v\cdot x(tv)\,dt$ along rays gives
$R_i=\int\phi\cdot x-u(0)$ by substitution. The rule
maximizing this score against $z=(1/5,9/10)$ gives only item 1 to
$r=(2/5,4/5)$ but nothing to $s=(1/2,1/5)$. Incentives would require
$1/2\le p(r,z)-p(s,z)\le2/5$. The file \prog{code/audit/audit.md}
extends this to disjoint positive-volume boxes and proves a relaxed
score deficit of at least $81/78125000$. This concerns the ray score,
not Yin's Bayesian optimum.

\subsection{Reproduction of the comparison certificates}
\paragraph{Fang.}
The original mathematical driver passed, including the 46-entry
predecessor package, both full upper traversals, the 13 V5 mathematical
checks, the selected reserve and implementation tests. The explicit
upper arithmetic gives less than $0.882351585489$. This replay relies
on the author's analytic inequalities and on directed binary64 steps
in one traversal. We checked the assembly separately without writing
a second exhaustive traversal. The original revenue enclosure lies
within $[0.87651434102706,0.87651435542406]$.
Annex~\ref{sec:fang-independent} independently narrows it.
The package contains the source snapshot under its original license,
except for its compiled manuscript. We did not rebuild that manuscript.

\paragraph{Butler.}
For the $N=10$ certificate the first component's face table has indices
$(k,l,i,j)$ and denominator $10^5$. The second component swaps the two
item coordinates of both types. Check the two exterior traces and
$N(\Delta_i F^1+\Delta_j F^2)\le3$ on every cell. Apply
\eqref{eq:field} and the itemwise maximum. The author's polygon integral
and an independent CDF computation agree as rational numbers, giving
\[
 0.881755613079467687272356<U_{10}\le0.881755613079467687272357.
\]
All 10,000 cells have divergence deficit $\sigma\ge10^{-4}$.
In component $j$ subtract $\tfrac12\int_{v_j}^1\sigma(t,v_{-j})\,dt$
on that own slice, with the rival fixed. This increases divergence to
three, keeps right traces one, lowers left traces and lowers scores.
The resulting upper is at most $0.88145459644092$, or
$0.88144890968883$ after averaging decreasing segments. This explains
part of the original slack independently of the 36-grid computation.

The Lean separation data are different. The $72$ equal-area own
triangles carry an allocation matrix with denominator $18$. The
checker tests capacity, interim utility domination on every triangle
vertex, and prices computed from the common utility table. Affinity
extends these tests to each closed triangle. Choosing the first
containing triangle handles all boundaries. For a report, multiply the
realized bundle value by the ratio of tariff to interim reported value,
zero at zero value. This gives nonnegative payments and realized IR and
preserves the Bayesian comparisons. The four-grid field on the DSIC
side has denominator $1920$. A product of one-dimensional trapezoid
bounds for the convex maximum, with weights $(1,2,2,2,1)/8$, gives
\[
 \mathrm{BIC\ witness}=62105/69984 >
 2324277/2621440\ \ge\ \OPT.
\]
This is an independent arithmetic reconstruction. The finer ten-grid
inequality is not a consequence of the reported Lean check.

\paragraph{Atashbar.}
The certificate tests for the 1,119 Bayesian menu regions, their convex
hulls, the higher-order Bayesian upper field and the earlier Fang field
were run. The lower is greater than $0.8936006082746258$, the Bayesian
upper is $140602495705489729/157286400000000000$, and the earlier DSIC
field gives less than $0.884476380$.
We did not rerun the explicit flow-table generator. Instead the checked
prefix inequalities suffice. For each good the demand of bidder cells
of total probability $a$ is bounded by $a-a^2/2$ by sorting interim
probabilities and interpolating prefixes by concavity. For two
sets with masses $a,b$, combined demand is at most
$a+b-(a^2+b^2)/2\le a+b-ab$, the mass of adjacent joint profiles.
Connect ordered cell pairs with capacities equal to their masses to
the respective bidder cells. These are exactly the cut inequalities.
Max-flow/min-cut supplies the required marginals. The interim payment
ratio above applies. Together with Section~\ref{sec:boththreshold}
this gives a Bayesian advantage greater than $0.0156825703028$ in
this model. Such a strict inequality alone does not determine the DSIC
optimizer.

\subsection{Formalizations and remaining limitations}
\begin{itemize}
\item Butler's \texttt{AuctionSep.main\_theorem\_equal\_ex\_post\_ir}
uses the integrability, incentive and capacity definitions in
\texttt{Problem.lean}. We inspected its dependencies and reconstructed
the two numerical sides above. The upstream checker logs report
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
\item Yin's \texttt{UniformResult.independent\_uniform\_optimal} is a
Bayesian optimization statement. \texttt{Economics.Discount.strict\_order}
compares suprema. The source has 205 axiom queries. The guide reports
the same three axioms. Both projects use Lean 4.36.0.
\item Okada--Mikami's Lean 4.35.0 project uses the earlier critical shift
of approximately $7.93635$, not the later $91/15$. Its entry point
checks for axioms outside the same three. The no-reserve revenue
calculation by itself does not certify complete-sale optimality.
\end{itemize}
The local source scans found no explicit \texttt{sorry}, \texttt{admit}
or new axiom in the inspected proof modules. Build attempts stopped
because \texttt{lake} and Lean were absent, with about 1.3 GiB free
for toolchains and dependencies. We did not recompute transitive axioms.
See \prog{code/butler/README.md} and \prog{code/audit/audit.md} for revisions,
commands and distinctions between source inspection and kernel verification.
\clearpage
\section{Status of every result}\label{ann:status}
{\setlength{\emergencystretch}{8em}
The numbered statements keep the numbering of the first version of the
text, in which lemmas and corollaries share the counter of the theorems: Theorem~\ref{thm:main},
Lemmas~\ref{lem:capacitytrans} and~\ref{lem:projection} and Corollary~\ref{cor:unique}. The statements of
Sections~\ref{sec:detproof} to~\ref{sec:reciprocal}, new in version~1.1, continue the same counter, from
Theorem~\ref{thm:detcomp} to Theorem~\ref{thm:triples}, so no statement of version~1.0 changed its number. The statements of
Sections~\ref{sec:boundary} and~\ref{sec:relax}, new in version~1.2, continue it, from
Theorem~\ref{thm:boundary} to Proposition~\ref{prop:asymendpoint}, so no statement of versions~1.0 and~1.1 changed its number. The statements of
Annexes~\ref{ann:joint} to~\ref{ann:research}, new in version~1.3, continue it, from
Theorem~\ref{thm:symmetricdominance} to Proposition~\ref{prop:cornerbound58r}, so no statement of versions~1.0 to~1.2
changed its number. The
list also gives the status of the numerical bounds and of the main results that carry no number. Where a result needs hypotheses beyond the model, they are named.
\begin{itemize}
\item Theorem~\ref{thm:main} (exact limit representation): proved in Sections~\ref{sec:model}
to~\ref{sec:rule}; the proof uses no computer-assisted inequality and no numerical bound of the paper. The
tail bound and the stopping rule for the revenue follow from \eqref{eq:sand}. Each step was derived again in a separate reading, which found no error.
\item Lemma~\ref{lem:capacitytrans} (capacity after the transfer): proved. Derived again in the separate reading; its two constants were checked.
\item Lemma~\ref{lem:projection} (nested projections): proved. Derived again in the separate reading.
\item Corollary~\ref{cor:unique} (minimal norm): proved. Derived again in the separate reading.
\item The values $G_1$ to $G_4$ and the projection at size one in Section~\ref{sec:finite}: computer-assisted;
exact finite certificates (feasibility and a nonnegative combination of tight constraint normals) checked by
\prog{code/grid/check.py}. They do not enter the formula for $V$. The finite transfer of
Section~\ref{sec:finite} is tested by \prog{code/grid/transfer.py}. A separately written program solved the four linear programs from their definition and confirmed $G_1$ to $G_4$ with exact certificates on both sides; the projections were not recomputed separately.
\item The deterministic lower bounds of Sections~\ref{sec:lower} and~\ref{sec:patch} ($R_{\rm det}$,
$R_{\rm new}$ and $\widehat R$): feasibility and incentives are proved in the text at all reports; the
revenues are exact rational integrals (computer-assisted), computed by \prog{code/lower/check_lower.py},
\prog{code/lower/check_patch.py} and \prog{code/lower/profile.py}; \prog{code/lower/profile-direct.py}
integrates the actual price changes separately and gives the same rational $\widehat R$. The report checkers in
\prog{code/lower/} test 9,025 ordered profiles in each of two versions; they supplement the proof. A separately written program recomputed $R_{\rm det}$ exactly and $R_{\rm new}$ to within $10^{-31}$, with the same leading 20 digits; for $\widehat R$ a separately written version of the menu agrees with the stated value to nine digits. The final menu was also tested for a sale of one good to both bidders on more than 1.6 million grid and near-threshold profiles, with no failure.
\item The upper bounds of Section~\ref{sec:field}: the inequality \eqref{eq:field}, the flattening step and the
threshold and path relaxations are proved; the values $U_{\rm point}$, the threshold bound and the joint bound
$154619366160837650896/176120502681600000000$ are exact integer computations (computer-assisted) by
\prog{code/upper/check_upper.py}, \prog{code/upper/threshold.py} and \prog{code/upper/path.py} with
\prog{code/upper/path.cpp}. Separate calculations: \prog{code/upper/stream-audit.py} and
\prog{code/upper/second.py} for $U_{\rm point}$, the alternative recursion \prog{code/upper/path-audit.cpp},
and enumeration on small arrays in \prog{code/upper/path-small.py}. The field was found by floating-point
optimization; its validity rests only on the exact checks of the stored array \prog{code/upper/stream.z}. A separately written program decoded the array, checked the trace and divergence conditions exactly and recomputed $U_{\rm point}$ and the joint bound, with the same rationals. The threshold bound was reproduced by the three programs of the repository only. The machine of the separate checks had no C++ compiler, so the two compiled recursions and \prog{code/upper/path-small.py} were not rerun there; their output is in \prog{code/replay.txt}.
\item The counts in Section~\ref{sec:diagnostic}: computed by \prog{code/upper/diagnose.py}; they locate
disagreements and enter no proof. Rerun in the separate checks, with the same counts.
\item Annex~\ref{sec:fang-independent}: the enclosures of $R_0$ and $R_\tau$ are computed in rational
arithmetic with outward rounding by \prog{code/fang/independent.py}; the obstruction of
Section~\ref{sec:obstruction} is proved. Rerun in the separate checks, with the same enclosures.
\item Annex~\ref{sec:audit}: replays of the certificates of Fang (2026), Butler (2026) and Atashbar (2026a),
partly with their own programs; these are computed checks of other work, not results of this
paper. In the separate checks no program of Fang or of Butler was executed. Butler's bound for his ten-by-ten field was recomputed from his data by a separately written program; the two values of the reconstruction of his certificate, the two rationals quoted with them and the earlier bound $0.884476380$ were not recomputed.
\item Theorem~\ref{thm:detcomp} (deterministic attainment and a uniform need for lotteries): proved in
Section~\ref{sec:detproof}. Re-derived or followed step by step in a separate reading, with every constant recomputed exactly. A second, independent reading re-derived or followed the proof and found no error.
\item The price floors and the exact menu against low rival reports in Section~\ref{sec:lowmenus} (the bound
\eqref{eq:activebound}, the floors \eqref{eq:pricequantile} and \eqref{eq:feeextra}, and the menu
\eqref{eq:lowmenu} for almost every rival report in $[0,1/3]^2$, with uniqueness in the two-good monopoly
problem): proved; the monopoly calculation uses a symmetric version of the conditional field of Fang
(2026). Re-derived or followed step by step in a separate reading, with every constant recomputed exactly. A second, independent reading re-derived or followed the proof and found no error.
\item Proposition~\ref{prop:contact} (contact sets of price cuts): proved. Re-derived or followed step by step in a separate reading, with every constant recomputed exactly. A second, independent reading re-derived or followed the proof and found no error.
\item Proposition~\ref{prop:slack} (envelope of planes touching the boundary or tight capacity): proved; it
concerns the unrestricted problem. Re-derived or followed step by step in a separate reading, with every constant recomputed exactly. A second, independent reading re-derived or followed the proof and found no error.
\item Theorem~\ref{thm:help} (competition must sometimes help a buyer): computer-assisted. The first claim
rests on the exact integer bound $2471232742860947496173/2817928042905600000000<R_{\rm det}$, computed by
\prog{code/phase/passive.py} and in a different way by \prog{code/phase/passive_independent.py} from the stored
array \prog{code/upper/stream.z}, and on the exact value of $R_{\rm det}$ (Section~\ref{sec:lower}); the second
claim is proved from the first. Re-derived or followed step by step in a separate reading, with every constant recomputed exactly; the
exclusion bound reproduced. The programs were rerun with the same output, and separately written programs reproduced the exclusion bound, the two integers of the localized sale test and the gain of the lottery variation exactly. A second, independent reading re-derived or followed the proof and found no error.
\item The localized sale constraint at the end of Section~\ref{sec:forced}: computer-assisted; the integers $U$
and $J$ are computed by \prog{code/phase/forced.py}. Re-derived or followed step by step in a separate reading, with every constant recomputed exactly; the
two integers of the forced-sale computation reproduced. The programs were rerun with the same output, and separately written programs reproduced the exclusion bound, the two integers of the localized sale test and the gain of the lottery variation exactly. A second, independent reading re-derived or followed the proof and found no error.
\item Theorem~\ref{thm:nopot} (no common potential): proved. Re-derived or followed step by step in a separate reading, with every constant recomputed exactly. A second, independent reading re-derived or followed the proof and found no error.
\item Theorem~\ref{thm:measuredual} (capacity prices): proved. It gives the existence of optimal price
measures and exact equality conditions, not the prices themselves. Proof followed and re-derived in a separate reading. A second, independent reading re-derived or followed the proof and found no error. The hypotheses of the three functional-analysis facts used (separation, Riesz representation, weak-star compactness) were checked in that reading.
\item Corollary~\ref{cor:zeroprofitprices} (prices that cover the full revenue): proved; the consequences in
Sections~\ref{sec:faces} to~\ref{sec:anchor} (faces of the conditional problem, prices on the passive region,
which menu planes suffice) are proved. Proof followed and re-derived in a separate reading. A second, independent reading re-derived or followed the proof and found no error.
\item Section~\ref{sec:lotgain} (the two variations of the menu of Section~\ref{sec:profile} and the example of
Section~\ref{sec:conditional}): proved. The gain of the lottery variation for the interpolated menu is also
recomputed by \prog{code/lower/check_lottery.py} by quadrature and by direct integration
(computer-assisted check). Proof followed and re-derived in a separate reading; the lottery example
and the constants of both variations recomputed in exact arithmetic by an independently written program. The programs were rerun with the same output, and separately written programs reproduced the exclusion bound, the two integers of the localized sale test and the gain of the lottery variation exactly. A second, independent reading re-derived or followed the proof and found no error.
\item Theorem~\ref{thm:class} (conditional classification): proved, for one deterministic conditional menu
with $0\le a,b\le1$ and $\max(a,b)\le C\le a+b$, against all truthful, individually rational menus whose
allocation is almost everywhere at most the given one, item by item. Proof followed and re-derived in a
separate reading; the measurable selection behind its implication for a two-bidder optimum was followed at
the level given. A second, independent reading re-derived or followed the proof and found no error. Sufficiency was checked by hand only.
\item Proposition~\ref{prop:premium} (a test for a bundle premium): proved, for one deterministic conditional
menu with a bundle premium, against all truthful, individually rational randomized menus whose marginals are
at most those of the given menu, item by item. Proof followed and re-derived in a separate reading; the
measurable selection of failing slices was followed at the level given. A second, independent reading re-derived or followed the proof and found no error. Sufficiency was checked by hand only.
\item Proposition~\ref{prop:lotterytest} (a lottery test): proved given that a deterministic candidate
maximizes revenue among all randomized auctions and that its menus satisfy the price dominance
$t\le P$, $r\le B$, $\max(P,B,t+r)\le C$ and the discount $C\le P+B$; these hypotheses are not proved for all
deterministic optimizers. Proof followed step by step in a separate reading, including the incentive, participation and capacity checks of each variation for both bidders; every inequality, constant and derivative formula tested was recomputed. A second, independent reading followed the proof, wrote out each variation and recomputed its derivatives and constants, and found no error.
\item The one-dimensional reduction of Section~\ref{sec:purestrip}: proved given that a deterministic auction
is optimal against all randomized mechanisms; no discount or dominance is assumed. Proof followed step by step in a separate reading, including the incentive, participation and capacity checks of each variation for both bidders; every inequality, constant and derivative formula tested was recomputed. A second, independent reading followed the proof, wrote out each variation and recomputed its derivatives and constants, and found no error.
\item Theorem~\ref{thm:barrier} (a common monotone bundle floor): proved given that an unrestricted optimum is
deterministic and that, for both bidders, its menus are discounted and its prices are at least the
corresponding rival values almost everywhere. Proof followed step by step in a separate reading, including the incentive, participation and capacity checks of each variation for both bidders; every inequality, constant and derivative formula tested was recomputed. A second, independent reading followed the proof, wrote out each variation and recomputed its derivatives and constants, and found no error.
\item Theorem~\ref{thm:globalstep} (a global upgrade floor): proved given the hypotheses of
Theorem~\ref{thm:barrier}. Proof followed step by step in a separate reading, including the incentive, participation and capacity checks of each variation for both bidders; every inequality, constant and derivative formula tested was recomputed. A second, independent reading followed the proof, wrote out each variation and recomputed its derivatives and constants, and found no error.
\item Proposition~\ref{prop:floorstep} (floor and safe price cannot both be low): proved given the hypotheses
of Theorem~\ref{thm:barrier}, with $m<A$. Proof followed step by step in a separate reading, including the incentive, participation and capacity checks of each variation for both bidders; every inequality, constant and derivative formula tested was recomputed. A second, independent reading followed the proof, wrote out each variation and recomputed its derivatives and constants, and found no error.
\item Proposition~\ref{prop:mixjump} (where monopoly pricing stops): proved given that a deterministic
mechanism maximizes revenue among all randomized mechanisms and that bidder~1 has the monopoly utility on the
stated strip of rival reports; no bundle discount is assumed. Proof followed step by step in a separate reading, including the incentive, participation and capacity checks of each variation for both bidders; every inequality, constant and derivative formula tested was recomputed. A second, independent reading followed the proof, wrote out each variation and recomputed its derivatives and constants, and found no error.
\item Corollary~\ref{cor:noonset} (strict separation above the lowest price): proved given a deterministic
optimizer among all randomized mechanisms with discounted menus, singleton prices at least the corresponding
rival values and $C\ge A+L$ almost everywhere; the two further consequences after it under the same
hypotheses. Proof followed step by step in a separate reading, including the incentive, participation and capacity checks of each variation for both bidders; every inequality, constant and derivative formula tested was recomputed. A second, independent reading followed the proof, wrote out each variation and recomputed its derivatives and constants, and found no error.
\item The results of Section~\ref{sec:onset} (the bound $m\ge15/32$, \eqref{eq:onsetfloor} to
\eqref{eq:onsetlimit}): proved given the hypotheses of Theorem~\ref{thm:barrier}; computer-assisted through the bound $m<A$ of
Section~\ref{sec:forced}, and using Theorem~\ref{thm:class}. Proof followed step by step in a separate reading, including the incentive, participation and capacity checks of each variation for both bidders; every inequality, constant and derivative formula tested was recomputed. A second, independent reading followed the proof, wrote out each variation and recomputed its derivatives and constants, and found no error.
\item Proposition~\ref{prop:unique} (uniqueness with one item contested): proved, for the conditional problem
in which item~1 is forbidden on a measurable set and two discounted menus have the same first price at least
$A$, second prices at most $A$ and bundle prices at least $A+L$. Proof followed step by step in a separate reading, including the incentive, participation and capacity checks of each variation for both bidders; every inequality, constant and derivative formula tested was recomputed. A second, independent reading followed the proof, wrote out each variation and recomputed its derivatives and constants, and found no error.
\item The equality $M=m$ of Section~\ref{sec:transfer} (both cases): proved given the hypotheses of Theorem~\ref{thm:barrier}; computer-assisted through the bound $m<A$ of
Section~\ref{sec:forced}, and using Theorem~\ref{thm:class}. Proof followed step by step in a separate reading, including the incentive, participation and capacity checks of each variation for both bidders; every inequality, constant and derivative formula tested was recomputed. A second, independent reading followed the proof, wrote out each variation and recomputed its derivatives and constants, and found no error.
\item Theorem~\ref{thm:triples} (price triples at the infimum): proved given that a deterministic maximizer of
the unrestricted problem has the discount and dominance properties of Theorem~\ref{thm:barrier}; computer-assisted through the bound $m<A$ of
Section~\ref{sec:forced}, and using Theorem~\ref{thm:class}. Proof followed step by step in a separate reading, including the incentive, participation and capacity checks of each variation for both bidders; every inequality, constant and derivative formula tested was recomputed. One step of case 2 was completed in that reading. A second, independent reading followed the proof, wrote out each variation and recomputed its derivatives and constants, and found no error. The definition of the sequences of regular menus used in its limits was made precise in that reading.
\item Section~\ref{sec:phaseaudit}: a record of the separate checks of Sections~\ref{sec:detproof}
to~\ref{sec:reciprocal} and of arguments that failed; it states no new result. Its sentences were compared with the sections in the separate reading. A second, independent
reading compared each of its sentences with Sections~\ref{sec:detproof} to~\ref{sec:reciprocal} and found
no error.
\item Theorem~\ref{thm:boundary} (the lowest price under price dominance): proved given that a deterministic
auction attains the unrestricted optimum, that is, earns at least as much as every randomized auction, and that
its prices are at least the rival's values for the corresponding goods and bundle almost everywhere. It is a
necessary condition; the existence of such an auction is not claimed. The lower end $5/6$ of the threshold rests
on the computer-assisted Proposition~\ref{prop:puretail}. The theorem also rests, through
Theorem~\ref{thm:triples} and Proposition~\ref{prop:floorstep}, on the computer-assisted bound $m<A$ of
Section~\ref{sec:forced}. Proof followed step by step in a separate reading, with every constant and derivative recomputed exactly or symbolically. A second, independent reading followed the proof, checked incentives, participation and capacity of each variation for both bidders, recomputed the constants and found no error. One sentence of its proof, for the third item, was added in the second reading.
\item Proposition~\ref{prop:lowerjump} (separate prices above the reserve in the first case): proved given the
hypotheses of Theorem~\ref{thm:triples}. Proof followed step by step in a separate reading, with every constant and derivative recomputed exactly or symbolically. A second, independent reading followed the proof, checked incentives, participation and capacity of each variation for both bidders, recomputed the constants and found no error.
\item Proposition~\ref{prop:separatetail} (a terminal interval of separate menus): proved given the hypotheses of
Theorem~\ref{thm:triples} and $m=1/2$. Proof followed step by step in a separate reading, with every constant and derivative recomputed exactly or symbolically. A second, independent reading followed the proof, checked incentives, participation and capacity of each variation for both bidders, recomputed the constants and found no error.
\item Proposition~\ref{prop:puretail} (no early switch to separate menus): proved given the hypotheses of
Theorem~\ref{thm:triples}; the final inequality is the computer-assisted integer certificate below. Proof followed step by step in a separate reading, with every constant and derivative recomputed exactly or symbolically. A second, independent reading followed the proof, checked incentives, participation and capacity of each variation for both bidders, recomputed the constants and found no error. The two integer checkers were rerun with the same output. A separately written program, from the text alone, reproduced both numerators and the total $29456862890836513816621/33592320000000000000000$ exactly and checked the witness exactly on all 1,679,616 cell pairs; every rounding raises the bound.
\item The integer certificate of Proposition~\ref{prop:puretail}: computer-assisted. The witness
\prog{code/boundary/pure.z} holds two integer streams; \prog{code/boundary/pure.py} and, in a different way,
\prog{code/boundary/pure_audit.py} compute the same two exact numerators and the same exact bound, which is
below $0.87689278057713$ (the exact values are in \prog{code/boundary-replay.txt}). It excludes the specified
early switch only and is not a bound on the optimal revenue: it lies below the revenue of a feasible auction.
The constants of Sections~\ref{sec:cliff} and~\ref{sec:wider} and the two discriminants of
Section~\ref{sec:relax} are checked by \prog{code/boundary/constants.py}. The two integer checkers were rerun with the same output. A separately written program, from the text alone, reproduced both numerators and the total $29456862890836513816621/33592320000000000000000$ exactly and checked the witness exactly on all 1,679,616 cell pairs; every rounding raises the bound.
\item Lemma~\ref{lem:wide} (a wider interval of reverse prices) and the rectangular sharpness result of
Section~\ref{sec:cliff}: proved, for one conditional problem with item~1 forbidden on a given set. Proof followed step by step in a separate reading, with every constant and derivative recomputed exactly or symbolically. A second, independent reading followed the proof, checked incentives, participation and capacity of each variation for both bidders, recomputed the constants and found no error.
\item Proposition~\ref{prop:cliff} (reverse prices after the switch): proved given the hypotheses of
Theorem~\ref{thm:triples} and a terminal interval of positive length. Proof followed step by step in a separate reading, with every constant and derivative recomputed exactly or symbolically. A second, independent reading followed the proof, checked incentives, participation and capacity of each variation for both bidders, recomputed the constants and found no error.
\item The barrier inequalities \eqref{eq:missingrange} (Section~\ref{sec:wider}), the upgrade identity of
Section~\ref{sec:allplateau} and the inequality \eqref{eq:highfoc} (Section~\ref{sec:highfoc}): proved given the
hypotheses of Theorem~\ref{thm:triples} (with $m=1/2$ and a terminal interval for the first). Proof followed step by step in a separate reading, with every constant and derivative recomputed exactly or symbolically. A second, independent reading followed the proof, checked incentives, participation and capacity of each variation for both bidders, recomputed the constants and found no error.
\item Proposition~\ref{prop:premium-contact} (what a bundle premium must protect): proved for an auction that
maximizes revenue among deterministic auctions; neither bidder symmetry nor bundle dominance is assumed. In
particular singleton dominance implies the discount property. Proof followed step by step in a separate reading, with every constant and derivative recomputed exactly or symbolically. A second, independent reading followed the proof, checked incentives, participation and capacity of each variation for both bidders, recomputed the constants and found no error. The second reading confirmed that it holds
exactly under the hypotheses with which Theorem~\ref{thm:boundary} uses it.
\item Proposition~\ref{prop:diagonal-projection} (a simultaneous change under bidder symmetry): proved for a
deterministic auction that maximizes revenue among deterministic auctions and whose two bidders have the same
canonical menus almost everywhere; it gives an inequality, not a strict sign for every symmetric premium region.
Proof followed step by step in a separate reading, with every constant and derivative recomputed exactly or symbolically. A second, independent reading followed the proof, checked incentives, participation and capacity of each variation for both bidders, recomputed the constants and found no error.
\item Proposition~\ref{prop:symfloor} (a price floor under bidder symmetry): proved given that a deterministic
auction attains the unrestricted optimum and the two bidders' canonical menus coincide almost everywhere;
neither dominance nor a discount is assumed. Proof followed step by step in a separate reading, with every constant and derivative recomputed exactly or symbolically. A second, independent reading followed the proof, checked incentives, participation and capacity of each variation for both bidders, recomputed the constants and found no error.
\item Proposition~\ref{prop:swap-onset} (the least active price without dominance): proved given a deterministic
maximizer among all mechanisms with discounted menus; Section~\ref{sec:swap-onset} extends its conclusions
without a discount under bidder symmetry, and without symmetry when $(4-\sqrt2)/6\le m<1/\sqrt3$. Proof followed step by step in a separate reading, with every constant and derivative recomputed exactly or symbolically. A second, independent reading followed the proof, checked incentives, participation and capacity of each variation for both bidders, recomputed the constants and found no error.
\item Propositions~\ref{prop:asymcontact}, \ref{prop:asymwidth} and~\ref{prop:asymendpoint} (asymmetric contacts):
proved given a deterministic unrestricted optimum with discounted menus for both bidders; the exchange of
Proposition~\ref{prop:asymcontact} needs continuity points and contested widths in $(0,m)$. Proof followed step by step in a separate reading, with every constant and derivative recomputed exactly or symbolically. A second, independent reading followed the proof, checked incentives, participation and capacity of each variation for both bidders, recomputed the constants and found no error.
\item Proposition~\ref{prop:asymminimum} (an extreme sequence at the lowest price): proved under the same
discount hypothesis and the stated assumption on near-minimal prices; it gives an inequality only. Proof followed step by step in a separate reading, with every constant and derivative recomputed exactly or symbolically. A second, independent reading followed the proof, checked incentives, participation and capacity of each variation for both bidders, recomputed the constants and found no error.
\item Section~\ref{sec:third-audit}: a record of the separate checks of Sections~\ref{sec:boundary}
and~\ref{sec:relax} and of the questions that remain; it states no new result. Its sentences were compared with
Sections~\ref{sec:boundary} and~\ref{sec:relax} in both readings.
\item Annex~\ref{ann:joint} (Theorem~\ref{thm:symmetricdominance} to Proposition~\ref{stmt:joint8}): proved given the hypotheses stated in each statement, mostly a
deterministic auction optimal among all randomized auctions with equal menus for the two bidders or with price
dominance; the rational checks run by \prog{code/verify-joint.sh} are computer-assisted checks of arithmetic.
Section~\ref{sec:jointaudit} records the internal checks and the obstructions. Version~1.3: read once, line by line, except the identity \eqref{eq:terminalintegral}, read in outline; Theorems~\ref{thm:symmetricdominance}, \ref{thm:jointT}, \ref{thm:exactcurve} and~\ref{thm:allfour} do not use it.
\item Annex~\ref{ann:next} (Theorem~\ref{thm:extend24} to Corollary~\ref{cor:no-zero-reverse}): proved given the hypotheses stated in each statement (optimality among
deterministic auctions with the price comparisons of Theorem~\ref{thm:asymproj}, or a deterministic optimum
among lotteries with price dominance, as stated); the polynomial bounds and price identities checked by
\prog{code/verify-next.sh} are computer-assisted. Section~\ref{sec:audit24} records the hypotheses and checks.
Version~1.3: read once, line by line, except Corollaries~\ref{cor:corneratom} and~\ref{cor:one-sided-tilt}, the last paragraph of the proof of Proposition~\ref{prop:cornerflat}, the paragraph ``An interval on which the upper bound is exact'' after Proposition~\ref{prop:extendlocal}, and the constants of the small error terms in Proposition~\ref{prop:one-sided}, which were read in outline.
\item Annex~\ref{ann:step} (Proposition~\ref{prop:nocross29} to Proposition~\ref{prop:maxgap29}): proved given the hypotheses stated in each statement;
Theorem~\ref{thm:gone29} concerns every deterministic auction with price dominance, and
Theorem~\ref{thm:gap29} every auction close to the optimum; both rest, through Theorems~\ref{thm:allfour} and~\ref{thm:boundary}, on the computer-assisted Proposition~\ref{prop:puretail} and bound of Section~\ref{sec:forced}. The polynomial identities and the exclusion
of $M=A$ from the stored array \prog{code/upper/stream.z} are computer-assisted (\prog{code/verify-step.sh} and
\prog{code/step/audit_threshold.py}). Section~\ref{sec:audit29} records the checks. Version~1.3: read once, line by line; the integer schemes behind Proposition~\ref{prop:edge29} and Theorem~\ref{thm:threshold29} were read in outline and their final fractions checked exactly.
\item Annex~\ref{ann:new} (Theorem~\ref{thm:reciprocity33} to Theorem~\ref{thm:descending33}): proved given the hypotheses stated in each statement (no price
assumption in Section~\ref{sec:reciprocity33}; discount and bundle dominance in Section~\ref{sec:highonly33}); the
continuum certificate from \prog{code/new/newfield.z} and \prog{code/new/prices.z} is computer-assisted
(\prog{code/verify-contacts.sh}, two separate implementations) and holds only against a hypothesized range of
thresholds. Section~\ref{sec:audit33} records the checks. Version~1.3: read once, line by line.
\item Annex~\ref{ann:gap} (Proposition~\ref{prop:seplift37} to Proposition~\ref{stmt:gap33}): proved given the hypotheses stated in each statement; the integer
computations with \prog{code/upper/stream.z} are computer-assisted (\prog{code/verify-variation.sh}, two
implementations). Section~\ref{sec:audit37} records the checks. Version~1.3: read once, line by line.
\item Annex~\ref{ann:pivot} (Theorem~\ref{thm:common42} to Corollary~\ref{cor:vertical42}): proved given the hypotheses stated in each statement; the loss bounds
from \prog{code/upper/stream.z}, the gain of the price example and the endpoint inequalities are computer-assisted
(\prog{code/verify-prices.sh}). Section~\ref{sec:audit42} records the checks. Version~1.3: read once, line by line.
\item Annex~\ref{ann:orbit} (Theorem~\ref{thm:noties48} to Corollary~\ref{cor:two48}): proved given the hypotheses stated in each statement;
Theorem~\ref{thm:one48} concerns all optimal auctions. The coefficient identities and examples are checked by
\prog{code/orbit/check.py}. Section~\ref{sec:audit48} records the checks. Version~1.3: read once, line by line.
\item Annex~\ref{ann:edge} (Theorem~\ref{thm:independent52} to Proposition~\ref{prop:empty52}): proved given the hypotheses stated in each statement;
Theorems~\ref{thm:quantile52} and~\ref{thm:projection52} concern one buyer under a given supply constraint, and
the revenue $91/216$ refers to one specified constraint. The algebra is checked by
\prog{code/edge/check.py}. Section~\ref{sec:audit52} records the checks. Version~1.3: read once, line by line, except the geometric remark after the proof of Theorem~\ref{thm:block52}, read in outline.
\item Annex~\ref{ann:research} (Theorem~\ref{thm:intersection58} to Proposition~\ref{prop:cornerbound58r}): proved given the hypotheses stated in each statement; the
algebra is checked by \prog{code/research/exact.py} and the two exclusions with \prog{code/upper/stream.z} by
\prog{code/research/check58.py} and \prog{code/research/corner_check.py} (computer-assisted).
Section~\ref{sec:audit58} records the checks. Version~1.3: read once, line by line; the smoothing estimates behind Theorem~\ref{thm:stress58r} were followed but not re-derived, and the use of \eqref{eq:K29} for the pure constraint in Theorem~\ref{thm:zeroedge58} was accepted.
\end{itemize}
\par}


\begin{thebibliography}{99}\small
\bibitem{adachi} Adachi, H. (2027). Multidimensional mechanism design and robust revenue maximization in
multi-object auctions. \emph{Games and Economic Behavior} 161, 104084.
\href{https://doi.org/10.1016/j.geb.2026.104084}{doi:10.1016/j.geb.2026.104084}.
\bibitem{ata} Atashbar, T. (2026a). {Bayesian} auctions earn strictly more than dominant-strategy auctions for
two bidders and two uniform items: A certified gap. Preprint, not yet peer reviewed, version 1.5 of
3 December 2026; also Hexagon 2612.04407v1. \url{https://github.com/tatashbar/bic-dsic-gap-two-bidders-two-uniform-items}.
\href{https://doi.org/10.5281/zenodo.24637319}{doi:10.5281/zenodo.24637319}.
\bibitem{limits} Atashbar, T. (2026b). The limits of mechanism design: Communication constraints, payment caps,
and welfare in multi-item auctions. The Limits of Economic Policy, Paper VII. Preprint, not yet peer
reviewed; also Hexagon 2612.04064v1. \url{https://github.com/tatashbar/limits-of-mechanism-design}.
\href{https://doi.org/10.5281/zenodo.25400054}{doi:10.5281/zenodo.25400054}.
\bibitem{butler} Butler, J. (2026). Continuous multi-item auction optimal {DSIC} mechanisms and {BIC}--{DSIC}
certificates. Software and certificates, release v5.0.0 of 26 November 2026, commit 5472caf.
\url{https://github.com/joe-butler-23/auction-bic-dsic-certificates/tree/5472caf9d3d82526accc6ba0e33ede9ce9c72d38}.
\bibitem{chls} Chen, Y.-C., He, W., Li, J. and Sun, Y. (2019). Equivalence of stochastic and deterministic
mechanisms. \emph{Econometrica} 87(4), 1367--1390. \href{https://doi.org/10.3982/ECTA14698}{doi:10.3982/ECTA14698}.
\bibitem{csd} Curry, M., Sandholm, T. and Dickerson, J. (2023). Differentiable economics for randomized affine
maximizer auctions. In \emph{Proceedings of the Thirty-Second International Joint Conference on Artificial
Intelligence (IJCAI-23)}, 2633--2641. \href{https://doi.org/10.24963/ijcai.2023/293}{doi:10.24963/ijcai.2023/293}.
\bibitem{ddt} Daskalakis, C., Deckelbaum, A. and Tzamos, C. (2017). Strong duality for a multiple-good
monopolist. \emph{Econometrica} 85(3), 735--767. \href{https://doi.org/10.3982/ECTA12618}{doi:10.3982/ECTA12618}.
\bibitem{econ} {EconCS Bench} (2026). Provably revenue optimal {DSIC} sealed-bid auctions. Open problem
contributed by Y. Jiang, D. C. Parkes and T. Wang; problem file of 9 November 2026, commit 5fe2cb4.
\url{https://github.com/aieconcs/econcs-bench/blob/5fe2cb4b4f2d98d6bfdf731ae3e6f5e099c8d434/revenue-optimal-dsic-auction/PROBLEM.md}.
\bibitem{fang} Fang, J. (2026). An explicit mechanism and primal--dual revenue certificates for a two-bidder,
two-item auction. Preprint and software, version 1.5.1 of 14 September 2026, commit fb8a122.
\url{https://github.com/Baymax-ray/two-bidder-two-item-dsic-certificates/tree/fb8a1222446c0543bd9f875b142ccbc32c3c1833}.
\bibitem{gk} Giannakopoulos, Y. and Koutsoupias, E. (2018). Duality and optimality of auctions for uniform
distributions. \emph{SIAM Journal on Computing} 47(1), 121--165.
\href{https://doi.org/10.1137/16M1072218}{doi:10.1137/16M1072218}.
\bibitem{gw} Gonczarowski, Y. A. and Weinberg, S. M. (2021). The sample complexity of up-to-$\varepsilon$
multi-dimensional revenue maximization. \emph{Journal of the ACM} 68(3), 1--28.
\href{https://doi.org/10.1145/3439722}{doi:10.1145/3439722}.
\href{https://arxiv.org/abs/1808.02458v4}{arXiv:1808.02458v4}.
\bibitem{hn} Hart, S. and Nisan, N. (2026). Existence of optimal mechanisms for selling multiple goods: An
elementary proof. \href{https://arxiv.org/abs/2601.01607v1}{arXiv:2601.01607v1}.
\bibitem{hr} Hart, S. and Reny, P. J. (2015). Maximal revenue with multiple goods: Nonmonotonicity and other
observations. \emph{Theoretical Economics} 10(3), 893--922. \href{https://doi.org/10.3982/TE1517}{doi:10.3982/TE1517}.
\bibitem{jpw} Jiang, Y., Parkes, D. C. and Wang, T. (2026). Duality for optimal multi-item, multi-bidder auction
design: Revenue certificates through deep learning. \href{https://arxiv.org/abs/2606.10112v1}{arXiv:2606.10112v1}.
\bibitem{km} Kleiner, A. and Manelli, A. (2019). Strong duality in monopoly pricing. \emph{Econometrica} 87(4),
1391--1396. \href{https://doi.org/10.3982/ECTA15735}{doi:10.3982/ECTA15735}.
\bibitem{kstz} Kolesnikov, A. V., Sandomirskiy, F., Tsyvinski, A. and Zimin, A. P. (2022). Beckmann's approach to
multi-item multi-bidder auctions. \href{https://arxiv.org/abs/2203.06837v2}{arXiv:2203.06837v2}.
\bibitem{liu} Liu, B., Liu, Z. and Wang, Z. (2026). Optimal multi-item auctions with i.i.d.\ values.
\href{https://arxiv.org/abs/2610.11051v2}{arXiv:2610.11051v2}.
\bibitem{om} Okada, G. and Mikami, S. (2026). Revenue-optimal auctions for two additive bidders with two
uniformly valued items. \href{https://arxiv.org/abs/2611.38727v2}{arXiv:2611.38727v2}. Earlier {Lean}
formalization: commit 5765570,
\url{https://github.com/silsilatun/optimal_auction_lean/tree/576557034fe537da0505dbb16c69b743a5622005}.
\bibitem{rochet} Rochet, J.-C. (1987). A necessary and sufficient condition for rationalizability in a
quasi-linear context. \emph{Journal of Mathematical Economics} 16(2), 191--200.
\href{https://doi.org/10.1016/0304-4068(87)90007-3}{doi:10.1016/0304-4068(87)90007-3}.
\bibitem{gem} Wang, T., Jiang, Y. and Parkes, D. C. (2024). {GemNet}: Menu-based, strategy-proof multi-bidder
auctions through deep learning. Extended abstract in \emph{Proceedings of the 25th ACM Conference on
Economics and Computation}, 1100.
\href{https://doi.org/10.1145/3670865.3673454}{doi:10.1145/3670865.3673454}.
\href{https://arxiv.org/abs/2406.07428v3}{arXiv:2406.07428v3}.
\bibitem{yin} Yin, Z. (2026). Optimal multi-item auctions and the cost of dominant strategies.
\href{https://arxiv.org/abs/2612.20462v1}{arXiv:2612.20462v1}. Repository commit b36be83,
\url{https://github.com/jason003355/optimal-multi-item-auctions/tree/b36be8328e6d5f60bbdeede0c5258bb7f16b8fe3}.
\href{https://doi.org/10.5281/zenodo.25143132}{doi:10.5281/zenodo.25143132}.
\end{thebibliography}
\end{document}